\documentclass[12pt,oneside,openany]{book}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array}
\usepackage{graphicx}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{imakeidx}%
\usepackage{environ}
\PassOptionsToPackage{hypertexnames=false}{hyperref}
\makeatletter

\usepackage{lmodern}
\usepackage[sc]{mathpazo}
\usepackage{bm}
\usepackage{microtype}
\microtypesetup{stretch=15,shrink=15}

\usepackage{geometry}
\allowdisplaybreaks[2]

\usepackage{enumitem}
\setlist{topsep=4pt plus 2pt minus 1pt,itemsep=2pt plus 1pt,parsep=0pt}
\setlist[itemize]{leftmargin=1.5em}
\setlist[enumerate]{leftmargin=2em}

\usepackage[newparttoc]{titlesec}
\usepackage{titletoc,fancyhdr}

\newcommand{\trilogy@spacedsc}[1]{{\scshape\textls[90]{\MakeLowercase{#1}}}}
\newcommand{\trilogy@headpar}{\rightskip=0pt plus 0.5\hsize\relax
  \parfillskip=0pt plus 0.5\hsize\relax\hyphenpenalty=10000\relax\exhyphenpenalty=10000\relax}

\titleformat{\part}[display]
  {\normalfont\centering}
  {\large\trilogy@spacedsc{\partname\ \thepart}}
  {22pt}
  {\fontsize{22}{28}\selectfont}
\assignpagestyle{\part}{empty}

\titleformat{\chapter}[display]
  {\normalfont\trilogy@headpar}
  {\trilogy@spacedsc{\chaptertitlename\ \thechapter}}
  {12pt}
  {\fontsize{20}{25}\selectfont}
\titleformat{name=\chapter,numberless}[display]
  {\normalfont\trilogy@headpar}
  {}
  {0pt}
  {\fontsize{20}{25}\selectfont\trilogy@starmark}
\titlespacing*{\chapter}{0pt}{12pt}{30pt}
\newcommand{\trilogy@starmark}[1]{#1\markboth{#1}{#1}}

\titleformat{\section}
  {\normalfont\fontsize{13.5}{17}\selectfont\bfseries\trilogy@headpar}{\thesection}{0.75em}{}
\titlespacing*{\section}{0pt}{22pt plus 4pt minus 2pt}{9pt plus 2pt}
\titleformat{\subsection}
  {\normalfont\normalsize\bfseries\trilogy@headpar}{\thesubsection}{0.75em}{}
\titlespacing*{\subsection}{0pt}{15pt plus 3pt minus 2pt}{6pt plus 1pt}
\titleformat{\paragraph}[runin]
  {\normalfont\normalsize\bfseries}{}{0pt}{}
\titlespacing*{\paragraph}{0pt}{9pt plus 2pt minus 1pt}{0.6em}

\newcommand{\shorthead}[2]{\expandafter\def\csname trilogy@sh@\detokenize{#1}\endcsname{#2}}
\newcommand{\trilogy@lookup}[1]{%
  \ifcsname trilogy@sh@\detokenize{#1}\endcsname
    \expandafter\let\expandafter\trilogy@headtext\csname trilogy@sh@\detokenize{#1}\endcsname
  \else
    \def\trilogy@headtext{#1}%
  \fi}
\newcommand{\trilogy@headfont}{\normalfont\small\itshape}
\DeclareRobustCommand{\trilogy@hd}[2]{%
  \ifx\relax#1\relax\else{\upshape#1}\hspace{0.8em}\fi#2}
\newsavebox{\trilogy@chapbox}
\newsavebox{\trilogy@secbox}
\newsavebox{\trilogy@cachedchapbox}
\newsavebox{\trilogy@cachedsecbox}
\newif\iftrilogy@headtoolong
\newif\iftrilogy@cachedheadtoolong
\let\trilogy@cachedheadkey\relax
\newcommand{\trilogy@computeheads}{%
  \trilogy@headtoolongfalse
  \sbox\trilogy@chapbox{\trilogy@headfont\nouppercase{\leftmark}}%
  \sbox\trilogy@secbox{}%
  \protected@edef\trilogy@l{\leftmark}%
  \protected@edef\trilogy@r{\rightmark}%
  \ifx\trilogy@r\@empty\else\ifx\trilogy@r\trilogy@l\else
    \sbox\trilogy@secbox{\trilogy@headfont\nouppercase{\rightmark}}%
  \fi\fi
  \dimen@=\wd\trilogy@chapbox\advance\dimen@ 4em\relax
  \ifdim\dimen@>\headwidth
    \sbox\trilogy@chapbox{\trilogy@headfont\@chapapp\ \thechapter}%
    \trilogy@headtoolongtrue
  \fi
  \dimen@=\wd\trilogy@chapbox\advance\dimen@\wd\trilogy@secbox\advance\dimen@ 8em\relax
  \ifdim\dimen@>\headwidth
    \sbox\trilogy@secbox{\trilogy@headfont
      \expandafter\let\csname trilogy@hd \endcsname\trilogy@hdnum\nouppercase{\rightmark}}%
  \fi}
\newcommand{\trilogy@heads}[1]{%
  \protected@edef\trilogy@headkey{%
    {\leftmark}{\rightmark}{\the\headwidth}%
    {\fontname\font}{\the\dimexpr1em\relax}{\thechapter}{\@chapapp}}%
  \ifx\trilogy@headkey\trilogy@cachedheadkey\else
    \trilogy@computeheads
    \global\setbox\trilogy@cachedchapbox=\copy\trilogy@chapbox
    \global\setbox\trilogy@cachedsecbox=\copy\trilogy@secbox
    \global\let\trilogy@cachedheadkey\trilogy@headkey
    \iftrilogy@headtoolong
      \global\trilogy@cachedheadtoolongtrue
    \else
      \global\trilogy@cachedheadtoolongfalse
    \fi
  \fi
  \setbox\trilogy@chapbox=\copy\trilogy@cachedchapbox
  \setbox\trilogy@secbox=\copy\trilogy@cachedsecbox
  \iftrilogy@cachedheadtoolong
    \ifx\relax#1\relax\else\PackageWarningNoLine{trilogy-style}{Running head too long on
      page \thepage; give the chapter a \string\shorthead}\fi
  \fi}
\newcommand{\trilogy@hdnum}[2]{\ifx\relax#1\relax\else\S\,{\upshape#1}\fi}

\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\normalfont\small\thepage}%
  }
\renewcommand{\chaptermark}[1]{\trilogy@lookup{#1}%
  \markboth{\trilogy@hd{\ifnum\c@secnumdepth>\m@ne\if@mainmatter\thechapter\fi\fi}{\trilogy@headtext}}{}}
\renewcommand{\sectionmark}[1]{\trilogy@lookup{#1}%
  \markright{\trilogy@hd{\ifnum\c@secnumdepth>\z@\thesection\fi}{\trilogy@headtext}}}

\contentsmargin{2.2em}
\titlecontents{part}[0pt]
  {\addvspace{16pt plus 2pt}\normalfont}
  {\trilogy@spacedsc{\partname\ \thecontentslabel}\hspace{1em}}
  {}
  {\hfill\contentspage}
  [\addvspace{4pt}]
\titlecontents{chapter}[2.2em]
  {\addvspace{7pt plus 1pt}\normalfont}
  {\contentslabel{2.2em}}
  {\hspace*{-2.2em}}
  {\hfill\contentspage}
\titlecontents{section}[4.8em]
  {\normalfont\small}
  {\contentslabel{2.6em}}
  {\hspace*{-2.6em}}
  {\titlerule*[0.9em]{.}\contentspage}

\indexsetup{othercode={\small\raggedcolumns\maxbalancingoverflow=\z@}}
\@ifpackageloaded{natbib}{%
}{}

\newlength{\trilogyenvskip}
\newtheoremstyle{plain}{\trilogyenvskip}{\trilogyenvskip}
  {\itshape}{}{\bfseries}{.}{0.5em}{}
\newtheoremstyle{definition}{\trilogyenvskip}{\trilogyenvskip}
  {\normalfont}{}{\bfseries}{.}{0.5em}{}
\newtheoremstyle{remark}{\trilogyenvskip}{\trilogyenvskip}
  {\normalfont}{}{\itshape}{.}{0.5em}{}

\usepackage[font=small,labelsep=period,skip=8pt]{caption}

\usepackage{etoolbox}
\patchcmd{\@footnotetext}{\footnotesize}{\small}{}{}

\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={},pdfpagemode=UseNone,pdfdisplaydoctitle=true,
  pdfstartview={FitH \hypercalcbp{\paperheight}}}

\makeatother
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\makeatletter
\def\ym@cref@first#1#2#3\@nil{#1}
\def\ym@cref@second#1#2#3\@nil{#2}
\def\cref@getref#1#2{%
  \expandafter\let\expandafter#2\csname r@#1@cref\endcsname%
  \expandafter\expandafter\expandafter\def%
    \expandafter\expandafter\expandafter#2%
    \expandafter\expandafter\expandafter{%
      \expandafter\ym@cref@first#2\@nil}}%
\def\cpageref@getref#1#2{%
  \expandafter\let\expandafter#2\csname r@#1@cref\endcsname%
  \expandafter\expandafter\expandafter\def%
    \expandafter\expandafter\expandafter#2%
    \expandafter\expandafter\expandafter{%
      \expandafter\ym@cref@second#2\@nil}}%

\makeatother
\usepackage{aliascnt}
\hypersetup{pdftitle={The continuum limit of three-dimensional SU(2) lattice Yang--Mills theory on a torus},pdfauthor={P. M. Aronow and Patrick Lopatto}}

\numberwithin{equation}{chapter}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[chapter]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{example}{theorem}

\aliascntresetthe{example}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\crefname{remark}{Remark}{Remarks}
\crefname{chapter}{Section}{Sections}
\crefname{part}{Part}{Parts}

\crefname{section}{Section}{Sections}
\crefname{subsection}{Section}{Sections}
\crefname{table}{Table}{Tables}
\crefname{equation}{}{}
\crefformat{equation}{(#2#1#3)}
\Crefformat{equation}{(#2#1#3)}
\crefrangeformat{equation}{(#3#1#4)--(#5#2#6)}
\Crefrangeformat{equation}{(#3#1#4)--(#5#2#6)}
\crefmultiformat{equation}{(#2#1#3)}{ and~(#2#1#3)}{, (#2#1#3)}{ and~(#2#1#3)}
\Crefmultiformat{equation}{(#2#1#3)}{ and~(#2#1#3)}{, (#2#1#3)}{ and~(#2#1#3)}

\makeatletter
\newcommand{\npp@noteblock}[2]{%
  \ifx\relax#1\relax\else{\centering\trilogy@spacedsc{#1}\par}\vspace{6pt}\fi
  {\centering
   \begin{minipage}{0.84\textwidth}\small\normalfont\setlength{\parindent}{1.5em}%
     \noindent\ignorespaces#2\end{minipage}\par}}
\NewEnviron{warningpage}{%
  \clearpage\thispagestyle{empty}%
  \vspace*{\stretch{2}}%
  {\centering\includegraphics[width=0.84\textwidth]{figures/dragons}\par}%
  \vspace{24pt}%
  \npp@noteblock{Warning!}{\BODY}%
  \vspace*{\stretch{3}}%
  {\centering
   \begin{minipage}{0.84\textwidth}\footnotesize\normalfont\centering
     Image: detail from Abraham Ortelius, \emph{Theatrum orbis terrarum} (1570).\\
     Library of Congress, Geography and Map Division.\\
     \url{https://www.loc.gov/resource/g3200m.gct00126/?sp=106}
   \end{minipage}\par}
  \clearpage}
\NewEnviron{authorsnote}{%
  \clearpage\thispagestyle{empty}%
  \vspace*{\stretch{2}}%
  \npp@noteblock{Authors' note}{\BODY}%
  \vspace*{\stretch{3}}%
  \clearpage}
\NewEnviron{abstractpage}{%
  \clearpage\thispagestyle{empty}%
  \vspace*{\stretch{2}}%
  \npp@noteblock{Abstract}{\BODY}%
  \vspace*{\stretch{3}}%
  \clearpage}
\newcommand{\npptitlepage}[2]{%
  \hypersetup{pageanchor=false}%
  \begin{titlepage}
  \centering\normalfont
  \vspace*{\stretch{1}}
  {\fontsize{28}{35}\selectfont #1%
    \ifdefined\volumenumber~\volumenumber:\par\volumesubtitle\fi\par}
  \vspace{1.1in}
  {\Large\def\\{\par\vspace{10pt}}#2\par}
  \vspace*{\stretch{1.6}}
  \end{titlepage}%
  \hypersetup{pageanchor=true}}
\makeatother

\patchcmd{\thebibliography}{\clubpenalty4000}{\clubpenalty10000}{}{}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\SU}{\mathrm{SU}(2)}
\newcommand{\su}{\mathfrak{su}(2)}

\newcommand{\Id}{I}
\newcommand{\Torus}{\mathbb T_L^3}

\newcommand{\Lat}[1]{\Lambda_{#1}}
\newcommand{\Links}[1]{\mathcal E_{#1}}
\newcommand{\Faces}[1]{\mathcal P_{#1}}

\newcommand{\Conf}[1]{\mathcal U_{#1}}
\newcommand{\Haar}{H}

\newcommand{\dvol}{\,d\mathrm{vol}}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Log}{Log}
\DeclareMathOperator{\Hol}{Hol}
\DeclareMathOperator{\sinc}{sinc}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Ent}{Ent}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\Law}{Law}

\DeclareMathOperator{\Hom}{Hom}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\one}{\mathbf 1}

\newcommand{\groupdist}{\rho_G}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\RepMap}{\widehat{\mathscr R}}

\newcommand{\SelectedLaw}[3]{\nu_{#1,#2,#3}}
\newcommand{\StoppedLaw}{\widehat\nu}
\newcommand{\OrbitLaw}{\lambda_{L,\gamma,[n_*]}}

\newcommand{\asp}{a_{\mathrm{sp}}}

\newcommand{\Tree}{\mathsf t}

\newcommand{\Anorm}[3]{\mathcal B_{#1,#2}(#3)}

\newcommand{\Heat}[2]{P_{#1}^{#2}}
\newcommand{\Duhamel}[1]{\mathcal Q_{#1}}

\newcommand{\Flowlat}[1]{\Psi^{(#1)}}

\newcommand{\OrbitSpace}{\mathcal X_L}
\newcommand{\WilsonTopology}{\mathcal T_W}
\newcommand{\CoordMetric}{d_c}

\newcommand{\BLdist}{d_{\mathrm{BL}}}
\newcommand{\alpflow}{\alpha_{\mathrm{fl}}}
\newcommand{\betflow}{\beta_{\mathrm{fl}}}
\newcommand{\kapflow}{\kappa_{\mathrm{fl}}}

\newcommand{\qanc}{q_{\mathrm{anc}}}
\newcommand{\Xnorm}[2]{\mathsf X_{#1}^{#2}}
\newcommand{\Ynorm}[2]{\mathsf Y_{#1}^{#2}}

\newcommand{\Toron}{\bm\vartheta}
\newcommand{\CommMan}{\mathcal M}
\newcommand{\NormalFiber}[1]{\mathcal N_{#1}}
\newcommand{\NormalCov}{\Sigma_\theta}

\newcommand{\CoreMeasure}{m_Q}
\newcommand{\BGMMeasure}{\mu_{13}}
\newcommand{\ObsA}{A_{\mathrm{obs}}}
\newcommand{\ObsB}{B_{\mathrm{obs}}}
\newcommand{\SchurStat}{\mathscr C_\gamma}
\newcommand{\WardStat}{\mathcal S_{\gamma,P}}

\newcommand{\volumenumber}{V}
\newcommand{\volumesubtitle}{Short-distance and weak-coupling asymptotics}
\hypersetup{pdftitle={The continuum limit of three-dimensional SU(2) lattice Yang--Mills theory on a torus V: Short-distance and weak-coupling asymptotics}}
\input{cross-volume-labels}
\begin{document}
\frontmatter
\npptitlepage{The continuum limit of\\ three-dimensional SU(2)\\ lattice Yang--Mills theory\\ on a torus}{P.\ M.\ Aronow\\ Patrick Lopatto}
\begin{warningpage}
We have extensively audited this manuscript using large language models, including adversarial reviews by multiple models. However, the proof is too complex for Lean formalization at the present time, and it has not yet undergone verification by a human expert.
\end{warningpage}

\begin{authorsnote}
With the exception of this note, the entire document is machine-written. We have taken care to supervise this writing to ensure that the proofs meet a minimum standard of readability and that previous literature is appropriately cited. 

The manuscript began as an attempt to pursue the program of Magnen, Rivasseau, and S{\'e}n{\'e}or~\cite{MagnenRivasseauSeneor1993} using large language models. Our hope was that understanding the problem on the torus might offer some insight into the general case. The construction that resulted from this starting point is three-dimensional and lattice-based and draws extensively on Ba{\l}aban’s renormalization group methods.

As we were verifying these results, we learned that Alp\"oge and Sussman announced that they appear to have a YM4 existence argument, following Ba{\l}aban’s program (\url{https://github.com/ethanwsussman/Yang--Mills-LLM-experiment}). We are thrilled and look forward to learning more about these exciting developments. We hope that this manuscript nonetheless contributes to understanding constructive approaches to three-dimensional Yang--Mills theory. The first version of these results was posted to the first author's GitHub on October 17, 2026 (\url{https://github.com/pmaronow/3d-ym-torus}). Prior to posting the first version of this work, we did not inspect the ongoing work of Alp\"oge and Sussman. Further, to the best of our knowledge, the LLMs we used did not access their work during the mathematical development and drafting of this manuscript. This version contains additional clarifications relative to the first version; it has also been partitioned into five volumes.

We welcome suggestions concerning mathematical corrections, omitted citations, and attribution of ideas.

P.\ L.\ was partially supported by NSF grant DMS-2450004.

\end{authorsnote}
\begin{abstractpage}
We consider the Wilson lattice gauge measure for $\SU$ on a periodic three-dimensional torus of fixed size, with bare coupling $g^2=g_3^2a$ proportional to the lattice spacing $a$, as dictated by the superrenormalizability of three-dimensional Yang--Mills theory. Observables are Wilson loops of the lattice configuration evolved by the Wilson flow, the lattice gradient flow of the Wilson action, at positive flow time. We prove that, at every fixed value of the coupling, the joint laws of finitely many flowed Wilson loops converge as the lattice spacing tends to zero along the sequences of lattice sides $nM^k$, for fixed odd $M\ge3$ and fixed positive $n$ divisible by four. For each such refinement class, the limits are realized by a unique probability measure on the space of gauge orbits of Yang--Mills heat-flow trajectories at positive times, a version of the state space introduced by Cao and Chatterjee. At each fixed positive time, the energies of the selected trajectories $\pi_k(U)$, with $U$ distributed under the lattice Wilson measures, are tight uniformly in the lattice spacing. The limiting measure is invariant under the lattice symmetries and the center symmetries. We also show that, at short distances, the rescaled deficits $(1-W)/(g_3^2\varepsilon)$ of the normalized fundamental Wilson loops $W$ of loops $x+\varepsilon\ell$, flowed for time $\sigma\varepsilon^2$ with fixed $\sigma>0$, converge to explicit quadratic functions of the heat-smoothed Gaussian free field. As the coupling tends to zero, the measure concentrates on flat connections, with Gaussian fluctuations of explicit covariance near regular commuting holonomies and fluctuations governed by the constant-mode quartic form near the central holonomies. The proof is a multiscale renormalization group analysis in the tradition of Bałaban, carried out on a small-field event whose complement we show to have small probability, uniformly in the lattice spacing, using reflection positivity and chessboard estimates. It is combined with stochastic estimates for the lattice heat flow and a deterministic analysis of the Wilson flow for rough initial data.

\end{abstractpage}
\tableofcontents

\mainmatter
\setcounter{chapter}{30}
\setcounter{part}{9}
\part{Gaussian short-distance limits}\label{part:shortdistance}
\chapter{Reconstruction estimates and divergence-free currents}\label{ch28:chapter}

This section and \cref{ch29:chapter} prove the short-distance theorem, \cref{s2:thm:short-distance}. We study the heat-smoothed circulations defined in \cref{ch28:def:closed-current-target}: circulations, around small lattice loops of size $\varepsilon$, of the linear heat evolution of the reconstructed fine field, divided by $\sqrt{g_3^2\varepsilon}$. They are linear in the link logarithms of one fixed gauge representative; flowed Wilson loops are compared with them in \cref{ch29:lem:actual-flow-trace-reduction}.

The main result of this section is an exact decomposition of the heat-smoothed circulation $I^{K,s}$ under the conditioned Wilson measure, proved in \cref{ch28:lem:top-current-and-caps}:
\[
 I^{K,s}=T_s+\sum_{j=1}^{K-s}\Gamma_j(\widehat\theta_{j-1})(w_j-\bar w_j)+\mathsf N_{K,s}.
\]
Here $T_s$ is the contribution of the coarse field on the lattice of side $n_s$; the $j$-th summand is linear in the centered normalized fluctuation variables of the $j$-th RG step, so that the sum is a martingale; and $\mathsf N_{K,s}$ collects conditional means and nonlinear terms. For $a\le\varepsilon\le\varepsilon_0(s)$ and $\eta=g_3^2\varepsilon$, we show that
\[
 |T_s|+\E|\mathsf N_{K,s}|\le\frac{Cr}{g_3H_s}\sqrt\varepsilon+Cg_3D_s\sqrt\varepsilon+C\sqrt\eta\,[1+\log(1/\eta)]^2,
\]
uniformly in the number $K$ of RG steps, where $H_s=L/n_s$ is the coarse mesh and $D_s$ is bounded uniformly in $s$. \Cref{ch28:thm:maxwell-calibration} identifies the covariance of the martingale increments at the zero field:
\[
 \sum_{j=1}^{K-s}\Gamma_j(0)\Gamma_j(0)^{\mathsf T}=C^{a,\varepsilon,L}\otimes I_3-C^{\rm ret}_{s,a,\varepsilon}.
\]
In the linearized Gaussian theory, $C^{a,\varepsilon,L}\otimes I_3$ is the covariance of the circulation of the lattice Maxwell Gaussian field, and $C^{\rm ret}_{s,a,\varepsilon}$ is the covariance of its conditional expectation given the linearized coarse field. As $a\to0$ and then $\varepsilon\to0$, with $s$ fixed, the right side converges to $\Sigma\otimes I_3$, where $\Sigma$ is the covariance in \eqref{s2:eq:circulation-covariance}. \Cref{ch29:chapter} uses these facts to show that the martingale is asymptotically Gaussian.

The normalization by $\sqrt{g_3^2\varepsilon}$ comes from the Gaussian Maxwell field. If $A$ has covariance $g_3^2(-\Delta)^{-1}$ in three dimensions, then $e^{\sigma\varepsilon^2\Delta}A$ has typical size $g_3\varepsilon^{-1/2}$, and its circulation around a loop of length of order $\varepsilon$ has typical size $g_3\sqrt\varepsilon=\sqrt\eta$.

Two ideas enter the proof of the decomposition. The first concerns the zero-fluctuation reconstruction, in which every fluctuation variable is set to zero. Let $\widehat L_i$ be the linearization at the zero field of the $i$-th zero-fluctuation reconstruction map; it takes link logarithms on the lattice of mesh $a_{i-1}$ to link logarithms on the lattice of mesh $a_i$. Each $\widehat L_i$ is a constrained minimization of the Maxwell quadratic form. By \cref{ch28:thm:one-shot-and-source-sum}, a product of them agrees, up to a periodic gradient, with a single constrained minimization over all the averaging steps at once:
\[
 a^{-1}\widehat L_k\cdots\widehat L_{j+1}v=a_j^{-1}E_j^av+d_af_j(v).
\]
The circulation around a closed lattice loop annihilates the gradient exactly, and $E_j^a$ obeys bounds that do not depend on $k-j$. The nonlinear Taylor remainders $\widehat{\mathcal R}_i$ of the reconstruction maps are inserted at their own scale and then propagated to the fine lattice by the linearizations:
\[
 \text{mesh }a_j\ \xrightarrow{\ \widehat P_{i-1}\circ\cdots\circ\widehat P_{j+1}\ }\ \text{mesh }a_{i-1}\ \xrightarrow{\ \widehat{\mathcal R}_i\ }\ \text{mesh }a_i\ \xrightarrow{\ \widehat L_k\cdots\widehat L_{i+1}\ }\ \text{mesh }a.
\]
Converting link logarithms at mesh $a_i$ into a potential at the scale $a_j$ introduces the factor $a_j/a_i=B^{i-j}$. Since $\widehat{\mathcal R}_i$ vanishes to second order, every monomial contains at least two inputs, each carrying a contraction factor $\alpha_*$ for every preceding step. For $i-1-j$ preceding steps, the physical rescaling is therefore controlled by
\[
 \frac{a_j}{a_i}\,\alpha_*^{2(i-1-j)+1}=C_*\,(B\alpha_*^2)^{i-1-j},\qquad B\alpha_*^2\le\tfrac14.
\]
The propagated remainders are therefore summable. The result is an analytic field $\widehat{\mathcal E}_j^a$ on the fine lattice with the same circulations as the reconstruction, whose coefficients are bounded uniformly in the number of steps; we need no such bound for the composed gauge representative itself.

The second idea concerns conditional means. The conditional law of the fluctuation variables is interacting. Using its density, the local covariance estimates of \cref{ch10:chapter}, and global color-rotation symmetry, we show that the conditional means of the nonlinear terms are of order $t_j^2$ times the size of the coarse field. Their conditional variances are bounded independently of the number of fluctuation variables.

We keep four kinds of variables apart. The link logarithms $\widehat\theta_j$ on the lattice of mesh $a_j$ are dimensionless; the potentials $\widehat\theta_j/a_j$ are in physical units; the normalized fluctuation variables $w_j$ are distributed according to the conditional fluctuation kernel $k_j$ of \cref{ch28:thm:predictable-rows-and-means}, which is supported on a product of balls; and independent standard Gaussian coordinates occur only in the linearized calculation of \cref{ch28:thm:maxwell-calibration}. All circulations are computed for the same gauge representative and with the componentwise heat semigroup.

The inputs come from \cref{ch01:chapter,ch05:chapter,ch07:chapter,ch08:chapter,ch09:chapter,ch10:chapter,ch12:chapter,ch13:chapter,ch20:chapter}. \Cref{ch28:sec:setting} fixes notation. \Cref{ch28:sec:free} defines the circulations and computes their covariance under the lattice Maxwell Gaussian field. \Cref{ch28:sec:linear} compares linearized reconstructions and controls the nonlinear remainders. \Cref{ch28:sec:means} estimates the coefficients and the conditional means. \Cref{ch28:sec:covariance} proves the covariance identity, \cref{ch28:sec:scales} proves the decomposition and sums over scales, and \cref{ch28:sec:fixed-coupling} records that all estimates hold at every fixed positive coupling. All results are used in \cref{ch29:chapter}.

\section{Setting and conventions}\label{ch28:sec:setting}

Fix $L>0$, an odd integer $M\ge3$, and an upper bound $\Gamma>0$ on the dimensionless coupling. Let $J$, $B=M^J$, the parameter tuple $\Theta$, the reconstruction maps, and the minimal coarse side $n_\Gamma$ be as in \cref{ch20:thm:finite-ceiling-parameters}; they are chosen before the coupling. Fix $0<\gamma\le\Gamma$ and set $g_3^2=\gamma/L$. Fix $n_*\in4\N$ and the sequence of lattice sides $N_K=n_*B^K$. For a coarse index $s\ge0$ with $n_s\ge n_\Gamma$ and for $K\ge s$, set
\[
 n_s=n_*B^s,\qquad H_s=L/n_s,\qquad k=K-s,
\]
\[
 a_j=H_sB^{-j}\quad(0\le j\le k),\qquad a=a_k=L/N_K,
\]
\[
 d_j=J(k-j),\qquad g_j=g_3\sqrt{a_j},\qquad \lambda_B=M^{(J-1)/2},\qquad t_j=\lambda_Bg_j,\qquad p_j=A_{\rm w}\log(1/t_j).
\]
Here $a_j$ is the mesh of the lattice reached after $j$ RG steps of the reconstruction, starting from the coarse lattice of side $n_s$. The integer $d_j$ is the number of averaging steps between the fine lattice and the lattice of mesh $a_j$; it determines the effective classical action used at that scale. In the notation of \cref{ch23:chapter}, $d_j$ is the depth $\mathfrak d_j$, not the increment $x_j-x_{j-1}$ of the heat path. The number $t_j$ is the largest coupling among the $J$ intermediate scales of the $j$-th RG step, and $p_j$ is the fluctuation cutoff radius, with the amplitude $A_{\rm w}$ fixed in $\Theta$. The couplings $g_{j,\ell}$ of the intermediate scales satisfy $g_{j,\ell}\le t_j$, and the ratios $g_{j,\ell}/t_j$ depend only on $M$ and $J$.

Let $\nu_{K,s}=\nu_{N_K,n_s,\gamma}=\mu_{N_K,\gamma}(\,\cdot\mid S_{N_K,n_s,\gamma})$ be the conditioned Wilson measure. We use the joint realization of \cref{ch12:rem:joint-haar-realization}, whose fine-configuration marginal is $\nu_{K,s}$. The reconstruction and the fine configuration have the same joint gauge-invariant observables there. The coarse field $\widehat\theta_0$ is the array of link logarithms, on the lattice of side $n_s$, of the chosen representative of the coarse configuration; it satisfies $\|\widehat\theta_0\|_\infty\le r$. For $1\le j\le k$,
\[
 \widehat\theta_j=\widehat\Phi_j(\widehat\theta_{j-1},g_{j,\cdot}w_j),
\]
where $\widehat\Phi_j$ is the reconstruction map of \cref{ch12:thm:replacement-family} for the $j$-th RG step, at the classical recursion index $d_j$, the $w_j=(w_{j,\ell})_\ell$ are the normalized fluctuation variables of that step, and $g_{j,\cdot}w_j$ is the vector with components $g_{j,\ell}w_{j,\ell}$. By \cref{ch01:def:heat-current}, the heat-smoothed circulation is $I^{K,s}=\mathcal I_a(\widehat\theta_k)$, with $\mathcal I_a$ as in \cref{ch28:def:closed-current-target} below. We write
\[
 \mathcal F_j=\sigma(\widehat\theta_0,w_1,\dots,w_j),\qquad \bar w_j=\E[w_j\mid\mathcal F_{j-1}],\qquad b_j=\|\widehat\theta_j\|_\infty.
\]
The zero-fluctuation reconstruction maps and their linear and nonlinear parts are
\[
 \widehat P_j(v)=\widehat\Phi_j(v,0),\qquad \widehat L_j=D\widehat P_j(0),\qquad \widehat{\mathcal R}_j(v)=\widehat P_j(v)-\widehat L_jv,
\]
and for $i\ge j$ we set $\widehat\Pi_{i\leftarrow j}=\widehat P_i\circ\cdots\circ\widehat P_{j+1}$, which is the identity if $i=j$. For $1\le j\le k$, a field $\theta$ on the lattice of mesh $a_{j-1}$, and fluctuation variables $w$ of the $j$-th step, define
\[
 G_j(\theta,w)=\mathcal I_a\bigl(\widehat\Pi_{k\leftarrow j}\widehat\Phi_j(\theta,g_{j,\cdot}w)\bigr),\qquad \Gamma_j(\theta)=D_wG_j(\theta,0),\qquad \omega_j=\min\{a_j/\varepsilon,\sqrt{\varepsilon/a_j}\},
\]
\[
 \mathsf R_j^{\rm cur}=G_j(\widehat\theta_{j-1},w_j)-G_j(\widehat\theta_{j-1},0)-\Gamma_j(\widehat\theta_{j-1})w_j.
\]
The matrix $\Gamma_j(\widehat\theta_{j-1})$ is $\mathcal F_{j-1}$-measurable, and the circulation Taylor remainder $\mathsf R_j^{\rm cur}$ is the nonlinear part of the change in the circulation caused by the fluctuations of the $j$-th step.

\paragraph{Coefficient norms.}
We use the norms of \cref{ch01:def:analytic-norms}. For a matrix $T=(T_{eu})$ from link variables on a lattice of mesh $h$ to link variables on a lattice of mesh $a'$, the row norm is $\sup_e\sum_u|T_{eu}|$ and the volume-normalized column norm is $\sup_u(a'^3/h^3)\sum_e|T_{eu}|$; we write $\|T\|_{\rm row+col}$ for the larger of the two. For a tensor of higher degree, a column sum fixes one input index, called the distinguished input, sums over all outputs and all other inputs, and carries the same volume factor. Every coefficient is weighted by $e^{\asp\Tree}$, where $\Tree$ is the length of a shortest connected network, with internal vertices allowed, joining the locations of its indices. Write
\[
 F(v)=\sum_{m\ge1}T_m[v^{\otimes m}],\qquad T_m=\frac{D^mF(0)}{m!},\qquad \phi(z)=\sum_{m\ge1}f_mz^m,\quad f_m\ge0.
\]
We write $F\prec\phi$ if, for every $m\ge1$, the row norm of $T_m$ and each volume-normalized column norm of $T_m$ with any one input slot distinguished are at most $f_m$. Differentiating marks an input once: the degree-$(m-1)$ tensor of $DF$ is $mT_m=D^mF(0)/(m-1)!$, and is bounded by the corresponding coefficient $mf_m$ of $\phi'$. These bounds on absolute values of coefficients are stronger than bounds on the values of $F$, and they allow compositions of arbitrary length below.

\paragraph{Parameters and constants.}
By \cref{ch12:lem:deterministic-prolongation-reserve,ch20:thm:finite-ceiling-parameters}, there exists a constant $C_*$ bounding the first derivative of the zero-fluctuation reconstruction maps, fixed before $J$ is chosen, such that
\[
 \alpha_*=C_*/B<1,\qquad q=B\alpha_*^2=C_*^2/B\le\tfrac14.
\]
Further, there exist a constant $\beta_J$ and radii $r_{\rm eff}$ and $r$, chosen in this order, with
\[
 \frac{\beta_Jr_{\rm eff}}{1-\alpha_*}<\frac18,\qquad r<\frac{r_{\rm eff}}4,
\]
such that all reconstructed fields $\widehat\theta_j$ and all their zero-fluctuation continuations lie in the ball $\{v:\|v\|_\infty\le r_{\rm eff}\}$, on which the bounds of \cref{ch12:lem:deterministic-prolongation-reserve} hold; we call it the reconstruction domain. The deterministic coefficient bounds below hold on this domain. The conditional fluctuation kernels, and all statements about their expectations, concern coarse fields $\theta$ with $e^\theta\in B_r$, the small-link domain of \cref{ch01:def:selected-law}, together with the product-domain and support conditions of \cref{ch10:thm:complete-white-law}. On the support of $\nu_{K,s}$ these conditions hold at every step: the coarse configurations of all RG steps lie in $D_r$, and the thresholds in \cref{ch12:thm:replacement-family} keep the images of the reconstruction maps inside $B_r$, so that $e^{\widehat\theta_j}\in B_r$ for $0\le j\le k$. We write $\mathsf E_{\rm q}$ for the bound, fixed in $\Theta$, on the weighted analytic norm of the input effective interaction, which is produced by the integrations at finer scales.

Unless stated otherwise, $C$ and $c$ denote positive constants that may depend on $L$, $\gamma$, $M$, $J$, $\Theta$, $n_*$, the analytic domains of \cref{ch20:thm:finite-ceiling-parameters}, the loops, and $\sigma$; this is the dependence described in item (5) of \cref{ch01:conv:constants}. They do not depend on $K$, $j$, $d_j$, the point $x$, the lattice offset (defined below), or the coarse field. We say explicitly when a constant does not depend on $s$; otherwise it may depend on $s$ through $H_s$ and $n_s$. All estimates are on the periodic torus. In the limit statements $\gamma>0$ and $s$ are fixed, the number of steps $K$ tends to infinity first, $\varepsilon\downarrow0$ second, and no rate uniform as $\gamma\downarrow0$ is claimed.

\section{Divergence-free currents and the Maxwell covariance}\label{ch28:sec:free}

We define the circulations and the limiting covariance $\Sigma$, compute the covariance of the circulation of the lattice Maxwell Gaussian field, and show that it converges to $\Sigma$ when the lattice spacing and then the loop size tend to zero.

\begin{definition}\label{ch28:def:closed-current-target}
Fix $\sigma>0$ and finitely many smooth closed loops $\ell_i:[0,1]\to\R^3$, $1\le i\le m$. For $\varepsilon>0$ put $\eta=g_3^2\varepsilon$, and for $p\in\R^3$ define
\[
 \widehat J_i(p)=\int_0^1\dot\ell_i(v)e^{-ip\cdot\ell_i(v)}\,dv,\qquad
 \Sigma_{ih}=\frac1{(2\pi)^3}\int_{\R^3}\frac{e^{-2\sigma|p|^2}}{|p|^2}\,\overline{\widehat J_i(p)}\cdot\widehat J_h(p)\,dp.
\]
Let $G=(G_i^c)_{1\le i\le m,\,1\le c\le3}$ be a centered Gaussian vector with covariance $\Sigma\otimes I_3$, write $G_i=(G_i^1,G_i^2,G_i^3)$, and set $\mathsf Z_i=|G_i|^2/8$. In \cref{s2:thm:short-distance} and \cref{ch29:chapter} this vector is denoted $C$, and $(\mathsf Z_i)_i$ is denoted $Z_G$.

For a lattice mesh $a=L/N\le\varepsilon$ and $x\in\Torus$, let $\ell_{i,\varepsilon,a,x}$ be a closed oriented lattice cycle approximating the loop $x+\varepsilon\ell_i$ in $\Torus$, such that its physical length and diameter are at most $C_\ell\varepsilon$, it has zero winding when $\varepsilon\le\varepsilon_{\rm loop}$, and there is a based homotopy between it and $x+\varepsilon\ell_i$ whose swept area, counted with multiplicity, is at most $C_\ell\varepsilon a$. The constants $C_\ell$ and $\varepsilon_{\rm loop}$ depend only on the loops; they are uniform in $x$ and in the choice of rounding of the loop to the lattice, which we call the lattice offset. For a link potential $A$ on the lattice of mesh $a$, in physical units, set
\[
 (\mathscr C_{a,\varepsilon,x}A)_i^c=\frac a{\sqrt\eta}\sum_{e\in\ell_{i,\varepsilon,a,x}}\operatorname{sgn}(e)\,(P^a_{\sigma\varepsilon^2}A)^c_{\operatorname{dir}(e)}(x_{\rm positive}(e)),\qquad \mathcal I_a(v)=\mathscr C_{a,\varepsilon,x}(v/a),
\]
for $1\le i\le m$ and $1\le c\le3$. Here $P^a_t=e^{t\Delta_a}$ is the lattice heat semigroup, acting componentwise; $\operatorname{dir}(e)$ is the coordinate direction of $e$; $x_{\rm positive}(e)$ is the starting vertex of the positively oriented link underlying $e$; and $\operatorname{sgn}(e)=-1$ if $e$ is traversed against its positive orientation, so that a reversed link contributes minus the value on its positive orientation. The coefficient array $e\mapsto a\operatorname{sgn}(e)$ is a divergence-free lattice current, since the cycle is closed. We call $\mathscr C_{a,\varepsilon,x}A$ the heat-smoothed circulation of $A$, and $\mathcal I_a(v)$ that of the link logarithms $v$.

Finally, for $k\in(2\pi/L)\Z^3$ (a frequency) set
\[
 J_{i,\varepsilon,a,x}(k)=a\sum_{e\in\ell_{i,\varepsilon,a,x}}\operatorname{sgn}(e)\,e_{\operatorname{dir}(e)}\,e^{-ik\cdot x_{\rm positive}(e)},\qquad
 \lambda_a(k)=4a^{-2}\sum_{r=1}^3\sin^2(ak_r/2),
\]
\[
 C^{a,\varepsilon,L}_{ih}=\frac1{\varepsilon L^3}\sum_{k\ne0}\frac{e^{-2\sigma\varepsilon^2\lambda_a(k)}}{\lambda_a(k)}\,\overline{J_{i,\varepsilon,a,x}(k)}\cdot J_{h,\varepsilon,a,x}(k),
\]
where $k$ ranges over representatives of $(2\pi/L)\Z^3$ modulo $(2\pi/a)\Z^3$ with $|ak_r|\le\pi$, and
\[
 C^{\varepsilon,L}_{ih}=\Bigl(\frac\varepsilon L\Bigr)^3\sum_{k\in(2\pi/L)\Z^3\setminus\{0\}}\frac{e^{-2\sigma|\varepsilon k|^2}}{|\varepsilon k|^2}\,\overline{\widehat J_i(\varepsilon k)}\cdot\widehat J_h(\varepsilon k).
\]
\end{definition}

The matrix $\Sigma$ is the covariance of heat-smoothed circulations of a massless transverse field on $\R^3$: before smoothing, the Fourier covariance of that field is $|p|^{-2}(I-pp^{\mathsf T}/|p|^2)$ in each of three independent colors, and the transverse projection drops out against $\widehat J_i$ because $p\cdot\widehat J_i(p)=0$.

\begin{lemma}\label{ch28:lem:free-current-covariance}
In the notation of \cref{ch28:def:closed-current-target}, the following statements hold.
\begin{enumerate}
\item We have $p\cdot\widehat J_i(p)=0$ and $|\widehat J_i(p)|\le C_\ell\min\{|p|,1\}$. The integral defining $\Sigma$ converges, and $\Sigma$ is a real symmetric positive semidefinite matrix; it may be singular.
\item For $v_1,\dots,v_m\ge0$, with $V=\operatorname{diag}(v_i)$,
\[
 \E e^{-\sum_iv_i\mathsf Z_i}=\det\bigl(I+\tfrac14\Sigma^{1/2}V\Sigma^{1/2}\bigr)^{-3/2},
\]
\[
 \E\mathsf Z_i=\tfrac38\Sigma_{ii},\qquad \Cov(\mathsf Z_i,\mathsf Z_h)=\tfrac3{32}\Sigma_{ih}^2.
\]
\item The functional $\mathscr C_{a,\varepsilon,x}$ vanishes on every periodic lattice gradient. If $\varepsilon\le\varepsilon_{\rm loop}$, it also vanishes on every constant field. For the initial potential $A^{K,s}=a_{N_K}^{-1}\widehat\theta_{K-s}$ of \cref{ch01:def:heat-current}, we have $I^{K,s}=\mathcal I_{a_{N_K}}(\widehat\theta_{K-s})$.
\item Let $\varepsilon\le\varepsilon_{\rm loop}$, and let $A$ be the physical Maxwell Gaussian field on the lattice of mesh $a$, in three independent colors: the centered Gaussian field on link potentials modulo gradients and constants whose density is proportional to $\exp(-\|d\theta\|_{\ell^2}^2/(2g_3^2a))$, where $\theta=aA$ and $d$ is the dimensionless plaquette coboundary. Equivalently, its covariance operator for the physical scalar product
\[
 \langle u,v\rangle_a=a^3\sum_eu_e\cdot v_e
\]
is $g_3^2(-\Delta_a)^+P_{{\rm tr},a}$, where $P_{{\rm tr},a}$ is the projection onto lattice divergence-free fields and $(-\Delta_a)^+$ is the inverse of $-\Delta_a$ on fields with zero mean. Then $\E[(\mathscr C_{a,\varepsilon,x}A)_i^c(\mathscr C_{a,\varepsilon,x}A)_h^{c'}]=\delta_{cc'}C^{a,\varepsilon,L}_{ih}$. The longitudinal part of the covariance drops out by the exact closedness of the cycles, before any limit is taken.
\item For each fixed $\varepsilon\in(0,\varepsilon_{\rm loop}]$, $C^{a,\varepsilon,L}\to C^{\varepsilon,L}$ as $a\downarrow0$, uniformly in $x$ and the lattice offset. Further, $C^{\varepsilon,L}\to\Sigma$ as $\varepsilon\downarrow0$.
\end{enumerate}
The constants in these statements depend only on the loops, $L$, $\sigma$, $C_\ell$, and $\varepsilon_{\rm loop}$. The covariances $C^{a,\varepsilon,L}$, $C^{\varepsilon,L}$, and $\Sigma$ do not depend on $g_3$.
\end{lemma}

\begin{proof}
We verify the statements in order.

\paragraph{Step 1: the continuum current.}
Let $l_i=\int_0^1|\dot\ell_i(v)|\,dv$, and let $y_i$ be a point on the $i$-th loop. Integrating the derivative of $v\mapsto e^{-ip\cdot\ell_i(v)}$ over the closed loop, we find $p\cdot\widehat J_i(p)=0$. Since $\int_0^1\dot\ell_i=0$, we also have
\[
 \widehat J_i(p)=\int_0^1\dot\ell_i(v)\bigl[e^{-ip\cdot\ell_i(v)}-e^{-ip\cdot y_i}\bigr]\,dv,\qquad |\widehat J_i(p)|\le l_i\min\{2,|p|\operatorname{diam}\ell_i\}.
\]
The integrand defining $\Sigma$ is therefore bounded near zero and bounded by $C|p|^{-2}e^{-2\sigma|p|^2}$ for $|p|\ge1$; both bounds are integrable in three dimensions. For real numbers $u_i$, the quadratic form of $\Sigma$ is
\[
 (2\pi)^{-3}\int_{\R^3}\frac{e^{-2\sigma|p|^2}}{|p|^2}\Bigl|\sum_iu_i\widehat J_i(p)\Bigr|^2\,dp\ge0.
\]
The substitution $p\mapsto-p$, together with $\widehat J_i(-p)=\overline{\widehat J_i(p)}$, shows that the entries are real, and interchanging $i$ and $h$ shows that $\Sigma$ is symmetric.

\paragraph{Step 2: the Gaussian comparison vector.}
Let $Z^1,Z^2,Z^3$ be independent standard Gaussian vectors in $\R^m$ and set $G^c=\Sigma^{1/2}Z^c$; this constructs $G$ also when $\Sigma$ is singular. Then $\sum_iv_i\mathsf Z_i=(1/8)\sum_c(Z^c)^{\mathsf T}\Sigma^{1/2}V\Sigma^{1/2}Z^c$. Diagonalizing the positive semidefinite matrix $\Sigma^{1/2}V\Sigma^{1/2}$ by an orthogonal matrix reduces the Laplace transform to a product, over its eigenvalues $\lambda$ and the three colors, of
\[
 (2\pi)^{-1/2}\int_\R e^{-(1+\lambda/4)z^2/2}\,dz=(1+\lambda/4)^{-1/2},
\]
which gives the determinant formula. For a centered Gaussian pair $(X,Y)$ we have $\E(X^2Y^2)=\E X^2\,\E Y^2+2(\E XY)^2$; this is Isserlis' formula \cite{Isserlis1918GaussianMoments}. Applying it to the coordinates of $G$, we obtain $\E\mathsf Z_i=(3/8)\Sigma_{ii}$ and $\Cov(\mathsf Z_i,\mathsf Z_h)=(1/64)\sum_c2\Sigma_{ih}^2=(3/32)\Sigma_{ih}^2$.

\paragraph{Step 3: gradients and constants.}
For a vertex function $f$, let $d_af$ be the field whose value on the positive link from $y$ to $y+ae_r$ is $(f(y+ae_r)-f(y))/a$. The heat semigroup commutes with $d_a$, since the lattice Laplacian is a sum of translations, which commute. The oriented sum of $a(P^a_td_af)_{\operatorname{dir}(e)}(x_{\rm positive}(e))$ around the lattice cycle telescopes to zero. The heat semigroup fixes constant fields, and the sum of the oriented displacement vectors $a\operatorname{sgn}(e)e_{\operatorname{dir}(e)}$ vanishes for a cycle of zero winding; hence the current also annihilates constants. Both assertions use the convention that a reversed link is evaluated on its positive orientation, at the starting vertex of that positive link. The identity $I^{K,s}=\mathcal I_{a_{N_K}}(\widehat\theta_{K-s})$ is the substitution $A=a_{N_K}^{-1}\widehat\theta_{K-s}$ in \cref{ch01:def:heat-current}; the gauge representative is not changed.

\paragraph{Step 4: the lattice covariance.}
We take the representatives $k$ with $|ak_r|\le\pi$ and define
\[
 d_r(k)=a^{-1}(e^{iak_r}-1),\qquad\text{so that}\qquad \lambda_a(k)=\sum_r|d_r(k)|^2.
\]
The Fourier transform of the boundary of the cycle is zero, which is the identity
\begin{equation}\label{ch28:eq:cycle-Fourier}
 \sum_r\overline{d_r(k)}\,J_{i,\varepsilon,a,x,r}(k)=0
\end{equation}
at every frequency, with repeated links counted with multiplicity. Indeed, the left side equals $\sum_e\operatorname{sgn}(e)(e^{-ik\cdot y_+(e)}-e^{-ik\cdot y_-(e)})$, where $y_\pm(e)$ are the endpoints of the positive link underlying $e$, and this sum telescopes around the closed cycle. At $k=0$, zero winding implies $J_i(0)=0$. On each nonzero frequency, the algebraic identity
\[
 \sum_{r<q}|d_rA_q-d_qA_r|^2=\lambda_a|A|^2-\Bigl|\sum_r\overline{d_r}A_r\Bigr|^2
\]
identifies the inverse of the Maxwell quadratic form, restricted to transverse fields, as $\lambda_a^{-1}P_{{\rm tr},a}$. This normalization agrees with the Wilson normalization of \cref{ch05:thm:flat-precision}: writing $\theta=aA$, the quadratic exponent is
\[
 \frac{\|d\theta\|_{\ell^2}^2}{2g_3^2a}=\frac{a^3}{2g_3^2}\sum_{y}\sum_{r<q}|(d_aA)_{rq}(y)|^2,
\]
where $d$ on the left is dimensionless and $d_a$ on the right is in physical units. With $\widehat A(k)=a^3\sum_ye^{-ik\cdot y}A(y)$, the covariance of the Fourier coefficients is $g_3^2L^3\one_{k'=-k}\lambda_a(k)^{-1}P_{{\rm tr},a}(k)$. Pairing twice with the cycle, applying the two heat factors $e^{-\sigma\varepsilon^2\lambda_a(k)}$, and dividing by $\eta$, we obtain the covariance
\[
 \frac{g_3^2}{\eta L^3}\sum_{k\ne0}\frac{e^{-2\sigma\varepsilon^2\lambda_a(k)}}{\lambda_a(k)}\,\overline{J_i(k)}\cdot J_h(k),
\]
in each color separately. Here \eqref{ch28:eq:cycle-Fourier} removed the projection $P_{{\rm tr},a}$. Since $g_3^2/\eta=1/\varepsilon$, this is the formula for $C^{a,\varepsilon,L}$.

\paragraph{Step 5: the limit $a\downarrow0$.}
We lift the small cycle and the loop $x+\varepsilon\ell_i$ to a ball of diameter $C\varepsilon$ in $\R^3$. For a $C^1$ one-form $f$, replacing its integral over each oriented link by the value at the starting vertex of the positive link changes the integral by at most $a^2\|Df\|_\infty/2$ per link; summing over at most $C_\ell\varepsilon/a$ links gives an error at most $C\varepsilon a\|Df\|_\infty$. For a piecewise smooth based homotopy $H(u,v)$ between the polygon and the loop, differentiating $\int f(H)\partial_vH\,dv$ in $u$ and integrating by parts in $v$ gives
\[
 \oint_{\rm polygon}f-\oint_{x+\varepsilon\ell_i}f=\int_0^1\!\!\int_0^1df(H)(\partial_uH,\partial_vH)\,du\,dv.
\]
The endpoint terms cancel because the paths are closed and the homotopy is based; for a piecewise smooth homotopy the formula holds piece by piece, and the internal boundaries cancel. The swept area bounds this difference by $C\varepsilon a\|df\|_\infty$. Applying both estimates to $f(y)=e^{-ik\cdot y}dy_r$, and using $\oint_{x+\varepsilon\ell_i}e^{-ik\cdot y}dy=\varepsilon e^{-ik\cdot x}\widehat J_i(\varepsilon k)$, we obtain for each fixed $\varepsilon$ and $k$
\begin{equation}\label{ch28:eq:current-attachment-error}
 \bigl|J_{i,\varepsilon,a,x}(k)-\varepsilon e^{-ik\cdot x}\widehat J_i(\varepsilon k)\bigr|\le C\varepsilon a|k|,
\end{equation}
uniformly in $x$ and the lattice offset; a rounding of the common base point is included in the same estimate. Subtracting from each exponential in the definition of $J_i$ its value at one vertex of the cycle, which is allowed since $J_i(0)=0$, and using the bounds on length and diameter, we find
\begin{equation}\label{ch28:eq:lattice-current-bound}
 |J_i(k)|\le C\varepsilon\min\{1,\varepsilon|k|\},\qquad \frac4{\pi^2}|k|^2\le\lambda_a(k)\le|k|^2.
\end{equation}
The second assertion follows in each coordinate from $2|u|/\pi\le|\sin u|\le|u|$ for $|u|\le\pi/2$. For fixed $\varepsilon>0$, we extend the summand defining $C^{a,\varepsilon,L}$ by zero outside the chosen representatives. By \eqref{ch28:eq:lattice-current-bound} its absolute value is bounded by a summable Gaussian function of $k$ on the fixed reciprocal lattice $(2\pi/L)\Z^3$, uniformly in $a$, $x$, and the offset. Given a tolerance, we first truncate this Gaussian tail. On the finitely many remaining frequencies, \eqref{ch28:eq:current-attachment-error} and $\lambda_a(k)\to|k|^2$ give uniform convergence. Substituting $J_i(k)=\varepsilon e^{-ik\cdot x}\widehat J_i(\varepsilon k)$, the two translation phases cancel and the prefactor becomes $\varepsilon^2/(\varepsilon L^3|k|^2)=(\varepsilon/L)^3|\varepsilon k|^{-2}$. This proves $C^{a,\varepsilon,L}\to C^{\varepsilon,L}$.

\paragraph{Step 6: the limit $\varepsilon\downarrow0$.}
Let $\delta=2\pi\varepsilon/L$ and, for $p\ne0$, define
\[
 f_{ih}(p)=\frac{e^{-2\sigma|p|^2}}{|p|^2}\,\overline{\widehat J_i(p)}\cdot\widehat J_h(p).
\]
By Step 1, $f_{ih}$ is bounded near zero, smooth away from zero, and has a Gaussian tail. We have $C^{\varepsilon,L}_{ih}=(2\pi)^{-3}\delta^3\sum_{v\in\Z^3\setminus\{0\}}f_{ih}(\delta v)$. For $r>0$, the contribution of the points with $|\delta v|<r$ is at most $C(r+\delta)^3$, as one sees by counting the disjoint cubes of side $\delta$ centered at these points inside the ball of radius $r+\sqrt3\delta$; the corresponding integral is at most $Cr^3$. On a fixed annulus $r\le|p|\le R$, uniform continuity bounds the difference between the integral over each cube and the sampled value by the modulus of continuity at $\sqrt3\delta$, and the boundary cubes have total volume tending to zero. The tails are uniform for $0<\delta\le1$: for $R\ge2$, the absolute sum over the shell $2^qR\le|p|<2^{q+1}R$ is at most $C(2^{q+1}R+1)^3e^{-c_\sigma(2^qR)^2}$, and these bounds are summable in $q$ with sum tending to zero as $R\to\infty$. Letting $\delta\downarrow0$, then $r\downarrow0$, and then $R\to\infty$, we obtain $C^{\varepsilon,L}_{ih}\to(2\pi)^{-3}\int f_{ih}=\Sigma_{ih}$. The constants used depend only on the stated data, and $g_3$ appeared only through $g_3^2/\eta=1/\varepsilon$.
\end{proof}

\section{Linearized reconstruction and nonlinear error terms}\label{ch28:sec:linear}

This section constructs the field $\widehat{\mathcal E}_j^a$ described at the beginning of the section and proves the deterministic bounds that convert coefficient bounds into bounds for circulations. The linear comparison follows the constrained Gaussian calculations for Bałaban's averaging operation \cite[Section~A, (1.1)--(1.8), pp.~18--19, and Section~D, (1.47)--(1.49), p.~26, and (1.64)--(1.67), p.~29]{Balaban1984I}; the averaging map, the effective actions, and the gauge representatives used here are those of \cref{ch05:chapter,ch07:chapter,ch08:chapter,ch12:chapter}, and the comparison is proved below for them.

\begin{theorem}\label{ch28:thm:one-shot-and-source-sum}
Assume the setting of \cref{ch28:sec:setting} and the loop data of \cref{ch28:def:closed-current-target}. Fix a coarse index $s$ with $n_s\ge n_\Gamma$ and $K\ge s$. Then the following statements hold.
\begin{enumerate}
\item On the larger analytic domain fixed in \cref{ch20:thm:finite-ceiling-parameters}, the zero-fluctuation reconstruction maps satisfy
\[
 \widehat P_j\prec\phi(z)=\frac{\alpha_*z}{1-\beta_Jz},\qquad
 \bigl(v\mapsto\widehat P_j(v)-D\widehat P_j(0)v\bigr)\prec\frac{\alpha_*\beta_Jz^2}{1-\beta_Jz},
\]
with output rows, every volume-normalized column with a distinguished input, and a fixed spatial weight. The constant $\beta_J$ is chosen on that domain before $r_{\rm eff}$ and $r$.
\item There exist deterministic matrices $E_j^a$, $0\le j\le k$, with $E_k^a=I$, each a scalar multiple of the identity on the color factor, with rows and volume-normalized columns (with factor $a^3/a_j^3$) bounded by a constant, and with a fixed positive spatial decay rate measured in units of $a_j$, such that
\[
 a^{-1}\widehat L_k\cdots\widehat L_{j+1}v-a_j^{-1}E_j^av=d_af_j(v)
\]
for a periodic vertex function $f_j(v)$ on the fine lattice depending linearly on $v$. The difference has no constant part, because the block averaging constraint fixes the componentwise means in physical units. These bounds do not depend on $k-j$.
\item Let $T$ be a matrix from link variables on a lattice of mesh $h$ to link variables on the fine lattice, with row norm and volume-normalized column norm at most $A_0$, and with at most a fixed number of input coordinates per cell of side $h$. Then for $0\le t\le\sigma\varepsilon_{\rm loop}^2$,
\[
 \sup_y\|\operatorname{row}_y(P^a_tT)\|_{\ell^2}\le CA_0\min\{1,h^{3/2}(t+a^2)^{-3/4}\},\qquad \|P^a_tT\|_{\ell^\infty\to\ell^\infty}\le A_0.
\]
Consequently, for $a\le\varepsilon\le\varepsilon_{\rm loop}$,
\[
 \Bigl\|\mathscr C_{a,\varepsilon,x}\frac{g_3\sqrt h}{h}T\Bigr\|_{\ell^2\to\R^{3m}}\le CA_0\min\{h/\varepsilon,\sqrt{\varepsilon/h}\},
\]
\[
 \Bigl\|\mathscr C_{a,\varepsilon,x}\frac{g_3\sqrt h}{h}T\Bigr\|_{\ell^\infty\to\R^{3m}}\le CA_0\sqrt{\varepsilon/h},
\]
where $\ell^2$ and $\ell^\infty$ refer to the counting norms on the inputs.
\item For $i>j$ put $r'=i-1-j$ and $D=\beta_J/(1-\alpha_*)$. Then
\[
 \bigl(v\mapsto\widehat{\mathcal R}_i(\widehat\Pi_{i-1\leftarrow j}(v))\bigr)\prec C\alpha_*^{2r'+1}\frac{z^2}{(1-Dz)^2},
\]
for rows and for columns with the normalization $a_i^3/a_j^3$. Derivatives with a distinguished input are bounded by derivatives of the same series, with the same spatial decay rate.
\item Define the field on the fine lattice
\[
 \widehat{\mathcal E}_j^a(v)=E_j^av+\sum_{i=j+1}^k\frac{a_j}{a_i}\,E_i^a\,\widehat{\mathcal R}_i\bigl(\widehat\Pi_{i-1\leftarrow j}(v)\bigr).
\]
For $\|v\|_\infty\le r_{\rm eff}$, it is equivariant under global color rotations, vanishes at $v=0$, and satisfies
\[
 \mathcal I_a\bigl(\widehat\Pi_{k\leftarrow j}(v)\bigr)=\mathscr C_{a,\varepsilon,x}\bigl(a_j^{-1}\widehat{\mathcal E}_j^a(v)\bigr).
\]
Its rows and its columns with normalization $a^3/a_j^3$ are bounded by a power series independent of $k$, $j$, and $d_j$. In particular, on the reconstruction domain,
\[
 \|D\widehat{\mathcal E}_j^a(v)\|_{\rm row+col}\le C,\qquad \|D\widehat{\mathcal E}_j^a(v)-D\widehat{\mathcal E}_j^a(0)\|_{\rm row+col}\le C\|v\|_\infty,
\]
and every fixed higher derivative obeys the corresponding bound. The conversion to physical units is governed by the identities
\[
 \frac{a_j}{a_i}\alpha_*^{2r'+1}=B^{r'+1}\alpha_*^{2r'+1}=C_*q^{r'},\qquad \frac{a^3}{a_i^3}\cdot\frac{a_i^3}{a_j^3}=\frac{a^3}{a_j^3}.
\]
\end{enumerate}
The constants in the coefficient bounds depend only on $M$, $J$, $\Theta$, the analytic domains and their ratios, the spatial decay rates, and the number of coordinates per cell; the constants in the heat and circulation bounds may in addition depend on $L$, $\sigma$, $C_\ell$, and $\varepsilon_{\rm loop}$. None depends on $K$, $s$, $j$, $d_j$, or the coarse field in the reconstruction domain.
\end{theorem}

\begin{remark}\label{ch28:rem:circulation-only}
The identity in part (5) is an identity between circulations. It does not say that the composed nonlinear reconstruction $\widehat\Pi_{k\leftarrow j}$ coincides with a single reconstruction over all intermediate scales, and no inverse of the Maxwell operator on the coarse lattice is used.
\end{remark}

\begin{proof}
The proof has six steps. Step 1 recalls the analytic input. Step 2 proves the linear comparison of part (2), which is the source of the exact cancellation of gradients. Step 3 proves the heat and circulation bounds of part (3). Steps 4 and 5 show that coefficient bounds survive compositions of arbitrary length and prove part (4). Step 6 assembles the field $\widehat{\mathcal E}_j^a$.

\paragraph{Step 1: the analytic input.}
The coefficient bound on the larger domain and the order in which the constants are chosen are given by \cref{ch12:lem:deterministic-prolongation-reserve}. The identification of $C_*$ with the constant $C_{\rm CP}$ of that lemma and the choice of $J$ are part of \cref{ch20:thm:finite-ceiling-parameters}; in particular we use $q\le1/4$, and no constant of an all-order bound at fixed $J$ is used to choose $J$. Restricting the joint coefficient series of \cref{ch12:lem:deterministic-prolongation-reserve} to zero fluctuation variables gives the two majorants of part (1), with the stated output and distinguished-input conventions. Its domain inclusions hold on the reconstruction domain.

\paragraph{Step 2: the linear comparison.}
For $j<k$ we apply \cref{ch08:lem:aligned-zero-white} once, with $J(k-j)$ averaging steps, preceding classical recursion index zero, coarse mesh $a_j$, and relative fine spacing $u=a/a_j$. The logarithm of the representative given by that lemma is $u\overline A_u(v)$, and we define
\[
 E_j^a=D\overline A_u(0).
\]
By the first-derivative clause of that lemma, we have the row bound and the column factor $u^3=a^3/a_j^3$, with one positive spatial decay rate in units of $a_j$, uniformly in the number $J(k-j)$ of averaging steps. We use no bound on the dependence on fluctuation variables at this growing number of steps. By global color equivariance, each $3\times3$ color block of $E_j^a$ commutes with every rotation. Commuting with the rotations by $\pi$ about the coordinate axes makes the block diagonal, and commuting with the rotations that permute the axes makes its three diagonal entries equal. Hence $E_j^a$ is a scalar multiple of the identity on the color factor. We set $E_k^a=I$.

We now show that $uE_j^a$ represents the composed linearization for circulations. First let $v$ be real; all minimizations and comparisons of nonnegative quadratic forms in this paragraph are on real tangent spaces. By the quadratic part of the nested minimization identity of \cref{ch07:thm:bellman}, each linearized reconstruction minimizes the inherited nonnegative Maxwell quadratic form over the free coordinates, on which this form is positive definite. If a quadratic form $Q(x,y,z)$ has positive blocks in the constrained variables $y$ and $z$, then
\[
 \inf_z\inf_yQ(x,y,z)=\inf_{(y,z)}Q(x,y,z).
\]
Indeed, every value of the problem on the right bounds the left side from above, and for each fixed $z$ the inner minimizer realizes the infimum over $y$. Completing the squares in the positive blocks shows that both infima are attained at the classical tangents. We iterate this equality over the finitely many averaging steps. Since the indices $d_j=J(k-j)$ are compatible, the inherited forms are exactly the successive Schur complements. Thus the composed tangent $\widehat L_k\cdots\widehat L_{j+1}v$ and the tangent $uE_j^av$ minimize the same quadratic form on the fine lattice subject to the same linearized averaging constraint $v$. The gauge transformations of \cref{ch12:thm:replacement-family} depend only on the coarse field and equal the identity at the tree roots; they preserve the constraint and the gauge orbit of the minimizer. Their derivatives at zero add periodic gradients, which do not affect this conclusion.

Let $X$ and $Y$ be these two minimizers, and let $Q_0$ be the Maxwell quadratic form. Since the constraint is linear, the midpoint satisfies it. By the parallelogram identity, we have
\[
 Q_0\Bigl(\frac{X+Y}2\Bigr)=\frac12Q_0(X)+\frac12Q_0(Y)-\frac14Q_0(X-Y).
\]
Minimality and nonnegativity imply $Q_0(X-Y)=0$; in particular $d(X-Y)=0$. We determine the kernel. Let $Z=X-Y$ and fix a nonzero lattice frequency, with $b_r=e^{iak_r}-1$. Zero curl says $b_r\widehat Z_q=b_q\widehat Z_r$. Choosing an index $r$ with $b_r\ne0$, we have $\widehat Z_q=b_q(\widehat Z_r/b_r)$ for every $q$; that is, every nonzero-frequency part of $Z$ is a periodic gradient. The zero-frequency part is a constant field, and its componentwise means in physical units are its constant components.

This constant vanishes for $X-Y$. By \cref{ch05:lem:flat-average-semigroup}, the derivative of the composed block averaging map is the box and segment average plus a periodic gradient on the coarse lattice, and its version in physical units preserves each componentwise mean. Explicitly, if $m'=a_j/a$ is the total blocking factor and $K_{m'}$ the box and segment average, the box and segment formula counts each fine link $m'$ times before its factor $m'^{-3}$, so that
\[
 \sum_Y(K_{m'}Z)_r(Y)=m'^{-2}\sum_yZ_r(y),\qquad (m'a)^3\sum_Y\frac{(K_{m'}Z)_r(Y)}{m'a}=a^3\sum_y\frac{Z_r(y)}a.
\]
The coarse gradient has mean zero. Since $X-Y$ satisfies the homogeneous constraint, its mean in physical units is zero. The same argument applies to coarse fields with nonzero constant components, which are fixed by the constraint. We conclude that $a^{-1}(X-Y)=d_af_j(v)$ for a periodic vertex function, chosen with mean zero, which depends linearly on $v$ by the frequency formula above. This proves part (2), and by \cref{ch28:lem:free-current-covariance} the circulation annihilates the gradient. The maps in this identity are real linear; their complex-linear extensions give the same identity for complex $v$.

\paragraph{Step 3: heat and circulation bounds.}
Let $R(T)$ and $C(T)$ be the row norm and the volume-normalized column norm of $T$. For a vector $z$ of inputs, by the Cauchy--Schwarz inequality with the weights $|T_{eu}|$, we have
\[
 \sum_e\Bigl|\sum_uT_{eu}z_u\Bigr|^2\le R(T)\sum_{e,u}|T_{eu}||z_u|^2\le R(T)C(T)(h/a)^3\sum_u|z_u|^2,
\]
since $\sum_e|T_{eu}|\le(h/a)^3C(T)$. Thus $\|T\|_{\ell^2\to\ell^2}\le A_0(h/a)^{3/2}$. We use \cref{ch13:lem:heat-and-chaining} with the fixed horizon $T_{\rm heat}=\sigma\varepsilon_{\rm loop}^2$ and difference order zero. Its hypotheses hold on the periodic fine lattice of mesh $a=L/N_K$, with $N_K\ge4$, and all times considered lie in $[0,T_{\rm heat}]$. Since the heat kernel of that lemma is a density with respect to $a^3\sum_y$, the row of $P^a_t$ at $y$, as a vector in the counting norm, is $a^3p^a_t(y,\cdot)$, and its $\ell^2$ norm is at most $Ca^{3/2}(t+a^2)^{-3/4}$. Applying this row to $T$, we obtain
\[
 \|\operatorname{row}_y(P^a_tT)\|_{\ell^2}\le\|a^3p^a_t(y,\cdot)\|_{\ell^2}\|T\|_{\ell^2\to\ell^2}\le CA_0h^{3/2}(t+a^2)^{-3/4}.
\]
Since the heat kernel is positive with unit mass, the absolute row sums of $P^a_tT$ are at most $A_0$; this bounds both the $\ell^2$ norm of each row and the $\ell^\infty\to\ell^\infty$ norm, including at $t=0$. The finitely many directions and input types are absorbed into $C$. Since the horizon is fixed, the constants depend on its ratio to $L^2$, and the constant mode of the heat semigroup is included.

For $\varepsilon\le\varepsilon_{\rm loop}$ the time $t=\sigma\varepsilon^2$ lies in $[0,T_{\rm heat}]$, and $a\le\varepsilon$ implies $(t+a^2)^{-3/4}\le C_\sigma\varepsilon^{-3/2}$. The circulation sums the rows over at most $C_\ell\varepsilon/a$ links with the weight $a/\sqrt\eta$, so the prefactor multiplying a single row is
\[
 \frac{\varepsilon}{\sqrt\eta}\cdot\frac{g_3\sqrt h}{h}=\sqrt{\varepsilon/h}.
\]
Multiplying it by $\min\{1,C(h/\varepsilon)^{3/2}\}$ proves the $\ell^2$ circulation bound, and multiplying it by the absolute row bound proves the $\ell^\infty$ bound. Summing over the fixed number of loop and color components gives a fixed factor.

\paragraph{Step 4: compositions of coefficient bounds.}
In the composition of two tensors, fixing an output and summing over all inputs uses the row bound of the outer tensor and a row bound of the inner tensor at every input slot of the outer tensor. If instead we fix one input of the inner tensor, we follow the chain of factors through which this input enters. Along this chain we use the column bound of the inner tensor and the column bound of the outer tensor with the corresponding distinguished input; all other factors use rows. For example, let $B$ be a bilinear tensor from mesh $a_{i-1}$ to mesh $a_i$ and $G$ a linear tensor from mesh $a_j$ to mesh $a_{i-1}$, and consider $(B(Gv,Gv))_e=\sum_{y,y',u,u'}B_{e;yy'}G_{yu}G_{y'u'}v_uv_{u'}$. Fixing $u$ in the first slot, we have
\[
 \sum_{e,u'}\Bigl|\sum_{y,y'}B_{e;yy'}G_{yu}G_{y'u'}\Bigr|\le\sum_y|G_{yu}|\sum_{e,y'}|B_{e;yy'}|\sum_{u'}|G_{y'u'}|\le\frac{a_j^3}{a_{i-1}^3}C(G)\cdot\frac{a_{i-1}^3}{a_i^3}C_1(B)\cdot R(G),
\]
where $C_1(B)$ is the column norm of $B$ with its first input distinguished. After multiplication by the volume factor $a_i^3/a_j^3$, the volume factors cancel:
\[
 \frac{a_i^3}{a_{i-1}^3}\cdot\frac{a_{i-1}^3}{a_j^3}=\frac{a_i^3}{a_j^3}.
\]
In general there is exactly one chain of factors carrying a fixed input slot. Its column bound uses the same homogeneous majorant coefficient as the row bound; summing over the possible positions of a differentiated input introduces exactly the degree factor represented by differentiating the scalar power series, once. The Taylor coefficients $D^n/n!$ distribute the input indices among the input slots of the outer tensor with exactly the multiplicities of scalar substitution: ordering the slots first and then dividing by their factorials counts each partition once. We conclude that composition of the scalar majorants majorizes these tensor contractions, also with a distinguished input, and that no constant is lost at successive levels.

The spatial weights are treated in the same contraction. We take the union of the connecting networks of the participating coefficients, joined at the contracted indices. It is a connected network joining all the external indices, so its length is at least their minimal network length. Every later input mesh is at most $a_j$, so the weight of each part of the network at its own scale dominates its weight in units of $a_j$. Multiplying the weights bounds the weight of the union with the initially fixed decay rate. This holds for compositions of arbitrary length, without a reduction of the decay rate at each step.

\paragraph{Step 5: iterated majorants and the remainder bound.}
Let $S_r=\sum_{v=0}^{r-1}\alpha_*^v$, with $S_0=0$. By induction, using the formula for $\phi$, we have the identity
\begin{equation}\label{ch28:eq:iterated-positive-series}
 \phi^{\circ r}(z)=\frac{\alpha_*^rz}{1-\beta_JS_rz}.
\end{equation}
For the inductive step, we substitute the right side into $\alpha_*y/(1-\beta_Jy)$ and use $S_{r+1}=S_r+\alpha_*^r$. By Step 4, $\widehat\Pi_{i-1\leftarrow j}\prec\phi^{\circ r'}$ with $r'=i-1-j$, and the remainder satisfies, coefficientwise,
\begin{align}
 \widehat{\mathcal R}_i\circ\widehat\Pi_{i-1\leftarrow j}\prec\frac{\alpha_*\beta_J(\phi^{\circ r'}(z))^2}{1-\beta_J\phi^{\circ r'}(z)}
 &=\frac{\beta_J\alpha_*^{2r'+1}z^2}{(1-\beta_JS_{r'}z)(1-\beta_JS_{r'+1}z)}\notag\\
 &\preceq\frac{\beta_J\alpha_*^{2r'+1}z^2}{(1-Dz)^2},\qquad D=\frac{\beta_J}{1-\alpha_*}.\label{ch28:eq:two-leg-source}
\end{align}
Here $\preceq$ denotes coefficientwise inequality of power series. In the equality we used $1-\beta_J\phi^{\circ r'}(z)=(1-\beta_JS_{r'+1}z)/(1-\beta_JS_{r'}z)$, and the coefficientwise inequality holds because $\beta_JS_r\le D$ for every $r$. This proves the row, column, and distinguished-derivative assertions of part (4), with $C=\beta_J$, enlarged once for the fixed convention on components. The bound $Dr_{\rm eff}<1/8$ makes all these substitutions convergent on the reconstruction domain. The two inputs that every monomial of the remainder contains each contribute a factor $\alpha_*^{r'}$; this is the origin of the exponent $2r'+1$.

\paragraph{Step 6: the field $\widehat{\mathcal E}_j^a$.}
For a finite composition we have the identity
\begin{equation}\label{ch28:eq:finite-source-telescope}
 \widehat\Pi_{k\leftarrow j}(v)=\widehat L_k\cdots\widehat L_{j+1}v+\sum_{i=j+1}^k\widehat L_k\cdots\widehat L_{i+1}\,\widehat{\mathcal R}_i\bigl(\widehat\Pi_{i-1\leftarrow j}(v)\bigr),
\end{equation}
which follows by induction on $k-j$: to pass from $k-1$ to $k$, apply $\widehat L_k$ to the identity at $k-1$ and add $\widehat{\mathcal R}_k(\widehat\Pi_{k-1\leftarrow j}(v))$. We apply the linear functional $\mathcal I_a$ to \eqref{ch28:eq:finite-source-telescope} and use the linear comparison of Step 2 on each summand, with the remainder $\widehat{\mathcal R}_i(\widehat\Pi_{i-1\leftarrow j}(v))$ as input at scale $i$. Since the circulation annihilates the gradients, we obtain
\[
 \mathcal I_a\bigl(\widehat\Pi_{k\leftarrow j}(v)\bigr)=\mathscr C_{a,\varepsilon,x}\Bigl(a_j^{-1}E_j^av+\sum_{i=j+1}^ka_i^{-1}E_i^a\,\widehat{\mathcal R}_i\bigl(\widehat\Pi_{i-1\leftarrow j}(v)\bigr)\Bigr),
\]
which is the identity of part (5). Each remainder is equivariant and vanishes at zero, and each $E_i^a$ is a scalar multiple of the identity on the color factor; hence $\widehat{\mathcal E}_j^a$ has both properties.

Let $C_E$ be a common bound for the rows and volume-normalized columns of all $E_i^a$. Composing $E_i^a$ with a remainder multiplies its column normalization $a_i^3/a_j^3$ by $a^3/a_i^3$, which gives $a^3/a_j^3$. The factor $a_j/a_i$ in the definition of $\widehat{\mathcal E}_j^a$ combines with \eqref{ch28:eq:two-leg-source} to give
\[
 \frac{a_j}{a_i}\alpha_*^{2r'+1}=B^{r'+1}\alpha_*^{2r'+1}=C_*q^{r'}.
\]
Summing over $i$, a common majorant for $\widehat{\mathcal E}_j^a$ is
\begin{equation}\label{ch28:eq:extension-majorant}
 \Psi(z)=C_Ez+\frac{C_E\beta_JC_*}{1-q}\frac{z^2}{(1-Dz)^2}.
\end{equation}
By the fixed-input calculation of Step 4, the homogeneous column norms are bounded by the coefficients of $\Psi$; the differentiated tensors, with an input marked only once, are bounded by its derivatives. It converges on a disk of radius larger than $r_{\rm eff}$. Its first derivative bounds $D\widehat{\mathcal E}_j^a$; its second derivative, integrated along the segment from $0$ to $v$, gives $\|D\widehat{\mathcal E}_j^a(v)-D\widehat{\mathcal E}_j^a(0)\|_{\rm row+col}\le C\|v\|_\infty$; and each fixed further derivative is bounded by the corresponding derivative of $\Psi$, since $Dr_{\rm eff}<1/8$. All constants are functions of the coefficient data listed in the theorem; only Step 3 introduced the loops, the heat horizon, and the torus. This completes the proof.
\end{proof}

\section{Conditional current coefficients and means}\label{ch28:sec:means}

We now bring in the conditioned Wilson measure. The next theorem collects the properties of the conditional fluctuation kernels that we need, bounds the coefficient matrices $\Gamma_j$ and their dependence on the coarse field, and bounds the conditional mean and the conditional variance of the circulation Taylor remainders $\mathsf R_j^{\rm cur}$. The conditional kernels satisfy a uniform convexity bound on a product of balls. The resulting dimension-free Poincaré, logarithmic Sobolev, and covariance estimates are in the tradition of Brascamp and Lieb \cite{BrascampLieb1976}, Bakry and Émery \cite{BakryEmery1985}, and Helffer and Sjöstrand \cite{HelfferSjostrand1994}; their versions on products of balls are proved in \cref{ch02:chapter,ch10:chapter}.

\begin{theorem}\label{ch28:thm:predictable-rows-and-means}
Assume the setting of \cref{ch28:sec:setting} and the loop data of \cref{ch28:def:closed-current-target}, with one family of reconstruction maps on the whole sequence of lattices. There exists $s_0<\infty$ such that for every integer $s\ge s_0$, every $K\ge s$, every $1\le j\le K-s$, and every $\varepsilon$ with $a=a_{K-s}\le\varepsilon\le\varepsilon_0(s)$, the following statements hold. One may take $\varepsilon_0(s)\le\min\{cH_s,\varepsilon_{\rm loop},c/g_3^2\}$ for a fixed small $c>0$.
\begin{enumerate}
\item Under $\nu_{K,s}$, the conditional law of $w_j$ given $\mathcal F_{j-1}$ is $k_j(\widehat\theta_{j-1},dw)$, where
\[
 \begin{gathered}
  k_j(\theta,dw)=\frac{\one_{\Omega_j}(w)e^{-V_j(\theta,w)}\,dw}{\int_{\Omega_j}e^{-V_j(\theta,w)}\,dw},\\
  \Omega_j=\prod_{\ell=1}^{m_j}\overline B_{\R^3}(0,p_{j,\ell}),\qquad
  p_{j,\ell}=p_j=A_{\rm w}\log(1/t_j).
 \end{gathered}
\]
The potential $V_j$ contains the part of the classical action beyond its quadratic approximation, the input effective interaction, the Haar disintegration density, and the determinants of the triangular change of variables. The restrictions at coarser scales do not change this kernel once $\theta$ is fixed. On all of $\Omega_j$,
\[
 \|D_w^2V_j-I\|_{\rm row+col}\le\vartheta_j=C\bigl[t_jp_j+t_j^2(1+\mathsf E_{\rm q})\bigr],\qquad D_w^2V_j\ge\tfrac12I,
\]
\[
 \Var_{k_j}f\le2\E_{k_j}|\nabla f|^2,\qquad \Ent_{k_j}(f^2)\le4\E_{k_j}|\nabla f|^2.
\]
The number of three-dimensional blocks satisfies $m_j\le C_J(L/a_j)^3\le C_{J,L,\gamma}t_j^{-6}$, and the conditional means satisfy $\sup_\ell|\E_\theta w_{j,\ell}|\le Ct_j\|\theta\|_\infty$; in particular they vanish at $\theta=0$. Here $\E_\theta$ denotes expectation under $k_j(\theta,\cdot)$, for a coarse field with $e^\theta\in B_r$ as in \cref{ch28:sec:setting}. The threshold $s_0$ can be chosen so that, in addition, $p_j\ge1$, $6m_je^{-p_j^2/192}\le1/2$, and $|\E_\theta w_{j,\ell}^c|\le p_j/(16\sqrt3)$ at all these levels, for every color component $c$ and every coarse field with $e^\theta\in B_r$.
\item For every $\theta$ in the reconstruction domain, with $b=\|\theta\|_\infty$,
\[
 \|\Gamma_j(\theta)\|_{\ell^2\to\R^{3m}}\le C\omega_j,\qquad \|\Gamma_j(\theta)\|_{\ell^\infty\to\R^{3m}}\le C\sqrt{\varepsilon/a_j},
\]
\[
 \|\Gamma_j(\theta)-\Gamma_j(0)\|_{\ell^2\to\R^{3m}}\le Cb\,\omega_j,\qquad \|\Gamma_j(\theta)\Gamma_j(\theta)^{\mathsf T}-\Gamma_j(0)\Gamma_j(0)^{\mathsf T}\|\le Cb\,\omega_j^2,
\]
where $\ell^2$ and $\ell^\infty$ refer to the counting norms on the fluctuation variables.
\item Let $t=t_j$, and recall that the couplings $g_{j,\ell}\le t_j$ of the intermediate scales have fixed ratios to $t_j$. Let $F_e(\theta,q)$ be an analytic function of the coarse field $\theta$ and the coupling-scaled fluctuation inputs $q$ on the common larger coarse/free domain, with values in $\R^3$, equivariant under global color rotations, such that $F(0,0)=0$, such that its absolute coefficient row sum at the fixed output $e$ is at most a given constant $C_F<\infty$, and such that, after the substitution $q_\ell=g_{j,\ell}w_\ell$, every term of degree $l$ in $w$ carries a factor $t^l$, also after one derivative in $\theta$. The constants in this part may depend on $C_F$ and on the radius of the larger domain, but not on the output resolution. For $D_e(\theta,w)=F_e(\theta,g_{j,\cdot}w)-F_e(\theta,0)$ and every coarse field $\theta$ with $e^\theta\in B_r$, we have
\[
 |\E_\theta D_e|\le Ct^2\|\theta\|_\infty,\qquad \E_0D_e=0.
\]
For $\theta_u=u\theta$, $0\le u\le1$, and the potential $V_{\theta_u}=V_j(\theta_u,\cdot)$,
\[
 \frac d{du}\E_{\theta_u}D_e(\theta_u,w)=\E_{\theta_u}\partial_uD_e-\Cov_{\theta_u}(D_e,\partial_uV_{\theta_u}),
\]
and the local estimates
\[
 \sup_l\|\partial_{w_l}\partial_uV_{\theta_u}\|_{L^2(k_j(\theta_u,\cdot))}\le Ct\|\theta\|_\infty,\qquad \sum_l\|\partial_{w_l}D_e\|_{L^2(k_j(\theta_u,\cdot))}\le Ct
\]
hold. The derivative of the normalization, the input effective interaction, the Haar disintegration density, and all determinants are included in these statements. At $\theta=0$ the covariance of the fluctuation variables has the form $\E_0[w_l^aw_h^b]=S_{lh}\delta_{ab}$, with all spatial correlations $S_{lh}$ retained, and its contraction with any equivariant bilinear coefficient with values in $\R^3$ is zero. This is a consequence of global color equivariance, not of parity.
\item With $b_{j-1}=\|\widehat\theta_{j-1}\|_\infty$,
\[
 \bigl|\Gamma_j(\widehat\theta_{j-1})\bar w_j+\E[\mathsf R_j^{\rm cur}\mid\mathcal F_{j-1}]\bigr|\le Ct_jb_{j-1}\sqrt{\varepsilon/a_j},
\]
\[
 \E\bigl[|\mathsf R_j^{\rm cur}-\E(\mathsf R_j^{\rm cur}\mid\mathcal F_{j-1})|^2\bigm|\mathcal F_{j-1}\bigr]\le Ct_j^2p_j^2\omega_j^2.
\]
The same mean bound holds separately for $|\Gamma_j(\widehat\theta_{j-1})\bar w_j|$ and for $|\E[\mathsf R_j^{\rm cur}\mid\mathcal F_{j-1}]|$, and both vanish when $\widehat\theta_{j-1}=0$.
\end{enumerate}
All constants in parts (1)--(4) are independent of $s\ge s_0$, $K$, $j$, $d_j$, the output resolution, the point $x$, and the lattice offset. They may depend on $L$, $\gamma$, $M$, $J$, $\Theta$, the loops, $\sigma$, the analytic domains, and, in part (3), on $C_F$ and the larger domain.
\end{theorem}

\begin{proof}
We first identify the conditional kernels and choose $s_0$. We then bound the coefficients at a general coarse field (Step 2), prove the moment and coupling bounds needed for general outputs (Steps 3--5), prove part (3) (Step 6), and apply it to the circulation (Step 7).

\paragraph{Step 1: the kernels and the threshold.}
By \cref{ch12:thm:replacement-family}, the reconstruction maps preserve the conditional law and its product of balls at every index $d_j$. We apply \cref{ch10:thm:complete-white-law} to this law; its bound on the input effective interaction is $\mathsf E_{\rm q}$, and its largest coupling is $t_j$. For the selected law all cutoff radii within one RG step equal $p_j=A_{\rm w}\log(1/t_j)$, as in \cref{ch01:def:selected-law}. Thus the common-radius hypotheses of the conditional estimates hold, and choosing the coarse side large bounds the denominator in the rational estimate away from zero. This gives the bound $\vartheta_j$, and the convexity, Poincaré, and entropy statements on the closed product. Every factor coming from coarser restrictions is a function of the coarse field and cancels in the normalized kernel, as stated in the same theorem. Neither this cancellation nor the choice of gauge representatives removes from $V_j$ a term that depends on $w$.

The count of free coordinates in \cref{ch09:thm:sequential-density}, summed over the $J$ intermediate scales, bounds the number of three-dimensional blocks by $C_J(L/a_j)^3$. Since $t_j=\lambda_Bg_3\sqrt{a_j}$, we have $(L/a_j)^3=L^3(\lambda_Bg_3)^6t_j^{-6}$. The mean bound of \cref{ch10:thm:actual-means-and-scores}, applied to this product with its common radius $p_j$, implies that $\sup_\ell|\E_\theta w_{j,\ell}|\le Ct_jb$; in particular the means vanish at $\theta=0$.

At coarse index $s$ the largest coupling is
\begin{equation}\label{ch28:eq:largest-integrated-coupling}
 t_1(s)=g_3\sqrt{H_s/M},\qquad t_j(s)=t_1(s)B^{-(j-1)/2},
\end{equation}
and $t_1(s)\to0$ as $s\to\infty$. All the domain, analytic, curvature, and moment conditions required here are finitely many fixed inequalities in $t$ and in its cutoff radius $p(t)=A_{\rm w}\log(1/t)$. We also require $n_s\ge n_\Gamma$ for every $s\ge s_0$. We increase $s_0$ until all these inequalities, including $Ct_1(s_0)r\le1$ for the constant in the mean bound, hold for every $0<t\le t_1(s_0)$. This is possible also for the condition $6m_je^{-p_j^2/192}\le1/2$, which involves the number of blocks: with $u=\log(1/t)$ its left side is at most
\[
 C_{J,L,\gamma}\exp\bigl(6u-A_{\rm w}^2u^2/192\bigr)\longrightarrow0\qquad(u\to\infty).
\]
The same reasoning bounds the quantity $(1+3m_j)(6m_j)^{1/2}e^{-p_j^2/384}$, which appears in the cutoff estimates of \cref{ch29:lem:current-telescope-and-cutoff}. As a function of $h=a_j$, we have
\begin{equation}\label{ch28:eq:cutoff-envelope}
 (1+3m_j)(6m_j)^{1/2}e^{-p_j^2/384}\le C\bigl(1+(L/h)^3\bigr)(L/h)^{3/2}e^{-c\log^2(1/(c'g_3\sqrt h))},
\end{equation}
and for every fixed $v>0$ the right side is $O(h^v)$ as $h\downarrow0$, since after taking logarithms the negative quadratic term dominates every fixed linear term. The bound on the mean in part (1) follows from $Ct_jr\le p_j/(16\sqrt3)$ after another increase of $s_0$, since $\|\theta\|_\infty<r$ when $e^\theta\in B_r$. These inequalities persist at every later $s$ and every level $j$. Finally, we choose $\varepsilon_0(s)$ as in the statement, with $c$ small enough that $\eta<1$ and the small lattice cycles have zero winding. None of these choices changes the reconstruction maps, their thresholds, or the small-field event at any side.

\paragraph{Step 2: coefficients at a general coarse field.}
We suppress $a$, $\varepsilon$, and $x$ from $\mathscr C=\mathscr C_{a,\varepsilon,x}$, and define the map to the fine lattice
\begin{equation}\label{ch28:eq:joint-fine-output}
 Z_j(\theta,w)=\widehat{\mathcal E}_j^a\bigl(\widehat\Phi_j(\theta,g_{j,\cdot}w)\bigr).
\end{equation}
By the identity of \cref{ch28:thm:one-shot-and-source-sum}(5), we have $G_j=\mathscr C(a_j^{-1}Z_j)$. We compose the joint coefficient series of \cref{ch12:thm:replacement-family} with the majorant \eqref{ch28:eq:extension-majorant}. The column bound for compositions, proved in Step 4 of the proof of \cref{ch28:thm:one-shot-and-source-sum}, applies with one fluctuation input distinguished, and we obtain
\begin{equation}\label{ch28:eq:normalized-white-matrix}
 D_wZ_j(\theta,0)=g_jT_j(\theta),\qquad \|T_j(\theta)\|_{\rm row+col}\le C,\qquad \|T_j(\theta)-T_j(0)\|_{\rm row+col}\le Cb.
\end{equation}
Here the fluctuation variables are referred to the mesh $a_j$. Their meshes differ from $a_j$ by the fixed factors $1,M,\dots,M^{J-1}$, and their couplings differ from $g_j$ by the corresponding fixed square-root factors, so converting their columns and densities to the mesh $a_j$ introduces only constants depending on $J$. A derivative in $\theta$ introduces a factor depending only on the fixed gap between the larger and the smaller domain, and integrating it from $0$ to $\theta$ proves the last bound; no depth-dependent derivative bound or new domain is used. Since $\Gamma_j(\theta)=\mathscr C\bigl((g_3\sqrt{a_j}/a_j)T_j(\theta)\bigr)$, \cref{ch28:thm:one-shot-and-source-sum}(3), applied to $T_j(\theta)$ and to $T_j(\theta)-T_j(0)$ with $h=a_j$, proves the three bounds on $\Gamma_j$ in part (2). For the Gram matrices we use, with $A=\Gamma_j(\theta)$ and $A_0=\Gamma_j(0)$,
\[
 \|AA^{\mathsf T}-A_0A_0^{\mathsf T}\|\le\|A-A_0\|\,(\|A\|+\|A_0\|),
\]
which gives the bound $Cb\,\omega_j^2$.

\paragraph{Step 3: local moments.}
We fix one of these products of balls, set $\theta_u=u\theta$, and write $\E_u$ for expectation under $k_j(\theta_u,\cdot)$. By the mean bound and the inequalities of Step 1, we have $\sup_l|\E_uw_l|\le1$. For a scalar coordinate let $\xi=w_l^c-\E_uw_l^c$. Applying the Poincaré inequality first to $\xi$ and then to $\xi^2$, we obtain
\[
 \E_u\xi^2\le2,\qquad \E_u\xi^4-(\E_u\xi^2)^2\le2\E_u|\nabla\xi^2|^2=8\E_u\xi^2\le16.
\]
Hence all fourth moments of scalar coordinates are bounded by a fixed constant, and the inequality $(x_1^2+x_2^2+x_3^2)^2\le3\sum_cx_c^4$ gives the same for each three-dimensional block. These bounds are uniform in $u$, the dimension of the product, and the output mesh.

\paragraph{Step 4: coupling powers in the potential.}
We read off the powers of the coupling in the potential from \cref{ch09:thm:sequential-density}. The first derivative of each classical action with respect to the free coordinates vanishes at its conditional constrained minimizer. Its quadratic term becomes exactly $|w_i|^2/2$, because the normalization uses $K_i^{-1/2}$, the inverse square root of the constrained Hessian. Although the minimizer and the square root depend on the fluctuation variables of the coarser intermediate scales, this quadratic expression does not. After subtracting $|w|^2/2$, the classical part has total degree at least three in $w$. The coupling-scaled fluctuation inputs are $q_i=g_iw_i=t\lambda_iw_i$, with fixed $\lambda_i$, and the free logarithmic coordinates are $z_i=z_i^*+K_i^{-1/2}q_i$, where $z_i^*$ and $K_i$ depend on the coarser fields. We expand the analytic reconstruction in the inputs $q_i$, keeping the conditional constrained minimizers and the Hessian factors inside it. Each term of total degree $r$ then contributes $t^r$ after the substitution, and the classical divisor $g_i^2$ removes two powers of $t$. The differences of the Haar disintegration density and of the determinants have positive degree and no inverse power of the coupling. Writing $H_r$ for the part of degree $r$ in $w$ of the interaction generated at the current integration step, there are tensors $A_r$ and $B_r$ (unrelated to the small-link domain $B_r$) such that
\begin{equation}\label{ch28:eq:score-degree-decomposition}
 H_r(\theta,w;t)=t^{r-2}A_r(\theta)[w^r]+t^rB_r(\theta)[w^r],\qquad A_1=A_2=0.
\end{equation}
The differences of the Haar density and of the determinants belong to the terms $B_r$, and their dependence on the fluctuation variables of the coarser intermediate scales is kept in this decomposition.

\paragraph{Step 5: the mixed derivative of the potential.}
Fix a level $j$ and condition on $\mathcal F_{j-1}$. We apply the local clause of \cref{ch10:thm:actual-means-and-scores} with
\[
 t=t_j,\qquad \theta=\widehat\theta_{j-1},\qquad E_*=\mathsf E_{\rm q},\qquad \theta_u=u\theta\quad(0\le u\le1),
\]
and check its hypotheses. The coarse field satisfies $e^\theta\in B_r$ on the support of $\nu_{K,s}$, as noted in \cref{ch28:sec:setting}; its radial segment remains in $B_r$ and in the larger analytic domain. The ratios $g_{j,\ell}/t_j$ are the fixed ratios of that theorem. The product is exactly $\Omega_j$, with its radii $p_{j,\ell}$, which depend on the level and the coupling but not on $u$. The conditions on the product, including the smallness of $t_j(p_j+C_J)^3$, were imposed in the choice of $s_0$, and the input effective interaction has norm at most $\mathsf E_{\rm q}$ at every index $d_j$. By \cref{ch12:thm:replacement-family}, the change of gauge representative preserves the fluctuation variables, the product of balls, the part of the classical action beyond its quadratic approximation, the Haar disintegration density, the determinants, the normalization constant, and the normalized conditional kernel; hence the theorem applies to this kernel. A difference between two choices of the potential that depends only on the coarse field has zero mixed derivative. We conclude that
\begin{equation}\label{ch28:eq:rooted-score-Ltwo}
 \sup_l\|\partial_{w_l}\partial_uV_j(\theta_u,\cdot)\|_{L^2(k_j(\theta_u,\cdot))}\le Ct_j\|\theta\|_\infty,
\end{equation}
with a constant independent of the side, $j$, $K$, $d_j$, and $u$. This is a bound at each fluctuation index, with a summable spatial profile; no global norm of the extensive derivative $\partial_uV$ is used. The Gaussian part, the dependence of the determinants on the coarser fluctuation variables, and the derivatives of the input effective interaction through the chain rule are included.

For the mean bounds below the following weaker estimate suffices. Summing the pointwise clause for the mixed derivative in \cref{ch10:thm:actual-means-and-scores} against $\theta$, we obtain
\begin{equation}\label{ch28:eq:available-score-bound}
 \sup_l\|\partial_{w_l}\partial_uV_{\theta_u}\|_{L^2}\le\sup_l\|\partial_{w_l}\partial_uV_{\theta_u}\|_\infty\le Ct(p^+)^2b,\qquad p^+=p+C_J;
\end{equation}
the exponential decay in the coarse index is summable since the number of coordinates per cell is bounded. We increase $s_0$ once more so that $t(p^+)^2\le1$ at every level. Both estimates concern the same potential.

\paragraph{Step 6: general equivariant outputs.}
Fix $C_F$ and the larger domain, and let $F$ range over the class described in part (3). Its stated absolute coefficient row bound on that domain, together with the fixed radius margin to the smaller domain, bounds the differentiated absolute coefficient row sum in $\theta$ there: the degree factors from differentiation are absorbed by the fixed radius ratio. All constants in this step may depend on $C_F$, the radius, and the fixed ratios of radii, but not on the number of output sites or on the resolution. The part of degree $r$ in $w$ of $D_e=F_e(\theta,t\lambda w)-F_e(\theta,0)$ has row coefficients bounded by $C_1C_2^rt^r$, also after a derivative in $\theta$. We split $D_e=D_e^{(1)}+D_e^{(\ge2)}$ into its part of degree one and the sum of all higher degrees. By the mean bound and the absolute output row, we have
\[
 |\E_\theta D_e^{(1)}|\le Ct\sup_l|\E_\theta w_l|\le Ct^2b.
\]
For the terms of degree $r\ge2$ in $\partial_uD_e^{(\ge2)}$, we bound two of the fluctuation factors in $L^4$ and the others by $p^+$. For a derivative in one fluctuation variable instead, one factor is bounded in $L^2$ and the remaining $r-2$ by $p^+$. Summing the absolute coefficient series, we obtain
\begin{equation}\label{ch28:eq:output-mean-derivative}
 |\E_u\partial_uD_e^{(\ge2)}|\le Cbt^2,\qquad \sum_l\|\partial_{w_l}D_e^{(\ge2)}\|_{L^2}\le Ct^2;
\end{equation}
for example, the second sum is at most $C\sum_{r\ge2}rC_2^rt^r(p^+)^{r-2}\le Ct^2$. The derivative of the part of degree one has output row at most $Ct$; hence $\sum_l\|\partial_{w_l}D_e\|_{L^2}\le Ct$ for the whole increment. All sums are at the single fixed output $e$, so the number of outputs does not appear.

The local covariance inequality of \cref{ch10:thm:complete-white-law} has kernel $Ce^{-b'\dist(l,h)}$. Its rows sum to a fixed constant, since the number of fluctuation coordinates per cell is bounded and $\sum_{q\ge0}(q+1)^3e^{-b'q}<\infty$. Combining it with \eqref{ch28:eq:available-score-bound} and \eqref{ch28:eq:output-mean-derivative}, we find
\[
 |\Cov_u(D_e^{(\ge2)},\partial_uV_{\theta_u})|\le C\sum_{l,h}e^{-b'\dist(l,h)}\|\partial_{w_l}D_e^{(\ge2)}\|_{L^2}\|\partial_{w_h}\partial_uV_{\theta_u}\|_{L^2}\le Ct^3(p^+)^2b\le Ct^2b.
\]
For each finite product, differentiation under the integral is justified: the domain is compact and fixed, and the functions and their derivatives in the coarse field are continuous on an open neighborhood. Differentiating the numerator and the denominator separately gives exactly
\[
 \frac d{du}\E_uD_e=\E_u\partial_uD_e-\Cov_u(D_e,\partial_uV_{\theta_u}).
\]
Thus the derivative of the normalization is present, with the minus sign in the statement, and all Haar, determinant, and effective-interaction terms are those of the same $V_j$.

The same identity holds with $D_e^{(\ge2)}$ in place of $D_e$. At $\theta=0$ the conditional law is invariant under simultaneous color rotation of all blocks. Both $D_e(0,w)$ and $D_e^{(\ge2)}(0,w)$ transform as vectors in the adjoint representation, since taking a homogeneous part of fixed degree commutes with color rotations. Each of their expectations is fixed by every rotation, and a vector in $\R^3$ fixed by the rotations by $\pi$ about two perpendicular axes is zero. Hence both expectations vanish at $\theta=0$. Integrating the identity for $D_e^{(\ge2)}$ from $u=0$ to $u=1$ and using the two bounds above, we obtain $|\E_\theta D_e^{(\ge2)}|\le Ct^2b$. Adding the bound for the part of degree one, we find $|\E_\theta D_e|\le Ct^2b$ for the whole increment. This argument does not use \eqref{ch28:eq:rooted-score-Ltwo}.

The same reasoning proves the cancellation at $\theta=0$ without discarding spatial correlations. Let $S_{la,hb}=\E_0[w_l^aw_h^b]$. Invariance makes each $3\times3$ color matrix $(S_{la,hb})_{a,b}$ commute with every rotation, so $S_{la,hb}=S_{lh}\delta_{ab}$ by the argument used for $E_j^a$ in Step 2 of the proof of \cref{ch28:thm:one-shot-and-source-sum}. If $B_e$ is an equivariant bilinear coefficient with values in $\R^3$, then $\sum_{l,h,a}S_{lh}B_e(e_{la},e_{ha})$ is fixed by every color rotation and hence zero. Every homogeneous equivariant term with values in $\R^3$ has zero expectation for the same reason. This proves the cancellation for the whole series, which converges absolutely on the product.

\paragraph{Step 7: the remainder of the circulation.}
We write $\E_{j-1}=\E[\,\cdot\mid\mathcal F_{j-1}]$. The map $Z_j$ in \eqref{ch28:eq:joint-fine-output} belongs to one fixed class of outputs as in part (3). Indeed, we choose its larger coarse/free domain inside the domain of \cref{ch12:thm:replacement-family}, with image in the reconstruction domain on which $\widehat{\mathcal E}_j^a$ is defined, and we compose the joint coefficient series with \eqref{ch28:eq:extension-majorant}. The composition bound fixes one constant $C_F$ and one larger radius for all $j$, $k$, and fine output sites; a distinguished coarse input costs one fixed restriction of the domain. Equivariance and the value zero at $(0,0)$ are preserved. The substitution $q_{j,\ell}=g_{j,\ell}w_\ell$ gives one factor $t_j$ for each fluctuation factor, also after a derivative in the coarse field. Thus neither $C_F$ nor the radius depends on the remaining number of steps or on the output resolution. By part (3), the increment $Z_j(\theta,w)-Z_j(\theta,0)$ has conditional mean at most $Ct_j^2b$ at each output site. Since $G_j(\theta,w)-G_j(\theta,0)=\mathscr C(a_j^{-1}(Z_j(\theta,w)-Z_j(\theta,0)))$, and since heat smoothing does not increase supremum norms while the cycle has length at most $C_\ell\varepsilon$, we obtain
\[
 |\Gamma_j\bar w_j+\E_{j-1}\mathsf R_j^{\rm cur}|\le C\frac{\varepsilon}{\sqrt\eta}\cdot\frac{t_j^2}{a_j}\,b=C\lambda_Bt_jb\sqrt{\varepsilon/a_j},
\]
and we absorb $\lambda_B$ into $C$. By the mean bound of part (1) and the $\ell^\infty$ bound of part (2), we have $|\Gamma_j\bar w_j|\le Ct_jb\sqrt{\varepsilon/a_j}$ separately, and subtracting it from the preceding bound gives the bound for $|\E_{j-1}\mathsf R_j^{\rm cur}|$. Both vanish at zero coarse field, by the color argument of Step 6 and the vanishing of the conditional mean of $w_j$.

Finally, every term of $D_wZ_j(\theta,w)-D_wZ_j(\theta,0)$ has one differentiated fluctuation factor and at least one further fluctuation factor. In the joint coefficient series their sizes are $t_j$ and at most $t_jp_j^+$, respectively. Summing all remaining factors on the fixed larger domain, and using the column bound with a fluctuation input distinguished, we find
\[
 \|D_wZ_j(\theta,w)-D_wZ_j(\theta,0)\|_{\rm row+col}\le Ct_j^2p_j.
\]
We divide this matrix by $g_j$ and apply \cref{ch28:thm:one-shot-and-source-sum}(3); since $t_j/g_j=\lambda_B$, we obtain
\[
 \|D_w\mathsf R_j^{\rm cur}\|_{\ell^2\to\R^{3m}}\le Ct_jp_j\omega_j.
\]
The conditional Poincaré inequality bounds the conditional variance of each of the $3m$ components of $\mathsf R_j^{\rm cur}$ by twice its expected squared gradient. Summing over the components and using $\|D_w\mathsf R_j^{\rm cur}\|_{\rm HS}^2\le3m\|D_w\mathsf R_j^{\rm cur}\|_{\rm op}^2$ proves the variance bound of part (4), with no dependence on the number of fluctuation variables. Every constant was fixed on the common larger domains or by the choice of $s_0$; none depends on a later $s$, on $K$, $j$, $x$, the lattice offset, or $d_j$. Together with \eqref{ch28:eq:rooted-score-Ltwo}, this proves all claims.
\end{proof}

\section{Covariance identity for the linearized reconstruction}\label{ch28:sec:covariance}

The coefficients $\Gamma_j(0)$ at the zero field are derivatives of the reconstruction at the origin in all its coordinates. We show that, in the Gaussian theory obtained by linearizing the reconstruction, the fluctuation variables become independent standard Gaussian vectors. Then the sum of the Gram matrices $\Gamma_j(0)\Gamma_j(0)^{\mathsf T}$ is the covariance of the fine circulation minus the covariance of its conditional mean given the coarse field. The calculation is Gaussian conditioning applied to the linearized reconstruction; the corresponding constrained Gaussian calculation for Bałaban's averaging operation is in \cite[Section~D, (1.47)--(1.49), p.~26, and (1.64)--(1.67), p.~29]{Balaban1984I}.

\begin{theorem}\label{ch28:thm:maxwell-calibration}
Assume the setting of \cref{ch28:sec:setting}, and let $s\ge s_0$, $K\ge s$, $k=K-s$, $H_s=L/n_s$, and $a=L/N_K$. Let $X_a$ be the real finite-dimensional space of link fields with three colors on the fine lattice modulo periodic gradients and constant fields, and let $\mathbb G_a$ be the Gaussian measure on $X_a$ with density proportional to $\exp(-\|d\theta\|_{\ell^2}^2/(2g_a^2))$, where $g_a^2=g_3^2a$, $d$ is the dimensionless plaquette coboundary, and the norm counts each positive plaquette once. Let $Q_{a,H_s}:X_a\to X_{H_s}$ be the derivative at the identity of the composed block averaging map from the fine lattice to the lattice of side $n_s$, on the corresponding quotients, and let $\mathcal C_{s,a}=\sigma(Q_{a,H_s}\theta)$.

The differential of the reconstruction at zero coarse field and zero fluctuation variables,
\[
 L(z,w)=L_0z+\sum_{j=1}^kL_j^{\rm w}w_j,
\]
is a bijection from $X_{H_s}\times\prod_j\R^{\dim w_j}$ onto $X_a$, and it satisfies
\[
 \frac1{g_a^2}\|dL(z,w)\|_{\ell^2}^2=\langle z,\mathbf H_{s,a}z\rangle+\sum_{j=1}^k|w_j|^2,\qquad Q_{a,H_s}L(z,w)=z.
\]
Here $\mathbf H_{s,a}$ is the Schur complement of the quadratic form on the coarse lattice given by the nested minimization of \cref{ch07:thm:bellman}, including its coupling; it is positive definite on $X_{H_s}$, and its inverse is used only at this fixed $s$. For every linear map $F:X_a\to\R^d$,
\[
 \sum_{j=1}^k(FL_j^{\rm w})(FL_j^{\rm w})^{\mathsf T}=\Cov_{\mathbb G_a}(F\theta)-\Cov_{\mathbb G_a}\bigl(\E[F\theta\mid\mathcal C_{s,a}]\bigr).
\]
For $a\le\varepsilon\le\varepsilon_{\rm loop}$ the circulation $F=\mathcal I_a$ is defined on $X_a$, and the identity reads
\[
 \sum_{j=1}^k\Gamma_j(0)\Gamma_j(0)^{\mathsf T}=C^{a,\varepsilon,L}\otimes I_3-C^{\rm ret}_{s,a,\varepsilon},\qquad C^{\rm ret}_{s,a,\varepsilon}=\Cov_{\mathbb G_a}\bigl(\E[\mathcal I_a\theta\mid\mathcal C_{s,a}]\bigr)\ge0.
\]
Uniformly in $K$, $x$, and the lattice offset,
\[
 \|C^{\rm ret}_{s,a,\varepsilon}\|\le Cn_s^2\varepsilon/H_s\qquad(a\le\varepsilon\le\varepsilon_0(s)).
\]
Together with \cref{ch28:lem:free-current-covariance}, this gives, for every fixed $s\ge s_0$,
\[
 \lim_{\varepsilon\downarrow0}\limsup_{K\to\infty}\sup_{x,\,\text{offset}}\Bigl\|\sum_{j=1}^{K-s}\Gamma_j(0)\Gamma_j(0)^{\mathsf T}-\Sigma\otimes I_3\Bigr\|=0.
\]
The constant $C$ in the bound for $C^{\rm ret}_{s,a,\varepsilon}$ depends only on $L$, $\gamma$, $M$, $J$, $\Theta$, the loops, and $\sigma$; it is independent of $s$, $K$, and $d_j$. Constants in the positive-definiteness and inverse estimates at a fixed coarse side may additionally depend on $n_s$.
\end{theorem}

\begin{remark}\label{ch28:rem:linearized-only}
The Gaussian coordinates of this theorem are independent only in the linearized calculation; the conditional fluctuation kernels $k_j$ are not Gaussian. The theorem concerns the differential of the reconstruction at the origin in all coordinates. It is not a statement about the nonlinear reconstruction conditioned on $\widehat\theta_0=0$, whose later fields would remain random. Gradients and constant fields are removed only for this Gaussian identity; they are not removed from the Wilson measure.
\end{remark}

\begin{proof}
We first set up coordinates on the quotients and prove the energy identity, then prove that $L$ is bijective, and only then change variables in the Gaussian integral. Finally we bound the coarse contribution. All quotient spaces and Gaussian coordinates in this proof are real.

\paragraph{Step 1: coordinates.}
We choose linear coordinates on each quotient by taking the representatives with mean zero and zero lattice divergence. By the calculation of the kernel of the curl in Step 2 of the proof of \cref{ch28:thm:one-shot-and-source-sum}, these representatives identify exactly the quotient by gradients and constants. The Maxwell form is positive definite on this space: a field of zero energy has zero curl, and its gradient and constant parts have been removed. All Gaussian integrals below are proper finite-dimensional integrals.

We differentiate the reconstruction at its origin and write the resulting linear map, with values in $X_a$, as $L(z,w)=L_0z+\sum_jL_j^{\rm w}w_j$. Here $z$ uses the coordinates on $X_{H_s}$ just described, and $w_j$ ranges over the space of free fluctuation coordinates of \cref{ch09:thm:sequential-density}; the factors $K_i^{-1/2}$ defining them exist by \cref{ch07:thm:bellman}. We do not yet claim that $L$ is injective. The gauge transformations of \cref{ch12:thm:replacement-family}, which depend only on the coarse field and equal the identity at the tree roots, add gradients at the identity and therefore do not change this map with values in $X_a$. The linearized averaging of \cref{ch05:lem:flat-average-semigroup} maps gradients to gradients and constant fields to constant fields, so the differential of the block averaging map descends to the map $Q_{a,H_s}$ between the quotients.

\paragraph{Step 2: the energy identity.}
We differentiate the exact classical decomposition of \cref{ch09:thm:sequential-density} at zero coarse field and zero fluctuation variables and take its homogeneous quadratic part. At every intermediate scale the normalized quadratic free action is $|w_i|^2/2$. All remaining classical terms have degree at least three in the fluctuation variables, as shown in \eqref{ch28:eq:score-degree-decomposition}, for every coarse field. They contribute nothing in total degree two, also after composition with the coarser fields. The value and the first derivative of the classical action at the identity vanish. It follows that the quadratic part of the fine action, evaluated on the nonlinear reconstruction, is its quadratic form evaluated on $L$, with no contribution from second derivatives of the reconstruction. Iterating over all RG steps, we obtain
\begin{equation}\label{ch28:eq:tangent-quadratic-telescope}
 \frac{\|dL(z,w)\|_{\ell^2}^2}{2g_a^2}=\frac12\langle z,\mathbf H_{s,a}z\rangle+\frac12\sum_j|w_j|^2.
\end{equation}
By \cref{ch07:thm:bellman}, the form $\langle z,\mathbf H_{s,a}z\rangle$ is the nonnegative Schur-complement form, including its coupling. Differentiating the identity expressing that the reconstruction has the prescribed coarse field, we find
\begin{equation}\label{ch28:eq:tangent-target}
 Q_{a,H_s}L(z,w)=z.
\end{equation}
The Haar, Haar disintegration, determinant, and effective-interaction terms enter the nonlinear conditional law of \cref{ch28:thm:predictable-rows-and-means}; they are not part of this identity for the classical quadratic form.

\paragraph{Step 3: bijectivity and positivity.}
If $L(z,w)=0$ in $X_a$, its Maxwell energy is zero. Both terms on the right of \eqref{ch28:eq:tangent-quadratic-telescope} are nonnegative, so every $w_j=0$, and \eqref{ch28:eq:tangent-target} then implies $z=0$ in $X_{H_s}$. Thus $L$ is injective. For a lattice of side $n$, the space of link fields with three colors has dimension $9n^3$, the gradients have dimension $3(n^3-1)$, and the constant fields have dimension nine, so the quotient has dimension $6n^3-6$. By \cref{ch09:thm:sequential-density}, the number of free fluctuation coordinates from side $Mn$ to side $n$ is $6(M^3-1)n^3$. Summing these numbers over all averaging steps gives $6(N_K^3-n_s^3)$, and adding the dimension $6n_s^3-6$ of $X_{H_s}$ gives exactly $\dim X_a$. Injectivity in equal finite dimensions implies surjectivity. Further, for nonzero $z$, injectivity makes $L(z,0)$ nonzero in $X_a$; positivity of its Maxwell energy and \eqref{ch28:eq:tangent-quadratic-telescope} show that $\mathbf H_{s,a}$ is positive definite on $X_{H_s}$. We do not claim a lower bound on $\mathbf H_{s,a}$ independent of the side.

\paragraph{Step 4: the Gaussian change of variables.}
We make the linear change of variables $\theta=L(z,w)$ in the normalized Gaussian integral on $X_a$. Its Jacobian is constant and cancels between numerator and denominator. By \eqref{ch28:eq:tangent-quadratic-telescope}, in these coordinates
\[
 z\sim N(0,\mathbf H_{s,a}^{-1}),\qquad w_j\sim N(0,I),
\]
and all these vectors are independent; the inverse exists on $X_{H_s}$ at this fixed side. For a linear map $F$, \eqref{ch28:eq:tangent-target} gives
\[
 \E[F\theta\mid\mathcal C_{s,a}]=FL_0z,\qquad F\theta=FL_0z+\sum_jFL_j^{\rm w}w_j.
\]
By independence, expanding the covariance of $F\theta$ proves the general covariance identity, and the subtracted covariance is positive semidefinite.

For $F=\mathcal I_a$, the closed cycles and their zero winding make $F$ a well-defined functional on $X_a$, by \cref{ch28:lem:free-current-covariance}(3). By the chain rule at the origin of the reconstruction, we have
\[
 FL_j^{\rm w}=D_w\mathcal I_a\bigl(\widehat\Pi_{k\leftarrow j}\widehat\Phi_j(0,g_{j,\cdot}w)\bigr)\big|_{w=0}=\Gamma_j(0).
\]
The finite-lattice Fourier calculation of \cref{ch28:lem:free-current-covariance}(4) identifies $\Cov_{\mathbb G_a}(\mathcal I_a\theta)$ as $C^{a,\varepsilon,L}\otimes I_3$, since the density of $\mathbb G_a$ is that of the Maxwell field of that lemma written in the variable $\theta=aA$. This proves the identity for $\sum_j\Gamma_j(0)\Gamma_j(0)^{\mathsf T}$.

\paragraph{Step 5: the coarse contribution.}
We write $H=H_s$ and $n=n_s$. At $j=0$, the linear comparison of \cref{ch28:thm:one-shot-and-source-sum}(2) implies that, on circulations, $FL_0=\mathscr C_{a,\varepsilon,x}(H^{-1}E_0^a)$. Using the $\ell^2$ circulation bound of \cref{ch28:thm:one-shot-and-source-sum}(3) with input mesh $H$, dividing out the normalization $g_3\sqrt H$, and taking the branch $\sqrt{\varepsilon/H}$, we obtain
\begin{equation}\label{ch28:eq:retained-current-row}
 \|FL_0\|_{\ell^2\to\R^{3m}}\le\frac{C\sqrt\varepsilon}{g_3H}.
\end{equation}
In unitary Fourier coordinates on the coarse lattice, \cref{ch05:thm:flat-precision} bounds the covariance of the coarse link variables by $Cg_H^2/\lambda(\vartheta)$ on each nonzero transverse frequency $\vartheta$, uniformly in the number of eliminated scales; the gradient term in the linearized block averaging map disappears on the quotient by \cref{ch05:lem:flat-average-semigroup}. For a nonzero frequency on a lattice of side $n\ge4$,
\[
 \lambda(\vartheta)\ge4\sin^2(\pi/n)\ge16/n^2,
\]
where the second inequality uses $\sin u\ge2u/\pi$ for $0\le u\le\pi/2$. Since $g_H^2=g_3^2H$, this proves
\begin{equation}\label{ch28:eq:fixed-side-covariance-bound}
 \|\mathbf H_{s,a}^{-1}\|_{\ell^2\to\ell^2}\le Cg_3^2Hn_s^2.
\end{equation}
Only the factor $n_s^2$ of the fixed side has been used. Multiplying the square of \eqref{ch28:eq:retained-current-row} by \eqref{ch28:eq:fixed-side-covariance-bound}, we obtain
\[
 \|C^{\rm ret}_{s,a,\varepsilon}\|=\|(FL_0)\mathbf H_{s,a}^{-1}(FL_0)^{\mathsf T}\|\le Cn_s^2\varepsilon/H_s,
\]
uniformly in the number of eliminated scales, $x$, and the lattice offset. The factor $n_s^2$ is allowed to grow with the fixed coarse side.

\paragraph{Step 6: the limits.}
The covariance identity implies
\[
 \Bigl\|\sum_j\Gamma_j(0)\Gamma_j(0)^{\mathsf T}-\Sigma\otimes I_3\Bigr\|\le\|C^{a,\varepsilon,L}-C^{\varepsilon,L}\|+\|C^{\varepsilon,L}-\Sigma\|+Cn_s^2\varepsilon/H_s.
\]
For each fixed $\varepsilon>0$ the first term tends to zero as $K\to\infty$, uniformly in $x$ and the lattice offset, by \cref{ch28:lem:free-current-covariance}(5). After this limit, the second term tends to zero as $\varepsilon\downarrow0$ by the same lemma, and the last term tends to zero at fixed $s$. This is the iterated limit in the statement. At $k=0$ the same change of variables has no fluctuation variables and the whole covariance is the coarse covariance, so the identities also hold in that case.
\end{proof}

\section{The coarse-field contribution and summation over scales}\label{ch28:sec:scales}

We now prove the decomposition stated at the beginning of the section and sum the estimates of \cref{ch28:thm:predictable-rows-and-means} over all scales. The sums are controlled by a deterministic bound on the size $b_j$ of the reconstructed fields, which we prove first; its constant does not depend on the coarse mesh $H_s$, which matters because $s$ is later sent to infinity.

\begin{lemma}\label{ch28:lem:top-current-and-caps}
Assume the setting of \cref{ch28:thm:predictable-rows-and-means}, with $s_0$ enlarged if necessary depending only on the data fixed in \cref{ch28:sec:setting}. For every $s\ge s_0$ the following deterministic bounds hold on the support of $\nu_{K,s}$, uniformly in $K\ge s$:
\[
 b_0\le r,\qquad b_j\le C\bigl[r\alpha_*^j+g_3\sqrt{a_j}\,p_j\bigr],
\]
\[
 \sum_{j=1}^{K-s}b_{j-1}\le D_s,\qquad D_s=C\Bigl[\frac r{1-\alpha_*}+g_3\sqrt{H_s}\,(p_1(s)+1)\Bigr],\qquad \sup_{s\ge s_0}D_s<\infty,
\]
where $p_1(s)=p_1$ is the cutoff radius of the first RG step. Put
\[
 T_s=\mathcal I_a\bigl(\widehat\Pi_{k\leftarrow0}\widehat\theta_0\bigr),\qquad \mathsf N_{K,s}=\sum_{j=1}^k\bigl[\Gamma_j(\widehat\theta_{j-1})\bar w_j+\mathsf R_j^{\rm cur}\bigr].
\]
Then we have the exact decomposition
\[
 I^{K,s}=T_s+\sum_{j=1}^k\Gamma_j(\widehat\theta_{j-1})(w_j-\bar w_j)+\mathsf N_{K,s}.
\]
For $a\le\varepsilon\le\varepsilon_0(s)$,
\[
 \sup_{\|\widehat\theta_0\|_\infty\le r}|T_s|\le\frac{Cr}{g_3H_s}\sqrt\varepsilon,
\]
\[
 \sup_{x,\,\text{offset}}\E_{\nu_{K,s}}|\mathsf N_{K,s}|+\sup_{\|\widehat\theta_0\|_\infty\le r}|T_s|\le\frac{Cr}{g_3H_s}\sqrt\varepsilon+Cg_3D_s\sqrt\varepsilon+C\sqrt\eta\,[1+\log(1/\eta)]^2.
\]
The constants $C$ and the threshold $s_0$ have the dependence stated in \cref{ch28:thm:predictable-rows-and-means}, and $C$ does not depend on $s$; the quantity $D_s$ has the displayed additional dependence on $s$. The coarse-field term is allowed to grow like $H_s^{-1}$. For each fixed $s\ge s_0$, the right side of the last display tends to zero as $\varepsilon\downarrow0$, uniformly in $K$; no limit in which $s$ and $\varepsilon$ vary together is asserted.
\end{lemma}

\begin{proof}
We first prove the bounds on $b_j$ (Steps 1--3) and their sum (Step 4), then the decomposition (Step 5), and finally the bounds on $T_s$ and $\mathsf N_{K,s}$ (Steps 6 and 7).

\paragraph{Step 1: a recurrence.}
The inputs $q_j=g_{j,\cdot}w_j$ of the $j$-th reconstruction map satisfy $\|q_j\|_\infty\le t_j(p_j+C_J)$, since $g_{j,\ell}\le t_j$ and $|w_{j,\ell}|\le p_{j,\ell}\le p_j+C_J$. On the fixed larger coarse/free domain let $C_{{\rm fr},J}$ bound the derivative of $\widehat\Phi_j$ in the coupling-scaled fluctuation inputs; this bound does not depend on the side or on $d_j$. By the row majorant of \cref{ch28:thm:one-shot-and-source-sum}(1), we have $\|\widehat P_j(v)\|_\infty\le\phi(\|v\|_\infty)$. Integrating this derivative along the segment from $0$ to $q_j$, we obtain, with $\kappa=C_{{\rm fr},J}(1+C_J)$ and $p_j\ge1$,
\begin{equation}\label{ch28:eq:actual-forced-recurrence}
 b_j\le\frac{\alpha_*b_{j-1}}{1-\beta_Jb_{j-1}}+\kappa t_jp_j\le a_{\rm map}b_{j-1}+\kappa t_jp_j,
\end{equation}
as long as $\widehat\theta_{j-1}$ lies in the reconstruction domain. Here $a_{\rm map}=\alpha_*/(1-\beta_Jr_{\rm eff})^2$ is the bound of \cref{ch12:lem:deterministic-prolongation-reserve} on the derivative of the zero-fluctuation maps on the reconstruction domain, which satisfies $a_{\rm map}\sqrt B\le32/49<1$ by \cref{ch20:thm:finite-ceiling-parameters}.

\paragraph{Step 2: a first bound and the sum.}
Let $\rho_B=B^{-1/2}$ and $d_p=A_{\rm w}\log B/2$. Since $t_i=t_jB^{(j-i)/2}$ and $p_i\le p_j$ for $i\le j$, iterating the second inequality in \eqref{ch28:eq:actual-forced-recurrence}, we obtain
\[
 b_j\le ra_{\rm map}^j+\kappa't_jp_j,\qquad \kappa'=\frac\kappa{1-a_{\rm map}\sqrt B}.
\]
For small $t$ the function $t\mapsto tp(t)$ is increasing, so a fixed upper bound on $t_1$ with $\kappa't_1p_1\le r_{\rm eff}/4$ keeps this bound below $r+r_{\rm eff}/4<r_{\rm eff}/2$, which justifies the use of \eqref{ch28:eq:actual-forced-recurrence} at every step by induction. Increasing $s_0$ enforces this bound for every later $s$, without changing any radius of the construction. The geometric series and its derivative give
\[
 \sum_{l=0}^{k-1}b_l\le\frac{r_{\rm eff}}{4(1-a_{\rm map})}+\kappa't_1\Bigl[\frac{p_1}{1-\rho_B}+\frac{d_p\rho_B}{(1-\rho_B)^2}\Bigr]\le S_*.
\]
Here we fix $S_*$ by replacing $t_1(p_1+1)$ by its supremum over the allowed range $0<t_1\le t_1(s_0)$; this supremum is finite since $t\log(1/t)\to0$. Thus $S_*$ depends neither on $H_s$ nor on $s$.

\paragraph{Step 3: the rate $\alpha_*^j$.}
For $0\le\beta_Jb\le\beta_Jr_{\rm eff}<1/8$ we have
\[
 \frac{\alpha_*}{1-\beta_Jb}\le\alpha_*\exp(8\beta_Jb/7).
\]
This implies that every product over $h$ consecutive steps of the multiplicative coefficients $\alpha_*/(1-\beta_Jb_l)$ in the first recurrence of \eqref{ch28:eq:actual-forced-recurrence} is at most $C_{\rm mult}\alpha_*^h$, where $C_{\rm mult}=\exp(8\beta_JS_*/7)$. Unrolling that recurrence, we find
\[
 b_j\le C_{\rm mult}\Bigl[r\alpha_*^j+\kappa\sum_{i=1}^j\alpha_*^{j-i}t_ip_i\Bigr]\le C_{\rm mult}\Bigl[r\alpha_*^j+\frac{\kappa t_jp_j}{1-\alpha_*\sqrt B}\Bigr],
\]
where the denominator is positive because $\alpha_*\sqrt B=\sqrt q\le1/2$. Substituting $t_j=\lambda_Bg_3\sqrt{a_j}$, we obtain
\begin{equation}\label{ch28:eq:uniform-forced-cap}
 b_j\le C_{\rm cap}\bigl(r\alpha_*^j+g_3\sqrt{a_j}\,p_j\bigr),
\end{equation}
with $C_{\rm cap}$ independent of $H_s$ and $s$. This is the first bound of the lemma. The rate $\alpha_*^j$ does not follow from the first bound of Step 2, where the contraction factor is $a_{\rm map}$; the product argument is needed.

\paragraph{Step 4: the sum of the bounds.}
By the definition of $p_j$ and $a_j=H_sB^{-j}$,
\begin{equation}\label{ch28:eq:affine-white-cut}
 p_j=p_1(s)+(j-1)d_p.
\end{equation}
Summing \eqref{ch28:eq:uniform-forced-cap}, including the separate term $b_0\le r$, and using $\sqrt{a_l}=\sqrt{H_s}\rho_B^l$, we obtain
\begin{align*}
 \sum_{j=1}^kb_{j-1}&\le\frac{Cr}{1-\alpha_*}+Cg_3\sqrt{H_s}\sum_{l\ge1}\rho_B^l\bigl[p_1(s)+(l-1)d_p\bigr]\\
 &\le C\Bigl[\frac r{1-\alpha_*}+g_3\sqrt{H_s}\,(p_1(s)+1)\Bigr].
\end{align*}
In the last inequality we used $\sum_{l\ge1}\rho_B^l=\rho_B/(1-\rho_B)$ and $\sum_{l\ge1}(l-1)\rho_B^l=\rho_B^2/(1-\rho_B)^2$. By \eqref{ch28:eq:largest-integrated-coupling}, $p_1(s)=A_{\rm w}\log(\sqrt M/(g_3\sqrt{H_s}))$ is affine in $s$, while $\sqrt{H_s}=\sqrt{L/n_*}\,B^{-s/2}$ decays geometrically, so their product is bounded for $s\ge s_0$. More directly, $g_3\sqrt{H_s}(p_1(s)+1)=\sqrt M\,t_1(s)(p_1(s)+1)$ is bounded by the supremum used in Step 2. Since the constant in \eqref{ch28:eq:uniform-forced-cap} does not depend on $s$, this proves $\sup_sD_s<\infty$.

\paragraph{Step 5: the decomposition.}
For $0\le j\le k$, let $F_j=\mathcal I_a(\widehat\Pi_{k\leftarrow j}\widehat\theta_j)$. Then $F_0=T_s$ and $F_k=I^{K,s}$. Since $\widehat\Pi_{k\leftarrow j-1}=\widehat\Pi_{k\leftarrow j}\circ\widehat\Phi_j(\cdot,0)$, and all fields involved lie in the reconstruction domain, we have
\[
 F_j-F_{j-1}=G_j(\widehat\theta_{j-1},w_j)-G_j(\widehat\theta_{j-1},0)=\Gamma_j(\widehat\theta_{j-1})w_j+\mathsf R_j^{\rm cur}.
\]
Summing this finite identity over $j$, and subtracting and adding $\Gamma_j(\widehat\theta_{j-1})\bar w_j$ in each summand, gives the decomposition. The coefficients $\Gamma_j(\widehat\theta_{j-1})$ are $\mathcal F_{j-1}$-measurable and the increments $w_j-\bar w_j$ are conditionally centered, so the middle sum is a martingale for the filtration $(\mathcal F_j)$.

\paragraph{Step 6: the coarse-field contribution.}
By the row bound on $D\widehat{\mathcal E}_0^a$ in \cref{ch28:thm:one-shot-and-source-sum}(5) and $\widehat{\mathcal E}_0^a(0)=0$, we have
\[
 \|H_s^{-1}\widehat{\mathcal E}_0^a(\widehat\theta_0)\|_\infty\le Cr/H_s.
\]
By the identity of \cref{ch28:thm:one-shot-and-source-sum}(5), the fact that heat smoothing does not increase supremum norms, and the length bound on the cycles, we obtain
\begin{equation}\label{ch28:eq:fixed-coarse-top}
 |T_s|\le\frac{C\varepsilon r}{\sqrt\eta\,H_s}=\frac{Cr}{g_3H_s}\sqrt\varepsilon.
\end{equation}
This bound is uniform over all coarse fields with $\|\widehat\theta_0\|_\infty\le r$ and over $K$, including $k=0$.

\paragraph{Step 7: conditional means and centered remainders.}
We write $\mathsf R_j^{\rm cur}=\E_{j-1}\mathsf R_j^{\rm cur}+\zeta_j$, where $\E_{j-1}$ denotes conditional expectation given $\mathcal F_{j-1}$. By \cref{ch28:thm:predictable-rows-and-means}(4), using $t_j\sqrt{\varepsilon/a_j}=\lambda_Bg_3\sqrt\varepsilon$, we have
\[
 \sum_{j=1}^k\bigl|\Gamma_j(\widehat\theta_{j-1})\bar w_j+\E_{j-1}\mathsf R_j^{\rm cur}\bigr|\le Cg_3\sqrt\varepsilon\sum_{j=1}^kb_{j-1}\le Cg_3D_s\sqrt\varepsilon.
\]
For the centered terms we use the triangle inequality and the conditional Cauchy--Schwarz inequality, without any independence:
\begin{equation}\label{ch28:eq:centered-triangle-sum}
 \E\Bigl|\sum_{j=1}^k\zeta_j\Bigr|\le C\sum_{j=1}^kt_jp_j\omega_j.
\end{equation}
We bound the right side uniformly in $s$. Shrinking the constant $c$ in $\varepsilon_0(s)$ if necessary, we may assume $u=\log(1/\eta)\ge1$. For a scale with $a_j>\varepsilon$,
\[
 t_jp_j\omega_j=\lambda_B\sqrt\eta\,p_j,\qquad p_j\le C(1+u);
\]
the second inequality follows from $\log(1/t_j)=(1/2)\log(1/(g_3^2a_j))-\log\lambda_B$ and $a_j>\varepsilon$. The number of such scales is at most $1+\log(L/\varepsilon)/\log B\le C(1+u)$, with a constant depending only on $L$, $g_3$, and $B$, since $H_s\le L/4$. Their contribution is at most $C\sqrt\eta(1+u)^2$. If there exists a first index $j_\varepsilon$ with $a_{j_\varepsilon}\le\varepsilon$, let $h_*=a_{j_\varepsilon}$; then $\varepsilon/B<h_*\le\varepsilon$, since $\varepsilon<cH_s$. Using \eqref{ch28:eq:affine-white-cut}, the contribution of the finer scales is at most
\begin{align*}
 \sum_{r\ge0}\frac{\lambda_Bg_3}{\varepsilon}(h_*B^{-r})^{3/2}\bigl(p_{j_\varepsilon}+rd_p\bigr)&\le Cg_3\sqrt\varepsilon\,(p_{j_\varepsilon}+1)\\
 &\le C\sqrt\eta\,(1+u).
\end{align*}
In the last inequality we used $h_*>\varepsilon/B$ in the formula for $\log(1/t_{j_\varepsilon})$. Extending the finite sum to all $r\ge0$ is allowed since all summands are nonnegative, and if there is no such index this contribution is zero. Hence
\[
 \sum_jt_jp_j\omega_j\le C\sqrt\eta\,[1+\log(1/\eta)]^2.
\]
Combining this with \eqref{ch28:eq:centered-triangle-sum}, the bound on the conditional means, and \eqref{ch28:eq:fixed-coarse-top} proves the last estimate of the lemma, uniformly in $x$, the lattice offset, and $K$ in the stated range. For fixed $s$ the first constant is finite and $\sqrt\eta(1+\log(1/\eta))^2\to0$ as $\varepsilon\downarrow0$ at fixed $g_3>0$.
\end{proof}

\begin{remark}\label{ch28:rem:forced-cap-alternative}
The bound \eqref{ch28:eq:uniform-forced-cap} also follows from the forced-recursion estimate of \cref{ch12:lem:deterministic-prolongation-reserve}, which applies to inputs of size at most $tp(t)$, $t=\lambda_Bg\sqrt{a_j}$, for all $t$ up to a fixed threshold $\tau$, with constants uniform in the coarse mesh and in the coupling $g$ in this range. To apply it, we increase $s_0$ so that $p_1\ge1+C_J+2A_{\rm w}\log2$ and $2t_1\le\tau$, and set $\widetilde t_j=2t_j$ and $\widetilde p_j=A_{\rm w}\log(1/\widetilde t_j)=p_j-A_{\rm w}\log2$. Then $\widetilde p_j\ge1$ and
\begin{equation}\label{ch28:eq:cap-input-enclosure}
 t_j(p_j+C_J)\le\widetilde t_j\widetilde p_j\qquad\text{for every }j\ge1,
\end{equation}
since the difference divided by $t_j$ is $p_j-C_J-2A_{\rm w}\log2\ge1$. This is only a deterministic upper bound for the same inputs; the coupling, the measure, the maps, the fluctuation variables, and the cutoff radii are unchanged. Since the constant of that lemma is uniform in $H$ and for the auxiliary coupling in the stated range, the lemma applies with $g=2g_3$; as $\widetilde p_j\le p_j$, it gives \eqref{ch28:eq:uniform-forced-cap}. Steps 1--3 above verify the independence of $H_s$ directly. No stochastic estimate with a constant depending on a fixed coarse mesh is used.
\end{remark}

\section{Validity at each fixed positive coupling}\label{ch28:sec:fixed-coupling}

\begin{lemma}\label{ch28:lem:finite-ceiling-current-suppliers}
Let the parameters be as in \cref{ch20:thm:finite-ceiling-parameters}. Fix $0<\gamma\le\Gamma$ and one sequence $N_K=n_*B^K$ with its reconstruction maps, and let $n_s$, $H_s$, $a_j$, and $t_j$ be as in \cref{ch28:sec:setting}. There exists $s_0<\infty$ such that every $s\ge s_0$ satisfies all conclusions of \cref{ch28:lem:free-current-covariance,ch28:thm:one-shot-and-source-sum,ch28:thm:predictable-rows-and-means,ch28:lem:top-current-and-caps,ch28:thm:maxwell-calibration}, with the same quantifiers and the same dependence of the constants. The constants in the bounds on coefficients, potential derivatives, conditional means, reconstructed fields, and conditional remainders do not depend on $s\ge s_0$, while the factor $1/(g_3H_s)$ in the bound on the coarse-field contribution and the factor $n_s^2/H_s$ in the bound on the coarse covariance remain explicit.
\end{lemma}

\begin{proof}
We check that each argument of this section uses only the smallness of $t_j$ and never an upper bound on $\gamma$ such as $\gamma\le1$.

\paragraph{Deterministic estimates.}
The zero-fluctuation maps, their coefficient series, the identities expressing that they have the prescribed coarse field, and their column bounds are those of \cref{ch20:thm:finite-ceiling-parameters,ch12:lem:deterministic-prolongation-reserve}. The proof of \cref{ch28:thm:one-shot-and-source-sum} uses \cref{ch08:lem:aligned-zero-white,ch13:lem:heat-and-chaining} and the majorant $\alpha_*z/(1-\beta_Jz)$, with $B\alpha_*^2<1$; no step uses $\gamma\le1$. In each circulation coefficient the factor $g_3$ cancels against $\sqrt{g_3^2\varepsilon}$, and the only remaining scale is $\omega_j=\min\{a_j/\varepsilon,\sqrt{\varepsilon/a_j}\}$. Thus the deterministic coefficient bounds and the expansion in nonlinear remainders hold on the same domains.

\paragraph{Probabilistic estimates.}
The conditional potential is that of \cref{ch10:thm:complete-white-law}, and \cref{ch12:thm:replacement-family} preserves its coordinates, its balls, and its density. \Cref{ch10:thm:actual-means-and-scores}, applied to this product and to the radial segment of the coarse field, gives the conditional means of order $t_jb$ and the local bound $\sup_l\|\partial_{w_l}\partial_uV\|_{L^2}\le Ct_jb$, with all effective-interaction, determinant, and Haar disintegration terms included. The class of outputs used for the circulation is fixed by the coefficient series on one larger domain (Step 7 of the proof of \cref{ch28:thm:predictable-rows-and-means}), so its constant $C_F$ depends neither on the remaining number of steps, nor on the output resolution, nor on $s$. The differentiation formula and the local covariance bound therefore give the mean and remainder conclusions of \cref{ch28:thm:predictable-rows-and-means}. Global color equivariance at zero coarse field gives the vanishing mean and the cancellation of equivariant bilinear terms. The Poincaré and logarithmic Sobolev inequalities hold for the same conditional kernel, with dimension-free constants.

\paragraph{The threshold.}
We have exactly
\[
 t_1(s)^2=\frac\gamma{Mn_s},\qquad t_j=t_1(s)B^{-(j-1)/2},
\]
so $t_1(s)\downarrow0$ as $s\to\infty$ for fixed $\gamma>0$. Every analytic, domain, Hessian, potential-derivative, and moment condition is a fixed inequality of the form $t[p(t)+c_J]^v\le c'$ or $t^2(1+\mathsf E_{\rm q})\le c'$, with a fixed finite $v$, and all of them hold on an interval $0<t\le\tau_*$. We also require $n_s\ge n_\Gamma$. There are at most $m_j\le C_J(L/a_j)^3=C_JL^3(\lambda_Bg_3)^6t_j^{-6}$ three-dimensional blocks, and with $u=\log(1/t)$ the quantity $6m_je^{-p_j^2/192}$ is at most $C_{J,L,\gamma}\exp(6u-A_{\rm w}^2u^2/192)$, which tends to zero as $u\to\infty$. Thus a single $s_0$ enforces $p_j\ge1$, $6m_je^{-p_j^2/192}\le1/2$, and $Ct_jr\le p_j/(16\sqrt3)$ for all $j$ and all later $s$, as in Step 1 of the proof of \cref{ch28:thm:predictable-rows-and-means}. The cutoff error $(1+3m_j)(6m_j)^{1/2}e^{-p_j^2/384}$, which retains the number of blocks, satisfies \eqref{ch28:eq:cutoff-envelope}; as a function of $h=a_j$ it is $O(h^v)$ for every fixed $v>0$, and in particular it is summable over the scales.

\paragraph{The bounds on the reconstructed fields.}
The recurrence \eqref{ch28:eq:actual-forced-recurrence} and Steps 1--4 of the proof of \cref{ch28:lem:top-current-and-caps} use only the smallness of $t_1(s)$; equivalently, by \cref{ch28:rem:forced-cap-alternative}, the forced-recursion estimate of \cref{ch12:lem:deterministic-prolongation-reserve} applies with the auxiliary input bound \eqref{ch28:eq:cap-input-enclosure}, without changing the measure. They give
\[
 b_j\le C\bigl[r\alpha_*^j+g_3\sqrt{a_j}\,p_j\bigr],\qquad \sum_{j=1}^{K-s}b_{j-1}\le D_s=C\Bigl\{\frac r{1-\alpha_*}+g_3\sqrt{H_s}\,(p_1(s)+1)\Bigr\},
\]
with a constant independent of $H_s$ and of $s$. Since $p_1(s)$ is affine in $s$ and $\sqrt{H_s}$ decays geometrically, $\sup_{s\ge s_0}D_s<\infty$.

\paragraph{The covariance identity.}
The identity of \cref{ch28:thm:maxwell-calibration} is the exact quadratic part of \cref{ch07:thm:bellman,ch09:thm:sequential-density} at the origin of the reconstruction, and the bound on $\mathbf H_{s,a}^{-1}$ comes from \cref{ch05:thm:flat-precision}. The independent Gaussian coordinates and the coarse Schur complement therefore give
\[
 \sum_j\Gamma_j(0)\Gamma_j(0)^{\mathsf T}=C^{a,\varepsilon,L}\otimes I_3-C^{\rm ret}_{s,a,\varepsilon},\qquad \|C^{\rm ret}_{s,a,\varepsilon}\|\le Cn_s^2\varepsilon/H_s,
\]
and the coupling cancels in the normalized covariance.

All results of this section have now been checked at every $s\ge s_0$.
\end{proof}

\chapter{Gaussian short-distance limits and asymptotic independence}\label{ch29:chapter}

This section completes the proof of the short-distance theorem, \cref{s2:thm:short-distance}. Fix smooth closed loops $\ell_1,\dots,\ell_m$ in $\R^3$ and $\sigma>0$, set $g_3^2=\gamma/L$, and for $x\in\Torus$ and $\varepsilon>0$ let
\[
 Z_\varepsilon(x)=\Bigl(\frac{1-W_{x+\varepsilon\ell_i,\sigma\varepsilon^2}}{g_3^2\varepsilon}\Bigr)_{i=1}^m,
\]
where $W_{x+\varepsilon\ell_i,\sigma\varepsilon^2}$ is the normalized fundamental Wilson loop of the trajectory at time $\sigma\varepsilon^2$. We prove that under the continuum measure $\lambda$ of \cref{s2:thm:main}, the law of $Z_\varepsilon(x)$ converges to the law of $Z_G=(|C_i|^2/8)_{i=1}^m$, uniformly in $x$ (\cref{ch29:thm:short-distance-gaussian}). Here the three color components of $C$ are independent centered Gaussian vectors with the covariance $\Sigma$ of \cref{ch28:def:closed-current-target}, the covariance of heat-smoothed circulations of a Gaussian Maxwell field; in the notation of that definition, $C_i=G_i$ and $(Z_G)_i=\mathsf Z_i$. We deduce a lower bound on the variance of small Wilson loops (\cref{ch29:cor:short-distance-variance-liminf}), and we prove that $Z_\varepsilon(x)$ is asymptotically independent of every fixed bounded Borel function of the trajectory (\cref{ch29:thm:short-distance-macroscopic-mixing,ch29:thm:short-distance-orbit-borel-mixing}). All results are at a fixed positive coupling; no weak-coupling limit is taken.

The form of the limit has a short heuristic explanation. By the computation at the beginning of \cref{ch28:chapter}, the circulation of the heat-smoothed Gaussian Maxwell field around $x+\varepsilon\ell_i$ is a centered Gaussian vector with covariance of order $g_3^2\varepsilon\,\Sigma$ in each color. A Wilson loop sees only the squared norm of this circulation, since for $X\in\su$
\[
 1-\tfrac12\tr e^X=|X|^2/8+O(|X|^4).
\]
Dividing by $g_3^2\varepsilon$ therefore produces $|C_i|^2/8$. The proof shows that the nonlinear terms, the coarse field, and the conditioning on the small-field event do not change this picture.

The proof proceeds as follows. By \cref{ch28:lem:top-current-and-caps}, the heat-smoothed circulation $I^{K,s}$ is the sum of a coarse-field term, a martingale whose increments are linear in the centered fluctuation variables, and a small remainder. For each RG step we compare the conditional law of the linear increment with a Gaussian law by an integration by parts with a cutoff, in the spirit of Stein's method \cite{Stein1972NormalApproximation} (\cref{ch29:lem:fiber-and-martingale-stein}), and we telescope the conditional characteristic functions (\cref{ch29:lem:characteristic-telescope}). The cutoff error grows with the number of fluctuation variables, which is polynomial in $1/t_j$, but the probability that the cutoff is active decays like $\exp(-c\log^2(1/t_j))$ (\cref{ch29:lem:current-telescope-and-cutoff}). We then replace the coefficient matrices by their values at the zero field, whose Gram sum converges to $\Sigma\otimes I_3$ by \cref{ch28:thm:maxwell-calibration}. This proves a Gaussian limit for the circulations under the conditioned measure (\cref{ch29:thm:every-fixed-side-gaussian}), and the same proof applies conditionally on the first $q$ RG steps, uniformly in their values (\cref{ch29:lem:fixed-prefix-current-mixing}). Next we compare flowed Wilson loops with circulations (\cref{ch29:lem:actual-flow-trace-reduction}), remove the conditioning using the bound of \cref{ch20:thm:finite-ceiling-payment}, and pass to the continuum measure using \cref{ch26:chapter}. For asymptotic independence we approximate macroscopic flowed Wilson loops by functions of the first $q$ RG steps (\cref{ch29:lem:same-history-macroscopic-prefix}).

Four length scales appear: the coarse mesh $H_s$, the mesh $a_q=H_{s+q}$ after $q$ RG steps, the loop size $\varepsilon$, and the fine mesh $a$, with $a\le\varepsilon\ll a_q\le H_s$. The estimates split at the scales with $a_j\approx\varepsilon$; the meshes $H_s$ and $a_q$ stay fixed while $\varepsilon\to0$. The limits are taken in the following order. For the Gaussian limit,
\[
 K\to\infty,\qquad\varepsilon\downarrow0\ \ (s,R\text{ fixed}),\qquad R\to\infty,\qquad s\to\infty,
\]
where $R$ is the radius of a ball for the linear and quadratic flow data; for asymptotic independence,
\[
 K\to\infty,\qquad\varepsilon\downarrow0\ \ (s,q,R,\delta\text{ fixed}),\qquad q\to\infty,\qquad\delta\downarrow0,\qquad R\to\infty,\qquad s\to\infty,
\]
where $\delta$ is a tolerance. No estimate allows these parameters to vary simultaneously.

Besides \cref{ch28:chapter}, we use the bound for conditioning of \cref{ch02:lem:bounded-transfer}, the joint realization of the reconstruction and fine configuration following \cref{ch12:lem:backward-law}, and the bound on the small-field failure probability of \cref{ch20:thm:finite-ceiling-payment}. We also use the local theory of the Wilson flow and its stability, \cref{ch21:thm:enhanced-local-flow,ch22:cor:bounded-input-trace-stability}, the estimates on the linear and quadratic flow data of \cref{ch25:lem:finite-ceiling-finite-mesh-estimates,ch25:lem:fixed-smooth-prefix}, and the construction of the continuum measure in \cref{ch26:chapter}. The section ends with the proof of \cref{s2:thm:short-distance}.

\section{Setting and inputs}\label{ch29:sec:setting}

\begin{definition}\label{ch29:def:current-chain}
Fix $L>0$, $\Gamma>0$, $0<\gamma\le\Gamma$, and the parameters of \cref{ch20:thm:finite-ceiling-parameters}, chosen before $\gamma$: an odd integer $M\ge3$, the integer $J$, $B=M^J$, the reconstruction maps, and their analytic domains. Fix $n_*\in4\N$, smooth closed loops $\ell_1,\dots,\ell_m$ in $\R^3$, and $\sigma>0$. We use the notation of \cref{ch28:sec:setting}: $N_K=n_*B^K$, $n_s=n_*B^s$, $H_s=L/n_s$, $k=K-s$, $a_j=H_sB^{-j}$, $a=a_k$, $g_3^2=\gamma/L$, $\eta=g_3^2\varepsilon$, $t_j=M^{(J-1)/2}g_3\sqrt{a_j}$, and $p_j=A_{\rm w}\log(1/t_j)$. The probability measure is the conditioned Wilson measure
\[
 \nu_{K,s}=\nu_{N_K,n_s,\gamma}=\mu_{N_K,\gamma}(\,\cdot\mid S_{N_K,n_s,\gamma}).
\]
We use the joint realization of \cref{ch12:rem:joint-haar-realization}, with fine-configuration marginal $\nu_{K,s}$; the reconstructed terminal field is gauge equivalent to this fine configuration on every sample. Its reconstruction sequence is
\[
 \widehat\theta_j=\widehat\Phi_j(\widehat\theta_{j-1},g_{j,\cdot}w_j),\qquad \mathcal F_j=\sigma(\widehat\theta_0,w_1,\dots,w_j),
\]
where $g_{j,\ell}$ are the couplings of the intermediate scales of the $j$-th RG step, and, conditionally on $\mathcal F_{j-1}$, the vector $w_j$ has the conditional fluctuation kernel $k_j(\widehat\theta_{j-1},\cdot)$ of \cref{ch28:thm:predictable-rows-and-means}, whose potential includes the input effective interaction produced by the integrations at finer scales, the Haar disintegration density, and the determinants of the change of variables. We write $\bar w_j=\E(w_j\mid\mathcal F_{j-1})$. All maps, zero-fluctuation continuations, and circulations use the same reconstruction maps and the same choice of representative of the coarse field. Put
\[
 \widehat\Pi_{k\leftarrow j}=\widehat\Phi_k(\cdot,0)\circ\cdots\circ\widehat\Phi_{j+1}(\cdot,0),\qquad \widehat\Pi_{k\leftarrow k}=\operatorname{id}.
\]
The circulation map $\mathcal I$ is the map denoted $\mathcal I_a$ in \cref{ch28:def:closed-current-target}, with lattice cycles of physical length at most $C_\ell\varepsilon$, zero winding, and swept area at most $C_\ell\varepsilon a$, which tends to zero at fixed $\varepsilon$ as $a\to0$. Thus $I^{K,s}=\mathcal I(\widehat\theta_k)\in\R^{3m}$. As in \cref{ch28:sec:setting} we put
\[
 G_j(v,w)=\mathcal I\bigl(\widehat\Pi_{k\leftarrow j}\widehat\Phi_j(v,g_{j,\cdot}w)\bigr),\qquad \Gamma_j(v)=D_wG_j(v,0),\qquad \omega_j=\min\{a_j/\varepsilon,\sqrt{\varepsilon/a_j}\},
\]
\[
 Q_j^{\rm Tay}=G_j(\widehat\theta_{j-1},w_j)-G_j(\widehat\theta_{j-1},0)-\Gamma_j(\widehat\theta_{j-1})w_j.
\]
The Taylor remainder $Q_j^{\rm Tay}$ is the quantity denoted $\mathsf R_j^{\rm cur}$ in \cref{ch28:sec:setting}, and the vector $C$ below is the vector $G$ of \cref{ch28:def:closed-current-target}.
Unless stated otherwise, constants may depend on $L$, $\gamma$, $M$, $J$, $n_*$, $\Theta$, the analytic domains, the loops, $\sigma$, and the coarse index $s$ (the dependence described in item (5) of \cref{ch01:conv:constants}); they are independent of $K$, $j$, $x$, the lattice offset, and the classical recursion index $d_j=J(K-s-j)$. A constant indexed by $s$ may depend on $H_s$. All regions are the full periodic torus.
\end{definition}

The threshold $s_0$ below depends on the fixed data and is chosen before the coarse index $s$; the reconstruction maps do not change with $s$. The classical recursion index $d_j$ is the depth $\mathfrak d_j$ of \cref{ch23:chapter}, not the increment $x_j-x_{j-1}$ of the heat path there.

\begin{remark}\label{ch29:rem:fixed-current-output}
The bounds of \cref{ch28:thm:predictable-rows-and-means}(4) on the circulation Taylor remainders $Q_j^{\rm Tay}$ come from the bound for general outputs in part (3) of that theorem, applied to
\[
 Z_j^a(\theta,q)=\widehat{\mathcal E}_j^a\bigl(\widehat\Phi_j(\theta,q)\bigr),\qquad G_j(\theta,w)=\mathscr C_{a,\varepsilon,x}\bigl(a_j^{-1}Z_j^a(\theta,g_{j,\cdot}w)\bigr),
\]
with the field $\widehat{\mathcal E}_j^a$ of \cref{ch28:thm:one-shot-and-source-sum}. That bound is useful only if the larger coarse/free radius, which we denote $\rho_{\rm joint}^+$, and the coefficient bound, which we denote $C_F^{\rm cur}$, are fixed before $K$, $s$, $j$, and the output resolution vary. We explain why. The only composition of growing length in $Z_j^a$ is the field $\widehat{\mathcal E}_j^a$. Let $C_E$ bound the rows and volume-normalized columns of the matrices $E_i^a$, let $C_{\rm src}$ be the constant in \cref{ch28:thm:one-shot-and-source-sum}(4), and recall $D=\beta_J/(1-\alpha_*)$ and $q=B\alpha_*^2<1$. A common majorant for $\widehat{\mathcal E}_j^a$ is
\begin{equation}\label{ch29:eq:fixed-extension-ceiling}
 \mathcal M_{\rm ext}(z)=C_Ez+\frac{C_EC_{\rm src}C_*}{1-q}\frac{z^2}{(1-Dz)^2}.
\end{equation}
Indeed, a remainder at scale $i>j$, with $r'=i-1-j$, contributes at most $C_EC_{\rm src}C_*q^{r'}z^2/(1-Dz)^2$, since $(a_j/a_i)\alpha_*^{2r'+1}=C_*q^{r'}$; for a distinguished input its column factors multiply to $a^3/a_j^3$, so the same series and its derivatives bound the columns. We fix a radius $\rho_E$ inside the larger domain, with $D\rho_E<1$, such that the reconstruction images lie strictly inside the disk of radius $\rho_E$. Then $\mathcal M_{\rm ext}(\rho_E)<\infty$, and its derivatives on the smaller domain are fixed constants. We then choose the larger coarse/free domain of radius $\rho_{\rm joint}^+$ so that its image under $\widehat\Phi_j$ lies in this disk, uniformly in the indices, as in Step 7 of the proof of \cref{ch28:thm:predictable-rows-and-means}. The majorant $\mathcal M_{\rm ext}$ and its derivatives on the smaller domain, composed with the joint coefficient bound for $\widehat\Phi_j$, then give the fixed constant $C_F^{\rm cur}$. Both maps are equivariant and vanish at zero, so $Z_j^a(0,0)=0$. After the substitution $q_{j,\ell}=g_{j,\ell}w_{j,\ell}$, each fluctuation factor contributes its coupling $g_{j,\ell}\le t_j$, and one derivative in the coarse field costs a fixed factor on the larger domain, which we include in $C_F^{\rm cur}$. Thus neither $C_F^{\rm cur}$ nor $\rho_{\rm joint}^+$ depends on the remaining number of steps or on $s$; the bound for general outputs is not applied to an output chosen anew at each cutoff. This is Step 7 of the proof of \cref{ch28:thm:predictable-rows-and-means}.
\end{remark}

The following proposition collects the estimates of \cref{ch28:chapter} that are used below, together with the dependence of their constants.

\begin{proposition}\label{ch29:prop:inputs}
In the setting of \cref{ch29:def:current-chain}, let $s_0$ be the threshold of \cref{ch28:thm:predictable-rows-and-means}, enlarged as in \cref{ch28:lem:top-current-and-caps}. For every $s\ge s_0$, $K\ge s$, $1\le j\le k$, and $a\le\varepsilon\le\varepsilon_0(s)$, the following statements hold. The constants do not depend on $s\ge s_0$, except through the factors in $H_s$ and $n_s$ that are displayed.
\begin{enumerate}
\item Conditionally on $\mathcal F_{j-1}$, the vector $w_j$ has the law $k_j(\widehat\theta_{j-1},\cdot)$ on $\Omega_j=\prod_\ell\overline B_{\R^3}(0,p_{j,\ell})$, with $p_j\le p_{j,\ell}\le p_j+C_J$; this kernel does not depend on the restrictions at coarser scales once $\widehat\theta_{j-1}$ is fixed. Its potential satisfies $D_w^2V_j\ge I/2$ and $\|D_w^2V_j-I\|_{\rm row+col}\le\vartheta_j\le C[t_jp_j+t_j^2(1+\mathsf E_{\rm q})]$, and $\Var f\le2\E|\nabla f|^2$ and $\Ent(f^2)\le4\E|\nabla f|^2$ conditionally on $\mathcal F_{j-1}$. Further, $m_j\le C_J(L/a_j)^3$, $|\E[w_{j,\ell}\mid\mathcal F_{j-1}]|\le Ct_jb_{j-1}$, $p_j\ge1$, $6m_je^{-p_j^2/192}\le1/2$, and $|\E[w_{j,\ell}^c\mid\mathcal F_{j-1}]|\le p_j/(16\sqrt3)$.
\item For $\theta$ in the reconstruction domain, $\|\Gamma_j(\theta)\|_{\ell^2\to\R^{3m}}\le C\omega_j$, $\|\Gamma_j(\theta)\|_{\ell^\infty\to\R^{3m}}\le C\sqrt{\varepsilon/a_j}$, and $\|\Gamma_j(\theta)-\Gamma_j(0)\|_{\ell^2\to\R^{3m}}\le C\|\theta\|_\infty\omega_j$.
\item We have $|\Gamma_j(\widehat\theta_{j-1})\bar w_j+\E[Q_j^{\rm Tay}\mid\mathcal F_{j-1}]|\le Ct_jb_{j-1}\sqrt{\varepsilon/a_j}$, the same bound for $|\E[Q_j^{\rm Tay}\mid\mathcal F_{j-1}]|$, and $\E[|Q_j^{\rm Tay}-\E(Q_j^{\rm Tay}\mid\mathcal F_{j-1})|^2\mid\mathcal F_{j-1}]\le Ct_j^2p_j^2\omega_j^2$.
\item Pathwise, $b_0\le r$, $b_j\le C[r\alpha_*^j+g_3\sqrt{a_j}\,p_j]$, and $\sum_{j=1}^kb_{j-1}\le D_s$, with $D_s$ as in \cref{ch28:lem:top-current-and-caps} and $\sup_{s\ge s_0}D_s<\infty$. With $T_s$ as in \cref{ch28:lem:top-current-and-caps} and $\widetilde N$ the quantity denoted $\mathsf N_{K,s}$ there, $\sup_{\|\widehat\theta_0\|_\infty\le r}|T_s|\le Cr\sqrt\varepsilon/(g_3H_s)$ and $\E|\widetilde N|+\sup_{\|\widehat\theta_0\|_\infty\le r}|T_s|\le Cr\sqrt\varepsilon/(g_3H_s)+Cg_3D_s\sqrt\varepsilon+C\sqrt\eta[1+\log(1/\eta)]^2$.
\item We have $\sum_j\Gamma_j(0)\Gamma_j(0)^{\mathsf T}=C^{a,\varepsilon,L}\otimes I_3-C^{\rm ret}_{s,a,\varepsilon}$ with $\|C^{\rm ret}_{s,a,\varepsilon}\|\le Cn_s^2\varepsilon/H_s$. As $a\downarrow0$ at fixed $\varepsilon$, $C^{a,\varepsilon,L}\to C^{\varepsilon,L}$ uniformly in $x$ and the lattice offset, and $C^{\varepsilon,L}\to\Sigma$ as $\varepsilon\downarrow0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Parts (1)--(3) are parts (1), (2), and (4) of \cref{ch28:thm:predictable-rows-and-means}; the constants in part (3) are fixed by \cref{ch29:rem:fixed-current-output}. Part (4) is \cref{ch28:lem:top-current-and-caps}, and part (5) is \cref{ch28:thm:maxwell-calibration} together with \cref{ch28:lem:free-current-covariance}(5). By \cref{ch28:lem:finite-ceiling-current-suppliers}, all of these hold at the fixed coupling $\gamma$, with constants independent of $s\ge s_0$ apart from the displayed factors.
\end{proof}

\section{Integration by parts and conditional characteristic functions}\label{ch29:sec:stein}

We now prove two finite-dimensional lemmas. The first compares one conditional increment with a Gaussian vector by an integration by parts against the density of the conditional fluctuation kernel, with a cutoff that vanishes near the boundary of the product of balls; this is the characteristic-function form of Stein's Gaussian integration by parts \cite{Stein1972NormalApproximation}. The second lemma assembles the one-step comparisons by telescoping conditional characteristic functions.

\begin{lemma}\label{ch29:lem:fiber-and-martingale-stein}
Let $\mathcal K\subset\R^D$ be compact and convex with nonempty interior, let $V$ be a $C^2$ function on a neighborhood of $\mathcal K$ with $D^2V\ge\kappa I$ for some $\kappa>0$, and let $d\zeta=Z^{-1}\one_{\mathcal K}e^{-V}\,dw$. Assume the Poincaré inequality $\Var_\zeta f\le\kappa^{-1}\E_\zeta|\nabla f|^2$ for every real $C^1$ function $f$. Let $\Psi$ be a real $d\times D$ matrix with rows $\psi_b$, and set
\[
 \mu=\E_\zeta w,\qquad \xi=\Psi(w-\mu),\qquad S=\Psi\Psi^{\mathsf T},\qquad R_b=\langle\nabla V-(w-\mu),\psi_b\rangle.
\]
Then for every $\chi\in C_c^1(\operatorname{int}\mathcal K;[0,1])$, with $\vartheta=\sup_{\supp\chi}\|D^2V-I\|_{\rm op}$, every $u\in\R^d$, and $1\le b\le d$,
\begin{align*}
 \bigl|\E_\zeta[(\xi_b-i(Su)_b)e^{iu\cdot\xi}]\bigr|&\le\frac{\sqrt2}\kappa\|\Psi\|_{\rm op}|u|\bigl(\vartheta|\psi_b|+\|R_b\nabla\chi\|_{L^2(\zeta)}\bigr)\\
 &\quad+2\E_\zeta|D_{\psi_b}\chi|+2\E_\zeta[(1-\chi)|\xi_b|]+|(Su)_b|\,\zeta\{\chi<1\}.
\end{align*}
The numerical coefficients do not depend on $D$, on the shape of $\mathcal K$, or on its radii.
\end{lemma}

By \cref{ch29:prop:inputs}(1), the conditional fluctuation kernels satisfy the Poincaré hypothesis with $\kappa=1/2$.

\begin{proof}
We write $\E$ for $\E_\zeta$ and $e_u(w)=e^{iu\cdot\xi(w)}$. Since $\chi$ has compact support in the interior of $\mathcal K$, we may integrate the directional derivative of $\chi e_ue^{-V}$, extended by zero, over $\R^D$; there is no boundary contribution. Since
\[
 D_{\psi_b}(u\cdot\xi)=(Su)_b,\qquad D_{\psi_b}V=\xi_b+R_b,
\]
the resulting identity is
\begin{equation}\label{ch29:eq:interior-ibp}
 \E[\chi(\xi_b+R_b)e_u]=i(Su)_b\E[\chi e_u]+\E[(D_{\psi_b}\chi)e_u].
\end{equation}
Rearranging, we obtain
\begin{equation}\label{ch29:eq:stein-split}
 \E[(\xi_b-i(Su)_b)e_u]=\E[(1-\chi)(\xi_b-i(Su)_b)e_u]-\E[\chi R_be_u]+\E[(D_{\psi_b}\chi)e_u].
\end{equation}
At $u=0$, the identity \eqref{ch29:eq:interior-ibp} and $\E\xi_b=0$ imply
\begin{equation}\label{ch29:eq:cutoff-score-mean}
 \E[\chi R_b]=\E[D_{\psi_b}\chi]+\E[(1-\chi)\xi_b].
\end{equation}
Here it matters that $R_b$ is defined with the mean $\mu$ of $\zeta$.

For a real function $F$ and a complex function $H$, we have $|\Cov(F,H)|\le(\Var F)^{1/2}(\E|H-\E H|^2)^{1/2}$ by the Cauchy--Schwarz inequality. We apply the Poincaré inequality to $F=\chi R_b$ and separately to $\Re e_u$ and $\Im e_u$; the sum of the squared gradients of the latter two functions is $|\Psi^{\mathsf T}u|^2\le\|\Psi\|_{\rm op}^2|u|^2$. Further,
\[
 \nabla(\chi R_b)=\chi(D^2V-I)\psi_b+R_b\nabla\chi,\qquad \|\nabla(\chi R_b)\|_{L^2}\le\vartheta|\psi_b|+\|R_b\nabla\chi\|_{L^2},
\]
and only the Hessian on $\supp\chi$ enters the last bound. Thus
\[
 |\Cov(\chi R_b,e_u)|\le\kappa^{-1}\|\Psi\|_{\rm op}|u|\bigl(\vartheta|\psi_b|+\|R_b\nabla\chi\|_{L^2}\bigr).
\]
In \eqref{ch29:eq:stein-split} we write $\E[\chi R_be_u]=\Cov(\chi R_b,e_u)+\E[\chi R_b]\E e_u$ and use \eqref{ch29:eq:cutoff-score-mean}. The two occurrences of each cutoff term are bounded by the corresponding absolute expectations, and the remaining term with $(Su)_b$ is bounded by $|(Su)_b|\zeta\{\chi<1\}$. This proves the stated inequality, even with $1$ in place of $\sqrt2$ in the first coefficient.
\end{proof}

\begin{lemma}\label{ch29:lem:characteristic-telescope}
Let $(\mathcal F_j)_{j=0}^k$ be a finite filtration, and let $\xi_j\in\R^d$ be bounded, $\mathcal F_j$-measurable, and conditionally centered, $\E[\xi_j\mid\mathcal F_{j-1}]=0$. Let $S_j^0\ge0$ be deterministic matrices, and let $\rho_j,\eta_j\ge0$ be integrable $\mathcal F_{j-1}$-measurable random variables. Suppose that for every $u\in\R^d$
\[
 \bigl|\E[(\xi_j-iS_j^0u)e^{iu\cdot\xi_j}\mid\mathcal F_{j-1}]\bigr|\le\rho_j|u|+\eta_j(1+|u|).
\]
For $0\le q\le k$ put $M_{q,k}^0=\sum_{j=q+1}^k\xi_j$. Then almost surely
\[
 \Bigl|\E[e^{iu\cdot M_{q,k}^0}\mid\mathcal F_q]-\exp\Bigl(-\frac12u^{\mathsf T}\sum_{j=q+1}^kS_j^0u\Bigr)\Bigr|\le\sum_{j=q+1}^k\E\bigl[\tfrac12\rho_j|u|^2+\eta_j|u|(1+|u|)\bigm|\mathcal F_q\bigr].
\]
For every integrable random vector $N$, replacing $M_{q,k}^0$ by $M_{q,k}^0+N$ adds at most $|u|\E[|N|\mid\mathcal F_q]$ to the bound. No independence or smallness of the increments is assumed, and the numerical constants do not depend on $k$, $q$, or the dimensions.
\end{lemma}

\begin{proof}
We set
\[
 \varphi_j(v)=\E[e^{iv\cdot\xi_j}\mid\mathcal F_{j-1}],\qquad \Delta_j(v)=\E[(\xi_j-iS_j^0v)e^{iv\cdot\xi_j}\mid\mathcal F_{j-1}].
\]
Since $\xi_j$ is bounded, we may differentiate along $v=\tau u$, and we find
\[
 \frac d{d\tau}\varphi_j(\tau u)=-\tau u^{\mathsf T}S_j^0u\,\varphi_j(\tau u)+iu\cdot\Delta_j(\tau u).
\]
The integrating factor from $\tau$ to $1$ is $\exp[-(1-\tau^2)u^{\mathsf T}S_j^0u/2]\le1$. Since $\varphi_j(0)=1$, integrating from $0$ to $1$, we obtain
\begin{equation}\label{ch29:eq:one-step-characteristic}
 |\varphi_j(u)-\varphi_j^0(u)|\le\mathsf e_j(u),\qquad \varphi_j^0(u)=e^{-u^{\mathsf T}S_j^0u/2},\qquad \mathsf e_j(u)=\tfrac12\rho_j|u|^2+\eta_j|u|(1+|u|).
\end{equation}
Fix $q$, and for $q\le j\le k$ set
\[
 H_j=\exp\Bigl(iu\cdot\sum_{l=q+1}^j\xi_l\Bigr)\prod_{l=j+1}^k\varphi_l^0(u).
\]
Then $H_q=\prod_{l=q+1}^k\varphi_l^0(u)$ is deterministic and $H_k=e^{iu\cdot M_{q,k}^0}$. Conditioning the difference $H_j-H_{j-1}$ first on $\mathcal F_{j-1}$ and then on $\mathcal F_q$, and using \eqref{ch29:eq:one-step-characteristic}, we bound its conditional expectation given $\mathcal F_q$ in modulus by $\E[\mathsf e_j(u)\mid\mathcal F_q]$; here we used that the exponential of the past increments has modulus one and that every remaining deterministic factor lies in $[0,1]$. Telescoping proves the assertion. Finally, $|e^{iu\cdot(z+n)}-e^{iu\cdot z}|\le|u||n|$ implies the statement about $N$; no measurability or independence requirement on $N$ is needed.
\end{proof}

\section{Telescoping circulations and dimension-dependent cutoffs}\label{ch29:sec:cutoff}

The next lemma applies \cref{ch29:lem:fiber-and-martingale-stein} to the conditional fluctuation kernels. The cutoff $\chi_j$ must vanish near the boundary of the product of balls, and its gradient grows like the square root of the number $D_j$ of fluctuation variables, so the error terms carry a polynomial factor in $D_j$. This factor is harmless because the cutoff radius grows logarithmically in $1/t_j$, so that the probability that the cutoff is active decays faster than any power of the mesh.

\begin{lemma}\label{ch29:lem:current-telescope-and-cutoff}
In the setting of \cref{ch29:def:current-chain}, for every finite $K\ge s$,
\[
 I^{K,s}=T_s+\sum_{j=1}^k\Gamma_j(\widehat\theta_{j-1})(w_j-\bar w_j)+\widetilde N,
\]
where
\[
 T_s=\mathcal I(\widehat\Pi_{k\leftarrow0}\widehat\theta_0),\qquad \widetilde N=\sum_{j=1}^k\bigl\{\Gamma_j(\widehat\theta_{j-1})\bar w_j+Q_j^{\rm Tay}\bigr\}.
\]
All zero-fluctuation continuations lie in the reconstruction domain, and the middle sum is a sum of martingale increments under $\nu_{K,s}$.

There is $s_0<\infty$, depending only on $L$, $\gamma$, $M$, $J$, $n_*$, $\Theta$, the analytic domains and column bounds, the loops, and $\sigma$, and not on the later index $s$, such that for $s\ge s_0$ the following holds at each RG step. The kernel $k_j$ lives on $m_j$ balls in $\R^3$, with $D_j=3m_j\le3C_J(L/a_j)^3$, and $p_j\ge1$, $D_w^2V_j\ge I/2$, and
\[
 \|D_w^2V_j-I\|_{\rm op}\le\vartheta_j\le C\{t_jp_j+t_j^2(1+\mathsf E_{\rm q})\}\le\tfrac12.
\]
There is a smooth function $\chi_j:\Omega_j\to[0,1]$, equal to one on the product of the balls of half the radii and to zero outside the product of the balls of three quarters of the radii, with $|\nabla\chi_j|\le C\sqrt{D_j}/p_j$ and $\nabla\chi_j=0$ on $\{\chi_j=1\}$. The conditional probability that the cutoff is active,
\[
 q_j^{\rm cut}=\Prob\{\chi_j(w_j)<1\mid\mathcal F_{j-1}\},
\]
satisfies $q_j^{\rm cut}\le6m_je^{-p_j^2/192}\le1/2$. Put $\widehat\tau_j=(1+3m_j)(6m_j)^{1/2}e^{-p_j^2/384}$. Let $\Psi_j$ be either $\Gamma_j(\widehat\theta_{j-1})$ or $\Gamma_j(0)$, and let $\xi_j=\Psi_j(w_j-\bar w_j)$ and $S_j=\Psi_j\Psi_j^{\mathsf T}$. Then for every $u\in\R^{3m}$,
\[
 \bigl|\E[(\xi_j-iS_ju)e^{iu\cdot\xi_j}\mid\mathcal F_{j-1}]\bigr|\le\rho_j|u|+\eta_j(1+|u|),
\]
with
\[
 \rho_j\le C_{3m}\vartheta_j\|\Psi_j\|_{\rm op}^2,\qquad \eta_j\le C_{3m}\|\Psi_j\|_{\rm op}(1+\|\Psi_j\|_{\rm op})\widehat\tau_j,
\]
where $C_{3m}$ depends only on $m$, $J$, and the ratios of the radii, and not on $D_j$, $p_j$, or the coarse field. There is a deterministic function $T$ of the mesh such that
\[
 \widehat\tau_j\le T(a_j)\le C\bigl(1+(L/a_j)^3\bigr)(L/a_j)^{3/2}\exp\Bigl\{-\frac{A_{\rm w}^2}{384}\log^2\frac1{M^{(J-1)/2}g_3\sqrt{a_j}}\Bigr\}.
\]
For every $r'>0$ we have $T(h)\le C_{r'}h^{r'}$ as $h\downarrow0$. In particular, with $A_s^{\rm cut}=\sum_{j\ge1}a_j^{-1/2}T(a_j)$ and $\Theta_{\rm cut}(v)=\sup_{0<h\le v}T(h)$,
\[
 \sum_{j=1}^k\omega_j(1+\omega_j)\widehat\tau_j\le C\sqrt\varepsilon\,A_s^{\rm cut}+C_B\Theta_{\rm cut}(\varepsilon)\longrightarrow0\qquad(\varepsilon\downarrow0),
\]
uniformly in $K$, $x$, the lattice offset, and $d_j$, and $A_s^{\rm cut}\le A_{s_0}^{\rm cut}<\infty$. The number of blocks is $m_j=O_{J,L,\gamma}(t_j^{-6})$.
\end{lemma}

\begin{proof}
The decomposition is that of \cref{ch28:lem:top-current-and-caps}, proved in Step 5 of its proof: for $F_j=\mathcal I(\widehat\Pi_{k\leftarrow j}\widehat\theta_j)$ we have $F_0=T_s$, $F_k=I^{K,s}$, and $F_j-F_{j-1}=\Gamma_j(\widehat\theta_{j-1})w_j+Q_j^{\rm Tay}$, since $\widehat\Pi_{k\leftarrow j-1}=\widehat\Pi_{k\leftarrow j}\circ\widehat\Phi_j(\cdot,0)$ on the reconstruction domain, which contains all sampled fields and all zero-fluctuation continuations by \cref{ch28:thm:one-shot-and-source-sum}. The coefficients are $\mathcal F_{j-1}$-measurable and $\bar w_j$ is the conditional mean under the same law, so the middle sum is a martingale.

We next fix the threshold, uniformly for all later coarse indices; all data in the dependence list are fixed before this choice. The largest coupling of each RG step and the cutoff radii satisfy
\begin{equation}\label{ch29:eq:couplings-and-radii}
 t_1(s)=g_3\sqrt{H_s/M},\qquad t_j(s)=t_1(s)B^{-(j-1)/2},\qquad p_j=p_1(s)+\tfrac12A_{\rm w}(j-1)\log B.
\end{equation}
By \cref{ch29:prop:inputs}(1), the kernel $k_j$ lives on $m_j$ balls with radii $p_j\le p_{j,\ell}\le p_j+C_J$ and has the stated Hessian, dimension, and mean bounds. The bound on rows and columns implies the bound on the operator norm, since for a finite matrix $A$
\[
 \|A\|_{\ell^2\to\ell^2}^2\le\Bigl(\sup_i\sum_l|A_{il}|\Bigr)\Bigl(\sup_l\sum_i|A_{il}|\Bigr),
\]
as follows by applying the weighted Cauchy--Schwarz inequality in each row and then summing. The Hessian error therefore tends to zero with $t_jp_j+t_j^2(1+\mathsf E_{\rm q})$. Since $t_1(s)\downarrow0$, one enlargement of $s_0$ enforces $p_j\ge1$ and $\vartheta_j\le1/2$ at every level. The number of blocks satisfies
\[
 m_j\le C_J(L/a_j)^3\le C_{J,L,\gamma}t_j^{-6},\qquad a_j=t_j^2/(\lambda_B^2g_3^2),
\]
with $\lambda_B=M^{(J-1)/2}$, so $6m_je^{-p_j^2/192}\to0$ uniformly over all sufficiently small $t_j$. The same $s_0$ enforces the bound $1/2$ on this quantity and the bound on the means
\begin{equation}\label{ch29:eq:mean-slack}
 |\E[w_{j,\ell}^c\mid\mathcal F_{j-1}]|\le p_j/(16\sqrt3),\qquad1\le c\le3.
\end{equation}
These are restrictions on the coarse side only; the cutoff radii and the maps are not changed.

\paragraph{The cutoff.}
Fix a smooth function $\psi:[0,\infty)\to[0,1]$, equal to one on $[0,1/2]$ and to zero on $[3/4,\infty)$, and set
\[
 \chi_j(w)=\prod_{\ell=1}^{m_j}\psi(|w_\ell|/p_{j,\ell}).
\]
It is smooth, since each factor is constant near $w_\ell=0$, and it has compact support in the interior of the product. The gradient of each factor has norm at most $C/p_j$, so $|\nabla\chi_j|\le C\sqrt{m_j}/p_j\le C\sqrt{D_j}/p_j$, and $\nabla\chi_j$ vanishes wherever $\chi_j=1$. These bounds depend only on $\psi$, not on the number of balls.

\paragraph{The probability that the cutoff is active.}
We use the logarithmic Sobolev inequality $\Ent(f^2)\le4\E|\nabla f|^2$ of \cref{ch29:prop:inputs}(1) on the product itself, by Herbst's argument (see \cite{Ledoux1999}). For a scalar coordinate $F(w)=w_\ell^c$, let $H(\lambda)=\log\E e^{\lambda F}$. Applying the inequality to $f=e^{\lambda F/2}$, we find $\lambda H'(\lambda)-H(\lambda)\le\lambda^2$. Integrating $(H/\lambda)'\le1$ from zero for $\lambda>0$, and applying the same argument to $-F$, we obtain
\[
 \E e^{\lambda(F-\E F)}\le e^{\lambda^2}\quad(\lambda\in\R),\qquad \Prob\{|F-\E F|\ge v\}\le2e^{-v^2/4},
\]
where the tail bound follows by taking $\lambda=v/2$ in $e^{\lambda^2-\lambda v}$ for each of the two tails. If $\chi_j<1$, then some $|w_\ell|>p_{j,\ell}/2\ge p_j/2$, so some coordinate has absolute value larger than $p_j/(2\sqrt3)$. By \eqref{ch29:eq:mean-slack}, its deviation from its conditional mean is at least $p_j/(4\sqrt3)$. A union bound over the $3m_j$ coordinates gives
\begin{equation}\label{ch29:eq:cutoff-probability}
 q_j^{\rm cut}=\Prob\{\chi_j<1\mid\mathcal F_{j-1}\}\le6m_je^{-p_j^2/192}.
\end{equation}

\paragraph{The error terms with the dimension retained.}
We suppress the index $j$ and write $D=3m_j$, $p=p_j$, $q=\zeta\{\chi<1\}\le1/2$, $\Psi=\Psi_j$, and $\zeta$ for the conditional kernel. Both choices of $\Psi$ are linear maps whose rows are fixed once the coarse field is fixed; neither choice changes the law, its mean, the cutoff, or the score vector $\nabla V-(w-\mu)$. The contraction $R_b=(\nabla V-(w-\mu))\cdot\psi_b$ retains its dependence on the chosen row $\psi_b$. The product of balls has diameter at most $C_Jp\sqrt D$, and by convexity the mean $\mu=\E w$ lies in the product. Since $\nabla R_b=(D^2V-I)\psi_b$, with $c_b=R_b(\mu)$ we have
\begin{equation}\label{ch29:eq:score-oscillation}
 \sup_w|R_b(w)-c_b|\le C_J\vartheta p\sqrt D\,|\psi_b|.
\end{equation}
By the Poincaré inequality, $\E|\xi_b|^2\le2|\psi_b|^2$. Further,
\[
 \E|D_{\psi_b}\chi|\le C\sqrt D\,|\psi_b|\,q/p,\qquad \E[(1-\chi)|\xi_b|]\le\sqrt2\,|\psi_b|\sqrt q.
\]
Using \eqref{ch29:eq:cutoff-score-mean}, $\E\chi\ge1/2$, and \eqref{ch29:eq:score-oscillation}, we obtain
\[
 |c_b|\le C_J|\psi_b|\bigl\{\vartheta p\sqrt D+(\sqrt D/p)q+\sqrt q\bigr\}.
\]
Since $\nabla\chi$ vanishes on $\{\chi=1\}$, multiplying the resulting bound on $\sup|R_b|$ by the gradient bound and by $\sqrt q$, and using $p\ge1$ and $\vartheta\le1/2$, we find
\begin{equation}\label{ch29:eq:dimension-score}
 \|R_b\nabla\chi\|_{L^2}\le C_J(1+D)|\psi_b|\sqrt q.
\end{equation}
In particular, $R_b$ is not bounded independently of $D$.

We insert these estimates into \cref{ch29:lem:fiber-and-martingale-stein} with $\kappa=1/2$, and use $|(Su)_b|\le|\psi_b|\|\Psi\|_{\rm op}|u|$ and $(\sum_b|\psi_b|^2)^{1/2}\le\sqrt{3m}\|\Psi\|_{\rm op}$. The Euclidean norm of the vector of errors is at most
\[
 C_{3m}\vartheta\|\Psi\|_{\rm op}^2|u|+C_{3m}\|\Psi\|_{\rm op}(1+\|\Psi\|_{\rm op})(1+D)\sqrt q\,(1+|u|).
\]
All constants may depend on $J$ and the ratios of the radii, but not on $D$, $p$, or the coarse field. By \eqref{ch29:eq:cutoff-probability}, $(1+D)\sqrt q\le\widehat\tau_j$, which gives the stated $\rho_j$ and $\eta_j$.

\paragraph{The deterministic envelope.}
On $0<h\le H_{s_0}/B$ we take
\begin{equation}\label{ch29:eq:tail-envelope}
 T(h)=C\bigl(1+(L/h)^3\bigr)(L/h)^{3/2}\exp\Bigl[-\frac{A_{\rm w}^2}{384}\log^2\frac1{\lambda_Bg_3\sqrt h}\Bigr],
\end{equation}
with one sufficiently large $C$; then $\widehat\tau_j\le T(a_j)$, since $m_j\le C_J(L/a_j)^3$ and $p_j=A_{\rm w}\log(1/(\lambda_Bg_3\sqrt{a_j}))$. This definition uses the mesh itself, not the index $j$ or the coarse index. To verify the decay, let $h_*=H_{s_0}/B$ and $z=\log(h_*/h)\ge0$. The logarithm of the polynomial prefactor is at most $C+(9/2)z$. The exponent is a quadratic polynomial in $z$ with leading coefficient $-A_{\rm w}^2/1536$. For every $r'>0$, subtracting $\log h^{r'}$ adds only $r'z$ and a constant, and the resulting quadratic polynomial is bounded above. This proves $T(h)\le C_{r'}h^{r'}$ and $\Theta_{\rm cut}(v)\to0$, with constants of the stated dependence.

Taking $r'=2$ shows that $\sum_{j\ge1}a_j^{-1/2}T(a_j)<\infty$. For $s\ge s_0$ this series is a tail of the same series along the fixed sequence of meshes, so $A_s^{\rm cut}\le A_{s_0}^{\rm cut}$. Finally $\omega_j\le1$, and
\[
 \sum_{a_j>\varepsilon}\omega_j(1+\omega_j)T(a_j)\le2\sqrt\varepsilon\,A_s^{\rm cut},\qquad \sum_{a_j\le\varepsilon}\omega_j(1+\omega_j)T(a_j)\le\frac{2\Theta_{\rm cut}(\varepsilon)}{1-B^{-1}}.
\]
For the second bound we used that the meshes form a geometric sequence, so that $\sum_{a_j\le\varepsilon}a_j/\varepsilon\le(1-B^{-1})^{-1}$. Truncating either sum at $k$ only decreases it. This proves the summability and uniformity assertions.
\end{proof}

\section{Gaussian approximation of the circulations}\label{ch29:sec:gaussian}

We first record how characteristic-function estimates are converted into estimates in the bounded-Lipschitz distance $\BLdist$, which uses test functions bounded by one with Lipschitz constant at most one. The argument also covers a singular limiting covariance.

\begin{lemma}\label{ch29:lem:smoothing}
Let $P'$ and $P$ be probability measures on $\R^d$, with characteristic functions $\widehat P'(u)=\int e^{iu\cdot z}P'(dz)$ and $\widehat P$. For all $A>0$ and $\delta>0$,
\begin{multline}\label{ch29:eq:smoothing-bound}
 \BLdist(P',P)\le P'\{|z|>A\}+P\{|z|>A\}+4\delta\E|Z_d|\\
 +\frac{|B_{\R^d}(0,A+1)|}{(2\pi)^d}\int_{\R^d}e^{-\delta^2|u|^2/2}|\widehat P'(u)-\widehat P(u)|\,du,
\end{multline}
where $Z_d$ is a standard Gaussian vector in $\R^d$. In particular, if probability measures $P_l$ are uniformly tight and their characteristic functions converge pointwise to that of $P$, then $\BLdist(P_l,P)\to0$. If $d=3m$, the same convergence holds after applying $\mathfrak q(v)=(|v_i|^2/8)_{i=1}^m$, provided the tails of the $P_l$ and of $P$ vanish uniformly as the radius tends to infinity; quantitatively, for every $A>0$,
\begin{equation}\label{ch29:eq:quadratic-truncation}
 \BLdist(\mathfrak q_*P',\mathfrak q_*P)\le\max\{1,A/4\}\BLdist(P',P)+2P'\{|v|>A\}+2P\{|v|>A\}.
\end{equation}
The constants depend only on $d$ and on the chosen radii $A$ and $\delta$.
\end{lemma}

\begin{proof}
Let $f$ satisfy $\|f\|_\infty\le1$ and $\Lip f\le1$, and let $\chi_A(z)=\min\{1,(A+1-|z|)_+\}$ and $h=f\chi_A$. Then $h$ is supported in the ball of radius $A+1$, is bounded by one, and has Lipschitz constant at most two. If $\varphi_\delta$ is the centered Gaussian density with covariance $\delta^2I_d$, then $\|h*\varphi_\delta-h\|_\infty\le2\delta\E|Z_d|$. The Fourier transform of a Gaussian density gives $\varphi_\delta(z)=(2\pi)^{-d}\int e^{iu\cdot z}e^{-\delta^2|u|^2/2}\,du$. Inserting this formula into the convolution and using Fubini's theorem, which is justified since $h$ and the Gaussian in $u$ are integrable, we obtain, with $\widehat h(u)=\int h(z)e^{-iu\cdot z}\,dz$,
\[
 P'(h*\varphi_\delta)-P(h*\varphi_\delta)=(2\pi)^{-d}\int\widehat h(u)e^{-\delta^2|u|^2/2}\bigl(\widehat P'(u)-\widehat P(u)\bigr)\,du.
\]
Since $|\widehat h(u)|\le|B_{\R^d}(0,A+1)|$, the modulus of the right side is at most the last term of \eqref{ch29:eq:smoothing-bound}. Restoring $h$ costs $4\delta\E|Z_d|$, and restoring $f$ costs at most $P'\{|z|>A\}+P\{|z|>A\}$, since $|f-h|\le\one_{\{|z|>A\}}$. The right side does not depend on $f$, which proves \eqref{ch29:eq:smoothing-bound}. Under the hypotheses on $P_l$, dominated convergence (the characteristic functions differ by at most two) shows that the last term tends to zero for fixed $A$ and $\delta$; we then let $A\to\infty$ and $\delta\downarrow0$.

For the quadratic map, let $\pi_A$ be the nearest-point projection onto the closed ball of radius $A$. It is $1$-Lipschitz: for $z,z'\in\R^d$, the inequalities $\langle z-\pi_Az,y-\pi_Az\rangle\le0$ for $y$ in the ball, applied with $y=\pi_Az'$ and symmetrically, give $|\pi_Az-\pi_Az'|^2\le\langle z-z',\pi_Az-\pi_Az'\rangle$. On the ball,
\[
 |\mathfrak q(v)-\mathfrak q(w)|\le\tfrac18(|v|+|w|)|v-w|\le(A/4)|v-w|.
\]
Thus, for a test function $f$ on $\R^m$ bounded by one with Lipschitz constant at most one, the function $f\circ\mathfrak q\circ\pi_A$ is bounded by one and has Lipschitz constant at most $A/4$. Further, $f\circ\mathfrak q$ differs from it only outside the ball, by at most two. This proves \eqref{ch29:eq:quadratic-truncation}. For the convergence, take $P'=P_l$, let $l\to\infty$, and then let $A\to\infty$.
\end{proof}

\begin{theorem}\label{ch29:thm:every-fixed-side-gaussian}
In the setting of \cref{ch29:def:current-chain}, there is an integer $s_0$ such that for every fixed integer $s\ge s_0$,
\[
 \lim_{\varepsilon\downarrow0}\limsup_{K\to\infty}\sup_{x\in\Torus,\,\text{offset}}\BLdist\Bigl(\Law_{\nu_{K,s}}I^{K,s}(\varepsilon,x),\,N(0,\Sigma\otimes I_3)\Bigr)=0,
\]
where $\Sigma$ is the covariance of \cref{ch28:def:closed-current-target}; it may be singular. The underlying estimates hold for every $K\ge s$, $1\le j\le K-s$, and $a\le\varepsilon\le\varepsilon_0(s)$, where one may take $\varepsilon_0(s)\le\min\{cH_s,\varepsilon_{\rm loop},c/g_3^2\}$. The constants in the bounds on the coefficients, on the variation of the covariance, and on the conditional remainders can be chosen independently of $s\ge s_0$. More explicitly, let $\kappa_*=-\log\alpha_*/\log B$, which exceeds $1/2$ since $\alpha_*<B^{-1/2}$, and let
\[
 \Psi_\kappa(u)=\begin{cases}u^\kappa,&\kappa<1,\\ u(1+|\log u|),&\kappa=1,\\ u,&\kappa>1,\end{cases}\qquad0<u\le1.
\]
Then the variation of the coefficients and the remainder satisfy
\[
 \sum_j\|\widehat\theta_{j-1}\|_\infty\omega_j^2\le Cr\Psi_{\kappa_*}(\varepsilon/H_s)+C\sqrt\eta\,[1+|\log\eta|],
\]
\[
 \E|\widetilde N|+|T_s|\le\frac{Cr}{g_3H_s}\sqrt\varepsilon+Cg_3D_s\sqrt\varepsilon+C\sqrt\eta\,[1+|\log\eta|]^2,
\]
where $D_s=C\{r/(1-\alpha_*)+g_3\sqrt{H_s}(p_1(s)+1)\}$ and $\sup_{s\ge s_0}D_s<\infty$. The coarse-field term may grow like $H_s^{-1}$, $\varepsilon_0(s)$ may decrease with $s$, and $s$ is fixed before both limits.
\end{theorem}

\begin{proof}
We first sum the one-step bounds over the scales (Steps 1--3), then replace the coefficients by their values at the zero field (Step 4), then bound the characteristic functions (Step 5), and finally pass to the bounded-Lipschitz distance (Step 6).

\paragraph{Step 0: the threshold.}
We take the threshold of \cref{ch29:lem:current-telescope-and-cutoff} and enlarge it, if necessary, to that of \cref{ch29:prop:inputs}. All constants in the coefficient, potential-derivative, and conditional variance bounds are independent of the later $s$. Indeed, the maps for coarse index $s$ are those of the fixed sequence at the absolute levels $s+j$, with recursion indices $J(K-s-j)$, and the output class is that of \cref{ch29:rem:fixed-current-output}. We use only the mean and variance bounds of \cref{ch29:prop:inputs}(3); the local bound \eqref{ch28:eq:rooted-score-Ltwo} is not needed. The domain and zero-fluctuation statements come from \cref{ch28:thm:one-shot-and-source-sum}. The law of the coarse field may depend on $s$; since every estimate holds for every coarse field, no comparison of these laws is needed. We take the range of $\varepsilon$ in the statement, shrinking $c$ if necessary so that $\eta<1$ and $p(\varepsilon)=A_{\rm w}\log(1/(\lambda_Bg_3\sqrt\varepsilon))\ge1$; this is possible with $c$ depending only on $M$, $J$, and $A_{\rm w}$.

\paragraph{Step 1: sums over the scales.}
Since the meshes $a_j$ decrease by the ratio $B$, splitting at $a_j=\varepsilon$ gives
\begin{equation}\label{ch29:eq:row-square-sum}
 \sum_{j=1}^k\omega_j^2\le\frac1{1-B^{-1}}+\frac1{1-B^{-2}}=C_B^{(2)}.
\end{equation}
For $a_j>\varepsilon$ the summands are $\varepsilon/a_j$, and reading them from the last coarse scale backward bounds their sum by the first geometric series; for $a_j\le\varepsilon$ they are $a_j^2/\varepsilon^2$, bounded by the second series. The estimate holds also if either part is empty. For $h\le\varepsilon$ write
\[
 p(h)=p(\varepsilon)+\tfrac12A_{\rm w}\log(\varepsilon/h),
\]
so that $p_j=p(a_j)$. For each fixed $v>0$, geometric summation gives
\begin{equation}\label{ch29:eq:log-geometric}
 \sum_{a_j\le\varepsilon}(a_j/\varepsilon)^v(1+p(a_j))\le C_{B,v,A_{\rm w}}(1+p(\varepsilon)).
\end{equation}
Indeed, the first ratio $z=a_{j_0}/\varepsilon\le1$ need not be one, and the sum is at most $z^v\sum_{l\ge0}B^{-vl}[1+p(\varepsilon)+(A_{\rm w}/2)(\log(1/z)+l\log B)]$; we use $z^v\le1$, $\sup_{0<z\le1}z^v\log(1/z)<\infty$, and the convergence of $\sum_lB^{-vl}$ and $\sum_llB^{-vl}$. For $a_j>\varepsilon$ we have $p(a_j)\le p(\varepsilon)$ and $\sum_{a_j>\varepsilon}a_j^{-1/2}\le C_B\varepsilon^{-1/2}$. It follows that
\begin{equation}\label{ch29:eq:small-variation-sum}
 g_3\sum_j\sqrt{a_j}(1+p_j)\omega_j^2\le Cg_3\sqrt\varepsilon\,(1+p(\varepsilon))\le C\sqrt\eta\,(1+|\log\eta|),
\end{equation}
where on the fine scales we used \eqref{ch29:eq:log-geometric} with $v=5/2$, and on the coarse scales the sum of inverse square roots. Here and below the constants may depend on $\gamma$ and on $H_{s_0}$, but not on the later $s$. Since $p_j\ge1$ and $t_j\le t_1(s_0)$, the Hessian error satisfies $\vartheta_j\le Cg_3\sqrt{a_j}(1+p_j)$. Thus
\begin{equation}\label{ch29:eq:main-stein-sum}
 \sum_j\vartheta_j\omega_j^2\le C\sqrt\eta\,(1+|\log\eta|).
\end{equation}

\paragraph{Step 2: the variation of the coefficients.}
We write $b_j=\|\widehat\theta_j\|_\infty$. The bound of \cref{ch29:prop:inputs}(4) is pathwise, with a coefficient independent of $H_s$ and of all later $s\ge s_0$; we use this uniform coefficient rather than a bound with a constant depending on $H_s$. Its conditions hold here: all fields and zero-fluctuation continuations lie in the reconstruction domain, and $t_1(s)\le t_1(s_0)$ satisfies the required upper bound for every later $s$. With $b_0\le r$, it implies
\begin{equation}\label{ch29:eq:cap-in-current-units}
 b_{j-1}\le C\bigl\{r(a_j/H_s)^{\kappa_*}+g_3\sqrt{a_j}(1+p_j)\bigr\},\qquad1\le j\le k.
\end{equation}
For $j\ge2$ we used $a_{j-1}=Ba_j$, $p_{j-1}\le p_j$, and $\alpha_*^{j-1}=\alpha_*^{-1}(a_j/H_s)^{\kappa_*}$; for $j=1$ we used $b_0\le r$ and absorbed $\alpha_*^{-1}$ into $C$. The deterministic part of the weighted sum $\sum_jb_{j-1}\omega_j^2$ over the coarse scales is
\[
 Cr\varepsilon H_s^{-\kappa_*}\sum_{a_j>\varepsilon}a_j^{\kappa_*-1}.
\]
If $\kappa_*<1$, summing from the last coarse mesh bounds this by $Cr(\varepsilon/H_s)^{\kappa_*}$. If $\kappa_*=1$, every summand is one and there are at most $C_B(1+\log(H_s/\varepsilon))$ of them, which gives the logarithmic case of $\Psi_{\kappa_*}$; this case cannot be bounded by $C\varepsilon/H_s$. If $\kappa_*>1$, summing from the largest mesh bounds it by $Cr\varepsilon/H_s$. On the fine scales the sum is
\[
 CrH_s^{-\kappa_*}\varepsilon^{-2}\sum_{a_j\le\varepsilon}a_j^{\kappa_*+2}\le Cr(\varepsilon/H_s)^{\kappa_*}.
\]
In all three cases this is bounded by $Cr\Psi_{\kappa_*}(\varepsilon/H_s)$. For the fluctuation part of \eqref{ch29:eq:cap-in-current-units} we use \eqref{ch29:eq:small-variation-sum}. This proves, pathwise, the first estimate of the theorem:
\begin{equation}\label{ch29:eq:background-sum}
 \sum_jb_{j-1}\omega_j^2\le Cr\Psi_{\kappa_*}(\varepsilon/H_s)+C\sqrt\eta\,(1+|\log\eta|).
\end{equation}

\paragraph{Step 3: the remainder.}
Let $\mathcal D_j=Q_j^{\rm Tay}-\E[Q_j^{\rm Tay}\mid\mathcal F_{j-1}]$. By the conditional mean and variance bounds of \cref{ch29:prop:inputs}(3), the tower property, $\E|\mathcal D_j|\le(\E|\mathcal D_j|^2)^{1/2}$, and the triangle inequality, we have, without any independence,
\begin{equation}\label{ch29:eq:averaged-remainder}
 \E|\widetilde N|\le C\sum_jt_j\,\E b_{j-1}\sqrt{\varepsilon/a_j}+C\sum_jt_jp_j\omega_j.
\end{equation}
In the first sum we apply the pathwise bound inside the expectation:
\[
 \sum_jt_j\,\E b_{j-1}\sqrt{\varepsilon/a_j}=\lambda_Bg_3\sqrt\varepsilon\,\E\Bigl[\sum_jb_{j-1}\Bigr]\le\lambda_Bg_3\sqrt\varepsilon\,D_s.
\]
On the fine scales the second sum is $\lambda_Bg_3\varepsilon^{-1}\sum_ja_j^{3/2}p_j$, which is at most $C\sqrt\eta(1+p(\varepsilon))$ by \eqref{ch29:eq:log-geometric}. On the coarse scales each term is $\lambda_B\sqrt\eta\,p_j$; there are at most $C_B[1+\log(H_{s_0}/\varepsilon)]$ such scales, and each $p_j\le p(\varepsilon)$. For fixed $g_3$ and $H_{s_0}$ both factors are at most $C(1+|\log\eta|)$. Adding the bound on $T_s$ from \cref{ch29:prop:inputs}(4), we obtain
\begin{equation}\label{ch29:eq:nonmartingale-bound}
 \E|\widetilde N|+\sup_{\|\widehat\theta_0\|_\infty\le r}|T_s|\le\frac{Cr}{g_3H_s}\sqrt\varepsilon+Cg_3D_s\sqrt\varepsilon+C\sqrt\eta\,(1+|\log\eta|)^2,
\end{equation}
which is also the estimate of \cref{ch28:lem:top-current-and-caps}. The quantity $D_s$ is the sum of the bounds on $b_{j-1}$, with a coefficient independent of $s$, and $\sup_{s\ge s_0}D_s<\infty$ follows from \eqref{ch29:eq:couplings-and-radii}: $p_1(s)$ grows linearly in $s$, and $\sqrt{H_s}$ decreases by the factor $B^{-1/2}$ at each increment of $s$.

\paragraph{Step 4: coefficients at the zero field.}
We now replace the coefficient matrices by their values at the zero field, keeping the centered fluctuation variables $e_j=w_j-\bar w_j$ of the conditioned measure. Let
\[
 M_k=\sum_j\Gamma_j(\widehat\theta_{j-1})e_j,\qquad M_k^0=\sum_j\Gamma_j(0)e_j,\qquad S_j^0=\Gamma_j(0)\Gamma_j(0)^{\mathsf T}.
\]
The reconstruction domain gives a fixed deterministic bound $b_j\le b_{\max}<\infty$. By the conditional Poincaré inequality and the bound on $\Gamma_j(\theta)-\Gamma_j(0)$ in \cref{ch29:prop:inputs}(2), we have
\[
 \E\bigl[|(\Gamma_j(\widehat\theta_{j-1})-\Gamma_j(0))e_j|^2\bigm|\mathcal F_{j-1}\bigr]\le C_{3m}b_{j-1}^2\omega_j^2.
\]
Since these differences are martingale increments for the same measure, conditioning on the earlier variables makes all cross terms vanish. With \eqref{ch29:eq:background-sum} we obtain
\begin{equation}\label{ch29:eq:flat-row-error}
 \E|M_k-M_k^0|^2\le C_{3m}\sum_j\E b_{j-1}^2\omega_j^2\le C_{3m}b_{\max}\bigl\{Cr\Psi_{\kappa_*}(\varepsilon/H_s)+C\sqrt\eta\,(1+|\log\eta|)\bigr\}\longrightarrow0,
\end{equation}
uniformly in $K$ at fixed $s$.

\paragraph{Step 5: characteristic functions.}
We apply \cref{ch29:lem:current-telescope-and-cutoff} with $\Psi_j=\Gamma_j(0)$, under the same conditional kernels at the coarse fields $\widehat\theta_{j-1}$; the kernel at the zero field is not used. The bound $\|\Gamma_j(0)\|_{\rm op}\le C\omega_j$ implies the deterministic bounds
\[
 \rho_j^0\le C\vartheta_j\omega_j^2,\qquad \eta_j^0\le C\omega_j(1+\omega_j)\widehat\tau_j,
\]
whose sums tend to zero by \eqref{ch29:eq:main-stein-sum} and \cref{ch29:lem:current-telescope-and-cutoff}. \Cref{ch29:lem:characteristic-telescope} with $q=0$, followed by \eqref{ch29:eq:flat-row-error} and \eqref{ch29:eq:nonmartingale-bound}, bounds the error in the characteristic function of the circulation by
\begin{equation}\label{ch29:eq:deterministic-current-error}
\begin{split}
 \Bigl|\E e^{iu\cdot I^{K,s}}-e^{-u^{\mathsf T}(\Sigma\otimes I_3)u/2}\Bigr|&\le|u|\Bigl\{\E|T_s+\widetilde N|+(\E|M_k-M_k^0|^2)^{1/2}\Bigr\}\\
 &\quad+\sum_j\Bigl\{\tfrac12\rho_j^0|u|^2+\eta_j^0|u|(1+|u|)\Bigr\}\\
 &\quad+\tfrac12|u|^2\Bigl\|\sum_jS_j^0-\Sigma\otimes I_3\Bigr\|_{\rm op}.
\end{split}
\end{equation}
In the last term we used $|e^{-x}-e^{-y}|\le|x-y|$ for $x,y\ge0$. The last term is deterministic. By \cref{ch29:prop:inputs}(5),
\[
 \sum_jS_j^0=C^{a,\varepsilon,L}\otimes I_3-C^{\rm ret}_{s,a,\varepsilon},\qquad\|C^{\rm ret}_{s,a,\varepsilon}\|\le Cn_s^2\varepsilon/H_s,
\]
and the first covariance converges to $C^{\varepsilon,L}\otimes I_3$ as $K\to\infty$ and then to $\Sigma\otimes I_3$ as $\varepsilon\downarrow0$, uniformly in $x$ and the lattice offset. This identification concerns the linearization of the reconstruction at the origin and the linearized coarse field; the nonlinear reconstruction is never conditioned to have zero coarse field. At each fixed $s$, every term on the right of \eqref{ch29:eq:deterministic-current-error} therefore vanishes in the stated iterated limit, uniformly in $x$ and the lattice offset. In particular,
\begin{equation}\label{ch29:eq:current-characteristic-limit}
 \lim_{\varepsilon\downarrow0}\limsup_{K\to\infty}\sup_{x,\,\text{offset}}\Bigl|\E e^{iu\cdot I^{K,s}}-e^{-u^{\mathsf T}(\Sigma\otimes I_3)u/2}\Bigr|=0.
\end{equation}
No random covariance and no compensated exponential is needed.

\paragraph{Step 6: the bounded-Lipschitz distance.}
By the conditional Poincaré inequality, we have $\E[|\Gamma_j(0)e_j|^2\mid\mathcal F_{j-1}]\le2\tr S_j^0$, and orthogonality together with \eqref{ch29:eq:row-square-sum} gives $\E|M_k^0|^2\le C_{3m}$. With \eqref{ch29:eq:flat-row-error} and \eqref{ch29:eq:nonmartingale-bound}, this gives a bound on $\E|I^{K,s}|$ that is uniform in $K$, $x$, the lattice offset, and $\varepsilon$ in a sufficiently small range at the fixed $s$; by Markov's inequality the tails of $I^{K,s}$ vanish uniformly. We apply \eqref{ch29:eq:smoothing-bound} with $P'=\Law_{\nu_{K,s}}I^{K,s}$ and $P=N(0,\Sigma\otimes I_3)$. Its last term is bounded by the integral against $e^{-\delta^2|u|^2/2}$ of $\min\{2,\mathcal E_{K,\varepsilon,s}(u)\}$, where $\mathcal E_{K,\varepsilon,s}$ is a deterministic bound on the right side of \eqref{ch29:eq:deterministic-current-error}, uniform in $x$ and the lattice offset. Such a bound is obtained by using \eqref{ch29:eq:nonmartingale-bound}, \eqref{ch29:eq:flat-row-error}, the bounds in Step~5 on $\rho_j^0$ and $\eta_j^0$, and the uniform covariance convergence at the end of that step. We choose it to be a polynomial in $|u|$ with nonnegative deterministic coefficients supplied by these bounds. For each fixed $u$, it tends to zero in the iterated upper-limit sense $K\to\infty$, then $\varepsilon\downarrow0$. The integrand is bounded by the integrable function $2e^{-\delta^2|u|^2/2}$; the dominated upper-limit inequality followed by dominated convergence therefore makes the integral vanish in that iterated limit, for fixed $A$ and $\delta$. Letting then $A\to\infty$ and $\delta\downarrow0$ proves the theorem, also for singular $\Sigma$. The dependence on $s$ of the coarse-field constant and of the range of $\varepsilon$ is exactly the one in the statement; no choice of $s$ depending on $\varepsilon$ has been made.
\end{proof}

\begin{remark}\label{ch29:rem:fixed-coupling-scope}
\Cref{ch29:lem:fiber-and-martingale-stein,ch29:lem:characteristic-telescope} are abstract finite-dimensional statements. Their application to the circulations fixes the coupling $\gamma>0$ before $s_0$ is chosen, and gives estimates with the dependence described in item (5) of \cref{ch01:conv:constants}; it does not give constants uniform as $\gamma\to0$ at a fixed side, as would be needed for item (6). The proof of \cref{ch29:thm:every-fixed-side-gaussian} uses no tightness of the linear and quadratic flow data; these enter in \cref{ch29:lem:actual-flow-trace-reduction} and in the passage to the continuum measure.
\end{remark}

The same proof applies conditionally on the first $q$ RG steps, with error bounds that do not depend on the values of these steps. This uniformity is what makes the asymptotic independence in \cref{ch29:sec:macroscopic} possible; it does not follow from \cref{ch29:thm:every-fixed-side-gaussian} itself.

\begin{lemma}\label{ch29:lem:fixed-prefix-current-mixing}
In the setting of \cref{ch29:def:current-chain}, fix $s\ge s_0$. Write $\|h\|_{\rm BL}=\max\{\|h\|_\infty,\Lip h\}$. Fix an integer $q\ge0$, and for $K-s\ge q$ let $\mathcal F_q=\sigma(\widehat\theta_0,w_1,\dots,w_q)$ be the $\sigma$-field generated by the coarse field and the fluctuation variables of the first $q$ RG steps. Let $C\sim N(0,\Sigma\otimes I_3)$ and $\mathfrak q(v)=(|v_i|^2/8)_{i=1}^m$. Regular conditional probabilities can be chosen so that
\begin{equation}\label{ch29:eq:conditional-prefix-gaussian}
 \lim_{\varepsilon\downarrow0}\limsup_{K\to\infty}\sup_{x,\,\text{offset}}\operatorname*{ess\,sup}_{\nu_{K,s}}\BLdist\Bigl(\Law\bigl(I^{K,s}(\varepsilon,x)\bigm|\mathcal F_q\bigr),\Law(C)\Bigr)=0.
\end{equation}
The same holds with $I^{K,s}$ and $C$ replaced by $\mathfrak q(I^{K,s})$ and $\mathfrak q(C)$. In particular, if $|B_{K,q}|\le1$ is any real $\mathcal F_q$-measurable random variable, then
\begin{equation}\label{ch29:eq:prefix-bounded-multiplier}
 \lim_{\varepsilon\downarrow0}\limsup_{K\to\infty}\sup_{x,\,\text{offset}}\sup_{\|f\|_{\rm BL}\le1}\Bigl|\E_{\nu_{K,s}}\bigl[f(\mathfrak q(I^{K,s}))B_{K,q}\bigr]-\E f(\mathfrak q(C))\,\E_{\nu_{K,s}}B_{K,q}\Bigr|=0.
\end{equation}
The constants may depend on $s$ and $q$ and otherwise have the dependence of item (5) of \cref{ch01:conv:constants}. The variable $B_{K,q}$ may depend on $K$, and no regularity in the values of the first $q$ steps is required. Nothing is asserted uniformly in $q$.
\end{lemma}

\begin{proof}
We follow the proof of \cref{ch29:thm:every-fixed-side-gaussian} conditionally on $\mathcal F_q$, and check that every error bound is deterministic and does not depend on the values of the first $q$ steps.

\paragraph{Step 1: the decomposition after $q$ steps.}
Since all spaces of coarse fields and fluctuation variables are finite-dimensional compact metric spaces, the explicit normalized kernels give regular conditional probabilities. Fix a realization of the first $q$ steps. By \cref{ch29:prop:inputs}(1), the later conditional kernels are the same kernels as before conditioning, since the restrictions at coarser scales do not alter them once their coarse field is fixed. Every such field lies in the reconstruction domain and satisfies $e^{\widehat\theta_{j-1}}\in B_r$, as noted in \cref{ch28:sec:setting}. The maps at the absolute levels $s+q+1,\dots,K$ are the same reconstruction maps, with the same recursion indices. By \cref{ch28:thm:one-shot-and-source-sum}, every zero-fluctuation continuation is defined. Thus the decomposition starting at $q$ is
\[
 I^{K,s}=T_q+\sum_{j=q+1}^{K-s}\Gamma_j(\widehat\theta_{j-1})(w_j-\bar w_j)+N_q,
\]
where
\[
 T_q=\mathcal I\bigl(\widehat\Pi_{K-s\leftarrow q}\widehat\theta_q\bigr),\qquad N_q=\sum_{j=q+1}^{K-s}\bigl\{\Gamma_j(\widehat\theta_{j-1})\bar w_j+Q_j^{\rm Tay}\bigr\},
\]
and $\bar w_j$ is still the conditional mean under the conditioned Wilson measure. This is a restriction of the same telescoping sum, with no change of measure.

\paragraph{Step 2: bounds uniform in the first $q$ steps.}
The field $\widehat{\mathcal E}_q^a$ of \cref{ch28:thm:one-shot-and-source-sum} vanishes at zero and has bounded derivative on the reconstruction domain, so $\|\widehat{\mathcal E}_q^a(\widehat\theta_q)\|_\infty\le Cb_{\max}$. By its identity for circulations, the contraction of the heat semigroup, and the length bound, we have, with $a_q=H_{s+q}$,
\[
 |T_q|\le\frac{Cb_{\max}}{g_3a_q}\sqrt\varepsilon.
\]
Here $b_{\max}$ is the fixed bound for the reconstruction domain. We keep the pathwise bounds of \cref{ch29:prop:inputs}(4) and \eqref{ch29:eq:background-sum}, which hold after conditioning as well; they are not restarted at $\widehat\theta_q$. Using the mean and variance bounds of \cref{ch29:prop:inputs}(3), which hold for every coarse field, and the tower property, we obtain
\[
 \E[|N_q|\mid\mathcal F_q]\le Cg_3D_s\sqrt\varepsilon+C\sum_{j>q}t_jp_j\omega_j\le Cg_3D_s\sqrt\varepsilon+C\sqrt\eta\,(1+|\log\eta|)^2.
\]
For the means we used $t_j\sqrt{\varepsilon/a_j}=\lambda_Bg_3\sqrt\varepsilon$ and the deterministic bound on $\sum_jb_{j-1}$; for the centered part, the conditional variance and the conditional Cauchy--Schwarz inequality. These bounds vanish at fixed $s$ and $q$ and do not depend on the values of the first $q$ steps. The cutoff estimates of \cref{ch29:lem:current-telescope-and-cutoff} hold at every later coarse field. For the replacement of the coefficients by their values at the zero field, we set
\[
 B_{s,\varepsilon}=Cr\Psi_{\kappa_*}(\varepsilon/H_s)+C\sqrt\eta\,(1+|\log\eta|).
\]
By the conditional Poincaré inequality and the orthogonality of martingale increments, we have
\begin{align*}
 \E\Bigl[\Bigl|\sum_{j>q}\bigl(\Gamma_j(\widehat\theta_{j-1})-\Gamma_j(0)\bigr)(w_j-\bar w_j)\Bigr|^2\Bigm|\mathcal F_q\Bigr]
 &\le C\,\E\Bigl[\sum_{j>q}b_{j-1}^2\omega_j^2\Bigm|\mathcal F_q\Bigr]\\
 &\le Cb_{\max}B_{s,\varepsilon}.
\end{align*}
The last inequality follows from the pathwise bound \eqref{ch29:eq:background-sum}, which holds on every sample path; its right side is deterministic and tends to zero at fixed $s$. \Cref{ch29:lem:characteristic-telescope} applies to this tail of the sum.

\paragraph{Step 3: the covariance of the tail.}
The coefficients $\Gamma_j(0)$ for $j>q$ are exactly the coefficients at the zero field for the coarse index $s+q$, since their defining maps are the same restrictions of the fixed family. By \cref{ch28:thm:maxwell-calibration} at index $s+q$,
\[
 \sum_{j>q}\Gamma_j(0)\Gamma_j(0)^{\mathsf T}=C^{a,\varepsilon,L}\otimes I_3-C^{\rm ret}_{s+q,a,\varepsilon},\qquad \|C^{\rm ret}_{s+q,a,\varepsilon}\|\le Cn_{s+q}^2\varepsilon/H_{s+q},
\]
and by \cref{ch28:lem:free-current-covariance} the first term has the same limit $\Sigma\otimes I_3$. For every $u$, the conditional error in the characteristic function is therefore bounded almost surely by the sum of these deterministic remainder, coefficient, cutoff, and covariance errors, as in \eqref{ch29:eq:deterministic-current-error}. This bound does not depend on the first $q$ steps, and it vanishes in the stated order at fixed $s$ and $q$. The factors $1/a_q$ and $n_{s+q}^2/H_{s+q}$ grow with $q$, which is why $q$ is fixed before the limits.

\paragraph{Step 4: conditional laws.}
By the conditional Poincaré inequality, the conditional second moment of the tail $\sum_{j>q}\Gamma_j(0)(w_j-\bar w_j)$ also has a deterministic bound, and the conditional first-moment bounds of Step 2 then give uniform conditional tails for $I^{K,s}$. We apply \eqref{ch29:eq:smoothing-bound} to these conditional laws: its Fourier integral is bounded by the same deterministic envelope for the characteristic functions, and its truncation terms by these conditional tails. Choosing one null set for all rational $u$ and using the continuity of each conditional characteristic function, we obtain an almost sure bound that does not depend on the version of the conditional law or on the test function. This proves \eqref{ch29:eq:conditional-prefix-gaussian}.

\paragraph{Step 5: the quadratic map.}
By \eqref{ch29:eq:quadratic-truncation} applied to the conditional laws, with the projection onto a ball of radius $A$ on which $\mathfrak q$ has Lipschitz constant at most $A/4$, and with the conditional tails outside the ball vanishing uniformly as $A\to\infty$, the statement for $\mathfrak q(I^{K,s})$ follows; we let $K\to\infty$ and $\varepsilon\downarrow0$ before $A\to\infty$. Multiplying by $B_{K,q}$ and using the tower property proves \eqref{ch29:eq:prefix-bounded-multiplier}.
\end{proof}

\section{Wilson flow and removal of the conditioning}\label{ch29:sec:flow}

We now compare the normalized Wilson-loop deficits of the flowed fine configuration with the squared circulations, and remove the conditioning on the small-field event. The comparison has two parts. The first is an expansion of the trace of a product of $\SU$ matrices to second order, with a remainder controlled by the total variation and independent of the number of links. The second is the local theory of the Wilson flow of \cref{ch21:thm:enhanced-local-flow}, which writes the flowed field as the linear heat evolution plus the quadratic Picard term plus a smaller remainder. The Wilson flow is the one introduced by Lüscher \cite{Luscher2010WilsonFlow}, with time measured in physical units as in \cref{s2:model}.

\begin{lemma}\label{ch29:lem:actual-flow-trace-reduction}
The following statements hold.
\begin{enumerate}
\item For every finite sequence $v_e\in\R^3$, with $D=\sum_e|v_e|$ and $Y=\sum_ev_e$, and every $s'>0$,
\[
 \Bigl|\frac{1-\tfrac12\tr\prod_ee^{s'v_e^a\tau_a}}{(s')^2}-\frac{|Y|^2}8\Bigr|\le\frac{s'D^3}{48}e^{s'D/2}.
\]
The same bound holds for an ordered exponential along a path of finite length, with $D$ the total variation of the integrated coefficient. The bound does not depend on the number of links.
\item Fix $1/2<\alpflow<2/3$ and a horizon $T_0>0$, and put $\betflow=\alpflow-1/2$ and $\kapflow=1-3\alpflow/2$. For the reconstruction of \cref{ch29:def:current-chain}, let $\mathfrak x=\Heat{\cdot}{a}A^{K,s}$ be the linear heat evolution of the initial potential $A^{K,s}=a^{-1}\widehat\theta_k$, let $\mathfrak y=\Duhamel a(\mathfrak x,\mathfrak x)$ be its quadratic Picard term, and let $\mathcal B_{K,s}=\Xnorm{\alpflow}a(\mathfrak x)+\Ynorm{\alpflow}a(\mathfrak y)$ be the norm of the linear and quadratic flow data of \cref{ch01:def:enhancement}. For every $R<\infty$ there are $T_R\le T_0$, $a_R>0$, $\varepsilon_R>0$, and $C_R$ such that, on $\{\mathcal B_{K,s}\le R\}$ and for $a\le\varepsilon\le\varepsilon_R$, $a\le a_R$, and $\sigma\varepsilon^2<T_R$, the representative $A_{\rm fl}$ of the Wilson flow in the damping gauge of \cref{ch21:thm:enhanced-local-flow} satisfies
\[
 A_{\rm fl}=\mathfrak x+\mathfrak y+v,\qquad \|v(t)\|_\infty\le C_R(t+a^2)^{\kapflow}.
\]
Write $Y_i=(a/\sqrt\eta)\sum_{e\in\ell_{i,\varepsilon,a,x}}\operatorname{sgn}(e)A_{{\rm fl},e}(\sigma\varepsilon^2)$ and $D_i=(a/\sqrt\eta)\sum_{e\in\ell_{i,\varepsilon,a,x}}|A_{{\rm fl},e}(\sigma\varepsilon^2)|$. Then, uniformly in $x$, the lattice offset, $K$, and $s$, whenever the same radius and domains apply,
\[
 \max_i|Y_i-I_i^{K,s}|\le C_R\varepsilon^{3/2-2\alpflow},\qquad \max_i\bigl(D_i+|I_i^{K,s}|\bigr)\le C_R\varepsilon^{-\betflow},
\]
\[
 \max_i\Bigl|\frac{1-\tfrac12\tr\Hol_{\ell_{i,\varepsilon,a,x}}\Flowlat{N_K}_{\sigma\varepsilon^2}U}{\eta}-\frac{|I_i^{K,s}|^2}8\Bigr|\le C_R\varepsilon^{2-3\alpflow}.
\]
The representative stays in the logarithmic chart on the whole time interval:
\[
 a\sup_{t\le T_R}\|A_{\rm fl}(t)\|_\infty\le C_R\bigl\{a^{1-\alpflow}+a^{2-2\alpflow}+a(T_R+a^2)^{\kapflow}\bigr\}\longrightarrow0\qquad(a\to0).
\]
\item Enlarge $s_0$ so that $n_{s_0}$ also satisfies the requirement on the coarse side in \cref{ch25:lem:finite-ceiling-finite-mesh-estimates} for the interval $\{\gamma\}$, the horizon $T_0$, and the exponent $\alpflow$. For each fixed $s\ge s_0$, $\rho_s(R)=\sup_{K\ge s}\nu_{K,s}\{\mathcal B_{K,s}>R\}\to0$ as $R\to\infty$. Let
\[
 Z_{\varepsilon,K}=\Bigl(\frac{1-\tfrac12\tr\Hol_{\ell_{i,\varepsilon,a,x}}\Flowlat{N_K}_{\sigma\varepsilon^2}U}{\eta}\Bigr)_{i=1}^m
\]
be the vector of normalized Wilson-loop deficits on the fine lattice, and $\mathfrak q(I)=(|I_i|^2/8)_{i=1}^m$. For $a\le a_R$, $a\le\varepsilon\le\min\{\varepsilon_R,\varepsilon_0(s)\}$, and $\sigma\varepsilon^2<T_R$, every $f:\R^m\to\R$ with $\|f\|_\infty\le1$ and $\Lip f\le1$ satisfies
\[
 \bigl|\E_{\mu_{N_K,\gamma}}f(Z_{\varepsilon,K})-\E_{\nu_{K,s}}f(\mathfrak q(I^{K,s}))\bigr|\le2\mu_{N_K,\gamma}(S_{N_K,n_s,\gamma}^c)+2\rho_s(R)+C_R\varepsilon^{2-3\alpflow}.
\]
\end{enumerate}
The constants have the dependence described in items (5) and (7) of \cref{ch01:conv:constants}, with additional dependence on $R$, $T_0$, and $\alpflow$. No expectation of an unbounded function is transferred between the two measures.
\end{lemma}

\begin{proof}
Part (1) is an algebraic expansion (Step 1). Part (2) follows from the local theory of the Wilson flow and part (1) (Steps 2--4), and part (3) combines part (2) with the tightness of the flow data and \cref{ch02:lem:bounded-transfer} (Step 5).

\paragraph{Step 1: the trace expansion.}
Let $B_e=v_e^a\tau_a$. Then $\|B_e\|_{\rm op}=|v_e|/2$, and $|\tr T|/2\le\|T\|_{\rm op}$ for every $2\times2$ matrix $T$. In the product of the exponential series, the sum of the norms of all terms that are homogeneous of degree $p$ is at most
\[
 \sum_{\sum_ep_e=p}\prod_e\frac{(s'|v_e|/2)^{p_e}}{p_e!}=\frac{(s'D/2)^p}{p!},
\]
by the multinomial identity; this bound has no constant depending on the number of links. The trace of the term of degree one vanishes. The identity $\tr(B_eB_f)/2=-v_e\cdot v_f/4$ gives the half-trace of the terms of degree two,
\[
 -\frac{(s')^2}8\sum_e|v_e|^2-\frac{(s')^2}4\sum_{e<f}v_e\cdot v_f=-\frac{(s')^2}8|Y|^2.
\]
The norms of all terms of degree at least three sum to at most $(s'D/2)^3e^{s'D/2}/6$. Dividing by $(s')^2$ gives the first assertion. For an integrable connection coefficient along a path of finite length, the term of degree $p$ of the ordered exponential series has norm at most $(s'D/2)^p/p!$, since the ordered integral is bounded by $1/p!$ times the integral of the symmetric product of the absolute coefficients. The linear term has trace zero, and the half-trace of the quadratic term is $-(s')^2|\int v|^2/8$, since the dot product is symmetric on the two ordered halves of the square. The same remainder bound therefore proves the assertion for ordered exponentials, with $D=\int|v|$.

\paragraph{Step 2: the flow.}
Fix $R$, $T_0$, and $\alpflow$, and abbreviate $\alpha=\alpflow$, $\beta=\betflow=\alpha-1/2$, and $\kappa=\kapflow=1-3\alpha/2$. The event $\{\mathcal B_{K,s}\le R\}$ controls exactly the linear heat evolution, the quadratic Picard term, and all first differences required in \cref{ch21:thm:enhanced-local-flow}. Indeed, the linear part is $\Heat{\cdot}{a}A^{K,s}$, and the quadratic part is the ordered quadratic term of the damped Wilson equation on the same fine lattice. Restricting the horizon only decreases these norms, and the difference arrays include every forward and backward difference in the norm required by that theorem. We use its bound on the remainder of one solution and its identification with the Wilson flow, reducing its lifespan to $T_R\le T_0$ if necessary. It gives the decomposition and the bound on $v$, and it identifies $e^{aA_{\rm fl}}$ with the Wilson flow up to a time-dependent periodic lattice gauge transformation. The trace of a closed loop is unchanged by this gauge transformation.

The chart condition holds on the whole interval, not only at time zero. Indeed, by the two bounds on the flow data and the remainder bound, we have
\[
 a\sup_{t\le T_R}\|A_{\rm fl}(t)\|_\infty\le C_R\bigl\{a^{1-\alpha}+a^{1-2\beta}+a(T_R+a^2)^\kappa\bigr\}.
\]
Since $1-2\beta=2-2\alpha>0$ and $\kappa>0$, all terms tend to zero as $a\to0$. The last term takes its maximum at the final time, where it is $O_R(a)$ for fixed $T_R$. We choose $a_R$ below the threshold of the chart and $\varepsilon_R\le1$ with $\sigma\varepsilon_R^2<T_R$.

\paragraph{Step 3: the circulation of the flowed field.}
At $t_\varepsilon=\sigma\varepsilon^2$ and $a\le\varepsilon$ we have $\sigma\varepsilon^2\le t_\varepsilon+a^2\le(\sigma+1)\varepsilon^2$. By the definitions of the norms and the remainder bound, we have
\begin{equation}\label{ch29:eq:three-flow-powers}
 \|\mathfrak x(t_\varepsilon)\|_\infty\le C_\sigma R\varepsilon^{-\alpha},\qquad \|\mathfrak y(t_\varepsilon)\|_\infty\le C_\sigma R\varepsilon^{-2\beta},\qquad \|v(t_\varepsilon)\|_\infty\le C_{R,\sigma}\varepsilon^{2\kappa}.
\end{equation}
The physical length of the cycle divided by $\sqrt\eta$ is at most $C_\ell\sqrt\varepsilon/g_3$. Since $I_i^{K,s}=(a/\sqrt\eta)\sum_e\operatorname{sgn}(e)\mathfrak x_e(t_\varepsilon)$, multiplying the last two estimates by this factor, we obtain
\[
 \max_i|Y_i-I_i^{K,s}|\le C_R\bigl\{\varepsilon^{1/2-2\beta}+\varepsilon^{1/2+2\kappa}\bigr\}\le C_R\varepsilon^{3/2-2\alpha},
\]
where we used $1/2-2\beta=3/2-2\alpha$ and $1/2+2\kappa=5/2-3\alpha>3/2-2\alpha$. Multiplying all three estimates in \eqref{ch29:eq:three-flow-powers} by the same factor, we find $D_i+|I_i^{K,s}|\le C_R\varepsilon^{-\beta}$. These constants depend on the fixed $g_3>0$, as allowed.

\paragraph{Step 4: the Wilson-loop deficit.}
For each oriented link we take $v_e=\operatorname{sgn}(e)aA_{{\rm fl},e}/\sqrt\eta$ and $s'=\sqrt\eta$ in the trace expansion of Step 1. A link traversed against its orientation contributes the inverse of the positive link variable, whose logarithm is the negative of the positive one. The resulting $D$ and $Y$ are exactly $D_i$ and $Y_i$. In particular,
\[
 \sqrt\eta\,D_i\le C_R\varepsilon^{1-\alpha},\qquad \sqrt\eta\,D_i^3\le C_R\varepsilon^{2-3\alpha},
\]
and the exponential in the trace bound is bounded for small $\varepsilon$. Further,
\[
 \bigl||Y_i|^2-|I_i^{K,s}|^2\bigr|\le(|Y_i|+|I_i^{K,s}|)|Y_i-I_i^{K,s}|\le C_R\varepsilon^{2-3\alpha}.
\]
This proves the bound on the deficit. It is deterministic on the event $\{\mathcal B_{K,s}\le R\}$ and uses only the length bound on the cycles, so it is uniform over $x$, the lattice offset, $K$, and $s$ for which the same radius and domains apply.

\paragraph{Step 5: radius tightness and removal of the conditioning.}
For each fixed $s\ge s_0$, we apply \cref{ch25:lem:finite-ceiling-finite-mesh-estimates}, in particular \eqref{ch25:eq:finite-ceiling-radius-tightness}, with coarse side $n_s$, remaining depth $K-s$, and $I=\{\gamma\}$; the enlargement of $s_0$ in part (3) makes $n_s$ an admissible coarse side for that lemma. Its fine potential is $A^{K,s}=a^{-1}\widehat\theta_{K-s}$, by the definition of the reconstruction, and no interpolation is involved at the fine lattice. Its tightness statement on the horizon $T_0$ is exactly $\rho_s(R)\to0$, at fixed $s$ and fixed positive coupling.

Finally, in the joint realization of \cref{ch12:rem:joint-haar-realization}, the fine configuration $U$ has marginal $\nu_{K,s}$ and is gauge equivalent to the terminal reconstruction. The joint values of $Z_{\varepsilon,K}$ and all other gauge-invariant observables of that configuration therefore agree with those computed on the reconstruction. \Cref{ch02:lem:bounded-transfer}, applied to the bounded function $f(Z_{\varepsilon,K})$, shows that replacing $\mu_{N_K,\gamma}$ by $\nu_{K,s}$ costs at most $2\mu_{N_K,\gamma}(S_{N_K,n_s,\gamma}^c)$; the event has positive probability, since $\nu_{K,s}$ is defined. Under $\nu_{K,s}$, the difference between $f(Z_{\varepsilon,K})$ and $f(\mathfrak q(I^{K,s}))$ is at most $C_R\varepsilon^{2-3\alpha}$ on $\{\mathcal B_{K,s}\le R\}$, where the dimension $m$ is absorbed into $C_R$, and at most two on its complement. Adding these bounds proves the last inequality.
\end{proof}

The next lemma restates the Gaussian limits in the form in which they are applied below. Since every input of the preceding proofs is available at each fixed coupling $0<\gamma\le\Gamma$ by \cref{ch28:lem:finite-ceiling-current-suppliers}, it requires no new argument.

\begin{lemma}\label{ch29:lem:finite-ceiling-prefix-gaussian}
In the setting of \cref{ch28:lem:finite-ceiling-current-suppliers}, every fixed $s\ge s_0$ satisfies the conclusion of \cref{ch29:thm:every-fixed-side-gaussian}. Moreover, for every fixed $q\ge0$ the conclusions of \cref{ch29:lem:fixed-prefix-current-mixing} hold, including the essential supremum over the values of the first $q$ RG steps, with $\mathcal F_q=\sigma(\widehat\theta_0,w_1,\dots,w_q)$. In particular, with $C\sim N(0,\Sigma\otimes I_3)$,
\[
 \lim_{\varepsilon\downarrow0}\limsup_{K\to\infty}\sup_{x,\,\text{offset}}\operatorname*{ess\,sup}\BLdist\bigl(\Law(I^{K,s}\mid\mathcal F_q),\Law(C)\bigr)=0,
\]
and the same holds after applying $\mathfrak q(v)=(|v_i|^2/8)_{i=1}^m$. The constants have the dependence described in item (5) of \cref{ch01:conv:constants}, with additional dependence on $q$; nothing is asserted for $q$ growing with $\varepsilon$ or $K$. \Cref{ch29:def:current-chain} and the conclusions of \cref{ch29:lem:fiber-and-martingale-stein,ch29:lem:characteristic-telescope,ch29:lem:current-telescope-and-cutoff,ch29:lem:actual-flow-trace-reduction} also hold in this setting; for the last one, only the radius tightness at a fixed coarse side is used.
\end{lemma}

\begin{proof}
We check the inputs of the local tools. \Cref{ch29:lem:fiber-and-martingale-stein,ch29:lem:characteristic-telescope} are finite-dimensional statements; the conditional fluctuation kernels satisfy the Poincaré hypothesis by \cref{ch29:prop:inputs}(1). The decomposition in \cref{ch29:lem:current-telescope-and-cutoff} is an exact finite sum, and its cutoff estimates use the conditions on the number of blocks and on the means, and the decay of the cutoff error, which hold by Step 1 of the proof of \cref{ch28:thm:predictable-rows-and-means} and \eqref{ch28:eq:cutoff-envelope}. Hence every cutoff estimate holds with the same constants. \Cref{ch29:lem:actual-flow-trace-reduction} uses \cref{ch21:thm:enhanced-local-flow} for the linear and quadratic flow data on the fine lattice, the joint realization of \cref{ch12:rem:joint-haar-realization} of the reconstructed field and the fine configuration, and the trace expansion; these deterministic arguments need no bound on $\gamma$, and the removal of the radius uses \eqref{ch25:eq:finite-ceiling-radius-tightness}. None of these checks uses a limiting random variable for the flow data.

By \cref{ch28:lem:finite-ceiling-current-suppliers}, all five inputs of \cref{ch29:prop:inputs} hold at this fixed coupling, with the stated independence of $s$. The proofs of \cref{ch29:thm:every-fixed-side-gaussian,ch29:lem:fixed-prefix-current-mixing} therefore apply with these inputs. In the conditional proof, the pathwise bounds of \cref{ch29:prop:inputs}(4) are kept, not restarted; the coarse-field term after $q$ steps is bounded by $Cb_{\max}\sqrt\varepsilon/(g_3a_q)$, and the coarse covariance by $Cn_{s+q}^2\varepsilon/H_{s+q}$. Thus $q$ remains fixed before both limits.
\end{proof}

\section{The continuum limit}\label{ch29:sec:continuum}

We now pass to the continuum measure, with the limits in the order displayed at the beginning of the section. The final limit removes the conditioning error, whose available bound $F_\Gamma(n_s)$ tends to zero as $s\to\infty$ and is independent of $K$. In the theorem below, the class $[n_*]$ in the subscript of $\OrbitLaw$ is the class $[n_*]_M$ of \cref{ch26:thm:full-M-ladder}.

\begin{theorem}\label{ch29:thm:short-distance-gaussian}
Fix $L>0$, an odd integer $M\ge3$, a base side $n_*\in4\N$ and its equivalence class $[n_*]_M$, and any $\gamma>0$. Choose $\Gamma\ge\gamma$ and the parameters of \cref{ch20:thm:finite-ceiling-parameters}, and let $\OrbitLaw$ be the continuum measure of \cref{s2:thm:main}. For every finite family of smooth closed loops $\ell_1,\dots,\ell_m$ in $\R^3$ and every $\sigma>0$, put $g_3^2=\gamma/L$ and
\[
 Z_\varepsilon(x)=\Bigl(\frac{1-W_{x+\varepsilon\ell_i,\sigma\varepsilon^2}}{g_3^2\varepsilon}\Bigr)_{i=1}^m.
\]
Then
\[
 \lim_{\varepsilon\downarrow0}\sup_{x\in\Torus}\BLdist\bigl(\Law_{\OrbitLaw}Z_\varepsilon(x),\Law Z_G\bigr)=0,\qquad Z_G=(|C_i|^2/8)_{i=1}^m,
\]
where the three color components of $C$ are independent centered Gaussian vectors with covariance
\[
 \Sigma_{ih}=(2\pi)^{-3}\int_{\R^3}\frac{e^{-2\sigma|k|^2}}{|k|^2}\,\overline{\widehat J_i(k)}\cdot\widehat J_h(k)\,dk,\qquad \widehat J_i(k)=\int_0^1\dot\ell_i(v)e^{-ik\cdot\ell_i(v)}\,dv.
\]
Degenerate covariances and repeated or reversed loops are allowed. Every sufficiently large fixed coarse index satisfies the conclusion of \cref{ch29:lem:finite-ceiling-prefix-gaussian} for the circulations. The limits are taken in the order described above. The constants have the dependence described in item (5) of \cref{ch01:conv:constants}; no rate uniform in the coupling, in the coarse index, or as $\sigma\downarrow0$ is asserted.
\end{theorem}

\begin{proof}
By \cref{ch28:lem:free-current-covariance}(1), $k\cdot\widehat J_i(k)=0$ and $|\widehat J_i(k)|\le C\min\{|k|,1\}$, so $\Sigma$ is finite, real, symmetric, and positive semidefinite, and its positive square root constructs the three color vectors. This is the covariance of \cref{ch28:def:closed-current-target}, and \cref{ch28:lem:finite-ceiling-current-suppliers} shows that the results of \cref{ch28:chapter} apply at this coupling.

Let $F_\Gamma(n_s)$ be the supremum over $0<\gamma'\le\Gamma$ of the bound in \cref{ch20:thm:finite-ceiling-payment} at coarse side $n_s$; by that theorem, $F_\Gamma(n_s)\to0$ as $s\to\infty$. At fixed $s$, let $\rho_s(R)$ be the radius tail of \cref{ch29:lem:actual-flow-trace-reduction}, which tends to zero by \eqref{ch25:eq:finite-ceiling-radius-tightness} with $I=\{\gamma\}$. Let $Z_{\varepsilon,K}(x)$ be the vector of normalized Wilson-loop deficits of \cref{ch29:lem:actual-flow-trace-reduction} for the lattice cycles approximating $x+\varepsilon\ell_i$. By that lemma and the triangle inequality, for every function $f$ with $\|f\|_\infty\le1$ and $\Lip f\le1$,
\begin{multline*}
 \bigl|\E_{\mu_{N_K,\gamma}}f(Z_{\varepsilon,K}(x))-\E f(Z_G)\bigr|\le2F_\Gamma(n_s)+2\rho_s(R)+C_R\varepsilon^{2-3\alpflow}\\
 +\BLdist\bigl(\Law_{\nu_{K,s}}\mathfrak q(I^{K,s}),\Law Z_G\bigr).
\end{multline*}
For each fixed $\varepsilon>0$ and $x$, the joint convergence of flowed Wilson loops, \cref{ch26:cor:common-ladder-family}(1) and \cref{ch26:thm:matched-paths}, with the class identification of \cref{ch26:thm:full-M-ladder}(4), implies that $\E_{\mu_{N_K,\gamma}}f(Z_{\varepsilon,K}(x))\to\E_{\OrbitLaw}f(Z_\varepsilon(x))$ as $K\to\infty$; the lattice cycles are admissible approximations of the loops $x+\varepsilon\ell_i$. The bound above is uniform in $x$ and the lattice offset. To see that the identification at fixed $\varepsilon$ is compatible with this uniformity, we translate the lattice sequence by a lattice vector so that the base point is near a vertex, and use the allowed lattice approximation of the translated loops; the additional swept area is $O(\varepsilon a)$, a connecting path and its inverse do not change the trace, and the laws of the fine lattice and of the continuum are invariant under translations. At fixed $\varepsilon$ all deficits lie in the compact cube $[0,2/(g_3^2\varepsilon)]^m$, so a finite net of test functions with $\|f\|_\infty\le1$ and $\Lip f\le1$ makes this passage to the limit uniform over all such test functions. We let $K\to\infty$, and then $\varepsilon\downarrow0$, using the statement for $\mathfrak q(I^{K,s})$ in \cref{ch29:lem:finite-ceiling-prefix-gaussian} and $2-3\alpflow>0$. What remains is $2F_\Gamma(n_s)+2\rho_s(R)$. We let $R\to\infty$ at fixed $s$, and only then $s\to\infty$. This proves the theorem. For the full class $[n_*]_M$, the continuum measure was identified in \cref{ch26:thm:full-M-ladder}; the argument above needs only one subsequence $N_K=n_*B^K$.
\end{proof}

\section{A uniform short-distance variance lower bound}\label{ch29:sec:variance}

\begin{corollary}\label{ch29:cor:short-distance-variance-liminf}
In \cref{ch29:thm:short-distance-gaussian} take $m=1$, write $\ell=\ell_1$ and $v=\Sigma_{11}$, and let $D_{\varepsilon,x}=(1-W_{x+\varepsilon\ell,\sigma\varepsilon^2})/(g_3^2\varepsilon)$. Then
\begin{equation}\label{ch29:eq:variance-liminf}
 \liminf_{\varepsilon\downarrow0}\inf_x\Var_{\OrbitLaw}D_{\varepsilon,x}=\liminf_{\varepsilon\downarrow0}\inf_x\frac{\Var_{\OrbitLaw}W_{x+\varepsilon\ell,\sigma\varepsilon^2}}{(g_3^2\varepsilon)^2}\ge\frac{3v^2}{32}.
\end{equation}
If $\widehat J_1\not\equiv0$, then $v>0$, and for every sufficiently small fixed $\varepsilon$ the observable $W_{x+\varepsilon\ell,\sigma\varepsilon^2}$ is not almost surely constant, for every $x$. The threshold for $\varepsilon$ may depend on the data listed in item (5) of \cref{ch01:conv:constants}.
\end{corollary}

\begin{proof}
For independent copies $D$ and $D'$ of a random variable with finite variance, $\Var D=\E(D-D')^2/2$. At each fixed scale the variance is finite, since $0\le D_{\varepsilon,x}\le2/(g_3^2\varepsilon)$. By \cref{ch29:thm:short-distance-gaussian}, the laws of pairs of independent copies converge, uniformly in $x$, to the law of independent copies $Z$ and $Z'$ of $v\chi_3^2/8$, where $\chi_3^2$ is a chi-square variable with three degrees of freedom: on compact sets, approximate a bounded continuous function of two variables by finite sums of products, and use the uniform tails of the marginals on the complement. Applying this to the bounded continuous function $\min\{A,(u-u')^2\}$ and then letting $A\to\infty$, we find that the left side of \eqref{ch29:eq:variance-liminf} is at least $\E(Z-Z')^2/2=\Var Z=3v^2/32$. A nonzero continuous function $\widehat J_1$ is nonzero on an open set, on which the positive weight in the integral defining $v$ has positive integral, so $v>0$. The strict lower bound then gives a common threshold below which the observable is not constant. No moment is transferred from the Wilson measure.
\end{proof}

\section{Asymptotic independence from macroscopic Wilson loops}\label{ch29:sec:macroscopic}

The small-loop deficits are asymptotically independent of fixed macroscopic flowed Wilson loops. The reason is that a macroscopic flowed Wilson loop is approximated, on the same probability space, by a function of the first $q$ RG steps, while the Gaussian limit of \cref{ch29:lem:fixed-prefix-current-mixing} holds uniformly conditionally on these steps. The approximation must have constants independent of the higher derivatives of the finite-scale reconstruction, which grow with $q$; this is provided by the stability estimate \cref{ch22:cor:bounded-input-trace-stability}.

\begin{lemma}\label{ch29:lem:same-history-macroscopic-prefix}
In the setting of \cref{ch29:def:current-chain}, fix $s\ge s_0$, finitely many piecewise $C^1$ closed loops $\Gamma_r$ in $\Torus$, times $t_r>0$, and characters $\chi_r$ of finite-dimensional representations of $\SU$, $1\le r\le b$. Use lattice approximations $\Gamma_{r,K}$ of bounded physical length and swept area $O(a)$, and let
\[
 V_{K,r}=\chi_r\bigl(\Hol_{\Gamma_{r,K}}\Flowlat{N_K}_{t_r}(U)\bigr),\qquad \mathbf V_K=(V_{K,r})_{r=1}^b
\]
be the vector of flowed Wilson loops of the fine configuration under $\nu_{K,s}$. There are $\mathcal F_q$-measurable random vectors $\mathbf V_K^{[q]}$ on the same probability space such that
\begin{equation}\label{ch29:eq:macroscopic-prefix-approximation}
 \lim_{q\to\infty}\limsup_{K\to\infty}\E_{\nu_{K,s}}\min\bigl\{2,|\mathbf V_K-\mathbf V_K^{[q]}|\bigr\}=0.
\end{equation}
The vector $\mathbf V_K^{[q]}$ consists of the flowed Wilson loops of the finite-scale reconstruction $U_K^{[q]}=\exp(aI_{a_q\to a}A_q)$, with the same times and lattice paths, where $A_q=\widehat\theta_q/a_q$, $a_q=H_sB^{-q}$, and $I_{a_q\to a}$ is the cardinal interpolation of \cref{ch25:lem:finite-ceiling-finite-mesh-estimates}. The approximation does not depend on $\varepsilon$, $x$, or any test function of the small loops. The constants have the dependence described in item (7) of \cref{ch01:conv:constants}, at fixed coupling and with $s$ fixed.
\end{lemma}

\begin{proof}
We use the cardinal interpolation and the notation of \cref{ch25:lem:finite-ceiling-finite-mesh-estimates}. On the fine lattice the linear and quadratic flow data of the finite-scale reconstruction are
\[
 x_q=\Heat{\cdot}{a}I_{a_q\to a}A_q,\qquad y_q=\Duhamel a(x_q,x_q).
\]
This is the cardinal interpolation of the field at index $q$; we do not claim that it equals the nonlinear zero-fluctuation continuation. Its link variables and their Wilson flow are defined without any small-field event of their own. At fixed $q$ the field $A_q$ ranges over a fixed compact set and its cardinal interpolation is smooth, as in \cref{ch25:lem:fixed-smooth-prefix}. The construction uses only $\widehat\theta_q$, so it is $\mathcal F_q$-measurable.

Fix $1/2<\alpha<2/3$ and a horizon $T_0>0$, and set
\[
 d_{K,q}=\Xnorm\alpha a(x_{K-s}-x_q)+\Ynorm\alpha a(y_{K-s}-y_q),\qquad \mathcal B_{K,s}=\Xnorm\alpha a(x_{K-s})+\Ynorm\alpha a(y_{K-s}).
\]
Both norms include every first difference on the common lattice. The exact bilinear decomposition of $y_{K-s}-y_q$ and the estimates of \cref{ch25:lem:finite-ceiling-finite-mesh-estimates} on the linear term and on the two mixed terms and the quadratic term imply, for every $\delta>0$,
\begin{equation}\label{ch29:eq:two-grade-prefix-tail}
 \lim_{q\to\infty}\sup_{K\ge s+q}\nu_{K,s}\{d_{K,q}>\delta\}=0.
\end{equation}
The linear part is bounded by Markov's inequality and the tail estimate for the linear term; the quadratic part is bounded by the sum of the tail estimates for the mixed terms and the quadratic term, each with threshold $\delta/3$. The radius tail $\rho_s(R)=\sup_{K\ge s}\nu_{K,s}\{\mathcal B_{K,s}>R\}$ tends to zero by \eqref{ch25:eq:finite-ceiling-radius-tightness}.

Fix $R$ and $0<\delta\le1$. On the event $\{\mathcal B_{K,s}\le R,\ d_{K,q}\le\delta\}$, both pairs of flow data lie in the ball of radius $R+1$. Let
\[
 0<u_R<\tfrac14\min\{T_{R+1},T_0,\min_rt_r\}.
\]
By the estimate of \cref{ch21:thm:enhanced-local-flow} for differences on the same lattice, we have, at this early time,
\[
 \|A_a(u_R)-A_a^{[q]}(u_R)\|_{C_a^1}\le C_{R,u_R}d_{K,q},\qquad \|A_a(u_R)\|_{C_a^1}+\|A_a^{[q]}(u_R)\|_{C_a^1}\le K_R<\infty.
\]
Both damping gauges start at the identity. By the joint realization of \cref{ch12:rem:joint-haar-realization} and \cref{ch21:thm:enhanced-local-flow}, the first damped solution represents the Wilson flow of the fine configuration, and the second represents the Wilson flow started from $U_K^{[q]}$. Since each character is gauge invariant, both flows may be restarted from these damped fields at time $u_R$ for the purpose of evaluating their later traced loops.

We apply \cref{ch22:cor:bounded-input-trace-stability} with radius $R+1$, input horizon $T_0$, early time $u=u_R$, $\tau=\min_rt_r$, $T=\max_rt_r$, the given characters, and the fixed bounds on the lengths of the paths. Both pairs of flow data lie in that ball on the stated event, in the same initial gauge, and the discrepancy in that corollary is exactly $d_{K,q}$. It gives
\begin{equation}\label{ch29:eq:uniform-prefix-loop-modulus}
 |\mathbf V_K-\mathbf V_K^{[q]}|\le C_{R,u_R,\mathbf t,\boldsymbol\Gamma,\boldsymbol\chi}\,d_{K,q},
\end{equation}
for the whole vector of characters, including the normalized fundamental traces. The constant in \eqref{ch29:eq:uniform-prefix-loop-modulus} depends on the radius and on the fixed waiting time, but not on the higher derivatives of the finite-scale reconstruction, which grow with $q$; the threshold for the mesh depends on $R$, $u_R$, and the loops, but not on $q$. For all sufficiently fine meshes it follows that
\begin{equation}\label{ch29:eq:prefix-error-with-radius}
 \E\min\{2,|\mathbf V_K-\mathbf V_K^{[q]}|\}\le2\rho_s(R)+2\nu_{K,s}\{d_{K,q}>\delta\}+C_R\delta.
\end{equation}
We let $q\to\infty$ at fixed $s$, $R$, and $\delta$, using \eqref{ch29:eq:two-grade-prefix-tail}, then $\delta\downarrow0$, and finally $R\to\infty$. This proves the claim on the same finite probability spaces, without coupling different cutoffs.
\end{proof}

\begin{theorem}\label{ch29:thm:short-distance-macroscopic-mixing}
Assume the setting of \cref{ch29:thm:short-distance-gaussian}. Fix, independently of $\varepsilon$ and $x$, a finite vector $\mathbf V=(\chi_r(\Hol_{\Gamma_r}X(t_r)))_{r=1}^b$ of characters of holonomies of the trajectory $X$ around piecewise $C^1$ closed loops $\Gamma_r$ in $\Torus$ at times $t_r>0$. Then
\begin{equation}\label{ch29:eq:short-distance-macroscopic-mixing}
 \lim_{\varepsilon\downarrow0}\sup_x\sup_{\|f\|_{\rm BL},\|g\|_{\rm BL}\le1}\bigl|\E_{\OrbitLaw}[f(Z_\varepsilon(x))g(\mathbf V)]-\E f(Z_G)\,\E_{\OrbitLaw}g(\mathbf V)\bigr|=0,
\end{equation}
where $\|h\|_{\rm BL}=\max\{\|h\|_\infty,\Lip h\}$. The constants have the dependence described in items (5) and (7) of \cref{ch01:conv:constants}. Nothing is asserted uniformly in a growing family of macroscopic loops, as $\gamma\downarrow0$, as $\sigma\downarrow0$, or as $\min_rt_r\downarrow0$.
\end{theorem}

\begin{proof}
On the joint realization of \cref{ch12:rem:joint-haar-realization}, whose fine-configuration marginal is $\nu_{K,s}$, let $\mathbf V_K$ be the vector of flowed Wilson loops of the fine configuration and $\mathbf V_K^{[q]}$ the $\mathcal F_q$-measurable approximation of \cref{ch29:lem:same-history-macroscopic-prefix}. By \eqref{ch29:eq:prefix-error-with-radius},
\[
 a_{K,s,q}=\E_{\nu_{K,s}}\min\{2,|\mathbf V_K-\mathbf V_K^{[q]}|\}\le2\rho_s(R)+2\nu_{K,s}\{d_{K,q}>\delta\}+C_R\delta.
\]
Let $\Delta_{K,s,q}(\varepsilon)$ be the deterministic bound on the conditional bounded-Lipschitz distance for the squared circulations from \cref{ch29:lem:finite-ceiling-prefix-gaussian}. Multiplying by $g(\mathbf V_K^{[q]})$, which is $\mathcal F_q$-measurable and bounded by one, and using the tower property, we obtain an error of at most $\Delta_{K,s,q}(\varepsilon)$ against the independent Gaussian factor. Replacing $g(\mathbf V_K^{[q]})$ by $g(\mathbf V_K)$, in the product and in its separate expectation, costs at most $2a_{K,s,q}$, since $|g(\mathbf V_K)-g(\mathbf V_K^{[q]})|\le\min\{2,|\mathbf V_K-\mathbf V_K^{[q]}|\}$. Replacing $f(\mathfrak q(I^{K,s}))$ by the deficits $f(Z_{\varepsilon,K}(x))$ costs at most $2\rho_s(R)+C_R\varepsilon^{2-3\alpflow}$, by \cref{ch29:lem:actual-flow-trace-reduction}. Finally, two applications of \cref{ch02:lem:bounded-transfer}, to the product and to the expectation of $g(\mathbf V_K)$, transfer from $\nu_{K,s}$ to $\mu_{N_K,\gamma}$ at a cost of at most $4F_\Gamma(n_s)$. Thus the error under the Wilson measure is at most
\[
 4F_\Gamma(n_s)+2\rho_s(R)+C_R\varepsilon^{2-3\alpflow}+2a_{K,s,q}+\Delta_{K,s,q}(\varepsilon).
\]
For fixed $\varepsilon$, $x$, $f$, and $g$, the joint law of the deficits and of $\mathbf V_K$ under $\mu_{N_K,\gamma}$ converges to the corresponding joint law under $\OrbitLaw$, by \cref{ch26:cor:common-ladder-family}(1), \cref{ch26:thm:matched-paths}, and the class identification of \cref{ch26:thm:full-M-ladder}(4), applied to the union of the two families of loops. The bound above does not depend on $x$, $f$, or $g$, so it also bounds their supremum after this identification. We let $K\to\infty$, then $\varepsilon\downarrow0$ at fixed $s$, $R$, $q$, and $\delta$. Next we let $q\to\infty$, using \eqref{ch25:eq:finite-ceiling-compact-tail} to bound $\sup_{K\ge s+q}\nu_{K,s}\{d_{K,q}>\delta\}$, then $\delta\downarrow0$, then $R\to\infty$ at this $s$, and finally $s\to\infty$. The bound vanishes.
\end{proof}

\section{Asymptotic independence from bounded Borel functions}\label{ch29:sec:orbit-borel-mixing-addendum}

The last theorem extends the asymptotic independence to every fixed bounded Borel function on the trajectory space. In the terminology of Rényi, as discussed by Aldous and Eagleson \cite{AldousEagleson1978}, it says that $Z_\varepsilon(x)$ converges mixingly relative to the Borel $\sigma$-field of $\OrbitSpace$, uniformly in $x$ and over test functions with $\|f\|_{\rm BL}\le1$: the limit is independent of that $\sigma$-field. This only names the mode of convergence.

\begin{theorem}\label{ch29:thm:short-distance-orbit-borel-mixing}
Assume the setting of \cref{ch29:thm:short-distance-macroscopic-mixing}, with $Z_\varepsilon(x)$ and $Z_G$ as there. For every bounded Borel function $H:\OrbitSpace\to\R$, chosen independently of $\varepsilon$ and $x$,
\[
 \lim_{\varepsilon\downarrow0}\sup_{x\in\Torus}\sup_{\|f\|_{\rm BL}\le1}\bigl|\E_{\OrbitLaw}[f(Z_\varepsilon(x))H]-\E f(Z_G)\,\E_{\OrbitLaw}H\bigr|=0.
\]
In particular this holds for $H=h\circ i^{1,2}$, for every bounded Borel function $h$ on the space of Sobolev trajectories, where $i^{1,2}$ is the map of \cref{ch26:def:sobolev-trajectory-space}. The approximations in the proof may depend on $H$ and $\OrbitLaw$. There is no supremum over $H$, and nothing is asserted for $H$ depending on $\varepsilon$ or $x$.
\end{theorem}

\begin{proof}
Let $\lambda=\OrbitLaw$. By \cref{ch26:thm:wilson-borel-space}, the Borel $\sigma$-field of $\OrbitSpace$ is generated by the determining coordinates $w_j$, $j\ge1$, which are normalized fundamental Wilson loops. We first approximate $H$ in $L^1(\lambda)$ by a bounded Lipschitz function of finitely many of these coordinates.

The events $A$ whose indicators can be approximated in $L^1(\lambda)$ by $[0,1]$-valued Borel functions of finitely many coordinates form a $\sigma$-field. It contains the events determined by finitely many coordinates. It is closed under complements, and under finite unions by the Lipschitz map $(s_1,s_2)\mapsto\max\{s_1,s_2\}$ on $[0,1]^2$; for a countable union, we first truncate to a finite union whose indicator has small $L^1$ error, by continuity of $\lambda$ from below. Hence it contains every Borel event, and approximating a bounded $H$ by simple functions gives approximations bounded by $\|H\|_\infty$.

Next, a bounded Borel function of $(w_1,\dots,w_q)$ can be approximated by a bounded Lipschitz function. The law $\lambda_q$ of $(w_1,\dots,w_q)$ is a Borel probability measure on the compact cube $[-1,1]^q$, so each Borel set $A$ has a compact subset $K_A$ and a relatively open superset $O_A$ with $\lambda_q(O_A\setminus K_A)$ arbitrarily small; indeed, the sets with this property contain the compact sets, by continuity from above along decreasing open neighborhoods, and they form a $\sigma$-field, by choosing the outer errors summably and keeping finitely many inner compact sets. If the relative complement of $O_A$ is nonempty, it has positive distance $d_A$ from $K_A$, and $\max\{0,1-\dist(\cdot,K_A)/d\}$ with $0<d<d_A$ is Lipschitz, equals one on $K_A$, and vanishes outside $O_A$; in the remaining cases we use constants. Its $L^1(\lambda_q)$ distance to $\one_A$ is at most $\lambda_q(O_A\setminus K_A)$. Applying this to the indicators of a simple function, extending the resulting Lipschitz function from the cube to $\R^q$ by the distance-cone extension, and truncating at $\|H\|_\infty$, we find for every $\eta'>0$ a bounded Lipschitz function $g_{\eta'}:\R^q\to\R$ with
\[
 H_{\eta'}=g_{\eta'}(w_1,\dots,w_q),\qquad \E_\lambda|H-H_{\eta'}|<\eta'.
\]
Both $q$ and the Lipschitz constant are fixed before the loops shrink.

Let $\mathbf V=(2w_1,\dots,2w_q)$. Its components are fundamental characters, so $\mathbf V$ satisfies the hypotheses of \cref{ch29:thm:short-distance-macroscopic-mixing}. We apply that theorem to the function $z\mapsto g_{\eta'}(z/2)/A_{\eta'}$, where $A_{\eta'}=\max\{1,\|g_{\eta'}\|_\infty,\Lip g_{\eta'}\}$. This function is bounded by one and has Lipschitz constant at most one, and its value at $\mathbf V$ is $H_{\eta'}/A_{\eta'}$. Multiplying by $A_{\eta'}$, we find that the expression in the statement with $H_{\eta'}$ in place of $H$ tends to zero, uniformly in $x$ and in $f$ with $\|f\|_{\rm BL}\le1$. Replacing $H_{\eta'}$ by $H$ costs at most
\[
 \E_\lambda|H-H_{\eta'}|+|\E f(Z_G)|\,\E_\lambda|H-H_{\eta'}|\le2\eta',
\]
uniformly in these variables and in $\varepsilon$. We let $\varepsilon\downarrow0$ and then $\eta'\downarrow0$. Finally, by \cref{ch26:thm:sobolev-image-limit} the map $i^{1,2}$ is Borel, so $h\circ i^{1,2}$ is an admissible $H$; no continuity of $i^{1,2}$ is used.
\end{proof}

\begin{proof}[Proof of \cref{s2:thm:short-distance}]
Let $\lambda=\lambda_{L,\gamma,[n]_M}$ with $n$ divisible by four. Part (1) is \cref{ch29:thm:short-distance-gaussian}, applied with $n_*=n$ and any $\Gamma\ge\gamma$; its covariance $\Sigma$ is the matrix in \eqref{s2:eq:circulation-covariance}. Part (2) is \cref{ch29:cor:short-distance-variance-liminf}. Part (3) is \cref{ch29:thm:short-distance-orbit-borel-mixing}, applied to the bounded Borel function $G$.
\end{proof}

\part{Weak-coupling asymptotics near flat connections}\label{part:weak}
\chapter{Laplace asymptotics near flat connections}\label{ch27:chapter}

This section begins the analysis of weak coupling. We fix the side $n$ of the coarse lattice and let $\gamma\to0$. Then every scale of the renormalization group is weakly coupled. The law of the coarsest field $V^{JK}$ under the conditioned Wilson measure is the stopped measure $\widehat\nu$ of \cref{ch11:thm:terminal-anchor}, and it concentrates near the flat configurations on $\Lat n$. We study $\widehat\nu$ by Laplace's method on the finite-dimensional space $\Conf n$, uniformly in the number of averaging steps that precede the coarse lattice. The results are used in \cref{ch30:chapter,ch31:chapter,ch32:chapter} to prove \cref{s2:thm:flat,s2:thm:regular,s2:thm:central}; nothing in \cref{ch28:chapter,ch29:chapter} depends on this section.

We prove four main results. Throughout, $g^2=\gamma/n$ and $E_0=4\sum_pq(V_p)$ is the Wilson action on $\Lat n$.
\begin{enumerate}
\item \Cref{ch27:thm:sharp-normalizer} shows that the partition function of $\widehat\nu$ is comparable to $\gamma^{3n^3-1}$, uniformly in the depth, for sufficiently small $\gamma\in(0,\gamma_0]$, and that the integral of $e^{-\kappa E_0/g^2}$ over all of $\Conf n$ is $O(g^{6n^3-2})$.
\item \Cref{ch27:thm:central-stiff-chart} constructs coordinates near the trivial connection in which the $6n^3-6$ nonconstant directions transverse to the gauge orbits are nondegenerate for the effective classical action $E_d$, uniformly in $d$, and integrates these directions out by Laplace's method. What remains is an integral over the nine constant coordinates in the Lie algebra, in which $E_d$ has no positive quadratic part; this integral is analyzed in \cref{ch32:chapter}.
\item \Cref{ch27:thm:flowed-log-covariance} computes, in the continuum and on the lattice, the covariance $\Sigma_\theta$ of the linearization of the flowed cycle logarithms at a regular flat connection, under the Gaussian measure defined by the quadratic part of the Yang--Mills action.
\item \Cref{ch27:lem:terminal-gaussian-telescope} shows that, transverse to a compact patch of regular flat configurations, $\widehat\nu$ is Gaussian up to errors of order $\sqrt\gamma$. It also shows that the lattice covariance $\Sigma_\theta^N$ decomposes exactly into a contribution of the coarse lattice and contributions of the normalized fluctuation variables of each RG step.
\end{enumerate}
The tools are an analysis of the cone of commuting triples in $\su^3$ (\cref{ch27:lem:commuting-cone}) and a Laplace estimate in normal coordinates that is uniform in an arbitrary tangential weight (\cref{ch27:lem:uniform-tube-laplace,ch27:cor:weighted-tube-density}).

The inputs from earlier sections are the stopped density and its estimates (\cref{ch11:thm:terminal-anchor}), the description of flat configurations and of their refinements (\cref{ch11:lem:flat-lifts}), bounds and symmetries of the effective classical actions (\cref{ch07:thm:all-root-classical,ch07:lem:classical-symmetries,ch08:thm:classical-cutoff}), the triangular change of variables of one RG step (\cref{ch09:thm:sequential-density}), and the reconstruction maps $\RepMap$ (\cref{ch12:thm:replacement-family}).

\paragraph{The exponent.}
We work modulo based gauge transformations, that is, lattice gauge transformations equal to the identity at a fixed root. This quotient still carries the simultaneous conjugation of the cycle holonomies; see \cref{ch27:sec:preliminaries}. The exponent $6n^3-2$ in \cref{ch27:thm:sharp-normalizer} comes from the following count of directions.
\begin{center}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Directions & Dimension & Factor in $\widehat Z$\\
\midrule
Based gauge quotient of $\Conf n$ & $6n^3+3$ & ambient space\\
Regular flat configurations & $5=3+2$ & tangential volume\\
Normal to a regular flat configuration & $6n^3-2$ & $g^{6n^3-2}$\\
Nonconstant transverse directions near $I$ & $6n^3-6$ & $g^{6n^3-6}$\\
Normal to a nonzero commuting triple & $4$ & $g^4$\\
Constant modes with $\abs X\le\sqrt g$ & $9$ & $g^{9/2}$\\
\bottomrule
\end{tabular}
\end{center}
The five flat directions are the three holonomy angles and the two directions in which simultaneous conjugation moves the common axis of the holonomies. Near a regular flat configuration the normal integral directly gives $g^{6n^3-2}$. Near the trivial connection the count is less direct. We write the constant modes as $X\in\su^3\simeq\R^9$. On the constant configurations $e^{X/n}$ the Wilson action is comparable to $Q(X)/n$, where $Q(X)=2^{-1}\sum_{i<j}\abs{x_i\times x_j}^2$, and $Q$ vanishes exactly on the cone $\CommMan$ of commuting triples. Near a commuting triple of radius $\varrho$, the volume element of $\CommMan$ is proportional to $\varrho^4\,d\varrho$, and in each of the four normal directions $Q$ grows like $\varrho^2\abs b^2/2$ (\cref{ch27:lem:commuting-cone}). Each normal Gaussian width is then of order $g/\varrho$, and the product $\varrho^4(g/\varrho)^4\,d\varrho=g^4\,d\varrho$ integrates to $O(g^4)$ over a bounded range of radii. The ball of radius $\sqrt g$ contributes only $O(g^{9/2})$. With the factor $g^{6n^3-6}$ from the nonconstant directions, we again obtain $g^{6n^3-2}=(\gamma/n)^{3n^3-1}$. The same count indicates that the measure $e^{-Q(Y)}dY$ on $\R^9$ has infinite total mass. This divergence of the bosonic three-matrix $\SU$ integral is known \cite{KrauthNicolaiStaudacher1998,KrauthStaudacher1998FiniteIntegrals,AustingWheater2001Convergence}; see also \cref{ch32:chapter}. In this section $e^{-Q}$ is only integrated over bounded sets.

\paragraph{Two normalizations.}
Two normalizations of the exponent occur. In \cref{ch27:sec:central} we write the exponent of $\widehat\nu$ as $E_d/g^2$ and use the Laplace parameter $g^2=\gamma/n$. In \cref{ch27:sec:normalizer,ch27:sec:terminal} we write it as $nE_d/\gamma$ and use the Laplace parameter $\gamma$. These are the same exponent, since
\[
 \frac{E_d}{g^2}=\frac{nE_d}{\gamma}.
\]
Accordingly the normal Hessians $H_d$ in \cref{ch27:lem:regular-flat-tube,ch27:lem:terminal-gaussian-telescope} are Hessians of $nE_d$.

\paragraph{Constants.}
Constants in results about $\widehat\nu$ may depend on $n$, $L$, $M$, $J$, the parameter tuple $\Theta$, the coupling bound $\gamma_0$, and on fixed patches, charts, and test functions, all chosen before $\gamma$; this is the dependence described in item~(6) of \cref{ch01:conv:constants}. They do not depend on the depth $d$ or on $\gamma\in(0,\gamma_0]$. All spectral gaps are proved at the fixed side $n$, and we prove no bound that is uniform in $n$. The general Laplace estimates of \cref{ch27:sec:laplace} state their own finite-dimensional dependence, as in item~(1) of \cref{ch01:conv:constants}.

\paragraph{Earlier work.}
Laplace's method in the directions normal to a manifold of critical points is rooted in Bott's theory of nondegenerate critical manifolds \cite{Bott1954CriticalManifolds}; see Wong \cite{Wong2001AsymptoticIntegrals} for the asymptotic analysis of integrals. We use no specific theorem from these works. The estimates we need are uniform in the depth, the coupling, and an arbitrary tangential weight; they are proved in \cref{ch27:sec:laplace}, and the singular tip of the cone of commuting triples is treated separately. The special role of the constant modes on a finite periodic torus in weak-coupling analysis is well known in the physics literature; see L\"uscher \cite{Luscher1983Torus} and the computation of the zero-momentum contribution to Wilson loops by Coste, Gonz\'alez-Arroyo, Jurkiewicz, and Korthals Altes \cite{CosteEtAl1985ZeroMomentum}. For the gradient flow on a four-dimensional periodic torus, Fodor, Holland, Kuti, N\'ogr\'adi, and Wong \cite{FodorEtAl2012FiniteVolumeFlow} separate constant and nonconstant modes and their flowed observables. These works do not treat the fixed-side three-dimensional normalization or the covariance of flowed based cycle logarithms. The decomposition of the covariance across scales in \cref{ch27:lem:terminal-gaussian-telescope} is completion of squares for Gaussian measures; the work lies in matching it with the constrained coordinates of the renormalization group.

\section{Preliminaries}\label{ch27:sec:preliminaries}

\paragraph{Lie-algebra conventions.}
We use the conventions of \cref{ch01:chapter}. Let $\tau_a=-i\sigma_a/2$, where $\sigma_a$ are the Pauli matrices, and write $X=x^a\tau_a\in\su$. Then $[\tau_a,\tau_b]=\epsilon_{abc}\tau_c$, $\ip XY=-2\tr(XY)$, and $\abs X=\abs x$, so that the bracket corresponds to the cross product in $\R^3$. We identify $\su^3$ with $\R^9$ by $X=(x_1,x_2,x_3)$ and use the Euclidean norm $\abs X$. In exponential coordinates
\begin{equation*}
 dH(e^X)=\frac1{16\pi^2}\sinc^2(\abs X/2)\,d^3X,\qquad q(e^X)=1-\cos(\abs X/2)=\frac{\abs X^2}8+O(\abs X^4),
\end{equation*}
by \eqref{ch01:eq:haar-coordinates}. The logarithm $\Log$ is the inverse of $\exp$ on $\{\abs X<2\pi\}$.

\paragraph{Based gauge transformations.}
Fix a root $x_*\in\Lat n$. A lattice gauge transformation $k$ is \emph{based} if $k_{x_*}=I$. The group of based gauge transformations acts freely on $\Conf n$, and we call the quotient the based quotient. Constant gauge transformations are not divided out: they act on the based quotient, and on the holonomies around the three coordinate cycles based at $x_*$ they act by simultaneous conjugation. In the proof of \cref{ch27:thm:central-stiff-chart} we show, using a spanning tree, that the based quotient is diffeomorphic to $\SU^{2n^3+1}$, of dimension $6n^3+3$, and that the based gauge transformations carry Haar measure of total mass one. A configuration $V$ is flat if $V_p=I$ for every plaquette $p$.

\paragraph{Smooth charts.}
We use the following routine facts about local coordinates several times. We include the short proofs because the dependence of the constants matters below.

\begin{lemma}\label{ch27:lem:smooth-charts}
\begin{enumerate}
\item Let $F$ be a smooth map from a neighborhood of $p\in\R^k$ into $\R^k$ such that $T=DF(p)$ is invertible. Then there exist a closed ball $\overline B$ about $p$ and an open neighborhood $W$ of $F(p)$ such that $F$ maps an open subset of $\overline B$ diffeomorphically onto $W$. The radii of $\overline B$ and $W$ and the bounds for every fixed derivative of the inverse depend only on $\norm{T^{-1}}$ and on bounds for the derivatives of $F$ on a fixed neighborhood of $p$.
\item Let $\mathcal Q$ be a smooth Riemannian manifold, for instance an open subset of $\R^k$ with the Euclidean metric or a compact Lie group with a bi-invariant metric, and let $\operatorname{Exp}$ be its exponential map. Let $\Sigma\subset\mathcal Q$ be a smooth embedded submanifold and let $P\subset\Sigma$ be compact. Then there exists $r_0>0$ such that the normal exponential map $(y,v)\mapsto\operatorname{Exp}_y(v)$, defined for $y$ in a compact neighborhood of $P$ in $\Sigma$ and $v\perp T_y\Sigma$ with $\abs v<r_0$, is injective and is a local diffeomorphism with smooth positive Jacobian. Further, there exist finitely many open sets $W_l\Subset W_l^+\subset\Sigma$ with $P\subset\bigcup_lW_l$ and smooth orthonormal frames $(\nu_{l,1},\dots,\nu_{l,k'})$ of the normal bundle over $W_l^+$ such that all derivatives of fixed order of the maps $(y,v)\mapsto\operatorname{Exp}_y(\sum_\alpha v_\alpha\nu_{l,\alpha}(y))$, $v\in\R^{k'}$, and of their inverses are bounded on the closures of $\{(y,v):y\in W_l,\ \abs v\le r_0/2\}$. The transitions between these trivializations preserve $y$ and are orthogonal in $v$, so integrals over the tube $\{\operatorname{Exp}_y(v):y\in P,\ \abs v<r_0/2\}$ can be computed with a partition of unity depending only on $y$. In $\R^k$ with the Euclidean metric, $\operatorname{Exp}_y(v)=y+v$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), we translate $p$ to zero and write $T^{-1}(F(h)-F(0))=h+r(h)$, where $Dr(0)=0$. On a sufficiently small closed ball $\overline B$ we have $\norm{Dr}\le1/2$. For $\abs z$ less than half the radius of $\overline B$, the iterates $h_{k+1}=z-r(h_k)$, $h_0=0$, stay in $\overline B$, and their successive differences decrease by the factor $1/2$. Their limit is the unique solution $h$ in $\overline B$ of $h+r(h)=z$. Differentiating this identity, we find that the inverse is smooth with $\norm{Dh}\le2$, and repeated differentiation bounds every fixed derivative in terms of those of $r$.

For (2), we take a point of $P$, an orthonormal tangent frame of $\Sigma$ near it, and fixed smooth vector fields of $\mathcal Q$ whose projections onto the normal spaces are linearly independent at this point. The Gram--Schmidt formulas applied to these projections give a smooth orthonormal normal frame, since their denominators stay positive near the point. Since the differential of $\operatorname{Exp}_y$ at $0$ is the identity, the derivative of $(y,v)\mapsto\operatorname{Exp}_y(\sum_\alpha v_\alpha\nu_\alpha(y))$ at $v=0$ consists of the tangent and normal frames. It is invertible, with determinant one in orthonormal coordinates. By (1), applied in a chart of $\mathcal Q$, the map is a local diffeomorphism near $v=0$, and its Jacobian is smooth and positive. Since $P$ is compact, finitely many such charts cover a compact neighborhood $P'$ of $P$ in $\Sigma$, and we choose open sets $W_l\Subset W_l^+$ inside them, covering $P$, and a common normal radius. All maps extend smoothly past the closures of the smaller sets, and their derivatives of every fixed order are bounded there. It remains to prove injectivity for a common radius. If it failed on $\{(y,v):y\in P',\ \abs v<1/k\}$ for every $k$, there would be distinct points $(y_k,v_k)$ and $(y_k',v_k')$ of the normal bundle with $\abs{v_k},\abs{v_k'}<1/k$ and $\operatorname{Exp}_{y_k}(v_k)=\operatorname{Exp}_{y_k'}(v_k')$. Passing to subsequences, $y_k\to y$ and $y_k'\to y'$ in $P'$, and the common image converges both to $y$ and to $y'$. Then $y=y'$, and both preimages converge to $(y,0)$, near which the map is a local diffeomorphism and hence injective; this is a contradiction. Thus, for a small $r_0$, the base point $y$ is a function on the tube, the transitions between the orthonormal frames act on $v$ by orthogonal matrices depending on $y$, and a partition of unity in $y$ handles overlaps.
\end{proof}

\section{The stopped measure at a fixed side}\label{ch27:sec:stopped}

Fix $L>0$, $n\in4\N$, an odd integer $M\ge3$, an integer $J\ge1$, and the tuple $\Theta$ of construction parameters of \cref{ch20:thm:common-parameters}. Let $\rho$, $r$, and $E_*$ be the analytic radius, the radius of the small-field domains $B_r\subset D_r$, and the bound for the effective interactions in \cref{ch11:thm:terminal-anchor}. For a depth $d=kJ$, $k\ge0$, and $\gamma>0$, we set $g^2=\gamma/n$ and consider the stopped measure
\begin{equation}\label{ch27:eq:stopped-density}
 d\widehat\nu_{n,d,\gamma}(V)=\widehat Z_{n,d,\gamma}^{-1}\one_{D_r}(V)\exp\Bigl(-\frac{E_{d,\mathrm{sat}}(V)}{g^2}-\overline R_{d,\gamma}(V)\Bigr)dH_n(V),\qquad \overline R_{d,\gamma}=R_{d,\gamma}-R_{d,\gamma}(I),
\end{equation}
of \cref{ch11:thm:terminal-anchor}, with the indicator of $D_r$ and the Haar disintegration factors of the construction. Here $E_{d,\mathrm{sat}}$ and the subscript $\mathrm{sat}$ in general denote the gauge-invariant extension from $B_r$ to $D_r$, $R_{d,\gamma}$ is the effective interaction, $\overline R_{d,\gamma}$ is the centered effective interaction, and $\widehat Z_{n,d,\gamma}$ is the partition function. The depths $d=kJ$ are those at which the recursion of \cref{ch11:thm:terminal-anchor} defines an effective interaction. Subtracting $R_{d,\gamma}(I)$ fixes the normalization constant. If $Z^{\mathrm{raw}}$ denotes the partition function before centering, that is, the integral with $R_{d,\gamma}$ in place of $\overline R_{d,\gamma}$, then $\widehat Z_{n,d,\gamma}=e^{R_{d,\gamma}(I)}Z^{\mathrm{raw}}$ (\cref{ch27:thm:sharp-normalizer}).

For $d=JK$ and $N=nB^K$, the measure $\widehat\nu_{n,JK,\gamma}$ is the law of the stopping field $V^{JK}$ under the conditioned Wilson measure $\nu_{N,n,\gamma}$ (\cref{ch11:thm:terminal-anchor}). For a stopped measure at an intermediate side this identification fails, since the conditioned Wilson measure also imposes the remaining coarser restrictions (\cref{ch01:def:selected-law}). Our results concern the density \eqref{ch27:eq:stopped-density} and make no identification of the latter kind.

We use the following properties. All constants and domains in them are independent of $d$ and of $\gamma\in(0,\gamma_0]$.
\begin{enumerate}
\item[(P1)] There exists $\kappa>0$ such that $E_{d,\mathrm{sat}}\ge\kappa E_0$ on $D_r$ for every integer $d\ge0$, whether or not an effective interaction is attached to $d$ (\cref{ch11:thm:terminal-anchor}; see also \cref{ch08:thm:classical-cutoff}).
\item[(P2)] The effective classical action satisfies $E_d\ge0$ (\cref{ch08:thm:classical-cutoff}). By \cref{ch08:thm:compact-overlap}, $E_d(c^k)=E_d(c)$ for every real periodic gauge transformation $k$ for which both representatives lie in the common chart, and the saturated extension $E_{d,\mathrm{sat}}$ is gauge invariant on $D_r$. An arbitrary gauge transformation need not preserve the unsaturated chart. Translations, spatial inversion, and constant color rotations on their common charts have the exact invariances of \cref{ch07:lem:classical-symmetries}. The action vanishes at constant commuting configurations satisfying the smallness condition of \cref{ch27:lem:local-flat-admission}, as proved there. Its derivatives through order five are bounded uniformly in $d$ on a fixed larger link chart (\cref{ch07:thm:all-root-classical}).
\item[(P3)] The centered effective interaction satisfies $\abs{\overline R_{d,\gamma}}\le C_n$ on $D_r$ (\cref{ch11:thm:terminal-anchor}), and its first derivatives in fixed charts are bounded on the larger chart (\cref{ch27:lem:residual-derivatives}).
\item[(P4)] The coupling bound $\gamma_0>0$ satisfies $\sqrt{\gamma_0/n}\le g_*$, where $g_*$ is the coupling bound of \cref{ch11:thm:terminal-anchor}, and, with $t_0=\sqrt{\gamma_0/(Mn)}$ and $p(t)=A_{\mathrm w}\log(1/t)$,
\begin{equation}\label{ch27:eq:common-coupling-gates}
 p(t)\ge p_0,\qquad C_Jtp(t)<\frac12,\qquad\frac{C_J(tp(t)^3+tp(t))}{1-C_Jtp(t)}\le\sigma_{\mathrm{seq}}\qquad(0<t\le t_0),
\end{equation}
where $p_0$, $C_J$, and $\sigma_{\mathrm{seq}}$ are the constants of \cref{ch09:thm:sequential-density} at the fixed support scale of the construction.
\end{enumerate}
Since the largest coupling of an RG step with output side $m\ge n$ is $\sqrt{\gamma/(Mm)}\le t_0$, the conditions \eqref{ch27:eq:common-coupling-gates} contain the coupling conditions of \cref{ch09:thm:sequential-density} for all these steps. Once $n$, $M$, $J$, and $\Theta$ are fixed, (P4) holds for all sufficiently small $\gamma_0>0$: the function $p$ is decreasing, $t\log^a(1/t)\to0$ as $t\to0$ for $a=1,3$, and these two functions are increasing in $t$ when $\log(1/t)>a$. Thus $\gamma_0$ is chosen after $n$, $M$, $J$, and $\Theta$, and before $\gamma$, and no separate condition is imposed for an individual coupling or depth.

\section{The cone of commuting triples}\label{ch27:sec:cone}

Since two elements of $\su$ commute if and only if they are parallel, the commuting triples in $\su^3\simeq\R^9$ are the triples $(\vartheta_1u,\vartheta_2u,\vartheta_3u)$ with $\bm\vartheta\in\R^3$ and $u\in S^2$. If we regard $X\in\R^9$ as the real $3\times3$ matrix with columns $x_1,x_2,x_3$, these are exactly the matrices of rank at most one. The following lemma collects the geometry of this cone and the behavior of the quartic $Q$ near it. The distance to the set of matrices of rank at most one is computed from the singular values, as in the rank-one case of the theorem of Eckart and Young \cite{EckartYoung1936}.

\begin{lemma}\label{ch27:lem:commuting-cone}
Set
\[
 Q(X)=\tfrac12\sum_{i<j}\abs{x_i\times x_j}^2,\qquad\CommMan=\{(\vartheta_iu)_{i=1}^3:\bm\vartheta\in\R^3,\ u\in S^2\}.
\]
Then the following statements hold.
\begin{enumerate}
\item The set $\CommMan\setminus\{0\}$ is a smooth submanifold of $\R^9$ of dimension five. The map $(\bm\vartheta,u)\mapsto(\vartheta_iu)_i$ identifies exactly $(\bm\vartheta,u)$ with $(-\bm\vartheta,-u)$. At $y=(\vartheta_iu)_i$ with $\varrho=\abs{\bm\vartheta}>0$ and $\omega=\bm\vartheta/\varrho$, the normal space and the induced volume are
\begin{gather*}
 \NormalFiber y=\Bigl\{b=(b_1,b_2,b_3):b_i\perp u,\ \sum_i\vartheta_ib_i=0\Bigr\},\qquad\dim\NormalFiber y=4,\\
 d\mathrm{vol}_{\CommMan}=\tfrac12\varrho^4\,d\varrho\,d\Omega_\omega\,d\Omega_u.
\end{gather*}
Note that $\abs y=\varrho$.
\item There exists an absolute constant $c\in(0,1)$ such that $(y,b)\mapsto y+b$, for $y\in\CommMan\setminus\{0\}$, $b\in\NormalFiber y$, and $\abs b\le c\varrho$, is injective and is a local diffeomorphism (a normal tube), with Euclidean Jacobian $1+O(\abs b/\varrho)$. The implicit constant is absolute; in particular it is uniform in the directions $\omega$ and $u$.
\item For $y\in\CommMan\setminus\{0\}$ and $b\in\NormalFiber y$,
\[
 Q(y+b)=\tfrac12\varrho^2\abs b^2+\tfrac12\sum_{i<j}\abs{b_i\times b_j}^2,
\]
and for every $X\in\R^9$,
\[
 Q(X)\ge\tfrac16\abs X^2\dist(X,\CommMan)^2.
\]
\item Let $f$ be a nonnegative $C^5$ function on a fixed ball about $0$ that vanishes on $\CommMan$ in that ball. Then $Df(0)=0$, $D^2f(0)=0$, and $D^3f(0)=0$. On a smaller fixed ball,
\[
 \norm{D^2f(X)}\le C\abs X^2,\qquad\norm{D^3f(X)}\le C\abs X,
\]
and, for $y\in\CommMan\setminus\{0\}$ and $b\in\NormalFiber y$ with $y+b$ in the smaller ball,
\[
 f(y+b)=\tfrac12b^{\mathsf T}D^2_\perp f(y)b+O(\varrho\abs b^3+\abs b^4),
\]
where $D^2_\perp f(y)$ is the Hessian of $f$ at $y$ restricted to $\NormalFiber y$. If $f_4$ is the homogeneous quartic Taylor polynomial of $f$ at $0$ and $y=\varrho\widehat y$ with $\abs{\widehat y}=1$, then $D^2_\perp f(\varrho\widehat y)=\varrho^2D^2_\perp f_4(\widehat y)+O(\varrho^3)$. If, in addition, $f\ge c_0Q$ on the ball, then $D^2_\perp f_4(\widehat y)\ge c_0I_4$. The constants depend only on the radii of the two balls, on $\norm f_{C^5}$, and, in the last assertion, on $c_0$.
\end{enumerate}
\end{lemma}

The last hypothesis $f\ge c_0Q$ cannot be omitted: the function $Q^2$ is nonnegative and vanishes on $\CommMan$, but its normal Hessian vanishes on all of $\CommMan$.

\begin{proof}
We begin with part (1). The tangent vectors at $y_i=\vartheta_iu\ne0$ have the form
\[
 t_i=\eta_iu+\vartheta_iv,\qquad\eta\in\R^3,\ v\perp u.
\]
These five parameters are independent, and orthogonality to every $\eta$ and every $v$ gives exactly the asserted normal space. In the parameters $(\bm\vartheta,u)$ the induced metric is
\[
 \sum_i\abs{d(\vartheta_iu)}^2=\abs{d\bm\vartheta}^2+\varrho^2\abs{du}^2.
\]
Each nonzero matrix of rank one has exactly two preimages: a nonzero column determines the common line, and the two unit vectors on this line determine all three coefficients. We obtain the volume element $\varrho^2\,d^3\bm\vartheta\,d\Omega_u/2$, which is the displayed formula after polar coordinates in $\bm\vartheta$.

For part (2), the tube is taken over the nonzero stratum, and its radius is proportional to $\abs y$. We first restrict to $1/2<\abs y<2$. By \cref{ch27:lem:smooth-charts}(2), finitely many coordinate patches of this compact piece of $\CommMan$ carry smooth orthonormal normal frames with bounded first derivatives on smaller patches. In such a frame the derivative of $(y,b)\mapsto y+b$ at $b=0$ is the orthogonal sum of the tangent and normal frames, and its volume determinant is one. At $b\ne0$ its tangent columns differ by $O(\abs b)$, and the determinant is $1+O(\abs b)$. We now check that the base point is unique. If $b\in\NormalFiber y$, the matrix $X=y+b$ satisfies
\[
 XX^{\mathsf T}=\varrho^2uu^{\mathsf T}+bb^{\mathsf T},\qquad bb^{\mathsf T}u=0,
\]
since $\sum_i\vartheta_ib_i=0$ and $b_i\perp u$. If $\abs b<c\varrho$ with $c<1$, the largest eigenvalue $\varrho^2$ of $XX^{\mathsf T}$ is simple, and its eigenline is exactly $\R u$. Projecting the columns of $X$ onto this line recovers $y$, and the two choices of sign of $u$ give the same matrix $y$. Together with the local invertibility of the derivative, this proves that the map is a normal tube. Since the map commutes with the dilations $(y,b)\mapsto(\lambda y,\lambda b)$, the bound on the unit stratum implies the Jacobian bound $1+O(\abs b/\varrho)$ with an absolute constant.

For part (3), let $b\in\NormalFiber y$ and expand
\[
 (\vartheta_iu+b_i)\times(\vartheta_ju+b_j)=u\times(\vartheta_ib_j-\vartheta_jb_i)+b_i\times b_j.
\]
The first summand is perpendicular to $u$ and the second is parallel to $u$, so they are orthogonal. Since $\vartheta_ib_j-\vartheta_jb_i\perp u$, we have $\abs{u\times(\vartheta_ib_j-\vartheta_jb_i)}=\abs{\vartheta_ib_j-\vartheta_jb_i}$, and the Lagrange identity gives
\[
 \sum_{i<j}\abs{\vartheta_ib_j-\vartheta_jb_i}^2=\abs{\bm\vartheta}^2\abs b^2-\Bigl|\sum_i\vartheta_ib_i\Bigr|^2=\varrho^2\abs b^2.
\]
This proves the formula for $Q(y+b)$. For the global bound, let $\sigma_1\ge\sigma_2\ge\sigma_3\ge0$ be the singular values of $X$. Since $\abs{x_i\times x_j}^2$ is the sum of the squares of the $2\times2$ minors in the columns $i$ and $j$, the quantity $2Q(X)$ is the sum of the squares of all $2\times2$ minors of $X$. This sum is invariant under left and right multiplication by orthogonal matrices, and evaluating it on a diagonal matrix gives
\[
 2Q(X)=\sigma_1^2\sigma_2^2+\sigma_1^2\sigma_3^2+\sigma_2^2\sigma_3^2.
\]
For a fixed unit vector $u$, the closest matrix with all columns parallel to $u$ has columns $(u\cdot x_i)u$, and its squared distance to $X$ is $\abs X^2-u^{\mathsf T}XX^{\mathsf T}u$. Diagonalizing $XX^{\mathsf T}$, we see that the minimum over $u$ is $\sigma_2^2+\sigma_3^2=\dist(X,\CommMan)^2$. Since $\sigma_1^2\ge\abs X^2/3$, we obtain
\[
 Q(X)\ge\tfrac12\sigma_1^2(\sigma_2^2+\sigma_3^2)\ge\tfrac16\abs X^2\dist(X,\CommMan)^2.
\]

For part (4), since the origin is a minimum of $f$, we have $Df(0)=0$, and $D^2f(0)$ is positive semidefinite. Since $\CommMan$ is a cone, the restriction of $f$ to every line through a matrix of rank one vanishes near zero, and the quadratic form $D^2f(0)$ vanishes on every matrix of rank one. If a positive semidefinite form $H$ satisfies $v^{\mathsf T}Hv=0$, then $Hv=0$, as one sees by diagonalizing $H$. Since the matrices with a single nonzero entry have rank one and span $\R^9$, we conclude that $D^2f(0)=0$. The cubic Taylor term vanishes as well, that is, $D^3f(0)=0$: on each line through the origin it would otherwise take opposite signs on the two sides of zero, contradicting nonnegativity, and a cubic form that vanishes on every line is zero.

By Taylor's formula with integral remainder, we have, on a smaller concentric ball,
\[
 \norm{D^2f(X)}\le C\abs X^2,\qquad\norm{D^3f(X)}\le C\abs X,\qquad D^2f(X)=D^2f_4(X)+O(\abs X^3).
\]
For example, the last error is at most $\sup\norm{D^5f}\abs X^3/6$; the other constants use the bounds for the fourth and fifth derivatives on the larger ball. Since $f(y)=0$ is a minimum at every $y\in\CommMan$ in the ball, we have $Df(y)=0$. Using Taylor's formula on the segment from $y$ to $y+b$ and the bound for $D^3f$, we find a cubic remainder at most $C(\varrho+\abs b)\abs b^3$, which proves the normal expansion. The Hessian of the quartic $f_4$ is homogeneous of degree two, and $\NormalFiber{\varrho\widehat y}=\NormalFiber{\widehat y}$; this proves the expansion at $y=\varrho\widehat y$. If $f\ge c_0Q$, the function $f-c_0Q$ is nonnegative and vanishes at $y$, and its Hessian at this point is positive semidefinite. By the exact normal formula in part (3), the normal Hessian of $Q$ at $y$ is $\varrho^2I_4$, and we obtain
\[
 D^2_\perp f(\varrho\widehat y)\ge c_0\varrho^2I_4.
\]
Dividing by $\varrho^2$ and letting $\varrho\downarrow0$, we obtain $D^2_\perp f_4(\widehat y)\ge c_0I_4$. This completes the proof.
\end{proof}

\section{Laplace asymptotics in normal coordinates}\label{ch27:sec:laplace}

We now prove the Laplace estimates used in the normal directions of the regular flat configurations and in the nonconstant directions near the trivial connection. The main point is uniformity. The phase, the amplitude, and the tangential weight may depend on an arbitrary index, which in the applications records the depth and the coupling, and the tangential weight need not converge or have any regularity. We therefore prove the estimates for each fixed tangential point and then integrate them against the tangential marginal of the measure itself.

\begin{lemma}\label{ch27:lem:uniform-tube-laplace}
Let $P$ be a compact patch of a smooth manifold with a smooth volume measure $d\mathrm{vol}$, and let a Euclidean vector bundle of rank $d\ge1$ over $P$ be given with a finite atlas of smooth orthonormal trivializations. Fix $0<c_0\le C_0<\infty$, $0<b_1<b_0$, and a cutoff $\chi_y(b)$ with $0\le\chi\le1$, jointly Borel in every trivialization, equal to one for $\abs b\le b_1$ and supported in a compact subset of the tube $\{\abs b<b_0\}$. Let $\iota$ range over an arbitrary index set and let $0<\delta\le\delta_0$. For each $\iota$ and $\delta$ let $V_\iota(y,b)$ and $a_{\iota,\delta}(y,b)$ be real functions on the tube, jointly Borel in every trivialization, and assume that the Hessian $L_\iota(y)=D_b^2V_\iota(y,0)$ exists and is a measurable function of $y$. Assume that on the support of $\chi$
\begin{gather*}
 V_\iota(y,0)=D_bV_\iota(y,0)=0,\qquad c_0I\le L_\iota(y)\le C_0I,\\
 \abs{V_\iota(y,b)-\tfrac12b^{\mathsf T}L_\iota(y)b}\le C_0\abs b^3,\qquad V_\iota(y,b)\ge c_0\abs b^2,\\
 c_0\le a_{\iota,\delta}(y,b)\le C_0,\qquad\abs{a_{\iota,\delta}(y,b)-a_{\iota,\delta}(y,0)}\le C_0\abs b.
\end{gather*}
The amplitude $a_{\iota,\delta}$ includes the Jacobian of the tube coordinates, so that the reference measure is $d\mathrm{vol}(y)\,db$, where $db$ is Lebesgue measure in an orthonormal trivialization. Let $h_{\iota,\delta}\ge0$ be any measurable function on $P$ with $0<\int_Ph_{\iota,\delta}\,d\mathrm{vol}<\infty$; no regularity in $y$ and no convergence as $\iota$ or $\delta$ varies is assumed. Let
\[
 d\mathsf P_{\iota,\delta}=Z_{\iota,\delta}^{-1}h_{\iota,\delta}(y)\chi_y(b)a_{\iota,\delta}(y,b)e^{-V_\iota(y,b)/\delta}\,d\mathrm{vol}(y)\,db
\]
be the normalized measure, and set
\[
 z=\delta^{-1/2}L_\iota(y)^{1/2}b,\qquad\alpha_{\iota,\delta}(y)=\frac{a_{\iota,\delta}(y,0)}{\sqrt{\det L_\iota(y)}}.
\]
Let $G_d$ be a standard Gaussian vector in $\R^d$ in each orthonormal trivialization. Let $(y,z)\mapsto P_y(z)$ be a measurable scalar function on the given vector bundle, with fiber restrictions that are polynomials of a fixed bounded degree and whose coefficients in the fixed finite atlas are bounded measurable functions of $y$. Its local polynomial expressions are required to transform with the fiber coordinates on overlaps, so that they define the same scalar function. Then for every such fiberwise polynomial and every bounded measurable function $f$ on the base patch $P$,
\begin{equation}\label{ch27:eq:global-laplace}
\begin{gathered}
 Z_{\iota,\delta}\E_{\mathsf P_{\iota,\delta}}[f(y)P_y(z)]=(2\pi\delta)^{d/2}\Bigl[\int_Pf\,h_{\iota,\delta}\,\alpha_{\iota,\delta}\,\E P_y(G_d)\,d\mathrm{vol}+\mathcal R_{\iota,\delta}(f,P)\Bigr],\\
 \abs{\mathcal R_{\iota,\delta}(f,P)}\le C_P\sqrt\delta\int_P\abs f\,h_{\iota,\delta}\,d\mathrm{vol}.
\end{gathered}
\end{equation}
The error is additive, also when $\E P_y(G_d)=0$. For $y\in P$ let $\mathsf P_{\iota,\delta}(\cdot\mid y)$ be the probability measure on the fiber with density proportional to $\chi_y(b)a_{\iota,\delta}(y,b)e^{-V_\iota(y,b)/\delta}$. It is defined for every $y$, also where $h_{\iota,\delta}(y)=0$, and it is a version of the conditional law of $b$ given $y$ under $\mathsf P_{\iota,\delta}$. Moreover, the following hold.
\begin{enumerate}
\item For every $y\in P$, $\abs{\E_{\mathsf P_{\iota,\delta}}[P_y(z)\mid y]-\E P_y(G_d)}\le C_P\sqrt\delta$, and $\E_{\mathsf P_{\iota,\delta}}[\abs z^k\mid y]\le C_k$ for every fixed real $k\ge0$.
\item Let $d=4$ and $q_\iota=b^{\mathsf T}L_\iota(y)b/2$. Then for $j=0,1,2$,
\[
 \abs{\E_{\mathsf P_{\iota,\delta}}[f(y)(q_\iota/\delta)^j]-m_j\E_{\mathsf P_{\iota,\delta}}f(y)}\le C_j\norm f_\infty\sqrt\delta,\qquad(m_0,m_1,m_2)=(1,2,6).
\]
\item Let $d=4$, let $L_\infty$ be a measurable field of symmetric matrices with $c_0I\le L_\infty(y)\le C_0I$, and let $q_\infty=b^{\mathsf T}L_\infty(y)b/2$. Then the estimate in (2) holds with $q_\infty$ in place of $q_\iota$, up to the additional error $C_j\norm f_\infty\norm{L_\iota-L_\infty}_\infty$.
\end{enumerate}
The constants depend only on $d$, on $b_0$, $b_1$, and the atlas, on $c_0$ and $C_0$, and on the degree and the coefficient bounds of $P_y$ (respectively on $k$ and $j$). They are independent of $\iota$, $\delta$, and $\delta_0$, and of $h_{\iota,\delta}$, its total mass, and its variation. In applications at a fixed side $n$, the geometric data may depend on $n$.
\end{lemma}

\begin{corollary}\label{ch27:cor:weighted-tube-density}
Assume the hypotheses of \cref{ch27:lem:uniform-tube-laplace}. For $y\in P$ let $r_{\iota,\delta,y}$ be the Lebesgue density of $z=\delta^{-1/2}L_\iota(y)^{1/2}b$ under $\mathsf P_{\iota,\delta}(\cdot\mid y)$, and let $\phi_d(z)=(2\pi)^{-d/2}e^{-\abs z^2/2}$. For every real $s\ge0$ there exists $C_s<\infty$ such that, for all $0<\delta\le\delta_0$,
\begin{equation}\label{ch27:eq:weighted-density}
 \sup_{\iota,y}\int_{\R^d}(1+\abs z^s)\abs{r_{\iota,\delta,y}(z)-\phi_d(z)}\,dz\le C_s\sqrt\delta.
\end{equation}
The density $r_{\iota,\delta,y}$ is defined by its normal integral at every $y$, also where the tangential weight vanishes, and assertions integrated against the tangential marginal of $\mathsf P_{\iota,\delta}$ hold almost everywhere with respect to that marginal; no assumption on the behavior of this marginal as $\iota$ and $\delta$ vary is made. The constant $C_s$ has the dependence described in \cref{ch27:lem:uniform-tube-laplace}, and in addition depends on $s$.

Suppose in addition that $V_\iota(y,b)\ge c\abs b^2$ and $c\le a_{\iota,\delta}(y,b)\le C$ for all $\abs b<b_0$, with $c,C>0$ independent of $\iota$, $y$, and $\delta$. In the following whole-tube conclusions, the constants $C_s$ may additionally depend on $c$ and $C$; they remain independent of $\iota$, $y$, $\delta$, $\delta_0$, and the tangential weight. Then there exists $c'>0$, depending only on the data of \cref{ch27:lem:uniform-tube-laplace} and on $c$ and $C$, such that for $0<\delta\le1$
\begin{equation}\label{ch27:eq:tube-tail}
 \int_{\abs b<b_0}(1+\abs z^s)(1-\chi_y(b))a_{\iota,\delta}(y,b)e^{-V_\iota(y,b)/\delta}\,db\le C_s\delta^{d/2}e^{-c'/\delta}.
\end{equation}
Let $r^{\mathrm{tube}}_{\iota,\delta,y}$ be defined as $r_{\iota,\delta,y}$, but with $\chi_y$ replaced by the indicator of the tube $\{\abs b<b_0\}$. Then $\int(1+\abs z^s)\abs{r^{\mathrm{tube}}_{\iota,\delta,y}-r_{\iota,\delta,y}}\,dz\le C_se^{-c'/\delta}$ for $0<\delta\le1$, and \eqref{ch27:eq:weighted-density} holds for $r^{\mathrm{tube}}_{\iota,\delta,y}$ for all $0<\delta\le\delta_0$.

In the application of \cref{ch27:lem:terminal-gaussian-telescope}, the rank is $6n^3-2$, $\delta=\gamma$, the phase is $nE_{JK}(V(y,v))$, and $L=H_K^{\mathrm{act}}(y)=D_v^2[nE_{JK}(V(y,v))]|_{v=0}$. In this application the additional hypotheses on the whole tube hold, and all constants are independent of $K$.
\end{corollary}

Both results follow from an estimate at a fixed tangential point, which we prove first.

\begin{lemma}\label{ch27:lem:pointwise-laplace}
Assume the hypotheses of \cref{ch27:lem:uniform-tube-laplace}. Fix a trivialization of the atlas, a point $y$ in its domain, and the parameters $\iota$ and $\delta$. Write $L=L_\iota(y)$ and $a_0=a_{\iota,\delta}(y,0)$. Let
\[
 u_y(z)=\chi_y(b)a_{\iota,\delta}(y,b)e^{-V_\iota(y,b)/\delta},\qquad b=\delta^{1/2}L^{-1/2}z,
\]
extended by zero outside the tube, and let $Z_y=\int u_y(z)\,dz$ and $r_y=u_y/Z_y$. Then $Z_y>0$, and for every real $s\ge0$ there exist $C_s<\infty$ and $c>0$, with the dependence described in \cref{ch27:lem:uniform-tube-laplace} and additionally on $s$, such that the following hold for all $0<\delta\le\delta_0$.
\begin{enumerate}
\item $\int(1+\abs z^s)\abs{u_y(z)-a_0e^{-\abs z^2/2}}\,dz\le C_s\sqrt\delta$.
\item If $\delta\le1$, then $Z_y\ge c$.
\item $\int(1+\abs z^s)\abs{r_y(z)-\phi_d(z)}\,dz\le C_s\sqrt\delta$.
\item $\int\abs z^sr_y(z)\,dz\le C_s$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\varepsilon=\sqrt\delta$. On the support of $\chi$ we set
\[
 A(z)=V_\iota(y,\varepsilon L^{-1/2}z)/\delta,\qquad B(z)=\abs z^2/2.
\]
Since $\abs b\le\varepsilon\abs z/\sqrt{c_0}$ and $\abs z^2=b^{\mathsf T}Lb/\delta$, the hypotheses imply, with constants determined by $c_0$ and $C_0$, that
\[
 A(z)\ge c\abs z^2,\qquad B(z)\ge c\abs z^2,\qquad\abs{A(z)-B(z)}\le C\varepsilon\abs z^3,\qquad\abs{a_{\iota,\delta}(y,b)-a_0}\le C\varepsilon\abs z.
\]
The identity $e^{-A}-e^{-B}=-(A-B)\int_0^1e^{-[(1-t)B+tA]}\,dt$ yields
\begin{equation}\label{ch27:eq:exponential-difference}
 \abs{e^{-A}-e^{-B}}\le\abs{A-B}e^{-\min(A,B)}.
\end{equation}
This bound does not require $\abs{A-B}$ to be small. Here the lower bound $V_\iota\ge c_0\abs b^2$ on the whole support of $\chi$ enters, since the cubic Taylor bound alone would not control the integrand far from $b=0$. On the support of $\chi$ we obtain
\[
 \abs{a_{\iota,\delta}e^{-A}-a_0e^{-B}}\le a_{\iota,\delta}\abs{e^{-A}-e^{-B}}+\abs{a_{\iota,\delta}-a_0}e^{-B}\le C\varepsilon(\abs z+\abs z^3)e^{-c\abs z^2}.
\]
We have $u_y-a_0e^{-B}=\chi(a_{\iota,\delta}e^{-A}-a_0e^{-B})-(1-\chi)a_0e^{-B}$, and the last term is supported where $\abs b>b_1$, hence where $\abs z\ge\sqrt{c_0}\,b_1/\varepsilon$. For $0<\delta\le1$ we have
\begin{align*}
 \int(1+\abs z^s)\abs{u_y-a_0e^{-B}}\,dz&\le C\varepsilon\int(1+\abs z^s)(\abs z+\abs z^3)e^{-c\abs z^2}\,dz\\
 &\quad+C_0\int_{\abs z\ge\sqrt{c_0}b_1/\varepsilon}(1+\abs z^s)e^{-\abs z^2/2}\,dz\le C_s\varepsilon.
\end{align*}
In the last inequality, we used polar coordinates and $\int_0^\infty\varrho^me^{-c\varrho^2}\,d\varrho<\infty$ for $m>-1$ for the first integral; for the second, we absorbed half of the exponential into the polynomial to obtain the bound $C_se^{-c'/\delta}$, and we used that $u^{-1}e^{-c'/u^2}$ is bounded for $u\in(0,1]$. This proves (1) for $\delta\le1$. If $\delta>1$, then $u_y$ is supported in $\abs z\le C_0^{1/2}b_0$ and $0\le u_y\le C_0$, since $V_\iota\ge0$ on the support of $\chi$. Both $\int(1+\abs z^s)u_y\,dz$ and $a_0\int(1+\abs z^s)e^{-\abs z^2/2}\,dz$ are then bounded by a constant $C_s$, and $C_s\le C_s\sqrt\delta$. This proves (1) in general. Note that no dependence on $\delta_0$ enters.

For (2), let $0<\delta\le1$ and set $\varrho_0=\min(b_1/2,\sqrt\delta)$. On the ball $\abs b\le\varrho_0$ we have $\chi=1$, $a_{\iota,\delta}\ge c_0$, and $V_\iota\le C_0\abs b^2/2+C_0\abs b^3\le C_0(1/2+b_0)\delta$. Changing variables, we obtain
\[
 Z_y=\delta^{-d/2}(\det L)^{1/2}\int\chi_ya_{\iota,\delta}e^{-V_\iota/\delta}\,db\ge\delta^{-d/2}c_0^{d/2}\,c_0\,e^{-C_0(1/2+b_0)}\,\omega_d\varrho_0^d\ge c,
\]
where $\omega_d$ is the volume of the unit ball and we used $\varrho_0^d\delta^{-d/2}\ge\min(b_1/2,1)^d$. The same integral over $\abs b\le b_1/2$ shows that $Z_y>0$ for every $\delta$.

For (3) with $\delta\le1$, let $A_0=a_0(2\pi)^{d/2}$, so that $a_0e^{-\abs z^2/2}=A_0\phi_d(z)$. Then
\[
 r_y-\phi_d=\frac{u_y-a_0e^{-\abs z^2/2}}{Z_y}+a_0e^{-\abs z^2/2}\Bigl(\frac1{Z_y}-\frac1{A_0}\Bigr).
\]
By (1) with $s=0$ we have $\abs{Z_y-A_0}\le C\sqrt\delta$, and $Z_y\ge c$ by (2) and $A_0\ge c_0(2\pi)^{d/2}$. Inserting these bounds and (1) into the last display, we obtain (3). For $\delta>1$, we use that $r_y$ and $\phi_d$ are probability densities and that $r_y$ is supported in $\abs z\le C_0^{1/2}b_0$. Then the left side of (3) is at most $1+(C_0^{1/2}b_0)^s+\int(1+\abs z^s)\phi_d\le C_s\le C_s\sqrt\delta$. Finally, (4) follows from (3) for $\delta\le1$, and from the bound on the support of $r_y$ for $\delta>1$.
\end{proof}

\begin{proof}[Proof of \cref{ch27:lem:uniform-tube-laplace}]
We first check that all densities and conditional laws are well defined. On the spectral interval $[c_0,C_0]$ the maps $L\mapsto L^{1/2}$ and $L\mapsto L^{-1/2}$ are continuous: their binomial series in $I-L/C_0$ converge uniformly because $\norm{I-L/C_0}\le1-c_0/C_0<1$, and all partial sums are polynomials in the matrix entries. Since the Hessian is measurable, so are $z$, $\det L_\iota$, and $\alpha_{\iota,\delta}$. Since $V_\iota$, $a_{\iota,\delta}$, and $\chi$ are jointly Borel, every normal integrand below is jointly measurable. Integrals over the fiber of nonnegative integrands are measurable functions of $y$, by integration of nonnegative simple functions followed by monotone limits; signed polynomial integrands are treated through their positive and negative parts, once the bounds below establish absolute integrability. Thus Fubini's theorem applies to the weight $h_{\iota,\delta}$ without any continuity in $y$.

Next we prove the formula at a fixed tangential point. Fix a trivialization and $y$, and let $u_y$, $Z_y$, and $r_y$ be as in \cref{ch27:lem:pointwise-laplace}. The change of variables $b=\delta^{1/2}L^{-1/2}z$ has Jacobian $\delta^{d/2}(\det L)^{-1/2}$, so with
\[
 I_y(P)=\int\chi_y(b)a_{\iota,\delta}(y,b)e^{-V_\iota(y,b)/\delta}P_y(z)\,db
\]
we have $I_y(P)=\delta^{d/2}(\det L)^{-1/2}\int u_yP_y\,dz$. Since $\abs{P_y(z)}\le C_P(1+\abs z^{\deg P})$, part (1) of \cref{ch27:lem:pointwise-laplace} implies that $\abs{\int u_yP_y\,dz-a_0(2\pi)^{d/2}\E P_y(G_d)}\le C_P\sqrt\delta$. Since $(\det L)^{-1/2}\le c_0^{-d/2}$, we obtain, uniformly in $y$ and $\iota$,
\begin{equation}\label{ch27:eq:pointwise-laplace}
 I_y(P)=(2\pi\delta)^{d/2}\bigl[\alpha_{\iota,\delta}(y)\E P_y(G_d)+\mathcal E_y(P)\bigr],\qquad\abs{\mathcal E_y(P)}\le C_P\sqrt\delta.
\end{equation}

We multiply \eqref{ch27:eq:pointwise-laplace} by $f(y)h_{\iota,\delta}(y)$ and integrate. By Fubini's theorem, the left side becomes $Z_{\iota,\delta}\E_{\mathsf P_{\iota,\delta}}[fP_y(z)]$ on the domain of the trivialization, and the error is bounded by $C_P\sqrt\delta\int\abs fh_{\iota,\delta}$, also when the Gaussian mean vanishes. Orthogonal changes of the normal frame preserve $db$, the law of $G_d$, and the positive square root, and they act on $z$ by orthogonal maps. The polynomial expressions transform by the same coordinate change, so $P_y(z)$ is unchanged as a scalar function. Hence the formula does not depend on the trivialization, and a finite nonnegative partition of unity on the base patch subordinate to the atlas proves \eqref{ch27:eq:global-laplace}. We obtain such a partition by choosing coordinate balls whose smaller concentric balls cover the patch, placing a smooth bump equal to one on each smaller ball, and dividing by the positive sum of the bumps; only the atlas enters its constants. No derivative or convergence of $h_{\iota,\delta}$ has been used.

For the conditional statements, the unnumbered positivity assertion of \cref{ch27:lem:pointwise-laplace} and the change of variables above give $I_y(1)=\delta^{d/2}(\det L)^{-1/2}Z_y>0$ for every $y$ and every $0<\delta\le\delta_0$. The density $\chi_ya_{\iota,\delta}e^{-V_\iota/\delta}/I_y(1)$ of $\mathsf P_{\iota,\delta}(\cdot\mid y)$ is jointly Borel, and its product with the tangential density $Z_{\iota,\delta}^{-1}h_{\iota,\delta}(y)I_y(1)$ is the joint density of $\mathsf P_{\iota,\delta}$. Thus $\mathsf P_{\iota,\delta}(\cdot\mid y)$ is a version of the conditional law, including on the set where $h_{\iota,\delta}$ vanishes. Since $z$ has density $r_y$ under this law, we have
\[
 \abs{\E[P_y(z)\mid y]-\E P_y(G_d)}\le C_P\int(1+\abs z^{\deg P})\abs{r_y-\phi_d}\,dz\le C_P\sqrt\delta
\]
by \cref{ch27:lem:pointwise-laplace}(3), and the moment bound in (1) is \cref{ch27:lem:pointwise-laplace}(4).

For (2), let $d=4$. Then $q_\iota/\delta=\abs z^2/2$ exactly. For independent one-dimensional standard Gaussians, integration by parts gives $\E G_i^2=1$ and $\E G_i^4=3$. This implies
\[
 \E(\abs{G_4}^2/2)=2,\qquad\E(\abs{G_4}^2/2)^2=\tfrac14(4\cdot3+12)=6.
\]
By (1), the conditional expectations of $(q_\iota/\delta)^j$ given $y$ differ from $m_j$ by at most $C_j\sqrt\delta$, uniformly in $y$. Integrating against the tangential marginal of $\mathsf P_{\iota,\delta}$, multiplied by $f$, we obtain (2).

For (3), let $\eta=\norm{L_\iota-L_\infty}_\infty$. Since $\abs b^2\le\delta\abs z^2/c_0$, we have pointwise
\[
 \abs{q_\iota-q_\infty}/\delta\le C\eta\abs z^2,\qquad\abs{q_\iota}/\delta+\abs{q_\infty}/\delta\le C\abs z^2,
\]
and both constants depend only on $c_0$ and $C_0$, because $L_\infty$ obeys the same spectral bounds as $L_\iota$. The case $j=0$ is trivial. For $j=1$ the first bound and the bounded second moment give the additional error $C\norm f_\infty\eta$. For $j=2$ we write $x^2-y^2=(x-y)(x+y)$ and use the bounded fourth moment from (1). All constants have the stated dependence. This completes the proof.
\end{proof}

\begin{proof}[Proof of \cref{ch27:cor:weighted-tube-density}]
In a trivialization of the atlas, the density of $z$ under $\mathsf P_{\iota,\delta}(\cdot\mid y)$ is $r_{\iota,\delta,y}=r_y$ of \cref{ch27:lem:pointwise-laplace}, and \eqref{ch27:eq:weighted-density} is part (3) of that lemma. Since orthogonal changes of the normal frame act on $z$ by orthogonal maps and preserve $\phi_d$ and $\abs z$, the left side of \eqref{ch27:eq:weighted-density} does not depend on the trivialization. The density is jointly measurable by the Borel hypotheses and integration over the fiber, as in the proof of \cref{ch27:lem:uniform-tube-laplace}. Since the estimate holds at every $y$, integrating it against the tangential marginal of $\mathsf P_{\iota,\delta}$ requires no assumption on this marginal. We note that the constant in part (3) of \cref{ch27:lem:pointwise-laplace} does not depend on $\delta_0$: for $\delta\le1$ the proof uses the lower bound $Z_y\ge c$, valid on all of $(0,1]$, and for $\delta>1$ it uses only that $r_y$ is supported in a fixed ball.

We turn to the additional statements on the whole tube. Let $0<\delta\le1$, and let $Z^{\mathrm{tube}}$ and $Z^\chi$ be the integrals of $a_{\iota,\delta}e^{-V_\iota/\delta}$ over $\abs b<b_0$, without and with the factor $\chi_y$. By the proof of \cref{ch27:lem:pointwise-laplace}(2) we have $Z^{\mathrm{tube}}\ge Z^\chi\ge c\delta^{d/2}$. On the region where $\chi_y(b)\ne1$ we have $\abs b\ge b_1$, and the lower bound $V_\iota\ge c\abs b^2$ on the whole tube bounds the integrand by $C(1+\abs z^s)e^{-c\abs b^2/\delta}$, with $\abs z\le C\abs b/\sqrt\delta$. Absorbing half of the exponential, we obtain
\begin{align*}
 \int_{b_1\le\abs b<b_0}(1+C\delta^{-s/2}\abs b^s)Ce^{-c\abs b^2/\delta}\,db&\le C(1+\delta^{-s/2})e^{-cb_1^2/(2\delta)}\int e^{-c\abs b^2/(2\delta)}\,db\\
 &\le C_s\delta^{d/2}e^{-c'/\delta},
\end{align*}
which is \eqref{ch27:eq:tube-tail}. Let $p^{\mathrm{tube}}$ and $p^\chi$ be the two normalized fiber densities. Then
\[
 \int w\abs{p^{\mathrm{tube}}-p^\chi}\le\frac1{Z^{\mathrm{tube}}}\int w(1-\chi_y)a_{\iota,\delta}e^{-V_\iota/\delta}+\frac{\abs{Z^{\mathrm{tube}}-Z^\chi}}{Z^{\mathrm{tube}}}\int wp^\chi,
\]
with $w=1+\abs z^s$. By \eqref{ch27:eq:tube-tail}, the lower bound for $Z^{\mathrm{tube}}$, and the bounded moments of $p^\chi$ from \cref{ch27:lem:pointwise-laplace}(4), the right side is at most $C_se^{-c'/\delta}$. Since $e^{-c'/\delta}\le C\sqrt\delta$ for $\delta\le1$, \eqref{ch27:eq:weighted-density} holds for $r^{\mathrm{tube}}$ when $\delta\le1$. When $\delta>1$, the density $r^{\mathrm{tube}}$ is supported in $\abs z\le C_0^{1/2}b_0$, and the argument for part (3) of \cref{ch27:lem:pointwise-laplace} with $\delta>1$ applies.

The final assertion concerns the stopped measures near a compact patch of regular flat configurations. We verify it at the end of \cref{ch27:sec:terminal}, after constructing the normal coordinates, by checking the phase and amplitude hypotheses and applying the general estimates proved above. This verification does not use the deferred assertion.
\end{proof}

\section{Based coordinates near the trivial connection}\label{ch27:sec:central}

In this section we construct coordinates on the based quotient near the class of the identity, separate the nine constant directions from the $6n^3-6$ nonconstant directions transverse to the gauge orbits, and integrate out the latter by \cref{ch27:lem:uniform-tube-laplace}. We first record the derivative bounds for the effective interaction and the domain conditions for small commuting configurations that the integration requires.

\begin{lemma}\label{ch27:lem:residual-derivatives}
Let $R=R_{d,\gamma}$ be the effective interaction in \eqref{ch27:eq:stopped-density}, at a depth $d=kJ$ and with $0<\gamma\le\gamma_0$, and let $\overline R=R-R(I)$. Fix $r<r_1<\min(\rho,\pi)$ and put $\eta=1-r_1/\rho$. There exist constants $C_j$, independent of $d$ and $\gamma$, such that in link logarithm coordinates $\xi=(\xi_e)$ with $\max_e\abs{\xi_e}\le r_1$,
\begin{equation}\label{ch27:eq:residual-interior-derivatives}
 \norm{D_\xi^j\overline R(e^\xi)}_{\mathrm{root}}\le C_jE_*\rho^{2-j}\eta^{-j},\qquad j\ge1,
\end{equation}
where $\norm\cdot_{\mathrm{root}}$ is the weighted absolute coefficient norm of \cref{ch01:def:analytic-norms} with one index fixed, followed by the supremum over the fixed index. In particular, let $K_1=C_1E_*\rho\eta^{-1}$. Then at every point of the coordinates $V(X,s)=e^{X/n+s}$ of \cref{ch27:thm:central-stiff-chart} whose link logarithms lie in $B_{r_1}$,
\begin{equation}\label{ch27:eq:residual-central-derivatives}
 \abs{D_X\overline R(e^{X/n+s})}\le3n^2K_1,\qquad\abs{D_s\overline R(e^{X/n+s})}\le3n^{3/2}K_1,
\end{equation}
where both norms are Euclidean and the derivative in $s$ is taken in the subspace $\mathcal S_n$.

Further, let $\mathcal K\subset D_r$ be compact. There exist finitely many based gauge transformations and an open cover of $\mathcal K$ such that each member of the cover, together with a larger neighborhood, is mapped into $B_{r_1}$ by one of these gauge transformations. Let $W\Subset W^+$ be open sets of parameters and let $\Psi:W^+\to\Conf n$ be smooth, extend smoothly to a neighborhood of $\overline W$, and satisfy $\Psi(\overline W)\subset\mathcal K$. Then for every $j\ge1$,
\begin{equation}\label{ch27:eq:residual-chart-transfer}
 \norm{D^j(\overline R_{\mathrm{sat}}\circ\Psi)}_{L^\infty(W)}\le C_{n,j,\mathcal K,\Psi,r_1,\rho,\eta}E_*,
\end{equation}
where the constant depends on the suprema over $\overline W$ of the derivatives of $\Psi$ through order $j$, which are finite by smooth extension and compactness, but not on $d$ or $\gamma$. The gauge transformations, the subcharts, and the constants are chosen independently of $d$ and $\gamma$. For charts of the based quotient, $\Psi$ denotes a fixed smooth lift to configurations. These bounds concern only the effective interactions $R_{d,\gamma}$, $d=kJ$, of the stopped densities \eqref{ch27:eq:stopped-density}.
\end{lemma}

\begin{proof}
By \cref{ch11:thm:terminal-anchor}, the effective interaction of \eqref{ch27:eq:stopped-density} satisfies $\Anorm\rho\asp R\le E_*$ and $DR(I)=0$, and its local expressions in different gauges agree on the overlaps of their domains in the common outer ball. That theorem also contains the bounds \eqref{ch27:eq:residual-interior-derivatives} and their transfer to fixed charts. We recall the argument and verify the conditions on the charts in the form used below. The constant $R(I)$ does not enter derivatives of positive order. Set
\[
 A_k=\frac{\rho^{k-2}}{k!}\norm{D^kR(0)}_{\asp,\mathrm{root}},\qquad\sum_{k\ge2}A_k\le E_*,\qquad q=r_1/\rho=1-\eta.
\]
We fix one index of a differentiated coefficient, sum over the contracted indices, and use $\abs{\xi_e}\le r_1$. The spatial weights are at least one, and deleting contracted indices does not increase the length of a shortest connecting network of the remaining indices. By the absolute Taylor expansion, we have
\[
 \norm{D^jR(e^\xi)}_{\mathrm{root}}\le C_j\rho^{2-j}\sum_{k\ge\max(2,j)}A_k\frac{k!}{(k-j)!}q^{k-j},
\]
where the fixed conventions for color coordinates contribute only the factor $C_j$. For $k\ge j$ the binomial identity implies
\[
 \binom kj\eta^jq^{k-j}\le\sum_{l=0}^k\binom kl\eta^lq^{k-l}=1,
\]
so that $k!q^{k-j}/(k-j)!\le j!\eta^{-j}$. This summable majorant also justifies differentiating the series term by term in the interior, and it proves \eqref{ch27:eq:residual-interior-derivatives}.

There are $9n^3$ scalar link and color coordinates, and each first partial derivative of $\overline R$ is at most $K_1$, by \eqref{ch27:eq:residual-interior-derivatives} with $j=1$. Then the Euclidean gradient is at most $3n^{3/2}K_1$, and its restriction to the subspace $\mathcal S_n$ has no larger norm. In the coordinates $(X,s)$ we have $\xi_i(x)=X_i/n+s_i(x)$. For each of the nine components of $X$, the chain rule expresses the derivative as a sum of $n^3$ partial derivatives with coefficient $1/n$, which is at most $n^2K_1$ in absolute value. The Euclidean norm of the gradient in $X$ is then at most $3n^2K_1$. This proves \eqref{ch27:eq:residual-central-derivatives}.

For the transfer, let $U_0\in\mathcal K$ and choose a lattice gauge transformation $k_0$ with $U_0^{k_0}\in B_r$. It can be taken based: replacing $k_0(x)$ by $k_0(x_*)^{-1}k_0(x)$ conjugates the transformed configuration by one constant matrix, which preserves every link logarithm norm. We keep this gauge transformation fixed. By continuity there exist neighborhoods $O_0\Subset O_0^+$ of $U_0$, with closures inside an ambient smooth coordinate chart, whose images under $k_0$ lie in $B_{r_1}$ even on $\overline{O_0^+}$. To find them, we take an open neighborhood with image in $B_{r_1}$ and then two smaller coordinate balls with closures inside it. Finitely many of the sets $O_0$ cover $\mathcal K$. They depend on $\mathcal K$ and on $r<r_1$, but not on the effective interaction. The action of a fixed gauge transformation is smooth on all of $\Conf n$ and an isometry for the product metric; in particular, it extends past each of these closures.

By the agreement of the local expressions, we have, on the larger neighborhood $O_l^+$ of a member of this cover,
\[
 \overline R_{\mathrm{sat}}(U)=R\bigl(e^{\xi^{(l)}(U)}\bigr)-R(I),\qquad\xi^{(l)}(U)_e=\Log\bigl((U^{k_l})_e\bigr).
\]
Since $r_1<\pi$, the logarithm and all its derivatives of fixed order are bounded on $\{\abs{\Log}\le r_1\}$. Indeed, the transverse eigenvalue of the differential of the exponential map has modulus $2\sin(\abs\xi/2)/\abs\xi$, which is bounded away from zero on this closed ball. Repeated differentiation of the inverse function identity then bounds every higher derivative. We refine the parameter subcharts so that the closure of each is contained in $W^+\cap\Psi^{-1}(O_l^+)$ for one $l$; this is possible because the sets $O_l$ cover $\Psi(\overline W)$ and $\overline W$ is compact. The maps $\xi^{(l)}\circ\Psi$ then extend smoothly past these closures, and for every fixed $j$ their derivatives through order $j$ are bounded there. This verifies, at each use, the condition on compact subcharts in \cref{ch11:thm:terminal-anchor}. By the chain rule, the derivative of order $j$ of $\overline R_{\mathrm{sat}}\circ\Psi$ is a finite sum of contractions of $D^aR$, $1\le a\le j$, with derivatives of $\xi^{(l)}\circ\Psi$. The bound \eqref{ch27:eq:residual-interior-derivatives} and the conversion from the norm $\norm\cdot_{\mathrm{root}}$ to Euclidean norms at the fixed side $n$ bound every term. Since the local expressions agree on overlaps, these bounds concern one smooth function $\overline R_{\mathrm{sat}}$ on a neighborhood of $\mathcal K$. This proves \eqref{ch27:eq:residual-chart-transfer}. We note that no derivative of a gauge transformation chosen as a function of $U$ was taken.
\end{proof}

The next lemma is a local version of \cref{ch11:lem:flat-lifts} for small constant commuting configurations. Unlike that result, it requires no condition on the side $m$. It is used for the chart of \cref{ch27:thm:central-stiff-chart} and for the lower bound in \cref{ch27:thm:sharp-normalizer}.

\begin{lemma}\label{ch27:lem:local-flat-admission}
There exists $\epsilon_{\mathrm{loc}}>0$, depending only on the fixed domains of the classical background fields, of the local constraint coordinates and Haar disintegration densities, and of the based gauge transformations used in \cref{ch09:thm:sequential-density}, and in particular independent of the preceding depth and of $\gamma$, with the following property. Let $m\ge4$, let $H_1,H_2,H_3\in\su$ commute, and suppose that $\epsilon=\max_i\abs{H_i}/m<\epsilon_{\mathrm{loc}}$. Let $c$ be the configuration on $\Lat m$ with $c_e=e^{H_i/m}$ on every link $e$ in direction $i$. Then $c$ and its constant commuting refinements with links $\exp(H_i/(mM^\ell))$ on $\Lat{mM^\ell}$, $\ell\ge1$, together with their representatives in the block axial gauge, lie in the interior of these domains for one RG step, with a margin independent of $m$, of the depth, and of $\gamma$. For every depth $d\ge0$ we have $E_d(c)=0$. In the free logarithmic coordinates relative to the coarse-field lift $U_0(c)$, the refinement has $z=0$; this point is the conditional constrained minimizer $z_d^*(c)$, and the corresponding normalized fluctuation variable is $w=0$. The lemma imposes no condition on the other flat configurations on $\Lat m$.
\end{lemma}

\begin{proof}
We check the domain conditions directly, without using a neighborhood of the small-field event. We use the identities for commuting roots in \cref{ch11:lem:flat-lifts}, but not its condition on the minimum side. For one averaging step, let
\[
 a_i=e^{H_i/(Mm)},\qquad c_i=a_i^M,
\]
where $a$ denotes the constant configuration on $\Lat{Mm}$ with these link variables. In the block averaging map \eqref{ch01:eq:ordinary-map}, every translated path with endpoint connectors $F_{c,x}$ has the same transport $a_i^M$ as the reference path $C_c$, since all factors commute and the paths have the same displacement. Hence the logarithms of all based loop holonomies vanish, $T_Ma=c$, and no exceptional value of $T_M$ occurs.

We write $M=2R_M+1$. In a centered block with center $v$, the based gauge transformation to the block axial gauge at $x=v+r$ is $k(x)=\prod_ja_j^{r_j}$, where $\abs{r_j}\le R_M$. By commutativity, we have
\begin{equation}\label{ch27:eq:local-flat-margin}
 \abs{\Log k(x)}\le\frac{3R_M}M\epsilon,\qquad\max_e\abs{\Log a_e}\le\epsilon/M,\qquad\max_e\abs{\Log U_0(c)_e}\le\epsilon.
\end{equation}
A transformed link in the interior of a block is the identity. On a link between two blocks in direction $i$, the offsets $r_i$ at its endpoints differ by $1-M$, and the transformed link is $a_i^M=c_i$. Thus the configuration in the block axial gauge is exactly the coarse-field lift $U_0(c)$ of \cref{ch01:chapter}, and all free logarithmic coordinates and the logarithms on the eliminated edges $e^*_c$ vanish. Since the derivative of the block averaging constraint with respect to the eliminated edge is $M^{-2}I_3$ there, the point lies in the domain of the local constraint coordinates, with positive Jacobian. The Haar factors are positive on the small link ball.

We now choose the margin. Let $b_*>0$ be smaller than $r$, than the radii $r_*$ and $r_{\mathrm{sym}}$ and the constant $\kappa_{\mathrm{sym}}$ of \cref{ch07:thm:all-root-classical,ch07:lem:classical-symmetries}, than the radius $r_{\mathrm{lift}}$ of the $C^1$ ball of fine potentials in \cref{ch07:lem:classical-symmetries}, and than the fixed radii of the coarse-field, constraint, Haar disintegration, and gauge domains of one RG step in \cref{ch09:thm:sequential-density}. These are the radii used in the choice of $r_{\mathrm{flat}}$ in \cref{ch11:lem:flat-lifts}. There are only finitely many types of words in the construction of one RG step. Let $C_{\mathrm{geo},J}\ge1+3R_M/M$ be a bound for their lengths and for the sums of the offsets in their based gauge transformations, measured in units of the output lattice of the RG step. This bound does not depend on the side, since the words are translates of the words in one fixed block, and there are only $J$ successive block sizes. Finally, we require
\[
 4C_{\mathrm{geo},J}\epsilon_{\mathrm{loc}}<b_*.
\]
The logarithm of a product of commuting small factors is bounded by its word length times the largest logarithm of a factor. Thus \eqref{ch27:eq:local-flat-margin} and this choice verify every intermediate condition on coarse fields, tree gauges, and gauge transformations, with a fixed margin. At a finer side $mM^l$ the link bound is $\epsilon M^{-l}$, and none of these inequalities becomes worse with the number of averaging steps. The gauge identity of \cref{ch07:lem:classical-symmetries} applies, because both representatives lie in its ball of radius $r_{\mathrm{sym}}$ and the logarithms of the gauge transformations are below $\kappa_{\mathrm{sym}}$.

We prove that the effective classical action vanishes by induction on $d$, simultaneously for all sides $m\ge4$ and all constant commuting configurations as in the statement. The comparison below concerns real configurations and real free coordinates. No minimum and no positive Hessian is asserted for complex coarse fields. The continuation in a complex parameter below concerns only the analytic identity for the minimizer, after it has been proved near real parameter values. For $d=0$, the Wilson action vanishes at the flat configuration $c$. Suppose that the claim holds at depth $d$. The refinement $a$ has side $Mm$ and satisfies the smaller bound $\epsilon/M$. By the induction hypothesis, we have $E_d(a)=0$, and by the gauge invariance just checked, $E_d(U_0(c))=E_d(a)=0$. By the definition of the effective classical action in \cref{ch01:chapter}, for the actions and minimizers of \cref{ch09:thm:sequential-density}, we have
\[
 E_{d+1}(c)=MF_d(c,z_d^*(c))=M\min_zF_d(c,z),\qquad F_d(c,z)=E_d(b(c,z)),
\]
where the minimum is over the domain of the classical background field. The free point $z=0$ lies in this domain by the margins verified above; this does not presuppose that $z=0$ lies in a fluctuation cutoff domain centered at $z_d^*(c)$. Since $F_d(c,0)=0$, the minimum is at most zero, and nonnegativity (\cref{ch08:thm:classical-cutoff}) implies that $E_{d+1}(c)=0$. This completes the induction, and it also shows that $E_d(U_0(c))=0$ at every depth. In other words, the iteration uses exact commuting roots, whose potential in units of the coarse lattice is $H_i/m$ at every side and whose first spatial differences vanish; no loss of domain accumulates.

It remains to identify $z=0$ with the conditional constrained minimizer. In the coordinates of \cref{ch09:thm:sequential-density}, $z_d^*$ is the analytic branch of constrained minimizers through $z_d^*(I)=0$. Since the point $z=0$ attains the minimum of $F_d(c,\cdot)$, we have $D_zF_d(c,0)=0$. At $c=I$ the constrained Hessian $K_d(I)$ is positive. By \cref{ch27:lem:smooth-charts}(1), applied to $D_zF_d$, the critical point near $0$ is then locally unique for $c$ near $I$. For each fixed side and depth, we find $z_d^*(e^{tH/m})=0$ for real $t$ near zero. The minimizer is holomorphic on the common domain of coarse fields of \cref{ch09:thm:sequential-density}, and the factor four in the choice of $\epsilon_{\mathrm{loc}}$ keeps $e^{tH/m}$ in this domain for complex $\abs t<2$. Each component of $t\mapsto z_d^*(e^{tH/m})$ is therefore holomorphic on $\abs t<2$ and vanishes on an interval around zero. Its Taylor coefficients at zero vanish, and continuation through overlapping discs gives $z_d^*(e^{tH/m})=0$ for $\abs t<2$, in particular at $t=1$. The radius of local uniqueness at the origin need not be uniform; the common domain and the margins are. Since the normalization $z-z_d^*(c)=g_dK_d^{-1/2}w$ is invertible, $z=z_d^*(c)$ corresponds to $w=0$, which lies in the interior of every fluctuation cutoff domain. By \cref{ch12:thm:replacement-family}, the reconstruction maps $\RepMap$, whose gauge transformations are based at the coarse vertices, preserve these properties. This completes the proof.
\end{proof}

\begin{theorem}\label{ch27:thm:central-stiff-chart}
Consider the stopped measures of \cref{ch27:sec:stopped}, with $L$, $n\in4\N$, $M$, $J$, $\Theta$, and $\gamma_0$ fixed before $\gamma$, and let $g=\sqrt{\gamma/n}$. Let $d_0$ denote the forward lattice gradient on $\Lat n$ (not a depth) and $d_0^*$ its adjoint, the discrete divergence, both acting componentwise on $\su$-valued functions and link arrays, and let
\[
 \mathcal S_n=\Bigl\{s=(s_i(x))\in\su^{\Links n}:d_0^*s=0,\ \sum_xs_i(x)=0\ (i=1,2,3)\Bigr\},
\]
and $d_n=\dim\mathcal S_n=6n^3-6$. There exist $\rho_n,s_n,c_n,C_n>0$ such that the following hold.
\begin{enumerate}
\item The based quotient of $\Conf n$ is a compact manifold of dimension $6n^3+3$, and the based gauge transformations carry Haar measure of total mass one. The map $(X,s)\mapsto V(X,s)=e^{X/n+s}$, which assigns $\exp(X_i/n+s_i(x))$ to the link from $x$ to $x+a_ne_i$, defined for $X\in\R^9$ with $\abs X<\rho_n$ and $s\in\mathcal S_n$ with $\abs s<s_n$, induces coordinates on a neighborhood of the class of the identity in the based quotient. In these coordinates the image of $H_n$ is $J_n(X,s)\,dX\,ds$, where $J_n$ is smooth and strictly positive. The configurations $V(X,s)$ lie in $B_r\subset D_r$. Simultaneous conjugation at the root is not divided out.
\item Let $F_d(X,s)=E_d(e^{X/n+s})$, $f_d(X)=F_d(X,0)$, and $A_d(X)=D_s^2F_d(X,0)$. For every integer $d\ge0$,
\begin{gather*}
 D_sF_d(X,0)=0,\qquad F_d(X,s)=f_d(X)+\tfrac12\ip s{A_d(X)s}+O_n(\abs s^3),\\
 c_nI\le A_d(X)\le C_nI,\qquad F_d(X,s)\ge f_d(X)+c_n\abs s^2.
\end{gather*}
\item For $d=kJ$ and $0<\gamma\le\gamma_0$, write $\overline R_{d,\gamma}(X,s)=\overline R_{d,\gamma}(V(X,s))$. Then, uniformly in $X$, $d$, and $\gamma$,
\begin{gather*}
 \int_{\abs s<s_n}e^{-F_d(X,s)/g^2-\overline R_{d,\gamma}(X,s)}J_n(X,s)\,ds=(2\pi)^{d_n/2}g^{d_n}e^{-f_d(X)/g^2}a_{d,\gamma}(X)\bigl[1+O_n(g)\bigr],\\
 a_{d,\gamma}(X)=\frac{e^{-\overline R_{d,\gamma}(X,0)}J_n(X,0)}{\sqrt{\det A_d(X)}}.
\end{gather*}
The amplitude $a_{d,\gamma}$ has positive upper and lower bounds and a $C^1$ bound, uniformly in $d$ and $\gamma$.
\end{enumerate}
The constants may depend on $n$, $L$, $M$, $J$, $\Theta$, $\gamma_0$, and on the larger chart and the bounds in (P2) and (P3), but not on $d$, on the total number of averaging steps, or on $\gamma\in(0,\gamma_0]$.
\end{theorem}

No positive Hessian is asserted in the nine constant directions $X$: at the identity the quadratic part of $E_0$ vanishes on constant configurations.

\begin{proof}
The proof has five steps. We construct the based quotient and the coordinates $(X,s)$, fix the radii, prove the stationarity in $s$ and the gap at the fixed side $n$, and then apply \cref{ch27:lem:uniform-tube-laplace} in the variable $s$ at each fixed $X$.

\paragraph{Step 1: inputs.}
All bounds in this proof are at the fixed side $n$. The lower bound (P1) holds at every integer $d\ge0$, whether or not an effective interaction is attached to $d$. In the statements involving $\overline R_{d,\gamma}$, we have $d=kJ$, and $R_{d,\gamma}$ is the effective interaction of the density \eqref{ch27:eq:stopped-density}, with the value bound and the analytic norm of that density. Its first derivatives in the chart are obtained from \cref{ch27:lem:residual-derivatives}, on the relatively compact subcharts chosen in Step 3 and with the identity gauge transformation, which extends past their closures. They do not follow from the value bound. The derivative bounds for the classical actions in fixed charts come from \cref{ch07:thm:all-root-classical}: restricted to the finitely many coordinates at side $n$, its coefficient bounds give bounds for ordinary derivatives, with constants depending on $n$. The exact translation invariance of $E_d$ is \cref{ch07:lem:classical-symmetries}. The vanishing of $E_d$ and the domain conditions for small constant commuting configurations are proved in \cref{ch27:lem:local-flat-admission}, with no condition on the minimum side. Finally, (P4) allows us to apply \cref{ch09:thm:sequential-density,ch11:thm:terminal-anchor} for every $0<\gamma\le\gamma_0$.

\paragraph{Step 2: the based quotient.}
We fix a periodic spanning tree of the lattice graph $\Lat n$. There exists a unique based gauge transformation that makes every tree link the identity. It is obtained successively from the root, by prescribing its value at a new vertex from the tree link leading to that vertex. The remaining links are $3n^3-(n^3-1)=2n^3+1$ independent non-tree links. This change of variables has an exact interpretation for the measure. We condition on the preceding tree variables and use a left or right translation of Haar measure at the next tree link. This replaces that link by the value of the gauge transformation at the new vertex, with Haar measure. At each non-tree link the two endpoint factors are determined by the tree variables, and its change of variables is again a Haar translation. By Fubini's theorem, the image of $H_n$ is the product of Haar probability measures in the $n^3-1$ values of the based gauge transformation and in the $2n^3+1$ non-tree link variables. Integrating out the gauge variables gives one. In particular the based quotient is the compact product $\SU^{2n^3+1}$, of dimension $6n^3+3$, and no conjugation at the root has been divided out from the non-tree link variables.

\paragraph{Step 3: the coordinates and the radii.}
The gradient is injective on $\su$-valued vertex functions that vanish at the root: if the gradient of such a function vanishes, the function is constant on the connected graph and hence zero. The image of these gradients has dimension $3(n^3-1)$, and its orthogonal complement in the $9n^3$-dimensional space of link arrays is $\ker d_0^*$, of dimension $6n^3+3$. The nine arrays that are constant in position lie in this complement, and their orthogonal complement within it is $\mathcal S_n$, of dimension $6n^3-6$. The orthogonal decomposition can be constructed explicitly. For an array $A$, the equation $d_0^*d_0\xi=d_0^*A$ has a unique solution $\xi$ with mean zero, by diagonalization of this positive matrix on mean-zero vertex functions. Subtracting $d_0\xi$ and then the spatial means of the three components, we obtain the component in $\mathcal S_n$.

We consider the map that sends $(X,s)$ to $e^{X/n+s}$ and then to the non-tree link variables of its representative in the tree gauge. At $(0,0)$ its derivative is the projection along gradients onto the non-tree link coordinates. Indeed, the linearized tree gauge fixing sends a link logarithm array $A$ to $A-d_0\xi$, where $\xi$ vanishes at the root and $A-d_0\xi$ vanishes on the tree, and then reads off the non-tree links. The kernel of the derivative is the image of $d_0$ on functions vanishing at the root. The derivative is therefore injective on the complement $\R^9\oplus\mathcal S_n$ constructed above, and invertible there, since the dimensions agree. By \cref{ch27:lem:smooth-charts}(1), the map is a diffeomorphism near $(0,0)$. Pulling back the product of Haar measures on the non-tree links, whose density in exponential coordinates is smooth and positive near the identity, we obtain a smooth strictly positive density $J_n(X,s)$. Its bounds and the bounds for its derivatives of fixed order on smaller closed coordinate balls depend only on $n$ and on these balls.

We now fix the radii, independently of $d$ and $\gamma$. We shrink the balls so that $\max_{x,i}\abs{X_i/n+s_i(x)}<r/2$, and choose slightly larger balls with the same property. We also require $2\rho_n/n<\epsilon_{\mathrm{loc}}$, with $\epsilon_{\mathrm{loc}}$ from \cref{ch27:lem:local-flat-admission}, and put the larger balls inside the charts of radii $r_*$ and $r_{\mathrm{sym}}$ of \cref{ch07:thm:all-root-classical,ch07:lem:classical-symmetries}. More precisely, we choose the product $\mathcal C$ of the two coordinate balls in the statement and a larger product $\mathcal C^+$ with $\overline{\mathcal C}\subset\mathcal C^+$, such that $\overline{\mathcal C^+}$ lies in the chart just constructed and satisfies all these strict bounds on link logarithms. These finitely many conditions are compatible with positive radii. The map $(X,s)\mapsto e^{X/n+s}$ and the quotient chart extend smoothly to a neighborhood of $\overline{\mathcal C^+}$, and the gauge transformation used here is the identity. Every derivative of fixed order of the chart is therefore bounded on this closure, with constants depending only on $n$. This verifies the condition on compact subcharts in \cref{ch11:thm:terminal-anchor} and \cref{ch27:lem:residual-derivatives}, both for the integration in $s$ and for the derivative of the amplitude in $X$. The configurations $V(X,s)$ lie in $B_r\subset D_r$, with link logarithms in the ball $B_{r_1}$ of \cref{ch27:lem:residual-derivatives}, for a fixed $r_1\in(r,\min(\rho,\pi))$; in particular $\eta=1-r_1/\rho$ is fixed. Every commuting point $X$ used here satisfies $\max_i\abs{X_i}/n<\epsilon_{\mathrm{loc}}$, so $E_d$ vanishes there at every depth.

\paragraph{Step 4: stationarity and the gap.}
Fix a constant array of logarithms $A_i(x)=X_i/n$. Translation by any lattice vector fixes this array. Differentiating the exact translation invariance of $E_d$, we find that the gradient $DE_d(e^A)$ in link logarithm coordinates is constant in position for each direction and color. Its pairing with every array of spatial mean zero vanishes, and
\begin{equation}\label{ch27:eq:stiff-stationarity}
 D_sF_d(X,0)=0
\end{equation}
for every $d$ and every $X$ in the chart. This argument concerns $E_d$ only, and it does not set any derivative of the effective interaction or of the Haar density to zero.

We now prove the gap at the fixed side. The logarithm of a plaquette at the identity has the expansion $d_1A+O(\abs A^2)$ in link logarithms, where
\[
 (d_1A)_{ij}(x)=A_j(x+e_i)-A_j(x)-A_i(x+e_j)+A_i(x)
\]
is the unscaled lattice curl. Since $4q(e^Y)=\abs Y^2/2+O(\abs Y^4)$, it follows that
\[
 E_0(e^A)=\tfrac12\sum_{x,\,i<j}\abs{A_j(x+e_i)-A_j(x)-A_i(x+e_j)+A_i(x)}^2+O_n(\abs A^3),
\]
where $e_i$ denotes one lattice step. At the Fourier mode $m\in\Z^3/n\Z^3$, let $\eta_i(m)=e^{2\pi im_i/n}-1$. For each color,
\[
 \sum_{i<j}\abs{\eta_ia_j-\eta_ja_i}^2=\abs\eta^2\abs a^2-\abs{\eta^*a}^2.
\]
Since the zero mode is absent on $\mathcal S_n$ and $\eta^*a=0$ there, the Hessian of $E_0$ at the identity is at least $\lambda_nI$ on $\mathcal S_n$, where $\lambda_n=4\sin^2(\pi/n)>0$. All inequalities between functions and Hessians here concern real configurations and real tangent vectors. Since $E_d-\kappa E_0\ge0$ near the identity by (P1) and vanishes at the identity, its Hessian at this point is positive semidefinite. This implies
\[
 D_s^2F_d(0,0)\ge\kappa\lambda_nI.
\]
By the uniform bound on third derivatives in (P2), we have
\[
 \norm{D_s^2F_d(X,s)-D_s^2F_d(0,0)}\le C_n(\abs X+\abs s).
\]
We choose the radii so that the right side is at most $\kappa\lambda_n/2$; the upper derivative bounds in (P2) give a uniform upper bound. Then $A_d(X)=D_s^2F_d(X,0)\ge\kappa\lambda_nI/2$, and Taylor's formula with integral remainder and \eqref{ch27:eq:stiff-stationarity} give
\[
 F_d(X,s)=f_d(X)+\tfrac12\ip s{A_d(X)s}+O(C_n\abs s^3),\qquad F_d(X,s)-f_d(X)\ge\tfrac14\kappa\lambda_n\abs s^2.
\]
This proves part (2), after decreasing $c_n$.

\paragraph{Step 5: integration in $s$ and the amplitude.}
On the larger $s$-ball we apply \cref{ch27:lem:uniform-tube-laplace}, at each fixed $X$, with
\[
 V(X,s)=F_d(X,s)-f_d(X),\qquad\delta=g^2,\qquad a(X,s)=e^{-\overline R_{d,\gamma}(X,s)}J_n(X,s),
\]
the rank $d_n$, and the Hessian $L=A_d(X)$. All these functions and the Hessian field are smooth in $(X,s)$ on the fixed real chart, hence jointly Borel, and we choose a fixed smooth cutoff in $s$, equal to one on a smaller fixed ball and supported in the ball $\abs s<s_n$. The phase bounds were proved in Step 4. For the amplitude, let $B_n=\sup_{D_r}\abs{\overline R_{d,\gamma}}$, which is bounded by (P3). By \eqref{ch27:eq:residual-central-derivatives} and the mean value theorem on the convex $s$-ball,
\[
 \abs{a(X,s)-a(X,0)}\le e^{B_n}\bigl(\norm{J_n}_\infty3n^{3/2}K_1+\norm{D_sJ_n}_\infty\bigr)\abs s.
\]
The positive lower and upper bounds follow from $e^{-B_n}\le e^{-\overline R_{d,\gamma}}\le e^{B_n}$ and the positivity of $J_n$. Every hypothesis of \cref{ch27:lem:uniform-tube-laplace} therefore holds with constants $c_0,C_0$ depending only on the fixed data. The case $P=1$ of \eqref{ch27:eq:pointwise-laplace} gives the integral with the cutoff. The additive error $O(g)$ becomes a relative error because the amplitude $a(X,0)/\sqrt{\det A_d(X)}$ has a fixed positive lower bound. The lower bound $F_d-f_d\ge c_n\abs s^2$ holds on the whole ball $\abs s<s_n$, and so do the amplitude bounds. By \eqref{ch27:eq:tube-tail}, for $g\le1$ and after factoring out $e^{-f_d(X)/g^2}$, the difference between the integral with the cutoff and the integral over the whole ball is at most $Cg^{d_n}e^{-c'/g^2}$, which is $O_n(g^{d_n+1})$. If $\gamma_0/n>1$, then for $1<g^2\le\gamma_0/n$ both the integral and the main term are bounded above and below by positive constants depending only on the fixed data, and the asserted formula holds there after enlarging the constant. We obtain
\[
 (2\pi)^{d_n/2}g^{d_n}e^{-f_d(X)/g^2}\frac{e^{-\overline R_{d,\gamma}(X,0)}J_n(X,0)}{\sqrt{\det A_d(X)}}\bigl[1+O_n(g)\bigr].
\]

For the $C^1$ bound of the amplitude, we have
\[
 D_X\log a_{d,\gamma}(X)=-D_X\overline R_{d,\gamma}(X,0)+D_X\log J_n(X,0)-\tfrac12\tr\bigl(A_d(X)^{-1}D_XA_d(X)\bigr).
\]
The first term is bounded by $3n^2K_1$, by \eqref{ch27:eq:residual-central-derivatives}; the value bound alone would not give this estimate. The trace is bounded by $d_n\norm{A_d^{-1}}\norm{D_XA_d}$, and every factor is bounded uniformly, by the fixed chart, the lower bound for the Hessian, and the bound on third derivatives. This proves the bounds for the amplitude, with the phase $f_d$ at finite depth. In particular, no limit of the classical actions as $d\to\infty$ at fixed coupling has been inserted into an exponent divided by $g^2$. All constants have the dependence stated in the theorem.
\end{proof}

\section{Flat configurations and the partition function}\label{ch27:sec:normalizer}

We now describe the flat configurations on $\Lat n$ away from the central triples, that is, the triples of central cycle holonomies. We then prove the two-sided bound for the partition function. Recall from \cref{ch11:lem:flat-lifts} that the flat configurations modulo all periodic gauge transformations are classified by their commuting cycle holonomies modulo simultaneous conjugation. In the based quotient, where simultaneous conjugation is not divided out, the flat set is the set of commuting triples $(H_1,H_2,H_3)\in\SU^3$. We call a flat configuration regular if its cycle holonomies are not all central. A compact regular patch is a compact subset of the flat set in the based quotient containing none of the eight configurations with central cycle holonomies.

\begin{lemma}\label{ch27:lem:regular-flat-tube}
\begin{enumerate}
\item In the based quotient at side $n\ge4$, the set of regular flat configurations is a smooth embedded submanifold of dimension five. The Hessian of $E_0$ is positive definite in the normal directions at every regular flat configuration. On every compact regular patch it has a positive lower bound, and there is a finite atlas of normal coordinates $V(y,v)$, with $y$ in the flat manifold and $v\in\R^{6n^3-2}$, in which the image of $H_n$ has a smooth positive density $J(y,v)$ with respect to $d\mathrm{vol}(y)\,dv$.
\item Consider the stopped measures of \cref{ch27:sec:stopped} and a compact regular patch. Assume either that the patch consists of configurations gauge equivalent to constant commuting links $e^{H_i/n}$ with $\max_i\abs{H_i}/n<\epsilon_{\mathrm{loc}}$, as in \cref{ch27:lem:local-flat-admission}, or that $2\pi/n<r_{\mathrm{flat}}$, where $r_{\mathrm{flat}}$ is the radius of \cref{ch11:lem:flat-lifts}. Assume also that the patch lies in a common larger classical link chart, after fixed gauge transformations. Then there is a normal tube over the patch, fixed independently of $d$ and $\gamma$, on which, for every integer $d\ge0$,
\begin{gather*}
 nE_d(V(y,v))=\tfrac12v^{\mathsf T}H_d(y)v+O(C_n\abs v^3),\\
 c_nI\le H_d(y)\le C_nI,\qquad nE_d(V(y,v))\ge c_n\abs v^2.
\end{gather*}
The normal rank is $6n^3-2$. The constants may depend on $n$, the patch, the larger chart, the constant $\kappa$ of (P1), the derivative bounds of (P2), and the margins of the tube.
\end{enumerate}
\end{lemma}

\begin{proof}
We use the based quotient $\SU^{2n^3+1}$ of non-tree link variables constructed in Step 2 of the proof of \cref{ch27:thm:central-stiff-chart}. By \cref{ch11:lem:flat-lifts}, a flat point of the based quotient is determined by its three commuting cycle holonomies. This identification and its inverse are locally smooth. Indeed, each holonomy is a finite product of non-tree link variables. Conversely, after fixing paths in the tree, the flat transport along every non-tree link is the word in the three commuting cycle transports given by the winding numbers of the closed path that it forms with the tree. Such a word is a smooth product of integer powers.

At a regular triple we choose a noncentral member. Its quaternion vector is nonzero and, after fixing its sign, determines a smooth unit axis on a small patch. Every member of a commuting triple has its vector parallel to that axis. We choose local lifts of the three angles on the corresponding circles and two local coordinates for the axis. Differentiation in the three angles and the two axis coordinates is injective, since the chosen member has nonzero vector. Projection onto five suitable ambient coordinates therefore has invertible derivative. By \cref{ch27:lem:smooth-charts}(1), the regular flat set is a smooth embedded five-dimensional manifold, and its only possible singular points are the eight triples whose members are all central.

Next we determine the kernel of the Hessian, including the count of based gauge directions. By a periodic gauge transformation and a constant conjugation, we conjugate a flat representative to the constant commuting links $U_i^0=e^{\vartheta_i\tau_3/n}$. Such transformations change neither the rank of the Hessian nor its quadratic form on the gauge quotient. We write a variation of the links in left coordinates as $e^{ta_i(x)}U_i^0$. The derivative of the plaquette logarithm is
\[
 (d_Ua)_{ij}(x)=\Ad_{U_i^0}a_j(x+e_i)-a_j(x)-\Ad_{U_j^0}a_i(x+e_j)+a_i(x),
\]
as one sees by differentiating its four ordered factors, since the background plaquette variable is the identity. Since the quadratic part of $E_0$ is $\sum\abs{d_Ua}^2/2$, the kernel of the Hessian is $\{d_Ua=0\}$.

We split the colors into $\R\tau_3$, the neutral color, and its orthogonal plane, the charged color, which we identify with $\C$ so that $\ad_{\tau_3}$ acts as multiplication by $i$. In neutral color the Fourier difference vector is $\eta_i=e^{2\pi im_i/n}-1$. If $\eta\ne0$, the equations $\eta_ia_j-\eta_ja_i=0$ imply $a=\eta\phi$, with $\phi=a_j/\eta_j$ for an index $j$ with $\eta_j\ne0$. These are exactly the gradient directions, and the zero mode gives three real constant neutral directions. In charged color the difference vector is
\[
 \eta_i=e^{i(2\pi m_i+\vartheta_i)/n}-1.
\]
It cannot vanish in all three components, since that would force every $\vartheta_i$ into $2\pi\Z$ and all three holonomies to be central. The same algebra $a=\eta\phi$ shows that every charged mode in the kernel is a covariant gradient. This argument includes the cases in which some $\vartheta_i$ vanish, without division by a possibly vanishing component.

The covariant gradient on vertex functions has a one-dimensional kernel, consisting of the constant neutral functions, since its charged Fourier vectors never vanish and its neutral kernel consists of constants. Its real image has dimension $3n^3-1$. Its restriction to functions vanishing at the root is injective, since a covariantly constant function vanishing at one point vanishes everywhere by transport along links. Hence the image of the based gradients has dimension $3n^3-3$, and after dividing out the based gradients, the kernel has dimension
\[
 (3n^3-1)+3-(3n^3-3)=5.
\]
Two of these directions are infinitesimal simultaneous conjugations at the root, and three are the constant neutral directions. They are exactly the tangent directions of the five-dimensional manifold parametrized above. Since the Hessian is a nonnegative symmetric matrix with no further kernel, it is positive definite on a normal complement. Its least normal eigenvalue has a positive minimum on a compact regular patch, since continuous unit normal vectors over that compact set form a compact set on which the quadratic form does not vanish.

For integration, we give the based quotient $\SU^{2n^3+1}$ its product Riemannian metric, which is bi-invariant, and let $\mathcal F$ be the manifold of regular flat configurations. We use the normal exponential map
\[
 V(y,v)=\operatorname{Exp}_y(v),\qquad y\in\mathcal F,\ v\perp T_y\mathcal F,
\]
of \cref{ch27:lem:smooth-charts}(2). Over a compact neighborhood of a compact regular patch, it is injective for a common small normal radius. We choose finitely many smooth orthonormal trivializations of the normal bundle of $\mathcal F$, with working subcharts relatively compact in larger charts. Since their transitions preserve $y$ and are orthogonal in $v$, a partition of unity on the base extends consistently to the tube. The maps $V(y,v)$, their lifts to configurations, and the normal frames extend smoothly past the closures of the working subcharts, so all derivatives of fixed order of the charts are bounded there. Since the Haar measure of the product group is a constant multiple of its Riemannian volume, its pullback $J(y,v)$ is smooth and positive with respect to $d\mathrm{vol}(y)\,dv$. This proves part (1).

For part (2), on patches of small commuting configurations, the vanishing of the classical actions is proved in \cref{ch27:lem:local-flat-admission}. On a general patch at a side with $2\pi/n<r_{\mathrm{flat}}$, it is the conclusion of \cref{ch11:lem:flat-lifts} for all flat configurations: every averaging step has output side $m\ge n$, and $2\pi/m\le2\pi/n<r_{\mathrm{flat}}$ verifies the condition on the side at each step. By gauge invariance, these zeros transfer to the smooth based representatives used here. Since $E_d\ge0$, its first derivative vanishes on the flat manifold. Since $E_d-\kappa E_0\ge0$ by (P1) and vanishes there, the Hessian of $E_d-\kappa E_0$ is positive semidefinite on real normal vectors. The lower bound of part (1) then implies $H_d=D_v^2(nE_d)(y,0)\ge c_nI$. The uniform derivative bounds of (P2) on the common larger chart give the upper bound and a common cubic Taylor error. If a quotient chart is not itself a representative with small links, we fix a gauge transformation taking its center into $B_r$ and shrink the neighborhood inside the fixed larger classical chart. By compactness, finitely many such fixed gauge transformations suffice. Their derivatives and the bounds of \cref{ch07:thm:all-root-classical} give the same bound by the chain rule, and no gauge transformation depending on the point is needed. We choose the radius of the tube so that the cubic error is at most one quarter of the lower bound for the Hessian times $\abs v^2$. This proves the lower bound for $nE_d$ on the whole smaller tube. All these choices depend only on the listed data. The normal rank is the dimension $6n^3+3$ of the based quotient minus five.
\end{proof}

\begin{theorem}\label{ch27:thm:sharp-normalizer}
The following statements hold.
\begin{enumerate}
\item For every integer $n\ge4$ and every $\kappa>0$ there exists $C_{n,\kappa}<\infty$ such that for $0<g\le1$
\[
 \int_{\Conf n}e^{-\kappa E_0(V)/g^2}\,dH_n(V)\le C_{n,\kappa}g^{6n^3-2},\qquad E_0(V)=4\sum_{p\in\Faces n}q(V_p).
\]
This is an integral over the whole configuration space, including neighborhoods of all eight flat configurations with central cycle holonomies. Divisibility of $n$ by four is not needed, and $C_{n,\kappa}$ depends only on $n$ and $\kappa$.
\item Consider the stopped measures of \cref{ch27:sec:stopped}. There exist $g_0(n)>0$ and $0<c_n\le C_n<\infty$, with the dependence described in \cref{ch27:thm:central-stiff-chart}, such that for all depths $d=kJ$ and all $0<\gamma\le\gamma_0$ with $g=\sqrt{\gamma/n}\le g_0(n)$,
\[
 c_ng^{d_n+4}\le\widehat Z_{n,d,\gamma}\le C_ng^{d_n+4},\qquad d_n=6n^3-6.
\]
Equivalently, $\widehat Z_{n,d,\gamma}$ is comparable to $\gamma^{p_n}$, $p_n=3n^3-1$, uniformly in $d$ and $\gamma$ in this range, at the fixed side $n$. Here $\widehat Z_{n,d,\gamma}$ is the partition function of \eqref{ch27:eq:stopped-density}, with the centered effective interaction. If $Z^{\mathrm{raw}}$ is defined with $R_{d,\gamma}$ in place of $\overline R_{d,\gamma}$, then $\widehat Z_{n,d,\gamma}=e^{R_{d,\gamma}(I)}Z^{\mathrm{raw}}$ exactly.
\item For every $\rho>0$ and $c>0$ there exists $C_{\rho,c}$ such that for $0<g\le1$
\[
 \int_{\abs X<\rho}e^{-cQ(X)/g^2}\,dX\le C_{\rho,c}g^4.
\]
Here $\rho$ is an arbitrary radius, not the analytic radius. More precisely, for $g\le\min(1,\rho^2)$ the ball $\abs X\le\sqrt g$ contributes $O(g^{9/2})$, and each annulus $\varrho/2<\abs X<\varrho$ with $\sqrt g\le\varrho\le\rho$ contributes $O(g^4\varrho)$.
\end{enumerate}
\end{theorem}

The lower bound in (2) comes from a fixed annulus of regular constant commuting configurations in the chart of \cref{ch27:thm:central-stiff-chart}, and it uses only the bound on the values of the centered effective interaction.

\begin{proof}
We prove the upper bound in (1) by covering the based quotient by neighborhoods of the eight central flat configurations, normal tubes over the remaining compact regular part of the flat set, and a compact set without flat configurations. Near the central configurations, we integrate the nonconstant directions with the gap of \cref{ch27:thm:central-stiff-chart}, and the constant directions with the estimate in (3). We then deduce (2) from (1), (P1), and (P3).

\paragraph{Step 1: constant configurations.}
We need an exact lower bound for the Wilson action on constant configurations. We write $U=aI+2v^a\tau_a$ and $W=bI+2w^a\tau_a$ with $a^2+\abs v^2=b^2+\abs w^2=1$. The multiplication rule
\[
 (a,v)(b,w)=(ab-v\cdot w,\ aw+bv+v\times w)
\]
follows directly from the products of the matrices $\tau_a$. Conjugation by $(a,v)$ sends $w$ to $(a^2-\abs v^2)w+2(v\cdot w)v+2a(v\times w)$. Thus the scalar part of $UWU^{-1}W^{-1}$ is
\[
 b^2+\bigl[(a^2-\abs v^2)w+2(v\cdot w)v+2a(v\times w)\bigr]\cdot w=1-2\abs{v\times w}^2,
\]
which implies $q(UWU^{-1}W^{-1})=2\abs{v\times w}^2$ exactly. For $U_i=e^{x_i/n}$ we have $v_i=\sin(\abs{x_i}/(2n))\widehat x_i$, and summing over the $n^3$ plaquettes in each of the three planes gives, continuously also when some $x_i$ vanish,
\begin{equation}\label{ch27:eq:bare-constant-quartic}
\begin{split}
 E_0(e^{X/n})&=8n^3\sum_{i<j}\sin^2(\abs{x_i}/(2n))\sin^2(\abs{x_j}/(2n))\abs{\widehat x_i\times\widehat x_j}^2\\
 &=\frac1{2n}\sum_{i<j}\abs{x_i\times x_j}^2\sinc^2(\abs{x_i}/(2n))\sinc^2(\abs{x_j}/(2n)).
\end{split}
\end{equation}
Since the factors $\sinc^2$ have positive lower and upper bounds on a fixed small ball, $E_0(e^{X/n})$ is comparable to $Q(X)/n$ there. This is a relative bound, valid also in almost commuting directions.

\paragraph{Step 2: the neighborhood of the identity.}
Applying the proof of \cref{ch27:thm:central-stiff-chart} to the Wilson action alone, we obtain, on a fixed neighborhood of the identity in the based quotient,
\begin{equation}\label{ch27:eq:central-bare-bound}
 E_0(e^{X/n+s})\ge E_0(e^{X/n})+c_n\abs s^2\ge c_n'(Q(X)+\abs s^2),
\end{equation}
where the second inequality is \eqref{ch27:eq:bare-constant-quartic}. This uses only the translation invariance of $E_0$, the gap at side $n$, and the smoothness of $E_0$, all verified explicitly in Steps 3 and 4 of that proof. It does not use the stopped density or the divisibility of $n$ by four, and it holds at every integer $n\ge4$.

\paragraph{Step 3: the nine-dimensional estimate.}
We prove (3). The ball $\abs X\le\sqrt g$ has volume $C_9g^{9/2}$, which bounds its contribution. We now consider an annulus $\varrho/2<\abs X<\varrho$ with $\varrho\ge\sqrt g$, and set $X=\varrho Y$ and $\epsilon=g/\varrho^2\le1$. Since $Q$ is homogeneous of degree four, the integral over the annulus is
\[
 \varrho^9\int_{1/2<\abs Y<1}e^{-cQ(Y)/\epsilon^2}\,dY.
\]
On the fixed closed annulus $1/2\le\abs Y\le1$, the zero set of $Q$ is a compact piece of the nonzero cone $\CommMan$. In a fixed small normal tube around it the radius of the base point is bounded below, and by \cref{ch27:lem:commuting-cone} we have $Q(y+b)\ge c'\abs b^2$ and a bounded Jacobian. The tangential volume is finite by the volume formula of \cref{ch27:lem:commuting-cone}. Integrating in the four normal directions, we see that the tube contributes at most $C\epsilon^4$. Off the tube, $Q$ has a positive minimum $q_*$ on the annulus: a sequence with $Q\to0$ would have a limit point in the zero set, hence in the tube. Since $\sup_{u>0}u^2e^{-cq_*u}<\infty$, the integrand off the tube is at most $C\epsilon^4$. The annulus therefore contributes at most
\begin{equation}\label{ch27:eq:dyadic-cone}
 C\varrho^9\epsilon^4=Cg^4\varrho.
\end{equation}
We take the radii $\rho,\rho/2,\rho/4,\dots$ until the last annulus reaches $\sqrt g$. The sum of these radii is at most $2\rho$, and the remaining ball has radius at most $2\sqrt g$ and contributes $O(g^{9/2})$. This proves the bound $C_{\rho,c}g^4$ for $g\le\min(1,\rho^2)$. If $\rho^2\le g\le1$, the volume of the ball, $C\rho^9$, is at most $C\rho g^4$. The statements about the ball and the annuli follow from the same estimates.

\paragraph{Step 4: the whole configuration space.}
Integrating \eqref{ch27:eq:central-bare-bound} against the bounded density of the chart, first in $s$ and then in $X$, we find that the neighborhood of the identity contributes at most
\[
 C_{n,\kappa}g^{d_n}\int_{\abs X<\rho_n}e^{-c_{n,\kappa}Q(X)/g^2}\,dX\le C_{n,\kappa}g^{d_n+4},
\]
by Step 3. To cover the other seven central points, we multiply, for each of the three directions, the links crossing one wrapping coordinate plane in that direction by either $I$ or $-I$, and call the resulting array of central link variables $z$. Since each plaquette contains either no such factor or two canceling ones, $z_p=I$ for every plaquette. The three cycle signs of $z$ are arbitrary, and they give the eight central triples. The map $V\mapsto zV$ preserves every plaquette variable and the product Haar measure, and it commutes with based gauge transformations because $z$ is central. It maps the identity point of the flat set in the based quotient to the corresponding central flat point. Transporting the chart just used, we obtain the same bound near every central point, without dividing by the volume of a stabilizer.

We choose smaller open neighborhoods inside these eight charts; the flat set outside them is a compact regular patch. By \cref{ch27:lem:regular-flat-tube}(1), it is covered by finitely many normal coordinate charts with bounded Haar density. By Taylor's formula as in the proof of part (2) of that lemma, with $E_0$ in place of $E_d$, we have $E_0\ge c_n\abs v^2$ on these tubes after shrinking them. Each such tube contributes at most $Cg^{6n^3-2}$, since its normal rank is $6n^3-2$. The complement of the union of these tubes and of the central neighborhoods is compact and contains no flat configuration. Since $E_0\ge0$ and its zero set consists exactly of the flat configurations, $E_0$ has a positive minimum $e_n$ on this complement. The complement therefore contributes at most $e^{-\kappa e_n/g^2}\le C_{n,\kappa}g^{6n^3-2}$ for $0<g\le1$. Summing over the finite cover, and recalling that the based gauge transformations have mass one, we obtain (1).

\paragraph{Step 5: the stopped measure.}
For the upper bound in (2), we use (P1), which holds at every integer $d\ge0$, and the bound $\abs{\overline R_{d,\gamma}}\le C_n$ of (P3) at the depths $d=kJ$. Enlarging the domain of integration from $D_r$ to $\Conf n$ and applying (1), we obtain
\[
 \widehat Z_{n,d,\gamma}\le e^{C_n}\int_{\Conf n}e^{-\kappa E_0/g^2}\,dH_n\le C_ng^{6n^3-2}.
\]
Only an upper integral has been enlarged, and the partition function is that of the centered density \eqref{ch27:eq:stopped-density}.

For the lower bound, we choose a small fixed annulus of constant commuting configurations $X=(\vartheta_iu)_i$, with $\abs{\bm\vartheta}$ between two fixed positive radii, strictly inside the chart of \cref{ch27:thm:central-stiff-chart}, with positive tangential volume and with $\max_i\abs{X_i}/n<\epsilon_{\mathrm{loc}}/2$. Such an annulus exists at every fixed side, since its radii can be taken arbitrarily small. These prescribed constant commuting refinements and their representatives in the block axial gauge satisfy the domain conditions with the margins of \cref{ch27:lem:local-flat-admission}, which are independent of the depth; no condition on the side is needed for this annulus. By compactness of the annulus and openness of the gauge-invariant set $D_r$, we shrink its fixed normal tube so that it stays inside $D_r$; its points therefore have representatives in $B_r$. On this compact annulus, \cref{ch27:lem:regular-flat-tube} implies that $E_d\le C_n\abs v^2$ and that the Haar density has positive upper and lower bounds. The lower bound for the density times $e^{-C_n}$ bounds the amplitude $e^{-\overline R_{d,\gamma}}J$ from below. We integrate only over $\abs v\le g$ and over a fixed smaller tangential subpatch of positive volume. For $g$ below the fixed radius of the tube, we obtain
\[
 \widehat Z_{n,d,\gamma}\ge c_n\int_{\abs v\le g}e^{-C_n\abs v^2/g^2}\,dv\ge c_n'g^{6n^3-2}.
\]
All the sets used here are subsets of $D_r$. Neither bound requires derivative bounds for the centered effective interaction or any convergence of its restriction to the flat directions as $\gamma\to0$.

Since $d_n+4=6n^3-2=2(3n^3-1)$ and $g^2=\gamma/n$, the two bounds have the asserted form $\gamma^{p_n}$ at the fixed side $n$. Finally,
\[
 e^{-E_d/g^2-(R_{d,\gamma}-R_{d,\gamma}(I))}=e^{R_{d,\gamma}(I)}e^{-E_d/g^2-R_{d,\gamma}}
\]
on the same domain, which proves the relation between the two normalizations. All constants in the lower and upper bounds for $\widehat Z_{n,d,\gamma}$ are uniform in $d$ and $\gamma$; their dependence on the side has not been bounded.
\end{proof}

\section{Linearized flowed cycle logarithms}\label{ch27:sec:covariance}

We now compute the covariance $\Sigma_\theta$ of \eqref{ch01:eq:normal-covariance}, which appears in \cref{s2:thm:regular}. It is the covariance, divided by $\gamma$, of the linear response of the flowed holonomy logarithms at a regular flat connection, under the Gaussian measure defined by the quadratic part of the Yang--Mills action. The computation has three ingredients: the covariance of the transverse Gaussian field at the flat background; the derivative of the flowed cycle logarithms, including the differential of the logarithm; and the projection onto the normal space $\NormalFiber y$, which removes the longitudinal part. We carry out the computation in the continuum and on the lattice, and compare the two. The lattice flow is the Wilson flow of L\"uscher \cite{Luscher2010WilsonFlow}, with the normalization of \cref{ch01:chapter}.

\begin{theorem}\label{ch27:thm:flowed-log-covariance}
Fix $L>0$, $\theta>0$, and a compact regular patch of commuting triples $y=(\vartheta_iu)_{i=1}^3$ with $u\in S^2$ and $0<r_0\le\abs{\bm\vartheta}\le r_1<\pi$. Work in the variables of the unit torus, $\widetilde A(x)=LA(Lx)$, in which the flat background is $\widetilde A_i^0=\vartheta_iu$ and the time $t=\theta L^2$ becomes $\theta$. Let $D_i=\partial_i+\vartheta_i\ad_u$ be the covariant derivative of the background, acting on $\su$-valued one-forms $a=(a_1,a_2,a_3)$ on $\mathbb T_1^3$, and consider the quadratic form
\[
 \frac1{2\gamma}\int_{\mathbb T_1^3}\sum_{i<j}\abs{D_ia_j-D_ja_i}^2\,dx.
\]
Its kernel $\mathcal K$ consists of the covariant gradients $D\phi$ and the constant one-forms with values in $\R u$. The form is positive definite on the quotient by $\mathcal K$. Let $a$ be the centered Gaussian field with distributional values on this quotient, realized on the $L^2$-orthogonal complement of $\mathcal K$, whose covariance is $\gamma$ times the inverse of the positive operator associated with $\int_{\mathbb T_1^3}\sum_{i<j}\abs{D_ia_j-D_ja_i}^2\,dx$ on this complement; it is constructed from its Fourier coefficients in Step 2 of the proof. Let $\mathcal L$ be the derivative at $\widetilde A^0$ of the map that sends a connection to the logarithms of the holonomies of its Yang--Mills heat flow at time $\theta$ around the three coordinate cycles based at $0$, followed by the orthogonal projection onto $\NormalFiber y$, initially defined on smooth perturbations. This positively flowed composition extends to the Gaussian distribution above. It vanishes on $\mathcal K$, and the covariance of $\mathcal L(a)$ is $\gamma\Sigma_\theta(y)$, where $\Pi_{\bm\vartheta}=I-\bm\vartheta\bm\vartheta^{\mathsf T}/\abs{\bm\vartheta}^2$ and
\begin{gather*}
 k_m=2\pi m+\bm\vartheta,\qquad\lambda_m=\abs{k_m}^2,\qquad R_i(m,\bm\vartheta)=\begin{cases}1,&m_i=0,\\ \vartheta_i/(2\pi m_i+\vartheta_i),&m_i\ne0,\end{cases}\\
 d_i=\sum_{m\in\Z^3}\frac{e^{-2\theta\lambda_m}}{\lambda_m}R_i(m,\bm\vartheta)^2,\qquad D=\operatorname{diag}(d_1,d_2,d_3),\qquad\Sigma_\theta(y)=(\Pi_{\bm\vartheta}D\Pi_{\bm\vartheta})|_{\bm\vartheta^\perp}\otimes I_{u^\perp}.
\end{gather*}
Here $\NormalFiber y$ is identified with $\bm\vartheta^\perp\otimes u^\perp$, and these formulas include the cases in which some coordinates of $\bm\vartheta$ vanish. Moreover, the following hold.
\begin{enumerate}
\item On the patch, $cI_4\le\Sigma_\theta\le CI_4$, and $\Sigma_\theta$ and its inverse are smooth, covariant under color rotations, and invariant under $(\bm\vartheta,u)\mapsto(-\bm\vartheta,-u)$. The inverse is
\[
 \Bigl[D^{-1}-\frac{D^{-1}\bm\vartheta\bm\vartheta^{\mathsf T}D^{-1}}{\bm\vartheta^{\mathsf T}D^{-1}\bm\vartheta}\Bigr]\Big|_{\bm\vartheta^\perp}\otimes I_{u^\perp}.
\]
The constant charged mode $m=0$ alone contributes $e^{-2\theta\abs{\bm\vartheta}^2}\abs{\bm\vartheta}^{-2}I_4$.
\item For a smooth perturbation $h$, before applying the flow the Fr\'echet derivative of the cycle logarithms is
\[
 T_ih=J_i^{-1}\int_0^1e^{v\vartheta_i\ad_u}h_i(ve_i)\,dv,\qquad J_i=\int_0^1e^{v\vartheta_i\ad_u}\,dv,
\]
where $J_i^{-1}$ is the differential of the logarithm. Its normal projection annihilates covariant gradients and the neutral color $\R u$, and the linearized flow multiplies the charged transverse Fourier mode $m$ by $e^{-\theta\lambda_m}$.
\item For $N\ge4$ let $\mathcal B_N$ be the set of centered representatives of $\Z^3/N\Z^3$, and set
\[
 \delta_i^N=N\bigl(e^{i(2\pi m_i+\vartheta_i)/N}-1\bigr),\qquad\lambda_m^N=\sum_i\abs{\delta_i^N}^2,\qquad R_i^N=i\vartheta_i/\delta_i^N,
\]
with $R_i^N=1$ if $m_i=\vartheta_i=0$ and $R_i^N=0$ if $\vartheta_i=0\ne m_i$. On the lattice $\Lat N$ of mesh $1/N$ in $\mathbb T_1^3$, consider the background links $e^{\vartheta_iu/N}$, the Gaussian measure defined by the quadratic part of the Wilson exponent $(4N/\gamma)\sum_pq(U_p)$ on the quotient by its kernel, and the derivative of the cycle logarithms after the Wilson flow at lattice time $4\theta N^2$, projected onto $\NormalFiber y$. The covariance of this derivative, divided by $\gamma$, is exactly
\[
 \Sigma_\theta^N(y)=\Bigl(\Pi_{\bm\vartheta}\operatorname{diag}\Bigl(\sum_{m\in\mathcal B_N}\frac{e^{-2\theta\lambda_m^N}}{\lambda_m^N}\abs{R_i^N}^2\Bigr)\Pi_{\bm\vartheta}\Bigr)\Big|_{\bm\vartheta^\perp}\otimes I_{u^\perp},
\]
and $\sup_y\norm{\Sigma_\theta^N(y)-\Sigma_\theta(y)}\le CN^{-2}$.
\item As $\varrho=\abs{\bm\vartheta}\downarrow0$, with $\varrho<r_1<\pi$,
\[
 \Sigma_\theta(y)=\varrho^{-2}I_{\NormalFiber y}+O_\theta(1),\qquad\varrho^2\Sigma_\theta(y)\to I_{\NormalFiber y},
\]
uniformly in the directions of $\bm\vartheta$ and $u$.
\end{enumerate}
The constants, and the bounds for any fixed number of derivatives on the patch, depend on $r_0$, $r_1$, $\theta$, the order of the derivatives, and the margins of the charts, but not on $N$, on $\gamma$, or on any depth. The bounds on the patch are not uniform as $\abs{\bm\vartheta}\to0$.
\end{theorem}

The positive time is needed: for $\theta=0$ the series defining $d_i$ diverges logarithmically, since $R_i=1$ on the plane $m_i=0$. Part (4) is a statement about the explicit matrix $\Sigma_\theta$; it is used in \cref{ch32:chapter} only for a comparison measure.

\begin{proof}
The proof follows the three ingredients described above: Steps 1 and 2 construct the Gaussian field, Steps 3--5 compute the response, and Step 6 performs the projection. Steps 7--10 prove the bounds, the lattice formula, the comparison with the continuum, and the central asymptotics.

\paragraph{Step 1: normalization.}
The map $\widetilde A(x)=LA(Lx)$ sends the flat connection in physical units to $\widetilde A_i^0=\vartheta_iu$ and the time $t=\theta L^2$ to $\theta$. Since the curvature is multiplied by $L^2$, the volume by $L^{-3}$, and $g_3^2L=\gamma$, the quadratic part of the exponent $E_L/(2g_3^2)$ becomes exactly the form in the statement.

\paragraph{Step 2: the Gaussian field.}
We fix an oriented orthonormal basis of $u^\perp$ in which $v\mapsto u\times v$ is multiplication by $i$, and regard the two real charged colors as one complex color. On the Fourier mode $e^{2\pi im\cdot x}$, the operator $D_i$ acts on charged fields as multiplication by $ik_{m,i}$, and the quadratic form on that mode is
\begin{equation}\label{ch27:eq:charged-quadratic}
 \sum_{i<j}\abs{k_{m,i}a_j-k_{m,j}a_i}^2=\lambda_m\abs a^2-\abs{k_m^{\mathsf T}a}^2.
\end{equation}
Since $\abs{\bm\vartheta}\ge r_0$ and $r_1<\pi$,
\[
 \abs{k_0}\ge r_0,\qquad\abs{k_m}\ge2\pi\abs m-r_1\quad(m\ne0),
\]
so $k_m\ne0$ for every $m$. By \eqref{ch27:eq:charged-quadratic} the charged kernel consists of the multiples of $k_m$, which are the charged covariant gradients. In neutral color the form at mode $m$ is $\abs{2\pi m}^2\abs a^2-\abs{2\pi m\cdot a}^2$, whose kernel consists of gradients for $m\ne0$ and of all constants for $m=0$. This proves the description of $\mathcal K$. The form is positive definite on the quotient by $\mathcal K$. We realize the quotient on the $L^2$-orthogonal complement of $\mathcal K$, namely the covariantly transverse one-forms, $\sum_jD_ja_j=0$, that are orthogonal to the constant neutral one-forms. We show in Step 4 that $\mathcal L$ vanishes on $\mathcal K$. Since the form vanishes on $\mathcal K$ as well, the projection along $\mathcal K$ identifies any two complements isometrically for the form and does not change $\mathcal L$. In particular, the law of $\mathcal L(a)$ does not depend on the choice of the complement. On the chosen complement we have $k_m^{\mathsf T}a=0$ at each charged mode, and the covariance divided by $\gamma$ is
\begin{equation}\label{ch27:eq:charged-covariance}
 \lambda_m^{-1}P(k_m),\qquad P(k)=I-kk^{\mathsf T}/\abs k^2.
\end{equation}
This follows by diagonalizing the finite-dimensional form \eqref{ch27:eq:charged-quadratic} and using $\int e^{-x^2/(2\sigma^2)}e^{i\tau x}\,dx=e^{-\sigma^2\tau^2/2}\int e^{-x^2/(2\sigma^2)}\,dx$. We construct all the Fourier Gaussians in this way and take their sum as a distribution: for every $s>1/2$ the expected squared norm in the Sobolev space $H^{-s}$ is finite, since $\sum_{m\ne0}\abs m^{-2-2s}<\infty$. Since $\theta>0$, each flowed normal response considered below is an absolutely summable Gaussian series. The unflowed derivative $T$ in part (2) and Steps~3--4 acts initially on smooth perturbations; its composition with the positive-time linearized flow extends to the Gaussian distribution just constructed.

The complex notation does not double the covariance. We regard the complex Hilbert space of charged fields as a real Hilbert space with inner product $\operatorname{Re}\int a^*b$. For each orthonormal complex Fourier vector $e$, the pair $e,ie$ is real orthonormal, and a precision eigenvalue $\lambda$ assigns the variance $\gamma/\lambda$ to each of the two real coefficients. The realification of a Hermitian covariance $C$ is therefore
\[
 \begin{pmatrix}\operatorname{Re}C&-\operatorname{Im}C\\ \operatorname{Im}C&\operatorname{Re}C\end{pmatrix},
\]
with no extra scalar factor. When $C$ is real, this is $C\otimes I_{u^\perp}$ in spatial and color notation.

\paragraph{Step 3: the derivative of the cycle logarithms.}
We first compute on a smooth perturbation $h$. Let $Y_i=\vartheta_iu$. With the convention $H'(v)=H(v)A(\ell(v))\dot\ell(v)$ of \cref{ch01:def:orbit-space}, the transport along the $i$th cycle at the background is $e^{vY_i}$ at the parameter $v$. Differentiating the transport equation, we find the right-trivialized derivative
\[
 \delta H_i\,H_i^{-1}=\int_0^1e^{v\vartheta_i\ad_u}h_i(ve_i)\,dv.
\]
For the exponential map the corresponding derivative is $\delta(e^{Y_i})e^{-Y_i}=J_i\,\delta Y_i$ with $J_i=\int_0^1e^{v\vartheta_i\ad_u}\,dv$. In neutral color $J_i=1$, and in charged color $J_i=(e^{i\vartheta_i}-1)/(i\vartheta_i)$, with value one at $\vartheta_i=0$. It is invertible on the whole patch because $\abs{\vartheta_i}<\pi$. The differential of the logarithm is therefore $J_i^{-1}$, which proves the formula for $T_i$ in part (2). On the charged Fourier mode $m$ this derivative is the scalar
\[
 \frac{\int_0^1e^{i(2\pi m_i+\vartheta_i)v}\,dv}{\int_0^1e^{i\vartheta_iv}\,dv}.
\]
For $\vartheta_i\ne0$, canceling $e^{i\vartheta_i}-1$ gives $\vartheta_i/(2\pi m_i+\vartheta_i)$. If $m_i=0$, the two integrals are equal, also when $\vartheta_i=0$. If $\vartheta_i=0$ and $m_i\ne0$, the numerator vanishes and the denominator is one. These are exactly the cases in the definition of $R_i$.

\paragraph{Step 4: the normal projection.}
Let $\phi$ be a smooth periodic gauge parameter. Integrating the derivative of $v\mapsto e^{v\vartheta_i\ad_u}\phi(ve_i)$ over $[0,1]$ and using periodicity, we find
\[
 T_i(D\phi)=\vartheta_i\ad_u\phi(0).
\]
As a triple indexed by $i$, this is $\bm\vartheta$ tensored with a vector of $u^\perp$, an infinitesimal simultaneous conjugation at the root, and the normal projection $\Pi_{\bm\vartheta}\otimes(I-uu^{\mathsf T})$ annihilates it. Every response in neutral color is parallel to $u$ and is annihilated as well. Hence the constant neutral one-forms and all other flat tangent directions contribute zero, $\mathcal L$ vanishes on $\mathcal K$, and the normal response is well defined on the quotient, independently of the representative used to compute it.

\paragraph{Step 5: the linearized flow.}
At a flat background $[D_i,D_j]=0$, and the linearization of the Yang--Mills heat flow $\partial_tA_i=\sum_jD_jF_{ji}$ is
\[
 \partial_\theta a_i=\sum_jD_j(D_ja_i-D_ia_j).
\]
Covariant gradients are stationary for this equation. On covariantly transverse fields, $\sum_jD_ja_j=0$, it reads $\partial_\theta a=\sum_jD_j^2a$. The Fourier multiplier on charged modes is $-\lambda_m$, and the linearized flow multiplies the mode $m$ by $e^{-\theta\lambda_m}$. A linearized gauge damping term can only change a covariant gradient, whose normal logarithmic response vanishes by Step 4. This derives the response of the Yang--Mills heat flow itself on the quotient, rather than replacing it by the scalar heat flow at a charged background.

\paragraph{Step 6: the covariance.}
Let $R_m=\operatorname{diag}(R_i(m,\bm\vartheta))$. Applying the response of Steps 3--5 to \eqref{ch27:eq:charged-covariance}, we find the spatial covariance
\[
 \sum_m\frac{e^{-2\theta\lambda_m}}{\lambda_m}\bigl(\Pi_{\bm\vartheta}R_mP(k_m)R_m\Pi_{\bm\vartheta}\bigr)\big|_{\bm\vartheta^\perp}.
\]
For each $i$, including every case in which a coordinate vanishes, $R_ik_{m,i}=\vartheta_i$. Then $R_mk_m=\bm\vartheta$, and the longitudinal term $R_mk_mk_m^{\mathsf T}R_m/\lambda_m$ is annihilated exactly by $\Pi_{\bm\vartheta}$. What remains is $\Pi_{\bm\vartheta}D\Pi_{\bm\vartheta}$ restricted to $\bm\vartheta^\perp$. Since this matrix is real, the realification of Step 2 gives the factor $I_{u^\perp}$. This proves the formula for $\Sigma_\theta$.

\paragraph{Step 7: bounds, inverse, and invariance.}
Every $R_i$ is bounded on the patch. For any fixed number of derivatives in $\bm\vartheta$, the terms of the series are bounded by $C(1+\abs m)^qe^{-c\theta\abs m^2}$, with constants depending on the order, on $r_0$ and $r_1$, and on $\theta$. The sum of these bounds is finite, as one sees by separating the three coordinates and comparing $\sum_{j\in\Z}(1+\abs j)^qe^{-c\theta j^2}$ with a finite initial segment and a convergent integral. Termwise differentiation is therefore valid. The term $m=0$ has $R_i=1$ and contributes
\[
 e^{-2\theta\abs{\bm\vartheta}^2}\abs{\bm\vartheta}^{-2}I_4.
\]
This term gives a positive lower bound on the compact patch, and the summable series gives an upper bound; in particular, all $d_i$ are positive. To invert the form, let $b,v\perp\bm\vartheta$ with $\Pi_{\bm\vartheta}Dv=b$. Then $Dv=b+\alpha\bm\vartheta$ for a scalar $\alpha$, and the condition $\bm\vartheta^{\mathsf T}v=0$ gives
\[
 \alpha=-\frac{\bm\vartheta^{\mathsf T}D^{-1}b}{\bm\vartheta^{\mathsf T}D^{-1}\bm\vartheta}.
\]
This proves the formula for the inverse. Its denominator is positive, and the bounds just proved give smoothness and the two-sided bound. Color rotations act by the corresponding orthogonal maps of $u^\perp$. The reversal $(\bm\vartheta,u)\mapsto(-\bm\vartheta,-u)$ is implemented in the series by $m\mapsto-m$ and complex conjugation of the charged color, since $R_i(m,-\bm\vartheta)=R_i(-m,\bm\vartheta)$ and $\lambda_m(-\bm\vartheta)=\lambda_{-m}(\bm\vartheta)$. Thus the covariance and its inverse have the asserted invariance. This proves part (1).

\paragraph{Step 8: the lattice covariance.}
We compute the lattice covariance directly, without using the continuum. At the background links $U_i^0=e^{\vartheta_iu/N}$, we write a perturbation as $e^{a_i(x)/N}U_i^0$, where $x$ is now an integer lattice coordinate. Differentiating the four factors of the plaquette variable, we find, in charged color,
\[
 \delta\Log U_{p_{ij}(x)}=N^{-1}\bigl\{e^{i\vartheta_i/N}a_j(x+e_i)-a_j(x)-e^{i\vartheta_j/N}a_i(x+e_j)+a_i(x)\bigr\}.
\]
On the Fourier mode $m$ this is $N^{-2}(\delta_i^Na_j-\delta_j^Na_i)$. The coefficient $4N/\gamma$ of the Wilson exponent and $q(e^v)=\abs v^2/8+O(\abs v^4)$ give the quadratic exponent
\begin{equation}\label{ch27:eq:lattice-maxwell-exponent}
 \frac1{2\gamma N^3}\sum_x\sum_{i<j}\abs{\delta_i^Na_j-\delta_j^Na_i}^2.
\end{equation}
Fourier orthonormality uses the normalized volume $N^{-3}\sum_x$. With $\delta=(\delta_i^N)_i$, the corresponding transverse projection is $P_\delta=I-\delta\delta^*/\lambda_m^N$, and the covariance divided by $\gamma$ is $(\lambda_m^N)^{-1}P_\delta$. We treat the quotient by the kernel and its independence of the complement as in Step 2, using the description of the kernel in the proof of \cref{ch27:lem:regular-flat-tube}.

We check the flow factor in the same coordinates. In the Lie-algebra coordinates $b=a/N$ of the links, the quadratic part of $\sum_pq(U_p)$ is $\norm{d_Ub}^2/8$, and its Hessian is $d_U^*d_U/4$. Since the left group coordinates are orthonormal for the group metric at the critical flat configuration, the linearized negative gradient equation is $\partial_sb=-d_U^*d_Ub/4$. On the transverse mode $m$ its eigenvalue is $-\lambda_m^N/(4N^2)$, and at the lattice time $s=4\theta N^2$ the multiplier is exactly $e^{-\theta\lambda_m^N}$.

The derivative of the cycle product, including the differential of its final logarithm, is
\[
 J_i^{-1}\frac1N\sum_{l=0}^{N-1}e^{i(2\pi m_i+\vartheta_i)l/N}.
\]
For $\vartheta_i\ne0$, the formula for a geometric sum and the formula for $J_i$ reduce this to
\[
 \frac{i\vartheta_i}{N\bigl(e^{i(2\pi m_i+\vartheta_i)/N}-1\bigr)}=R_i^N.
\]
For $\vartheta_i=0$ the sum is one if $m_i=0$ and zero otherwise, which are the prescribed values. We conclude that, with $R_m^N=\operatorname{diag}(R_i^N)$,
\[
 R_m^N\delta=i\bm\vartheta,\qquad\Pi_{\bm\vartheta}R_m^NP_\delta(R_m^N)^*\Pi_{\bm\vartheta}=\Pi_{\bm\vartheta}\operatorname{diag}(\abs{R_i^N}^2)\Pi_{\bm\vartheta}.
\]
This equality uses the complex phases of $R_i^N$ before the longitudinal part cancels; the phases can be discarded only afterwards. Summing over the modes in the real covariance, as in Step 2, we obtain the formula for $\Sigma_\theta^N$.

\paragraph{Step 9: comparison with the continuum.}
For centered representatives and $N\ge4$ we have $\abs{k_{m,i}/(2N)}\le\pi/2+r_1/8<5\pi/8$. On this interval the function $\sin x/x$ has a positive minimum, and Taylor's formula gives $\abs{4\sin^2(x/2)-x^2}\le C\abs x^4$. Since $\lambda_m^N=\sum_i4N^2\sin^2(k_{m,i}/(2N))$, we obtain
\begin{equation}\label{ch27:eq:lattice-sine-bounds}
 c\abs{k_m}^2\le\lambda_m^N\le\abs{k_m}^2,\qquad\abs{\lambda_m^N-\abs{k_m}^2}\le CN^{-2}\abs{k_m}^4.
\end{equation}
Also
\[
 \abs{R_i^N}^2=R_i^2\Bigl(\frac{k_{m,i}/(2N)}{\sin(k_{m,i}/(2N))}\Bigr)^2,\qquad\bigl\lvert\abs{R_i^N}^2-R_i^2\bigr\rvert\le CN^{-2}R_i^2k_{m,i}^2\le CN^{-2},
\]
where the continuous extensions at the vanishing cases are understood. In particular $R_i^2k_{m,i}^2=\vartheta_i^2$, also when $m_i=0$, and all these multipliers are bounded. For $F(x)=e^{-2\theta x}/x$ we have $\abs{F'(x)}=e^{-2\theta x}(2\theta/x+x^{-2})$. By the mean value theorem and \eqref{ch27:eq:lattice-sine-bounds}, the difference of corresponding summands is at most
\[
 CN^{-2}e^{-c\theta\abs{k_m}^2}\bigl(1+\abs{k_m}^2+\abs{k_m}^{-2}\bigr),
\]
which is summable uniformly on the patch. The continuum modes not in $\mathcal B_N$ satisfy $\abs{m_i}\ge N/2$ for some $i$, and their Gaussian tail is at most $Ce^{-c'\theta N^2}\le C_\theta N^{-2}$. Summing, we obtain the uniform bound $CN^{-2}$ in part (3). Fixed derivatives in the parameters obey the same bound. Indeed, differentiating the Taylor remainders in the sine expressions leaves a factor $N^{-2}$ times a fixed polynomial in $\abs{k_m}$. All inverse powers of $\lambda_m^N$ and $\lambda_m$ are bounded by the gap on the patch, and the differentiated exponentials add only polynomial factors. The same summable majorant applies, with constants depending also on the order, and smooth local normal frames introduce only constants depending on the margins of the patch.

\paragraph{Step 10: the central asymptotics.}
Let $\varrho=\abs{\bm\vartheta}\downarrow0$ with $\varrho<r_1<\pi$. The nonzero modes still satisfy $\abs{k_m}\ge2\pi\abs m-r_1$, and their multipliers $R_i$ are bounded uniformly in all directions, since $\abs{2\pi m_i+\vartheta_i}\ge\pi$ for $m_i\ne0$. Their total contribution is $O_\theta(1)$. The zero mode contributes
\[
 e^{-2\theta\varrho^2}\varrho^{-2}I_4=\varrho^{-2}I_4+O_\theta(1).
\]
Since the projection onto the normal space has norm one, this proves both assertions of part (4), uniformly in the directions. It also shows why the bounds on the regular patch cannot be extended uniformly to the central point.
\end{proof}

\section{The stopped measure near regular flat configurations}\label{ch27:sec:terminal}

We now combine the preceding results. The first part of the next proposition is the Laplace approximation of the stopped measure transverse to a compact patch of regular flat configurations. The second part is an exact decomposition of the covariance $\Sigma_\theta^N$ of \cref{ch27:thm:flowed-log-covariance} at the flat reconstruction, obtained by completion of squares for Gaussian measures in the constrained coordinates of \cref{ch09:thm:sequential-density}. In \cref{ch31:chapter} this decomposition identifies the covariance of the Gaussian approximation obtained at finitely many scales with $\Sigma_\theta$.

\begin{proposition}\label{ch27:lem:terminal-gaussian-telescope}
Consider the stopped measures of \cref{ch27:sec:stopped} at the side $n$, a compact regular patch, and a fixed normal tube over a larger compact regular patch whose closure lies in $D_r$. Assume that $2\pi/n<r_{\mathrm{flat}}$, where $r_{\mathrm{flat}}$ is the radius of \cref{ch11:lem:flat-lifts}, which lies below the fixed margins of all classical, constraint, Haar disintegration, and gauge domains. For a patch of small commuting configurations as in \cref{ch27:lem:local-flat-admission}, the margins of that lemma may be used instead of this condition.
\begin{enumerate}
\item There is a finite atlas of normal coordinates $V(y,v)$ over the patch, of normal rank $\mathfrak d_n=6n^3-2=d_n+4$, in which the image of $H_n$ has a smooth positive density $J(y,v)$, and for every integer $d\ge0$
\begin{gather*}
 nE_d(V(y,v))=\tfrac12v^{\mathsf T}H_d(y)v+O_n(\abs v^3),\\
 c_nI\le H_d(y)\le C_nI,\qquad nE_d(V(y,v))\ge c_n\abs v^2.
\end{gather*}
Let $\chi$ be a fixed normal cutoff equal to one near $v=0$, let $f$ be a bounded measurable function of $y$ with compact support in the patch, and let $P_y$ be a family of polynomials of a fixed degree with bounded measurable coefficients. Put
\[
 z_0=H_d(y)^{1/2}v/\sqrt\gamma,\qquad a_{d,\gamma}(y,v)=e^{-\overline R_{d,\gamma}(V(y,v))}J(y,v).
\]
Then for $d=kJ$ and $0<\gamma\le\gamma_0$, with the partition of unity of the atlas understood and the insertion extended by zero outside the charts,
\begin{align*}
 &\widehat Z_{n,d,\gamma}\E_{\widehat\nu_{n,d,\gamma}}[f(y)\chi(v)P_y(z_0)]\\
 &\qquad=(2\pi\gamma)^{\mathfrak d_n/2}\Bigl[\int f(y)\frac{a_{d,\gamma}(y,0)}{\sqrt{\det H_d(y)}}\E P_y(G_{\mathfrak d_n})\,d\mathrm{vol}(y)+O_{n,f,P}(\sqrt\gamma)\Bigr].
\end{align*}
The error is uniform in $d$ and $\gamma$. Given $y$, the moments of $z_0$ under the normal conditional law, normalized by its own normal integral, differ from those of $G_{\mathfrak d_n}$ by $O_n(\sqrt\gamma)$, and all fixed moments of $z_0$ are bounded. The tangential density may vary with $\gamma$ within its bounds, without converging. Here $\widehat Z_{n,d,\gamma}$ is the partition function of \cref{ch27:thm:sharp-normalizer}. For every nonnegative $f$ as above with $\int f\,d\mathrm{vol}>0$ there exists $c_{n,f}>0$ such that $\E_{\widehat\nu_{n,d,\gamma}}[f(y)\chi(v)]\ge c_{n,f}$ for all depths $d=kJ$ and all sufficiently small $\gamma$.
\item Suppose in addition that the cycle holonomies of the patch have logarithms $y=(\vartheta_iu)_i$ with $0<r_0\le\abs{\bm\vartheta}\le r_1<\pi$, and fix $\theta>0$. Let $K\ge0$, $N=nB^K$, $n_j=nB^j$, $d=JK$, and $H_K^{\mathrm{act}}(y)=D_v^2(nE_{JK})(y,0)$. Consider the reconstruction of a configuration on $\Lat N$ from the stopping field $V$ on $\Lat n$ and the normalized fluctuation variables $w_j=(w_{j,l})_{0\le l<J}$ of the RG steps $j=1,\dots,K$, given by the triangular coordinates
\[
 z_{j,l}=z_{j,l}^*+g_{j,l}K_{j,l}^{-1/2}w_{j,l}
\]
of \cref{ch09:thm:sequential-density}, computed in smooth local charts in which the expressions in different gauges agree, and satisfying $T_M^{JK}U=V$. At the flat reconstruction of the flat stopping field $V(y,0)$, where all $w_j$ vanish, differentiate the composition of this reconstruction with the map that sends a configuration on $\Lat N$ to the logarithms of the cycle holonomies, based at the root, of its Wilson flow at physical time $\theta L^2$, followed by the orthogonal projection onto $\NormalFiber y$. Normalize the normal variable of the stopping field by $v=\sqrt\gamma(H_K^{\mathrm{act}})^{-1/2}z_0$. After division by $\sqrt\gamma$, denote the resulting linear maps by $A_{0,K}(y):\R^{\mathfrak d_n}\to\NormalFiber y$ and $A_{j,K}(y):\R^{D_j}\to\NormalFiber y$, $1\le j\le K$, where $D_j=6(n_j^3-n_{j-1}^3)$ is the number of real normalized fluctuation variables of the $j$th RG step. Then for every finite $K$,
\[
 A_{0,K}A_{0,K}^{\mathsf T}+\sum_{j=1}^KA_{j,K}A_{j,K}^{\mathsf T}=\Sigma_\theta^N(y),\qquad\norm{A_{0,K}}_{\mathrm{HS}}^2+\sum_{j=1}^K\norm{A_{j,K}}_{\mathrm{HS}}^2\le C.
\]
Each $A_{j,K}$ includes the factors $g_{j,l}/\sqrt\gamma$, the inverse square roots of the constrained Hessians at the flat background, and the derivative of the composition with all finer reconstruction steps. If $T_K$ denotes the response of the normal variable of the stopping field before normalization and $H_K^E=D_v^2E_{JK}(y,0)$ in the same normal coordinates, then
\[
 H_K^{\mathrm{act}}=nH_K^E,\qquad A_{0,K}A_{0,K}^{\mathsf T}=n^{-1}T_K(H_K^E)^{-1}T_K^{\mathsf T}.
\]
The same identities hold for the reconstruction maps $\RepMap$ of \cref{ch12:thm:replacement-family}.
\end{enumerate}
The constants depend on $n$, $L$, $\theta$, $M$, $J$, $\Theta$, the patch, the larger tube, the bounds for the polynomials, and the fixed analytic domains, with the dependence described in item~(6) of \cref{ch01:conv:constants}. They are independent of $K$, of the depth, and of $\gamma\in(0,\gamma_0]$.
\end{proposition}

The identities in part (2) concern the Gaussian quadratic model at the flat reconstruction; they do not assert that the normalized fluctuation variables are independent under the interacting measure. The normal responses of the stopping field, including those of the constant charged modes, are part of the identity: for $K=0$ the block $A_{0,0}$ gives the whole covariance.

\begin{proof}[Proof of part (1) of \cref{ch27:lem:terminal-gaussian-telescope}]
We first check that the flat configurations and their refinements lie in the domains of the construction, separately from the normal integral. Then we apply \cref{ch27:lem:uniform-tube-laplace} in the normal coordinates of \cref{ch27:lem:regular-flat-tube}.

\paragraph{Step 1: flat refinements.}
First suppose that $2\pi/n<r_{\mathrm{flat}}$. Fix the side $n$ before the coupling, and let
\begin{equation}\label{ch27:eq:whole-flat-margin}
 \delta_{\mathrm{flat}}=r_{\mathrm{flat}}-2\pi/n>0.
\end{equation}
The radius $r_{\mathrm{flat}}$ lies below all the classical, constraint, Haar disintegration, and gauge margins of one RG step, with the strict margin required in \cref{ch11:lem:flat-lifts}. These margins include the fixed conversions for the words of the block axial gauge. A flat triple of cycle holonomies has commuting logarithms $H_i$ with $\abs{H_i}\le2\pi$. At every averaging step with output side $m\ge n$, its constant representative and its refinement at the next finer side have link logarithms $H_i/m$ and $H_i/(Mm)$, and
\[
 \max_i\abs{H_i}/m\le2\pi/n=r_{\mathrm{flat}}-\delta_{\mathrm{flat}}.
\]
By the computation for commuting products leading to \eqref{ch27:eq:local-flat-margin}, the representative in the block axial gauge is $U_0(c)$, and the free logarithmic coordinates and the logarithms on the eliminated edges vanish. The conclusion of \cref{ch11:lem:flat-lifts} for all flat configurations, with smallest side $n$, verifies every intermediate classical, constraint, based gauge, and small-field condition, for every $K$. The classical action of the free coordinates, which is nonnegative, vanishes at this point. By the uniqueness of the conditional constrained minimizer in the same conclusion, the point is $z_i^*(c)=0$, and each normalized fluctuation variable vanishes. This verifies the hypothesis of part (2) at all the depths involved. The margins and the radii of the fluctuation cutoff domains are fixed by the parameters. No neighborhood of the flat set depending on the cutoffs of the small-field event is used as a normal tube. Under the alternative local hypothesis, we apply \cref{ch27:lem:local-flat-admission} on a slightly larger compact patch satisfying its strict inequality. It gives the same conclusions at every side $m\ge n$ and every depth, and its positive domain margins replace $\delta_{\mathrm{flat}}$ below.

\paragraph{Step 2: phase and amplitude.}
The finite atlas and the estimates for the phase are those of \cref{ch27:lem:regular-flat-tube}, applied on the larger patch and then shrunk. The normal rank is $\mathfrak d_n=6n^3+3-5=6n^3-2=d_n+4$. The vanishing of $E_d$ on the flat set, the lower bound (P1), and the uniform bounds on third derivatives were verified there. The centered effective interaction of \cref{ch11:thm:terminal-anchor} is bounded on $D_r$ by (P3). For its derivatives, we take the normal atlas on the larger tangential patch with a larger normal radius, and finitely many relatively compact parameter subcharts $W_l\Subset W_l^+$ covering the working tube. The maps $\Psi_l(y,v)=V(y,v)$ and their based lifts are smooth on $W_l^+$, as constructed in \cref{ch27:lem:regular-flat-tube}, and extend past $\overline W_l$. Let $\mathcal K$ be the compact union of the images of the closures in the larger tube; it lies in $D_r$ by hypothesis and does not depend on $d$ or $\gamma$. On these compact subcharts we apply \eqref{ch27:eq:residual-chart-transfer}. Finitely many fixed based gauge transformations map neighborhoods of $\mathcal K$ into $B_{r_1}$, with $r<r_1<\rho$ and the fixed margin $\eta$. We refine the subcharts so that each closure lies in one of the larger neighborhoods in the proof of \cref{ch27:lem:residual-derivatives}. Each gauge transformation acts smoothly on all of $\Conf n$. The chart composed with it extends to a neighborhood of the closure of the subchart, and its derivatives of every fixed order are bounded on these finitely many compact closures, independently of $d$ and $\gamma$. These are the conditions on subcharts in \cref{ch11:thm:terminal-anchor}, at each chart of the atlas. The chain rule then gives $\abs{D_{y,v}\overline R_{d,\gamma}(V(y,v))}\le C_nE_*$ on each compact parameter closure, uniformly in the depth and the coupling. The amplitude
\[
 a_{d,\gamma}(y,v)=e^{-\overline R_{d,\gamma}(V(y,v))}J(y,v)
\]
therefore has fixed positive upper and lower bounds and a fixed Lipschitz bound in $v$; it includes the Haar density of the based quotient. Since all insertions in the charts are supported in $D_r$, the indicator of $D_r$ equals one where these coordinates are used. On each normal fiber, with $B_n=\sup_{D_r}\abs{\overline R_{d,\gamma}}$, the mean value theorem gives
\[
 \abs{a_{d,\gamma}(y,v)-a_{d,\gamma}(y,0)}\le e^{B_n}\bigl(\norm J_\infty C_nE_*+\norm{D_vJ}_\infty\bigr)\abs v.
\]
This is the Lipschitz bound in the normal direction required by \cref{ch27:lem:uniform-tube-laplace}; a bound on the values of the effective interaction alone would not imply it.

\paragraph{Step 3: the Laplace approximation.}
We apply \cref{ch27:lem:uniform-tube-laplace} with $\delta=\gamma$, the phase $nE_d$, the Hessian $L=H_d$, and the weight $h$ given by $f$ times the partition of unity of the atlas; the formula for general $f$ follows by splitting $f$ into its positive and negative parts. The phase, the amplitude, and the Hessian are smooth in each real normal trivialization, hence jointly Borel, and we choose the normal cutoff smooth as well. The tests and the polynomial coefficients are measurable, as required in that lemma. We decrease the constant $c_0$ of that lemma and increase $C_0$ to include the bounds for the normal Hessian, the lower bound for the phase, the bounds for the amplitude, and the Lipschitz constant just verified. No matrix $L_\infty$ is substituted in this application. We obtain
\[
 (2\pi\gamma)^{\mathfrak d_n/2}\Bigl[\int f(y)\frac{a_{d,\gamma}(y,0)}{\sqrt{\det H_d(y)}}\E P_y(G_{\mathfrak d_n})\,d\mathrm{vol}(y)+O_{n,f,P}(\sqrt\gamma)\Bigr].
\]
Since the exponent of \eqref{ch27:eq:stopped-density} is $E_d/g^2=nE_d/\gamma$, the left side of \eqref{ch27:eq:global-laplace} is exactly the integral of the insertion extended by zero against the unnormalized stopped density, namely $\widehat Z_{n,d,\gamma}\E_{\widehat\nu_{n,d,\gamma}}[f(y)\chi(v)P_y(z_0)]$. This proves the displayed identity, with the partition function of \cref{ch27:thm:sharp-normalizer}. The statements about conditional moments and bounded moments are part (1) of \cref{ch27:lem:uniform-tube-laplace}. If the conditional law is taken on the whole tube instead of with the cutoff, the additional part lies outside a fixed smaller normal ball. By \cref{ch27:cor:weighted-tube-density} and the bounds on the whole tube verified below, it is exponentially small, and the conditional statements are unchanged.

\paragraph{Step 4: lower bounds for tangential tests.}
Let $f\ge0$ with $\int f\,d\mathrm{vol}>0$. By the case $P=1$ of the formula, with the error $C\sqrt\gamma\int f$, the numerator is at least $c_{n,f}\gamma^{\mathfrak d_n/2}$ for all sufficiently small $\gamma$. The upper bound of \cref{ch27:thm:sharp-normalizer} is $\widehat Z_{n,d,\gamma}\le C_ng^{\mathfrak d_n}=C_nn^{-\mathfrak d_n/2}\gamma^{\mathfrak d_n/2}$, with $n$ fixed. Dividing, we obtain the uniform positive lower bound for the expectation. For an event expressed by a bounded insertion, dividing this expectation by the supremum of the insertion gives a lower bound for the probability as well. The tangential amplitude may depend on $\gamma$ arbitrarily within its uniform bounds.
\end{proof}

\begin{proof}[Proof of the last assertion of \cref{ch27:cor:weighted-tube-density}]
We verify the additional hypotheses on the whole tube in the setting of part (1) of \cref{ch27:lem:terminal-gaussian-telescope}, with $d=JK$. On the fixed working tube, Step 2 and \cref{ch27:lem:regular-flat-tube} give $nE_{JK}(V(y,v))\ge c_n\abs v^2$, the quadratic expansion, and the bounds for the spectrum of $H_K^{\mathrm{act}}$. The amplitude $a_{JK,\gamma}(y,v)=e^{-\overline R_{JK,\gamma}(V(y,v))}J(y,v)$ has uniform positive upper and lower bounds there: the centered effective interaction is bounded on $D_r$, and the Haar density of the based quotient is smooth and positive on the fixed compact subcharts. These bounds are used before the partition of unity of the atlas is absorbed into the tangential weight. Then the normal integral over the whole tube is at least $c_n\gamma^{\mathfrak d_n/2}$, uniformly in $K$ and $y$, and the statements of \cref{ch27:cor:weighted-tube-density} on the whole tube apply with $\delta=\gamma$, $L=H_K^{\mathrm{act}}$, and rank $\mathfrak d_n=6n^3-2$, with constants independent of $K$.
\end{proof}

\begin{proof}[Proof of part (2) of \cref{ch27:lem:terminal-gaussian-telescope}]
We first count the variables. Then we expand the classical action to second order along the flat reconstruction, which gives an identity $S_K^{\mathsf T}\mathcal H_NS_K=I$ for the differential $S_K$ of the reconstruction. Finally, we apply the derivative of the observable and \cref{ch27:thm:flowed-log-covariance}.

\paragraph{Step 5: the count of variables.}
By \cref{ch09:thm:sequential-density}, one averaging step from side $Mm$ to side $m$ has $6((Mm)^3-m^3)$ real free coordinates. Summing over the $J$ averaging steps of the $j$th RG step, from side $n_j$ to side $n_{j-1}$, we find
\begin{equation}\label{ch27:eq:gaussian-dimension-count}
 D_j=6(n_j^3-n_{j-1}^3),\qquad\mathfrak d_n+\sum_{j=1}^KD_j=6N^3-2.
\end{equation}
These are counts on based quotients. The five flat tangent directions belong to the stopping field, and they are held fixed in the quadratic computation. The right side $6N^3-2$ is the dimension of the based tangent space at side $N$, $6N^3+3$, minus the five-dimensional kernel of the Hessian of the Wilson action at a regular flat configuration (\cref{ch27:lem:regular-flat-tube}).

\paragraph{Step 6: the flat reconstruction.}
At a flat stopping field, Step 1 gives the flat refinement with vanishing normalized fluctuation variables at every averaging step, with the same based cycle holonomies and zero classical action. This uses \cref{ch11:lem:flat-lifts} or, under the alternative local hypothesis, \cref{ch27:lem:local-flat-admission}. The conditional constrained minimizers are these flat refinements. In particular, the flat zero-fluctuation reconstruction is critical for each classical action, and it is stationary for the Wilson flow on the finest lattice. The fixed domain conditions give smooth constraint coordinates and Haar disintegration densities near this reconstruction. By \cref{ch12:thm:replacement-family}, the reconstruction maps $\RepMap$ preserve the coarse field, the orbit of the minimizer, the free coordinates, the square roots of the constrained Hessians, and the density in these coordinates. Their gauge transformations are smooth on these local charts and equal to the identity at the coarse vertices. No gauge transformation chosen measurably as a function of the configuration is differentiated. At each RG step we use the nested domains $\mathscr D_{\mathrm{in}}\Subset\mathscr D_{\mathrm{mid}}\Subset\mathscr D_{\mathrm{out}}$ of \cref{ch12:thm:replacement-family}. The flat coarse field lies below its margin by the domain margins verified in Step 1, and every free coordinate vanishes. Hence a joint neighborhood of the flat reconstruction lies in $\mathscr D_{\mathrm{in}}$ before the outer domain of holomorphy is used. The fluctuation cutoff domains satisfy \eqref{ch27:eq:common-coupling-gates}, and the reconstruction maps keep these domains, their kernels, and their identities at the coarse vertices. These checks use only the fixed parameters and the integer sides $mM^i$, $m\ge n\ge4$, and no domain depending on the depth.

\paragraph{Step 7: completion of squares.}
We consider one averaging step with coarse field $c$ and free coordinate $z$, and set
\[
 F(c,z)=E_{\mathrm{old}}(b(c,z)),\qquad z=z^*(c)+g_{\mathrm{old}}K(c)^{-1/2}w,\qquad K(c)=D_z^2F(c,z^*(c)),
\]
where $E_{\mathrm{old}}$ and $g_{\mathrm{old}}$ are the effective classical action and the coupling on the finer side. The minimizer satisfies $D_zF(c,z^*(c))=0$. By Taylor's formula and the definition of $K(c)$, we have
\[
 \frac{F(c,z)}{g_{\mathrm{old}}^2}=\frac{F(c,z^*(c))}{g_{\mathrm{old}}^2}+\tfrac12\abs w^2+U^{\mathrm{cl}}(c,w),\qquad D_w^\alpha U^{\mathrm{cl}}(c,0)=0\quad(\abs\alpha\le2).
\]
The exact identity for the classical actions in \cref{ch09:thm:sequential-density} identifies the first term with $E_{\mathrm{new}}(c)/g_{\mathrm{new}}^2$, and these identities compose over the averaging steps. Since the displayed derivatives vanish for every coarse field $c$ in the domain, $U^{\mathrm{cl}}$ has no joint Taylor terms of total degree at most two in the variation of the coarse field and the normalized fluctuation variables at the flat reconstruction. Hence, at the flat reconstruction, the quadratic part of the exponent is exactly
\begin{equation}\label{ch27:eq:quadratic-telescope}
 \frac1{2\gamma}\ip v{H_K^{\mathrm{act}}v}+\frac12\sum_{j=1}^K\abs{w_j}^2,\qquad H_K^{\mathrm{act}}=D_v^2(nE_{JK})(y,0),
\end{equation}
where we used that the exponent at the stopping side is $E_{JK}/g_n^2=nE_{JK}/\gamma$. Second derivatives of the changes of coordinates do not affect this conclusion. In the second derivative of a composed scalar function, they are multiplied by the first derivative of the function, which vanishes at a flat configuration. Since the dependence of the positive square roots on the background is included in the differential of the coordinates, it creates no missing quadratic cross term. The Haar disintegration factors and the effective interaction remain in the amplitude and are not part of this identity for the classical quadratic form.

\paragraph{Step 8: Gaussian linear algebra.}
Let $\mathcal H_N$ be the Hessian of $NE_0$ at the finest flat configuration, on the based tangent space modulo its five-dimensional kernel; it is positive definite there by \cref{ch27:lem:regular-flat-tube}. By the count in the proof of that lemma, this quotient is the quotient of the full space of link variations by the kernel of the Hessian, which consists of all covariant gradients and the three constant neutral directions. Thus it is the space on which the lattice covariance of \cref{ch27:thm:flowed-log-covariance}(3) is computed, and the exponent $NE_0/\gamma$ is the Wilson exponent $(4N/\gamma)\sum_pq(U_p)$ used there. As in the statement, $v=\sqrt\gamma(H_K^{\mathrm{act}})^{-1/2}z_0$. The normalized fluctuation variable $w_{j,l}$ of each averaging step enters through the differential $g_{j,l}K_{j,l}^{-1/2}w_{j,l}$ of the free coordinate. Composing with all finer reconstruction steps, we obtain the differential of the configuration on the finest lattice. After extracting $\sqrt\gamma$, we denote by $S_K$ this linear map from $(z_0,w_1,\dots,w_K)$ to the quotient on the finest lattice. It does not depend on $\gamma$: the remaining coupling factors are $g_{j,l}/\sqrt\gamma$, and the classical maps and Hessians do not depend on the coupling. Since the quadratic part of $NE_0/\gamma$ at the finest flat configuration, composed with the reconstruction, is \eqref{ch27:eq:quadratic-telescope}, we have
\begin{equation}\label{ch27:eq:quadratic-isometry}
 S_K^{\mathsf T}\mathcal H_NS_K=I.
\end{equation}
This makes $S_K$ injective. Since its domain and codomain have the same dimension by \eqref{ch27:eq:gaussian-dimension-count}, $S_K$ is invertible, and
\[
 S_KS_K^{\mathsf T}=\mathcal H_N^{-1}.
\]
Equivalently, consider independent standard real Gaussian variables in the normal coordinates of the stopping field and in all normalized fluctuation variables. In the auxiliary quadratic model, the differential of the reconstruction sends them to the Gaussian field on the finest lattice with covariance $\gamma\mathcal H_N^{-1}$.

\paragraph{Step 9: the observable.}
Let $\ell_N$ be the derivative of the flowed based cycle logarithms on the finest lattice, followed by the projection onto $\NormalFiber y$. By the computations for gauge directions and flat tangent directions in the proof of \cref{ch27:thm:flowed-log-covariance}, $\ell_N$ vanishes on the kernel of the quotient. Applied to the columns of $S_K$, it gives exactly the response maps of the statement:
\[
 \ell_NS_K=(A_{0,K},A_{1,K},\dots,A_{K,K}).
\]
The finest flat reconstruction has the same based cycle holonomies as the constant links $e^{\vartheta_iu/N}$. To justify the use of this Fourier representative, we fix a spanning tree and compare the flat transports of the reconstruction with those of the constant links. Their transports along the tree determine a periodic vertex gauge transformation, equal to the identity at the root, because the three cycle holonomies agree. This gauge transformation identifies the two flat configurations. The Wilson action and the Wilson flow commute with it, and the based holonomies are the same before and after it. If such a gauge transformation depends on parameters, its derivative contributes a covariant gradient, whose normal logarithmic response vanishes by the same computation. The covariance of $\ell_N$ is therefore exactly the one computed in \cref{ch27:thm:flowed-log-covariance}(3), and
\[
 \sum_{j=0}^KA_{j,K}A_{j,K}^{\mathsf T}=\ell_NS_KS_K^{\mathsf T}\ell_N^{\mathsf T}=\ell_N\mathcal H_N^{-1}\ell_N^{\mathsf T}=\Sigma_\theta^N(y).
\]
Taking traces and using the uniform upper bound for $\Sigma_\theta^N$ on the patch, which follows from \cref{ch27:thm:flowed-log-covariance}(1) and (3), we obtain $\sum_{j=0}^K\norm{A_{j,K}}_{\mathrm{HS}}^2\le4C$.

\paragraph{Step 10: the block of the stopping field.}
If $T_K$ is the response of the normal variable of the stopping field before normalization, then
\[
 H_K^{\mathrm{act}}=nH_K^E,\qquad A_{0,K}=T_K(H_K^{\mathrm{act}})^{-1/2}=n^{-1/2}T_K(H_K^E)^{-1/2}.
\]
Multiplying by the transpose, we obtain the last identity of the statement. For $K=0$ this block gives the whole covariance; in particular, it cannot be omitted. Since the gauge transformations of the reconstruction maps $\RepMap$ are equal to the identity at the coarse vertices and contribute only gauge variations, which are annihilated, the proof applies to these maps without a new choice of representatives. No growth in the number of scales enters the trace bound or the error of the Laplace approximation.
\end{proof}

\begin{remark}\label{ch27:rem:scope}
The convergence of the effective classical actions as the depth tends to infinity (\cref{ch08:thm:classical-cutoff}) does not allow one to replace the phase at finite depth in an exponent divided by $g^2$, uniformly as $\gamma\to0$. None of the proofs above makes such a replacement. The Gaussian covariance computed here is the covariance of the quadratic model at a flat background; transferring its moments to the flowed observables under the interacting measures requires the additional estimates of \cref{ch30:chapter,ch31:chapter}. The identification of the limiting observables uses \cref{ch26:thm:tier-one}, and \cref{ch02:lem:seven-traces} identifies the continuous functions of the cycle holonomies that are invariant under simultaneous conjugation as functions of the seven traces; neither identification replaces a comparison of normal moments.
\end{remark}

\section{An Abelian comparison measure}\label{ch27:sec:abelian}

For later comparison with the measures $\lambda_\gamma$ we record one explicit comparison measure in which all cycle holonomies commute: the Abelian Maxwell measure with Haar cycle holonomies of \cref{ch01:def:references}. It is used, together with the other comparison measures, in \cref{ch31:chapter,ch32:chapter}.

\begin{lemma}\label{ch27:lem:abelian-reference}
Embed the subgroup $\{e^{v\tau_3}:v\in\R\}$ of $\SU$. Take a centered transverse Gaussian Maxwell field with one real color on $\Torus$, with covariance $g_3^2(-\Delta)^+P_{\mathrm{tr}}$, where $(-\Delta)^+$ is the inverse of $-\Delta$ on the nonconstant Fourier modes and $P_{\mathrm{tr}}$ the projection onto transverse fields, and three independent phases, uniformly distributed in $(\R/4\pi\Z)^3$ and independent of the field. Smooth the field by the scalar heat flow at a fixed positive time, add the flat connection with these cycle phases, and form the three cycle holonomies in the embedded subgroup. Then the following hold.
\begin{enumerate}
\item The smoothed field is almost surely smooth, so the holonomies are defined. Conditionally on the Maxwell field, the three cycle angles are distributed according to the Haar probability measure on $(\R/4\pi\Z)^3$; hence their joint law is exactly Haar. The three holonomies commute, and an independent common random conjugation does not change the value of any function invariant under simultaneous conjugation.
\item Let $R_{\mathrm{ab}}$ be the Euclidean norm of the three logarithms of the cycle holonomies, taken in the principal chart. For every nonnegative $\varphi\in C_c^\infty((1,2))$ and every $\delta$ with $0<4\delta<2\pi$,
\[
 \E_{\mathrm{ab}}\varphi(R_{\mathrm{ab}}/\delta)=(4\pi)^{-3}\,4\pi\delta^3\int_1^2\varphi(v)v^2\,dv.
\]
\end{enumerate}
This lemma specifies a comparison probability measure and makes no assertion about the Wilson measure.
\end{lemma}

\begin{proof}
In the Fourier modes $k=2\pi m/L$, $m\ne0$, we use the transverse multiplier $g_3^2\abs k^{-2}(I-kk^{\mathsf T}/\abs k^2)$ in one real color, with real sine and cosine bases orthonormal in $L^2(\Torus,dx)$. Independent real Gaussian coefficients in a transverse orthonormal basis define this field. For every $s>1/2$, the expected sum of the squared coefficients with the weight $(1+\abs k^2)^{-s}$ is finite, since $\sum_{m\ne0}\abs m^{-2-2s}<\infty$. The weighted sum of squared coefficients is then a nonnegative random variable with finite expectation, and the Fourier series converges almost surely in this weighted Hilbert norm. This constructs the field as a distribution. After any positive heat time, the expected sum of the absolute values of the differentiated Fourier coefficients is finite at every order of differentiation, because of the factor $e^{-t\abs k^2}$. The smoothed field is therefore almost surely smooth, and the three cycle integrals are defined.

We add the independent flat connection whose three cycle integrals are the independent uniform phases $\alpha_i\in\R/4\pi\Z$. In the embedded Abelian subgroup, each smoothed cycle angle is $\alpha_i+l_i$ modulo $4\pi$, where $l_i$ is a function of the Maxwell field. Since a translation of a uniform variable on the circle preserves its law, the three angles are distributed, conditionally on the Maxwell field, according to the Haar probability measure. If $\beta_i\in[-2\pi,2\pi)$ are their representatives, the distance of $e^{\beta_i\tau_3}$ from the identity is $\abs{\beta_i}$, and $R_{\mathrm{ab}}=\abs\beta$. Since the support of the insertion lies in the Euclidean ball of radius $2\delta<2\pi$, polar coordinates in $\R^3$ give
\[
 (4\pi)^{-3}\int_{\R^3}\varphi(\abs\beta/\delta)\,d\beta=(4\pi)^{-3}\,4\pi\delta^3\int_1^2\varphi(v)v^2\,dv.
\]
All group elements here belong to the same Abelian subgroup. An independent common conjugation therefore preserves the values of all functions invariant under simultaneous conjugation, and it preserves commutativity. This completes the proof.
\end{proof}

\chapter{Uniform fluctuation bounds and comparison of holonomies}\label{ch30:chapter}

In this section, we prove estimates for the conditional refinement of the coarse field to the fine field that are uniform as the dimensionless coupling $\gamma=g_3^2L$ tends to zero, and we transfer them to the holonomy matrices of the Wilson flow at a positive time. The main application is \cref{ch30:thm:flat-supported-cluster-laws}, which is \cref{s2:thm:flat}: every subsequential limit of the continuum measures $\lambda_\gamma$ as $\gamma\to0$ is supported on stationary flat trajectories. The holonomy estimates are also the inputs for the normal fluctuations near regular commuting triples in \cref{ch31:chapter} and for the quartic asymptotics near the central triples in \cref{ch32:chapter}.

The basic comparison is the following. We fix the coarse field and the normalized fluctuation variables of the first $m$ renormalization group steps from the coarse side, and we set the normalized fluctuation variables $w_j$ of all later steps equal to zero. Applying the same reconstruction maps gives a configuration on the finest lattice, which we evolve by the same Wilson flow as the reconstructed field. We then compare the holonomies of the two flowed configurations around fixed loops, as matrices in one common initial gauge frame. The comparison configuration is neither the interpolation of the field on the $m$-th lattice nor a conditional mean: setting $w_j=0$ is different from setting the centered variable $w_j-\E(w_j\mid\mathcal F_{j-1})$ to zero.

We use three probability settings, summarized in \cref{ch30:tab:settings}.

\begin{table}[ht]
\centering\small
\begin{tabular}{p{0.2\linewidth}p{0.2\linewidth}p{0.21\linewidth}p{0.27\linewidth}}
\toprule
Setting & What is fixed & Random variables & Conclusion\\\midrule
Conditioned Wilson measure (\cref{ch30:thm:paired-enhancement-return,ch30:thm:scaled-matrix-tail}) & The parameters; the coarse field is random & Fluctuation variables with their conditional fluctuation kernels & Holonomy differences have moments of order $\gamma^{p/2}$, and the leading term decays in $m$\\[3pt]
Prescribed coarse field (\cref{ch30:thm:terminal-frozen-matrix-tail}) & Every initial field $v=e^{\theta_0}$ with $\norm{\theta_0}_\infty\le r$ & The same kernels, iterated from $v$ & Moments of order $\gamma^{p/2}$ of the supremum over a time interval, uniformly in $v$\\[3pt]
Prescribed flat field (\cref{ch30:lem:flat-gaussian-response-tail}) & A regular flat coarse field $y$ & Independent standard Gaussian vectors inserted into derivatives of the reconstruction & The omitted Gaussian covariance decays geometrically in $m$\\
\bottomrule
\end{tabular}
\caption{The three probability settings of this section.}
\label{ch30:tab:settings}
\end{table}

Two estimates explain the exponent conditions used throughout. First, under the conditioned measure the reconstructed field at mesh $\ell_j$ has supremum norm at most of order $r\varrho^j+g_3\sqrt{\ell_j}\,p_j$, where $\varrho<B^{-1/2}$ is the contraction factor of the zero-fluctuation reconstruction maps and $p_j$ is the logarithmic cutoff on the fluctuation variables. The signed difference between the linearized reconstruction and the interpolation of the coarser field costs a factor $\ell_j^{\alpha-1}$ in the norm of the linear heat evolution. Its random part therefore has size $g_3\ell_j^{\alpha-1/2}$, which is summable over the geometric sequence of meshes because $\alpha>1/2$. A classical quadratic term has size $\varrho^{2j}/\ell_j$, which is summable because $B\varrho^2<1$. The second point concerns maxima. The supremum over the finest lattice of a linear function of the fluctuation variables would cost a factor $\sqrt{\log(L/a)}$, which grows as the finest mesh $a\to0$. Instead, we cover the coefficient arrays at the mesh $\ell_j$ of their inputs, in metrics of bounded diameter, and chain in these metrics. The loss is then $\sqrt{\log(2+L/\ell_j)}$, which is summable against the positive powers of $\ell_j$. Combined with dimension-free concentration for the conditional fluctuation kernels, this gives moment bounds of order $\sqrt\gamma$ without a factor $\abs{\log\gamma}$ in the leading term.

The proofs use the following inputs. The concentration estimates for the conditional fluctuation kernels are those of \cref{ch02:thm:reflecting-concentration}, which adapt the methods of Brascamp and Lieb \cite{BrascampLieb1976} and Bakry and \'Emery \cite{BakryEmery1985} to products of balls with reflecting boundary. The quadratic estimate there is of Hanson--Wright type \cite{HansonWright1971}, in the setting of dependent coordinates exemplified by Adamczak \cite{Adamczak2015}. Neither independence nor Gaussianity of the fluctuation variables is used. The maximal estimates use increment chaining in the tradition of Dudley \cite{Dudley1967} and Dirksen \cite[Theorems~3.2 and~3.5]{Dirksen2015}, in the elementary form of \cref{ch13:lem:coefficient-metric-chaining}. The reconstruction maps, their coefficient bounds, and the conditional kernels come from \cref{ch12:chapter}; the zero-fluctuation maps are built from constrained minimizers in the tradition of Ba\l aban's background fields \cite{Balaban1985Variational,Balaban1984I,Balaban1984II,Balaban1985Background}. The parameters are those of \cref{ch20:thm:common-parameters}. The coefficient bounds for the four parts of a reconstruction increment and for their ordered quadratic products are those of \cref{ch23:chapter,ch24:chapter,ch25:chapter}. The decomposition of a rough initial datum into its linear heat evolution, its quadratic Picard term, and a smoother remainder follows Da Prato and Debussche \cite{DaPratoDebussche2003} and Cao and Chatterjee \cite{CCHeat2022v4}; the lattice flow theory is in \cref{ch21:chapter,ch22:chapter}, and the flow is L\"uscher's Wilson flow \cite{Luscher2010WilsonFlow}. The final theorem uses the continuum measures and the energy compactness of \cref{ch26:chapter}, which rest on the state space of Cao and Chatterjee \cite{CCState2023v4} and on Uhlenbeck's compactness theorem \cite{Uhlenbeck1982Connections}, and the stopped measures on the coarse lattice of \cref{ch27:chapter}.

\Cref{ch30:sec:setting,ch30:sec:calculus} fix the notation and collect the deterministic inputs: heat estimates, covering estimates for the coefficient arrays, the zero-fluctuation continuation, and two elementary probability facts. \Cref{ch30:sec:maxima,ch30:sec:frame,ch30:sec:paired,ch30:sec:transport} prove conditional bounds uniform in $\gamma$, recall the stability of based holonomy matrices, and compare the two reconstructions, first through their flow data and then through their holonomies, under the conditioned measure and for every prescribed coarse field. \Cref{ch30:sec:gaussian,ch30:sec:flat} contain the applications: the Gaussian estimate at a prescribed flat field and the flat support of the weak-coupling limits.

\section{Setting and notation}\label{ch30:sec:setting}

Throughout this section we fix $L>0$, $\theta>0$, a finite horizon $T\ge\theta L^2$, an odd integer $M\ge3$, an integer $J\ge1$, $B=M^J$, and a coupling ceiling $0<\gamma_0\le1$. All parameters of the small-field event, the analytic domains, and the coefficient bounds of the reconstruction are fixed as in \cref{ch20:thm:common-parameters}, before $\gamma\in(0,\gamma_0]$ is chosen. We fix an integer $n\in4\N$ in the lattice refinement sequence under consideration, at least the minimum coarse side of \cref{ch20:thm:common-parameters}, and such that every flat coarse field has a representative well inside the small-field domain. Precisely, we fix $r_{\mathrm{flat}}<r$ with $2\pi/n<r_{\mathrm{flat}}/4$, so that \cref{ch11:lem:flat-lifts} applies; here $r$ is the radius of the small-link domain $B_r$. We use the exponents
\[
 \tfrac12<\alpha=\alpflow<\tfrac23,\qquad \beta=\alpha-\tfrac12,\qquad \kapflow=1-\tfrac{3\alpha}{2},\qquad 0<\sigma=\sigma_{\mathrm{sm}}<1-\alpha,
\]
and the weighted norms $\mathsf X_\alpha^a$, $\mathsf Y_\alpha^a$, $\mathsf H_\sigma^a$, and $\mathsf V_\sigma^a$ of \cref{ch01:def:enhancement} on the time interval $[0,T]$. These norms include every component, every physical first difference, and every shift of the Wilson stencil required there. For a random norm such as $\mathsf X_\alpha^a(f)$, we write $\norm{\mathsf X_\alpha^a(f)}_p$ for the $L^p$ norm of this scalar random variable, and similarly for conditional $L^p$ norms. The moment order $p$ is unrelated to the cutoff radii $p_j$ defined below.

\begin{definition}\label{ch30:def:paired-history}
Fix an integer $K\ge0$ and set $N=nB^K$. For $0\le j\le K$ put
\[
 \ell_j=\frac LnB^{-j},\quad a=\ell_K,\quad
 \mathfrak g_j^2=\frac{\gamma}{nB^j}=g_3^2\ell_j,\quad
 t_j=M^{(J-1)/2}\mathfrak g_j,\quad p_j=A_{\mathrm w}\log(1/t_j).
\]
\begin{enumerate}
\item \emph{Conditional refinement.} Let $\nu=\SelectedLaw Nn\gamma$ be the conditioned Wilson measure. Let $\widehat\theta_0$ be the link logarithm of the coarse field on $\Lat n$ in the gauge of the reconstruction maps, and for $1\le j\le K$ let
\[
 \widehat\theta_j=\widehat\Phi_j\bigl(\widehat\theta_{j-1},(g_{j,r}w_{j,r})_r\bigr),
\]
where $\widehat\Phi_j$ is the reconstruction map of \cref{ch12:thm:replacement-family} for the $j$-th renormalization group step counted from the coarse side, from mesh $\ell_{j-1}$ to mesh $\ell_j$. Here $w_j=(w_{j,r})_r$ are the normalized fluctuation variables of this step, $r$ runs over its $J$ intermediate scales, and $g_{j,r}$ are the couplings of these scales; their ratios to $t_j$ lie between $M^{-(J-1)/2}$ and $1$. Let $\mathcal F_j=\sigma(\widehat\theta_0,w_1,\ldots,w_j)$ be the backward filtration. Conditionally on $\mathcal F_{j-1}$, the vector $w_j$ has the law $k_j(\widehat\theta_{j-1},dw_j)$ of the conditional fluctuation kernel \eqref{ch01:eq:complete-white-kernel} of this step, on its fluctuation cutoff domain and at prior depth $J(K-j)$ (\cref{ch12:lem:backward-law,ch12:thm:white-kernel-limit}).
\item \emph{Zero-fluctuation maps.} Let $P_j(v)=\widehat\Phi_j(v,0)$ and $L_j=DP_j(0)$. There exists a convex working ball, given by \cref{ch12:lem:deterministic-prolongation-reserve}, which contains all the fields $\widehat\theta_j$ and all the zero-fluctuation continuations below, and on which
\[
 \sup_j\norm{DP_j}\le a_{\mathrm{map}},\qquad a_{\mathrm{map}}\sqrt B\le\tfrac{32}{49},\qquad
 \mathfrak q=Ba_{\mathrm{map}}^2<1,\qquad
 \kappa=-\frac{\log a_{\mathrm{map}}}{\log B}>\tfrac12.
\]
We write $\varrho=a_{\mathrm{map}}$. The absolute coefficient bounds of the reconstruction maps (on rows and on volume-normalized columns), their bounds in the weighted heat norms with first differences, the bounds on the three ordered quadratic forms of \cref{ch24:thm:ancestor-gram-rows}, the bounds on the conditional means, and the bounds on the derivatives of the normalized conditional log-densities with respect to the incoming field, $\partial\log k=-\partial V+\E_k\partial V$ (with the parameters and bounds of \cref{ch10:thm:actual-means-and-scores,ch12:thm:white-kernel-limit}), are fixed on a larger domain before the working ball is chosen. Since $\qanc\le\mathfrak q$, the ratio $\mathfrak q$ may be used in place of $\qanc$ in all the estimates of \cref{ch24:chapter}.
\item \emph{Zero-fluctuation continuation.} For $0\le m\le K$ let $\widehat\theta_j^0=\widehat\theta_j$ for $j\le m$, and $\widehat\theta_j^0=P_j\cdots P_{m+1}\widehat\theta_m$ for $m<j\le K$.
\item \emph{Flow data.} Let $I_{\ell_j\to a}$ be the cardinal interpolation of \cref{ch13:lem:cardinal-columns} from mesh $\ell_j$ to mesh $a$, with $I_{a\to a}$ the identity, and let $P_t^a$ be the lattice heat semigroup. On the finest lattice define
\[
 \begin{gathered}
 x_j=P_\cdot^aI_{\ell_j\to a}(\widehat\theta_j/\ell_j),\qquad y_j=\Duhamel a(x_j,x_j),\\
 x_j^0=P_\cdot^aI_{\ell_j\to a}(\widehat\theta_j^0/\ell_j),\qquad y_j^0=\Duhamel a(x_j^0,x_j^0),
 \end{gathered}
\]
where $\Duhamel a$ is the bilinear Duhamel term of the Wilson flow with gauge damping, in the order displayed in \cref{ch01:chapter}; it is not symmetric.
\item \emph{Increments.} Let $A_j=\widehat\theta_j/\ell_j$, $H=\ell_{j-1}$, and $\zeta_j=w_j-\E(w_j\mid\mathcal F_{j-1})$. Then $d_j=x_j-x_{j-1}$ satisfies $d_j=s_j+z_j+r_j+u_j$, where
\begin{equation}\label{ch30:eq:increments}
\begin{split}
 s_j&=\frac{\mathfrak g_j}{\ell_j}P_\cdot^aI_{\ell_j\to a}E_{\widehat\theta_{j-1}}\zeta_j,\qquad
 z_j=P_\cdot^aI_{\ell_j\to a}\bigl(A_j-\E(A_j\mid\mathcal F_{j-1})\bigr)-s_j,\\
 r_j&=P_\cdot^a\Bigl(I_{\ell_j\to a}\frac{L_j\widehat\theta_{j-1}}{\ell_j}-I_{H\to a}\frac{\widehat\theta_{j-1}}{H}\Bigr),\\
 u_j&=P_\cdot^aI_{\ell_j\to a}U_j^0,\qquad U_j^0=\E(A_j\mid\mathcal F_{j-1})-\frac{L_j\widehat\theta_{j-1}}{\ell_j}.
\end{split}
\end{equation}
Here $E_\theta$ is the normalized first Taylor coefficient of the reconstruction at the conditional mean, in the centered fluctuation variables, as in \cref{ch23:lem:four-piece-increment}. Thus $s_j$ is the centered linear fluctuation term, $z_j$ the centered nonlinear heat term, $r_j$ the signed interpolation defect, and $u_j$ the predictable term. For $j>m$ the continuation has increment $d_j^0=x_j^0-x_{j-1}^0=r_j^0+u_j^{\mathrm{cl},0}$, where $r_j^0$ is $r_j$ with $\widehat\theta_{j-1}$ replaced by $\widehat\theta_{j-1}^0$, and $u_j^{\mathrm{cl},0}=P_\cdot^aI_{\ell_j\to a}U_j^{\mathrm{cl}}(\widehat\theta_{j-1}^0)$ with $U_j^{\mathrm{cl}}(v)=\ell_j^{-1}(P_j(v)-L_jv)$.
\item \emph{Holonomies.} Let $\mathcal H^K=(\mathcal H^K_i)_{i=1}^3$ be the based holonomies around the three coordinate cycles of $\Torus$ of the configuration $\Flowlat N_{\theta L^2}(\exp\widehat\theta_K)$, that is, of $\exp\widehat\theta_K$ after the Wilson flow for the lattice flow time $4\theta L^2/a^2$. Let $\Xi_m^K=(\Xi^K_{m,i})_{i=1}^3$ be the same triple for $\exp\widehat\theta_K^0$. Both triples are computed in the common initial frame of the reconstruction maps.
\end{enumerate}
\end{definition}

The two configurations on the finest lattice compared in this section are
\[
 U_K=\exp\widehat\theta_K,\qquad U_{K,m}^0=\exp\bigl(P_K\cdots P_{m+1}\widehat\theta_m\bigr).
\]
Above level $m$, the first is refined with the random fluctuation variables and the second with zero fluctuation variables:
\[
\begin{array}{ccccccccc}
 \widehat\theta_0&\to&\cdots&\to&\widehat\theta_m&\xrightarrow{\ \widehat\Phi_{m+1}(\cdot,\,g w_{m+1})\ }&\widehat\theta_{m+1}&\to\cdots\to&\widehat\theta_K,\\[2pt]
 \widehat\theta_0&\to&\cdots&\to&\widehat\theta_m&\xrightarrow{\qquad P_{m+1}\qquad}&\widehat\theta^0_{m+1}&\to\cdots\to&\widehat\theta^0_K.
\end{array}
\]
We have $U_j^0=U_j^{\mathrm{cl}}(\widehat\theta_{j-1})+m_j^{\mathrm{ph}}(\widehat\theta_{j-1})$, where the conditional mean correction $m_j^{\mathrm{ph}}(v)=\E(A_j\mid\mathcal F_{j-1})-\ell_j^{-1}P_j(v)$, at $\widehat\theta_{j-1}=v$, is the difference between the conditional mean and the zero-fluctuation value. It enters $d_j-d_j^0$ and is estimated separately, never as part of a centered term.

We call $\mathcal H^K$ the flowed holonomy triple and $\Xi_m^K$ the zero-fluctuation continuation triple. With $a_j=\ell_j$, $g_j=\mathfrak g_j$, the common mesh $\delta=a$, and the depth $\mathfrak d_j=J(K-j)$, the four terms in \eqref{ch30:eq:increments} are those of \cref{ch23:lem:four-piece-increment}. There the logarithmic reconstruction map is $\mathscr R_j(\theta,w_j)=\widehat\Phi_j(\theta,(g_{j,r}w_{j,r})_r)$; for an incoming link logarithm $v$, the zero-fluctuation reconstructed lattice potential is $C_j(v)=\ell_j^{-1}P_j(v)$; and the linearization on lattice potentials is $\mathsf P_j=BL_j$, so that $\ell_j^{-1}L_jv=H^{-1}\mathsf P_jv$. The expansion is taken at the conditional mean, not at zero (see \cref{ch23:rem:base-point}). In particular, the centered nonlinear heat term is $z_j=P_\cdot^aI_{\ell_j\to a}Z_j$, the heat evolution of the conditionally centered nonlinear reconstruction residual $Z_j$ of that lemma.

\paragraph{Constants.} Unless stated otherwise, constants $C,c,\ldots$ have the dependence described in item~(6) of \cref{ch01:conv:constants}, and may in addition depend on $T$, $\alpha$, $\sigma$, the lengths of the loops considered, the margins of the reference neighborhoods of the flow, the fixed coefficient bounds of the reconstruction, and the fixed bounds on the conditional fluctuation kernels, their conditional means, and the derivatives of their log-densities. These data are fixed before the coupling is varied. The constants are independent of $\gamma$, $K$, $N$, the prior depths, the indices $m,j,i$, and the finest mesh, unless an index is displayed. A subscript $p$ allows dependence on a fixed moment order. All estimates concern the torus itself; no block region or frozen coordinate is varied. Recall that $g_3^2=\gamma/L$, that $\mathfrak g_j=g_3\sqrt{\ell_j}$ is the coupling at mesh $\ell_j$, that $t_j$ is the largest coupling of the intermediate scales of the $j$-th step, and that $p_j$ is the cutoff radius of its fluctuation variables.

\paragraph{Quadratic forms pulled back to earlier levels.} The quadratic Picard term of the signed defect and of the predictable term is controlled through quadratic forms in the fields of earlier levels, as in \cref{ch24:chapter}. For $0\le i\le j-1$ let $L_{j-1,i}=L_{j-1}\circ\cdots\circ L_{i+1}$, with $L_{j-1,j-1}$ the identity, and for an array $v$ at level $i$ we define
\[
 \mathsf U_{j,i}v=P_\cdot^aI_{\ell_j\to a}\frac{L_jL_{j-1,i}v}{\ell_j},\qquad
 \mathsf V_{j,i}v=P_\cdot^a\Bigl(I_{\ell_j\to a}\frac{L_jL_{j-1,i}v}{\ell_j}-I_{\ell_{j-1}\to a}\frac{L_{j-1,i}v}{\ell_{j-1}}\Bigr).
\]
The three ordered quadratic forms are
\[
 \begin{gathered}
 T^{\mathsf{UV}}_{j,i}(v,v)=\Duhamel a(\mathsf U_{j,i}v,\mathsf V_{j,i}v),\qquad
 T^{\mathsf{VU}}_{j,i}(v,v)=\Duhamel a(\mathsf V_{j,i}v,\mathsf U_{j,i}v),\\
 T^{\mathsf{VV}}_{j,i}(v,v)=\Duhamel a(\mathsf V_{j,i}v,\mathsf V_{j,i}v),
 \end{gathered}
\]
and we write $\omega\in\{\mathsf{UV},\mathsf{VU},\mathsf{VV}\}$ for the label. Since $\mathsf V_{j,j-1}\widehat\theta_{j-1}=r_j$ and $\mathsf U_{j,j-1}\widehat\theta_{j-1}-\mathsf V_{j,j-1}\widehat\theta_{j-1}=x_{j-1}$, we have, at $(\widehat\theta_{j-1},\widehat\theta_{j-1})$,
\begin{equation}\label{ch30:eq:three-forms}
 \Duhamel a(r_j,r_j)=T^{\mathsf{VV}}_{j,j-1},\qquad
 \Duhamel a(x_{j-1},r_j)=T^{\mathsf{UV}}_{j,j-1}-T^{\mathsf{VV}}_{j,j-1},\qquad
 \Duhamel a(r_j,x_{j-1})=T^{\mathsf{VU}}_{j,j-1}-T^{\mathsf{VV}}_{j,j-1}.
\end{equation}
The same identities hold for the continuation, with $r_j^0$, $x^0_{j-1}$, and $\widehat\theta_{j-1}^0$. Let $S_{j,j-1}(v,v)$ be the quadratic part of $I_{\ell_j\to a}U_j^{\mathrm{cl}}(v)$, and $S_{j,i}(v,v)=S_{j,j-1}(L_{j-1,i}v,L_{j-1,i}v)$; we call $S_{j,i}$ the quadratic initial forms, and we call $\mathsf H_\sigma^a$ the initial-array norm. By construction both kinds of forms are pulled back exactly by the linearized maps:
\begin{equation}\label{ch30:eq:pullback}
 T^\omega_{j,i-1}(v,v)=T^\omega_{j,i}(L_iv,L_iv),\qquad S_{j,i-1}(v,v)=S_{j,i}(L_iv,L_iv).
\end{equation}
By \cref{ch24:thm:ancestor-gram-rows}, the coefficient norm of $T^\omega_{j,i}$ with output in the norm $\mathsf Y_\alpha^a$ is at most $C(1+j)^c\mathfrak q^{j-1-i}/\ell_i$, and by \cref{ch24:thm:full-smoother-return} the coefficient norm of $S_{j,i}$ with output in $\mathsf H_\sigma^a$ is at most $C\mathfrak q^{j-1-i}/\ell_i$. We write $K_{ji}=\mathfrak q^{j-1-i}/\ell_i$.

These coefficient bounds also hold on every compatible common mesh $a\le\ell_j$, including meshes outside the geometric ladder. Here compatibility means that the ratios of the input and intermediate meshes to $a$ are integers. We verify this extension using the absolute row and volume-normalized column norms $\mathsf R,\mathsf C$, and their bilinear counterparts $\mathsf R_2,\mathsf C_2$, of \cref{ch24:lem:signed-heat-defect,ch24:thm:ancestor-gram-rows}. Set $H=\ell_{j-1}$, $G=\ell_i$, and $k=j-1-i$. Apply \cref{ch14:lem:signed-physical-columns} with final mesh $a$; its integer refinement hypothesis holds by compatibility. The zero-mass and first-moment argument in the proof of \cref{ch24:lem:signed-heat-defect}(2)--(3), followed by the preceding linearizations, then gives, for $r=0,1$,
\[
 \begin{split}
 (\mathsf R+\mathsf C)(D_a^r\mathsf U_{j,i}(s))&\le C_r A_{ji}(s+H^2)^{-r/2},\\
 (\mathsf R+\mathsf C)(D_a^r\mathsf V_{j,i}(s))&\le C_r A_{ji}(s+H^2)^{-r/2}d_H(s),
 \end{split}
\]
Here $A_{ji}=C_{\mathrm{CP}}^k/G$ and $d_H(s)=H(s+H^2)^{-1/2}$. The matrices are the coefficients at time $s$ of the displayed linear maps. Both column bounds use cancellation of each column before the earlier linearizations are composed; row bounds alone would not suffice. Each ordered quadratic Picard source $\mathscr S_s^\omega$ contains one spatial difference and at least one factor $\mathsf V$. The pointwise-product bounds of \cref{ch24:lem:signed-heat-defect}(1) therefore give
\[
 (\mathsf R_2+\mathsf C_2)(\mathscr S_s^\omega)
 \le\frac{CA_{ji}^2H}{s+H^2}\le\frac{CK_{ji}}{s+H^2},
 \qquad\omega\in\{\mathsf{UV},\mathsf{VU},\mathsf{VV}\},
\]
because $A_{ji}^2H=\qanc^k/G\le\mathfrak q^k/G=K_{ji}$. One input uses a column bound and the other a row bound, so their intermediate volume factors cancel. The outer heat kernel has row and column norm one, and its first difference has both norms at most $C(t-s)^{-1/2}$. Consequently
\[
 \begin{split}
 (\mathsf R_2+\mathsf C_2)(T_{j,i}^\omega(t))&\le CK_{ji}\log(1+t/H^2),\\
 (\mathsf R_2+\mathsf C_2)(D_aT_{j,i}^\omega(t))&\le CK_{ji}\int_0^t(t-s)^{-1/2}(s+H^2)^{-1}\,ds.
 \end{split}
\]
For $t\le H^2$, multiplication by the two weights $(t+a^2)^\beta$ and $(t+a^2)^\alpha$ bounds both terms by $CK_{ji}H^{2\alpha-1}$, since $a\le H$ and $2\beta=2\alpha-1>0$. For $t\ge H^2$, splitting the integral at $t/2$ gives the bound $C_{T,\alpha}K_{ji}[1+\log(1+T/H^2)]$. The factor $H^{2\alpha-1}$ is bounded for $H\le H_0$, and \eqref{ch30:eq:retained-heat-log} controls the logarithm by $C(1+j)$ uniformly in the common mesh. This proves the asserted $\mathsf Y_\alpha^a$ coefficient bound. For $S_{j,i}$, start with the static bound \eqref{ch24:eq:static-coefficient} before interpolation. Cardinal interpolation on any compatible mesh preserves its row and volume-normalized column bounds, and heat splitting gives the same bound in $\mathsf H_\sigma^a$. No constant in this extension depends on $H/a$.

The identities \eqref{ch30:eq:pullback} give a cancellation that we use repeatedly. For a bilinear form $A$ and $P=L+E$ with $L$ linear and $E(v)$ of order $\abs v^2$, we have
\begin{equation}\label{ch30:eq:cubic-identity}
 A(Pv,Pv)-A(Lv,Lv)=A(Lv,Ev)+A(Ev,Lv)+A(Ev,Ev).
\end{equation}
The right side has degree at least three in $v$. Its difference at two points $v,v'$ is bounded by $(\abs v+\abs{v'})^2\abs{v-v'}$ times the coefficient norm of $A$, and two undifferentiated factors remain. With $A=T^\omega_{j,i}$ or $S_{j,i}$ and $P=P_i$, $L=L_i$, this identity reduces the comparison of quadratic forms along the two reconstructions to centered fluctuation terms, classical terms of degree at least three, and conditional means.

\paragraph{The bilinear expansion of the quadratic Picard term.} Since $\Duhamel a$ is bilinear, we have
\begin{equation}\label{ch30:eq:bilinear-expansion}
 y_l-y_m=\sum_{j=m+1}^l\bigl\{\Duhamel a(x_{j-1},d_j)+\Duhamel a(d_j,x_{j-1})+\Duhamel a(d_j,d_j)\bigr\}.
\end{equation}
Inserting $d_j=s_j+z_j+r_j+u_j$ produces, for each $j$, the sixteen ordered products $\Duhamel a(v_j,w_j)$ with $v,w\in\{s,z,r,u\}$, and the eight cross terms $\Duhamel a(x_{j-1},v_j)$ and $\Duhamel a(v_j,x_{j-1})$ with the preceding field. We never estimate a product of two rough heat paths in the norm $\mathsf X_\alpha^a$ directly. Instead, each term is handled by one of four tools: the estimates for the quadratic expression in the centered linear term in \cref{ch23:thm:fresh-square}; the mixed linear rows of \cref{ch23:thm:fresh-and-mixed-rows}, for a product of $s_j$ with a predictable heat path; the forms \eqref{ch30:eq:three-forms}; and the ordered product inequality of \cref{ch25:lem:ordered-product-inventory}, which states that for two heat paths $v$ and $w=P_\cdot^aw_0$,
\begin{equation}\label{ch30:eq:ordered-product}
 \mathsf Y_\alpha^a\bigl(\Duhamel a(v,w)\bigr)+\mathsf Y_\alpha^a\bigl(\Duhamel a(w,v)\bigr)\le C\,\mathsf X_\alpha^a(v)\,\mathsf H_\sigma^a(w_0),
\end{equation}
separately for the two orders, with a constant independent of the coupling, the coarse side, and the depth. For differences between the two reconstructions we use the identity
\begin{equation}\label{ch30:eq:polarization}
 \Duhamel a(v,u)-\Duhamel a(v^0,u^{\mathrm{cl},0})=\Duhamel a(v,u-u^{\mathrm{cl},0})+\Duhamel a(v-v^0,u^{\mathrm{cl},0}),
\end{equation}
where $v\in\{s,z,r,u\}$ and $v^0=0,0,r^0,u^{\mathrm{cl},0}$ respectively, together with the identity in which both arguments are interchanged; for the cross terms the same identity holds with $(v,v^0)=(x_{j-1},x_{j-1}^0)$. \Cref{ch30:tab:products} lists the tool used for each term in the three proofs where the expansion appears.

\begin{table}[ht]
\centering\small
\begin{tabular}{p{0.15\linewidth}p{0.235\linewidth}p{0.265\linewidth}p{0.235\linewidth}}
\toprule
Terms & The terms themselves (\cref{ch30:thm:uniform-component-maxima}) & Difference from the zero-fluctuation counterpart (\cref{ch30:thm:paired-enhancement-return,ch30:thm:terminal-frozen-matrix-tail}) & First derivative at a flat base point, for the uncentered summands (\cref{ch30:lem:flat-gaussian-response-tail})\\\midrule
$(s,s)$ & Quadratic expression in $s_j$: centered part and conditional mean & The same; the counterpart is zero & Zero (two fluctuation factors)\\[3pt]
$(s,z)$, $(z,s)$, $(z,z)$ & \eqref{ch30:eq:ordered-product} with $z_j$ in $\mathsf H_\sigma^a$, and H\"older's inequality & The same; the counterpart is zero & Zero\\[3pt]
$(s,r)$, $(r,s)$ & Mixed linear rows with background $r_j$, conditionally on $\mathcal F_{j-1}$ & The same; the counterpart is zero & Mixed linear rows with the deterministic background\\[3pt]
$(z,r)$, $(r,z)$ & \eqref{ch30:eq:ordered-product} with $z_j$ in $\mathsf H_\sigma^a$ & The same; the counterpart is zero & Zero\\[3pt]
$(r,r)$ & The form $T^{\mathsf{VV}}$ & The difference of $T^{\mathsf{VV}}$ & The derivative of $T^{\mathsf{VV}}$\\[3pt]
The seven pairs containing $u$ & \eqref{ch30:eq:ordered-product} with $u_j$ in $\mathsf H_\sigma^a$ & \eqref{ch30:eq:polarization} and \eqref{ch30:eq:ordered-product} & Zero for $(z,u)$, $(u,z)$; otherwise one linear and one deterministic classical factor, and \eqref{ch30:eq:ordered-product}\\[3pt]
$x_{j-1}$ with $s$ & Mixed linear rows with background $x_{j-1}$ & The same; the counterpart is zero & Mixed linear rows\\[3pt]
$x_{j-1}$ with $z$ & \eqref{ch30:eq:ordered-product} & The same; the counterpart is zero & Zero\\[3pt]
$x_{j-1}$ with $r$ & $T^{\mathsf{UV}}-T^{\mathsf{VV}}$ and $T^{\mathsf{VU}}-T^{\mathsf{VV}}$ & Differences of these forms & Derivatives of these forms\\[3pt]
$x_{j-1}$ with $u$ & \eqref{ch30:eq:ordered-product} & \eqref{ch30:eq:polarization} with $x_{j-1}-x^0_{j-1}$, and \eqref{ch30:eq:ordered-product} & One linear and one deterministic classical factor, and \eqref{ch30:eq:ordered-product}\\
\bottomrule
\end{tabular}
\caption{The tools used for the sixteen ordered products and the eight cross terms in \eqref{ch30:eq:bilinear-expansion}. Both orders of every pair are estimated separately. In the fourth column, $s$, $z$, $r$, and $u$ stand for the uncentered summands $\tilde s_j$, $\tilde z_j$, $\tilde r_j$, and $\tilde u_j$ of the deterministic reconstruction in the proof of \cref{ch30:lem:flat-gaussian-response-tail}, whose values at zero fluctuation are $(0,0,R_j,U_j)$ and whose first variations are $(\xi_j,0,\rho_j,\upsilon_j)$; they are not the centered summands of \eqref{ch30:eq:increments}.}
\label{ch30:tab:products}
\end{table}

\section{Heat estimates on a common mesh and fluctuation tails}\label{ch30:sec:calculus}

We first record the elementary calculations needed to apply the coefficient bounds of \cref{ch12:chapter,ch23:chapter,ch24:chapter,ch25:chapter} uniformly in the coupling, and we specify which part of each earlier estimate at fixed coupling is used.

All uses below satisfy the following domain conditions. Each renormalization group step consists of $J$ averaging steps; the lattice at level $j$ has side $nB^j$, and the prior depth at level $j$ is $J(K-j)$. Since $t_1^2=\gamma/(Mn)$ and $t_j=t_1B^{-(j-1)/2}$, the minimum-side condition of \cref{ch20:thm:common-parameters} puts every $t_j$ below the upper bound on the couplings in the conditional kernel theorem. The inputs $g_{j,r}w_{j,r}$ of the reconstruction maps have size at most $t_jp_j$, and the larger coefficient domain and the working ball are those of \cref{ch12:lem:deterministic-prolongation-reserve}, fixed before the coupling. In particular the deterministic amplitude bound of that lemma applies to these inputs, and the bounds with the factor $a_{\mathrm{map}}$ used below require no stochastic estimate uniform in the mesh. The heat horizon is always $T$. Every refinement ratio $\ell_i/a=B^{K-i}$ is an integer, and every order of spatial differences used below is an integer. The side $n$ satisfies $2\pi/n<r_{\mathrm{flat}}/4$, hence the condition on flat fields in \cref{ch11:lem:flat-lifts}. These conditions let us evaluate the coefficients at zero fluctuation for a fixed incoming field, including a flat one; they do not identify a stopped measure with a marginal of the conditioned Wilson measure.

The linearized maps have the geometric contraction ratio $\qanc=C_{\mathrm{CP}}^2/B$ of \cref{ch12:lem:deterministic-prolongation-reserve}, and by the choice in \cref{ch30:def:paired-history} we have $\qanc\le\mathfrak q<1$. All geometric losses below are taken from the positive gap $-\log\mathfrak q/\log B$ and the other positive exponents displayed in this section. The two ratios remain distinct in the normalization of differentiated coefficient rows; see \eqref{ch30:eq:ancestor-normalization}.

In every use of the weighted coefficients of \cref{ch24:thm:ancestor-gram-rows}, the constants may depend on the coarse mesh $H_0=L/n$. Indeed, for $H=\ell_{j-1}=H_0B^{-(j-1)}$ and $j\ge1$ we have
\begin{equation}\label{ch30:eq:retained-heat-log}
 \begin{split}
 1+\log(1+T/H^2)
 &\le1+\log(1+T/H_0^2)+2(j-1)\log B\\
 &\le C_{T,H_0,B}(1+j),
 \end{split}
\end{equation}
where in the first inequality we used $1+B^{2(j-1)}T/H_0^2\le B^{2(j-1)}(1+T/H_0^2)$. This constant is independent of the coupling, of all level indices, of the prior depth, and of the finest mesh. The coefficient rows without time weights keep the dependence stated in \cref{ch24:thm:ancestor-gram-rows}.

\begin{lemma}\label{ch30:lem:calculus}
Put $H_0=L/n$ and $\lambda=-\log\mathfrak q/\log B=2\kappa-1>0$. The following bounds hold.
\begin{enumerate}
\item For cardinal interpolation from any input mesh $H\ge a$ compatible with the common lattice, that is, with $H/a$ an integer, and every fixed integer $q\ge0$,
\begin{equation}\label{ch30:eq:cardinal-heat}
 \norm{D_a^qP_t^aI_{H\to a}v}_\infty\le C_q(t+H^2)^{-q/2}\norm v_\infty .
\end{equation}
\item Let $E$ be a coefficient array of a reconstruction map with respect to normalized fluctuation variables at input mesh $H$, whose output-fixed absolute coefficient row sums and volume-normalized input-fixed column sums satisfy the bounds of \cref{ch12:lem:deterministic-prolongation-reserve}. Then
\begin{equation}\label{ch30:eq:white-heat}
 \sup_x\norm{D_a^qP_t^aI_{H\to a}E(x,\cdot)}_{\ell^2(w)}\le C_qH^{3/2}(t+H^2)^{-3/4-q/2},
\end{equation}
where $\ell^2(w)$ is the counting $\ell^2$ norm in the fluctuation variables, and the operator norm of $D_a^qP_t^aI_{H\to a}E$ from $\ell^2(w)$ to the physical space $L_a^2$, with measure $a^3$ times counting measure, is at most $C_qH^{3/2}(t+H^2)^{-q/2}$. The constants may depend on the fixed ratios of the reference volumes of the coordinate types within one renormalization group step.
\item Let $H=\ell_{j-1}$, and let $\mathscr D_jv=I_{\ell_j\to a}(L_jv/\ell_j)-I_{H\to a}(v/H)$ be the initial value of the signed defect $r_j$ when the incoming field is $v$. Then
\begin{equation}\label{ch30:eq:signed-radius}
 \mathsf X_\alpha^a(P_\cdot^a\mathscr D_jv)\le CH^{\alpha-1}\norm v_\infty .
\end{equation}
\item Let $V_j(v)$ be the part of degree at least three of the initial value $I_{\ell_j\to a}U_j^{\mathrm{cl}}(v)$ (this $V_j$ is unrelated to the coarse configuration $V$ of \cref{ch30:sec:flat}), so that $I_{\ell_j\to a}U_j^{\mathrm{cl}}(v)=S_{j,j-1}(v,v)+V_j(v)$. On the working ball,
\begin{equation}\label{ch30:eq:local-cubic}
 \norm{V_j(v)-V_j(v')}_\infty
 \le\frac CH(\norm v_\infty+\norm{v'}_\infty)^2\norm{v-v'}_\infty .
\end{equation}
\item The conditional mean correction satisfies
\begin{equation}\label{ch30:eq:local-mean}
 \norm{m_j^{\mathrm{ph}}(v)}_\infty\le Cg_3^2\norm v_\infty,\qquad
 U_j^0=U_j^{\mathrm{cl}}(\widehat\theta_{j-1})+m_j^{\mathrm{ph}}(\widehat\theta_{j-1}).
\end{equation}
Every bound on the supremum norm of an initial array in items (4) and (5) implies the corresponding bound in the full norm $\mathsf H_\sigma^a$, with a fixed factor.
\item If $x=P_\cdot^aI_{H\to a}(v/H)$ and $h=H/B$, then
\begin{equation}\label{ch30:eq:input-radius}
 \sup_{t\le T}\bigl\{(t+h^2)^{\alpha/2}\norm{x(t)}_\infty+(t+h^2)^{(\alpha+1)/2}\norm{D_ax(t)}_\infty\bigr\}
 \le C\bigl\{\mathsf X_\alpha^a(x)+\norm v_\infty H^{\alpha-1}\bigr\}.
\end{equation}
Each fixed higher difference $D_a^qx$ satisfies the corresponding bound with the weight $(t+h^2)^{(\alpha+q)/2}$.
\item For $b\ge0$, $e>0$, $0<s<\min(e,\lambda)$, and $m\ge0$,
\begin{align}
 \sum_{i>m}(1+i)^bB^{-ei}&\le C_{b,e}(1+m)^bB^{-em},\label{ch30:eq:sum1}\\
 \sum_{j>m}(1+j)^b\Bigl(\mathfrak q^{j-1}+\sum_{i=1}^{j-1}\mathfrak q^{j-1-i}B^{-ei}\Bigr)&\le C_{b,e,s}(1+m)^bB^{-sm}.\label{ch30:eq:sum2}
\end{align}
The corresponding fixed-level bound, including the initial contribution and every earlier ancestor, is
\begin{equation*}\tag{\ref{ch30:eq:sum2}a}\label{ch30:eq:sum-fixed}
 (1+j)^b\Bigl(\mathfrak q^{j-1}+\sum_{i=1}^{j-1}\mathfrak q^{j-1-i}B^{-ei}\Bigr)\le C_{b,e,s}(1+j)^bB^{-sj},\qquad j\ge1.
\end{equation*}
These constants depend on $b,e,s$ and the fixed $B,\lambda$, and not on $m$ or $j$.
\end{enumerate}
\end{lemma}

\begin{proof}
We begin with the cardinal interpolation. It has tensor-product basis functions $\psi((y-x)/H)$, where $\psi=\phi^{\otimes3}$ and $\phi(u)=b_0(u)/\sum_{k\in\Z}b_0(u-k)$ for the fixed even smooth bump $b_0$ of \cref{ch13:sec:cardinal}, which is supported in $[-1,1]$, positive inside, and flat at its endpoints; in the notation there, $b_0=b$, $\phi=\zeta$, and $\psi=\zeta_3$. Its translates sum to one. Grouping the fine vertices according to their offset in a coarse cell, we find
\[
 a^3\sum_{y\in\Lat{N}}\psi((y-x)/H)=H^3,\qquad
 a^3\sum_y\dist(y,x)\abs{\psi((y-x)/H)}\le CH^4.
\]
Taking $q$ differences of the smooth basis costs $C_qH^{-q}$, independently of $a/H$. In particular these statements also hold for $H=a$, where the interpolation is the identity on arrays.

The scalar heat estimates follow from the symbol
\[
 \omega_a(k)=4a^{-2}\sum_{i=1}^3\sin^2(\pi ak_i/L),\qquad k\in\Z^3,\ \abs{k_i}\le L/(2a).
\]
On this frequency cube $\omega_a(k)\ge c\abs k^2/L^2$, and the symbol of $D_a^q$ is at most $C_q(\abs k/L)^q$. By Parseval's identity and comparison of each unit frequency cube with the corresponding Gaussian integral, we have
\[
 \norm{D_a^qP_t^a(x,\cdot)}_{L_a^2}\le C_{q,L,T}(t+a^2)^{-3/4-q/2},
\]
where the kernel is taken with respect to the physical measure. The corresponding $L^1$ bound is $C_{q,L,T}(t+a^2)^{-q/2}$. To prove it without discarding the constant mode, we periodize the heat kernel $p_t$ of the infinite lattice. By the Cauchy--Schwarz inequality with the weight $(1+\abs x^2/(t+a^2))^2$ and Parseval's identity, the $L^1$ norm of $D_a^qp_t$ is at most
\[
 C(t+a^2)^{3/4}\bigl\lVert(1+\abs x^2/(t+a^2))D_a^qp_t(x)\bigr\rVert_{L_a^2}\le C_q(t+a^2)^{-q/2}.
\]
In the last inequality, we used that multiplication by $x_i$ corresponds to differentiation of the Fourier multiplier. Differentiating $e^{-t\omega_a}$ once or twice produces the factors $-t\partial_i\omega_a$ or $t^2(\partial_i\omega_a)^2-t\partial_i^2\omega_a$, respectively, multiplying $e^{-t\omega_a}$, and differentiating a difference symbol lowers its frequency power by the number of derivatives. The bounds $\abs{\partial_i\omega_a}\le C\sqrt{\omega_a}$ and $\abs{\partial_i^2\omega_a}\le C$, together with the Gaussian integrals above, give the displayed powers. For $t\le a^2$, the difference stencil and the facts that $P_t^a$ is positive and has mass one (which follow from the Poisson series of the nearest-neighbor walk) give the bound $C_qa^{-q}$ instead. Periodization does not increase the $L^1$ norm, and the contribution of the constant mode to the $L^2$ norm is bounded on the horizon $T$ by a constant depending on $L$ and $T$. Splitting at $t=H^2$ now proves \eqref{ch30:eq:cardinal-heat}: for $t\le H^2$ we put the differences on the cardinal basis and use that $P_t^a$ has mass one, and for $t\ge H^2$ we use the $L^1$ bound and $t+a^2\ge(t+H^2)/2$.

Next, we prove item (2) from its assumed output-fixed absolute coefficient row bounds and volume-normalized input-fixed column bounds. For the reconstruction coefficients used here, these joint bounds are supplied by \cref{ch12:thm:replacement-family}(2) on the products checked in \cref{ch23:lem:kernel-reserve}. Let $\mathcal J=I_{H\to a}E$. Its absolute row sums are at most $C$, and each of its columns has physical mass at most $CH^3$. For an input $\xi$ in counting $\ell^2$, by the weighted Cauchy--Schwarz inequality we have
\[
 a^3\sum_y\Bigl\lvert\sum_\lambda\mathcal J_{y\lambda}\xi_\lambda\Bigr\rvert^2
 \le a^3\sum_{y,\lambda}\abs{\mathcal J_{y\lambda}}\abs{\xi_\lambda}^2\sum_\mu\abs{\mathcal J_{y\mu}}
 \le CH^3\sum_\lambda\abs{\xi_\lambda}^2 .
\]
For $t\le H^2$, the absolute row of the differenced cardinal interpolation bounds the $\ell^2$ row in \eqref{ch30:eq:white-heat} by $CH^{-q}$, and its volume-normalized column sum gives the same Schur bound for the operator norm with the extra factor $H^{-q}$. For $t\ge H^2$, we compose $\mathcal J\colon\ell^2(w)\to L_a^2$ with the physical $L_a^2$ row of $D_a^qP_t^a$ computed above. The two norms multiply to $CH^{3/2}t^{-3/4-q/2}$, which proves \eqref{ch30:eq:white-heat}. Composition with the operator $D_a^qP_t^a$ on $L_a^2$, whose norm is at most $Ct^{-q/2}$, gives $CH^{3/2}t^{-q/2}$ and proves the operator bound. Conversion to the counting output norm would introduce a factor $a^{-3/2}$, which is canceled by the conversion of the physical heat-kernel coefficient row. Coordinate types at the other $J-1$ meshes of the step change these factors only by fixed powers of $M$.

For item (3), we use the signed mass identity of \cref{ch12:thm:replacement-family}(4) and the column calculation of \cref{ch24:lem:signed-heat-defect}(2). The column of the linearized refinement and the column of the parent cardinal interpolation have equal physical mass, separately for every input orientation and color, and their difference has first absolute moment at most $CH^4$ about the input location. In a heat convolution we subtract the kernel value at the input location before summing such a column. Using the first difference of the kernel and this moment, we obtain, for every fixed integer $q\ge0$,
\[
 \norm{D_a^qP_t^a\mathscr D_jv}_\infty
 \le\frac{C_q\norm v_\infty}{H}(t+H^2)^{-q/2}\frac{H}{\sqrt{t+H^2}} .
\]
For $t\le H^2$ the same estimate follows from the unsigned cardinal rows. For $t\ge H^2$ the row bound requires a sampling estimate. On a cube of side $H$, repeated one-dimensional telescoping and averaging bounds the supremum of a sampled scalar function $f$ by $CH^{-3}\sum_{\abs\eta\le3}H^{\abs\eta}\norm{D_a^\eta f}_{L_a^1}$ on the enlarged cube, with at most one difference in each coordinate. In one dimension, we choose a vertex where $\abs f$ is at most its average and telescope from that vertex; this is the discrete form of $\abs{f(x)}\le H^{-1}\int\abs f+\int\abs{Df}$. We apply it successively in the three coordinates. Applied to a differenced heat-kernel coefficient row, it shows that the sum over the cubes of $H^3$ times the local supremum is at most the $L^1$ bounds of its differences through three further orders. When $t\ge H^2$, these are at most $C(t+H^2)^{-(q+1)/2}$, since $H/\sqrt{t+H^2}\le1$. The first moment of the column gives the remaining factor $H$. For columns outside a fixed enlarged cube we apply this estimate on successive shells, whose polynomial volumes are summable against the exponential decay of the coefficients. This proves the row bound without counting output sites. Multiplying by the two weights of $\mathsf X_\alpha^a$ and using $a\le H$ proves \eqref{ch30:eq:signed-radius}; the weighted maxima are at most $CH^{\alpha-1}$ since $\alpha<1$.

For item (4), we expand $P_j=L_j+P_{j,2}+P_{j,\ge3}$ on the larger domain, where $P_{j,2}$ is quadratic and $P_{j,\ge3}$ has degree at least three. The coefficientwise majorant series of \cref{ch12:lem:deterministic-prolongation-reserve} bounds the difference of the part of degree at least three by $C(\norm v+\norm{v'})^2\norm{v-v'}$ on the working ball. Division by $\ell_j=H/B$ and interpolation prove \eqref{ch30:eq:local-cubic}, with $B$ fixed.

For item (5), \eqref{ch24:eq:physical-mean} directly gives $\norm{m_j^{\mathrm{ph}}(v)}_\infty\le C_J(t_j^2/\ell_j)\norm v_\infty$. Since $t_j^2/\ell_j=M^{J-1}g_3^2$, the fixed factor $M^{J-1}$ is absorbed into the constant, proving the bound in \eqref{ch30:eq:local-mean}. The decomposition of $U_j^0$ is the conditional-mean identity of \cref{ch24:thm:full-smoother-return,ch25:lem:ordered-product-inventory}, together with \cref{ch23:lem:four-piece-increment}. Since the heat semigroup contracts the supremum norm, the value part of $\mathsf H_\sigma^a(f)$ for an initial array $f$ is at most $C_{T,\sigma}\norm f_\infty$; the bound $\norm{D_aP_t^af}_\infty\le C(t+a^2)^{-1/2}\norm f_\infty$ proved above gives the same bound for its first-difference part.

For \eqref{ch30:eq:input-radius}, when $t\ge H^2$ we have $t+h^2\le2(t+a^2)$, and the weights are bounded by those of $\mathsf X_\alpha^a$. When $t\le H^2$, we use \eqref{ch30:eq:cardinal-heat}: for instance $(t+h^2)^{\alpha/2}\norm{x(t)}_\infty\le C(2H^2)^{\alpha/2}H^{-1}\norm v_\infty$. For a higher difference, above $H^2$ we put the additional differences on a half heat step, and below $H^2$ we put them on the cardinal basis. This proves the assertion about higher differences.

To prove \eqref{ch30:eq:sum1}, we write $i=m+k$ and use $1+m+k\le(1+m)(1+k)$; the remaining series is $\sum_{k\ge1}(1+k)^bB^{-ek}<\infty$. For \eqref{ch30:eq:sum-fixed}, use $\mathfrak q=B^{-\lambda}$ and factor $B^{-s(j-1)}$ out of the convolution. Its remaining summands are
\[
 B^{-(\lambda-s)(j-1-i)}B^{-(e-s)i},\qquad 1\le i\le j-1.
\]
Their sum is bounded by the product of the convergent geometric series with ratios $B^{-(\lambda-s)}$ and $B^{-(e-s)}$. The initial term has the same bound because $\lambda>s$; the fixed factor $B^s$ converts $B^{-s(j-1)}$ to $B^{-sj}$. This proves the fixed-level bound. Summing it over $j>m$ and applying \eqref{ch30:eq:sum1} with exponent $s$ proves \eqref{ch30:eq:sum2}, including all ancestors $i\le m$ and the initial contribution.
\end{proof}

The next lemma prepares the chaining arguments. Each component of a reconstruction increment is a random field indexed by time, position, and finitely many labels, and it is a linear, quadratic, or nonlinear function of the normalized fluctuation variables of one step, with deterministic coefficients. We divide each coefficient by the scale at which it is expected to be bounded, and we measure the distance between two indices by the distance between their normalized coefficients. In the lemma, we show that these coefficient metrics have bounded diameter and covering numbers polynomial in $L/h_*$, where $h_*$ is the input mesh of the coefficients and not the finest mesh $a$. This is why the maximal estimates below contain $\log(2+L/\ell_j)$ rather than $\log(L/a)$.

\begin{lemma}\label{ch30:lem:component-metric-suppliers}
Fix the cutoff radii, an incoming field in the reconstruction domain, and a common mesh $a$ no coarser than all input meshes in use. Each process below is indexed by the time $t\in[0,T]$, the position on the lattice of mesh $a$, and the finitely many labels (components, shifts, and the choice between value and first difference) required by its norm. Write $h=\ell_j$, $H=\ell_{j-1}$, and for $1\le i\le j-1$ put $G=\ell_i=B^kH$ with $k=j-1-i$, and
\[
 b_i(v)=C_J\bigl(a_{\mathrm{map}}\norm v_\infty+\mathfrak g_ip_i\bigr).
\]
The quantity $b_i(v)$ bounds $\norm{\widehat\theta_i}_\infty$ on the whole conditional fiber over the incoming field $v=\widehat\theta_{i-1}$. We consider the following families.
\begin{enumerate}
\item The coefficient of $w_j-\E(w_j\mid\mathcal F_{j-1})$ in $s_j$, in the norm $\mathsf X_\alpha^a$, with scale $A_s$.
\item The quadratic part of the initial value of $z_j$, in the norm $\mathsf H_\sigma^a$, with scale $A_{z,\sigma}$, and of the heat path $z_j$, in the norm $\mathsf X_\alpha^a$, with scale $A_{z,\alpha}$.
\item The quadratic part of $\Duhamel a(s_j,s_j)$, in the norm $\mathsf Y_\alpha^a$, with scale $A_{ss}$.
\item The two ordered terms $\Duhamel a(b,s_j)$ and $\Duhamel a(s_j,b)$, in the norm $\mathsf Y_\alpha^a$, where $b$ is a predictable heat path with $\norm{D_a^qb(t)}_\infty\le C_q\mathcal R(t+\ell_j^2)^{-(\alpha+q)/2}$ for $0\le q\le4$; the scale is $Cg_3\mathcal Rh^{\alpha-1/2}$.
\item For each $\omega$ separately, the gradient in $w_i$ of $T^\omega_{j,i}(\widehat\theta_i,\widehat\theta_i)$ on the whole conditional fiber, in the norm $\mathsf Y_\alpha^a$, with scale $C(1+j)^cK_{ji}\mathfrak g_ib_i(v)G^{2\alpha-1}$.
\item The gradient in $w_i$ of $S_{j,i}(\widehat\theta_i,\widehat\theta_i)$ on the whole conditional fiber, in the weighted value norm $\mathsf V_\sigma^a$, with scale $CK_{ji}\mathfrak g_ib_i(v)G^\sigma$.
\end{enumerate}
In items (1)--(3) the coefficients are real vectors or real symmetric matrices in the centered vector $w_j-\E(w_j\mid\mathcal F_{j-1})$, before subtraction of any quadratic mean, and
\begin{equation}\label{ch30:eq:local-scales}
 \begin{gathered}
 A_s=C\mathfrak g_jh^{\alpha-1},\qquad
 A_{z,\sigma}=Cg_3^2h^\sigma,\\
 A_{z,\alpha}=Cg_3^2h^\alpha,\qquad
 A_{ss}=Cg_3^2h^{2\alpha-1}.
 \end{gathered}
\end{equation}
In items (5)--(6) the gradients are taken before subtraction of the conditional mean. Put $h_*=H$ in item (5) and $h_*=h$ otherwise. Let $S$ be the applicable scale, and after division by $S$ let $d_*$ be the counting $\ell^2$ distance of coefficient rows for a linear family, the maximum of the Hilbert--Schmidt and operator distances for a quadratic family, and $\sup_w\norm{\nabla_wF_z-\nabla_wF_{z'}}_2$ for a gradient family. If $S=0$, the corresponding evaluations vanish and are omitted. If the fixed factor in $S$ is large enough, then there exist a fixed dimensionless space-time distance $d_0$, which separates the finitely many labels, and fixed $P_0<\infty$, $\zeta>0$, and $P,Q_1<\infty$ such that
\begin{equation}\label{ch30:eq:metric-cover}
 \begin{gathered}
 d_*(z,z')\le Ch_*^{-P_0}d_0(z,z')^\zeta,\\
 \operatorname{diam}(d_*)\le2,\qquad
 N(v,d_*)\le C(1+L/h_*)^Pv^{-Q_1}\quad(0<v\le1).
 \end{gathered}
\end{equation}
At every fixed cutoff, the normalized coefficient or gradient images have continuous compact completions. The constants may depend also on the constants $C_q$ of the background in item (4); they are independent of the coupling, the cutoff, the separation $j-i$, the incoming field, and the finer common mesh.
\end{lemma}
\begin{proof}
All assertions concern deterministic functions on a fixed conditional fiber, that is, for a fixed incoming field.

We begin with the scales. For the centered linear family, by \eqref{ch30:eq:white-heat} and the operator bound of \cref{ch30:lem:calculus}, the rows have size
\[
 C(\mathfrak g_j/h)h^{3/2}(t+h^2)^{-3/4-\iota/2},\qquad \iota=0,1,
\]
for the value and the first difference. Multiplication by $(t+a^2)^{(\alpha+\iota)/2}$ gives at most $C\mathfrak g_jh^{\alpha-1}$: for $t\le h^2$ we use $t+a^2\le2h^2$, and for $t\ge h^2$ the remaining power $t^{\alpha/2-3/4}$ is decreasing. The quadratic coefficient rows of \cref{ch23:thm:centered-residual} have size $Cg_3^2h^{3/2}(t+h^2)^{-3/4-\iota/2}$; the same two-range calculation, with norm exponent $\sigma$ or $\alpha$, gives the two scales of the centered nonlinear heat term. The Hilbert--Schmidt and operator rows of the Duhamel term in \cref{ch23:thm:fresh-square} contain the factor $t/(t+h^2)$, which vanishes at microscopic times, and give the scale $A_{ss}$ in the norm $\mathsf Y_\alpha^a$. None of these steps uses a maximal estimate from those results.

Next we consider the covers. Every input of a coefficient lies on the input lattice of mesh $h$, which carries at most $C_J(L/h)^3$ scalar coordinates. The derivative bounds of the cardinal interpolation in \cref{ch13:lem:cardinal-columns} cost $h^{-\iota}$ at each fixed spatial order $\iota$. We apply the exact shifted product rule of \cref{ch21:lem:wilson-local-algebra} to the source of a quadratic coefficient. Time derivatives are two physical differences of the smooth input, and the time derivative of a Duhamel term is its source plus its Laplacian, which we commute onto the source. Absolute coefficient rows bound the nuclear norm, hence the Hilbert--Schmidt and operator norms, of these differentiated matrices. In these crude estimates we may even sum over all inputs, since their number is a fixed power of $h^{-1}$. Thus the derivative bounds cost fixed powers of $h^{-1}$, keep the coupling prefactor, and contain no inverse volume of the finest mesh. Division by the scale cancels the prefactor. For a weight exponent $0<\eta\le1$ we have
\[
 \abs{(t+a^2)^\eta-(s+a^2)^\eta}\le\abs{t-s}^\eta .
\]
Together with the differentiated rows, this gives for each normalized coefficient a modulus $Ch^{-P_0}(\dist(x,y)+\abs{t-s}^\zeta)$ with fixed $P_0$ and $\zeta>0$, including at $t=0$. Different scalar labels are covered by a finite union. Each normalized coefficient has norm at most one, which proves that the diameter is at most two, independently of the modulus.

For the mixed terms of item (4), the deterministic part of \cref{ch23:thm:fresh-and-mixed-rows,ch23:lem:coefficient-cover} applies with input mesh $h$ and the four differences assumed for the background. It gives the scale $g_3\mathcal Rh^{\alpha-1/2}$, the normalized cover, and the diameter bound. Its two output row bounds are
\begin{equation}\label{ch30:eq:mixed-rows}
 Cg_3\mathcal Rh\int_0^t(s+h^2)^{-(\alpha+1)/2}(t-s+h^2)^{-\mathfrak e}\,ds,\qquad \mathfrak e\in\{3/4,5/4\}.
\end{equation}
These are the deterministic ordered rows of that theorem, in its version for a predictable heat background with four differences. Splitting the integral at $h^2$ and at $t/2$, we find that the two weights of the norm give the stated scale. In later applications, the background is the signed defect or the field of the preceding level. The signed defect has the required four differences by the bound on $D_a^qP_t^a\mathscr D_j$ in the proof of \cref{ch30:lem:calculus}, and the inequality
\[
 (t+H^2)^{\alpha/2}H(t+H^2)^{-1/2}\le H^\alpha\qquad(\alpha<1)
\]
gives the background bound $\mathcal R\le C\norm{\widehat\theta_{j-1}}_\infty H^{\alpha-1}$ on its two input lattices. The heat equation gives its time increments.

Integrating the bounds on the rows of the reconstruction maps with respect to the fluctuation inputs in \cref{ch12:lem:deterministic-prolongation-reserve} along the segment of fluctuation inputs, we obtain $\norm{\widehat\theta_i}_\infty\le\varrho\norm{\widehat\theta_{i-1}}_\infty+C\mathfrak g_ip_i$. Thus $b_i(v)$ bounds $\norm{\widehat\theta_i}_\infty$ on the whole conditional fiber. Iterating, and using $p_l\le p_i$ for $l\le i$ and $\varrho\sqrt B<1$, we obtain
\begin{equation}\label{ch30:eq:support-cap}
 \norm{\widehat\theta_i}_\infty
 \le r\varrho^i+C\sum_{l=1}^i\varrho^{i-l}\mathfrak g_lp_l
 \le C\bigl\{r\varrho^i+g_3\sqrt{\ell_i}\,p_i\bigr\}.
\end{equation}
In the last inequality we used $\mathfrak g_l=\mathfrak g_iB^{(i-l)/2}$, so that the sum is at most $\mathfrak g_ip_i\sum_{k\ge0}(\varrho\sqrt B)^k$.

For the gradients of item (5) we use the gradient rows and the differentiated gradient rows of \cref{ch24:thm:ancestor-gram-rows}, without time weights. Their weighted size is the scale of item (5). The crude differentiated rows there have the prefactor $B_*=C_{\mathrm{CP}}^{2k}\mathfrak g_ib_i(v)G^{-2}$ and cost fixed powers of $H^{-1}$. Since $C_{\mathrm{CP}}^2=B\qanc$ and $G=B^kH$, both the coupling and the fiber bound cancel:
\begin{equation}\label{ch30:eq:ancestor-normalization}
 \frac{B_*}{S}\le C\Bigl(\frac{\qanc}{\mathfrak q}\Bigr)^kH^{-1}G^{1-2\alpha}\le CH^{-2\alpha}.
\end{equation}
In the last inequality we used $\qanc\le\mathfrak q$ and $G^{1-2\alpha}\le H^{1-2\alpha}$, which holds since $G\ge H$ and $\alpha>1/2$. The factor $(1+j)^c$ in $S$ only decreases this ratio. The supremum over the fiber of the gradient differences therefore has the same polynomial modulus. Each normalized gradient has norm at most one on the whole fiber, and the diameter is at most two. This verifies the increment condition in the gradient metric directly, rather than deducing it from pointwise concentration.

For the gradients of item (6), the deterministic rows without time weights in \cref{ch24:thm:full-smoother-return} give the stated scale. Their crude derivatives have the prefactor $CK_{ji}\mathfrak g_ib_i(v)$ and cost fixed powers of $\ell_j^{-1}$. After division by $S$ their cost is at most $C\ell_j^{-P_0-\sigma}$, since $G\ge\ell_j$. The weight, with exponent $\sigma/2>0$, is continuous at time zero. This proves the modulus and the diameter bound for the weighted value process. The norm with first differences is obtained afterwards from the deterministic heat-splitting inequality of \cref{ch24:thm:full-smoother-return}, and no additional cover is needed.

Finally, a modulus $Ch_*^{-P_0}(\dist(x,y)+\abs{t-s}^\zeta)$ is covered at radius $v$ by the spatial step $cvh_*^{P_0}$ and the time step $(cvh_*^{P_0})^{1/\zeta}$. If the spatial step is smaller than $a$, we use every lattice point, whose number is then smaller than the proposed count. Otherwise we choose lattice representatives in spatial cubes; lattice paths between them give the same modulus. The resulting number of points is at most a fixed power of $1+L/h_*$ times a fixed power of $v^{-1}$. All the coefficient maps are continuous in time and have finitely many spatial outputs. In the gradient case, since the fiber is compact, the supremum of the gradient norm keeps this continuity. The images therefore have compact completions with countable dense subsets. This proves every claimed cover with the stated dependence of the constants.
\end{proof}

The following lemma controls the zero-fluctuation continuation from any coarse field. It is used for the comparison configuration in the rest of this section, and in \cref{ch31:chapter,ch32:chapter}, where its holomorphic version gives Cauchy estimates.

\begin{lemma}\label{ch30:lem:zero-white-and-chaining}
Let $\theta_0$ be a link logarithm on the lattice of mesh $H_0=L/n$ in the reconstruction domain with $\norm{\theta_0}_\infty\le r$, and let $\theta_j=P_j\theta_{j-1}$ for $j\ge1$. Let $x_j$ and $y_j$ be the flow data of $\theta_j$ as in \cref{ch30:def:paired-history}. For arbitrary compatible prior depths, every $l\ge m\ge0$, and every compatible common mesh $a\le\ell_l$, the following hold; here compatibility means that the refinement ratios $\ell_i/a$, $i\le l$, and the ratios of the intermediate meshes to $a$ are integers.
\begin{enumerate}
\item We have
\[
 \norm{\theta_j}_\infty\le r\varrho^j,\qquad
 \sup_j\bigl\{\mathsf X_\alpha^a(x_j)+\mathsf Y_\alpha^a(y_j)\bigr\}\le R_{\mathrm{cl}}.
\]
\item We have
\[
 \mathsf X_\alpha^a(x_l-x_m)+\mathsf Y_\alpha^a(y_l-y_m)\le C(1+m)^c\vartheta^m,\qquad
 \vartheta=\max\{\varrho B^{1-\alpha},\mathfrak q\}<1.
\]
\item There exist radii $r<r_1<r_2$, fixed together with the working ball, such that the maps $\theta_0\mapsto\theta_j,x_j,y_j$ extend holomorphically to the polydisc $\mathbb D_{r_2}$ of complex link logarithms $\theta_0$ whose $D=9n^3$ real coordinates are complexified with modulus less than $r_2$, and, with the norms applied to complex arrays,
\[
 \begin{gathered}
 \sup_{\theta_0\in\mathbb D_{r_2}}\bigl\{\mathsf X_\alpha^a(x_j)+\mathsf Y_\alpha^a(y_j)\bigr\}\le C,\\
 \sup_{\theta_0\in\mathbb D_{r_2}}\bigl\{\mathsf X_\alpha^a(x_l-x_m)+\mathsf Y_\alpha^a(y_l-y_m)\bigr\}\le C(1+m)^c\vartheta^m .
 \end{gathered}
\]
Write $x_j(\theta_0)=\sum_\mu f_{j,\mu}\theta_0^\mu$ and $y_j(\theta_0)=\sum_\mu h_{j,\mu}\theta_0^\mu$ for the Taylor expansions at zero in these $D$ coordinates. Then
\[
 \begin{gathered}
 \sum_\mu r_1^{\abs\mu}\bigl\{\mathsf X_\alpha^a(f_{j,\mu})+\mathsf Y_\alpha^a(h_{j,\mu})\bigr\}\le C,\\
 \sum_\mu r_1^{\abs\mu}\bigl\{\mathsf X_\alpha^a(f_{l,\mu}-f_{m,\mu})+\mathsf Y_\alpha^a(h_{l,\mu}-h_{m,\mu})\bigr\}\le C(1+m)^c\vartheta^m .
 \end{gathered}
\]
These bounds are uniform in the prior depths, the length of the continuation, and the compatible common mesh, and the constants may depend in addition on $r_1$ and $r_2$. If $\theta_0=F(u)$ is the image of a parameter $u$ under a fixed finite-scale reconstruction $F$, the same assertions hold on a complex neighborhood of the real parameters that may depend on $F$, but not on the length $l$ of the continuation.
\end{enumerate}
The constants $R_{\mathrm{cl}},C,c$ depend on $H_0$, $r$, and the data of item~(6) of \cref{ch01:conv:constants}, and are independent of the coupling and of the length of the sequence.
\end{lemma}

\begin{proof}
We begin with item (1) and the first component in item (2). Since $P_j(0)=0$, integrating $DP_j$ along the segment from $0$ to $v$, we obtain $\norm{P_jv}_\infty\le\varrho\norm v_\infty$. Thus $b_j=r\varrho^j$ bounds the sequence. Its increments split as $d_j^0=r_j^0+u_j^{\mathrm{cl},0}$, with no conditional mean, and
\begin{equation}\label{ch30:eq:classical-adjacent}
 \mathsf X_\alpha^a(r_j^0)\le Cb_{j-1}\ell_{j-1}^{\alpha-1},\qquad
 \mathsf H_\sigma^a(u_j^{\mathrm{cl},0}(0))\le Cb_{j-1}^2/\ell_{j-1}.
\end{equation}
The first inequality is \eqref{ch30:eq:signed-radius}. The second follows from the series of $P_j$ in degrees at least two and from item (5) of \cref{ch30:lem:calculus}. The two geometric ratios are $\varrho B^{1-\alpha}<1$ and $B\varrho^2=\mathfrak q<1$. The initial field $x_0$ has bounded norm $\mathsf X_\alpha^a(x_0)$ by \eqref{ch30:eq:cardinal-heat}. Summing these bounds, and using the inequality $\mathsf X_\alpha^a(P_\cdot^af)\le C\mathsf H_\sigma^a(f)$ (which holds since $\sigma<\alpha$ and $T$ is finite) for the terms $u_j^{\mathrm{cl},0}$, we find the uniform bound on $\mathsf X_\alpha^a(x_j)$ and the tail $\mathsf X_\alpha^a(x_l-x_m)\le C\vartheta^m$.

We now turn to the quadratic component. We fix one of the three ordered forms and denote it by $T_{j,i}$. Its coefficient norm with output in $\mathsf Y_\alpha^a$ is at most $C(1+j)^cK_{ji}$. By the pullback identity \eqref{ch30:eq:pullback}, we have the finite identity
\begin{equation}\label{ch30:eq:det-ancestor}
 \begin{split}
 T_{j,j-1}(\theta_{j-1},\theta_{j-1})
 ={}&T_{j,0}(\theta_0,\theta_0)\\
 &+\sum_{i=1}^{j-1}\bigl\{T_{j,i}(P_i\theta_{i-1},P_i\theta_{i-1})-T_{j,i}(L_i\theta_{i-1},L_i\theta_{i-1})\bigr\}.
 \end{split}
\end{equation}
Here $P_i-L_i$ starts at degree two. The coefficientwise majorant series gives $\norm{P_iv-L_iv}\le C\varrho\norm v^2$ and $\norm{P_iv}+\norm{L_iv}\le C\varrho\norm v$ on the working ball. By \eqref{ch30:eq:cubic-identity} and the coefficient bound, we have
\begin{equation}\label{ch30:eq:det-rough}
 \mathsf Y_\alpha^a\bigl(T_{j,j-1}(\theta_{j-1},\theta_{j-1})\bigr)
 \le C(1+j)^c\Bigl\{\frac{r^2\mathfrak q^{j-1}}{H_0}+\sum_{i=1}^{j-1}\frac{\mathfrak q^{j-1-i}}{\ell_i}b_{i-1}^3\Bigr\}.
\end{equation}
The sum is at most $Cr^3H_0^{-1}\mathfrak q^{j-1}$. Indeed, since $\ell_i^{-1}=H_0^{-1}B^i$ and $\mathfrak q=B\varrho^2$, its $i$-th term divided by $\mathfrak q^{j-1}$ is $H_0^{-1}r^3\varrho^{i-3}$; the factor $\varrho^{-3}$ is fixed and $\sum_{i\ge1}\varrho^i$ is finite.

By \eqref{ch30:eq:three-forms} for the continuation, $\Duhamel a(r_j^0,r_j^0)$, $\Duhamel a(x_{j-1},r_j^0)$, and $\Duhamel a(r_j^0,x_{j-1})$ are $T^{\mathsf{VV}}$, $T^{\mathsf{UV}}-T^{\mathsf{VV}}$, and $T^{\mathsf{VU}}-T^{\mathsf{VV}}$ at $(\theta_{j-1},\theta_{j-1})$. Applying \eqref{ch30:eq:det-rough} to each order gives summable bounds for these three terms. Every remaining term of
\[
 y_l-y_m=\sum_{j=m+1}^l\bigl\{\Duhamel a(x_{j-1},d_j^0)+\Duhamel a(d_j^0,x_{j-1})+\Duhamel a(d_j^0,d_j^0)\bigr\}
\]
contains $u_j^{\mathrm{cl},0}$ as one argument. We apply the two ordered inequalities \eqref{ch30:eq:ordered-product}, using the bounded norms $\mathsf X_\alpha^a(x_j)$ just proved and \eqref{ch30:eq:classical-adjacent}. Their total tail is $C(1+m)^c\mathfrak q^m$ by \eqref{ch30:eq:sum1}, and the three forms above contribute at most $C(1+m)^c\mathfrak q^m$ as well. The initial term $y_0$ also has a fixed bound: its smooth cardinal input has bounded values and first two differences. Heat contraction and the stencil of the quadratic term, which contains a single difference, then bound its Duhamel value and its first difference on $[0,T]$. This proves the bound $R_{\mathrm{cl}}$ and both tails.

For item (3), we note that the argument above uses only absolute values of coefficients. The coefficientwise majorant series of \cref{ch12:lem:deterministic-prolongation-reserve}, evaluated on a slightly larger polydisc of complex inputs still inside the working domain, gives the same bounds for complex inputs. Indeed, by the strict choice of the working radius, its derivative series is bounded by $\varrho$ there. No positivity of a real field was used in \eqref{ch30:eq:det-ancestor}. The quadratic coefficient bounds include the volume-normalized columns and all output differences, and every absolute sum above remains valid. Since $r$ is smaller than a fixed fraction of the working radius, we may choose $r<r_1<r_2$ such that $\mathbb D_{r_2}$ lies inside that larger polydisc, independently of the subsequent number of steps. This proves the two bounds on $\mathbb D_{r_2}$, with $r$ replaced by a multiple of $r_2$ in the constants. For the Taylor coefficients we apply the Cauchy estimates in each of the $D$ coordinates on $\mathbb D_{r_2}$: for a holomorphic map $g$ with values in a normed space and $\sup_{\theta_0\in\mathbb D_{r_2}}\norm{g(\theta_0)}\le A$, its Taylor coefficients satisfy $\norm{g_\mu}\le Ar_2^{-\abs\mu}$. Summing, we find
\[
 \sum_\mu r_1^{\abs\mu}\norm{g_\mu}\le A\sum_\mu(r_1/r_2)^{\abs\mu}=A(1-r_1/r_2)^{-D}.
\]
Applied to $x_j$, $y_j$, and the differences $x_l-x_m$, $y_l-y_m$ in the norms $\mathsf X_\alpha^a$ and $\mathsf Y_\alpha^a$, this gives the coefficient bounds, with the fixed factor $(1-r_1/r_2)^{-D}$. For a fixed finite-scale input, we first take a complex neighborhood whose image under the fixed finite reconstruction has positive distance from the boundary of the working domain, and then apply this argument to the composed map. This proves item (3).
\end{proof}

The chaining estimate we use is the following specialization of \cref{ch13:lem:coefficient-metric-chaining}.

\begin{lemma}\label{ch30:lem:anchored-chaining}
Let $(F_z)_{z\in\mathcal T}$ be a centered real process indexed by a compact pseudometric space $(\mathcal T,d_*)$, continuous in $d_*$ at each fixed cutoff. Let $z_0\in\mathcal T$, $A>0$, and $c_0>0$, and suppose that one of the following two sets of conditions holds for every $u>0$ and $z,z'\in\mathcal T$:
\begin{enumerate}
\item $\Prob(\abs{F_z-F_{z'}}>Ad_*(z,z')u)\le2e^{-u^2/c_0}$ and $\Prob(\abs{F_{z_0}}>Au)\le2e^{-u^2/c_0}$;
\item $\Prob(\abs{F_z-F_{z'}}>Ad_*(z,z')(\sqrt u+u))\le2e^{-u/c_0}$ and $\Prob(\abs{F_{z_0}}>A(\sqrt u+u))\le2e^{-u/c_0}$.
\end{enumerate}
Assume that for some $H>0$
\[
 \operatorname{diam}(\mathcal T,d_*)\le C_0,\qquad N(v,d_*)\le C(1+L/H)^Pv^{-Q_0}\quad(0<v\le1).
\]
Then for every $1\le p<\infty$,
\[
 \Bigl\lVert\sup_z\abs{F_z}\Bigr\rVert_{L^p}\le C_pA\sqrt{1+\log(2+L/H)}
\]
under the conditions (1), and
\[
 \Bigl\lVert\sup_z\abs{F_z}\Bigr\rVert_{L^p}\le C_pA\bigl[1+\log(2+L/H)\bigr]
\]
under the conditions (2). Here $C_p$ depends only on $p,c_0,C_0,C,P,Q_0$. The same holds under a conditional probability kernel when the hypotheses hold for each fixed value of the conditioning variables.
\end{lemma}

By \cref{ch30:lem:component-metric-suppliers}, the normalized coefficient metrics for linear rows, for quadratic rows (with the maximum of the Hilbert--Schmidt and operator distances), and for gradients have diameter at most two and covering numbers of this form at their input mesh.

\begin{proof}
We apply \cref{ch13:lem:coefficient-metric-chaining} with the metric $d_*$, the diameter bound $C_0$, the cover prefactor $C(1+L/H)^P$, and the exponent $Q_0$. Under the conditions (1) we take $s=A\sqrt{c_0}$ and $b=0$ in that lemma, and under the conditions (2) we take $s=A\sqrt{c_0}$ and $b=Ac_0$. These choices correspond to the substitutions $u=\sqrt{c_0v}$ and $u=c_0v$ in the two tails, which turn them into the form $\Prob\{\abs{F_z-F_{z'}}>d_*(z,z')(s\sqrt v+bv)\}\le2e^{-v}$ required there. The conditions at the reference point $z_0$ take the same form. Since
\[
 \log\bigl(2C(1+L/H)^P\bigr)+Q_0\le C'\bigl[1+\log(2+L/H)\bigr],
\]
the moment bound of \cref{ch13:lem:coefficient-metric-chaining} implies the two stated bounds, with the stated dependence of the constants. The conditional version is the corresponding clause of that lemma.
\end{proof}

\begin{lemma}\label{ch30:lem:cutoff-logarithms}
We have $p_j\le C(1+j+\abs{\log\gamma})$. Further, for every $\varepsilon>0$ and $d\ge0$,
\[
 \sup_{0<\gamma\le\gamma_0}\gamma^{\varepsilon}p_j^d\le C_{\varepsilon,d}(1+j)^d,
\]
where $C_{\varepsilon,d}$ depends in addition on $\varepsilon$ and $d$.
\end{lemma}

In every later application a logarithm of the coupling is absorbed in this way only together with a positive power of $\gamma$.

\begin{proof}
By the definition of $t_j$, we have
\[
 p_j=\frac{A_{\mathrm w}}{2}\bigl\{\log(n/\gamma)+j\log B-(J-1)\log M\bigr\},
\]
which proves the first bound. Since $\gamma\le1$, we may write $v=\abs{\log\gamma}$. For any $d\ge0$ we have $(1+j+v)^d\le(1+j)^d(1+v)^d$, and $\sup_{v\ge0}e^{-\varepsilon v}(1+v)^d<\infty$, as one sees from the logarithmic derivative $-\varepsilon+d/(1+v)$ of the last function. This proves the second bound.
\end{proof}

\section{Conditional bounds uniform in the coupling}\label{ch30:sec:maxima}

We now bound the four parts of a reconstruction increment, conditionally on the preceding levels and with constants independent of $\gamma$. The leading terms carry no factor $\abs{\log\gamma}$: the logarithm of the coupling enters only through the cutoff radii $p_j$, in terms of higher order in $g_3$. The theorem also bounds the quadratic forms pulled back to earlier levels and the conditional means in the predictable term. For $1\le i\le j-1$ we write
\[
 Z^\omega_{j,i}=T^\omega_{j,i}(\widehat\theta_i,\widehat\theta_i)-\E\bigl[T^\omega_{j,i}(\widehat\theta_i,\widehat\theta_i)\bigm|\mathcal F_{i-1}\bigr],\qquad
 F_{j,i}=S_{j,i}(\widehat\theta_i,\widehat\theta_i)-\E\bigl[S_{j,i}(\widehat\theta_i,\widehat\theta_i)\bigm|\mathcal F_{i-1}\bigr]
\]
for the centered pulled-back forms, and
\[
 e^\omega_{j,i}=\E\bigl[T^\omega_{j,i}(\widehat\theta_i,\widehat\theta_i)\bigm|\mathcal F_{i-1}\bigr]-T^\omega_{j,i-1}(\widehat\theta_{i-1},\widehat\theta_{i-1})
\]
for the conditional drifts, with the analogous drift $e^{S}_{j,i}$ for the quadratic initial forms. By \eqref{ch30:eq:pullback}, the drift $e^\omega_{j,i}$ is the sum of the classical part $T^\omega_{j,i}(P_iv,P_iv)-T^\omega_{j,i}(L_iv,L_iv)$ at $v=\widehat\theta_{i-1}$ and of the conditional-mean part $\E[T^\omega_{j,i}(\widehat\theta_i,\widehat\theta_i)\mid\mathcal F_{i-1}]-T^\omega_{j,i}(P_iv,P_iv)$.

\begin{theorem}\label{ch30:thm:uniform-component-maxima}
Assume the setting of \cref{ch30:def:paired-history}. For every fixed $1\le p<\infty$, all $K\ge j\ge1$, every incoming field $\widehat\theta_{j-1}$ in the reconstruction domain, and every finer common mesh $a\le\ell_j$, the following conditional estimates hold. Let $h=\ell_j$ and let $\mathcal Z_j$ be the initial value of $z_j$. Then
\[
 \bigl\lVert\mathsf X_\alpha^a(s_j)\bigr\rVert_{L^p(\cdot\mid\mathcal F_{j-1})}\le C\mathfrak g_jh^{\alpha-1}\bigl[\sqrt{\log(2+L/h)}+\sqrt p\bigr],
\]
\[
 \bigl\lVert\mathsf H_\sigma^a(\mathcal Z_j)\bigr\rVert_{L^p(\cdot\mid\mathcal F_{j-1})}\le C_p\bigl\{g_3^2h^\sigma(1+j)+g_3^3h^{1/2}p_j^3\bigr\},
\]
\[
 \bigl\lVert\mathsf X_\alpha^a(z_j)\bigr\rVert_{L^p(\cdot\mid\mathcal F_{j-1})}\le C_p\bigl\{g_3^2h^\alpha(1+j)+g_3^3h^{1/2}p_j^3\bigr\}.
\]
The centered part of $\Duhamel a(s_j,s_j)$ has conditional $L^p(\mathsf Y_\alpha^a)$ norm at most $C_pg_3^2h^{2\alpha-1}(1+j)$, and its conditional mean has norm $\mathsf Y_\alpha^a$ at most $C_pg_3^2\norm{\widehat\theta_{j-1}}_\infty$. Fix constants $C_0,\ldots,C_4<\infty$, independently of the coupling, the level indices, and the common mesh. Let $b$ be an $\mathcal F_{j-1}$-measurable heat path on the lattice of mesh $a$ such that, for $0\le q\le4$ and $0\le t\le T$,
\[
 \norm{D_a^qb(t)}_\infty\le C_q\mathcal R(t+\ell_j^2)^{-(\alpha+q)/2}.
\]
Then each of the two ordered terms $\Duhamel a(b,s_j)$ and $\Duhamel a(s_j,b)$ has conditional $L^p(\mathsf Y_\alpha^a)$ norm at most $C_pg_3h^{\alpha-1/2}(1+j)^c\mathcal R$. The constant in this mixed estimate may also depend on $C_0,\ldots,C_4$.

For each $\omega$ separately, each $1\le i\le j-1$, and the incoming field $v=\widehat\theta_{i-1}$, put $b_i(v)=C_J(a_{\mathrm{map}}\norm v_\infty+\mathfrak g_ip_i)$. Then
\[
 \bigl\lVert\mathsf Y_\alpha^a(Z^\omega_{j,i})\bigr\rVert_{L^p(\cdot\mid\mathcal F_{i-1})}\le C_p(1+j)^c\mathfrak q^{\,j-1-i}\mathfrak g_ib_i(v)\ell_i^{2\alpha-2},
\]
\[
 \bigl\lVert\mathsf H_\sigma^a(F_{j,i})\bigr\rVert_{L^p(\cdot\mid\mathcal F_{i-1})}\le C_p(1+j)^c\frac{\mathfrak q^{\,j-1-i}}{\ell_i}\mathfrak g_ib_i(v)\ell_i^{\sigma}.
\]
Along the history we write $b_i=b_i(\widehat\theta_{i-1})$ for $i\ge1$ and set $b_0=\norm{\widehat\theta_0}_\infty\le r$. Thus $\norm{\widehat\theta_i}_\infty\le b_i$, and the deterministic bound $b_i\le C\{ra_{\mathrm{map}}^i+g_3\sqrt{\ell_i}\,p_i\}$ holds. The conditional drifts satisfy
\[
 \mathsf Y_\alpha^a(e^\omega_{j,i})+\mathsf H_\sigma^a(e^S_{j,i})\le C(1+j)^c\frac{\mathfrak q^{\,j-1-i}}{\ell_i}\bigl\{a_{\mathrm{map}}^2b_{i-1}^3+\mathfrak g_i^2b_{i-1}+\mathfrak g_i^3p_i^3\bigr\},
\]
and their conditional-mean parts are bounded by the last two terms alone. All norms include every required first difference and Wilson shift. Further, there exist $c,\epsilon>0$ such that for every $z>0$,
\[
 \sup_{0<\gamma\le\gamma_0}\sup_{K\ge m}\nu\bigl\{\mathsf X_\alpha^a(x_K-x_m)+\mathsf Y_\alpha^a(y_K-y_m)>z\bigr\}\le C_z(1+m)^cB^{-\epsilon m}.
\]
In particular this tail tends to zero in the order $K\to\infty$, then $\gamma\to0$, then $m\to\infty$.
\end{theorem}

Here $C_p$ depends in addition on $p$, and $C_z$ on $z$; no factor $\log(1/t_j)$ is hidden in the leading constants.

\begin{proof}
The proof has six steps. We first check that the concentration estimates of \cref{ch02:thm:reflecting-concentration} apply to the conditional kernels. We combine them with the covers of \cref{ch30:lem:component-metric-suppliers} to bound the centered linear and quadratic terms, and we treat the remainder of higher degree and the conditional means separately. Finally, we sum over levels with explicit powers of $\ell_i$ and estimate the products in the bilinear expansion \eqref{ch30:eq:bilinear-expansion}.

\paragraph{Step 1: concentration.} All coefficient estimates are evaluated on the larger fixed domain, and only then restricted to a fixed incoming field. The conditional potential of the fluctuation variables is $C^2$ on a neighborhood of its convex product of balls. The Hessian condition of \cref{ch20:thm:common-parameters} implies that its Hessian is bounded below there by a fixed $m_*>0$: the perturbation of the identity Hessian of the normalized variables is at most $8/27$. Then \cref{ch02:thm:reflecting-concentration} applies with one constant $m_*$, independently of the radii of the balls, of the dimension, and of the prior depth.

\paragraph{Step 2: coefficient metrics and conditional maxima.} We use \cref{ch30:lem:component-metric-suppliers} with $h=\ell_j$ and with its parameters for the pulled-back forms, followed by \cref{ch02:thm:reflecting-concentration}. Note that a difference of coefficient rows is linear in the centered vector $\zeta_j$, and a difference of coefficient matrices is quadratic in it. By the Lipschitz concentration and the quadratic estimate of \cref{ch02:thm:reflecting-concentration}, their increments satisfy the tail conditions (1) and (2) of \cref{ch30:lem:anchored-chaining}, respectively, with $A=CS$, where $S$ is the scale. For the gradients of a nonlinear function of the fluctuation variables we have
\[
 \Lip_w(F_z-F_{z'})\le Sd_*(z,z'),\qquad
 (F_z-\E F_z)-(F_{z'}-\E F_{z'})=(F_z-F_{z'})-\E(F_z-F_{z'}).
\]
The Lipschitz concentration bound therefore applies to this difference, and also at the reference point of the chaining, with scale $CS$. This proves the increment conditions under the conditional fluctuation kernel. The continuity required in the gradient metric also follows directly: for $g=F_z-F_{z'}$ on the convex finite fiber $\Omega$ with conditional law $\mu$, we have
\[
 \abs{g(w)-\E g}\le\int_\Omega\abs{g(w)-g(v')}\,d\mu(v')\le\operatorname{diam}(\Omega)\,Sd_*(z,z').
\]
The diameter of $\Omega$ is used only for continuity at a fixed cutoff, never in the constant of a maximal bound. The linear and quadratic coefficient images have the same continuity by the Cauchy--Schwarz inequality in finite dimension, applied to their centered evaluations. This verifies the countable separable realization required for chaining. \Cref{ch13:lem:coefficient-metric-chaining}, applied as in the proof of \cref{ch30:lem:anchored-chaining} but keeping track of the moment order, gives the losses
\[
 C\bigl[\sqrt{\log(2+L/h_*)}+\sqrt p\bigr]\qquad\text{and}\qquad C\bigl[\log(2+L/h_*)+p\bigr]
\]
for linear and quadratic rows, respectively. Since $\log(2+L/\ell_j)\le C(1+j)$, these losses imply the first bound of the theorem, the quadratic parts of the bounds on $\mathcal Z_j$ and $z_j$, the bound on the centered part of $\Duhamel a(s_j,s_j)$, the bound on the mixed terms with the background condition of item (4) of \cref{ch30:lem:component-metric-suppliers}, and the bounds on $Z^\omega_{j,i}$ and $F_{j,i}$. For the last two, the scales of items (5) and (6) of that lemma are $C(1+j)^c\mathfrak q^{j-1-i}\mathfrak g_ib_i(v)\ell_i^{2\alpha-2}$ and $C\mathfrak q^{j-1-i}\ell_i^{-1}\mathfrak g_ib_i(v)\ell_i^\sigma$, since $K_{ji}=\mathfrak q^{j-1-i}/\ell_i$ and $G=\ell_i$.

\paragraph{Step 3: higher-degree remainder, conditional means, and first differences.} The centered remainder of degree at least three in the fluctuation variables has supremum norm at most $Cg_3^3h^{1/2}p_j^3$ by \cref{ch23:thm:centered-residual}, and the heat-splitting inequality of \cref{ch24:thm:full-smoother-return} bounds its first difference. The conditional mean of $\Duhamel a(s_j,s_j)$ is the mean in \cref{ch23:thm:fresh-square}, which is at most $Cg_3^2\norm{\widehat\theta_{j-1}}_\infty$ in the norm $\mathsf Y_\alpha^a$.

To verify that the bound on $\mathcal Z_j$ holds in the norm $\mathsf H_\sigma^a$, which includes first differences, let $f$ be an initial array. If $t\ge a^2$, we have
\[
 \norm{D_aP_t^af}_\infty\le Ct^{-1/2}\norm{P_{t/2}^af}_\infty\le Ct^{-(\sigma+1)/2}\mathsf V_\sigma^a(f).
\]
If $t\le a^2$, we use $\norm f_\infty\le a^{-\sigma}\mathsf V_\sigma^a(f)$ and $\norm{D_aP_t^a}_{\infty\to\infty}\le C/a$. Multiplication by $(t+a^2)^{(\sigma+1)/2}$ cancels these factors. This proves $\mathsf H_\sigma^a(f)\le C\mathsf V_\sigma^a(f)$, uniformly in the finer mesh, and we apply it to the centered initial field.

\paragraph{Step 4: the conditional drifts.} The splitting of the conditional drift into its classical part and its conditional-mean part is given in \cref{ch24:thm:ancestor-gram-rows} for the ordered forms and in \cref{ch24:thm:full-smoother-return} for the quadratic initial forms. We use $\norm{\widehat\theta_{i-1}}_\infty\le b_{i-1}$, including the stated convention for $i=1$. Its three bounds are
\[
 C(1+j)^cK_{ji}\bigl(\varrho^2b_{i-1}^3+\mathfrak g_i^2b_{i-1}+\mathfrak g_i^3p_i^3\bigr).
\]
The first term bounds the classical part, which is the error of the zero-fluctuation pullback. The last two terms bound the conditional-mean part, which contains the conditional mean of the fluctuation variables and the covariance correction.

\paragraph{Step 5: summation over levels.} We record the powers of the mesh needed to check summability. Fixed powers of $H_0$ are included in $C$. Using \eqref{ch30:eq:support-cap}, $\varrho^i=(\ell_i/H_0)^\kappa$, and $\mathfrak g_i=g_3\sqrt{\ell_i}$, we find that the centered pulled-back bounds and the conditional drifts split before the convolution in $\mathfrak q$ as
\begin{align*}
 \mathfrak g_ib_i\ell_i^{2\alpha-2}&\le C\bigl\{g_3r\ell_i^{\kappa+2\alpha-3/2}+g_3^2\ell_i^{2\alpha-1}p_i\bigr\},\\
 \mathfrak g_ib_i\ell_i^{\sigma-1}&\le C\bigl\{g_3r\ell_i^{\kappa+\sigma-1/2}+g_3^2\ell_i^\sigma p_i\bigr\},\\
 \frac{\varrho^2b_{i-1}^3+\mathfrak g_i^2b_{i-1}+\mathfrak g_i^3p_i^3}{\ell_i}&\le C\bigl\{r^3\ell_i^{3\kappa-1}+g_3^2r\ell_i^\kappa+g_3^3\ell_i^{1/2}(p_i+1)^3\bigr\}.
\end{align*}
In the last line we used $(u+v)^3\le4(u^3+v^3)$. Every exponent of $\ell_i$ is positive.

The initial value of the predictable term decomposes as $u_j(0)=S_{j,j-1}(\widehat\theta_{j-1},\widehat\theta_{j-1})+V_j(\widehat\theta_{j-1})+I_{\ell_j\to a}m_j^{\mathrm{ph}}(\widehat\theta_{j-1})$, and telescoping the first term by \eqref{ch30:eq:pullback}, we obtain
\[
 S_{j,j-1}(\widehat\theta_{j-1},\widehat\theta_{j-1})=S_{j,0}(\widehat\theta_0,\widehat\theta_0)+\sum_{i=1}^{j-1}\bigl(F_{j,i}+e^S_{j,i}\bigr).
\]
The initial term is at most $Cr^2(1+j)^c\mathfrak q^{j-1}/H_0$. The other two terms of $u_j(0)$ are bounded by \eqref{ch30:eq:local-cubic} and \eqref{ch30:eq:local-mean}, and their bounds have the same powers as the third line above. Combining the chaining bounds of Step 2, the absorption of the logarithms of the coupling by \cref{ch30:lem:cutoff-logarithms}, and the fixed-level convolution bound \eqref{ch30:eq:sum-fixed}, we obtain $\tau>0$, a finite $b$, and constants independent of the coupling such that
\begin{equation}\label{ch30:eq:uniform-U}
 \norm{\mathsf H_\sigma^a(u_j(0))}_p+\norm{\mathsf X_\alpha^a(u_j)}_p\le C_p(1+j)^bB^{-\tau j}.
\end{equation}
For instance, we may take $\tau$ strictly below $\min(\sigma,1/2,\lambda,\kappa+\sigma-1/2)$ and reduce it for the finitely many other positive exponents listed above. The bound on $\mathsf X_\alpha^a(u_j)$ follows from the one on $\mathsf H_\sigma^a(u_j(0))$, since $\mathsf X_\alpha^a(P_\cdot^af)\le C\mathsf H_\sigma^a(f)$. All fixed moments follow from the conditional bounds by the conditional Minkowski inequality and then the ordinary Minkowski inequality under $\nu$.

Combining the bounds on $s_j$ and $z_j$ with \eqref{ch30:eq:signed-radius}, \eqref{ch30:eq:support-cap}, and \eqref{ch30:eq:uniform-U}, we find
\begin{equation}\label{ch30:eq:uniform-first}
 \sup_{K,j}\norm{\mathsf X_\alpha^a(x_j)}_p\le C_p,\qquad
 \Bigl\lVert\mathsf X_\alpha^a\Bigl(\sum_{j>m}d_j\Bigr)\Bigr\rVert_p\le C_p(1+m)^bB^{-\tau_1m}
\end{equation}
for some $\tau_1>0$. Here the bound on $s_j$ is of order $g_3\ell_j^{\alpha-1/2}\sqrt{1+j}$, the bound on $r_j$ is $CH^{\alpha-1}\norm{\widehat\theta_{j-1}}_\infty$ with $H=\ell_{j-1}$, and the initial field costs only $C_{H_0}r$. The correction in \eqref{ch30:eq:input-radius} also has bounded fixed moments: by \eqref{ch30:eq:support-cap} its powers of $\ell_{j-1}$ are $\kappa+\alpha-1>0$ and $\alpha-1/2>0$, with positive powers of the coupling on every remaining factor $p_{j-1}$.

\paragraph{Step 6: products and the probability tail.} We now bound $y_K-y_m$ through \eqref{ch30:eq:bilinear-expansion}, following the second column of \cref{ch30:tab:products}. We write $S_j$ for the bound on $\mathsf X_\alpha^a(s_j)$, $Z_j^-$ and $Z_j^+$ for the bounds on $\mathsf H_\sigma^a(\mathcal Z_j)$ and $\mathsf X_\alpha^a(z_j)$, $R_j$ for the bound on $\mathsf X_\alpha^a(r_j)$ given by \eqref{ch30:eq:signed-radius}, and $U_j$ for the bound in \eqref{ch30:eq:uniform-U}, always using moments of order $2p$ in a product. Up to a fixed factor, the sixteen ordered products $\Duhamel a(v_j,w_j)$, with $v$ indexing rows and $w$ indexing columns, are bounded in $L^p(\mathsf Y_\alpha^a)$ by the entries of
\[
\begin{array}{c|cccc}
 &s&z&r&u\\\hline
 s&F_j&S_jZ_j^-&S_jR_j&S_jU_j\\
 z&S_jZ_j^-&Z_j^+Z_j^-&R_jZ_j^-&U_jZ_j^-\\
 r&R_jS_j&R_jZ_j^-&W_j&R_jU_j\\
 u&U_jS_j&U_jZ_j^-&R_jU_j&U_j^2
\end{array}
\]
Here $F_j=C_pg_3^2[\ell_j^{2\alpha-1}(1+j)+b_{j-1}]$ includes the conditional mean of $\Duhamel a(s_j,s_j)$, and $W_j$ is the bound on $\mathsf Y_\alpha^a(T^{\mathsf{VV}}_{j,j-1}(\widehat\theta_{j-1},\widehat\theta_{j-1}))$ obtained by telescoping as above: the initial term, the centered terms $Z^{\mathsf{VV}}_{j,i}$, and both the classical and the conditional-mean parts of the conditional drifts $e^{\mathsf{VV}}_{j,i}$. The entries with $z$ or $u$ use \eqref{ch30:eq:ordered-product} and H\"older's inequality under $\nu$. The entries $(s,r)$ and $(r,s)$ use \eqref{ch30:eq:mixed-rows}, conditionally on $\mathcal F_{j-1}$, with the predictable background $r_j$, which has the four differences required there and $\mathcal R\le CR_j$. The entry $(r,r)$ is the form $T^{\mathsf{VV}}$, not a difference of uncontrolled forms. Thus every entry is justified in $L^p$. The slowest powers of $\ell_j$ that occur include $2\alpha-1$, $\kappa+2\alpha-3/2$, $\kappa+\alpha+\sigma-1$, and $\sigma+\alpha-1/2$; the entries with $u$ also keep the decay $B^{-\tau j}$. All these exponents are positive. The parts of degree at least three in the fluctuation variables carry an additional factor $\ell_j^{1/2}$ and create no smaller exponent.

For the eight cross terms with $x_{j-1}$, we use \eqref{ch30:eq:mixed-rows} and the bounded norm \eqref{ch30:eq:input-radius} of $x_{j-1}$ at its input mesh for $s$; \eqref{ch30:eq:ordered-product} and $Z_j^-$ for $z$; the forms $T^{\mathsf{UV}}-T^{\mathsf{VV}}$ and $T^{\mathsf{VU}}-T^{\mathsf{VV}}$ of \eqref{ch30:eq:three-forms} for $r$; and \eqref{ch30:eq:ordered-product} with \eqref{ch30:eq:uniform-U} and \eqref{ch30:eq:uniform-first} for $u$. This covers both orders of all four arguments. By \eqref{ch30:eq:sum1} and \eqref{ch30:eq:sum2}, the sums over $j>m$ of these bounds and of the sixteen products are at most $C_p(1+m)^bB^{-\epsilon m}$ for some smaller $\epsilon>0$. The expansion \eqref{ch30:eq:bilinear-expansion} then bounds $\norm{\mathsf Y_\alpha^a(y_K-y_m)}_p$ by the same expression. By Markov's inequality and \eqref{ch30:eq:uniform-first}, we obtain the probability tail, after enlarging $C_z$ to cover the finitely many small indices.
\end{proof}

\section{The initial gauge frame along the flow}\label{ch30:sec:frame}

A based holonomy transforms by conjugation at its basepoint. Two configurations evolved with independent time-dependent gauge transformations can therefore have holonomies with equal traces but very different matrices. The Wilson flow is analyzed in a damped gauge, in which its linear part is the heat equation. The damping gauge transformations solve an ordinary differential equation started at the identity, and the difference of their generators is integrable in time uniformly in the mesh. Hence the holonomy matrices of two configurations that start in the same frame can be compared directly. We use the following form of \cref{ch22:thm:root-matrix-modulus}.

\begin{remark}\label{ch30:thm:root-matrix-modulus}
Fix $R<\infty$, $0<t_-\le t_+\le T$, and finitely many based piecewise $C^1$ loops $\mathsf c_1,\ldots,\mathsf c_k$ with lattice approximations $\mathsf c_{i,a}$ of uniformly bounded physical length. Let $U=e^{aA_0}$ and $U'=e^{aA_0'}$ be two configurations on the same lattice of mesh $a=L/N$, in the reconstruction domain and represented in the same initial vertex and basepoint frame, whose flow data $(x,y)$ and $(x',y')$ on $[0,T]$ have norms $\mathsf X_\alpha^a+\mathsf Y_\alpha^a$ at most $R$. Let $\mathcal D=\mathsf X_\alpha^a(x-x')+\mathsf Y_\alpha^a(y-y')$. By \cref{ch22:thm:root-matrix-modulus}, applied with radius $\max(1,R)$ and input horizon $T$, there exists a flow stability constant $\Lambda_{R,t_-,T}<\infty$ such that
\[
 \sup_{t_-\le t\le t_+}\max_i\bigl\lVert\Hol_{\mathsf c_{i,a}}\Flowlat N_t(U)-\Hol_{\mathsf c_{i,a}}\Flowlat N_t(U')\bigr\rVert_{\mathrm{op}}\le\Lambda_{R,t_-,T}\,\mathcal D,
\]
where $\Flowlat N_t$ is the Wilson flow run for the lattice flow time $4t/a^2$. The constant depends only on $R$, $t_-$, $T$, the loops, the fixed analytic domains, and the margins of the reference neighborhoods of the continuum flow in \cref{ch21:thm:continuum-atlas}, with the dependence described in item~(7) of \cref{ch01:conv:constants}; it is independent of the mesh, the prior depth, and the coupling, and it covers the finitely many meshes that are too coarse for the small-mesh condition of the local theory. Let $T_R$ and $a_R$ be the constants of \cref{ch21:thm:enhanced-local-flow} for radius $\max(1,R)$, and put $h_R=\min(T_R,T)$. After decreasing $a_R$ if necessary, for $a\le a_R$ and $0\le s\le h_R$ the damped potentials $A,A'$ and their damping gauge transformations $k,k'$, with $k(0)=k'(0)=I$, satisfy the following estimates, where $v_a(s)=s+a^2$.
\[
 \norm{D_a(A-A')(s)}_\infty\le C_R\mathcal D\bigl\{v_a(s)^{-(\alpha+1)/2}+v_a(s)^{-\alpha}+v_a(s)^{\kapflow-1/2}\bigr\},
\]
\[
 \norm{k(s,x_0)-k'(s,x_0)}_{\mathrm{op}}\le C\int_0^s\norm{D_a(A-A')(u)}_\infty\,du\le C_R\mathcal D .
\]
The three powers of $v_a(s)$ are integrable at zero uniformly in the mesh, since $(\alpha+1)/2<1$, $\alpha<1$, and $1/2-\kapflow<1$. For $a\le a_*$ and $\mathcal D\le\delta$, with $a_*$ and $\delta$ supplied by \cref{ch22:lem:bounded-input-continuation} with $T_0=T$ and $\tau=t_-$, both flows can use a common reference solution and the same fixed restarts on the later intervals. For other pairs or meshes, the matrix inequality follows from the unitary diameter bound or the finite-dimensional Wilson flow, as in \cref{ch22:thm:root-matrix-modulus}. All matrices are expressed in their initial frames; no conjugation of either matrix is optimized.
\end{remark}

\section{Comparison of linear and quadratic flow data}\label{ch30:sec:paired}

We now compare the flow data of the reconstruction with those of its zero-fluctuation continuation after level $m$. The comparison is exact on the finest lattice: both fields are interpolated by the identity there, and no interpolation error enters at level $K$. The two fields agree at level $m$.

\begin{theorem}\label{ch30:thm:paired-enhancement-return}
Assume the setting of \cref{ch30:def:paired-history}. For every fixed $p\ge1$ and all $K\ge j\ge m\ge0$, under the conditioned Wilson measure $\nu$,
\[
 \bigl\lVert\norm{\widehat\theta_j-\widehat\theta_j^0}_\infty\bigr\rVert_p\le C_p\mathfrak g_j(1+j)^{1/2},\qquad
 \bigl\lVert\norm{\widehat\theta_j}_\infty\bigr\rVert_p\le C_p\bigl\{ra_{\mathrm{map}}^j+\mathfrak g_j(1+j)^{1/2}\bigr\}.
\]
On the finest lattice, writing $\Delta x_j=x_j-x_j^0$, we have
\[
 \Delta x_K=\sum_{j=m+1}^K(d_j-d_j^0),\qquad
 y_K-y_K^0=\sum_{j=m+1}^K\bigl(y_j-y_{j-1}-y_j^0+y_{j-1}^0\bigr).
\]
For each ordered form $T^\omega_{j,i}$ and each quadratic initial form $S_{j,i}$, the pullback \eqref{ch30:eq:pullback} is exact. In particular, with $L_i=DP_i(0)$, the function
\[
 R^\omega_{j,i}(v)=T^\omega_{j,i}(P_iv,P_iv)-T^\omega_{j,i}(L_iv,L_iv)
\]
has degree at least three and, on the working ball,
\[
 \mathsf Y_\alpha^a\bigl(R^\omega_{j,i}(v)-R^\omega_{j,i}(v')\bigr)\le C(1+j)^c\frac{\mathfrak q^{\,j-1-i}}{\ell_i}\bigl(\norm v_\infty+\norm{v'}_\infty\bigr)^2\norm{v-v'}_\infty .
\]
The corresponding estimate for the quadratic initial forms holds in the full initial-array norm $\mathsf H_\sigma^a$. There exist $s>0$ and $c,d<\infty$, independent of $K$, $m$, and $\gamma$, such that for every fixed $p\ge1$,
\[
 \begin{split}
 &\sup_{m\le l\le K}\norm{\mathsf X_\alpha^a(\Delta x_l)}_p+\sum_{j=m+1}^K\bigl\lVert\mathsf H_\sigma^a\bigl(u_j(0)-u_j^{\mathrm{cl},0}(0)\bigr)\bigr\rVert_p\\
 &\qquad\le C_p\bigl[\sqrt\gamma+\gamma(1+\abs{\log\gamma})^d\bigr](1+m)^cB^{-sm},
 \end{split}
\]
\[
 \bigl\lVert\mathsf X_\alpha^a(x_K-x_K^0)+\mathsf Y_\alpha^a(y_K-y_K^0)\bigr\rVert_p\le C_p\sqrt\gamma(1+m)^cB^{-sm}+C_p\gamma(1+\abs{\log\gamma})^d .
\]
Further, for each $\omega$ let
\[
 \mathcal T^\omega_{K,m}=\sum_{j=m+1}^K\bigl\{T^\omega_{j,j-1}(\widehat\theta_{j-1},\widehat\theta_{j-1})-T^\omega_{j,j-1}(\widehat\theta^0_{j-1},\widehat\theta^0_{j-1})\bigr\}.
\]
Then $\norm{\mathsf Y_\alpha^a(\mathcal T^\omega_{K,m})}_p\le C_p[\sqrt\gamma+\gamma(1+\abs{\log\gamma})^d](1+m)^cB^{-sm}$. One may choose $s$ strictly below each of the positive numbers
\[
 \alpha-\tfrac12,\quad\sigma,\quad2\alpha-1,\quad\kappa+\sigma-\tfrac12,\quad\kappa+2\alpha-\tfrac32,\quad2\kappa-1,\quad\kappa+\alpha+\sigma-1,\quad-\frac{\log\mathfrak q}{\log B},
\]
and below the fixed smaller exponents of the product estimates in \cref{ch25:lem:ordered-product-inventory}.
\end{theorem}

\begin{proof}
We first bound the moments of the fields, before any product is formed. We then use \eqref{ch30:eq:cubic-identity} to write the difference of each pulled-back quadratic form along the two reconstructions as a sum of centered terms, classical terms of degree at least three, and conditional means. We record the size of each term, counting the classical part of degree at least three of the predictable term once. Summation over levels then gives the bounds on the predictable term, on the linear heat evolution, and on the three ordered forms. Finally, we bound both orders of every product in \eqref{ch30:eq:bilinear-expansion}, following the third column of \cref{ch30:tab:products}, with H\"older's inequality for higher moments under $\nu$ in place of independence. The only delicate product is that of $\Delta x_{j-1}$ with the classical predictable term, whose sum over levels is not uniformly small in $m$ before it is multiplied by the decaying factor. Throughout, we write $\varrho=a_{\mathrm{map}}$ and $\delta_j=\widehat\theta_j-\widehat\theta_j^0$, and all conditional expectations are for the conditional kernels of $\nu$.

\paragraph{Step 1: moments of the fields.} We define the innovation about the zero-fluctuation value by
\[
 \epsilon_j=\widehat\Phi_j(\widehat\theta_{j-1},g_{j,\cdot}w_j)-P_j(\widehat\theta_{j-1}).
\]
By the coefficient bounds of the reconstruction maps, the Euclidean gradient of each scalar output with respect to the fluctuation variables is at most $C_J\mathfrak g_j$, and there are at most $C_J(nB^j)^3$ such outputs. Applying \cref{ch02:thm:reflecting-concentration} for a fixed incoming field and taking a union bound over the outputs, we obtain
\[
 \Prob\bigl\{\norm{\epsilon_j-\E_{j-1}\epsilon_j}_\infty>C\mathfrak g_j(\sqrt{1+j}+\sqrt u)\bigm|\mathcal F_{j-1}\bigr\}\le Ce^{-u},
\]
where $\E_{j-1}=\E(\cdot\mid\mathcal F_{j-1})$. Integrating the tail, we obtain the bound $C_p\mathfrak g_j\sqrt{1+j}$ in every fixed $L^p$, without a factor of the cutoff. Since $\E_{j-1}\epsilon_j=\ell_jm_j^{\mathrm{ph}}(\widehat\theta_{j-1})$, \eqref{ch30:eq:local-mean} implies that $\norm{\E_{j-1}\epsilon_j}_\infty\le C\mathfrak g_j^2\norm{\widehat\theta_{j-1}}_\infty\le Cr\mathfrak g_j^2$, where in the last inequality we used that the working ball has a fixed radius. The exact recursion, with $\delta_m=0$, is
\[
 \delta_j=P_j(\widehat\theta_{j-1})-P_j(\widehat\theta_{j-1}^0)+\epsilon_j .
\]
The segment between the two inputs lies in the convex working ball. By the Minkowski inequality and the bound on $DP_j$, we have
\[
 \bigl\lVert\norm{\delta_j}_\infty\bigr\rVert_p\le C_p\sum_{i=m+1}^j\varrho^{j-i}\bigl[\mathfrak g_i\sqrt{1+i}+r\mathfrak g_i^2\bigr].
\]
Since $\mathfrak g_i=\mathfrak g_jB^{(j-i)/2}$, the first sum is at most $C_p\mathfrak g_j\sqrt{1+j}/(1-\varrho\sqrt B)$. For the second sum, after division by $\mathfrak g_j$, we use $\mathfrak g_i\le\mathfrak g_{m+1}$ to bound it by $r\mathfrak g_{m+1}/(1-\varrho\sqrt B)$, and $\mathfrak g_{m+1}\le\mathfrak g_1$ is bounded uniformly by the coupling ceiling. This proves the first estimate. The second follows by comparing the reconstruction with the zero-fluctuation continuation from the same coarse field (the case $m=0$), whose norm is at most $r\varrho^j$ by \cref{ch30:lem:zero-white-and-chaining}. By the same argument, for every $i\ge m$ we have
\begin{equation}\label{ch30:eq:paired-field-moments}
 \begin{split}
 \bigl\lVert\norm{\widehat\theta_i}_\infty\bigr\rVert_p+\bigl\lVert\norm{\widehat\theta_i^0}_\infty\bigr\rVert_p&\le C_p\bigl[r\varrho^i+\mathfrak g_i\sqrt{1+i}\bigr],\\
 \bigl\lVert\norm{\delta_i}_\infty\bigr\rVert_p&\le C_p\mathfrak g_i\sqrt{1+i}.
 \end{split}
\end{equation}
For the continuation in the first line we apply $\norm{P_i\cdots P_{m+1}v}_\infty\le\varrho^{i-m}\norm v_\infty$ to the moment at level $m$ just proved, and use $\varrho^{i-m}\mathfrak g_m\le\mathfrak g_i$.

\paragraph{Step 2: exact telescopes and the classical cubic difference.} At level $m$ the two fields and their interpolations coincide, and $I_{a\to a}$ is the identity at the finest level. Subtracting the two finite telescopes proves the two identities for $\Delta x_K$ and $y_K-y_K^0$ in the statement, without an interpolation error at level $m$.

Let $A_{j,i}$ denote any one of $T^{\mathsf{UV}}_{j,i}$, $T^{\mathsf{VU}}_{j,i}$, $T^{\mathsf{VV}}_{j,i}$, or $S_{j,i}$. Its coefficient norm is at most $C(1+j)^cK_{ji}$, where the polynomial factor is needed only for the ordered forms, and the pullback \eqref{ch30:eq:pullback} is exact by the construction in \cref{ch24:thm:ancestor-gram-rows,ch24:thm:full-smoother-return}. Set $P_i=L_i+E_i$, where $E_i$ starts at degree two. By \eqref{ch30:eq:cubic-identity}, we have
\[
 C_{j,i}(v)=A_{j,i}(P_iv,P_iv)-A_{j,i}(L_iv,L_iv)=A_{j,i}(L_iv,E_iv)+A_{j,i}(E_iv,L_iv)+A_{j,i}(E_iv,E_iv).
\]
By the coefficientwise majorant series of \cref{ch12:lem:deterministic-prolongation-reserve}, we have $\norm{E_iv}\le C\norm v^2$, $\norm{DE_i(v)}\le C\norm v$, and $\norm{L_i}\le\varrho$ on the working ball. Applying the product rule to the last identity, we obtain
\begin{equation}\label{ch30:eq:marked-cubic}
 \norm{DC_{j,i}(v)[w]}_{\mathrm{out}}\le C(1+j)^cK_{ji}\norm v_\infty^2\norm w_\infty .
\end{equation}
Here the output norm is $\mathsf Y_\alpha^a$, or, for a quadratic initial form, the initial-array norm $\mathsf H_\sigma^a$ after cardinal interpolation. In the latter case, the coefficient row bound of the quadratic initial form controls the supremum of the initial value, and item (5) of \cref{ch30:lem:calculus} then controls the first differences. Equivalently, in the expansion in homogeneous coefficients one distinguishes one argument, keeps the other two, and sums the remaining degrees inside the fixed radius; the differentiated series converges there, and the constant is therefore independent of the length of the sequence. Integrating \eqref{ch30:eq:marked-cubic} along the segment from $v'$ to $v$ proves the difference estimate in the statement, including first differences. It also proves that $R^\omega_{j,i}=C_{j,i}$ has no quadratic part.

\paragraph{Step 3: decomposition of the pulled-back forms.} We define
\begin{align*}
 Z_{j,i}&=A_{j,i}(\widehat\theta_i,\widehat\theta_i)-\E_{i-1}A_{j,i}(\widehat\theta_i,\widehat\theta_i),\\
 M_{j,i}(v)&=\E\bigl[A_{j,i}\bigl(\widehat\Phi_i(v,g_{i,\cdot}w),\widehat\Phi_i(v,g_{i,\cdot}w)\bigr)\bigm|\widehat\theta_{i-1}=v\bigr]-A_{j,i}(P_iv,P_iv).
\end{align*}
By the splitting of the conditional means in \cref{ch24:thm:ancestor-gram-rows,ch24:thm:full-smoother-return}, we have
\begin{equation}\label{ch30:eq:paired-quantum}
 \norm{M_{j,i}(v)}_{\mathrm{out}}\le C(1+j)^cK_{ji}\bigl[\mathfrak g_i^2\norm v_\infty+\mathfrak g_i^3p_i^3\bigr].
\end{equation}
The classical part of degree three is contained in $C_{j,i}$ and does not appear again in \eqref{ch30:eq:paired-quantum}. The pullback identity \eqref{ch30:eq:pullback} implies that $A_{j,i}(\widehat\theta_i,\widehat\theta_i)-A_{j,i-1}(\widehat\theta_{i-1},\widehat\theta_{i-1})=Z_{j,i}+C_{j,i}(\widehat\theta_{i-1})+M_{j,i}(\widehat\theta_{i-1})$. For the continuation, the same difference equals $C_{j,i}(\widehat\theta^0_{i-1})$ when $i>m$. Summing over $i$, we obtain the identity
\begin{equation}\label{ch30:eq:paired-ancestor}
 \begin{split}
 &A_{j,j-1}(\widehat\theta_{j-1},\widehat\theta_{j-1})-A_{j,j-1}(\widehat\theta_{j-1}^0,\widehat\theta_{j-1}^0)\\
 &\quad=\sum_{i=m+1}^{j-1}\bigl\{Z_{j,i}+C_{j,i}(\widehat\theta_{i-1})-C_{j,i}(\widehat\theta_{i-1}^0)+M_{j,i}(\widehat\theta_{i-1})\bigr\}.
 \end{split}
\end{equation}
The terms at level $m$ cancel identically, since both arguments are $\widehat\theta_m$.

\paragraph{Step 4: sizes of the terms and summation.} We give the quantitative bounds before suppressing positive powers of the mesh. In this proof we set $q_i=1+i+\abs{\log\gamma}$; then $p_i\le Cq_i$ by \cref{ch30:lem:cutoff-logarithms}. Conditionally on the incoming field, the fiber bound in \cref{ch30:thm:uniform-component-maxima} is $C(\varrho\norm{\widehat\theta_{i-1}}_\infty+\mathfrak g_ip_i)$. Taking its outer moments with \eqref{ch30:eq:paired-field-moments}, we obtain the following bounds, up to the factor $C_p(1+j)^c\mathfrak q^{j-1-i}$:
\begin{equation}\label{ch30:eq:paired-sizes}
\begin{array}{c|l}
 \text{term}&\text{bound before the convolution in }\mathfrak q\\\hline
 Z_{j,i}\text{, quadratic initial form}&\sqrt\gamma\,r\ell_i^{\kappa+\sigma-1/2}+\gamma\ell_i^\sigma q_i\\
 Z_{j,i}\text{, ordered form}&\sqrt\gamma\,r\ell_i^{\kappa+2\alpha-3/2}+\gamma\ell_i^{2\alpha-1}q_i\\
 C_{j,i}(\widehat\theta_{i-1})-C_{j,i}(\widehat\theta_{i-1}^0)&\sqrt\gamma\,r^2\ell_i^{2\kappa-1/2}(1+i)^{1/2}+\gamma r\ell_i^\kappa q_i^2+\gamma^{3/2}\ell_i^{1/2}q_i^3\\
 M_{j,i}(\widehat\theta_{i-1})&\gamma r\ell_i^\kappa+\gamma^{3/2}\ell_i^{1/2}q_i^3
\end{array}
\end{equation}
Fixed factors depending on $L$, $n$, $B$, and $r$ are allowed in these bounds. To verify the third line, we use \eqref{ch30:eq:marked-cubic} and H\"older's inequality with moments of order $3p$, which bound the difference by
\[
 \frac{C_p}{\ell_i}\bigl[r\varrho^{i-1}+\mathfrak g_{i-1}\sqrt{1+i}\bigr]^2\mathfrak g_{i-1}\sqrt{1+i}.
\]
Expanding the square and using $\varrho^i=H_0^{-\kappa}\ell_i^\kappa$ and $\mathfrak g_i^2=\gamma\ell_i/L$ gives the listed powers. The first two lines follow by multiplying the conditional fiber bound by $\mathfrak g_i\ell_i^{\sigma-1}$ or by $\mathfrak g_i\ell_i^{2\alpha-2}$, respectively, as in \cref{ch30:thm:uniform-component-maxima}. The last line follows from \eqref{ch30:eq:paired-quantum} and \eqref{ch30:eq:paired-field-moments}. Every power multiplying $\sqrt\gamma$ is free of $\abs{\log\gamma}$, and every term that contains this logarithm has coupling order at least $\gamma$ and a strictly positive power of the mesh.

We apply \eqref{ch30:eq:paired-ancestor} to the quadratic initial term of $u_j(0)-u_j^{\mathrm{cl},0}(0)$. The remaining classical part of this difference is $V_j(\widehat\theta_{j-1})-V_j(\widehat\theta_{j-1}^0)$, whose bound by \eqref{ch30:eq:local-cubic} is the third line of \eqref{ch30:eq:paired-sizes} without the factor $\mathfrak q^{j-1-i}$. The remaining mean is $I_{\ell_j\to a}m_j^{\mathrm{ph}}(\widehat\theta_{j-1})$, which by \eqref{ch30:eq:local-mean} and \eqref{ch30:eq:paired-field-moments} is at most $C_p[\gamma r\ell_{j-1}^\kappa+\gamma^{3/2}\ell_{j-1}^{1/2}\sqrt{1+j}]$. All these bounds hold in the initial-array norm $\mathsf H_\sigma^a$; for the centered quadratic initial terms, the first-difference part was proved by heat splitting in \cref{ch30:thm:uniform-component-maxima}. By \eqref{ch30:eq:sum1} and \eqref{ch30:eq:sum2}, we obtain, for some $s_0>0$,
\begin{equation}\label{ch30:eq:paired-U}
 \sum_{j=m+1}^K\bigl\lVert\mathsf H_\sigma^a\bigl(u_j(0)-u_j^{\mathrm{cl},0}(0)\bigr)\bigr\rVert_p\le C_p\bigl[\sqrt\gamma+\gamma(1+\abs{\log\gamma})^d\bigr](1+m)^cB^{-s_0m}.
\end{equation}
This bounds the predictable term in the norm of its initial value, which is stronger than a bound in $\mathsf X_\alpha^a$.

For the linear heat evolution, the difference of the increments splits exactly as
\[
 d_j-d_j^0=s_j+z_j+(r_j-r_j^0)+(u_j-u_j^{\mathrm{cl},0}).
\]
The bounds \eqref{ch30:eq:signed-radius} and \eqref{ch30:eq:paired-field-moments} imply that
\[
 \norm{\mathsf X_\alpha^a(r_j-r_j^0)}_p\le C_p\sqrt\gamma(1+j)^{1/2}\ell_{j-1}^{\alpha-1/2}.
\]
The centered linear term has the same leading power by \cref{ch30:thm:uniform-component-maxima}, and the centered nonlinear heat term contributes $C_p[\gamma\ell_j^\alpha(1+j)+\gamma^{3/2}\ell_j^{1/2}p_j^3]$. The last part is bounded by \eqref{ch30:eq:paired-U} and the inequality $\mathsf X_\alpha^a(P_\cdot^af)\le C\mathsf H_\sigma^a(f)$. Thus
\begin{equation}\label{ch30:eq:paired-X}
 \Bigl\lVert\sup_{m\le l\le K}\mathsf X_\alpha^a(\Delta x_l)\Bigr\rVert_p\le C_p\bigl[\sqrt\gamma+\gamma(1+\abs{\log\gamma})^d\bigr](1+m)^cB^{-s_0m}.
\end{equation}
By the triangle inequality, this bound holds with the supremum inside the expectation, and the sum over $j$ of the $L^p(\mathsf X_\alpha^a)$ norms of each of the four parts of $d_j-d_j^0$ is bounded by the same right side.

Applying \eqref{ch30:eq:paired-ancestor} to each of the three ordered forms and using \eqref{ch30:eq:paired-sizes}, we obtain
\begin{equation}\label{ch30:eq:paired-three}
 \begin{split}
 &\sum_{j=m+1}^K\Bigl\lVert\mathsf Y_\alpha^a\bigl(T^\omega_{j,j-1}(\widehat\theta_{j-1},\widehat\theta_{j-1})-T^\omega_{j,j-1}(\widehat\theta_{j-1}^0,\widehat\theta_{j-1}^0)\bigr)\Bigr\rVert_p\\
 &\qquad\le C_p\bigl[\sqrt\gamma+\gamma(1+\abs{\log\gamma})^d\bigr](1+m)^cB^{-s_0m},
 \end{split}
\end{equation}
separately for $\omega=\mathsf{UV},\mathsf{VU},\mathsf{VV}$, with all conditional means included. We choose $s_0$ below the positive exponents listed in the statement and below the smaller exponents of the product estimates cited there. The other exponents in \eqref{ch30:eq:paired-sizes}, such as $2\kappa-1/2$ and $\kappa$, are positive and are accommodated by reducing $s_0$ further if necessary. The constants of all geometric sums depend on these fixed positive gaps, not on $m$.

\paragraph{Step 5: the cross products with the predictable term.} There are two such products in each order. For the one containing $u_j-u_j^{\mathrm{cl},0}$, we use \eqref{ch30:eq:ordered-product}, H\"older's inequality, \eqref{ch30:eq:uniform-first}, and \eqref{ch30:eq:paired-U}; its summed norm is at most a fixed multiple of the right side of \eqref{ch30:eq:paired-U}. For the other one, the continuation satisfies the deterministic bound
\begin{equation}\label{ch30:eq:dangerous-smoother}
 \sum_{j>m}\mathsf H_\sigma^a\bigl(u_j^{\mathrm{cl},0}(0)\bigr)\le\frac{C\norm{\widehat\theta_m}_\infty^2}{\ell_m}\le C\bigl[r^2\ell_m^{2\kappa-1}+\gamma p_m^2\bigr],
\end{equation}
given its input at level $m$. The first inequality sums the quadratic series of the zero-fluctuation maps with ratio $B\varrho^2=\mathfrak q$, and the second uses \eqref{ch30:eq:support-cap}. At $m=0$ the last expression may be replaced by the constant $Cr^2/H_0$. The right side is not bounded uniformly in $m$ at fixed $\gamma$, because of the term $\gamma p_m^2$. We therefore multiply \eqref{ch30:eq:dangerous-smoother} by \eqref{ch30:eq:paired-X}, using \eqref{ch30:eq:ordered-product}, before absorbing anything. The resulting term of order larger than $\gamma$ is at most
\[
 C_p\bigl[\gamma^{3/2}p_m^2+\gamma^2p_m^2(1+\abs{\log\gamma})^d\bigr](1+m)^cB^{-s_0m}.
\]
Since $p_m\le C(1+m)(1+\abs{\log\gamma})$, its additional polynomial in $m$ is absorbed by $B^{-(s_0-s)m}$ for any fixed $0<s<s_0$, and after enlarging $d$ the term has coupling order at least $\gamma$. The deterministic part $r^2\ell_m^{2\kappa-1}$ of \eqref{ch30:eq:dangerous-smoother} keeps the positive power $2\kappa-1$. This bounds both orders of the other cross product with the predictable term. In particular $\gamma p_m^2$ is never bounded uniformly in $m$ before its decaying factor has been restored.

\paragraph{Step 6: the remaining products.} We follow the third column of \cref{ch30:tab:products}. Each term is a difference from the zero-fluctuation counterpart, which is zero whenever $s$ or $z$ occurs, and the factor $(1+j)^c$ is suppressed in this step.
\begin{itemize}
\item $(s,s)$: the centered part is at most $C_p\gamma\ell_j^{2\alpha-1}(1+j)$, and the conditional mean is at most $C_p\gamma[r\varrho^{j-1}+\mathfrak g_{j-1}\sqrt{1+j}]$, by \cref{ch30:thm:uniform-component-maxima} with the field moments \eqref{ch30:eq:paired-field-moments}.
\item $(s,z)$, $(z,s)$, $(z,z)$: the inequality \eqref{ch30:eq:ordered-product} and H\"older's inequality under $\nu$ give the products of the $2p$-moment bounds $S_jZ_j^-$ or $Z_j^+Z_j^-$ of \cref{ch30:thm:uniform-component-maxima}. Their coupling orders are at least $\gamma^{3/2}$ or $\gamma^2$, and their powers of $\ell_j$ include $\beta+\sigma>0$ and $\alpha+\sigma>0$. The factors of higher degree carry an additional $\ell_j^{1/2}$.
\item $(s,r)$, $(r,s)$: conditionally on $\mathcal F_{j-1}$ we use the two mixed linear rows with the predictable background $r_j$. Its background bound has moments $C_p[r\ell_{j-1}^{\kappa+\alpha-1}+\sqrt\gamma\ell_{j-1}^{\alpha-1/2}\sqrt{1+j}]$. The resulting powers are $\sqrt\gamma\,r\ell_j^{\kappa+2\alpha-3/2}$ and $\gamma\ell_j^{2\alpha-1}$, each with a fixed polynomial factor.
\item $(z,r)$, $(r,z)$: we put the norm $\mathsf H_\sigma^a$ of the initial value of $z_j$ in \eqref{ch30:eq:ordered-product} and use the moment bound for $r_j$ just stated. The leading term is $\gamma r\ell_j^{\kappa+\alpha+\sigma-1}$; the rest has order at least $\gamma^{3/2}$ and the power $\alpha+\sigma-1/2>0$.
\item $(r,r)$: this is the difference of $T^{\mathsf{VV}}$ in \eqref{ch30:eq:paired-three}, including its classical and conditional-mean parts.
\item The seven pairs containing $u$: we use \eqref{ch30:eq:polarization} and the identity with both arguments interchanged; for $(u,u)$ this gives $\Duhamel a(u,u-u^{\mathrm{cl},0})+\Duhamel a(u-u^{\mathrm{cl},0},u^{\mathrm{cl},0})$. The individual norms of $s_j$, $z_j$, $r_j$, and $u_j$ have bounded moments of order $2p$ by \cref{ch30:thm:uniform-component-maxima}, and the sums of the moments of the differences $v-v^0$ are bounded by the statement following \eqref{ch30:eq:paired-X}. We use \eqref{ch30:eq:paired-U} for the first term of \eqref{ch30:eq:polarization}, and \eqref{ch30:eq:dangerous-smoother} with the decaying factor of \eqref{ch30:eq:paired-X} for the second, as in Step 5.
\end{itemize}
There are also eight cross terms with $x_{j-1}$. Those with $s$ are bounded by \eqref{ch30:eq:mixed-rows}, the bounded moments of the norm \eqref{ch30:eq:input-radius} of $x_{j-1}$, and $\sqrt\gamma\ell_j^\beta$. Those with $z$ use the norm $\mathsf H_\sigma^a$ of the initial value of $z_j$ and $\mathsf X_\alpha^a(x_{j-1})$; they have order at least $\gamma$ and a positive power of the mesh. For those with $r$, the two exact identities $T^{\mathsf{UV}}-T^{\mathsf{VV}}$ and $T^{\mathsf{VU}}-T^{\mathsf{VV}}$ of \eqref{ch30:eq:three-forms} reduce the differences to \eqref{ch30:eq:paired-three}. For the two orders with $u$ we use the identity
\[
 \Duhamel a(x_{j-1},u_j)-\Duhamel a(x_{j-1}^0,u_j^{\mathrm{cl},0})=\Duhamel a(x_{j-1},u_j-u_j^{\mathrm{cl},0})+\Duhamel a(\Delta x_{j-1},u_j^{\mathrm{cl},0})
\]
and its reversed order, which were bounded in Step 5. None of these terms requires a bilinear estimate of two rough heat paths in the norm $\mathsf X_\alpha^a$; the products of $z_j$ with $r_j$ use only the initial-array norm of the centered nonlinear heat term, the norm of the signed defect, and \eqref{ch30:eq:ordered-product}.

By bilinearity, $y_K-y_K^0$ is the sum over $m<j\le K$ of these differences, and we apply the Minkowski inequality to this finite sum. The terms of order $\sqrt\gamma$ listed above keep a positive power of the mesh and contain no logarithm of the coupling; their sum is at most $C_p\sqrt\gamma(1+m)^cB^{-sm}$. All terms containing a logarithm of the coupling have order at least $\gamma$, and the geometric sums above bound them by $C_p\gamma(1+\abs{\log\gamma})^d$, where dropping a remaining decaying factor only weakens the bound. Together with \eqref{ch30:eq:paired-X}, this proves the final estimate of the theorem, and \eqref{ch30:eq:paired-U}, \eqref{ch30:eq:paired-X}, and \eqref{ch30:eq:paired-three} prove the other estimates. Each application of H\"older's inequality used higher fixed moments under the same measure; for a final moment $p$ it suffices to use moments up to order $6p$, since a cubic difference has three factors and a product has two. These moments were proved in \cref{ch30:thm:uniform-component-maxima} and in Step 1. The exponents and all constants are fixed before $\gamma$, and they are independent of $K$, $m$, and the prior depths.
\end{proof}

\section{Holonomy comparison at the weak-coupling scale}\label{ch30:sec:transport}

We now transfer the comparison of flow data to the holonomy matrices of the flowed configurations. For a pair $\mathcal E=(x,y)$ of heat paths on the lattice of mesh $a$ we write $\norm{\mathcal E}_{\mathrm{fl}}=\mathsf X_\alpha^a(x)+\mathsf Y_\alpha^a(y)$ for the flow-data norm of \cref{ch21:def:two-grade-datum}, with the fixed mesh $a$ suppressed, and we abbreviate $\mathscr L_\gamma=1+\abs{\log\gamma}$.

\begin{theorem}\label{ch30:thm:scaled-matrix-tail}
For the triples of \cref{ch30:def:paired-history}, let $D_{K,m}=\max_i\norm{\mathcal H_i^K-\Xi_{m,i}^K}_{\mathrm{op}}$. There exist $C,c,\epsilon,d>0$ and, for every fixed $p\ge1$, a constant $C_p<\infty$, all independent of $K\ge m\ge0$ and $0<\gamma\le\gamma_0$, such that
\[
 \E_\nu\min(1,D_{K,m})^2\le C\gamma\delta_m+C\gamma^2\mathscr L_\gamma^{2d},\qquad\delta_m=(1+m)^cB^{-\epsilon m},
\]
\[
 \E_\nu\min(1,D_{K,m})^p\le C_p\gamma^{p/2}.
\]
For every fixed $m$, the second term in the first bound is $o(\gamma)$ as $\gamma\to0$, uniformly in $K$.
\end{theorem}

In particular the moments of order at most eight used in \cref{ch31:chapter} have constants independent of $m$. The estimates hold under the conditioned measure, whose coarse field ranges over neighborhoods of all flat connections, regular and central.

\begin{proof}
Let $\mathcal E=(x_K,y_K)$, let $\mathcal E_m^0=(x_K^0,y_K^0)$ be the flow data of the zero-fluctuation continuation after level $m$, and let $\mathcal E_{\mathrm{cl}}$ be the flow data of the zero-fluctuation continuation from the same coarse field, that is, the case $m=0$. All three live on the finest lattice. By \cref{ch30:lem:zero-white-and-chaining}, $\norm{\mathcal E_{\mathrm{cl}}}_{\mathrm{fl}}\le R_{\mathrm{cl}}$ deterministically for every coarse field in the reconstruction domain, including every flat coarse field.

By \cref{ch30:thm:paired-enhancement-return}, for every fixed $p$ we have
\begin{equation}\label{ch30:eq:enh-natural}
 \bigl\lVert\norm{\mathcal E-\mathcal E_m^0}_{\mathrm{fl}}\bigr\rVert_p\le C_p\sqrt\gamma(1+m)^cB^{-sm}+C_p\gamma\mathscr L_\gamma^d.
\end{equation}
The function $\gamma^{1/2}\mathscr L_\gamma^d$ is bounded on $(0,\gamma_0]$ by the calculation in the proof of \cref{ch30:lem:cutoff-logarithms}, and $\sup_m(1+m)^cB^{-sm}<\infty$ by \eqref{ch30:eq:sum1}. Thus the right side of \eqref{ch30:eq:enh-natural} is at most $C_p\sqrt\gamma$, uniformly in $m$. Its case $m=0$ bounds $\mathcal E-\mathcal E_{\mathrm{cl}}$ by the same quantity, and the triangle inequality then bounds $\mathcal E_m^0-\mathcal E_{\mathrm{cl}}$ by $C_p\sqrt\gamma$ as well.

Let $R=R_{\mathrm{cl}}+2$. For any real $q\ge1$, the preceding bounds at moment $2q$ and Markov's inequality imply that
\begin{equation}\label{ch30:eq:radius-payment}
 \nu\bigl\{\norm{\mathcal E}_{\mathrm{fl}}>R\text{ or }\norm{\mathcal E_m^0}_{\mathrm{fl}}>R\bigr\}\le C_q\gamma^q .
\end{equation}
This bound holds for each $m$ with the same constant; there is no union over $m$. On the complementary event we apply \cref{ch30:thm:root-matrix-modulus} with $t_-=t_+=\theta L^2$ to the configurations $\exp\widehat\theta_K$ and $\exp\widehat\theta_K^0$. They have the common initial frame by construction, and their difference of flow data is exactly the one in \eqref{ch30:eq:enh-natural}. Hence
\[
 D_{K,m}\le\Lambda_{R,\theta L^2,T}\norm{\mathcal E-\mathcal E_m^0}_{\mathrm{fl}}
\]
on that event. On the exceptional event we use $\min(1,D_{K,m})\le1$. Squaring \eqref{ch30:eq:enh-natural}, using $(u+v)^2\le2u^2+2v^2$, and taking $q=2$ in \eqref{ch30:eq:radius-payment}, we obtain
\[
 \E_\nu\min(1,D_{K,m})^2\le C\gamma(1+m)^{2c}B^{-2sm}+C\gamma^2\mathscr L_\gamma^{2d}+C\gamma^2 .
\]
After increasing $d$ to a positive value if necessary, the last term is absorbed into the second, and relabeling $2c$ and $2s$ as $c$ and $\epsilon$ gives the first assertion. For a fixed $p\ge1$ we use $(u+v)^p\le2^{p-1}(u^p+v^p)$, choose $q\ge\max(1,p/2)$ in \eqref{ch30:eq:radius-payment}, and use the bound $C_p\sqrt\gamma$ on the right side of \eqref{ch30:eq:enh-natural}; this gives $\E_\nu\min(1,D_{K,m})^p\le C_p\gamma^{p/2}$. The stability estimate of \cref{ch30:thm:root-matrix-modulus} covers the finitely many coarse meshes; no further event depending on the mesh has been discarded. Finally $\gamma\mathscr L_\gamma^{2d}\to0$, again because $e^{-v}(1+v)^{2d}\to0$ as $v=\abs{\log\gamma}\to\infty$. Thus the second term in the bound on the mean square is $o(\gamma)$ uniformly in $K$ for every fixed $m$; in fact its constant is independent of $m$.
\end{proof}

The next theorem gives the same comparison for every prescribed coarse field, uniformly over a time interval. It is used in \cref{ch32:chapter}, where the conditional estimate is multiplied by the small probability of a neighborhood of a central triple.

\begin{theorem}\label{ch30:thm:terminal-frozen-matrix-tail}
Fix the data of \cref{ch30:def:paired-history} and $0<\tau\le T<\infty$, with the same three coordinate cycles. For each $K\ge0$ and every coarse field $v=e^{\theta_0}$ in the reconstruction domain with $\norm{\theta_0}_\infty\le r$, define the probability
\[
 \mathbb Q_v^K(dw_1\cdots dw_K)=\prod_{j=1}^Kk_j^K(\theta_{j-1},dw_j),\qquad\theta_j=\widehat\Phi_j(\theta_{j-1},g_{j,\cdot}w_j),
\]
as an iterated integral: $w_1$ has the law $k_1^K(\theta_0,\cdot)$, and given $w_1,\ldots,w_{j-1}$ the vector $w_j$ has the law $k_j^K(\theta_{j-1},\cdot)$. Here $k_j^K$ are the conditional fluctuation kernels of \cref{ch12:thm:white-kernel-limit,ch12:lem:backward-law} at prior depth $J(K-j)$, written in the gauge of the reconstruction maps of \cref{ch12:thm:replacement-family}; for $K=0$ the product is the unit point mass. Let $\theta_j^0=P_j\cdots P_1\theta_0$, and let $\mathcal H^K_t$ and $\mathcal H^K_{0,t}(v)$ be the based holonomy triples of $\Flowlat N_t(\exp\theta_K)$ and $\Flowlat N_t(\exp\theta_K^0)$, in their common initial frame. Set
\[
 d_{K,[\tau,T]}=\min\Bigl(1,\sup_{\tau\le t\le T}\max_i\norm{\mathcal H_{t,i}^K-\mathcal H_{0,t,i}^K(v)}_{\mathrm{op}}\Bigr).
\]
There exists $\gamma_W\in(0,\gamma_0]$, independent of $K$ and $v$, such that for every fixed $p\ge1$ there exists $C_{p,\tau,T}<\infty$ with
\[
 \sup_{K\ge0}\sup_v\E_{\mathbb Q_v^K}d_{K,[\tau,T]}^p\le C_{p,\tau,T}\gamma^{p/2}\qquad(0<\gamma\le\gamma_W).
\]
\end{theorem}

The constants depend in addition on $p$, $\tau$, $T$, and the loops, but not on the coarse field, which ranges over the set of initial fields specified in the theorem, including every flat coarse field. The ceiling $\gamma_W$ is chosen before the moment order. The theorem is a statement about the probability $\mathbb Q_v^K$ itself, and it does not follow by conditioning \cref{ch30:thm:scaled-matrix-tail} on the coarse field, which would only give a statement for almost every coarse field under the coarse marginal of $\nu$.

\begin{proof}
Given the coarse field, the conditioned Wilson measure has the same conditional structure as $\mathbb Q_v^K$. We first construct $\mathbb Q_v^K$ for every $v$ and check that all conditional estimates of \cref{ch30:thm:uniform-component-maxima} hold under it. The proof of \cref{ch30:thm:paired-enhancement-return} then applies with $m=0$ and a deterministic coarse field; we repeat its steps in this setting, since the averaged statement cannot be quoted. The only change is that the sum of the classical predictable terms is now bounded by a deterministic constant. Finally we localize to a fixed ball of flow data and apply the matrix stability over the whole interval $[\tau,T]$.

\paragraph{Step 1: construction and coupling ceiling.} The initial fields in the statement satisfy $\norm{\theta_0}_\infty\le r$. The kernel formula of \cref{ch12:thm:white-kernel-limit} extends continuously to this closed ball: its product with the fluctuation cutoff domain lies strictly inside the common analytic domains, and its positive normalizer is the integral of a bounded positive density. The gauge change of \cref{ch12:thm:replacement-family} changes neither this density nor its product of balls. By item~(2) of \cref{ch12:thm:replacement-family}, with the closed-product image conditions verified in its proof, the reconstruction maps this product into $B_r$. Inductively, every later incoming field lies in $B_r$, and \cref{ch12:thm:white-kernel-limit} gives each successive kernel. Iterated integration therefore defines $\mathbb Q_v^K$, including at initial fields to which the coarse marginal of $\nu$ assigns no mass. By the amplitude bound in \cref{ch12:lem:backward-law}, all intermediate fields also stay in the working ball, and
\[
 \norm{\theta_j}_\infty\le C\{r\varrho^j+\mathfrak g_jp_j\},\qquad p_j\le C(1+j+\abs{\log\gamma}).
\]
We reduce $\gamma_W$ so that the Hessian lower bound and the bounds on the conditional means of the kernels hold at all these fields. This is possible because $t_j\le t_1=\sqrt{\gamma/(Mn)}$ and $t^{a'}\log^{b'}(1/t)\to0$ as $t\to0$ for $a'>0$. The hierarchy and the cutoffs of the fluctuation variables are not changed.

\paragraph{Step 2: transfer of conditional estimates.} Let $\mathcal F_j=\sigma(w_1,\ldots,w_j)$ on this probability space; the coarse field $v$ is deterministic. Given $\mathcal F_{j-1}$, the law of the next vector is exactly $k_j^K(\theta_{j-1},\cdot)$. Thus every estimate of \cref{ch30:thm:uniform-component-maxima} for a fixed incoming field holds here with the same constants. Explicitly, if $\E(\abs A^q\mid\mathcal F_{i-1})\le C_q^qb(\theta_{i-1})^q$ is one of those estimates, then the tower property implies that
\begin{equation}\label{ch30:eq:tower}
 \norm A_{L^q(\mathbb Q_v^K)}\le C_q\norm{b(\theta_{i-1})}_{L^q(\mathbb Q_v^K)} .
\end{equation}
No coarse marginal enters this inequality.

\paragraph{Step 3: moments of the fields.} We write $\delta_j=\theta_j-\theta_j^0$ and $\epsilon_j=\widehat\Phi_j(\theta_{j-1},g_{j,\cdot}w_j)-P_j\theta_{j-1}$. The bound on the gradient in the fluctuation variables and \cref{ch02:thm:reflecting-concentration}, applied for a fixed incoming field to the at most $C_J(nB^j)^3$ scalar outputs, imply that
\[
 \bigl\lVert\norm{\epsilon_j-\E(\epsilon_j\mid\mathcal F_{j-1})}_\infty\bigr\rVert_{L^q(\cdot\mid\mathcal F_{j-1})}\le C_q\mathfrak g_j\sqrt{1+j}.
\]
The conditional mean is bounded by \eqref{ch30:eq:local-mean}: $\norm{\E(\epsilon_j\mid\mathcal F_{j-1})}_\infty\le Cr\mathfrak g_j^2$. Since the segment between the two incoming fields lies in the convex working ball, we have
\[
 \bigl\lVert\norm{\delta_j}_\infty\bigr\rVert_q\le\varrho\bigl\lVert\norm{\delta_{j-1}}_\infty\bigr\rVert_q+C_q\mathfrak g_j\sqrt{1+j}+Cr\mathfrak g_j^2 .
\]
We start at $\delta_0=0$ and sum, using $\mathfrak g_i=\mathfrak g_jB^{(j-i)/2}$, $\varrho\sqrt B<1$, and, for the quadratic term, $\mathfrak g_i^2\le\mathfrak g_1\mathfrak g_i$. For every fixed $q<\infty$ we obtain
\begin{equation}\label{ch30:eq:terminal-field-moments}
 \bigl\lVert\norm{\delta_j}_\infty\bigr\rVert_q\le C_q\mathfrak g_j\sqrt{1+j},\qquad
 \bigl\lVert\norm{\theta_j}_\infty\bigr\rVert_q+\norm{\theta_j^0}_\infty\le C_q\{r\varrho^j+\mathfrak g_j\sqrt{1+j}\}.
\end{equation}
The continuation is deterministic and $\norm{\theta_j^0}_\infty\le r\varrho^j$.

\paragraph{Step 4: the pulled-back forms.} Let $A_{j,i}$ be the quadratic initial form $S_{j,i}$ or one of the three ordered forms $T^\omega_{j,i}$, and recall $K_{ji}=\mathfrak q^{j-1-i}/\ell_i$; fixed polynomial factors in $1+j$ are allowed below. With $L_i=DP_i(0)$, we define
\[
 \begin{split}
 Z_{j,i}&=A_{j,i}(\theta_i,\theta_i)-\E\bigl[A_{j,i}(\theta_i,\theta_i)\bigm|\mathcal F_{i-1}\bigr],\\
 C_{j,i}(u)&=A_{j,i}(P_iu,P_iu)-A_{j,i}(L_iu,L_iu),\\
 M_{j,i}(u)&=\E_{k_i^K(u,\cdot)}A_{j,i}(\theta_i,\theta_i)-A_{j,i}(P_iu,P_iu),
 \end{split}
\]
where in the last line $\theta_i=\widehat\Phi_i(u,g_{i,\cdot}w_i)$ with $w_i$ distributed according to $k_i^K(u,\cdot)$. By the difference estimate of \cref{ch30:thm:paired-enhancement-return}, which follows from \eqref{ch30:eq:marked-cubic}, we have
\[
 \norm{C_{j,i}(u)-C_{j,i}(u')}_{\mathrm{out}}\le C(1+j)^cK_{ji}(\norm u_\infty+\norm{u'}_\infty)^2\norm{u-u'}_\infty .
\]
By the splitting into classical and conditional-mean parts in \cref{ch24:thm:ancestor-gram-rows,ch24:thm:full-smoother-return}, we have
\begin{equation}\label{ch30:eq:terminal-quantum}
 \norm{M_{j,i}(u)}_{\mathrm{out}}\le C(1+j)^cK_{ji}\bigl(\mathfrak g_i^2\norm u_\infty+\mathfrak g_i^3p_i^3\bigr).
\end{equation}
Here the output of the quadratic initial form uses the initial-array norm $\mathsf H_\sigma^a$ and the ordered outputs use the norm $\mathsf Y_\alpha^a$; there is no classical cubic term in $M_{j,i}$. As in Step 3 of the proof of \cref{ch30:thm:paired-enhancement-return}, the exact pullback telescopes to
\begin{equation}\label{ch30:eq:terminal-ancestor}
 A_{j,j-1}(\theta_{j-1},\theta_{j-1})-A_{j,j-1}(\theta_{j-1}^0,\theta_{j-1}^0)=\sum_{i=1}^{j-1}\bigl\{Z_{j,i}+C_{j,i}(\theta_{i-1})-C_{j,i}(\theta_{i-1}^0)+M_{j,i}(\theta_{i-1})\bigr\}.
\end{equation}
The term at level zero cancels because both starting fields are $\theta_0$.

\paragraph{Step 5: sizes and summation.} As before, let $q_i=1+i+\abs{\log\gamma}$. Applying \eqref{ch30:eq:tower}, \eqref{ch30:eq:terminal-field-moments}, the conditional fiber bound $b_i(u)=C_J(\varrho\norm u_\infty+\mathfrak g_ip_i)$, and H\"older's inequality under $\mathbb Q_v^K$, we find that the four bounds of \eqref{ch30:eq:paired-sizes} hold in $L^q(\mathbb Q_v^K)$, up to the factor $C_q(1+j)^c\mathfrak q^{j-1-i}$, for $Z_{j,i}$ (for the quadratic initial form and each ordered form), for $C_{j,i}(\theta_{i-1})-C_{j,i}(\theta^0_{i-1})$, and for $M_{j,i}(\theta_{i-1})$. The verification is the one given after \eqref{ch30:eq:paired-sizes}. For example, at moment $3q$ the difference of the classical terms is at most $C_q\ell_i^{-1}[r\varrho^{i-1}+\mathfrak g_{i-1}\sqrt{1+i}]^2\mathfrak g_{i-1}\sqrt{1+i}$; the bounds on $Z_{j,i}$ follow from the conditional bounds $\mathfrak g_ib_i\ell_i^{\sigma-1}$ and $\mathfrak g_ib_i\ell_i^{2\alpha-2}$; and the bound on $M_{j,i}$ is \eqref{ch30:eq:terminal-quantum}.

Since all the exponents of the mesh are positive, the geometric sums of \cref{ch30:lem:calculus} sum \eqref{ch30:eq:terminal-ancestor} separately for the quadratic initial form and for each of the ordered forms. The remaining local terms of the predictable part are the classical cubic term and the conditional mean of \eqref{ch30:eq:local-cubic} and \eqref{ch30:eq:local-mean}, which are bounded by the third and fourth lines of \eqref{ch30:eq:paired-sizes}. The first differences in the initial-array norm are controlled by \cref{ch24:thm:full-smoother-return}, including for $t\le a^2$. We obtain
\begin{equation}\label{ch30:eq:terminal-sum}
 \sum_j\bigl\lVert\mathsf H_\sigma^a\bigl(u_j(0)-u_j^{\mathrm{cl},0}(0)\bigr)\bigr\rVert_q+\sum_j\norm{\mathsf X_\alpha^a(d_j-d_j^0)}_q+\sum_{j,\omega}\norm{\mathsf Y_\alpha^a(\Delta T^\omega_j)}_q\le C_q\bigl[\sqrt\gamma+\gamma\mathscr L_\gamma^d\bigr],
\end{equation}
where $\Delta T^\omega_j$ is the left side of \eqref{ch30:eq:terminal-ancestor} for the form $T^\omega$, and every sum runs over $1\le j\le K$. For the linear heat evolution, the bound on $s_j$ is $C_q\sqrt\gamma\ell_j^{\alpha-1/2}\sqrt{1+j}$, the bound on $z_j$ is $C_q(\gamma\ell_j^\alpha(1+j)+\gamma^{3/2}\ell_j^{1/2}p_j^3)$, the bound on $r_j-r_j^0$ follows from \eqref{ch30:eq:signed-radius} and \eqref{ch30:eq:terminal-field-moments}, and the inequality $\mathsf X_\alpha^a(P_\cdot^af)\le C\mathsf H_\sigma^a(f)$ bounds $u_j-u_j^{\mathrm{cl},0}$. Since these are the four parts of $d_j-d_j^0$, \eqref{ch30:eq:terminal-sum} also bounds $\norm{\sup_j\mathsf X_\alpha^a(x_j-x_j^0)}_q$.

\paragraph{Step 6: products.} We use only the pointwise ordered inequality \eqref{ch30:eq:ordered-product}; the averaged conclusions at fixed coupling of \cref{ch25:lem:ordered-product-inventory} are not needed. We denote the $q$-moment bounds by
\[
 \begin{split}
 S_j&=C_q\sqrt\gamma\ell_j^{\alpha-1/2}\sqrt{1+j},\\
 Z_j^-&=C_q(\gamma\ell_j^\sigma(1+j)+\gamma^{3/2}\ell_j^{1/2}p_j^3),\\
 Z_j^+&=C_q(\gamma\ell_j^\alpha(1+j)+\gamma^{3/2}\ell_j^{1/2}p_j^3),\\
 R_j&=C_q(r\ell_{j-1}^{\kappa+\alpha-1}+\sqrt\gamma\ell_{j-1}^{\alpha-1/2}\sqrt{1+j}),
 \end{split}
\]
and use moments of order $2q$ in products. The norms $\mathsf H_\sigma^a(u_j(0))$ and the norms \eqref{ch30:eq:input-radius} of $x_{j-1}$ at its input mesh have uniformly bounded moments. This follows from the same estimates for the quadratic initial terms without subtraction, after adding the deterministic initial term and the classical cubic term, whose powers of the mesh are $2\kappa-1>0$ and $3\kappa-1>0$, besides the positive powers already listed. The initial cardinal field costs only $C_{H_0}r$. The sixteen ordered differences $\Duhamel a(v_j,w_j)-\Duhamel a(v_j^0,w_j^0)$ and the eight cross terms are then estimated as in Step 6 of the proof of \cref{ch30:thm:paired-enhancement-return}, following the third column of \cref{ch30:tab:products}, with the following bounds.
\begin{itemize}
\item $(s,s)$: the centered part is at most $C_q\gamma\ell_j^{2\alpha-1}(1+j)$ and the conditional mean at most $C_q\gamma[r\varrho^{j-1}+\mathfrak g_{j-1}\sqrt{1+j}]$, by \cref{ch30:thm:uniform-component-maxima}.
\item $(s,z)$, $(z,s)$, $(z,z)$: respectively $CS_jZ_j^-$, $CS_jZ_j^-$, and $CZ_j^+Z_j^-$, by \eqref{ch30:eq:ordered-product} and H\"older's inequality under $\mathbb Q_v^K$.
\item $(s,r)$, $(r,s)$: $CS_jR_j$, by the conditional mixed linear rows of \cref{ch30:thm:uniform-component-maxima}; the powers are $\kappa+2\alpha-3/2$ and $2\alpha-1$.
\item $(z,r)$, $(r,z)$: $CZ_j^-R_j$ in each order, using the initial-array norm of the centered nonlinear heat term. The leading powers include $\kappa+\alpha+\sigma-1$ and $\alpha+\sigma-1/2$.
\item $(r,r)$: the difference of the form $T^{\mathsf{VV}}$ in \eqref{ch30:eq:terminal-ancestor} and \eqref{ch30:eq:terminal-sum}.
\item The seven pairs containing $u$: we use \eqref{ch30:eq:polarization} and the identity with both arguments interchanged; for $(u,u)$ this gives $\Duhamel a(u,u-u^{\mathrm{cl},0})+\Duhamel a(u-u^{\mathrm{cl},0},u^{\mathrm{cl},0})$. The first part is summed using the bound on the predictable term in \eqref{ch30:eq:terminal-sum} and the bounded norms. For the second part, the quadratic series of the zero-fluctuation maps and $B\varrho^2<1$ give the deterministic bound
\[
 \sum_{j\ge1}\mathsf H_\sigma^a\bigl(u_j^{\mathrm{cl},0}(0)\bigr)\le C\norm{\theta_0}_\infty^2/H_0\le Cr^2/H_0,
\]
which we multiply by the part-by-part summed bounds for $\mathsf X_\alpha^a(v_j-v_j^0)$, $v\in\{s,z,r,u\}$, established immediately after \eqref{ch30:eq:terminal-sum}, with $u_j^0=u_j^{\mathrm{cl},0}$ in this comparison. Since $m=0$ and the coarse field is deterministic, there is no term $\gamma p_m^2$ here.
\end{itemize}
There are eight cross terms with $x_{j-1}$, two for each argument. For $s$, the conditional mixed linear rows give $C_q\sqrt\gamma\ell_j^{\alpha-1/2}$ times a bounded norm of $x_{j-1}$. For $z$, the two orders of \eqref{ch30:eq:ordered-product} give $C_qZ_j^-$ times that norm. For $r$, the two exact differences $T^{\mathsf{UV}}-T^{\mathsf{VV}}$ and $T^{\mathsf{VU}}-T^{\mathsf{VV}}$ are bounded in \eqref{ch30:eq:terminal-sum}. For $u$ we use
\[
 \Duhamel a(x_{j-1},u_j)-\Duhamel a(x_{j-1}^0,u_j^{\mathrm{cl},0})=\Duhamel a(x_{j-1},u_j-u_j^{\mathrm{cl},0})+\Duhamel a(x_{j-1}-x_{j-1}^0,u_j^{\mathrm{cl},0})
\]
and its reversed order, which are bounded by the two estimates on the predictable terms just used. This accounts for all eight cross terms and all sixteen ordered products.

\paragraph{Step 7: the difference of flow data.} The smallest exponents of the mesh in these sums are
\[
 \alpha-\tfrac12,\quad\sigma,\quad2\alpha-1,\quad\kappa+\sigma-\tfrac12,\quad\kappa+2\alpha-\tfrac32,\quad2\kappa-1,\quad\kappa+\alpha+\sigma-1,
\]
and $-\log\mathfrak q/\log B$, all strictly positive. Every term with a logarithm of the coupling has order at least $\gamma$, and \cref{ch30:lem:calculus} sums each fixed polynomial times its geometric decay. By bilinearity and the Minkowski inequality, under $\mathbb Q_v^K$,
\begin{equation}\label{ch30:eq:terminal-enh}
 \bigl\lVert\norm{\mathcal E_K-\mathcal E_K^0}_{\mathrm{fl}}\bigr\rVert_q\le C_q\bigl(\sqrt\gamma+\gamma\mathscr L_\gamma^d\bigr)\le C_q'\sqrt\gamma,
\end{equation}
where $\mathcal E_K=(x_K,y_K)$ and $\mathcal E_K^0=(x_K^0,y_K^0)$, and in the last inequality we used that $\sqrt\gamma\mathscr L_\gamma^d$ is bounded. The bookkeeping of moments uses at most order $6q$: three factors in a cubic difference and two in a product. Thus the final moments $q=1,2$ require only the finitely many moment bounds up to order $12$, all of which were obtained for fixed incoming fields before the tower integration.

\paragraph{Step 8: localization and the interval estimate.} By \cref{ch30:lem:zero-white-and-chaining}, $\norm{\mathcal E_K^0}_{\mathrm{fl}}\le R_{\mathrm{cl}}$ uniformly in $v$. With $R=R_{\mathrm{cl}}+2$, \eqref{ch30:eq:terminal-enh} at moment $q$ and Markov's inequality imply that
\[
 \mathbb Q_v^K\bigl\{\norm{\mathcal E_K}_{\mathrm{fl}}>R\bigr\}\le C_q\gamma^{q/2}.
\]
On the complementary event we apply \cref{ch30:thm:root-matrix-modulus} directly with $t_-=\tau$ and $t_+=T$. It bounds the supremum over $t\in[\tau,T]$ by $\Lambda_{R,\tau,T}\norm{\mathcal E_K-\mathcal E_K^0}_{\mathrm{fl}}$. On the exceptional event we use $d_{K,[\tau,T]}\le1$. Taking $q\ge p$ and using \eqref{ch30:eq:terminal-enh} at moment $p$, we obtain the asserted bound $C_{p,\tau,T}\gamma^{p/2}$. The finitely many coarse meshes are included in the stability estimate. For $p=1,2$, the choice $q=2$ suffices for the localization, and moments up to order $12$ suffice for the whole argument.
\end{proof}

\section{Linear Gaussian response near a fixed flat connection}\label{ch30:sec:gaussian}

In this section, we prove the estimate used in \cref{ch31:chapter} to calibrate the normal covariance near regular commuting triples. We fix a regular flat coarse field and differentiate the deterministic reconstruction and the Wilson flow at this field with respect to the fluctuation inputs of the steps after level $m$. We divide the coupling factors by $\sqrt\gamma$, and only then insert independent standard Gaussian vectors in place of the fluctuation variables. The lemma bounds the covariance, in the normal space, of the resulting Gaussian vector. Three points need care. First, the inputs $q_j=g_{j,\cdot}w_j$ are the arguments of the reconstruction maps. The normalization by the inverse square root of the constrained Hessian, which depends on the field, is already inside these maps, and the derivative therefore includes all normalizing matrices and their dependence on the field through the later reconstruction. Second, we recall from \cref{ch01:def:toron-observables} that at a point $y=(\vartheta_iu)_{i=1}^3$ of a compact regular patch of the cone of commuting triples, the normal space is $\NormalFiber y=\{b=(b_i)_{i=1}^3:b_i\perp u,\ \sum_i\vartheta_ib_i=0\}$, of dimension four, and $P_{\NormalFiber y}$ denotes the Euclidean orthogonal projection onto it in the fixed coordinates of cycle logarithms. Third, the identity $\E_G\abs{\sum_j\mathsf A_{j,K}G_j}^2=\sum_j\tr(\mathsf A_{j,K}\mathsf A_{j,K}^{\mathsf T})$ concerns only the contribution of the omitted steps. The covariance of the normal fluctuations of the coarse field is a separate contribution, which is not set to zero, and for this reason the lemma cannot be replaced by an averaged estimate for the conditioned measure.

\begin{lemma}\label{ch30:lem:flat-gaussian-response-tail}
Use the hierarchy, the side $n$, the time $\theta L^2$, and the reconstruction maps of \cref{ch30:def:paired-history}. Fix a compact regular patch of the cone of commuting triples and margins for the logarithm and for the normal coordinates as in \cref{ch27:thm:flowed-log-covariance}. For a flat coarse field $V_y$ whose cycle holonomies lie in this patch, let $\mathcal H_K(y,q)$ be the based holonomy triple, around the three coordinate cycles, of the configuration on the finest lattice reconstructed from $V_y$ with fluctuation inputs $q=(q_1,\ldots,q_K)$, flowed for the time $\theta L^2$. At $q=0$ it equals $\Hol(V_y)$, in the original frame. Put
\[
 \mathsf A_{j,K}(y)=P_{\NormalFiber y}D_{q_j}(\Log\circ\mathcal H_K)(y,0)\,\operatorname{diag}_{r,e}(g_{j,r}/\sqrt\gamma),\qquad1\le j\le K,
\]
where the diagonal matrix has the entry $g_{j,r}/\sqrt\gamma$ at every scalar coordinate $(r,e)$ of the fluctuation variables of step $j$; these ratios do not depend on $\gamma$. Equivalently, $\mathsf A_{j,K}=\gamma^{-1/2}P_{\NormalFiber y}D_{w_j}(\Log\circ\mathcal H_K)$ at zero fluctuation, with the full zero-fluctuation continuation at the later levels and every normalizing matrix included. Let $G_j$ be independent standard real Gaussian vectors indexed like $w_j$. Then there exist $C,c,\epsilon>0$ such that
\[
 \sup_y\E_G\Bigl\lvert\sum_{j=m+1}^K\mathsf A_{j,K}(y)G_j\Bigr\rvert^2\le C(1+m)^cB^{-\epsilon m}\qquad(K\ge m\ge0).
\]
The constants may depend on the fixed $n$, $L$, $\theta$, $M$, $J$, the parameters $\Theta$ of \cref{ch20:thm:common-parameters}, the patch, and the fixed bounds on the coefficients and the flow, but not on $m$, $K$, the prior depths, or $\gamma\in(0,\gamma_0]$. Before the flow is applied, the first-order variation of the flow data in these directions, measured in both full norms with their first differences, has a bound $C(1+m)^cB^{-sm}$ in $L^2(G)$ for some $s>0$.
\end{lemma}

Only linear maps are evaluated at the unbounded Gaussian vectors; no nonlinear reconstruction is evaluated outside its cutoff domain. For $j\ge1$, the matrices $\mathsf A_{j,K}$ are the linear response matrices $A_{j,K}$ of \cref{ch31:def:normal-response-rows}, on the same normal patch and with the same gauge and basepoint, as the second expression for $\mathsf A_{j,K}$ shows; the coarse response $A_{0,K}$ there is a separate contribution.

\begin{proof}
The proof uses only deterministic coefficient estimates and independent Gaussian vectors; in particular, it does not use \cref{ch30:thm:paired-enhancement-return,ch30:thm:scaled-matrix-tail} as probability estimates. Throughout, we keep the zero-fluctuation base point and the direction of differentiation separate. We first set up and bound the linear recursion for the derivative of the reconstruction. We then write the first-order variation of the flow data as a sum over levels, bound each term by deterministic rows and Gaussian chaining, and sum. Finally, we pass to the holonomies through the derivative of the flow and the logarithm.

\paragraph{Step 1: the base point and the linear recursion.} We write $\varrho=a_{\mathrm{map}}$ and $H_0=L/n$. In one of the finitely many fixed charts covering the compact patch, let $v_0(y)$ be the logarithmic representative of $V_y$ in the reconstruction domain, and set
\begin{equation}\label{ch30:eq:flat-linear-base}
 v_i=P_iv_{i-1},\qquad b_i^{\mathrm{fl}}=r\varrho^i,\qquad X_i=P_\cdot^aI_{\ell_i\to a}(v_i/\ell_i),\qquad Y_i=\Duhamel a(X_i,X_i).
\end{equation}
The condition on flat fields was checked at the beginning of \cref{ch30:sec:calculus}. By \cref{ch11:lem:flat-lifts}, at every side and prior depth, each constrained minimizer is an exact flat lift, its free coordinates vanish, and the gauges of the reconstruction maps preserve the prescribed cycle holonomies. The Wilson flow is stationary at each resulting flat field. It follows that $\mathcal H_K(y,0)=\Hol(V_y)$ exactly, in the original frame; this uses the refinement of flat fields, not a property of cardinal interpolation. By the bound on $DP_i$ and \cref{ch30:lem:zero-white-and-chaining},
\begin{equation}\label{ch30:eq:flat-base-bounds}
 \norm{v_i}_\infty\le b_i^{\mathrm{fl}},\qquad\sup_{K,i,y}\bigl\{\mathsf X_\alpha^a(X_i)+\mathsf Y_\alpha^a(Y_i)\bigr\}\le R_{\mathrm{cl}}.
\end{equation}
The same domains serve every chart of the finite cover.

Let $D_i$ be the diagonal matrix with the entries $g_{i,r}/\sqrt\gamma$ at all scalar coordinates of the fluctuation variables of step $i$. We write
\begin{equation}\label{ch30:eq:flat-tangent-recursion}
 W_i=D_q\widehat\Phi_i(v_{i-1},0)D_i,\qquad\eta_m=0,\qquad\eta_i=DP_i(v_{i-1})\eta_{i-1}+W_iG_i\quad(i>m),
\end{equation}
and we set $\eta_i=0$ for $i<m$ as well. By the coefficient bounds of the reconstruction maps, we have
\[
 \norm{DP_i(v_{i-1})}_{\infty\to\infty}\le\varrho,\qquad\sup_e\norm{W_i(e,\cdot)}_2\le C_Jd_i,\qquad d_i=\mathfrak g_i/\sqrt\gamma=\sqrt{\ell_i/L}.
\]
The ratios of the couplings within one step are kept in $D_i$; replacing them by $d_i$ costs only a constant depending on $J$. All these linear maps are independent of the coupling. Their derivatives contain the positive inverse square roots of the constrained Hessians used to normalize the fluctuation variables, including the dependence of these matrices on the field through the subsequent zero-fluctuation maps.

A scalar Gaussian row $c\cdot G$ has the Laplace transform $\E e^{tc\cdot G}=e^{t^2\abs c_2^2/2}$, by completing the square in each one-dimensional Gaussian integral. Hence its two-sided tail at the threshold $u\abs c_2$ is at most $2e^{-u^2/2}$. There are at most $C_J(nB^i)^3$ scalar outputs at level $i$. By the finite-family clause of \cref{ch13:lem:coefficient-metric-chaining}, with $N\le C_J(nB^i)^3$, scale $Cd_i$, $b=0$, and $e=0$, we have $\norm{\norm{W_iG_i}_\infty}_{L^2(G)}\le Cd_i\sqrt{1+i}$. Applying the Minkowski inequality to \eqref{ch30:eq:flat-tangent-recursion}, we obtain
\begin{equation}\label{ch30:eq:flat-linear-field}
 \bigl\lVert\norm{\eta_i}_\infty\bigr\rVert_{L^2(G)}\le C\sum_{l=m+1}^i\varrho^{i-l}d_l\sqrt{1+l}\le C\sqrt{\ell_i}(1+i)^{1/2},
\end{equation}
where we used $d_l=d_iB^{(i-l)/2}$ and $\varrho\sqrt B<1$. This bound is uniform in $m$, the cutoff, and the flat field.

\paragraph{Step 2: first-order identities on the common lattice.} In this proof $V_i$ and $Z_i$ denote first variations of the flow data; they are unrelated to the flat coarse field $V_y$. Define
\begin{equation}\label{ch30:eq:linear-enhanced-pair}
 V_i=P_\cdot^aI_{\ell_i\to a}(\eta_i/\ell_i),\qquad Z_i=\Duhamel a(X_i,V_i)+\Duhamel a(V_i,X_i).
\end{equation}
Both are linear in $G_{m+1},\ldots,G_i$. They are the first derivatives of the flow data $(x_i,y_i)$ when only the fluctuation inputs of the steps after $m$ vary, in the directions $D_lG_l$. This is an identity between finite-dimensional linear maps: we first differentiate at zero in deterministic directions, and only afterwards apply the derivatives to the Gaussian vectors.

We use the uncentered deterministic Taylor expansion in the fluctuation inputs,
\[
 \widehat\Phi_i(v,q)=P_iv+D_q\widehat\Phi_i(v,0)q+O(q^2).
\]
Along the deterministic reconstruction $\theta_i(q)=\widehat\Phi_i(\theta_{i-1}(q),q_i)$ from $\theta_0=v_0$, with flow data $x_i(q)$ and $y_i(q)$, the increment splits exactly into four uncentered summands,
\[
 x_i(q)-x_{i-1}(q)=\tilde s_i+\tilde z_i+\tilde r_i+\tilde u_i,
\]
where, with $\theta=\theta_{i-1}(q)$,
\[
 \begin{gathered}
 \tilde s_i=\ell_i^{-1}P_\cdot^aI_{\ell_i\to a}D_q\widehat\Phi_i(\theta,0)q_i,\qquad
 \tilde z_i=\ell_i^{-1}P_\cdot^aI_{\ell_i\to a}\bigl[\widehat\Phi_i(\theta,q_i)-P_i\theta-D_q\widehat\Phi_i(\theta,0)q_i\bigr],\\
 \tilde r_i=P_\cdot^a\mathscr D_i\theta,\qquad\tilde u_i=P_\cdot^aI_{\ell_i\to a}U_i^{\mathrm{cl}}(\theta).
 \end{gathered}
\]
These are not the centered summands $s_i$ and $z_i$ of \eqref{ch30:eq:increments}, which are defined under the conditioned measure by an expansion at the conditional mean; the present expansion is at zero, and no conditional mean enters. At $q=0$ the four summands are $(0,0,R_i,U_i)$, defined below, and their first variations in the directions $D_lG_l$ are $(\xi_i,0,\rho_i,\upsilon_i)$. Thus the first-order part of the increment splits exactly as
\begin{equation}\label{ch30:eq:linear-adjacent}
 V_i-V_{i-1}=\xi_i+\rho_i+\upsilon_i,
\end{equation}
where
\[
 \xi_i=\ell_i^{-1}P_\cdot^aI_{\ell_i\to a}W_iG_i,\qquad\rho_i=P_\cdot^a\mathscr D_i\eta_{i-1},\qquad\upsilon_i=P_\cdot^aI_{\ell_i\to a}DU_i^{\mathrm{cl}}(v_{i-1})[\eta_{i-1}].
\]
Here $\mathscr D_i$ and $U_i^{\mathrm{cl}}$ are the signed defect and the classical predictable term of \cref{ch30:lem:calculus}, including the quadratic terms and the terms of higher degree of the zero-fluctuation map. At order zero the same split is $X_i-X_{i-1}=R_i+U_i$, with $R_i=P_\cdot^a\mathscr D_iv_{i-1}$ and $U_i=P_\cdot^aI_{\ell_i\to a}U_i^{\mathrm{cl}}(v_{i-1})$. Terms with two fluctuation factors have zero first derivative at zero. The zero-fluctuation continuation agrees with the base point through level $m$ and has zero derivative afterwards, because $\eta_m=0$. Thus
\[
 V_l=\sum_{i=m+1}^l(\xi_i+\rho_i+\upsilon_i),\qquad Z_l=\sum_{i=m+1}^l(Z_i-Z_{i-1}),
\]
and all initial terms at level $m$ vanish exactly.

\paragraph{Step 3: linear rows and the background on two lattices.} We apply \cref{ch30:lem:anchored-chaining} to the deterministic linear pullbacks, with the coefficient covers of \cref{ch30:lem:component-metric-suppliers}. The values at the reference point have the Gaussian tail bounds just described. A difference of two linear Gaussian rows is a centered Gaussian variable whose variance is the squared coefficient distance, and it satisfies the conditions (1) of \cref{ch30:lem:anchored-chaining} exactly. We use only the deterministic coefficient part of \cref{ch23:thm:fresh-and-mixed-rows}, at zero fluctuation: we evaluate the coefficient at $(v_{i-1},0)$, divide its derivative in the fluctuation variables by $\sqrt\gamma$, and use the matrix $D_i$. Its weighted linear row scale is $C\ell_i^{\alpha-1/2}$. The normalized coefficient metric has bounded diameter and a cover at the input mesh, and the Gaussian Laplace transform gives the tails of the increments and at the reference point. Applying \cref{ch30:lem:anchored-chaining} under the Gaussian measure, we obtain
\begin{equation}\label{ch30:eq:linear-fresh-rough}
 \norm{\mathsf X_\alpha^a(\xi_i)}_{L^2(G)}\le C(1+i)^c\ell_i^{\alpha-1/2},\qquad
 \norm{\mathsf X_\alpha^a(\rho_i)}_{L^2(G)}\le C(1+i)^{1/2}\ell_{i-1}^{\alpha-1/2}.
\end{equation}
The second bound follows from \eqref{ch30:eq:signed-radius} and \eqref{ch30:eq:flat-linear-field}.

We verify the stronger background conditions for the mixed rows used below. Let $H=\ell_{i-1}=B\ell_i$. \Cref{ch24:lem:signed-heat-defect} gives the signed heat estimate for difference orders $0$, $1$, and $2$. For orders $3$ and $4$ and $t\ge H^2$, we put the additional differences on a half heat step in the estimate of order two, using \cref{ch30:lem:calculus}. For $t\le H^2$, we put all differences on the two smooth cardinal inputs, whose input meshes are $H$ and $H/B$; since their ratio is the fixed $B$, this costs only a constant $C_{J,q}$. For every $0\le q\le4$ this proves
\begin{equation}\label{ch30:eq:linear-background-four}
 \norm{D_a^qR_i(t)}_\infty\le C_q\frac{b_{i-1}^{\mathrm{fl}}}{H}(t+H^2)^{-q/2}\frac{H}{\sqrt{t+H^2}}\le C_{J,q}b_{i-1}^{\mathrm{fl}}H^{\alpha-1}(t+\ell_i^2)^{-(\alpha+q)/2}.
\end{equation}
The last inequality follows by maximizing $(t+H^2)^{\alpha/2}H/\sqrt{t+H^2}$, whose maximum is $H^\alpha$ since $\alpha<1$. Since every refinement ratio of the common lattice is an integer, the statements about signed columns and cardinal interpolation apply. This background is a heat path built from two lattices, not a single cardinal interpolation of the parent field. The other background $X_{i-1}$ has bounded norm at its input mesh by \eqref{ch30:eq:input-radius} and \eqref{ch30:eq:flat-base-bounds}, and its differences through order four are bounded by the last assertion of item (6) of \cref{ch30:lem:calculus}. Its correction term in \eqref{ch30:eq:input-radius} is $Cb_{i-1}^{\mathrm{fl}}H^{\alpha-1}$, which is bounded since $\kappa+\alpha-1>0$.

Thus both orders of the version of \cref{ch23:thm:fresh-and-mixed-rows} with four differences apply, with the deterministic background bounds $C$ for $X_{i-1}$ and $Cb_{i-1}^{\mathrm{fl}}H^{\alpha-1}$ for $R_i$. Its envelopes of order four give the normalized space-time cover, independently of $a/\ell_i$, and the heat equation gives the time increments. Using its separate linear rows and \cref{ch30:lem:anchored-chaining}, we obtain, for each order separately,
\begin{align}
 \norm{\mathsf Y_\alpha^a(\Duhamel a(X_{i-1},\xi_i))}_2+\norm{\mathsf Y_\alpha^a(\Duhamel a(\xi_i,X_{i-1}))}_2&\le C(1+i)^c\ell_i^{\alpha-1/2},\label{ch30:eq:linear-old-fresh}\\
 \norm{\mathsf Y_\alpha^a(\Duhamel a(R_i,\xi_i))}_2+\norm{\mathsf Y_\alpha^a(\Duhamel a(\xi_i,R_i))}_2&\le Cr(1+i)^c\ell_i^{\kappa+2\alpha-3/2},\label{ch30:eq:linear-fresh-defect}
\end{align}
where $\norm\cdot_2$ is the norm of $L^2(G)$. These are not the conditional maxima at fixed coupling of \cref{ch23:thm:fresh-and-mixed-rows}: we use only its deterministic rows and normalized covers, and the maximum is taken here for a linear Gaussian process.

\paragraph{Step 4: the pulled-back forms at first order.} Let $T^\omega_{j,i}$ be the three ordered forms and $S_{j,i}$ the quadratic initial form, including its physical prefactor and its cardinal interpolation. For either type we write $F_{j,i}(v)=A_{j,i}(v,v)$, and we set
\[
 C_{j,i}(v)=F_{j,i}(P_iv)-F_{j,i}(L_iv),\qquad B_{j,i}=DF_{j,i}(v_i)W_i .
\]
The calculation that proved \eqref{ch30:eq:marked-cubic} implies that
\begin{equation}\label{ch30:eq:linear-classical-row}
 \norm{DC_{j,i}(v)[w]}_{\mathrm{out}}\le C(1+j)^c\frac{\mathfrak q^{j-1-i}}{\ell_i}\norm v_\infty^2\norm w_\infty .
\end{equation}
The output norm is $\mathsf Y_\alpha^a$ for an ordered form and the initial-array norm $\mathsf H_\sigma^a$ for a quadratic initial form. Differentiating the finite telescope given by \eqref{ch30:eq:pullback}, or applying the chain rule term by term, we obtain exactly
\begin{equation}\label{ch30:eq:linear-ancestor-identity}
 DF_{j,j-1}(v_{j-1})[\eta_{j-1}]=\sum_{i=m+1}^{j-1}\bigl\{B_{j,i}G_i+DC_{j,i}(v_{i-1})[\eta_{i-1}]\bigr\}.
\end{equation}
Indeed, the part of the chain rule that comes from $P_i$ is $DF_{j,i}(v_i)DP_i(v_{i-1})\eta_{i-1}$; subtracting the derivative of the pullback, $DF_{j,i}(L_iv_{i-1})L_i\eta_{i-1}$, leaves $DC_{j,i}(v_{i-1})[\eta_{i-1}]$, and the remaining part is $DF_{j,i}(v_i)W_iG_i$. The derivative of $F_{j,m}(v_m)$ is zero because $\eta_m=0$.

We now bound the Gaussian norm of $B_{j,i}G_i$ by deterministic rows at the base point. Let $H=\ell_{j-1}$, $G=\ell_i=B^kH$ with $k=j-1-i$, and $K_{ji}=\mathfrak q^k/G$. For the form $T^{\mathsf{UV}}$ the two terms in the derivative of the source are
\[
 \mathcal N_a(\mathsf UW_iG_i,\mathsf Vv_i)+\mathcal N_a(\mathsf Uv_i,\mathsf VW_iG_i),
\]
where $\mathsf U=\mathsf U_{j,i}$, $\mathsf V=\mathsf V_{j,i}$, and $\mathcal N_a$ is the quadratic source of the Duhamel term. For $T^{\mathsf{VU}}$ we interchange $\mathsf U$ and $\mathsf V$, and for $T^{\mathsf{VV}}$ we put $\mathsf V$ in both arguments of these two terms. Thus each of the three derivatives has one differentiated argument and one deterministic argument bounded by $b_i^{\mathrm{fl}}$. By the product inequalities for rows and volume-normalized columns in \cref{ch24:lem:signed-heat-defect}, followed by the bounds on the time-indexed rows of heat-kernel coefficients in \cref{ch24:thm:ancestor-gram-rows}, we have
\begin{align*}
 \sup_x\norm{B_{j,i}(t,x,\cdot)}_2&\le CK_{ji}d_ib_i^{\mathrm{fl}}\log(1+t/H^2),\qquad t\le G^2,\\
 \sup_x\norm{D_aB_{j,i}(t,x,\cdot)}_2&\le CK_{ji}d_ib_i^{\mathrm{fl}}J_H(t),\qquad t\le G^2,\\
 \sup_x\norm{D_a^\iota B_{j,i}(t,x,\cdot)}_2&\le CK_{ji}d_ib_i^{\mathrm{fl}}G^{3/2}t^{-3/4-\iota/2}\ell_H(T),\qquad t\ge G^2,\ \iota=0,1.
\end{align*}
Here $J_H$ and $\ell_H$ are the functions defined in \cref{ch24:thm:ancestor-gram-rows}. The conversion of the Schur row-column estimate with volume-normalized columns uses the input volume $G^3$ and the output volume $a^3$; its factor $(G/a)^{3/2}$ cancels the factor $a^{3/2}$ of the row of heat-kernel coefficients and leaves $G^{3/2}$. The undifferentiated argument is evaluated at $v_i$, and only its deterministic size enters this calculation. We do not use $b_i^{\mathrm{fl}}$ as a bound on a conditional fiber with nonzero fluctuation variables, which is why no term $d_ip_i$ appears. The Jacobian at zero fluctuation has been substituted in the differentiated argument, with $\mathfrak g_i$ replaced by $d_i$ through the diagonal matrix $D_i$; all other heat and signed-column operations are unchanged.

Taking the two weighted maxima of these early and late row bounds gives the scale $C(1+j)^cK_{ji}d_ib_i^{\mathrm{fl}}G^{2\alpha-1}$. The crude space and time derivatives of the coefficients have the amplitude $C_{\mathrm{CP}}^{2k}d_ib_i^{\mathrm{fl}}/G^2$ and cost fixed powers of $H^{-1}$. Their ratio to the weighted amplitude is bounded as in \eqref{ch30:eq:ancestor-normalization}, with the same factor $(\qanc/\mathfrak q)^k\le1$. Therefore their normalized coefficient metrics have bounded diameter and polynomial covering numbers at the input mesh, including at time zero, and \cref{ch30:lem:anchored-chaining} proves, for each ordered form separately,
\begin{equation}\label{ch30:eq:linear-rough-innovation}
 \norm{\mathsf Y_\alpha^a(B_{j,i}G_i)}_2\le Cr(1+j)^c\mathfrak q^{j-1-i}\ell_i^{\kappa+2\alpha-3/2}.
\end{equation}

For the quadratic initial form we use the rows of \cref{ch24:thm:full-smoother-return} with respect to the fluctuation variables, with the same differentiated and deterministic arguments. Its value row is at most
\[
 CK_{ji}d_ib_i^{\mathrm{fl}}\min\bigl\{1,G^{3/2}(t+G^2)^{-3/4}\bigr\}.
\]
After the weight with exponent $\sigma/2$ its scale is $CK_{ji}d_ib_i^{\mathrm{fl}}G^\sigma$. Its crude parameter derivatives keep the same factor $K_{ji}d_ib_i^{\mathrm{fl}}$, and division gives a fixed power of $\ell_j^{-1}$ and the cover at the input mesh. \Cref{ch30:lem:anchored-chaining} for the value process, followed by the deterministic half-splitting of the heat semigroup for its linear initial field, proves
\begin{equation}\label{ch30:eq:linear-static-innovation}
 \norm{\mathsf H_\sigma^a(B_{j,i}G_i)}_2\le Cr(1+j)^c\mathfrak q^{j-1-i}\ell_i^{\kappa+\sigma-1/2}.
\end{equation}
The half-splitting above $a^2$ and the bound by the initial value below $a^2$ are the two deterministic inequalities of Step 3 of the proof of \cref{ch30:thm:uniform-component-maxima}, and this bound includes the first difference on every finer lattice.

Finally, \eqref{ch30:eq:linear-classical-row} and \eqref{ch30:eq:flat-linear-field} imply that, for both types of output,
\begin{equation}\label{ch30:eq:linear-cubic-sum}
 \bigl\lVert\norm{DC_{j,i}(v_{i-1})[\eta_{i-1}]}_{\mathrm{out}}\bigr\rVert_2\le Cr^2(1+j)^c\mathfrak q^{j-1-i}\ell_i^{2\kappa-1/2}.
\end{equation}
The part of degree at least three of the predictable term at level $j$ satisfies the same bound with its own coefficient, by \eqref{ch30:eq:local-cubic}. There is no conditional-mean remainder in \eqref{ch30:eq:linear-ancestor-identity}.

\paragraph{Step 5: summation of both components.} Let $s_0>0$ be strictly smaller than each of
\[
 \alpha-\tfrac12,\quad\kappa+\sigma-\tfrac12,\quad\kappa+2\alpha-\tfrac32,\quad2\kappa-\tfrac12,\quad-\frac{\log\mathfrak q}{\log B}.
\]
All these numbers are positive, and we reduce $s_0$ further if a fixed exponent of the product estimates requires it. For the predictable term, the initial value of its first-order variation is exactly
\[
 \upsilon_j(0)=DS_{j,j-1}(v_{j-1},v_{j-1})[\eta_{j-1}]+I_{\ell_j\to a}DC_j^{\mathrm{loc}}(v_{j-1})[\eta_{j-1}],
\]
where $C_j^{\mathrm{loc}}$ is the part of degree at least three of $U_j^{\mathrm{cl}}$ at its input mesh, so that $I_{\ell_j\to a}C_j^{\mathrm{loc}}=V_j$ in the notation of \cref{ch30:lem:calculus}. The first term is given by the identity \eqref{ch30:eq:linear-ancestor-identity} for the quadratic initial form and the second by the bound on the part of degree at least three, with no conditional mean added to either. Summing both in the norm of the initial value, using \eqref{ch30:eq:linear-static-innovation}, \eqref{ch30:eq:linear-cubic-sum}, and geometric summation, we obtain
\begin{equation}\label{ch30:eq:linear-smoother-tail}
 \sum_{j=m+1}^K\norm{\mathsf H_\sigma^a(\upsilon_j(0))}_2\le C(1+m)^cB^{-s_0m}.
\end{equation}
Combining this with \eqref{ch30:eq:linear-fresh-rough}, we obtain
\begin{equation}\label{ch30:eq:linear-first-tail}
 \Bigl\lVert\sup_{m\le l\le K}\mathsf X_\alpha^a(V_l)\Bigr\rVert_2+\sum_{j=m+1}^K\bigl[\norm{\mathsf X_\alpha^a(\xi_j)}_2+\norm{\mathsf X_\alpha^a(\rho_j)}_2+\norm{\mathsf X_\alpha^a(\upsilon_j)}_2\bigr]\le C(1+m)^cB^{-s_0m}.
\end{equation}
For the ordered forms, \eqref{ch30:eq:linear-ancestor-identity}, \eqref{ch30:eq:linear-rough-innovation}, and \eqref{ch30:eq:linear-cubic-sum} imply the same summed tail, separately for each of the three forms. These estimates use the Minkowski inequality, not independence between an earlier field and a later coefficient.

We now treat the products, following the fourth column of \cref{ch30:tab:products}, for the uncentered summands of Step 2. Their values at zero fluctuation are $(0,0,R_j,U_j)$ and their first variations are $(\xi_j,0,\rho_j,\upsilon_j)$. Thus the product $(\tilde s,\tilde s)$ and all seven products containing $\tilde z$ vanish at first order. The two products $(\tilde s,\tilde r)$ and $(\tilde r,\tilde s)$ are exactly \eqref{ch30:eq:linear-fresh-defect}. The product $(\tilde r,\tilde r)$ and the two cross terms with $\tilde r$ are the derivatives of $T^{\mathsf{VV}}$, $T^{\mathsf{UV}}-T^{\mathsf{VV}}$, and $T^{\mathsf{VU}}-T^{\mathsf{VV}}$, which have the separate tails just proved. For the seven products containing $\tilde u$, each nonzero derivative has one linear factor and one deterministic classical factor. For example, the derivative of $\Duhamel a(\tilde r,\tilde u)$ is $\Duhamel a(\rho,U)+\Duhamel a(R,\upsilon)$, and the reversed order reverses both brackets; the derivative of $\Duhamel a(\tilde u,\tilde u)$ is $\Duhamel a(\upsilon,U)+\Duhamel a(U,\upsilon)$; the derivatives for $(\tilde s,\tilde u)$ and $(\tilde u,\tilde s)$ pair $\xi$ with $U$; and those for $(\tilde z,\tilde u)$ and $(\tilde u,\tilde z)$ vanish, as already counted among the products with $\tilde z$. This accounts for all sixteen products.

We use the two ordered inequalities \eqref{ch30:eq:ordered-product}. The deterministic norms of $X_j$ and $R_j$ are bounded by \eqref{ch30:eq:flat-base-bounds} and \eqref{ch30:eq:signed-radius}, and the linear predictable terms are summed by \eqref{ch30:eq:linear-smoother-tail}. For the factors paired with a deterministic predictable term, the series of the zero-fluctuation maps gives the sharper deterministic sum
\begin{equation}\label{ch30:eq:linear-classical-smoother}
 \sum_{j=m+1}^K\mathsf H_\sigma^a(U_j(0))\le C\sum_{j>m}\frac{r^2\varrho^{2(j-1)}}{\ell_{j-1}}\le C\frac{r^2\varrho^{2m}}{\ell_m}=Cr^2H_0^{-2\kappa}\ell_m^{2\kappa-1}.
\end{equation}
The ratio in this sum is $B\varrho^2=\mathfrak q<1$, and there is no term $d_mp_m$ at this base point. Multiplication by \eqref{ch30:eq:linear-first-tail} bounds all the remaining products. It also bounds both orders of the cross terms with the predictable term,
\[
 \Duhamel a(V_{j-1},U_j)+\Duhamel a(X_{j-1},\upsilon_j)\qquad\text{and}\qquad\Duhamel a(U_j,V_{j-1})+\Duhamel a(\upsilon_j,X_{j-1}).
\]
The two cross terms with $s$ are \eqref{ch30:eq:linear-old-fresh}, and the two cross terms with $z$ vanish. This covers both orders of every cross term. The constant in \eqref{ch30:eq:ordered-product} is valid at every mesh $a=L/N$, including the finitely many coarse meshes at fixed $L$; no condition $a\le1$ is needed.

Differentiating the finite telescope \eqref{ch30:eq:bilinear-expansion} and summing these bounds geometrically, we obtain, with $s<s_0$ if a polynomial factor is absorbed,
\begin{equation}\label{ch30:eq:linear-enhanced-tail}
 \bigl\lVert\mathsf X_\alpha^a(V_K)+\mathsf Y_\alpha^a(Z_K)\bigr\rVert_{L^2(G)}\le C(1+m)^cB^{-sm}.
\end{equation}
This proves the asserted bound on the first-order variation of the flow data, before the flow is applied.

\paragraph{Step 6: the derivative of the flow.} We check the hypotheses of \cref{ch22:thm:real-flow-variations} without assuming a uniform bound on second derivatives for an unbounded Gaussian family. We fix a deterministic finite vector of inputs of the steps after $m$, let $\eta_K$ be the solution of \eqref{ch30:eq:flat-tangent-recursion} with $G$ replaced by this vector, and let $v=I_{a\to a}(\eta_K/a)$ be the corresponding direction of the initial potential. Let $V=P_\cdot^av$ and $Z=\Duhamel a(X_K,V)+\Duhamel a(V,X_K)$; these are $V_K$ and $Z_K$ when the deterministic vector is subsequently replaced by $G$. We write $\mathscr H_a(A_0)$ for the based cycle triple of the Wilson flow started from $\exp(aA_0)$. By the chain rule, the derivative of $\mathcal H_K(y,q)$ in these directions is $D\mathscr H_a(v_K/a)[\eta_K/a]$.

At a fixed cutoff, we consider the family of initial potentials $v_K/a+\varsigma\tau v$, where $\varsigma\in(-2,2)$ and $\tau>0$ is deterministic. Its flow data are
\[
 \bigl(X_K+\varsigma\tau V,\ Y_K+\varsigma\tau Z+\varsigma^2\tau^2\Duhamel a(V,V)\bigr).
\]
We choose $\tau$ so that $\tau[\mathsf X_\alpha^a(V)+\mathsf Y_\alpha^a(Z)]\le1/16$, $\tau^2\mathsf Y_\alpha^a(\Duhamel a(V,V))\le1/16$, and the perturbation of the initial link variables stays within one quarter of the fixed margin of the logarithmic chart. Such a $\tau>0$ exists for each deterministic direction, and the zero direction needs no restriction. The flow data and their first two derivatives in $\varsigma$ are then bounded by $R_2=R_{\mathrm{cl}}+C$ on $U_1=(-2,2)$, uniformly in the mesh, and we take $U_0=(-1,1)$. The parameter space has dimension one, the parameter domains and chart margins are fixed, the loops and the positive observation time are the given ones, and all damping gauges start at the identity in the same frame. These are the hypotheses of \cref{ch22:thm:real-flow-variations}. Its restart at a positive time uses the local chart and the $C_a^1$ bound already proved, and its fixed restarts include the conjugations at the basepoint. Thus its real differential is the differential of the based holonomy matrices of the Wilson flow used here.

To obtain a bound independent of the rescaling $\tau$, we apply \cref{ch30:thm:root-matrix-modulus} on the fixed ball of radius $R_{\mathrm{cl}}+1$ to the configurations of the family at $\varsigma$ and at $0$, divide by $\abs\varsigma\tau$, and let $\varsigma\to0$. The difference of the flow data divided by $\abs\varsigma\tau$ tends in both norms to $(V,Z)$; the remaining term is bounded by $\abs\varsigma\tau\mathsf Y_\alpha^a(\Duhamel a(V,V))$ and tends to zero at this fixed cutoff. We obtain
\begin{equation}\label{ch30:eq:linear-flow-response}
 \max_i\bigl\lvert D\mathscr H_{a,i}(v_K/a)[\eta_K/a]\bigr\rvert\le C\bigl\{\mathsf X_\alpha^a(V_K)+\mathsf Y_\alpha^a(Z_K)\bigr\}.
\end{equation}
The constant depends on $R_{\mathrm{cl}}$ and the fixed time and reference data, not on the rescaling, the direction, the cutoff, or $m$. The finitely many coarse meshes are included in both results on the flow. Differentiating the reconstruction instead of the straight line of initial potentials gives the same first derivative by the chain rule, and higher derivatives at the initial time do not enter \eqref{ch30:eq:linear-flow-response}.

\paragraph{Step 7: the logarithm and the conclusion.} At the base point the cycle holonomies are exactly $\Hol(V_y)$. The compact regular patch has the margin for the logarithm of \cref{ch27:thm:flowed-log-covariance}, and the differential of $\Log$ is uniformly bounded there. In the notation of that theorem, its differential on the right-trivialized variation $\delta H_iH_i^{-1}$ is $J_i^{-1}$, with $J_i=\int_0^1e^{s\vartheta_i\ad_u}\,ds$, where $u\in S^2$ is the color axis of the background. The projection $P_{\NormalFiber y}$ has norm at most one. Composing \eqref{ch30:eq:linear-flow-response} with this differential and this projection, we obtain the pointwise bound
\[
 \Bigl\lvert\sum_{j=m+1}^K\mathsf A_{j,K}(y)G_j\Bigr\rvert\le C\bigl\{\mathsf X_\alpha^a(V_K)+\mathsf Y_\alpha^a(Z_K)\bigr\}.
\]
By the definition of the diagonal matrices $D_j$ in \eqref{ch30:eq:flat-tangent-recursion}, these are exactly the blocks of the statement. Equivalently, the chain rule gives $D_{w_j}(\Log\circ\mathcal H_K)=D_{q_j}(\Log\circ\mathcal H_K)\operatorname{diag}_{r,e}(g_{j,r})$, and multiplication by $\gamma^{-1/2}P_{\NormalFiber y}$ gives exactly the first expression for $\mathsf A_{j,K}$ in the statement. Squaring, taking the Gaussian expectation, and using \eqref{ch30:eq:linear-enhanced-tail}, we obtain the claim with $\epsilon=2s$, after relabeling the polynomial exponent.

For comparison with the covariance notation of \cref{ch31:chapter}, independence and $\E G_jG_l^{\mathsf T}=\one_{j=l}I$ give exactly
\[
 \E_G\Bigl\lvert\sum_{j=m+1}^K\mathsf A_{j,K}G_j\Bigr\rvert^2=\sum_{j=m+1}^K\tr\bigl(\mathsf A_{j,K}\mathsf A_{j,K}^{\mathsf T}\bigr).
\]
The transpose here is the Euclidean transpose in the counting coordinates of the fluctuation variables, not an adjoint with respect to physical volumes; the physical volumes are already contained in the deterministic rows. Every bound above is uniform over the finite cover of the compact patch, the prior depths, $K$, $m$, and the coupling. This completes the proof.
\end{proof}

\section{Flat support of weak-coupling subsequential limits}\label{ch30:sec:flat}

In this section, we prove that the continuum measures concentrate on flat connections as $\gamma\to0$. We fix the data of \cref{ch30:def:paired-history} before varying $0<\gamma\le\gamma_0\le1$; the hierarchy is the one fixed by \cref{ch20:thm:common-parameters}. Here we choose the common input horizon $T=T_0\ge\max\{1,L^2,\theta L^2\}$, and all flow-data norms and the preceding comparison estimates are evaluated on $[0,T_0]$. Later observation times need not lie in this interval: they are reached by the monotonicity of the energy after a short initial comparison. Let $n_*\in4\N$ define the lattice refinement sequence $n_*B^K$, $K\ge0$. We use a comparison side $n=n_*B^{k_0}$ of this sequence which satisfies the minimum-side condition, the condition on flat fields, and the conditions on the working radius above; in particular $2\pi/n<r_{\mathrm{flat}}/4$. The sequence, the hierarchy, the side $n$, and all the bounds are fixed before the coupling and do not change as $\gamma\to0$. We write $N_K=nB^K$, $a_K=L/N_K$, and $\nu_{K,\gamma}=\nu_{N_K,n,\gamma}$. The law of the coarse field $V=V^{JK}$ under $\nu_{K,\gamma}$ is the stopped measure $\widehat\nu_{n,JK,\gamma}$, by item~(9) of \cref{ch11:thm:terminal-anchor}. Let $\lambda_\gamma=\lambda_{L,\gamma,[n_*]}$ be the continuum measure of \cref{ch26:cor:common-ladder-family}. Constants have the dependence described in items~(6) and~(7) of \cref{ch01:conv:constants}.

\begin{theorem}\label{ch30:thm:flat-supported-cluster-laws}
Fix $L>0$, the hierarchy, $n_*\in4\N$, and a ceiling $0<\gamma_0\le1$, all before varying the coupling, and consider the lattice refinement sequence $n_*B^K$. Comparison sides $n=n_*B^{k_0}$ are required to satisfy the conditions of \cref{ch30:def:paired-history}. Let $\lambda_\gamma=\lambda_{L,\gamma,[n_*]}$ be the continuum measures of \cref{ch26:cor:common-ladder-family}. Then the following statements hold.
\begin{enumerate}
\item For every $t>0$ and $\delta>0$,
\begin{equation}\label{ch30:eq:small-coupling-energy-tail}
 \lambda_\gamma\{X:E_L(X(t))>\delta\}\longrightarrow0\qquad(\gamma\to0).
\end{equation}
More precisely, for every comparison side $n$ as above, fixed before the coupling, there exist $\gamma_1>0$ and $C_{n,t,\delta}<\infty$ such that this probability is at most $C_{n,t,\delta}(\sqrt\gamma+\gamma)$ for $0<\gamma\le\gamma_1$.
\item For every $\eta>0$ there exist finite $R_j\ge0$ such that
\[
 \inf_{0<\gamma\le\gamma_0}\lambda_\gamma\bigl\{X:E_L(X(L^22^{-j}))\le R_j\text{ for all }j\ge1\bigr\}\ge1-\eta .
\]
The set in this display is compact for $\WilsonTopology$ and for $\CoordMetric$. Every sequence $\gamma_k\to0$ has a subsequence along which $\lambda_{\gamma_k}$ converges, against all bounded $\WilsonTopology$-continuous functions and weakly for $\CoordMetric$, to the same Borel probability measure. Along this subsequence the images of $\lambda_{\gamma_k}$ in the Sobolev trajectory space of \cref{ch26:def:sobolev-trajectory-space} also converge against every bounded $\mathcal T_{1,2}$-continuous function.
\item Every subsequential limit, in either of the topologies of item (2), is supported on the set
\[
 \mathcal F_L^{\mathrm{stat}}=\bigl\{X:X(t)=[A]\text{ for all }t>0,\ F_A=0\bigr\}
\]
of stationary flat trajectories. This set is compact, and the cycle holonomies identify it with
\[
 \mathcal F_L\simeq\Hom(\Z^3,\SU)/\SU\simeq(\R/4\pi\Z)^3/\{\Toron\sim-\Toron\},
\]
including the eight central triples. Every subsequential limit is the image of a Borel probability measure on this compact space.
\end{enumerate}
\end{theorem}

The constants in item (1) have the dependence described in item~(6) of \cref{ch01:conv:constants}, with the displayed additional parameters, and the ultraviolet limit has been taken at each fixed coupling before $\gamma\to0$. The theorem does not identify the probability measure on the moduli space: it asserts neither uniqueness of the subsequential limit nor a density on the moduli space, and it makes no assertion about unbounded moments of the energy or about ultraviolet convergence uniform down to zero coupling.

The proof combines four facts. The effective classical action of the coarse field has moments of order $\gamma$. The zero-fluctuation reconstruction from the coarse field has lattice energy exactly proportional to this action. The flow data of the reconstruction differ from those of the zero-fluctuation reconstruction by $O(\sqrt\gamma)$ in every moment. Finally, a short-time comparison of the two Wilson flows, followed by the monotonicity of the energy, transfers this to the energy at positive times. We first prove two lemmas.

\subsection{The coarse effective action and the zero-fluctuation reconstruction}

\begin{lemma}\label{ch30:lem:terminal-energy-and-skeleton}
Use the data above and the stopped densities of \cref{ch27:sec:stopped}, at depths $d=kJ$. On the support of the stopped measure write $E_d(V)=E_{d,\mathrm{sat}}(V)$, and put $g^2=\gamma/n$ and $D_n=6n^3-2$. There exists $\gamma_1\in(0,\gamma_0]$, independent of the depth, such that for every fixed real $p>0$ and every such depth $d$,
\[
 \E_{\widehat\nu_{n,d,\gamma}}E_d^p\le C_{n,p}g^{2p},\qquad\E_{\widehat\nu_{n,d,\gamma}}E_0^p\le C_{n,p}g^{2p}\qquad(0<\gamma\le\gamma_1),
\]
where $E_0=S_W$ is the Wilson action of \cref{ch01:def:ensemble} on the lattice of side $n$. At $d=JK$, start from the same representative $\widehat\theta_0(V)$ of the coarse field as the reconstruction, and set $\widehat\theta_j^0=P_j\cdots P_1\widehat\theta_0(V)$. Then the configuration $U_K^0(V)=\exp\widehat\theta_K^0$ on the finest lattice satisfies
\begin{equation}\label{ch30:eq:zero-white-energy-identity}
 E_0(U_K^0(V))=B^{-K}E_{JK}(V),\qquad\mathsf E_{a_K}(U_K^0(V))=\frac{2n}{L}E_{JK}(V),
\end{equation}
where on the left $E_0$ is the Wilson action on the finest lattice and $\mathsf E_{a_K}$ is the lattice energy \eqref{s2:eq:lattice-energy}. In particular, the expected initial lattice energy of $U_K^0(V)$ under the stopped measure is at most $C_n\gamma$, and the expectation of its $p$-th power is at most $C_{n,p}\gamma^p$.
\end{lemma}

The constants depend in addition on $p$ and on the fixed bounds on the coarse density, and they are independent of the coupling and of the depth. The identities \eqref{ch30:eq:zero-white-energy-identity} are exact for every finite $K$, including $K=0$, with the prior depths $J(K-j)$ ending at depth zero.

\begin{proof}
By \eqref{ch27:eq:stopped-density} and properties (P1), (P3) of \cref{ch27:sec:stopped}, the stopped measure has the density
\[
 \widehat Z^{-1}\one_{D_r}e^{-E_d/g^2-\overline R_{d,\gamma}}\,dH_n,\qquad E_d\ge \kappa E_0\ge0,\quad\abs{\overline R_{d,\gamma}}\le C_n,
\]
where $\kappa>0$ is the constant in (P1); in this proof $\kappa$ denotes this constant, not the contraction exponent of \cref{ch30:def:paired-history}. These bounds apply to the law of the coarse field under the conditioned measure itself, not to an interior stopped measure in its place. The lower bound of \cref{ch27:thm:sharp-normalizer} is $\widehat Z\ge c_ng^{D_n}$ for $g\le g_0(n)$. We choose $\gamma_1\le\min\{\gamma_0,ng_0(n)^2\}$, so that also $g\le1$. Since $u^pe^{-u}\le C_pe^{-u/2}$ for $u\ge0$, we have
\begin{align*}
 \E_{\widehat\nu}E_d^p&\le C_{n,p}g^{2p-D_n}\int_{D_r}e^{-E_d/(2g^2)}\,dH_n\\
 &\le C_{n,p}g^{2p-D_n}\int_{\Conf n}e^{-\kappa E_0/(2g^2)}\,dH_n\le C_{n,p}g^{2p}.
\end{align*}
In the first inequality we used the bound on $\overline R_{d,\gamma}$ and the lower bound on $\widehat Z$. In the last inequality we used the upper bound for the integral over the compact configuration space in \cref{ch27:thm:sharp-normalizer}, with the coefficient $\kappa/2$. The lower bound $E_d\ge \kappa E_0$ then implies the bound for $E_0^p$. In particular, the stopped measure concentrates near the set of all flat coarse fields: outside any fixed open neighborhood of $\{E_0=0\}$ the continuous function $E_0$ has a positive minimum, and Markov's inequality applies.

We now check that the configuration in the identity is the zero-fluctuation continuation of \cref{ch30:def:paired-history}. At level $j$ the prior depth is $d_j=J(K-j)$. By \cref{ch12:thm:replacement-family,ch12:thm:representative-prefixes}, $P_j$ is the constrained minimization of the renormalization group step followed by its based gauge transformation, which depends only on the coarse field. It preserves the gauge orbit of the minimizer and the value of the effective classical action. Iterating the nested minimization identity $E_{d+1}(c)=M\min_zE_d(b(c,z))$ of \cref{ch07:thm:bellman} through the $J$ averaging steps of the renormalization group step, we obtain, at every zero-fluctuation input in the reconstruction domain,
\[
 E_{d_j}\bigl(e^{\widehat\theta_j^0}\bigr)=B^{-1}E_{d_j+J}\bigl(e^{\widehat\theta_{j-1}^0}\bigr).
\]
For the chosen representative of the coarse field, the initial value on the right is $E_{JK,\mathrm{sat}}(V)$; the extension $E_{JK,\mathrm{sat}}$ agrees with $E_{JK}$ on the support and does not change it. All changes of representative are compact gauge transformations, which preserve this value. Iterating over $j=1,\ldots,K$ ends at $d_K=0$ and proves the first identity. The continuation sets the fluctuation variables $w$ to zero, not the centered variables $w-\E(w\mid\mathcal F)$, and no conditional mean is substituted for the minimizer. Finally, by \cref{ch26:lem:lattice-energy-supplier} we have $\mathsf E_{a_K}=2E_0/a_K$. Since $a_K=(L/n)B^{-K}$, this proves the second identity, and the moment bounds follow from the first part of the lemma and $g^2=\gamma/n$. The identity also covers $K=0$, without iteration.
\end{proof}

\subsection{Early-time comparison and energy monotonicity}

\begin{lemma}\label{ch30:lem:early-energy-domination}
Fix $L,R>0$, $1/2<\alpha<2/3$, $T_0\ge1$, and $\tau>0$. There exist $a_*>0$ and $C<\infty$ with the following property. Let $a=L/N\le a_*$, and let $U=e^{aA_0}$ and $U'=e^{aA_0'}$ be configurations on the lattice of mesh $a$, represented in the same initial frame, whose flow data $\mathcal E_a=(x_a,y_a)$ and $\mathcal E_a'=(x_a',y_a')$ as in \cref{ch21:def:two-grade-datum} have norms at most $R$ on $[0,T_0]$. Put
\[
 d_a=\mathsf X_\alpha^a(x_a-x_a')+\mathsf Y_\alpha^a(y_a-y_a'),
\]
with both full norms on this lattice and this horizon. Then, for the Wilson flow run for the lattice flow time $4t/a^2$,
\[
 \sup_{t\ge\tau}\mathsf E_a\bigl(\Flowlat N_tU\bigr)\le\mathsf E_a(U')+Cd_a,\qquad\sup_{t\ge\tau}\mathsf E_a\bigl(\Flowlat N_tU\bigr)\le C.
\]
The second bound requires only the bound on the norm of $\mathcal E_a$.
\end{lemma}

The constants have the dependence described in item~(7) of \cref{ch01:conv:constants} on the displayed parameters and on the fixed chart and stencil; they are independent of the coupling, of any probability measure, of the depth, and of the configurations.

\begin{proof}
Let $T_R\le1$ be the lifetime in \cref{ch21:thm:enhanced-local-flow}, and choose $s=\min\{\tau,T_R\}/2>0$. Applied to the two flow data, that theorem yields local damped representatives $A_a$ and $A_a'$ with
\[
 \norm{A_a(s)-A_a'(s)}_{C_a^1}\le C_{R,s}d_a,\qquad\norm{A_a(s)}_{C_a^1}+\norm{A_a'(s)}_{C_a^1}\le K_{R,s}.
\]
The second bound follows from $A=x+y+r$, the two weighted norms, and the bound on the remainder $r$ in that theorem at the fixed positive time $s$. Its constants and its restriction on the mesh are independent of the coupling. The exponentials of $A_a(s)$ and $A_a'(s)$ are gauge representatives of the two Wilson flows at time $s$ started from $U$ and $U'$. By gauge invariance and the $C_a^1$ estimate for the lattice energy in \cref{ch26:lem:lattice-energy-supplier},
\[
 \mathsf E_a\bigl(\Flowlat N_sU\bigr)\le\mathsf E_a\bigl(\Flowlat N_sU'\bigr)+Cd_a\le\mathsf E_a(U')+Cd_a,
\]
where in the last inequality we used that the energy does not increase along the flow. The same monotonicity from $s$ to every $t\ge\tau$ proves the first assertion. The uniform bound on the energy on a bounded $C_a^1$ ball in \cref{ch26:lem:lattice-energy-supplier} gives $\mathsf E_a(\Flowlat N_sU)\le C$, and monotonicity proves the second assertion.
\end{proof}

\subsection{Proof of the support theorem}

\begin{proof}[Proof of \cref{ch30:thm:flat-supported-cluster-laws}]
\emph{Step 1: the coarse action and the zero-fluctuation reconstruction.} By \cref{ch30:lem:terminal-energy-and-skeleton}, for $0<\gamma\le\gamma_1$ the expectation of $(2n/L)E_{JK}(V)$ under $\nu_{K,\gamma}$ is at most $C_n\gamma$, uniformly in $K$, and this quantity is exactly the initial lattice energy of the zero-fluctuation reconstruction $U_K^0(V)$.

\emph{Step 2: the distance between the flow data.} We take $m=0$ in \cref{ch30:thm:paired-enhancement-return} and denote by
\[
 D_K=\mathsf X_\alpha^{a_K}(x_K-x_K^0)+\mathsf Y_\alpha^{a_K}(y_K-y_K^0)
\]
the distance between the flow data of the reconstruction and of the zero-fluctuation continuation from the coarse field. By that theorem, for every fixed $p\ge1$ we have
\[
 \norm{D_K}_{L^p(\nu_{K,\gamma})}\le C_{n,p}\bigl\{\sqrt\gamma+\gamma(1+\abs{\log\gamma})^d\bigr\}\le C'_{n,p}\sqrt\gamma,
\]
uniformly in $K$ and in the coupling; the last inequality uses the bound on $\sqrt\gamma(1+\abs{\log\gamma})^d$ from the proof of \cref{ch30:lem:cutoff-logarithms}. By \cref{ch30:lem:zero-white-and-chaining}, the norm of the flow data of the continuation is at most $R_{\mathrm{cl}}$, deterministically for every coarse field in the reconstruction domain and independently of $K$ and $\gamma$.

\emph{Step 3: comparison of energies.} On the event $G_K=\{D_K\le1\}$ both flow data have norm at most $R_{\mathrm{cl}}+1$. The two configurations to which we apply \cref{ch30:lem:early-energy-domination} are $\exp\widehat\theta_K$ and $U_K^0(V)$, in the same initial frame on the finest lattice. Indeed $I_{a_K\to a_K}$ is the identity in \cref{ch30:def:paired-history}, and both pairs consist of the linear heat evolution and the quadratic Picard term of these fine arrays. The zero-fluctuation configuration is the one in \eqref{ch30:eq:zero-white-energy-identity}, with the same representative $\widehat\theta_0(V)$ of the coarse field; it is neither a flow started on the lattice of side $n$ nor a separately chosen flat approximation. For every $K$ large enough that $a_K\le a_*$, a threshold independent of the coupling, \cref{ch30:lem:early-energy-domination} and \eqref{ch30:eq:zero-white-energy-identity} imply that
\[
 \mathsf E_{a_K}\bigl(\Flowlat{N_K}_tU\bigr)\le\frac{2n}{L}E_{JK}(V)+C_{n,t}D_K\qquad\text{on }G_K .
\]
The configuration $\exp\widehat\theta_K$ is a gauge transform of $U$ by \cref{ch12:thm:representative-prefixes}, and the inequality concerns the gauge-invariant lattice energy of $U$. By Step 1, Step 2, and Markov's inequality,
\[
 \nu_{K,\gamma}\bigl\{\mathsf E_{a_K}\bigl(\Flowlat{N_K}_tU\bigr)>\delta\bigr\}\le\nu_{K,\gamma}(G_K^c)+\delta^{-1}\E_{\nu_{K,\gamma}}\Bigl[\frac{2n}{L}E_{JK}(V)+C_{n,t}D_K\Bigr]\le C_{n,t,\delta}(\sqrt\gamma+\gamma).
\]
Only the coarse action and the distance between flow data were integrated in this estimate; no unbounded quantity was transferred from the Wilson measure.

\emph{Step 4: transfer to the Wilson measure and to the continuum.} For a Borel event $A$, the definition of the conditioned measure gives $\mu_{N_K,\gamma}(A)\le\nu_{K,\gamma}(A)+\mu_{N_K,\gamma}(S_{N_K,n,\gamma}^c)$. By \cref{ch20:cor:payment-all-powers} with $q=1$, at this fixed $n$, the last probability is at most $C_n\gamma$. We apply this to the event in Step 3. For the ultraviolet limit we use the bounded continuous function
\[
 f_\delta(v)=\min\{1,\max\{0,2v/\delta-1\}\},\qquad v\ge0,
\]
which equals one for $v\ge\delta$ and vanishes for $v\le\delta/2$. Since $n=n_*B^a$, we have $nB^K=n_*B^{K+a}$, so the lattice energy sequence is a tail of the one in \cref{ch26:thm:actual-observable-paths}. That theorem gives, at each fixed $\gamma$, convergence in distribution of the lattice energy at time $t$ to $E_L(X(t))$ under the same measure $\lambda_\gamma$ identified in \cref{ch26:cor:common-ladder-family}. Hence
\[
 \lambda_\gamma\{E_L(X(t))>\delta\}\le\E_{\lambda_\gamma}f_\delta(E_L(X(t)))=\lim_{K\to\infty}\E_{\mu_{N_K,\gamma}}f_\delta\bigl(\mathsf E_{a_K}(\Flowlat{N_K}_tU)\bigr)\le C_{n,t,\delta}(\sqrt\gamma+\gamma),
\]
where in the last inequality we used Step 3 with $\delta/2$ in place of $\delta$ and the transfer just described. The limit in the middle is taken at fixed $\gamma$, after the uniform estimates at finite $K$. This proves item (1).

\emph{Step 5: common compact containment.} We argue directly on the whole interval of small couplings. For each fixed comparison side $n$, Step 2 implies that
\[
 \lim_{R\to\infty}\sup_{K\ge0,\,0<\gamma\le\gamma_0}\nu_{K,\gamma}\bigl\{\norm{(x_K,y_K)}_{\mathrm{fl}}>R\bigr\}=0,
\]
with constants that may depend on $n$. The second assertion of \cref{ch30:lem:early-energy-domination}, applied on the event where this norm is at most $R$, bounds the lattice energy at each fixed $t>0$ by a finite constant on all sufficiently fine lattices. The finitely many remaining lattices have a deterministic finite maximum of the energy on their compact configuration spaces. Therefore, for each fixed $n$,
\[
 \lim_{H\to\infty}\sup_{K\ge0,\,0<\gamma\le\gamma_0}\nu_{K,\gamma}\bigl\{\mathsf E_{a_K}\bigl(\Flowlat{N_K}_tU\bigr)>H\bigr\}=0 .
\]
The comparison side may now be enlarged to reach a prescribed tolerance, always before the coupling is chosen. By \cref{ch20:thm:literal-payment,ch20:cor:payment-all-powers},
\[
 \epsilon_n=\sup_{K\ge0,\,0<\gamma\le\gamma_0}\mu_{nB^K,\gamma}\bigl(S_{nB^K,n,\gamma}^c\bigr)\longrightarrow0\qquad(n=n_*B^{k_0},\ k_0\to\infty).
\]
Indeed, the bound of \cref{ch20:thm:literal-payment} is the sum of $C'n^3e^{-\bar cn/\gamma}$ and $C_{\mathrm w}n^3e^{-a_{\mathrm w}\log^2\sqrt{Mn/\gamma}}$; both terms are largest at $\gamma=\gamma_0$ and tend to zero as $n\to\infty$. We choose $n$ so that $\epsilon_n$ is small, and then the radius and the energy threshold for the conditioned measure. The transfer of bounded events gives uniform tails of the lattice energy under the Wilson measure along the sequence $nB^K$, and the finitely many initial terms of the sequence $n_*B^K$ below $n$ have deterministic finite energy bounds as well. Thus
\[
 \lim_{H\to\infty}\sup_{K\ge0,\,0<\gamma\le\gamma_0}\mu_{n_*B^K,\gamma}\bigl\{\mathsf E_{L/(n_*B^K)}\bigl(\Flowlat{n_*B^K}_tU\bigr)>H\bigr\}=0 .
\]
For each $\gamma$ separately, the convergence of the energy at fixed coupling used in Step 4 and the portmanteau inequality for the open set $\{v>H\}$ give the same uniform tails for $\lambda_\gamma\{E_L(X(t))>H\}$. No ultraviolet limit uniform in the coupling was used.

We now apply \cref{ch26:thm:energy-compact-containment}. We choose $R_j$ such that the energy tail at time $s_j=L^22^{-j}$ is smaller than $\eta2^{-j-1}$, uniformly in the coupling, and use the union bound. The compact set $\mathcal K(R)$ of that theorem, with $R=(R_j)_j$, gives the asserted common containment and the extraction of subsequences for $\WilsonTopology$ and for $\CoordMetric$. This proves item (2), except for the Sobolev images, which we treat in the next step.

\emph{Step 6: identification of the support.} Let $\lambda_*$ be a subsequential limit obtained from this extraction. All finite joint laws of regularized Wilson loops converge along the subsequence, since these coordinates are bounded and $\WilsonTopology$-continuous. The general sequence clause of \cref{ch26:thm:sobolev-image-limit} applies: the energies at every positive time are tight, as just proved, and the joint limit of the Wilson loops is given by the Borel probability measure $\lambda_*$. That clause gives convergence of the Sobolev images to $(i^{1,2})_\#\lambda_*$. By \cref{ch26:lem:sobolev-positive-time-energy}, for any $s,\delta>0$ the function
\[
 Z\longmapsto\min\{1,E_L(Z(s))/\delta\}
\]
is bounded and continuous in the Sobolev trajectory topology. Its expectation under $\lambda_\gamma$ tends to zero by item (1): for every $\varepsilon>0$, it is at most $\varepsilon/\delta+\lambda_\gamma\{E_L(X(s))>\varepsilon\}$. Its expectation under the limit is therefore zero. At each time $s_j$ we obtain $E_L(X(s_j))=0$, $\lambda_*$-almost surely. We take the countable intersection of these events of full measure. Since the energy does not increase along the flow (\cref{ch26:thm:energy-compact-containment}) and $s_j\downarrow0$, we have $E_L(X(t))=0$ for every $t>0$ on this event.

Since the energy is the sum of the squared norms of the curvature components, every smooth orbit at these times is flat. For a flat smooth connection the right side of the Yang--Mills heat equation vanishes, and the uniqueness of smooth solutions in \cref{ch21:thm:continuum-atlas} makes its future orbit constant. The trajectory relation then makes $X$ a single stationary flat trajectory on $(0,\infty)$.

This proves the support property for every subsequential limit for $\WilsonTopology$. If a subsequence converges only weakly for $\CoordMetric$, we apply the common compact containment again to extract a further subsequence that converges for $\WilsonTopology$. Since the identity map from $\WilsonTopology$ to $\CoordMetric$ is continuous by \cref{ch26:thm:wilson-borel-space}, the limit for $\CoordMetric$ coincides with the limit for $\WilsonTopology$; equivalently, their finite-dimensional laws of the determining coordinates agree, and the same theorem identifies the Borel probability measures. The limit for $\CoordMetric$ is therefore supported on stationary flat trajectories as well.

\emph{Step 7: the moduli space.} We include the classification of flat connections on the torus; it is standard, and we check its normalization. A smooth flat connection lifted to the universal cover $\R^3$ has a path-independent transport $P_A(x)$ from a fixed basepoint, with $dP_A=P_AA$ and $P_A(x+Le_i)=h_iP_A(x)$. Flatness makes the three matrices $h_i$ commute. Conversely, a commuting triple in $\SU$ is simultaneously diagonalizable, and it is realized by the constant flat connection $A_i=\vartheta_i\tau_3/L$ with $h_i=e^{\vartheta_i\tau_3}$. If two flat connections $A$ and $B$ have the same holonomies at the basepoint, then $k(x)=P_B(x)^{-1}P_A(x)$ is smooth and periodic and gives $A^k=B$, by the conventions for gauge transformations and transport in \cref{ch01:def:orbit-space}. Conjugate holonomies are handled by a constant gauge transformation at the basepoint. Two simultaneously diagonal triples are conjugate exactly when they agree or are related by the common Weyl inversion $\Toron\mapsto-\Toron$, and each angle has period $4\pi$. This proves the two displayed identifications, including the central points.

The map from the compact quotient of angles to stationary trajectories is continuous for $\WilsonTopology$, since every holonomy of a constant commuting connection around a loop depends continuously on the three cycle holonomies, through the integer winding vector of the loop. It is a bijection onto the stationary flat trajectories. The target is Hausdorff, since $\CoordMetric$ separates points by \cref{ch26:thm:wilson-borel-space}. A continuous bijection from a compact space onto a Hausdorff space is a homeomorphism, so the identification holds for $\WilsonTopology$ and also for $\CoordMetric$. Alternatively, the set of stationary flat trajectories is exactly $\mathcal K(0)$ in \cref{ch26:thm:energy-compact-containment}. Pulling back a probability measure supported on this set gives the asserted probability measure on the moduli space, which proves item (3).
\end{proof}

\begin{proof}[Proof of \cref{s2:thm:flat}]
Fix $L>0$, an odd integer $M\ge3$, and $n$ divisible by four, as in \cref{s2:thm:flat}, and set $n_*=n$. Let the hierarchy, in particular the integer $J$, and a ceiling $\gamma_0\in(0,1]$ be as in \cref{ch20:thm:common-parameters}. We choose an integer $k_0\ge0$ such that the comparison side $\bar n=n_*B^{k_0}$ satisfies the minimum-side condition and the condition on flat fields of \cref{ch30:def:paired-history}, and we apply \cref{ch30:thm:flat-supported-cluster-laws} with the original base $n_*$ and this comparison side. All these choices precede the coupling. By item~(4) of \cref{ch26:thm:full-M-ladder}, for every $0<\gamma\le\gamma_0$ the measure $\lambda_{L,\gamma,[n]_M}$ of \cref{s2:thm:main} coincides with the measure $\lambda_{L,\gamma,[n_*]}$ of \cref{ch26:cor:common-ladder-family} built from this hierarchy. Parts (1), (2), and (3) of \cref{s2:thm:flat} are therefore items (1), (2), and (3) of \cref{ch30:thm:flat-supported-cluster-laws}.
\end{proof}

\chapter{Normal fluctuations near regular commuting holonomies}\label{ch31:chapter}

This section studies the continuum measure $\lambda_\gamma$ of \cref{s2:thm:main} at weak coupling near a regular point of the space of flat connections, and proves \cref{s2:thm:regular}. We observe the holonomies $H=(H_1,H_2,H_3)$ of a trajectory at the fixed time $t=\theta L^2$ around the three coordinate cycles of $\Torus$, and their logarithms $X=\Log H\in\su^3\simeq\R^9$ in a fixed identity chart. Commuting triples correspond to the cone $\CommMan$. Away from the origin it is a five-dimensional manifold whose normal space $\NormalFiber y$ at $y$ has dimension four, and near a regular point we write $X=y+b$ with $y\in\CommMan$ and $b\in\NormalFiber y$. We prove three results. After localization to a fixed regular patch, the normalized normal component $\gamma^{-1/2}\NormalCov(y)^{-1/2}b$ is compared, in the weighted normal-bundle sense, with a standard Gaussian vector in $\NormalFiber y$ and the same $\gamma$-dependent tangential marginal, where $\NormalCov$ is the explicit covariance of \eqref{ch01:eq:normal-covariance} (\cref{ch31:thm:invariant-normal-bundle-gaussian}). The localized quadratic form $q_*/\gamma=b^{\mathsf T}\NormalCov(y)^{-1}b/(2\gamma)$ has the limit law with density $se^{-s}$ on $[0,\infty)$ (\cref{ch31:thm:inserted-chi-square-law}). The normalized regression residual variance $\SchurStat$ of \cref{s2:thm:regular} equals $2\gamma^2+o(\gamma^2)$ (\cref{ch31:thm:regular-toron-statistic}).

The following heuristic explains the coefficient. If $z=\gamma^{-1/2}\NormalCov(y)^{-1/2}b$ were exactly a standard Gaussian vector in four dimensions, independent of $y$, then $q_*/\gamma=\abs z^2/2$ would have mean $2$, second moment $6$, and variance $2$. The observables of \cref{s2:thm:regular} are $\ObsB=\psi$ and $\ObsA=\psi q_*$, where $\psi=\psi_0(y)\chi(b)$ is a fixed tangential cutoff times a normal cutoff equal to one near $b=0$. Omitting the normal cutoff, we set $B=\psi_0(y)$ and $A=\gamma B\abs z^2/2$. If $z$ is standard Gaussian and independent of $y$, the best affine predictor of $A$ from $B$ is $2\gamma B$, with mean square error $2\gamma^2\E B^2$, and dividing by $\E B^2$ gives $2\gamma^2$. The proofs control the effect of the normal cutoff. The coefficient $2$ is a property of four-dimensional Gaussian vectors, and a conditional normal Gaussian measure with the same covariance reproduces it (\cref{ch31:lem:reference-comparisons}). The theorems show that the continuum measure has this Gaussian behavior in the normal directions, with the precise covariance $\gamma\NormalCov(y)$, while its tangential marginal is not identified and may depend on $\gamma$. For comparison, the same statistic vanishes for the Abelian Maxwell measure with Haar cycle holonomies, and it is a positive constant independent of $\gamma$ for Gaussian holonomies with independent Haar factors (\cref{ch31:lem:reference-comparisons}).

Near a regular point the flat connections form a nondegenerate critical manifold of the action in the sense of Bott \cite{Bott1954CriticalManifolds}, and the $\sqrt\gamma$ scaling in the normal directions is the usual Laplace asymptotics transverse to such a manifold (see \cite{Wong2001AsymptoticIntegrals}). The uniform versions on the coarse lattice that we use are proved in \cref{ch27:chapter}. The treatment of zero-momentum contributions to Wilson loops in finite periodic volume by Coste, Gonz\'alez-Arroyo, Jurkiewicz, and Korthals Altes \cite{CosteEtAl1985ZeroMomentum} is a related antecedent; the observables, normalization, and regression functional used here are defined below.

The proof works at a finite lattice cutoff, under the conditioned Wilson measure $\nu=\nu_{N,n,\gamma}$ with $N=nB^K$ and the coarse side $n$ fixed before $\gamma$ varies. It rests on two ideas. First, we compare with a Gaussian only finitely many scale variables: the coarse field and the normalized fluctuation variables of the first $m$ renormalization group steps, counted from the coarse side. Their joint law is close to a Gaussian law in a space of fixed dimension, with error of order $\sqrt\gamma\abs{\log\gamma}$ (\cref{ch31:lem:weighted-prefix-gaussian}). Second, the remaining steps are controlled directly at the scale $\sqrt\gamma$ by \cref{ch30:chapter}: \cref{ch30:thm:scaled-matrix-tail} compares the flowed holonomies of the fine configuration with those of the finite-scale reconstruction, and \cref{ch30:lem:flat-gaussian-response-tail} bounds the part of the Gaussian covariance coming from the omitted steps. The Gaussian covariance of all $K$ steps is exactly the normal covariance of the finest lattice (\cref{ch27:lem:terminal-gaussian-telescope}), which converges to $\NormalCov$ as $N\to\infty$ (\cref{ch27:thm:flowed-log-covariance}). The resulting normalized moment errors have the form
\[
 C\bigl(\delta_m^{1/2}+\delta_m+N^{-2}\bigr)+e_m(\gamma),\qquad e_m(\gamma)\to0\ \text{as }\gamma\downarrow0\text{ for each fixed }m,
\]
where $\delta_m\to0$ is a fixed geometric envelope and $C$ does not depend on $m$. We then let $K\to\infty$ at fixed $\gamma$ and $m$, after removing the conditioning with \cref{ch20:cor:payment-all-powers} and passing to the continuum with \cref{ch26:thm:tier-one}; then $\gamma\downarrow0$ at fixed $m$; and finally $m\to\infty$. The constant $C_m$ in the finite-dimensional comparison may be very large; this is harmless because $m$ is fixed before $\gamma\to0$. The other inputs are the conditional fluctuation kernels and their means (\cref{ch10:thm:complete-white-law,ch10:thm:actual-means-and-scores}), the reconstruction maps (\cref{ch12:thm:replacement-family}), the flat refinements (\cref{ch11:lem:flat-lifts}), the parameter derivatives of the Wilson flow (\cref{ch22:thm:real-flow-variations}), the Laplace estimates and the normalization on the coarse lattice (\cref{ch27:lem:terminal-gaussian-telescope,ch27:cor:weighted-tube-density,ch27:thm:sharp-normalizer}), and the trace coordinates and conditioning identities of \cref{ch02:lem:seven-traces,ch02:lem:bounded-transfer}.

Besides \cref{s2:thm:regular}, two results of this section are used in \cref{ch32:chapter}: the uniform regularity of the finite-scale flowed holonomy map near every flat configuration, including the central triples (\cref{ch31:thm:prefix-regularity}), and the comparison measures (\cref{ch31:lem:gaussian-supremum,ch31:lem:reference-comparisons}).

The three main theorems are stated in \cref{ch31:sec:results} and proved in \cref{ch31:sec:proof-statistic,ch31:sec:chi-square,ch31:sec:invariant-normal-bundle-addendum}, after the auxiliary results of \cref{ch31:sec:gaussian-comparison,ch31:sec:covariance,ch31:sec:localization,ch31:sec:transport}; the section ends with the comparison measures (\cref{ch31:sec:references}) and the proof of \cref{s2:thm:regular}.

\section{Setting and main results}\label{ch31:sec:results}

\paragraph{Fixed data.}
Throughout this section we fix $L>0$, $\theta>0$, a horizon $T\ge\theta L^2$, an odd integer $M\ge3$, an integer $J\ge1$, $B=M^J$, a coupling ceiling $0<\gamma_0\le1$, and the construction parameters of \cref{ch30:def:paired-history}: the cutoff amplitude $A_{\rm w}$, the radii $r<\rho$, the reconstruction maps of \cref{ch12:thm:replacement-family}, the flow exponents $1/2<\alpflow<2/3$ and $\sigma_{\rm sm}$, and the contraction constant $a_{\rm map}$ with $a_{\rm map}\sqrt B<1$ and $\mathfrak q=Ba_{\rm map}^2<1$. All of these are chosen before $\gamma$ varies. We fix $n\in4\N$ satisfying the minimum-side conditions of \cref{ch30:def:paired-history}; in particular
\[
 2\pi/n<r_{\rm flat}/4,
\]
where $r_{\rm flat}<r$ is the flat margin of \cref{ch11:lem:flat-lifts}. For $K\ge0$ we set $N=nB^K$, let $\nu=\nu_{N,n,\gamma}$ be the conditioned Wilson measure of \cref{ch01:def:selected-law}, and let $\mu=\mu_{N,\gamma}$ be the Wilson measure. The renormalization group steps of the hierarchy are indexed by $j=1,\dots,K$, counted from the coarse side: the $j$-th step relates the lattices of sides $nB^{j-1}$ and $nB^j$. We write $w_j=(w_{j,r,e})_{r,e}$ for the normalized fluctuation variables of the $j$-th step, indexed by its $J$ intermediate scales $r$ and the links $e$, and $g_{j,r}$ for the coupling at the intermediate scale $r$, so that $g_{j,r}^2/\gamma$ is the reciprocal of a fixed lattice side.

Let $\mathcal H^K=(\mathcal H^K_i)_{i=1}^3$ be the triple of coordinate-cycle holonomies, based at the origin, of the Wilson-flowed fine configuration at time $\theta L^2$ (lattice time $4\theta L^2/a_N^2=4\theta N^2$), computed for the reconstructed configuration $\exp\widehat\theta_K$ of \cref{ch30:def:paired-history} in the gauge frame at the basepoint fixed by the reconstruction maps. We call $\mathcal H^K$ the flowed holonomy triple. For $0\le m\le K$ let $\Xi_m^K$ be the same triple for the finite-scale reconstruction $\exp\widehat\theta_K^0$, in which the coarse field and the normalized fluctuation variables of the first $m$ steps are those of the same sample and all normalized fluctuation variables of the steps after the $m$-th are set to zero. Both triples are random variables under $\nu$, defined in the same gauge frame at the basepoint, and both are flowed on the finest lattice.

Finally, $\lambda_\gamma=\OrbitLaw$ denotes the continuum measure on the trajectory space associated with the sequence $nB^K$ (\cref{ch26:cor:common-ladder-family}); by \cref{ch26:thm:full-M-ladder} it is the measure $\lambda_{L,\gamma,[n]_M}$ of \cref{s2:thm:main}. For a trajectory $X\in\OrbitSpace$, the coordinate-cycle holonomies of $X(\theta L^2)$ are defined up to simultaneous conjugation, and so are the coordinates introduced below; all observables we evaluate are invariant under simultaneous conjugation.

\paragraph{Constants.}
Unless stated otherwise, constants $c,C$ and thresholds in this section have the dependence described in item (6) of \cref{ch01:conv:constants}. They may depend on $n$, $L$, $\theta$, $M$, $J$, the construction parameters, the horizon, the flow exponents, the loop lengths, and the patches, tubes, test functions, and extensions fixed below, but not on $K$, $N$, the preceding classical depths, the index $m$, or $\gamma$ below the relevant threshold. A subscript $m$, as in $C_m$ or $\gamma_m$, allows additional dependence on $m$ (through the first $m$ steps and their finite dimensions); constants without this subscript do not depend on $m$. Further subscripts indicate dependence on moment orders, powers of $\gamma$, or test functions.

\paragraph{Regular coordinates.}
In the fixed identity chart we write $X=(x_1,x_2,x_3)=\Log H\in\R^9$, identifying $\su$ with $\R^3$ so that the bracket becomes the cross product. The cone of commuting triples is
\[
 \CommMan=\{y=(\vartheta_1u,\vartheta_2u,\vartheta_3u):\Toron\in\R^3,\ u\in S^2\},\qquad(\Toron,u)\sim(-\Toron,-u).
\]
On the regular region $0<r_0\le\abs\Toron\le r_1<\pi$ it is a smooth five-dimensional manifold, parametrized by the three angles $\Toron$ and the direction $u$. Its normal space at $y=(\vartheta_iu)_i$ is
\[
 \NormalFiber y=\Bigl\{b=(b_1,b_2,b_3):\ b_i\perp u,\ \sum_i\vartheta_ib_i=0\Bigr\}.
\]
The conditions $b_i\perp u$ leave six dimensions, and the relation $\sum_i\vartheta_ib_i=0$ removes two of them, which gives $\dim\NormalFiber y=4$. Simultaneous conjugation $H_i\mapsto gH_ig^{-1}$ acts on $\R^9$ by the same rotation $\Ad(g)$ in each component; it preserves $\CommMan$ and maps $\NormalFiber y$ isometrically onto $\NormalFiber{\Ad(g)y}$. Two of the five tangential directions of $\CommMan$ are orbits of this action, which is not removed by fixing a gauge at the basepoint.

We write $\Pi_{\Toron}=I-\Toron\Toron^{\mathsf T}/\abs\Toron^2$ and let $\NormalCov(y)$ be the positive definite matrix on $\NormalFiber y$ defined in \eqref{ch01:eq:normal-covariance}. By \cref{ch27:thm:flowed-log-covariance}, $\gamma\NormalCov(y)$ is the covariance of the linearized flowed cycle logarithms, projected to $\NormalFiber y$, under the Gaussian measure of the Maxwell quadratic form around the flat connection with holonomy logarithms $y$. It does not depend on $\gamma$, depends smoothly on $y$, is equivariant under simultaneous conjugation, and satisfies $cI\le\NormalCov\le CI$ on the regular region. For comparisons of vectors in $\R^9$ we extend the inverse covariance to the ambient matrix $P_{\NormalFiber y}\NormalCov(y)^{-1}P_{\NormalFiber y}$, which is smooth on the regular region and has the same quadratic form on $\NormalFiber y$. Normal matrices are expressed in smooth orthonormal frames of a finite bundle atlas.

For a positive semidefinite matrix $\Sigma$ we write $G_\Sigma$ for a centered Gaussian vector with covariance $\Sigma$, realized as a linear image of a standard Gaussian vector, so that $\Sigma$ may be singular. We write $G_d$ for a standard Gaussian vector in a $d$-dimensional Euclidean space and $\Gamma_y$ for the standard Gaussian measure on $\NormalFiber y$. For a bounded Lipschitz function $f$ we write $\norm f_{\rm BL}=\norm f_\infty+\Lip f$. Its dual distance is not the bounded-Lipschitz distance of \cref{ch01:sec:constants}, which uses the maximum of the two terms, but differs from it by at most a factor two.

\begin{definition}\label{ch31:def:regular-observables}
Fix compact regular patches $\mathsf P\subset\mathsf P^+\subset\mathsf P^{++}$ in $\CommMan\cap\{r_0\le\abs\Toron\le r_1\}$, invariant under simultaneous conjugation, each with nonempty relative interior and contained in the relative interior of the next, and radii $0<b_{\rm o}<b^+<b^{++}$. Put
\[
 \mathcal U=\{y+b:\ y\in\mathsf P,\ b\in\NormalFiber y,\ \abs b<b_{\rm o}\},
\]
and define $\mathcal U^+$ and $\mathcal U^{++}$ in the same way with $(\mathsf P^+,b^+)$ and $(\mathsf P^{++},b^{++})$. The radius $b^{++}$ is so small that $X=y+b$ are unique coordinates on $\mathcal U^{++}$ and that the closure of $\mathcal U^{++}$ lies in the identity chart at positive distance from its boundary. The following objects are fixed once, before $\gamma$ varies.
\begin{enumerate}
\item On the whole tube $\mathcal U^{++}$ put
\[
 q_*(y+b)=\frac12\,b^{\mathsf T}\NormalCov(y)^{-1}b .
\]
Outside $\mathcal U^{++}$, $q_*$ is a fixed bounded continuous nonnegative function, invariant under simultaneous conjugation; on $\SU^3$ it is evaluated through $X=\Log H$ and extended outside the identity chart by the same bounded function.
\item Let $\psi_0:\mathsf P\to[0,1]$ be smooth and invariant, with compact support in the relative interior of $\mathsf P$, and suppose that there exist nonempty open subsets $O_0,O_+$ of $\mathsf P$, invariant under simultaneous conjugation, and $b_*>0$ with $\psi_0=0$ on $O_0$ and $\psi_0\ge2b_*$ on $O_+$. Let $\chi$ be a fixed smooth invariant normal cutoff with $0\le\chi\le1$, equal to one near the zero section and supported in $\{\abs b<b_{\rm o}\}$; it is a smooth function on the normal bundle. Put $\psi(y+b)=\psi_0(y)\chi(b)$ on $\mathcal U$ and $\psi=0$ elsewhere.
\item Put $\ObsB=\psi$ and $\ObsA=\psi q_*$, regarded as functions on $\SU^3$ through $X=\Log H$ and extended by zero outside the identity chart.
\item A localizing weight is a function $\widetilde w(y+b)=w(y)\chi_w(b)$, extended by zero outside $\mathcal U$, where $w\ge0$ is smooth and invariant with compact support in the relative interior of $\mathsf P$, and $0\le\chi_w\le1$ is smooth, invariant, equal to one near $b=0$, and supported in $\{\abs b<b_{\rm o}\}$.
\end{enumerate}
For a probability measure $P$ and bounded real random variables $A,B$ with $\E_PB^2>0$ and $\Var_PB>0$, define
\begin{equation}\label{ch31:eq:statistic}
 \mathscr C(P;A,B)=\frac{\Var_PA-\Cov_P(A,B)^2/\Var_PB}{\E_PB^2},
\end{equation}
and set $\SchurStat=\mathscr C(\lambda_\gamma;\ObsA,\ObsB)$, with $\ObsA,\ObsB$ evaluated at the coordinate-cycle holonomies of $X(\theta L^2)$.
\end{definition}

Every localizing weight, $\psi$, and $\psi^2$ are supported in $\mathcal U\subset\mathcal U^{++}$, so the products $\widetilde wq_*^l$, $\psi q_*^l$, and $\psi^2q_*^l$ involve only the exact quadratic form $b^{\mathsf T}\NormalCov(y)^{-1}b/2$, which is nonnegative. The extension of $q_*$ outside $\mathcal U^{++}$ plays no role in any of the results. All further patches and tubes used in the proofs (the coarse tubes, the output tubes, and the auxiliary tubes) are chosen before $\gamma$ varies, nested and with positive margins, between $\mathcal U$ and $\mathcal U^{++}$ (respectively over patches contained in $\mathsf P^{++}$). By \cref{ch31:lem:regression} below, $\mathscr C(P;A,B)$ is the minimal mean square error of an affine predictor of $A$ from $B$, divided by $\E_PB^2$.

\paragraph{The envelope $\delta_m$.}
We fix $c,\epsilon>0$ such that
\[
 \delta_m=(1+m)^cB^{-\epsilon m},\qquad m\ge0,
\]
dominates the envelopes in \cref{ch30:thm:scaled-matrix-tail,ch30:lem:flat-gaussian-response-tail}, which have the same form. Then $\sup_m\delta_m<\infty$ and $\delta_m\to0$ as $m\to\infty$. This choice does not change the dependence of any constant on $m$.

\paragraph{Main results.}

\begin{theorem}\label{ch31:thm:regular-toron-statistic}
Evaluate $\ObsA=\psi q_*$ and $\ObsB=\psi$ at the coordinate-cycle holonomies of $X(\theta L^2)$. These are bounded continuous functions of the seven normalized traces of \cref{ch02:lem:seven-traces}, and they do not depend on $\gamma$. There exists $c>0$ such that, for all sufficiently small $\gamma>0$,
\[
 \E_{\lambda_\gamma}\ObsB^2\ge c,\qquad\Var_{\lambda_\gamma}\ObsB\ge c.
\]
For $f=\psi$ and $f=\psi^2$,
\[
 \E_{\lambda_\gamma}[fq_*]=2\gamma\,\E_{\lambda_\gamma}f+o(\gamma),\qquad
 \E_{\lambda_\gamma}[fq_*^2]=6\gamma^2\,\E_{\lambda_\gamma}f+o(\gamma^2),
\]
and the normalized regression residual variance satisfies
\[
 \SchurStat=2\gamma^2+o(\gamma^2)\qquad(\gamma\downarrow0).
\]
Further, there exists $C$ such that for every fixed $m\ge0$,
\[
 \limsup_{\gamma\downarrow0}\Bigl\lvert\frac{\SchurStat}{\gamma^2}-2\Bigr\rvert\le C\bigl(\delta_m^{1/2}+\delta_m\bigr),
\]
and the right side tends to zero as $m\to\infty$.
\end{theorem}

\begin{theorem}\label{ch31:thm:inserted-chi-square-law}
Let $\widetilde w=w\chi_w$ be a localizing weight with $w$ not identically zero, evaluated at the coordinate-cycle holonomies of $X(\theta L^2)$. There exist $c_w,\gamma_w>0$ such that $D_\gamma=\E_{\lambda_\gamma}\widetilde w\ge c_w$ for $0<\gamma\le\gamma_w$. For such $\gamma$ define the probability measure
\[
 \pi_\gamma(A)=\frac{\E_{\lambda_\gamma}\bigl[\widetilde w\,\one_{\{q_*/\gamma\in A\}}\bigr]}{\E_{\lambda_\gamma}\widetilde w},\qquad A\subset[0,\infty)\text{ Borel}.
\]
As $\gamma\downarrow0$, $\pi_\gamma$ converges weakly to the law of $\abs{G_4}^2/2$, which has density $se^{-s}$ on $[0,\infty)$. Equivalently, for every bounded continuous $f:[0,\infty)\to\R$,
\[
 \frac{\E_{\lambda_\gamma}[\widetilde w\,f(q_*/\gamma)]}{\E_{\lambda_\gamma}\widetilde w}\longrightarrow\E f(\abs{G_4}^2/2)=\int_0^\infty f(s)\,se^{-s}\,ds.
\]
Further, there exist $C_w$, independent of $m$, and for each fixed $m\ge0$ a function $e_{m,w}$ with $e_{m,w}(\gamma)\to0$ as $\gamma\downarrow0$, such that for every bounded Lipschitz $f$ and all sufficiently small $\gamma$, depending on $m$,
\[
 \Bigl\lvert\int f\,d\pi_\gamma-\E f(\abs{G_4}^2/2)\Bigr\rvert\le\norm f_{\rm BL}\bigl[C_w(\delta_m^{1/2}+\delta_m)+e_{m,w}(\gamma)\bigr].
\]
\end{theorem}

Since $q_*\ge0$ on the support of $\widetilde w$, the measure $\pi_\gamma$ is a probability measure on $[0,\infty)$.

\begin{theorem}\label{ch31:thm:invariant-normal-bundle-gaussian}
Let $\widetilde w$, $D_\gamma$, $c_w$, and $\gamma_w$ be as in \cref{ch31:thm:inserted-chi-square-law}. On $\{\widetilde w\ne0\}$ write the logarithm of the coordinate-cycle holonomy triple of $X(\theta L^2)$ as $y_\gamma+b_\gamma$ and set
\[
 z_\gamma=\gamma^{-1/2}\NormalCov(y_\gamma)^{-1/2}b_\gamma\in\NormalFiber{y_\gamma},
\]
where $\NormalCov(y)^{-1/2}$ is the positive inverse square root on $\NormalFiber y$. These coordinates are defined up to simultaneous conjugation, and any representative may be used in the invariant expressions below. Let $\mathsf P'\subset\mathsf P^{++}$ be a compact invariant regular patch containing the support of $w$ in its relative interior. For a bounded continuous function $F$ on the normal bundle $\{(y,z):y\in\mathsf P',\ z\in\NormalFiber y\}\subset\R^9\times\R^9$, invariant under $(y,z)\mapsto(\Ad(g)y,\Ad(g)z)$ for $g\in\SU$, put
\[
 \overline F(y)=\int_{\NormalFiber y}F(y,z)\,\Gamma_y(dz).
\]
Products with $\widetilde w$ are defined to be zero where $\widetilde w=0$. Then
\begin{equation}\label{ch31:eq:invariant-normal-bundle-comparison}
 \frac{\E_{\lambda_\gamma}[\widetilde w\,F(y_\gamma,z_\gamma)]-\E_{\lambda_\gamma}[\widetilde w\,\overline F(y_\gamma)]}{D_\gamma}\longrightarrow0\qquad(\gamma\downarrow0).
\end{equation}
Let $\mathsf P'_{\rm orb}=\mathsf P'/\Ad(\SU)$, with its quotient Borel $\sigma$-algebra, and write $[y]$ for the class of $y$. The tangential marginal of the localized measure is the probability measure
\[
 \rho_\gamma(A)=D_\gamma^{-1}\,\E_{\lambda_\gamma}\bigl[\widetilde w\,\one_{\{[y_\gamma]\in A\}}\bigr],\qquad A\subset\mathsf P'_{\rm orb}\text{ Borel},
\]
the function $\overline F(y)$ depends only on $[y]$, and
\[
 D_\gamma^{-1}\,\E_{\lambda_\gamma}[\widetilde w\,\overline F(y_\gamma)]=\int_{\mathsf P'_{\rm orb}}\overline F(y)\,\rho_\gamma(d[y]).
\]
If $F$ is bounded Lipschitz for the Euclidean distance of $\R^9\times\R^9$, then the absolute value of the left side of \eqref{ch31:eq:invariant-normal-bundle-comparison} is at most
\begin{equation}\label{ch31:eq:normal-bundle-ordered-error}
 \norm F_{\rm BL}\bigl[C_w(\delta_m^{1/2}+\delta_m)+e_{m,w}(\gamma)\bigr]
\end{equation}
for every sufficiently large fixed $m$ and all sufficiently small $\gamma$, depending on $m$, where $C_w$ does not depend on $m$ or $F$, and $e_{m,w}(\gamma)\to0$ as $\gamma\downarrow0$ for each fixed $m$.
\end{theorem}

\begin{remark}\label{ch31:rem:scope}
In the three theorems the continuum limit is taken first, at fixed $\gamma$. The proofs take the limits in the order $K\to\infty$ at fixed $\gamma$ and $m$, then $\gamma\downarrow0$ at fixed $m$, then $m\to\infty$. Only bounded observables, not divided by powers of $\gamma$, are compared between $\nu$ and $\mu$, and no rate of convergence uniform in $\gamma$ is used or asserted. The tangential marginal $\rho_\gamma$ is not identified: \cref{ch31:thm:invariant-normal-bundle-gaussian} states that the normal fluctuations are Gaussian over this marginal, not that the pair $(y_\gamma,z_\gamma)$ converges to a fixed limit law. Finally, \cref{ch31:thm:regular-toron-statistic} identifies no corrections to the coefficient $2$, which is the coefficient of a four-dimensional Gaussian vector and is reproduced by the conditional normal Gaussian measure of \cref{ch31:lem:reference-comparisons}(4).
\end{remark}

\begin{remark}\label{ch31:rem:nonradial}
\Cref{ch31:thm:invariant-normal-bundle-gaussian} contains more information than the law of $\abs{z_\gamma}^2/2=q_*/\gamma$. For example,
\[
 F(y,z)=\frac{\abs{z_1}^2-\abs{z_2}^2}{1+\abs z^2}
\]
is bounded, Lipschitz, and invariant, and it requires no choice of a color frame. At $y=(0,0,ru)$ with $r_0<r<r_1$, its values at $(z_1,z_2,z_3)=(sv,0,0)$ and at $(0,sv,0)$, with $v\perp u$, are opposite, although the two points have the same radius. In general, writing $R=\abs{G_4}$ and $\Pi=\Pi_{\Toron}$,
\[
 \overline F(y)=\frac{\Pi_{11}-\Pi_{22}}2\,\E\frac{R^2}{1+R^2}.
\]
Indeed, $\NormalFiber y=\Toron^\perp\otimes u^\perp$, so the quadratic form $b\mapsto\abs{b_i}^2$ has trace $2\Pi_{ii}$ on the four-dimensional space $\NormalFiber y$, and the conditional expectation of $\abs{z_i}^2$ given $\abs z=R$ under $\Gamma_y$ is $R^2\Pi_{ii}/2$. In the theorem, both $\overline F$ and the normalization of $b_\gamma$ are evaluated at $y_\gamma$, and the normalization is by $D_\gamma$.
\end{remark}

\section{The coarse marginal and the finite-dimensional Gaussian comparison}\label{ch31:sec:gaussian-comparison}

\begin{definition}\label{ch31:def:normal-response-rows}
Let $\widehat\nu=(T_M^{JK})_\#\nu$ be the law of the coarse field $V=T_M^{JK}U$ under $\nu$. It has the density
\[
 d\widehat\nu=\widehat Z^{-1}\one_{D_r}\,e^{-nE_{JK,\mathrm{sat}}/\gamma-\overline R_{K,\gamma}}\,dH_n,\qquad
 \overline R_{K,\gamma}=R_{K,\gamma}-R_{K,\gamma}(I),
\]
where $E_{JK,\mathrm{sat}}$ is the gauge-invariant extension of the effective classical action $E_{JK}$ from $B_r$ to $D_r$ of \cref{ch08:thm:compact-overlap} (that is, $E_{JK,\mathrm{sat}}(U)=E_{JK}(U^k)$ whenever $U^k\in B_r$), $R_{K,\gamma}$ is the effective interaction after $K$ renormalization group steps, of classical depth $JK$, $\overline R_{K,\gamma}$ is the centered effective interaction, and $\widehat Z$ is the normalizing constant of this density; it is the normalizing constant of \cref{ch27:thm:sharp-normalizer}.

Near the flat configurations of $\Conf n$ whose holonomy logarithms lie in $\mathsf P^{++}$ we use the finite normal atlas $V=V(y,v)$ of \cref{ch27:lem:terminal-gaussian-telescope}. Here $y\in\CommMan$ is the logarithm of the holonomy triple of the flat configuration $V(y,0)$, and $v$ is a normal variable of dimension
\[
 d_{\rm reg}=6n^3-2,
\]
whereas $\dim\NormalFiber y=4$. A coarse regular tube is a set $\{V(y,v):y\in\mathsf P_{\rm c},\ \abs v\le\varepsilon_{\rm c}\}$, where $\mathsf P_{\rm c}\subset\mathsf P^{++}$ is a compact invariant regular patch and $\varepsilon_{\rm c}>0$ is fixed. Put
\[
 H_K(y)=D_v^2(nE_{JK})(V(y,0)),\qquad z_0=\gamma^{-1/2}H_K(y)^{1/2}v.
\]
Let $\mathscr H_K$ denote the triple of coordinate-cycle holonomies of the Wilson-flowed fine configuration at time $\theta L^2$, regarded as a function of the coarse coordinates $(y,v)$ and of all normalized fluctuation variables $(w_1,\dots,w_K)$. Evaluate derivatives at the zero-fluctuation reconstruction of the flat coarse field $V(y,0)$, that is, at the sequence of flat refinements of $V(y,0)$ obtained with $w=0$. Let $T_{0,K}$ be the derivative in $v$ of $P_{\NormalFiber y}(\Log\circ\mathscr H_K)$ there, and define
\[
 A_{0,K}=T_{0,K}H_K^{-1/2},\qquad
 A_{j,K}=\gamma^{-1/2}P_{\NormalFiber y}D_{w_j}(\Log\circ\mathscr H_K)\big|_{\rm flat},\qquad1\le j\le K.
\]
The Hessian normalization of each step at the flat background and the factors $g_{j,r}/\sqrt\gamma$ are included in $A_{j,K}$, exactly once. These deterministic matrices do not depend on $\gamma$. Put
\[
 \Sigma_m^K(y)=A_{0,K}A_{0,K}^{\mathsf T}+\sum_{j=1}^mA_{j,K}A_{j,K}^{\mathsf T},\qquad0\le m\le K.
\]
\end{definition}

The matrix $\Sigma_m^K(y)$ is the covariance of the image, under the linearized normal response, of independent standard Gaussian vectors placed in the coarse normal variable and in the first $m$ steps. We call the matrices $A_{j,K}$ the linear response matrices. On a sample, $\mathscr H_K$ takes the value $\mathcal H^K$, the flowed holonomy triple of \cref{ch30:def:paired-history}, in the same gauge frame at the basepoint. In the notation of \cref{ch27:lem:terminal-gaussian-telescope}, $H_K=H_K^{\mathrm{act}}$, the Hessian of the action phase $nE_{JK}$. For $j\ge1$ the matrices $A_{j,K}$ coincide with the matrices $\mathsf A_{j,K}$ of \cref{ch30:lem:flat-gaussian-response-tail}, as shown in the proof of \cref{ch31:thm:normal-covariance-calibration}.

\paragraph{Hypotheses of the earlier results.}
We record how the hypotheses of the results used below are met. None of these choices changes as $\gamma$ varies.

\emph{Flat refinements.} Since $2\pi/n<r_{\rm flat}/4$ and $r_{\rm flat}<r$ lies below every fixed margin of the constrained minimizers, of the inverse of the block averaging constraint, of the Haar disintegration densities, and of the gauge charts, every flat coarse field has a commuting representative with link logarithms of norm at most $2\pi/n$. By \cref{ch11:lem:flat-lifts}, its zero-fluctuation reconstruction is the sequence of flat refinements, and it lies inside all these coordinate domains with a positive margin at every depth. On the fixed coarse lattice the compact set of flat configurations has a neighborhood in $D_r$ independent of the depth and of $\gamma$. This verifies the geometric hypothesis in every application of \cref{ch27:lem:terminal-gaussian-telescope} below.

\emph{The coarse normal atlas.} The dimension in the Laplace integral on the coarse lattice is $d_{\rm reg}=\mathfrak d_n=6n^3-2$, the regular normal rank of \cref{ch27:lem:terminal-gaussian-telescope}, not four, and $d_{\rm reg}/2=3n^3-1$. We take the finite normal atlas on relatively compact smooth subcharts, in rooted spanning-tree gauge coordinates, whose charts and gauge transformations extend smoothly to neighborhoods of their closures. Their representatives and the closed normal tubes lie strictly inside the outer ball $B_\rho$, hence inside $B_{(1-\eta)\rho}$ for a fixed $0<\eta<1$, and all chart and gauge jets are bounded on these closures. We use the derivative bounds for the amplitude of the coarse density only on these subcharts; their constants may depend on $n$, $\eta$, the chart and gauge jets, and the outer domains, but not on the depth or on $\gamma$. In this atlas the density of $\widehat\nu$ is
\[
 \widehat Z^{-1}a_{K,\gamma}(y,v)\,e^{-nE_{JK}(V(y,v))/\gamma}\,dy\,dv,\qquad a_{K,\gamma}=e^{-\overline R_{K,\gamma}}\,J(y,v),
\]
where $J$ is the density of the product Haar measure in these coordinates, including the partition of unity of the atlas. On each compact subpatch, before the partition is applied, $a_{K,\gamma}$ is bounded above and below by positive constants and is uniformly Lipschitz in $v$. These are hypotheses of the coarse family of \cref{ch27:lem:terminal-gaussian-telescope}, which also has $nE_{JK,\mathrm{sat}}\ge\kappa_nE_0$ on its support and $\abs{\overline R_{K,\gamma}}\le C_n$. The phase and amplitude are smooth in the fixed charts, and the derivative bounds on the effective interaction in that family imply the amplitude bounds uniformly in the depth and in $\gamma$. In particular all phase, amplitude, and cutoff data are jointly Borel, $H_K$ is measurable, and the phase is coercive on each chosen cutoff support. These facts verify the measurability, spectral, Lipschitz, and coercivity hypotheses of \cref{ch27:lem:uniform-tube-laplace}, on which the coarse Laplace formula rests. The partition of the atlas is absorbed into the measurable tangential weights, after the positive bounds on the amplitude have been used.

\emph{Coordinate domains of the reconstruction.} Every coarse field in the support of $\widehat\nu$ has a representative in $B_r$; the reconstruction maps take values in the inner coordinate domain, and the larger complex images lie inside $B_{\rho/2}$. The products of coarse and free coordinates lie strictly inside the nested domains $\mathscr D_{\rm in}\Subset\mathscr D_{\rm mid}\Subset\mathscr D_{\rm out}$ of \cref{ch12:thm:replacement-family}, and every intervening constrained minimizer, inverse, logarithm, and Haar disintegration density is defined there. In terms of majorizing series, the radius of the coarse field plus the fixed radius of the free coordinates lies strictly below the radius of the outer domain and below the radius of convergence of the series. These are the hypotheses of \cref{ch12:thm:replacement-family} on the images of the reconstruction maps; no auxiliary integral is evaluated outside $B_r$.

\emph{Couplings and cutoffs.} Let $t_*>0$ be the common coupling ceiling in \cref{ch10:thm:complete-white-law,ch10:thm:actual-means-and-scores}. At the $j$-th step we set
\begin{equation}\label{ch31:eq:common-kernel-gate}
 t_j=M^{(J-1)/2}\sqrt{\gamma/(nB^j)},\qquad p_j=A_{\rm w}\log(1/t_j),\qquad t_1^2=\gamma/(Mn).
\end{equation}
We keep the ceiling $\gamma_0$ for the bound on the small-field failure probability and for the continuum limit theorem. At the fixed side $n$ we fix a threshold
\begin{equation}\label{ch31:eq:weak-coupling-threshold}
 0<\gamma_W(n)\le\gamma_0,
\end{equation}
and all estimates below are restricted to $0<\gamma\le\gamma_W(n)$. The threshold may depend on $n$ and the fixed data, but not on $K$, $m$, or $\gamma$. It is so small that $t_1\le t_*$, $p_1\ge1$, $Ct_jp_j\le1/2$, and the Hessian bound of \cref{ch10:thm:complete-white-law} and the smallness condition on $t_jp_j^3$ of \cref{ch10:thm:actual-means-and-scores} hold for every $j\ge1$. One choice serves all $j$: we have $t_j\le t_1$, and each function $t^a\log^b(1/t)$ needed here is increasing on a sufficiently small fixed interval, since its derivative has the sign of $a\log(1/t)-b$. We also require that $t_1p_1$ fit within the fixed margin of the coordinate domains for the free coordinates. No radius, cutoff, reconstruction threshold, or side changes as $\gamma$ varies. Later reductions of the threshold concern only $\gamma_W(n)$, and every threshold $\gamma_m$ below is taken at most $\gamma_W(n)$. The reconstruction maps preserve the conditional potential, the product of cutoff balls, the normalized conditional kernels, and the coarse field. In particular, the two theorems of \cref{ch10:chapter} quoted above apply to every conditional kernel in this section, uniformly in the coarse field, the side, and the preceding depth. We write $E$ for their common bound $E_*$ on the effective interaction.

\emph{Disintegration.} At finite $K$ we have the backward disintegration
\begin{equation}\label{ch31:eq:product-disintegration}
 d\nu=d\widehat\nu(V)\prod_{j=1}^Kk_j(V,w_1,\dots,w_{j-1};dw_j),
\end{equation}
where $k_j$ is the conditional fluctuation kernel of the $j$-th step, given the coarse field and the earlier steps. Restricting $\nu$ to an event depending only on the coarse field multiplies the first factor by an indicator and leaves the kernels $k_j$ unchanged. Each $k_j$ still integrates to one, including its Haar disintegration density, its determinant, and the input effective interaction in its potential. Conditioning further on $y$ changes the conditional law of $v$ in the first factor and leaves the same finer kernels. All conditional statements are understood for a version defined for almost every $y$; their uniform bounds hold on the whole compact patch wherever that version is defined by the displayed smooth densities.

\begin{lemma}\label{ch31:lem:weighted-prefix-gaussian}
Use \cref{ch31:def:normal-response-rows}, the disintegration \eqref{ch31:eq:product-disintegration}, and a fixed coarse regular tube, and condition on the coarse tangential coordinate $y$. For every fixed $m\ge0$ there exists $\gamma_m>0$ such that the following holds uniformly in $K\ge m$ and $0<\gamma\le\gamma_m$. Let $\mathcal F_{j-1}$ be the $\sigma$-algebra generated by the coarse field and the normalized fluctuation variables of the first $j-1$ steps, let $\bar w_j=\E(w_j\mid\mathcal F_{j-1})$ be the conditional mean under the conditional fluctuation kernel $k_j$, and put
\[
 Z_{K,m}=A_{0,K}(y)z_0+\sum_{j=1}^mA_{j,K}(y)(w_j-\bar w_j).
\]
For every fixed $s\ge0$ and every jointly Borel family of real functions $F_y$ on $\NormalFiber y$ with $\abs{F_y(z)}\le C_F(1+\abs z^s)$ in the finite smooth bundle atlas,
\[
 \bigl\lvert\E[F_y(Z_{K,m})\mid y]-\E F_y(G_{\Sigma_m^K(y)})\bigr\rvert\le C_{m,s}C_F\sqrt\gamma\,(1+\abs{\log\gamma}).
\]
All fixed moments of $Z_{K,m}$ and of its partial sums are bounded by constants $C_{m,s}$. More strongly, the same polynomially weighted comparison holds for the joint vector $(z_0,w_1-\bar w_1,\dots,w_m-\bar w_m)$ against a standard Gaussian vector of the same fixed finite dimension. The restriction to the coarse tube changes only the first factor of \eqref{ch31:eq:product-disintegration}; no conditional kernel and no nonlinear reconstruction is evaluated at a Gaussian argument.
\end{lemma}

\begin{proof}
We first bound each conditional kernel and the probability that its variables come close to the boundary of the cutoff product (Steps 1 and 2). We then control the linear term of the conditional potential (Step 3), compare each conditional density with a Gaussian density in a weighted norm (Step 4), and treat the coarse variable (Step 5). Finally, a telescoping argument replaces the variables one at a time by Gaussian variables (Step 6), and we pass to the linear image (Step 7).

\paragraph{Step 1: the conditional kernels.}
Fix the coarse field and the first $j-1$ steps in the coordinate domains. By \cref{ch10:thm:complete-white-law}, whose conclusions are preserved by \cref{ch12:thm:replacement-family}, the kernel $k_j$ on the product $\Omega_j\subset\R^{D_j}$ of cutoff balls satisfies
\[
 \begin{gathered}
 k_j(dw)=Z_j^{-1}\one_{\Omega_j}e^{-V_j(w)}\,dw,\qquad\norm{D^2V_j-I}\le\epsilon_j,\\
 \Var F\le2\E\abs{\nabla F}^2,\qquad\Ent(F^2)\le4\E\abs{\nabla F}^2,
 \end{gathered}
\]
where $\epsilon_j\le C\{t_jp_j+t_j^2(1+E)\}$ under the condition $Ct_jp_j<1/2$, with $t_j,p_j$ as in \eqref{ch31:eq:common-kernel-gate}, and $D_j\le9J(nB^j)^3$. By \cref{ch10:thm:actual-means-and-scores}, the conditional mean satisfies
\begin{equation}\label{ch31:eq:actual-white-mean}
 \norm{\bar w_j}_\infty\le Ct_j\norm{\widehat\theta_{j-1}}_\infty\le Ct_jr,
\end{equation}
where $\widehat\theta_{j-1}$ is the logarithm of the reconstructed field after $j-1$ steps. For $j\le m$ the dimension $D_j$ is fixed, and we have $\abs{\bar w_j}\le C_m\sqrt\gamma$ and $\epsilon_j\le C_m\sqrt\gamma(1+\abs{\log\gamma})$. These bounds are uniform over all earlier variables in the coordinate domains and over $K$.

\paragraph{Step 2: concentration and an interior cutoff.}
Let $f$ be a $1$-Lipschitz function of $w$, and let $\Lambda(\lambda)=\log\E e^{\lambda(f-\E f)}$. Inserting $e^{\lambda f/2}$ into the logarithmic Sobolev inequality, we find $\lambda\Lambda'-\Lambda\le\lambda^2$, which implies $\Lambda(\lambda)\le\lambda^2$. Applying this also to $-f$ and choosing $\lambda=u/2$ in Markov's inequality, we obtain $\Prob\{\abs{f-\E f}\ge u\}\le2e^{-u^2/4}$; this is the Herbst argument (see \cite[Section~2.3]{Ledoux1999}). Lipschitz functions are covered by smooth approximation on the compact product. Since $t_j=c_{n,M,J}\sqrt\gamma B^{-j/2}$ and $p_j=A_{\rm w}\log(1/t_j)$, we may decrease $\gamma_m$ so that $Ct_jr\le p_j/(4\sqrt3)$ and $p_j\ge1$ for $j\le m$. If a three-dimensional block $w_a$ has $\abs{w_a}\ge p_j/2$, then one of its scalar coordinates deviates from its conditional mean by at least $p_j/(4\sqrt3)$. A union bound over the scalar coordinates yields
\[
 \Prob\Bigl\{\max_a\abs{w_a}\ge p_j/2\Bigr\}\le2D_je^{-p_j^2/192}.
\]
Let $0\le\chi\le1$ be the product radial cutoff equal to one on the balls of half the cutoff radius and zero outside the balls of three quarters of it. Then $\chi\in C_c^\infty(\Omega_j)$, $\abs{\nabla\chi}\le C\sqrt{D_j}/p_j$, and $q_j^{\rm cut}=\Prob(\chi<1)\le CD_je^{-cp_j^2}$. At fixed $m$ we have $p_j\ge c\abs{\log\gamma}-C_m$. This implies that $q_j^{\rm cut}$ and the standard Gaussian mass outside $\Omega_j$ are $O_{m,q}(\gamma^q)$ for every fixed $q>0$; polynomially weighted Gaussian tails have the same property, with the fixed moment order in the constant. Decreasing $\gamma_m$ further, we may assume $q_j^{\rm cut}\le1/2$, $\abs{\bar w_j}\le1$, and $\epsilon_j\le1/4$ for $j\le m$.

\paragraph{Step 3: the linear term.}
We write $D=D_j$, $\mu=\bar w_j$, $\epsilon=\epsilon_j$, and
\[
 \begin{gathered}
 V_j(w)-V_j(0)=\abs w^2/2+\ell\cdot w+R(w),\qquad\ell=\nabla V_j(0),\\
 \abs{\nabla R(w)}\le\epsilon\abs w,\qquad\abs{R(w)}\le\epsilon\abs w^2/2.
 \end{gathered}
\]
The bounds on $R$ follow from Taylor's formula along radial segments, since the product is convex and contains zero. Applying the Poincar\'e inequality to each coordinate, we have $\E\abs w^2\le2D+\abs\mu^2$. Integrating $\nabla(\chi e^{-V_j})$ over $\Omega_j$, which gives zero because $\chi$ has compact support in the interior, even at the corners of the product, we obtain
\begin{equation}\label{ch31:eq:density-interior-score}
 \ell\,\E\chi=\E\nabla\chi-\mu+\E[(1-\chi)w]-\E[\chi\nabla R(w)].
\end{equation}
Since $\nabla\chi$ is supported on $\{\chi<1\}$, we have $\abs{\E\nabla\chi}\le C\sqrt D\,q_j^{\rm cut}/p_j$. By the Cauchy--Schwarz inequality, $\abs{\E[(1-\chi)w]}\le\sqrt{q_j^{\rm cut}}(\E\abs w^2)^{1/2}$, and $\abs{\E[\chi\nabla R(w)]}\le\epsilon(\E\abs w^2)^{1/2}$. Since $\E\chi\ge1/2$, we obtain
\[
 \abs\ell\le C_m\bigl\{\sqrt\gamma+\epsilon+\sqrt{q_j^{\rm cut}}\bigr\}\le C_m\sqrt\gamma(1+\abs{\log\gamma}).
\]
Here we used the bound on the conditional mean $\mu$ from Step 1, not that $\mu$ vanishes. A bound on $D^2V_j-I$ alone would not control the linear coefficient $\ell$.

\paragraph{Step 4: weighted density comparison.}
Let $U=V_j-V_j(0)$. When $\epsilon\le1/4$, the preceding bounds imply $U(w)\ge\abs w^2/4-C\abs\ell^2$. After a further reduction of $\gamma_m$ we have $\abs\ell\le1$, and the exponential-difference identity \eqref{ch27:eq:exponential-difference}, used in the proof of \cref{ch27:cor:weighted-tube-density}, gives on $\Omega_j$
\[
 \bigl\lvert e^{-U(w)}-e^{-\abs w^2/2}\bigr\rvert\le C\bigl(\abs\ell\abs w+\epsilon\abs w^2\bigr)e^{-c\abs w^2}.
\]
We extend $e^{-U}$ by zero outside $\Omega_j$, integrate against $1+\abs w^s$, bound the Gaussian mass of the complement of $\Omega_j$ by Step 2, and compare the two normalizing constants. Since the Gaussian integral is $(2\pi)^{D/2}$, both normalizing constants have a common positive lower bound at this fixed $D$. Then the normalized conditional density $r_j$ of $w_j$ satisfies
\begin{equation}\label{ch31:eq:weighted-fiber-density}
 \int(1+\abs w^s)\abs{r_j(w)-\phi_D(w)}\,dw\le C_{m,s}\sqrt\gamma(1+\abs{\log\gamma}),
\end{equation}
where $\phi_D$ is the standard Gaussian density in $\R^D$. In particular all fixed uncentered conditional moments are bounded. The same bound holds for $x=w-\mu$ against $\phi_D(x)$. Indeed, translation changes the polynomial weights by a bounded factor when $\abs\mu\le1$, and
\[
 \phi_D(x+\mu)-\phi_D(x)=\int_0^1\mu\cdot\nabla\phi_D(x+u\mu)\,du
\]
has weighted $L^1$ norm at most $C_{D,s}\abs\mu$. No derivative of the mean in the earlier variables is needed.

\paragraph{Step 5: the coarse variable.}
We condition on $y$ in the coarse tube. The weighted comparison of the conditional density of $z_0$ with $\phi_{d_{\rm reg}}$ is given by \cref{ch27:cor:weighted-tube-density}, together with the extension to the whole tube established in its proof. That proof verifies the coercivity of the phase on the whole tube, the bounds on the amplitude, and the lower bound on the normalizing constant of the tube for the coarse family of \cref{ch27:lem:terminal-gaussian-telescope}, uniformly in $K$. The chart and amplitude checks recorded above supply the data on the subcharts. The comparison error for the coarse variable is $C_{n,s}\sqrt\gamma$. As noted after \eqref{ch31:eq:product-disintegration}, the restriction to the coarse tube leaves the finer kernels unchanged; this also follows from the fixed-target statement of \cref{ch10:thm:complete-white-law}. All bounds of Steps 1--4 hold under this conditional probability.

\paragraph{Step 6: substitution of Gaussian variables.}
Let $X_0=z_0$ and $X_j=w_j-\bar w_j$ for $1\le j\le m$, and let $F$ be a Borel function of $(X_0,\dots,X_m)$ bounded by $1+\abs{(X_0,\dots,X_m)}^s$. For $0\le j\le m$ let $I_j$ be the expectation of $F$ when the arguments $0,\dots,j$ are $X_0,\dots,X_j$ and the arguments $j+1,\dots,m$ are replaced by independent standard Gaussian vectors, independent of everything else. For $j\ge1$, integrating out these Gaussian vectors gives a function of the current variable bounded by
\[
 C_{m,s}\bigl(1+\abs{(X_0,\dots,X_{j-1})}^s+\abs{X_j}^s\bigr).
\]
For fixed values of the earlier variables, \eqref{ch31:eq:weighted-fiber-density} in its translated form bounds the change from a Gaussian $j$-th argument to $X_j$ by $C_{m,s}\sqrt\gamma(1+\abs{\log\gamma})$ times $1+\abs{(X_0,\dots,X_{j-1})}^s$. Taking expectations, we find that $\abs{I_j-I_{j-1}}$ is at most $C_{m,s}\sqrt\gamma(1+\abs{\log\gamma})$ times $\E(1+\abs{(X_0,\dots,X_{j-1})}^s)$. This expectation is uniformly bounded: the moments of the coarse variable follow from the corollary of Step 5, each conditional variable has all fixed moments by Step 4, and finite-dimensional norm inequalities bound the whole vector. The centered variables are measurable functions of the earlier variables, so no inverse transformation of a Gaussian argument is required. Finally the coarse argument in $I_0$ is replaced by a Gaussian one using Step 5. Summing the finitely many differences proves the joint weighted comparison. The Gaussian arguments enter only $F$, never a reconstruction, a conditional mean, or a conditional kernel.

\paragraph{Step 7: the linear image.}
The exact Gaussian decomposition of \cref{ch27:lem:terminal-gaussian-telescope} includes the bound
\begin{equation}\label{ch31:eq:row-energy}
 \norm{A_{0,K}}_{\rm HS}^2+\sum_{j=1}^K\norm{A_{j,K}}_{\rm HS}^2\le C.
\end{equation}
This implies that the linear map $(X_0,\dots,X_m)\mapsto A_{0,K}X_0+\sum_{j=1}^mA_{j,K}X_j$ has operator norm bounded uniformly in $K$ and $m$. Applying the joint comparison to $F_y$ composed with this map, which has polynomial growth with a fixed bound, proves the stated estimate. The Gaussian image has covariance $\Sigma_m^K(y)$ by definition, and the argument covers singular covariances. The same norm bound and the moments of each argument give the bounds on all moments of the partial sums. The kernels and the conditional means are Borel, as normal integrals of smooth conditional densities, and the Borel hypothesis on $F_y$ together with Fubini's theorem justifies every substitution of a test function and every integration in $y$.
\end{proof}

\section{Finite-scale reconstructions and the normal covariance}\label{ch31:sec:covariance}

The proofs in this subsection use coordinates $q_{j,r}=g_{j,r}w_{j,r}$ on fixed finite lattices; as coordinates they do not depend on $\gamma$, and all domains below are chosen independently of $\gamma$ and of the number of later steps.

\begin{theorem}\label{ch31:thm:prefix-regularity}
Fix $m\ge0$, and express the triple $\Xi_m^K$ as a function of the coarse coordinates and of the coordinates $q_{j,r}=g_{j,r}w_{j,r}$, $1\le j\le m$, of the first $m$ steps. There exist a neighborhood of its flat inputs (the inputs whose coarse field is flat and whose coordinates of the first $m$ steps vanish) and a constant $C_m$ such that, on this neighborhood,
\[
 \sup_{K\ge m}\norm{\Xi_m^K}_{C^{1,1}}\le C_m.
\]
The derivatives are taken in smooth rooted spanning-tree gauge coordinates; no derivative of a measurable choice of gauge representatives is taken. The neighborhood and $C_m$ may depend on $m$ and on the fixed lattices of the first $m$ steps, but not on $K$, on $\gamma$, or on the preceding and later classical depths.

Moreover, $\Xi_m^K$ extends to a fixed neighborhood of the set of all inputs $(V_0,0)$ with $V_0\in\Conf n$ flat, and there exists a function $\omega_m$ with $\omega_m(s)\to0$ as $s\downarrow0$ such that, for every flat $V_0$,
\[
 \max_i\norm{\Xi_{m,i}^K(V,z_{\le m})-\Hol_i(V_0)}_{\rm op}\le\omega_m\bigl(d_{\rm in}((V,z_{\le m}),(V_0,0))\bigr).
\]
Here $z_{\le m}$ denotes the physical coordinates $q_{j,r}$ of the first $m$ steps. For this comparison with the zero section, $d_{\rm in}((V,z_{\le m}),(V_0,0))$ is the sum of the distance between the based gauge classes of $V$ and $V_0$ in one fixed product Riemannian metric on the compact coarse quotient in rooted spanning-tree coordinates and the Euclidean norm of $z_{\le m}$. The triangular orthogonal transitions preserve this norm. This distance to a flat input is uniformly equivalent, on the finite cover used below, to the corresponding local product distances, with constants independent of $K$. Every chart uses the same gauge frame at the basepoint. Finally, $\Xi_m^K(V_0,0)=\Hol(V_0)$ for every finite $K\ge m$ and every flat $V_0$, including those whose holonomy triple is one of the central triples $(\pm I,\pm I,\pm I)$.
\end{theorem}

\begin{proof}
Fix $m$. All parameter norms in this proof are norms on the coarse lattice and on the finite lattices of the first $m$ steps; their dimensions and the constants comparing different norms may depend on $m,n,M,J$. We write $u$ for these parameters. As arguments of the successive Hessian normalization we use the coordinates $q_{j,r}=g_{j,r}w_{j,r}$, which do not depend on $\gamma$. The changes of variables between these coordinates and the free logarithmic coordinates have uniformly bounded charts and inverse charts on each fixed set of first $m$ steps. On the coarse lattice we use analytic link coordinates or rooted spanning-tree gauge coordinates, keeping the initial gauge frame at the basepoint. The smooth normal atlas is composed with these coordinates only after the real derivative bounds have been obtained.

\paragraph{Step 1: a domain for the inputs.}
By \cref{ch11:lem:flat-lifts} and the condition $2\pi/n<r_{\rm flat}/4$, each of the first $m$ zero-fluctuation steps at a flat input is flat and lies strictly inside every margin of the constrained minimizers, of the inverse of the block averaging constraint, of the Haar disintegration densities, and of the gauge charts. Each fixed finite composition of reconstruction maps has uniformly bounded weighted analytic coefficients on the nested domains of \cref{ch12:thm:replacement-family}; in particular its first derivative is bounded there independently of the later depth. Let $F_m^K(u)$ be the field at the end of the $m$-th step, which is the input of the zero-fluctuation reconstruction of the later steps. At each flat chart center $u_0$ we start from a small commuting representative with link logarithm of norm at most $2\pi/n$, keeping the gauge frame at the basepoint. The reconstruction maps preserve flatness and the based cycle holonomies. Their zero-fluctuation maps $P_j$ satisfy $P_j(0)=0$ and $\|DP_j\|\le a_{\rm map}<1$ on the convex working ball, by \cref{ch12:lem:deterministic-prolongation-reserve,ch30:def:paired-history}. Integrating along segments and iterating therefore gives
\[
 \norm{F_m^K(u_0)}_\infty\le a_{\rm map}^m\frac{2\pi}{n}
 \le\frac{2\pi}{n}<\frac{r_{\rm flat}}4<\frac r4.
\]
This bound applies to the actual reconstructed representative, which may differ from the constant commuting refinement by a based gauge transformation. The derivative bound just obtained gives a constant $C_{{\rm in},m}$ for $D_uF_m^K$, uniform in $K$ and in the depths, before any of the later steps is applied. Let $U_{\rm larger}$ be a real neighborhood of the flat inputs, of radius $\epsilon_m$, such that $C_{{\rm in},m}\epsilon_m<r/4$ and the derivative bound times $\epsilon_m$ is less than half of every image margin of the first $m$ steps. By the mean value formula, we have, in these fixed charts,
\begin{equation}\label{ch31:eq:prefix-support-radius}
 \sup_{K\ge m,\,u\in U_{\rm larger}}\norm{F_m^K(u)}_\infty\le r/4+C_{{\rm in},m}\epsilon_m<r/2<r,
\end{equation}
and every intermediate image stays in its coordinate domain. The same holomorphic coefficient bounds allow a larger complex polydisc, on which the complex image has norm below $3r/4$, and two smaller polydiscs. Indeed, the complex derivative bound times the added radius may be chosen below $r/4$ and below half of the remaining image margins. A finite cover of the compact set of flat inputs gives common positive radii and margins. These choices depend on $m$ and on the coefficient bounds, but not on $K$, on $\gamma$, or on the number of later steps. In particular, \eqref{ch31:eq:prefix-support-radius} verifies the bound $\norm{\theta_0}_\infty\le r$ on the initial field required in \cref{ch30:lem:zero-white-and-chaining}, independently of the larger radius and of the cutoffs.

\paragraph{Step 2: the flow data of the zero-fluctuation reconstruction.}
Let $a=\ell_K=(L/n)B^{-K}$. Let $\mathcal E_K(u)$ be the linear and quadratic flow data, in the sense of \cref{ch01:def:enhancement}, of the zero-fluctuation reconstruction from $F_m^K(u)$ down to the mesh $a$, including both weighted components and their first differences. We apply parts (1)--(3) of \cref{ch30:lem:zero-white-and-chaining}, including the analytic coefficient estimates and the finite-scale composition clause in part (3), starting at the mesh $\ell_m$ with this finite input. Its hypotheses are the bound \eqref{ch31:eq:prefix-support-radius}, the contraction condition $a_{\rm map}\sqrt B<1$, the complex domain of Step 1, and zero fluctuation variables at all later steps; they hold by Step 1 and \cref{ch30:def:paired-history}. We obtain a fixed smaller complex domain, a bound $R_m$, and a number $0<\tau<1$ such that, for every fixed $l\ge m$,
\begin{equation}\label{ch31:eq:needed-enhanced-reserve}
 \sup_{K\ge l,\,u}\norm{\mathcal E_K(u)}_{\mathrm{fl},a}\le R_m,\qquad
 \sup_{K\ge l,\,u}\norm{\mathcal E_K(u)-\mathcal E_{K,l}(u)}_{\mathrm{fl},a}\le C_m(1+l)^c\tau^{\,l-m}.
\end{equation}
Here $\mathcal E_{K,l}$ is the flow data of the field at the end of the $l$-th step, embedded on the same finest lattice, and $\norm\cdot_{\mathrm{fl},a}$ is the sum of the four weighted value and first-difference norms of \cref{ch01:def:enhancement}. One can take $\tau=\max\{a_{\rm map}B^{1-\alpflow},\mathfrak q\}$; both terms are less than one, since $\alpflow>1/2$, $a_{\rm map}\sqrt B<1$, and $\mathfrak q=Ba_{\rm map}^2<1$. Starting at $\ell_m$ only changes $C_m$ and $R_m$, and the smaller complex domain does not shrink with the number of later steps.

\paragraph{Step 3: parameter derivatives of the flow data.}
Let $U_0\Subset U_1$ be real bounded parameter domains inside that complex domain, and let $s_m>0$ be a common complex distance from $U_1$ to its boundary. Applying Cauchy's integral formula for Banach-valued holomorphic functions in each input coordinate, we obtain
\begin{equation}\label{ch31:eq:enhanced-parameter-derivatives}
 \sup_{K,\,u\in U_1}\sum_{r=0}^2\norm{D_u^r\mathcal E_K(u)}_{\mathrm{fl},a}\le C_{\dim u}R_m\bigl(1+s_m^{-1}+s_m^{-2}\bigr)=R_{2,m}.
\end{equation}
For a mixed second derivative we use two coordinate circles of radius at most $s_m/2$, which only changes the finite-dimensional constant. The estimate covers the first-difference components as well as the values. Complex continuation is used only for the reconstruction and the flow data, not for the nonlinear Wilson flow.

\paragraph{Step 4: real variations of the Wilson flow.}
We apply \cref{ch22:thm:real-flow-variations} with the parameter domains $U_0,U_1$, dimension $\dim u$, bound $R_{2,m}$ on the flow data, horizon $T$, and smallest observation time $t_*=\theta L^2/2$. The flow data are twice continuously differentiable by \eqref{ch31:eq:enhanced-parameter-derivatives} and are bounded in the norms required there. Every damping gauge transformation starts at the identity in the same initial gauge frame at the basepoint. The early parameter variations given by that theorem satisfy the first-difference bound
\[
 C_m\bigl\{(s+a^2)^{-(\alpflow+1)/2}+(s+a^2)^{-\alpflow}+(s+a^2)^{\kapflow-1/2}\bigr\},
\]
which is integrable in $s$ near zero, uniformly in $a$, since $(\alpflow+1)/2<1$, $\alpflow<1$, and $\kapflow>0$. The condition keeping the links in the compact chart is
\[
 a\sup_{s\le T_{R_{2,m}}}\norm{A(s)}_\infty\le C_m\bigl\{a^{1-\alpflow}+a^{2-2\alpflow}+a(T_{R_{2,m}}+a^2)^{\kapflow}\bigr\}\longrightarrow0\qquad(a\to0).
\]
At a positive early restart time the same theorem gives smooth bounds at the restart and a finite reference family of smooth DeTurck solutions, joined by fixed gauge transformations, on an open neighborhood of the compact family of smooth restart configurations. We check its hypothesis that this family has a compact smooth closure, using the gauge transformations at the restart and the bounds on all fixed spatial differences given by the smoothing at positive time. For each restart array, the coefficients of its periodic trigonometric interpolant are bounded by $C_q(1+\abs k)^{-q}$ for every fixed $q$. To see this, we apply $q$ differences in a coordinate with maximal $\abs{k_i}$ and use $\abs{a^{-1}(e^{2\pi iak_i/L}-1)}\ge c_L\abs{k_i}$ on the centered Brillouin representatives, and at $k=0$ we use the bound on the values. The tails of the coefficients therefore tend to zero uniformly in each $C^s$ norm, taking $q>s+3$. Finite Fourier truncations have compact sets of coefficients, and successive finite nets in these truncations, followed by a diagonal subsequence, give a compact smooth closure, uniformly over the compact parameter domains. Taking real parts at the unpaired Nyquist modes preserves real arrays and the estimates. This verifies the compactness hypothesis. We use the fixed gauge transformations of that theorem at the restart for the varying input, keeping their conjugations at the basepoint. The theorem then bounds the first and second real parameter derivatives of the three cycle matrices at time $\theta L^2$ by $C_m$. Since the initial configurations are the finest configurations of the zero-fluctuation reconstruction that define $\Xi_m^K$, and the lattice flow time is $4\theta L^2/a^2$, this bounds the derivatives of the map $\Xi_m^K$ itself. The finitely many meshes for which the smallness conditions of that theorem fail are covered by its clause on compact smooth ordinary differential equations. Integrating the second derivative on smaller convex coordinate balls, we obtain $\sup_{K\ge m}\norm{\Xi_m^K}_{C^{1,1}}\le C_m$.

\paragraph{Step 5: all flat configurations.}
We repeat Steps 1--4 in ambient charts given by rooted spanning-tree gauges, covering the set of flat configurations, which is compact on the coarse lattice. Its quotient by gauge transformations fixed at the basepoint is parametrized by finitely many matrices on the non-tree links, because rooted spanning-tree gauges are unique and have no residual stabilizer. Hence smooth ambient charts exist also at flat configurations with central holonomies, although the set of flat configurations is singular there.

For each flat chart center $V_*$, fix a periodic coarse gauge transformation $h_*$ with $h_*(0)=I$ taking $V_*$ to a small constant commuting representative, as in \cref{ch11:lem:flat-lifts}, and use this same fixed transformation on its whole ambient neighborhood. The strict margins at the center from Step~1 and the uniform coefficient bounds for the first $m$ steps give a neighborhood independent of $K$. On an overlap, transport both the coarse field and the first $m$ fluctuation coordinates by the triangular transitions $q_{j,r}'=O_{j,r}q_{j,r}$ of \cref{ch10:thm:actual-compact-cut,ch11:thm:all-point-torus-chart}, where $O_{j,r}$ depends on the coarser inputs. By \eqref{ch12:eq:replacement-overlap}, the corresponding reconstructions are related by a fine gauge transformation whose restriction to the coarse vertices is the original coarse transformation. It therefore equals $I$ at the common basepoint. Iterating this identity transports the whole prefix, and every subsequent zero fluctuation coordinate remains zero. The finest zero-fluctuation configurations and their Wilson flows thus have identical based cycle matrices on the overlap. These transitions also preserve the cutoff balls, the normalized conditional kernels, and the selected event. The uniform coefficient bounds on the first $m$ fixed lattices control the finite input charts; exact equality of the based matrices requires no derivative of a gauge transformation composed through the later steps.

We take finitely many larger charts covering the compact flat set and smaller charts with compact closures inside them. Steps 1--4 then give a common constant $C_m$ and a common positive neighborhood on this finite cover. This construction chooses each center gauge once and uses neither a logarithm of a varying central matrix nor a regular normal Hessian.

\paragraph{Step 6: exact values and the modulus.}
At a flat input with zero fluctuation variables, \cref{ch11:lem:flat-lifts} identifies the successive constrained minimizers up to based gauge transformations with commuting flat refinements, which preserve the cycle holonomies. By \cref{ch12:thm:replacement-family}, the gauge transformations of the reconstruction maps are the identity at the roots and therefore preserve these values. The gradient of the Wilson action vanishes on the refinements, so the Wilson flow does not move them. We conclude that $\Xi_m^K(V_0,0)=\Hol(V_0)$ for every finite $K$, for central as well as regular flat configurations.

It remains to obtain the modulus from the uniform first-derivative bounds. We take coordinate balls whose doubled closures lie in the larger charts, cover the set of flat configurations by finitely many of the corresponding half-balls, and let $\varrho_m>0$ be a common smaller radius. An input and a flat zero-section input at distance at most $\varrho_m$ lie in one of these charts, where the local product distance is bounded by a fixed multiple of $d_{\rm in}$. The norm of the transported fluctuation input is unchanged, so the first-derivative estimate and the fixed gauge frame at the basepoint bound their matrix difference by $C'_md_{\rm in}$. For larger distances the difference is at most two. After increasing $C'_m$ so that $C'_m\ge2/\varrho_m$, the function $\omega_m(s)=\min(2,C'_ms)$ is a common modulus. On overlaps the gauge transformations keep the same initial gauge frame at the basepoint. This proves the statement near all flat configurations.
\end{proof}

\begin{theorem}\label{ch31:thm:normal-covariance-calibration}
For $y$ in the regular patch $\mathsf P^{++}$ and $N=nB^K$ we have the exact identity
\[
 \Sigma_K^K(y)=\Sigma_\theta^N(y),
\]
where $\Sigma_\theta^N(y)$ is the normal covariance, divided by $\gamma$, of the linearized flowed cycle logarithms under the Gaussian measure of the lattice Maxwell form of the finest lattice around the flat configuration $y$ (\cref{ch27:thm:flowed-log-covariance,ch27:lem:terminal-gaussian-telescope}). There exists $C$, independent of $m$, $K$, and $y$, such that
\[
 0\le\Sigma_\theta^N(y)-\Sigma_m^K(y)\le C\delta_m\,I_{\NormalFiber y}\qquad(K\ge m).
\]
Put $\widetilde\Sigma_m^K(y)=\NormalCov(y)^{-1/2}\Sigma_m^K(y)\NormalCov(y)^{-1/2}$. With constants independent of $m$, $K$, and $y$,
\begin{equation}\label{ch31:eq:finite-cutoff-covariance-error}
 \sup_y\norm{\widetilde\Sigma_m^K(y)-I}_{\rm op}\le C\delta_m+C(nB^K)^{-2},\qquad K\ge m.
\end{equation}
The continuum covariance satisfies $cI\le\NormalCov\le CI$ and $\NormalCov(y)\ge\abs\Toron^{-2}e^{-2\theta\abs\Toron^2}I_{\NormalFiber y}$. For every fixed $m$, in the finite smooth normal atlas,
\begin{equation}\label{ch31:eq:response-c1-bounds}
 \sup_{K\ge m}\sum_{j=0}^m\bigl(\norm{A_{j,K}}_\infty+\Lip_yA_{j,K}\bigr)\le C_m.
\end{equation}
Finally, if $H_K^E=D_v^2E_{JK}(V(y,0))$, then $H_K=nH_K^E$ and
\[
 A_{0,K}A_{0,K}^{\mathsf T}=n^{-1}T_{0,K}(H_K^E)^{-1}T_{0,K}^{\mathsf T}.
\]
\end{theorem}

\begin{proof}
The exact identity is the Gaussian quadratic identity of \cref{ch27:lem:terminal-gaussian-telescope}, applied to the linear response matrices of \cref{ch31:def:normal-response-rows}. Its hypotheses concern the same reconstruction maps, the Hessians at the flat background, the coarse normal variable, and the derivative of the flowed cycle logarithms. In particular,
\begin{equation}\label{ch31:eq:positive-gaussian-tail}
 \Sigma_\theta^N-\Sigma_m^K=\sum_{j=m+1}^KA_{j,K}A_{j,K}^{\mathsf T}\ge0.
\end{equation}
If $G_j$ are independent standard Gaussian vectors, this positive matrix has trace
\begin{equation}\label{ch31:eq:gaussian-tail-trace}
 \tr\bigl(\Sigma_\theta^N-\Sigma_m^K\bigr)=\E\Bigl\lvert\sum_{j=m+1}^KA_{j,K}G_j\Bigr\rvert^2.
\end{equation}

To bound this trace we identify our matrices with those of \cref{ch30:lem:flat-gaussian-response-tail}. Its flat coarse field $V_y$ is $V(y,0)$ here. Its coordinates $q_{j,r}$ are our $g_{j,r}w_{j,r}$, taken before the Hessian normalization of each step at the flat background; that normalization and the zero-fluctuation reconstruction of all finer steps are included in the differentiated reconstruction on both sides. The two response matrices therefore agree:
\[
 \mathsf A_{j,K}=P_{\NormalFiber y}D_{q_j}(\Log\circ\mathscr H_K)\,\operatorname{diag}_{r,e}(g_{j,r}/\sqrt\gamma)
 =\gamma^{-1/2}P_{\NormalFiber y}D_{w_j}(\Log\circ\mathscr H_K)\big|_{\rm flat}=A_{j,K}.
\]
The diagonal contains the coupling of every intermediate scale and every scalar color component. Its entries do not depend on $\gamma$, since each $g_{j,r}^2/\gamma$ is the reciprocal of a fixed lattice side. Both response maps use the Wilson flow at time $\theta L^2$ (lattice time $4\theta N^2$), the same based coordinate cycles, and the same initial gauge frame at the basepoint. Our patch is regular and has the margins of the identity chart and of the normal charts required by that lemma. Its flat refinements satisfy the coordinate-domain conditions by the condition $2\pi/n<r_{\rm flat}/4$ and \cref{ch11:lem:flat-lifts}, and $D\Log$ is the bounded differential of the identity chart. Thus every hypothesis of \cref{ch30:lem:flat-gaussian-response-tail} holds, and we obtain
\begin{equation}\label{ch31:eq:needed-gaussian-tail}
 \sup_{K\ge m,\,y}\E\Bigl\lvert\sum_{j=m+1}^KA_{j,K}(y)G_j\Bigr\rvert^2\le C\delta_m.
\end{equation}
Only a linear map acts on the independent Gaussian vectors, and the bound holds at each fixed flat $y$; it is not deduced from an averaged estimate for the interacting measure. A positive semidefinite matrix is bounded above by its trace times the identity, as one sees by diagonalizing it. Combining \eqref{ch31:eq:positive-gaussian-tail}, \eqref{ch31:eq:gaussian-tail-trace}, and \eqref{ch31:eq:needed-gaussian-tail}, we obtain the bound $0\le\Sigma_\theta^N-\Sigma_m^K\le C\delta_mI$.

We next prove the derivative bounds at finite cutoff. The spectral bounds $c_nI\le H_K\le C_nI$ follow from \cref{ch27:lem:terminal-gaussian-telescope}. By the uniform bounds on the derivatives of the effective classical action in \cref{ch07:thm:all-root-classical}, composed with the fixed compact normal atlas, we have $\norm{H_K}_{C^1(y)}\le C_n$; only three derivatives of the action are needed. For the steps $j\ge1$ we use the coordinates $q_{j,r}=g_{j,r}w_{j,r}$ of \cref{ch09:thm:sequential-density}. The Hessian normalization of each step is part of the map in these coordinates and is preserved by \cref{ch12:thm:replacement-family}; these are the coordinates used in the proof of \cref{ch31:thm:prefix-regularity}, and no limit of a normalization matrix or of its derivative is needed.

For the inverse square root, let $S$ be a symmetric matrix with $cI\le S\le CI$, choose $C'>C$ and write $S=C'(I-Q)$, so that $\norm Q\le1-c/C'<1$. The binomial series for $(I-Q)^{-1/2}$ and its term-by-term derivative converge uniformly: the derivative of $Q^k$ is a sum of $k$ terms bounded by $\norm Q^{k-1}\norm{DQ}$, and the coefficients of the series are bounded. This bounds $S^{-1/2}$ and its first tangential derivative without constructing any limit. Applied to $S=H_K$, it bounds $H_K^{-1/2}$ and its first tangential derivative.

At the flat input, the derivative of $\Log\circ\Xi_m^K$ in the variables of a step $j\le m$ equals the corresponding derivative of $\Log\circ\mathscr H_K$ with all other fluctuation variables set to zero. Indeed, setting the later variables to zero does not change the derivative in an earlier variable at the flat refinements. For $j\ge1$ this gives the identity
\[
 A_{j,K}=P_{\NormalFiber y}D_{q_j}(\Log\circ\Xi_m^K)\big|_{\rm flat}\,\operatorname{diag}_{r,e}(g_{j,r}/\sqrt\gamma),
\]
with a fixed diagonal independent of $y$, $K$, and $\gamma$. Using the $C^{1,1}$ bounds of \cref{ch31:thm:prefix-regularity} in these coordinates, the bounds on the first two derivatives of the logarithm on the identity chart, and the smoothness of the embedding of the flat configurations, we bound each $A_{j,K}$ and its first tangential derivative. For $A_{0,K}$ we compose the corresponding coarse derivative with $H_K^{-1/2}$ and use the preceding bounds. Each step carries exactly one Hessian normalization, already included in the differentiated map, and the derivatives of the orthonormal frames and of the projections in the finite atlas are bounded. This proves \eqref{ch31:eq:response-c1-bounds}, and hence a Lipschitz bound for $\Sigma_m^K$ at each fixed $m$.

By \cref{ch27:thm:flowed-log-covariance} we have $\norm{\Sigma_\theta^{nB^K}-\NormalCov}\le C(nB^K)^{-2}$, together with the spectral bounds $cI\le\NormalCov\le CI$. Adding this lattice error to the bound on the positive remainder proved above and conjugating by $\NormalCov^{-1/2}$, we obtain \eqref{ch31:eq:finite-cutoff-covariance-error}. By the same theorem, the constant off-diagonal color modes alone contribute $e^{-2\theta\abs\Toron^2}\abs\Toron^{-2}I_{\NormalFiber y}$ to $\NormalCov(y)$; since all other contributions are positive semidefinite, this gives the stated lower bound.

Finally, $H_K=D_v^2(nE_{JK})=nH_K^E$, so
\[
 A_{0,K}A_{0,K}^{\mathsf T}=T_{0,K}H_K^{-1}T_{0,K}^{\mathsf T}=n^{-1}T_{0,K}(H_K^E)^{-1}T_{0,K}^{\mathsf T}.
\]
In particular the contribution of the coarse normal variable is included in $\Sigma_m^K$ for every $m$.
\end{proof}

\section{Finite-scale moments and localization}\label{ch31:sec:localization}

This subsection combines the Gaussian comparison of \cref{ch31:lem:weighted-prefix-gaussian} with the deterministic results of \cref{ch31:sec:covariance}. Two facts about the coarse lattice drive the argument. First, the normalizing constant $\widehat Z$ is of order $\gamma^{3n^3-1}$ (\cref{ch27:thm:sharp-normalizer}). This is also the order of the Laplace mass of any fixed regular patch, so a fixed regular neighborhood has probability bounded below, uniformly in $\gamma$. Second, the action has a positive gap at a fixed distance from the flat configurations. Together with the uniform modulus of \cref{ch31:thm:prefix-regularity}, this shows that, with overwhelming probability, an output in a fixed regular tube comes from a coarse field near the corresponding regular flat configurations, and not from a neighborhood of other flat configurations, such as those with central holonomies.

\begin{theorem}\label{ch31:thm:prefix-moments-no-return}
Fix nested tubes as in \cref{ch31:sec:results}. For every fixed $m\ge0$ there exist $K_0(m)$ and $\gamma_m>0$ such that the following statements hold uniformly for $K\ge K_0(m)$ and $0<\gamma\le\gamma_m$.
\begin{enumerate}
\item Fix bounded Borel functions on $\SU^3$ that agree with the local maps $H\mapsto b(\Log H)$ and $H\mapsto y(\Log H)$ on a fixed regular output tube containing, with a positive margin, all flat outputs $\Hol(V(y,0))$ of the selected coarse conditioning patch; we denote them again by $b(\Log H)$ and $y(\Log H)$. Under the restriction of $\nu$ to the corresponding coarse regular tube, normalized by its own mass, we have for every fixed finite $r'$
\[
 \frac{b(\Log\Xi_m^K)}{\sqrt\gamma}=A_{0,K}(y)z_0+\sum_{j=1}^mA_{j,K}(y)w_j+\mathcal R_{K,m},
\]
\[
 \norm{\mathcal R_{K,m}}_{L^{r'}}\le C_{m,r'}\sqrt\gamma(1+\abs{\log\gamma})^2,\qquad
 \norm{y(\Log\Xi_m^K)-y}_{L^{r'}}\le C_{m,r'}\sqrt\gamma(1+\abs{\log\gamma}).
\]
The same integrated estimates hold for the expectation under $\nu$ with any bounded measurable multiplicative factor supported in the coarse tube. Replacing $w_j$ by $w_j-\bar w_j$ changes $\mathcal R_{K,m}$ by a term of norm $O_m(\sqrt\gamma)$ in $L^{r'}$.
\item Let $w$ be any fixed real smooth tangential weight compactly supported in the relative interior of $\mathsf P$, and let $\chi_w$ be a fixed smooth normal cutoff supported in $\{\abs b<b_{\rm o}\}$ and equal to one near the zero section. Set $\widetilde w(y+b)=w(y)\chi_w(b)$, with the fixed zero extension; for this part, nonnegativity and invariance of $w$ and $\chi_w$ are not required. Choose a smooth normal cutoff $\zeta$ equal to one near the support of $\chi_w$ and supported in $\{\abs b<b^+\}$, and set $w^+(H)=w(y(\Log H))\zeta(b(\Log H))$, extended by zero. For $l=0,1,2$,
\[
 \begin{split}
 &\E_\nu\Bigl[\widetilde w(\Log\Xi_m^K)\Bigl(\frac{q_*(\Log\Xi_m^K)}\gamma\Bigr)^l\Bigr]\\
 &\qquad=\E_\nu\Bigl[w^+(\Xi_m^K)\,\mathfrak m_l\bigl(\widetilde\Sigma_m^K(y(\Log\Xi_m^K))\bigr)\Bigr]+O_{m,w}\bigl(\sqrt\gamma(1+\abs{\log\gamma})^{k_m}\bigr),
 \end{split}
\]
where $k_m$ is a fixed exponent, $\widetilde\Sigma_m^K=\NormalCov^{-1/2}\Sigma_m^K\NormalCov^{-1/2}$, and
\begin{equation}\label{ch31:eq:moment-polynomials}
 \mathfrak m_0(C)=1,\qquad\mathfrak m_1(C)=\frac12\tr C,\qquad\mathfrak m_2(C)=\frac14\bigl\{(\tr C)^2+2\tr(C^2)\bigr\}.
\end{equation}
Only values in the support of $w^+$ are used on the right.
\item For every fixed $r'$, the normal moments of the coarse variable satisfy $\E_\nu[\abs v^{r'}\one_{\{V\text{ in the coarse tube}\}}]\le C_{r'}\gamma^{r'/2}$, and for every fixed larger regular output tube $\mathcal V$,
\[
 \E_\nu\bigl[\abs{b(\Log\Xi_0^K)}^{r'}\one_{\{\Xi_0^K\in\mathcal V\}}\bigr]\le C_{r'}\gamma^{r'/2},
\]
where $C_{r'}$ depends on $\mathcal V$ but not on $m$.
\item There exists $c_*>0$, independent of $K$, $m$, and $\gamma$, such that, after possibly decreasing $\gamma_m$,
\[
 \nu\{\psi(\Log\Xi_m^K)=0\}\ge c_*,\qquad\nu\{\psi(\Log\Xi_m^K)\ge b_*\}\ge c_*.
\]
\item For every compact regular output tube $\mathcal O$ over a patch in the relative interior of $\mathsf P^{++}$ there exists a larger coarse regular tube $\mathcal T^+$ such that, for every $q>0$,
\[
 \nu\{\Xi_m^K\in\mathcal O,\ V\notin\mathcal T^+\}\le C_{m,q}\gamma^q.
\]
This excludes contributions from neighborhoods of all other flat configurations, including those with central holonomies, as well as from nonflat coarse fields.
\end{enumerate}
Throughout, the normalizing constant satisfies $c_n\gamma^{3n^3-1}\le\widehat Z\le C_n\gamma^{3n^3-1}$.
\end{theorem}

\begin{proof}
The cases of finitely many small $K$ are covered by the bounds of \cref{ch31:sec:covariance}, so we may take $K_0(m)=m$; any larger choice is also allowed. We first record the Laplace estimates on the coarse lattice (Step 1) and prove the localization (Step 2), then construct the bounded output coordinates and a good event (Steps 3 and 4), prove the expansion of part (1) (Steps 5--7), and finally prove parts (2), (3), and (4) (Steps 8--10).

\paragraph{Step 1: Laplace estimates on the coarse lattice.}
By the first part of \cref{ch27:lem:terminal-gaussian-telescope}, with its exact conditional normalizing constant, we have
\begin{equation}\label{ch31:eq:terminal-natural-moments}
 \E\bigl[\abs v^r\bigm|y,\ V\text{ in the coarse tube}\bigr]\le C_r\gamma^{r/2}\qquad(r<\infty).
\end{equation}
To obtain the mass of a patch, we apply the additive Laplace formula of the same lemma with a nonnegative smooth tangential bump $h$, supported strictly inside the patch, and a normal cutoff equal to one on a smaller ball. Positivity and the bounds on the amplitude and on the Hessian give
\[
 c_h\gamma^{3n^3-1}\le\widehat Z\,\E_{\widehat\nu}[h(y)\chi(v)]\le C_h\gamma^{3n^3-1}
\]
for all sufficiently small $\gamma$, uniformly in $K$; here the additive error $O_h(\sqrt\gamma)$ has been absorbed into the positive leading integral, and we used $(2\pi\gamma)^{d_{\rm reg}/2}=(2\pi\gamma)^{3n^3-1}$. By \cref{ch27:thm:sharp-normalizer}, $\widehat Z$ is bounded above and below by constant multiples of the same power $\gamma^{3n^3-1}$. Dividing the two bounds, we find that every fixed nonempty open regular subpatch has coarse probability bounded below by a positive constant, uniformly in $K$ and $\gamma$. No convergence of the tangential amplitude is used. Integrating \eqref{ch31:eq:terminal-natural-moments} over the coarse tube proves the first assertion of part (3), both under the normalized restriction to the tube and with any bounded multiplicative factor under $\nu$.

\paragraph{Step 2: localization (part (5)).}
We work on the compact quotient of the coarse configuration space by gauge transformations fixed at the basepoint. The zero set $\mathcal F_n$ of $E_0$ is the set of flat configurations, as in \cref{ch32:chapter}. For any fixed $\eta>0$, compactness and continuity give
\[
 c_\eta=\inf\{\kappa_nE_0(V):\dist(V,\mathcal F_n)\ge\eta\}>0,
\]
since otherwise a convergent sequence in this closed set would have a flat limit in the set. Since the centered effective interaction is bounded, $nE_{JK,\mathrm{sat}}\ge\kappa_nE_0$, and the product Haar measure has mass one, the lower bound on $\widehat Z$ implies
\begin{equation}\label{ch31:eq:nonflat-gap}
 \widehat\nu\{\dist(V,\mathcal F_n)\ge\eta\}\le C_n\gamma^{-(3n^3-1)}e^{-c_\eta/\gamma}\le C_{n,\eta,q}\gamma^q\qquad(q>0).
\end{equation}
The last bound follows by maximizing $x^{3n^3-1+q}e^{-c_\eta x}$ over $x\ge1/\gamma_0$.

Let $\mathcal O$ be the given compact output tube. The flat holonomies meeting a sufficiently small neighborhood of $\mathcal O$ stay away from the central triples and from the boundary of the identity chart. We may therefore choose a strictly larger compact set of regular commuting holonomies in the relative interior of $\mathsf P^{++}$, and a coarse regular tube $\mathcal T^+$ over it. On the compact complement, within the set of flat configurations, of the flat configurations with holonomies in this larger patch, the distance of the flat holonomies from $\mathcal O$ is at least some $a_0>0$. By the modulus of \cref{ch31:thm:prefix-regularity}, there exists $\eta_m>0$ such that a change of the input by less than $2\eta_m$ changes every flat output by less than $a_0/2$. For the finitely many steps $j\le m$, the coordinates of the first $m$ steps satisfy deterministically
\begin{equation}\label{ch31:eq:finite-physical-cut}
 \abs{z_{\le m}}\le C_m\sqrt\gamma(1+\abs{\log\gamma}).
\end{equation}
Indeed the coordinates collected in $z_{\le m}$ are exactly $q_{j,r}=g_{j,r}w_{j,r}$; for the finitely many fixed scales $j\le m$, each $g_{j,r}$ is a fixed ratio times $\sqrt\gamma$, and $\abs{w_{j,r}}\le p_j$. For small enough $\gamma_m$ the right side of \eqref{ch31:eq:finite-physical-cut} is less than $\eta_m$. Decreasing $\eta_m$ if necessary, we may also assume that a coarse field within distance $\eta_m$ of a flat configuration with holonomies in the larger patch belongs to $\mathcal T^+$ whenever the holonomies of that flat configuration are within $a_0/2$ of $\mathcal O$. Now suppose that $\Xi_m^K\in\mathcal O$, $V\notin\mathcal T^+$, and $\dist(V,\mathcal F_n)<\eta_m$, and let $V_0$ be flat with $\dist(V,V_0)<\eta_m$. The input distance between $(V,z_{\le m})$ and $(V_0,0)$ is less than $2\eta_m$, so $\Hol(V_0)$ is within $a_0/2$ of $\Xi_m^K\in\mathcal O$. By the choice of $a_0$, the holonomies of $V_0$ lie in the larger patch, and then $V\in\mathcal T^+$, a contradiction. We conclude that an output in $\mathcal O$ coming from outside $\mathcal T^+$ forces $\dist(V,\mathcal F_n)\ge\eta_m$, and \eqref{ch31:eq:nonflat-gap} proves part (5). The flat configurations with central holonomies lie in the excluded part; the argument does not use that small curvature forces trivial holonomy.

\paragraph{Step 3: bounded output coordinates.}
We fix regular output tubes $\mathcal O_1\Subset\mathcal O_2\Subset\mathcal O_3$ with positive margins, such that $\mathcal O_1$ contains the flat outputs of the larger coarse patch being used. Let $\phi_{\rm out}$ be a smooth function equal to one on $\mathcal O_2$ and supported in $\mathcal O_3$. On $\mathcal O_3$ we multiply the local coordinate maps by $\phi_{\rm out}$, and we set both products equal to zero elsewhere on $\SU^3$. This gives the bounded Borel maps
\begin{equation}\label{ch31:eq:bounded-output-coordinates}
 b_{\rm ext}(H)=\phi_{\rm out}(H)\,b(\Log H),\qquad y_{\rm ext}(H)=\phi_{\rm out}(H)\,y(\Log H),
\end{equation}
where the right sides are used only on $\mathcal O_3$. They agree with the normal and tangential coordinates on $\mathcal O_2$, and they are the extensions used in part (1). They do not alter the invariant observables, which were extended by zero.

\paragraph{Step 4: a good event.}
We consider the restriction of $\nu$ to the coarse tube, normalized by its own mass. By the uniform first-derivative bound and the exact flat values of \cref{ch31:thm:prefix-regularity}, there exists $\varepsilon_m>0$, inside the input neighborhood of that theorem, such that $\abs v+\abs{z_{\le m}}\le2\varepsilon_m$ implies $\Xi_m^K\in\mathcal O_2$, uniformly in $K$. By \eqref{ch31:eq:finite-physical-cut}, after decreasing $\gamma_m$ we have $\abs{z_{\le m}}\le\varepsilon_m$ deterministically. Let $G_m=\{\abs v\le\varepsilon_m\}$ inside the coarse tube. Then
\begin{equation}\label{ch31:eq:coordinate-exception}
 \Prob(G_m^c\mid V\text{ in the coarse tube})\le C_m\gamma^{-(3n^3-1)}e^{-c_m/\gamma}.
\end{equation}
Indeed, the normal phase is at least $c_n\abs v^2$ throughout the coarse tube, the amplitude is bounded, and the conditional normalizing constant at each $y$ is bounded below by $c\gamma^{3n^3-1}$ by the coarse Laplace formula; we then integrate over the tangential distribution. The same estimate holds conditionally at each $y$ in the compact subpatch. Since no departure from $\mathcal O_2$ occurs on $G_m$, \eqref{ch31:eq:coordinate-exception} also bounds the probability of such a departure.

\paragraph{Step 5: Taylor expansion on the good event.}
On $G_m$ we use the local coordinates and write $u=(v,z_{\le m})$. By the uniform $C^{1,1}$ bound and the smoothness of the normal projection, Taylor's formula along the segment $su$, $0\le s\le1$, gives
\begin{equation}\label{ch31:eq:nonlinear-taylor}
 \Bigl\lvert b(\Log\Xi_m^K)-T_{0,K}v-\sqrt\gamma\sum_{j=1}^mA_{j,K}w_j\Bigr\rvert\le C_m\bigl(\abs v+\abs{z_{\le m}}\bigr)^2.
\end{equation}
The derivatives here are those of the flowed triple $\mathscr H_K$ of the fine configuration, since setting the later fluctuation variables to zero does not change the derivative in an earlier variable at the flat refinements. Substituting $v=\sqrt\gamma H_K^{-1/2}z_0$ gives the coarse term $\sqrt\gamma A_{0,K}z_0$. The normal moments \eqref{ch31:eq:terminal-natural-moments} and the deterministic bound \eqref{ch31:eq:finite-physical-cut} then bound the remainder divided by $\sqrt\gamma$, on $G_m$, by $C_{m,r'}\sqrt\gamma(1+\abs{\log\gamma})^2$ in $L^{r'}$. Using the first-order bound for the tangential coordinate, we similarly obtain the bound $C_{m,r'}\sqrt\gamma(1+\abs{\log\gamma})$ for its displacement.

\paragraph{Step 6: the exceptional event.}
On $G_m^c$ we define $\mathcal R_{K,m}$ by subtracting the displayed linear terms from $b_{\rm ext}(\Xi_m^K)/\sqrt\gamma$. Both extended coordinate maps are bounded, the coarse tube has bounded $v$, and the fluctuation terms are bounded by $C_m(1+\abs{\log\gamma})$ there. This remainder is at most $C_m\gamma^{-1/2}$ for small $\gamma$, and \eqref{ch31:eq:coordinate-exception} implies, for every fixed $r'<\infty$ and every $q>0$,
\[
 \norm{\one_{G_m^c}\mathcal R_{K,m}}_{L^{r'}}\le C_{m,r',q}\gamma^q,\qquad
 \norm{\one_{G_m^c}\bigl(y_{\rm ext}(\Xi_m^K)-y\bigr)}_{L^{r'}}\le C_{m,r',q}\gamma^q;
\]
here we took the $r'$-th root of the exponential bound and absorbed the fixed negative power of $\gamma$. Together with Step 5 this proves both estimates of part (1). Multiplying the $r'$-th powers by the mass of the coarse tube, and then by the norm of a bounded multiplicative factor, proves the integrated versions. Any other fixed bounded Borel extensions agreeing with the coordinates on $\mathcal O_2$ satisfy the same estimates, with their own bound in the constant.

\paragraph{Step 7: recentering.}
For $j\le m$ the field at the start of the $j$-th step is a coarse field in $B_r$ satisfying the coordinate-domain conditions. Since the conditional fluctuation kernel and its cutoff are preserved by \cref{ch12:thm:replacement-family}, \cref{ch10:thm:actual-means-and-scores} applies with $t=t_j$. By \eqref{ch31:eq:actual-white-mean},
\[
 \abs{\bar w_j}\le C\sqrt{D_j}\,t_jr\le C_{m,n,M,J,r}\sqrt\gamma\qquad(1\le j\le m).
\]
The inequality holds for every value of the earlier variables, hence also in $L^{r'}$ under the restriction to the coarse tube. Using \eqref{ch31:eq:row-energy} and the Cauchy--Schwarz inequality, we obtain
\begin{equation}\label{ch31:eq:mean-remainder}
 \Bigl\lVert\sum_{j=1}^mA_{j,K}\bar w_j\Bigr\rVert_{L^{r'}}\le C\Bigl(\sum_{j=1}^mD_jt_j^2r^2\Bigr)^{1/2}\le C_{m,r'}\sqrt\gamma.
\end{equation}
The finite sum may grow with $m$, as allowed. This is the mean under the conditional fluctuation kernel, not under an enclosing product measure. Replacing $w_j$ by $w_j-\bar w_j$ changes the scaled remainder by exactly this quantity, which completes the proof of part (1).

\paragraph{Step 8: the moment identities (part (2)).}
At fixed $m$ all uncentered moments of the normalized fluctuation variables are bounded, since their centered moments were bounded in \cref{ch31:lem:weighted-prefix-gaussian} and their means are $O_m(\sqrt\gamma)$. Let $Z=Z_{K,m}$, $b'=b_{\rm ext}(\Xi_m^K)$, and $y'=y_{\rm ext}(\Xi_m^K)$. On $G_m$ these are the local coordinates, so $X'=y'+b'=\Log\Xi_m^K$ there. By Taylor's formula, the bound on the exceptional event, and \eqref{ch31:eq:mean-remainder}, we have, under the whole restriction to the coarse tube,
\[
 b'/\sqrt\gamma=Z+R,\qquad\norm R_{L^r}\le C_{m,r}\sqrt\gamma(1+\abs{\log\gamma})^2.
\]
Every fixed moment of $Z$ is bounded, by \cref{ch31:lem:weighted-prefix-gaussian}, and the error $R$ has bounded fixed moments for small $\gamma$. The inverse covariance $\NormalCov^{-1}$ has a fixed Lipschitz norm on the larger regular tube. Expanding the quadratic form in $Z+R$, and using $\norm{y'-y}_{L^{2r}}\le C_{m,r}\sqrt\gamma(1+\abs{\log\gamma})$ and H\"older's inequality with higher fixed moments of $Z$ and $R$ for each product, we obtain on $G_m$
\[
 \frac{q_*(X')}\gamma=\frac12Z^{\mathsf T}\NormalCov(y)^{-1}Z+O_{L^r,m}\bigl(\sqrt\gamma(1+\abs{\log\gamma})^2\bigr).
\]
For the square we use $a^2-b^2=(a-b)(a+b)$ and H\"older's inequality, which gives the same order with a possibly larger power of the logarithm. On $G_m^c$, each bounded weighted observable divided by $\gamma^l$ has expectation at most $C\gamma^{-l}\Prob(G_m^c)$, which is smaller than any power of $\gamma$ by \eqref{ch31:eq:coordinate-exception}. The corresponding polynomial in $Z$ has a bounded second moment, so its contribution from $G_m^c$ is at most $C_m\Prob(G_m^c)^{1/2}$; for $l\le2$ this uses moments of $Z$ only up to order eight. Thus the comparison extends to the weighted expectations, without evaluating a logarithm or the quadratic form at a point where they are not defined.

The normal cutoff $\chi_w(b')$ differs from one only at a fixed positive normal radius. Using Taylor's formula, the coarse Laplace estimates, and the moments of the first $m$ steps, we find $\E[\abs{b'}^r\one_{\{\Xi_m^K\text{ in the larger tube}\}}]\le C_{m,r}\gamma^{r/2}$ for every fixed $r$. Markov's inequality with $r>2(q+l)$ bounds the effect of replacing $\chi_w(b')$ by one, even after division by $\gamma^l$, by $C_{m,q}\gamma^q$, and part (5) controls the complement of the larger tube. Next we replace the smooth tangential weight $w(y')$ by $w(y)$; the error is bounded by its Lipschitz norm times $\abs{y'-y}$, multiplied by a power of the scaled quadratic form that is bounded in $L^2$. We then apply \cref{ch31:lem:weighted-prefix-gaussian} to the resulting polynomial of degree $2l$, conditionally on $y$, and integrate over the tangential distribution of the coarse field. The coefficient fields of this polynomial are smooth on the fixed compact bundle subcharts, hence bounded and Borel, as required by that lemma. If $Z\sim G_{\Sigma_m^K(y)}$, then $Z^{\mathsf T}\NormalCov(y)^{-1}Z/2$ has the law of $G^{\mathsf T}CG/2$ with $C=\widetilde\Sigma_m^K(y)$ and $G$ standard Gaussian in four dimensions, and diagonalizing the nonnegative symmetric matrix $C$ gives
\[
 \E\Bigl(\frac12G^{\mathsf T}CG\Bigr)=\frac12\tr C,\qquad\E\Bigl(\frac12G^{\mathsf T}CG\Bigr)^2=\frac14\bigl\{(\tr C)^2+2\tr C^2\bigr\}.
\]
Here we used $\E G_i^2=1$, $\E G_i^4=3$, and, by independence, $\E G_i^2G_j^2=1$ for $i\ne j$ (special cases of Isserlis' theorem \cite{Isserlis1918GaussianMoments}); a zero eigenvalue simply deletes the corresponding summand. This identifies the polynomials $\mathfrak m_l$ of \eqref{ch31:eq:moment-polynomials}.

\paragraph{Step 9: return to the output coordinates.}
By \eqref{ch31:eq:response-c1-bounds}, $\Sigma_m^K$ has a uniformly bounded Lipschitz norm at each fixed $m$. The field $\NormalCov$ and its inverse square root are smooth, with fixed positive spectral bounds, on the larger regular patch by \cref{ch27:thm:flowed-log-covariance}, and the binomial series used in the proof of \cref{ch31:thm:normal-covariance-calibration} also bounds the derivative of the inverse square root. Then $\widetilde\Sigma_m^K$ has a uniform Lipschitz bound at each fixed $m$, and the tangential test $w(y)\mathfrak m_l(\widetilde\Sigma_m^K(y))$ can be moved back to $y'$ with error $C_{m,w}\sqrt\gamma(1+\abs{\log\gamma})^{k_m}$. Finally we multiply by the normal cutoff $\zeta(b')$; as before, $1-\zeta(b')$ is supported at a fixed positive normal radius, so this costs $C_{m,q}\gamma^q$, and part (5) controls the complement of the larger tube. The test on the right side is then exactly $w^+(\Xi_m^K)\mathfrak m_l(\widetilde\Sigma_m^K(y'))$, and the tube coordinates are never evaluated outside the support of $w^+$. This proves part (2).

\paragraph{Step 10: normal moments for $m=0$ and the two value ranges of $\psi$ (parts (3) and (4)).}
For $m=0$ there are no fluctuation variables. By the exact flat values and the uniform first derivative, we have $\abs{b(\Log\Xi_0^K)}\le C\abs v$ in the larger coarse tube on $G_0$, and \eqref{ch31:eq:terminal-natural-moments} gives the claimed moment bound on $G_0$. On its complement inside the larger coarse tube, the normal radius of an output in the given regular tube is bounded and \eqref{ch31:eq:coordinate-exception} is smaller than any power of $\gamma$. Outside the coarse tube, part (5) gives the same bound. These three cases prove the second assertion of part (3); the constant depends on $\mathcal V$ but, since only $m=0$ is used, not on $m$.

For part (4), let $h_0,h_+\le1$ be nonnegative smooth tangential bumps, with positive integrals, supported strictly inside the open sets $O_0$ (where $\psi_0=0$) and $O_+$ (where $\psi_0\ge2b_*$), and fix a smaller normal ball on which $\chi=1$. By Step 1, the coarse probability of each of the two corresponding sets of coarse fields is at least some $a>0$. These compact supports have a fixed positive margin to the boundaries of $O_0$ and $O_+$ and to the boundary of $\{\chi=1\}$. Markov's inequality, applied to the tangential and normal displacement bounds of part (1), makes the probability of crossing these margins less than $a/2$, after decreasing $\gamma_m$. On the first remaining event $\psi(\Log\Xi_m^K)=0$, and on the second $\psi(\Log\Xi_m^K)\ge2b_*\ge b_*$. Thus $c_*=a/2$ works, independently of $m$, $K$, and $\gamma$; only the required threshold $\gamma_m$ depends on $m$. This completes the proof.
\end{proof}

\section{Regression identities, moment comparison, and removal of the conditioning}\label{ch31:sec:transport}

This subsection collects the regression identities (\cref{ch31:lem:regression}), a comparison estimate for localized moments at nearby triples (\cref{ch31:lem:moment-transport-and-schur}), the removal of the conditioning together with the passage to the continuum (\cref{ch31:lem:continuum-transfer}), and lower bounds for fixed nonnegative observables (\cref{ch31:lem:positive-mass}).

\begin{lemma}\label{ch31:lem:regression}
Let $P$ be a probability measure and let $A,B$ be bounded real random variables with $s=\E_PB^2>0$ and $v=\Var_PB>0$. Then
\[
 \mathscr C(P;A,B)=\frac{\Var_PA-\Cov_P(A,B)^2/v}{s}=\frac{\inf_{\alpha,c\in\R}\E_P(A-\alpha B-c)^2}{s}.
\]
If $0\le B\le1$, $P\{B=0\}\ge p_0>0$, and $P\{B\ge b_*\}\ge p_1>0$, then $s\ge p_1b_*^2$ and $v\ge p_0p_1b_*^2$. Further, put $a=\E_PB$ and define $e_1,e_2,e_3$ by
\[
 \E_PA=\gamma(2a+e_1),\qquad\E_P[AB]=\gamma(2s+e_2),\qquad\E_PA^2=\gamma^2(6s+e_3)
\]
for some $\gamma>0$. Then
\begin{equation}\label{ch31:eq:exact-schur-error}
 \frac{\mathscr C(P;A,B)}{\gamma^2}=2+\frac{e_3-4e_2-e_1^2-(e_2-ae_1)^2/v}{s}.
\end{equation}
In particular, if $P=P_\gamma$ depends on $\gamma$, the bounds $p_0$, $p_1$, and $b_*$ hold uniformly, and $e_1,e_2,e_3\to0$ as $\gamma\downarrow0$, then $\mathscr C(P_\gamma;A,B)=2\gamma^2+o(\gamma^2)$, even if $\E_{P_\gamma}B$ and $\E_{P_\gamma}B^2$ have no limits.
\end{lemma}

\begin{proof}
We minimize first over $c$. At a given $\alpha$ the unique minimizer is $c=\E A-\alpha\E B$, and the remaining quadratic is $\Var A-2\alpha\Cov(A,B)+\alpha^2v$. Since $v>0$, its minimizer is $\alpha=\Cov(A,B)/v$, and its minimum is the numerator in the first expression. This proves the regression identity.

For an independent copy $B'$ of $B$ we have $\Var B=\E(B-B')^2/2$. The two events $\{B=0,\ B'\ge b_*\}$ and $\{B'=0,\ B\ge b_*\}$ each have probability at least $p_0p_1$, and $(B-B')^2\ge b_*^2$ on each of them, which implies $v\ge p_0p_1b_*^2$. Integrating $B^2$ over $\{B\ge b_*\}$ gives $s\ge p_1b_*^2$.

For \eqref{ch31:eq:exact-schur-error}, note that $v=s-a^2$, that $\Cov(A,B)/\gamma=2v+e_2-ae_1$, and that $\Var A/\gamma^2=6s+e_3-(2a+e_1)^2$. Subtracting the square of the first expression divided by $v$ from the second, the terms linear in $ae_1$ cancel, and we obtain $2s+e_3-4e_2-e_1^2-(e_2-ae_1)^2/v$; dividing by $s$ gives \eqref{ch31:eq:exact-schur-error}. Uniform positive lower bounds on $s$ and $v$, together with $\abs a\le1$, make the correction in \eqref{ch31:eq:exact-schur-error} tend to zero when $e_1,e_2,e_3\to0$, without any limit for $a$ or $s$.
\end{proof}

\begin{lemma}\label{ch31:lem:moment-transport-and-schur}
Let $\mathcal U\Subset\mathcal U^+\Subset\mathcal U^{++}$ be the tubes of \cref{ch31:def:regular-observables}, and let $\widetilde f$ be a smooth invariant weight supported strictly inside $\mathcal U$ (for example $\psi$, $\psi^2$, or a localizing weight $\widetilde w$). Assume that the inverse covariance $\NormalCov^{-1}$ is bounded and locally Lipschitz on $\mathcal U^{++}$ (it is in fact smooth there). Put $f_l=\widetilde fq_*^l$, with the fixed bounded zero extensions. For two random triples $H,H'$ in a common gauge frame at the basepoint let
\[
 D=\max_i\norm{H_i-H_i'}_{\rm op},\qquad d=\min(1,D),\qquad\beta=\abs{b(\Log H')}\one_{\{H'\in\mathcal U^+\}}.
\]
There exist $C<\infty$ and $0<\eta_0<1$, depending only on the tubes and their margins, on $\norm{\NormalCov^{-1}}_\infty+\Lip(\NormalCov^{-1})$ on $\mathcal U^{++}$, and on the weight, such that for every $p\ge1$ and $l=1,2$,
\[
 \abs{\E f_l(H)-\E f_l(H')}\le C\bigl[\E(\beta+d)^{4l-2}\bigr]^{1/2}\bigl[\E d^2\bigr]^{1/2}+C\eta_0^{-p}\,\E d^p,
\]
where the constant in front of $\eta_0^{-p}$ does not depend on $p$. For $l=0$ the bound is $C\,\E d$. Applied under $\nu$ to $H=\mathcal H^K$ and $H'=\Xi_m^K$, with $p=2l+2\le6$, these bounds give
\[
 \limsup_{K\to\infty}\gamma^{-l}\abs{\E_\nu f_l(\mathcal H^K)-\E_\nu f_l(\Xi_m^K)}\le C\delta_m^{1/2}+r_m(\gamma),\qquad l=1,2,
\]
where $r_m(\gamma)\to0$ as $\gamma\downarrow0$ for each fixed $m$, and $C$ does not depend on $m$.
\end{lemma}

\begin{proof}
We first prove the comparison inequality without any probabilistic assumption on $H,H'$. In the coordinates $X=y+b$ write $\mathcal L(y)=\NormalCov(y)^{-1}$. The boundedness and local Lipschitz continuity of $\mathcal L$, and the smoothness of $y$ and $b$ on the tubes, give
\[
 \abs{q_*(X)-q_*(X')}\le C\bigl(\abs{b(X)}+\abs{b(X')}\bigr)\abs{X-X'}.
\]
Indeed, we expand the difference of the two quadratic forms, first changing $b$ with $\mathcal L$ fixed and then changing $\mathcal L$; the second term is at most $C\abs{b(X')}^2\abs{y(X)-y(X')}$, which is bounded by the displayed expression since the tube radius is bounded. For $l=1,2$, the factorization of a difference of $l$-th powers and the Lipschitz bound on $\widetilde f$ give
\begin{equation}\label{ch31:eq:local-weight-difference}
 \abs{f_l(X)-f_l(X')}\le C\bigl(\abs{b(X')}+\abs{X-X'}\bigr)^{2l-1}\abs{X-X'}
\end{equation}
whenever the segment between the two points lies in $\mathcal U^{++}$. The derivative of the weight contributes a term of order $\abs b^{2l}$, which we absorbed using the fixed upper bound on $\abs b$.

We choose $\eta_0<1$ so small that any two triples at matrix distance at most $\eta_0$, one of which lies in the support of $f_l$, both lie in $\mathcal U^+$ and have their logarithmic segment in $\mathcal U^{++}$. Such a choice exists: we cover the compact support by finitely many coordinate balls whose doubled closures lie in $\mathcal U^{++}$ and use the positive margins to the complement of $\mathcal U^+$. The logarithm and the tube coordinates have bounded derivatives on these balls, so $\abs{X-X'}\le CD$ there. On $\{D\le\eta_0\}$, if both values of $f_l$ vanish there is no difference; otherwise \eqref{ch31:eq:local-weight-difference} gives
\[
 \abs{f_l(H)-f_l(H')}\le C(\beta+d)^{2l-1}d.
\]
On $\{D>\eta_0\}$ the difference is at most $2\norm{f_l}_\infty\le2\norm{f_l}_\infty\eta_0^{-p}d^p$. Taking expectations and applying the Cauchy--Schwarz inequality on the first event proves the inequality; the constant in front of $\eta_0^{-p}$ does not depend on $p$. For $l=0$, the fixed smooth zero extension of $\widetilde f$ is globally Lipschitz for the bounded distance $d$, and the same argument gives $C\,\E d$.

We now prove the application, and first bound the moments of $\beta$ uniformly in $m$. Let $d_m=\min(1,D_{K,m})$ and $d_0=\min(1,D_{K,0})$, where $D_{K,m}=\max_i\norm{\mathcal H_i^K-\Xi_{m,i}^K}_{\rm op}$ as in \cref{ch30:thm:scaled-matrix-tail}, and let $e_m=\min(1,\max_i\norm{\Xi_{m,i}^K-\Xi_{0,i}^K}_{\rm op})$. By the triangle inequality, $e_m\le d_m+d_0$. On $\{e_m\le\eta_1\}$, with $\eta_1$ fixed sufficiently small, an endpoint $\Xi_m^K\in\mathcal U^+$ has $\Xi_0^K$ in a fixed larger regular tube $\mathcal V\subset\mathcal U^{++}$, and $\abs{b(\Log\Xi_m^K)}\le\abs{b(\Log\Xi_0^K)}+Ce_m$. On $\{e_m>\eta_1\}$, the bounded normal radius is at most $C\eta_1^{-1}e_m$. Combining the two cases, we find, for every fixed $r\le8$,
\begin{equation}\label{ch31:eq:uniform-beta-moment}
 \E\beta^r\le C_r\,\E\bigl[\abs{b(\Log\Xi_0^K)}^r\one_{\{\Xi_0^K\in\mathcal V\}}\bigr]+C_r\,\E(d_m+d_0)^r\le C_r\gamma^{r/2}.
\end{equation}
In the last step we used only part (3) of \cref{ch31:thm:prefix-moments-no-return} with $m=0$ and the bounds on high moments in \cref{ch30:thm:scaled-matrix-tail}. Both are estimates under $\nu$, at the fixed side and in the same gauge frame at the basepoint. The tube $\mathcal V$ is chosen before $m$, and both constants for the distance moments are independent of $m$, so the constant in \eqref{ch31:eq:uniform-beta-moment} does not depend on $m$.

For $l=1,2$ we take $r=4l-2$, which is two or six. By \eqref{ch31:eq:uniform-beta-moment} and the moment bound for $d_m$, we have $\E(\beta+d_m)^{4l-2}\le C\gamma^{2l-1}$. The second-moment bound of \cref{ch30:thm:scaled-matrix-tail} gives
\[
 (\E d_m^2)^{1/2}\le C\sqrt\gamma\,\delta_m^{1/2}+C\gamma(1+\abs{\log\gamma})^k,
\]
where $k$ denotes the exponent written $d$ in that theorem. With $p=2l+2$, the exceptional term is at most $C_p\gamma^{l+1}$ by the same theorem. The comparison inequality therefore gives, at every finite $K\ge m$,
\begin{equation}\label{ch31:eq:scaled-transport}
 \gamma^{-l}\abs{\E f_l(\mathcal H^K)-\E f_l(\Xi_m^K)}\le C\delta_m^{1/2}+C\sqrt\gamma(1+\abs{\log\gamma})^k+C\gamma.
\end{equation}
This proves the claim, with $r_m(\gamma)=C\sqrt\gamma(1+\abs{\log\gamma})^k+C\gamma$. For $l=2$ the sixth normal moment is used in an essential way.
\end{proof}

\begin{lemma}\label{ch31:lem:continuum-transfer}
Fix $0<\gamma\le\gamma_W(n)$, and let $F:\SU^3\to\R$ be bounded, continuous, and invariant under simultaneous conjugation; $F$ may depend on $\gamma$. Write $e=\mu_{N,\gamma}(S_{N,n,\gamma}^c)$, with $N=nB^K$. Then, for every $q>0$,
\[
 \abs{\E_{\mu_{N,\gamma}}F(\mathcal H^K)-\E_\nu F(\mathcal H^K)}\le2\norm F_\infty e\le2\norm F_\infty C_{n,q}\gamma^q,
\]
uniformly in $K$, and
\[
 \lim_{K\to\infty}\E_{\mu_{N,\gamma}}F(\mathcal H^K)=\E_{\lambda_\gamma}F(H),
\]
where $H$ denotes the coordinate-cycle holonomy triple of $X(\theta L^2)$.
\end{lemma}

\begin{proof}
The value $F(\mathcal H^K)$ depends only on the gauge orbit of the fine configuration, since $F$ is invariant, the reconstruction maps produce a gauge-equivalent configuration, and the Wilson flow commutes with lattice gauge transformations. Hence $F(\mathcal H^K)$ equals $F$ evaluated at the coordinate-cycle holonomy triple of $\Psi^{(N)}_{\theta L^2}U$, which is a bounded measurable function on the whole configuration space; this is how $F(\mathcal H^K)$ is understood under $\mu_{N,\gamma}$. For any bounded $F$ and any event $S$ with $e=\mu(S^c)$ we have
\begin{equation}\label{ch31:eq:bounded-selection-transfer}
 \E_\mu F=(1-e)\E_\nu F+e\,\E_\mu(F\mid S^c),\qquad\abs{\E_\mu F-\E_\nu F}\le2\norm F_\infty e,
\end{equation}
where the last term of the identity is set to zero when $e=0$; see also \cref{ch02:lem:bounded-transfer}. By \cref{ch20:cor:payment-all-powers}, at the fixed side $n$ we have $e\le C_{n,q}\gamma^q$ for every fixed $q>0$, uniformly in $K$. This proves the first assertion.

For the second, \cref{ch02:lem:seven-traces} writes $F=f\circ\mathfrak p$, where $\mathfrak p$ is the vector of the seven normalized traces of $H_1$, $H_2$, $H_3$, $H_1H_2$, $H_1H_3$, $H_2H_3$, and $H_1H_2H_3$, and $f$ is continuous on $[-1,1]^7$ with $\norm f_\infty\le\norm F_\infty$. These traces are the normalized fundamental Wilson loops of the three coordinate cycles and of their concatenations, which are fixed piecewise $C^1$ based loops of bounded length. On each lattice of the sequence they are exact lattice loops, which form admissible approximations. By \cref{ch26:thm:tier-one}, in the form of \cref{ch26:cor:common-ladder-family}, the joint law of these seven traces under $\mu_{N,\gamma}$, at the flow time $\theta L^2$, converges as $K\to\infty$ to their joint law under $\lambda_\gamma$. At fixed $\gamma$ the corollary may discard finitely many initial terms of the sequence $nB^K$; this does not affect the limit, and the side $n$ is not changed. Since $f$ is bounded and continuous, the expectations converge.
\end{proof}

\begin{lemma}\label{ch31:lem:positive-mass}
Let $\mathsf K_1\subset\mathsf P^{++}$ be a compact invariant set with nonempty relative interior, contained in the relative interior of $\mathsf P^{++}$, and let $r_c>0$ be such that $\mathcal T_c=\{y+b:y\in\mathsf K_1,\ b\in\NormalFiber y,\ \abs b\le r_c\}\subset\mathcal U^{++}$. Let $\varphi:\SU^3\to[0,\infty)$ be bounded, invariant under simultaneous conjugation, and Lipschitz for the matrix distance, and assume $\varphi(H)\ge c_1>0$ whenever $\Log H\in\mathcal T_c$. Then there exist $a,\gamma_1>0$ such that, for $0<\gamma\le\gamma_1$ and $K\ge K_0(0)$,
\[
 \E_\nu\varphi(\Xi_0^K)\ge c_1a,\qquad\E_\nu\varphi(\mathcal H^K)\ge c_1a/2,\qquad\E_{\lambda_\gamma}\varphi(H)\ge c_1a/4.
\]
\end{lemma}

\begin{proof}
Let $\mathsf K_1'$ be a compact invariant subset of the relative interior of $\mathsf K_1$ with nonempty relative interior. At the flat coarse field $V(y,0)$ we have $\Log\Xi_0^K=y$, by the exact flat values of \cref{ch31:thm:prefix-regularity}. By the uniform first-derivative bound of that theorem with $m=0$, there exists $\varepsilon'>0$ such that, for every coarse field $V=V(y,v)$ with $y\in\mathsf K_1'$ and $\abs v\le\varepsilon'$, the tangential component of $\Log\Xi_0^K$ lies in $\mathsf K_1$ and its normal component has norm at most $r_c$; hence $\Log\Xi_0^K\in\mathcal T_c$, uniformly in $K$. Taking in Step 1 of the proof of \cref{ch31:thm:prefix-moments-no-return} a tangential bump supported in $\mathsf K_1'$ and a normal cutoff supported in $\{\abs v\le\varepsilon'\}$, we find that the set $\{V(y,v):y\in\mathsf K_1',\ \abs v\le\varepsilon'\}$ has $\widehat\nu$-probability at least some $a>0$, uniformly in $K$, for all sufficiently small $\gamma$. This gives $\E_\nu\varphi(\Xi_0^K)\ge c_1a$.

Since $\varphi$ is Lipschitz for the bounded matrix distance, \cref{ch30:thm:scaled-matrix-tail} with $m=0$ gives
\[
 \abs{\E_\nu\varphi(\mathcal H^K)-\E_\nu\varphi(\Xi_0^K)}\le2\Lip(\varphi)\,\bigl(\E_\nu\min(1,D_{K,0})^2\bigr)^{1/2}\le C\sqrt\gamma,
\]
so $\E_\nu\varphi(\mathcal H^K)\ge c_1a/2$ for small $\gamma$, uniformly in $K$. Finally, by \cref{ch31:lem:continuum-transfer} with a fixed $q>0$, we have $\E_{\mu_{N,\gamma}}\varphi(\mathcal H^K)\ge c_1a/2-2C_{n,q}\gamma^q$ for every $K$, and letting $K\to\infty$ gives $\E_{\lambda_\gamma}\varphi\ge c_1a/2-2C_{n,q}\gamma^q\ge c_1a/4$ for small $\gamma$.
\end{proof}

\section{Proof of the regression coefficient}\label{ch31:sec:proof-statistic}

\begin{proof}[Proof of \cref{ch31:thm:regular-toron-statistic}]
We first check that the observables are admissible continuum observables (Step 1) and prove the lower bounds on the denominators (Step 2). We then prove the normalized moment estimate at finite cutoff (Steps 3 and 4), take the limits in the stated order (Step 5), and conclude with \cref{ch31:lem:regression} (Step 6).

\paragraph{Step 1: the observables.}
The inverse covariance $\NormalCov^{-1}$, the tube coordinates, and the cutoffs are invariant under simultaneous conjugation. The supports of $\psi$ and $\psi^2$ have positive distance from the boundary of the identity chart, so their zero extensions, and their products with $q_*$ and $q_*^2$, are bounded and continuous on $\SU^3$; they contain no coupling parameter. The continuous invariant factorization of \cref{ch02:lem:seven-traces} applies on the whole compact space of triples, including central triples and triples of deficient rank. In particular, these observables are continuous functions of the seven normalized traces, as stated.

\paragraph{Step 2: lower bounds on the denominators.}
We choose compact invariant sets $\mathsf K_0\subset O_0$ and $\mathsf K_+\subset O_+$ with nonempty relative interiors, and a radius $r_c>0$ such that $\chi(b)=1$ whenever $\abs b\le2r_c$. Let $\rho_0,\rho_+:\SU^3\to[0,1]$ be smooth invariant functions, equal to one on the tubes of radius $r_c$ over $\mathsf K_0$ and $\mathsf K_+$ respectively, with $\rho_0$ supported in the interior of $\{\psi=0\}$ and $\rho_+$ supported inside $\{\psi>b_*\}$. The latter set has room for such a choice because $\psi_0\ge2b_*$ on $O_+$ and $\chi=1$ on the normal ball of radius $2r_c$. In finite coordinates such functions are obtained from a smooth function of the squared distance in finitely many small balls, by adding these bumps and truncating smoothly to one on their cores. Averaging over simultaneous conjugation with respect to the Haar probability measure makes them invariant; since the relevant sets are invariant, the support and core properties are preserved. Both functions are Lipschitz for the matrix distance. By \cref{ch31:lem:positive-mass}, there exists $a'>0$ such that $\E_{\lambda_\gamma}\rho_0\ge a'$ and $\E_{\lambda_\gamma}\rho_+\ge a'$ for all sufficiently small $\gamma$. By the support properties, $\lambda_\gamma\{\ObsB=0\}\ge a'$ and $\lambda_\gamma\{\ObsB\ge b_*\}\ge a'$. Since $0\le\ObsB\le1$, \cref{ch31:lem:regression} implies $\E_{\lambda_\gamma}\ObsB^2\ge a'b_*^2$ and $\Var_{\lambda_\gamma}\ObsB\ge(a')^2b_*^2$, which proves the first assertion.

\paragraph{Step 3: the Gaussian moment polynomials.}
On any bounded set of nonnegative $4\times4$ matrices we have
\[
 \abs{\mathfrak m_1(C)-2}+\abs{\mathfrak m_2(C)-6}\le C'\norm{C-I}.
\]
Indeed, $\abs{\tr(C-I)}\le4\norm{C-I}$, $\abs{\tr C^2-4}=\abs{\tr((C-I)(C+I))}\le4\norm{C-I}(\norm C+1)$, and $(\tr C)^2-16=(\tr C-4)(\tr C+4)$. By \eqref{ch31:eq:positive-gaussian-tail}, $0\le\Sigma_m^K\le\Sigma_\theta^N$, and together with the spectral bounds of \cref{ch27:thm:flowed-log-covariance} this bounds the norms of all $\widetilde\Sigma_m^K$ by a constant independent of $m$. Then \eqref{ch31:eq:finite-cutoff-covariance-error} compares the moment polynomials at finite $K$ directly with $\mathfrak m_1(I)=2$ and $\mathfrak m_2(I)=6$.

\paragraph{Step 4: the normalized moments at finite cutoff.}
We apply part (2) of \cref{ch31:thm:prefix-moments-no-return} with the tangential weights $\psi_0$ and $\psi_0^2$ and the normal cutoffs $\chi$ and $\chi^2$, so that $\widetilde w=\psi$ or $\psi^2$. On its right side, $w^+$ and $\widetilde w$ differ only at a fixed positive normal radius. The normal moment bounds of Step 8 of its proof, Markov's inequality, and the boundedness of $\mathfrak m_l(\widetilde\Sigma_m^K)$ show that replacing $w^+$ by $\widetilde w$ changes the expectation by $O_{m,q}(\gamma^q)$ for every fixed $q$; the polynomial comparison in that theorem is supplied by \cref{ch31:lem:weighted-prefix-gaussian}. We take $K_0(m)\ge\max\{m,K_0(0)\}$, as allowed. For $f=\psi$ and $f=\psi^2$ and $l=1,2$, we compare $\gamma^{-l}\E_\nu[fq_*^l(\mathcal H^K)]$ with $\gamma^{-l}\E_\nu[fq_*^l(\Xi_m^K)]$ by \eqref{ch31:eq:scaled-transport}, then with $\E_\nu[f(\Xi_m^K)\mathfrak m_l(\widetilde\Sigma_m^K(y'))]$ by part (2), then with $\mathfrak m_l(I)\E_\nu f(\Xi_m^K)$ by Step 3 and \eqref{ch31:eq:finite-cutoff-covariance-error}, and finally with $\mathfrak m_l(I)\E_\nu f(\mathcal H^K)$ by the case $l=0$ of \cref{ch31:lem:moment-transport-and-schur}, which costs $C\,\E d_m\le C\sqrt\gamma$. We obtain
\begin{equation}\label{ch31:eq:selected-moment-modulus}
 \begin{split}
 &\bigl\lvert\gamma^{-l}\E_\nu[fq_*^l(\mathcal H^K)]-\mathfrak m_l(I)\E_\nu[f(\mathcal H^K)]\bigr\rvert\\
 &\qquad\le C\bigl\{\delta_m^{1/2}+\delta_m+(nB^K)^{-2}\bigr\}+e_m(\gamma),\qquad K\ge K_0(m),
 \end{split}
\end{equation}
where $e_m(\gamma)\to0$ as $\gamma\downarrow0$ for each fixed $m$; one may take for $e_m$ a finite sum of terms $C_m\sqrt\gamma(1+\abs{\log\gamma})^{k_m}$, $C\sqrt\gamma(1+\abs{\log\gamma})^k$, and $C_m\gamma$. The constants in front of $\delta_m^{1/2}$, $\delta_m$, and the lattice error do not depend on $m$.

\paragraph{Step 5: the limits.}
We apply \cref{ch31:lem:continuum-transfer} to each bounded product $fq_*^l$ and to $f$, before dividing by $\gamma^l$. For a fixed $q>2$, the cost of replacing $\nu$ by $\mu_{N,\gamma}$ is $O(\gamma^{q-l})=o(1)$ after division by $\gamma^l$, for every $l\le2$. Then \eqref{ch31:eq:selected-moment-modulus} holds for $\mu_{N,\gamma}$, with this additional error. At each fixed $\gamma$, \cref{ch31:lem:continuum-transfer} gives the limits as $K\to\infty$ of these expectations under $\mu_{N,\gamma}$, which are the corresponding expectations under $\lambda_\gamma$. When $K\to\infty$, the lattice error disappears, without any division by $\gamma$. Next we let $\gamma\downarrow0$ at the fixed $m$, which gives
\[
 \limsup_{\gamma\downarrow0}\bigl\lvert\gamma^{-l}\E_{\lambda_\gamma}[fq_*^l]-\mathfrak m_l(I)\E_{\lambda_\gamma}f\bigr\rvert\le C\bigl(\delta_m^{1/2}+\delta_m\bigr).
\]
Letting $m\to\infty$, we obtain the two moment identities. The side $n$ and the sequence $nB^K$ are fixed throughout; only finitely many initial terms of the sequence may be discarded in the inner limit $K\to\infty$, as allowed by \cref{ch26:cor:common-ladder-family}.

\paragraph{Step 6: the statistic.}
With $\ObsA=\psi q_*$ and $\ObsB=\psi$, the three errors of \cref{ch31:lem:regression} are
\[
 e_1=\gamma^{-1}\E[\psi q_*]-2\E\psi,\qquad e_2=\gamma^{-1}\E[\psi^2q_*]-2\E\psi^2,\qquad e_3=\gamma^{-2}\E[\psi^2q_*^2]-6\E\psi^2,
\]
with all expectations under $\lambda_\gamma$. By Step 5 they tend to zero. Combining the lower bounds of Step 2 with \eqref{ch31:eq:exact-schur-error}, we obtain $\SchurStat=2\gamma^2+o(\gamma^2)$. Further, Step 5 shows that at each fixed $m$ the upper limits of $\abs{e_1},\abs{e_2},\abs{e_3}$ are at most $C(\delta_m^{1/2}+\delta_m)$, and the exact identity \eqref{ch31:eq:exact-schur-error} then implies the stated bound on $\SchurStat/\gamma^2-2$, with a constant independent of $m$. The quadratic errors $e_1^2$ and $(e_2-ae_1)^2$ are absorbed using that $\delta_m$ is bounded in $m$ and that $\abs a\le1$.
\end{proof}

\section{A weighted chi-square limit with four degrees of freedom}\label{ch31:sec:chi-square}

\begin{proof}[Proof of \cref{ch31:thm:inserted-chi-square-law}]
Only the values of $q_*$ on the support of $\widetilde w$ enter, where $q_*$ is the exact nonnegative quadratic form; the extension of $q_*$ has no effect on $\pi_\gamma$. We first prove a finite-scale version of the statement for bounded Lipschitz $f$ (Steps 1--3) and replace the finite-scale triple by the triple of the fine configuration (Step 4). We then prove the lower bound on $D_\gamma$ (Step 5), pass to the continuum and take the limits (Step 6), and finally extend the result to bounded continuous $f$ and identify the limit law (Step 7).

\paragraph{Step 1: the finite-scale expansion.}
Fix $m$, let $K\ge K_0(m)\ge\max\{m,K_0(0)\}$, let $\gamma$ be below the threshold of \cref{ch31:thm:prefix-moments-no-return}, and write $H_m=\Xi_m^K$ and $a_f=\E f(\abs{G_4}^2/2)$. We choose a larger coarse regular tube before $m$: its flat holonomies cover a fixed larger regular patch and are separated from the compact support of $\widetilde w$ on the complementary part of the set of flat configurations. The modulus of \cref{ch31:thm:prefix-regularity} has an input margin depending on $m$, which changes the coupling threshold but not this tube. By part (5) of \cref{ch31:thm:prefix-moments-no-return}, there exists a larger coarse regular tube $\mathcal T^+$ such that an output in the support of $\widetilde w$ coming from outside $\mathcal T^+$ has probability $O_{m,q}(\gamma^q)$ for each fixed $q>0$. Inside the coarse tube we use the restriction of $\nu$ normalized by its own mass, and write $y$ for the tangential coordinate of the coarse field. Part (1) of the same theorem, with its bounded output coordinates, gives
\[
 b(H_m)/\sqrt\gamma=Z_{K,m}+\mathcal R_{K,m},\qquad\norm{\mathcal R_{K,m}}_{L^r}\le C_{m,r}\sqrt\gamma(1+\abs{\log\gamma})^2,
\]
and $\norm{y(H_m)-y}_{L^r}\le C_{m,r}\sqrt\gamma(1+\abs{\log\gamma})$ for every fixed finite $r$, where the recentering by the conditional means is included in $\mathcal R_{K,m}$. These formulas are local coordinate identities only on the good event $G_m$ of Step 4 of that proof, whose complement has probability $O_{m,q}(\gamma^q)$ for every fixed $q>0$ by \eqref{ch31:eq:coordinate-exception}. By \cref{ch31:lem:weighted-prefix-gaussian}, all required moments of $Z_{K,m}$ are bounded at this fixed $m$.

\paragraph{Step 2: comparison with a Gaussian quadratic form.}
The ambient inverse covariance $P_{\NormalFiber y}\NormalCov(y)^{-1}P_{\NormalFiber y}$ is smooth on the larger patch by \cref{ch27:thm:flowed-log-covariance}. Expanding the quadratic form and using H\"older's inequality, we obtain on the good event
\[
 \Bigl\lVert\frac{q_*(H_m)}\gamma-\frac12Z_{K,m}^{\mathsf T}\NormalCov(y)^{-1}Z_{K,m}\Bigr\rVert_{L^1}\le C_m\sqrt\gamma(1+\abs{\log\gamma})^{k_m}.
\]
Explicitly, the difference is bounded by a constant times $\abs{\mathcal R}(\abs Z+\abs{\mathcal R})+\abs{y(H_m)-y}(\abs Z+\abs{\mathcal R})^2$, and moments of order at most six suffice. Since $f$ is Lipschitz, the same bound times $\Lip f$ controls the change of $f(q_*(H_m)/\gamma)$. The smooth weight $w(y(H_m))$ can be moved to $w(y)$, and back, with an error of the same order. The normal cutoff $\chi_w$ differs from one only at a fixed positive normal radius, so arbitrarily high fixed moments of the normal coordinate of $H_m$ (Step 8 of the proof of \cref{ch31:thm:prefix-moments-no-return}) make the effect of replacing $\chi_w$ by one $O_{m,q}(\gamma^q)$. On the exceptional events we use only that $f$ and the weight are bounded, without taking a logarithm there. These comparisons hold after multiplication by the mass of the coarse tube, which is at most one.

\paragraph{Step 3: the Gaussian value.}
Conditionally on $y$, we apply \cref{ch31:lem:weighted-prefix-gaussian} to the bounded Borel function $z\mapsto f(z^{\mathsf T}\NormalCov(y)^{-1}z/2)$. This gives the Gaussian value
\[
 \kappa_f\bigl(\widetilde\Sigma_m^K(y)\bigr)=\E f\Bigl(\frac12G_4^{\mathsf T}\widetilde\Sigma_m^K(y)G_4\Bigr),
\]
with error $C_m\norm f_\infty\sqrt\gamma(1+\abs{\log\gamma})$. The equality of the laws of the two Gaussian quadratic forms follows by diagonalizing the nonnegative covariance matrix; no inverse of $\Sigma_m^K$ is used. Coupling the two quadratic forms through the same $G_4$, we obtain
\[
 \abs{\kappa_f(C)-a_f}\le\frac12\Lip f\,\norm{C-I}\,\E\abs{G_4}^2=2\Lip f\,\norm{C-I}.
\]
Integrating against the tangential law of the coarse field and using \eqref{ch31:eq:finite-cutoff-covariance-error}, we obtain
\begin{equation}\label{ch31:eq:prefix-inserted-distribution}
 \bigl\lvert\E_\nu[\widetilde w(H_m)f(q_*(H_m)/\gamma)]-a_f\E_\nu\widetilde w(H_m)\bigr\rvert
 \le C_w\norm f_{\rm BL}\bigl\{\delta_m+(nB^K)^{-2}\bigr\}+\norm f_{\rm BL}\,e_{m,w}(\gamma),
\end{equation}
with $e_{m,w}(\gamma)\to0$ as $\gamma\downarrow0$. One may take for $e_{m,w}$ a finite sum of terms $C_{m,w}\sqrt\gamma(1+\abs{\log\gamma})^{k_m}$ and of arbitrarily high fixed powers of $\gamma$. The constant $C_w$ does not depend on $m$: only the bound on the weight and the uniform covariance error enter it.

\paragraph{Step 4: comparison with the triple of the fine configuration.}
We now replace $H_m$ by $H=\mathcal H^K$ in the bounded test $F_\gamma(H)=\widetilde w(H)f(q_*(H)/\gamma)$. This needs a separate estimate, because the Lipschitz constant of $f(q_*/\gamma)$ grows as $\gamma\downarrow0$. We use the nested tubes of \cref{ch31:lem:moment-transport-and-schur} and set
\[
 d_m=\min\Bigl(1,\max_i\norm{H_i-H_{m,i}}_{\rm op}\Bigr),\qquad\beta_m=\abs{b(\Log H_m)}\one_{\{H_m\in\mathcal U^+\}}.
\]
The normal coordinate is used only on the indicated tube. For a fixed $0<\eta<1$, if $d_m\le\eta$ and at least one of the two weights is nonzero, then both triples lie in $\mathcal U^+$ and their logarithmic segment lies in $\mathcal U^{++}$. On this event the smooth coordinates and the Lipschitz bound on $\NormalCov^{-1}$ give
\[
 \abs{q_*(H)-q_*(H_m)}\le C(\beta_m+d_m)d_m;
\]
indeed we expand the two quadratic forms and use $\abs{b(\Log H)}\le\abs{b(\Log H_m)}+Cd_m$. Therefore, on this event,
\[
 \abs{F_\gamma(H)-F_\gamma(H_m)}\le C_w\norm f_\infty d_m+C_w\Lip f\,\gamma^{-1}(\beta_m+d_m)d_m.
\]
If both weights vanish, the difference is zero. On $\{d_m>\eta\}$ the boundedness of $F_\gamma$ gives the bound $C_w\norm f_\infty\eta^{-4}d_m^4$.

We bound the second normal moment with a constant independent of $m$. We compare $H_m$ with $H_0=\Xi_0^K$ and let $d_0=\min(1,\max_i\norm{H_i-H_{0,i}}_{\rm op})$; the truncated distance between $H_m$ and $H_0$ is at most $d_m+d_0$. When this distance is small and $H_m\in\mathcal U^+$, $H_0$ lies in a fixed larger regular tube $\mathcal V$ and $\beta_m\le\abs{b(\Log H_0)}+C(d_m+d_0)$. When the distance exceeds a fixed margin, the boundedness of the normal radius gives $\beta_m\le C(d_m+d_0)$. Combining the two cases, we obtain
\[
 \E_\nu\beta_m^2\le C\,\E_\nu\bigl[\abs{b(\Log H_0)}^2\one_{\{H_0\in\mathcal V\}}\bigr]+C\,\E_\nu(d_m+d_0)^2\le C\gamma,
\]
where we used part (3) of \cref{ch31:thm:prefix-moments-no-return} with $m=0$ and the moment bounds of \cref{ch30:thm:scaled-matrix-tail}, which hold for all $m$ with the same constants. The tube $\mathcal V$ is fixed before $m$. By the Cauchy--Schwarz inequality and \cref{ch30:thm:scaled-matrix-tail}, we have, uniformly for $K\ge K_0(m)$,
\begin{equation}\label{ch31:eq:inserted-test-transport}
 \abs{\E_\nu F_\gamma(H)-\E_\nu F_\gamma(H_m)}\le C_w\norm f_{\rm BL}\bigl\{\delta_m^{1/2}+\sqrt\gamma(1+\abs{\log\gamma})^k+\gamma^2\bigr\}.
\end{equation}
Indeed $(\E(\beta_m+d_m)^2)^{1/2}\le C\sqrt\gamma$ and $(\E d_m^2)^{1/2}\le C\sqrt\gamma\,\delta_m^{1/2}+C\gamma(1+\abs{\log\gamma})^k$, so the factor $\gamma^{-1}$ is compensated by the size of the quadratic form; the fourth moment on the far event is at most $C\gamma^2$. For the weight alone, its global Lipschitz continuity gives the simpler bound $\abs{\E\widetilde w(H)-\E\widetilde w(H_m)}\le C_w\sqrt\gamma$.

\paragraph{Step 5: the lower bound on $D_\gamma$.}
Since $w$ is continuous, nonnegative, and not identically zero, there exist a compact invariant set $\mathsf K_1$ with nonempty relative interior in the relative interior of $\mathsf P$ and $c_1>0$ with $w\ge c_1$ on $\mathsf K_1$; let $r_c>0$ be such that $\chi_w=1$ on $\{\abs b\le r_c\}$. Then $\widetilde w\ge c_1$ on the corresponding tube $\mathcal T_c$, and $\widetilde w$ is smooth, invariant, and Lipschitz for the matrix distance. By \cref{ch31:lem:positive-mass}, $\E_\nu\widetilde w(H)\ge c_w'$ uniformly in $K$ and $D_\gamma=\E_{\lambda_\gamma}\widetilde w\ge c_w>0$ for all sufficiently small $\gamma$.

\paragraph{Step 6: the continuum and the limits.}
For each fixed $\gamma>0$, $F_\gamma$ is a bounded continuous invariant function on the compact space of triples, with its fixed zero extension, and its supremum $\norm{\widetilde w}_\infty\norm f_\infty$ does not depend on $\gamma$. By \cref{ch31:lem:continuum-transfer}, the expectations of $F_\gamma(\mathcal H^K)$ under $\nu$ and under $\mu_{N,\gamma}$ differ by at most $C_{w,q}\norm f_\infty\gamma^q$, whereas the corresponding expectations of $\widetilde w(\mathcal H^K)$ differ by at most $C_{w,q}\gamma^q$, for any fixed $q>0$. Both expectations under $\mu_{N,\gamma}$ converge to their expectations under $\lambda_\gamma$ as $K\to\infty$. Writing $a_f=\E f(\abs{G_4}^2/2)$, we have $\abs{a_f}\le\norm f_\infty$, so the transfer error for the combination $\E F_\gamma-a_f\E\widetilde w$ is at most $C_{w,q}\norm f_\infty\gamma^q$. This uses only the supremum of the test, never its Lipschitz constant, so no negative power of $\gamma$ appears. Combining \eqref{ch31:eq:prefix-inserted-distribution} and \eqref{ch31:eq:inserted-test-transport} with the bound for the weight alone, letting $K\to\infty$ at fixed $\gamma$ and $m$, and dividing by $D_\gamma\ge c_w$, we obtain the quantitative bound in the statement, after absorbing the terms from Step 4 and from the conditioning into $e_{m,w}$. The lattice error vanishes in this first limit. The estimates at finite cutoff were needed only for $K\ge K_0(m)$, which suffices for this limit. Letting $\gamma\downarrow0$ at fixed $m$, and then $m\to\infty$, we obtain $\int f\,d\pi_\gamma\to\E f(\abs{G_4}^2/2)$ for every bounded Lipschitz $f$.

\paragraph{Step 7: bounded continuous tests and the limit law.}
We extend the convergence to bounded continuous $f$ by tightness, without using convergence of moments. Let $\eta_R$ be zero on $[0,R]$, linear on $[R,R+1]$, and one on $[R+1,\infty)$. It is bounded and Lipschitz, so the convergence already proved gives
\[
 \limsup_{\gamma\downarrow0}\pi_\gamma([R+1,\infty))\le\E\eta_R(\abs{G_4}^2/2)\le\Prob\{\abs{G_4}^2/2>R\}\longrightarrow0\qquad(R\to\infty).
\]
On each compact interval a bounded continuous $f$ has uniformly accurate piecewise linear approximations, which we extend by constants outside the interval; they are bounded Lipschitz functions. The two tail probabilities bound the error outside the interval by a fixed multiple of $\norm f_\infty$. Increasing first the interval and then decreasing the approximation error, we obtain the convergence for $f$. Finally, each of $(G_1^2+G_2^2)/2$ and $(G_3^2+G_4^2)/2$ has density $e^{-u}\one_{\{u\ge0\}}$, by polar coordinates in the plane. They are independent, and their convolution has density $ue^{-u}\one_{\{u\ge0\}}$, which identifies the law of $\abs{G_4}^2/2$ and completes the proof.
\end{proof}

\section{Gaussian approximation on the regular normal bundle}\label{ch31:sec:invariant-normal-bundle-addendum}

\begin{proof}[Proof of \cref{ch31:thm:invariant-normal-bundle-gaussian}]
We first verify the geometric and measurability statements (Step 1) and extend a Lipschitz test to a larger bundle (Step 2). We then prove the quantitative bound for bounded Lipschitz $F$ at finite cutoff, first for the finite-scale triple (Steps 3--5) and then for the triple of the fine configuration (Step 6), and pass to the continuum (Step 7). Finally we extend the result to bounded continuous $F$ (Step 8).

\paragraph{Step 1: geometry of the quotient.}
All vector comparisons below use the Euclidean embedding of the normal spaces in $\R^9$; no global frame is introduced. On a finite smooth orthonormal bundle atlas, $\NormalCov$ and its inverse square root are smooth with bounded derivatives, by \cref{ch27:thm:flowed-log-covariance,ch31:thm:normal-covariance-calibration}, and they are equivariant under simultaneous conjugation, as are the normal coordinates. For $g\in\SU$ the isometry $\Ad(g):\NormalFiber y\to\NormalFiber{\Ad(g)y}$ therefore carries $\Gamma_y$ to $\Gamma_{\Ad(g)y}$, and the invariance of $F$ gives $\overline F(\Ad(g)y)=\overline F(y)$. The quotient of the compact invariant patch $\mathsf P'$ is compact and metrizable, for example by
\[
 d_{\rm orb}([y],[y'])=\min_{g\in\SU}\abs{y-\Ad(g)y'}.
\]
Since the group is compact, the minimum is attained and zero distance identifies exactly one orbit; the isometric action gives the triangle inequality. Its topology is the quotient topology, since the continuous bijection from the compact quotient to this metric space is a homeomorphism. On the compact support of $\widetilde w$, the tangential projection followed by the quotient map is continuous and invariant. By \cref{ch02:lem:seven-traces}, the seven traces separate the classes of simultaneous conjugacy; their map on this compact support is a continuous surjection onto its Hausdorff image, hence a quotient map, and the tangential class factors continuously through this image. In particular $[y_\gamma]$ is a Borel function on the support of $\widetilde w$; elsewhere we may assign any fixed point of the quotient, since the weight vanishes there. Thus $\rho_\gamma$ is a probability measure on the Borel quotient, and the identity $D_\gamma^{-1}\E[\widetilde w\,\overline F(y_\gamma)]=\int\overline F\,d\rho_\gamma$ holds and does not depend on the choice of representatives. For the regularity of the fiber integral, let $E_y:\R^4\to\NormalFiber y$ be a smooth orthonormal frame in one chart and write $\overline F(y)=\E F(y,E_yG_4)$. The bounded derivative of the frame gives
\[
 \abs{\overline F(y)-\overline F(y')}\le C\Lip F\,(1+\E\abs{G_4})\abs{y-y'},
\]
and a finite cover with positive interior margins gives the same bound on the compact patch. Hence $\overline F$ is bounded Lipschitz with $\norm{\overline F}_{\rm BL}\le C\norm F_{\rm BL}$. The same formula and dominated convergence show that $\overline F$ is continuous when $F$ is only continuous.

\paragraph{Step 2: extension of a Lipschitz test.}
Let $F$ be bounded Lipschitz. In the proof the test is evaluated at the tangential coordinate $y$ of the coarse field and at triples where the weight may vanish, and these tangential coordinates may lie outside $\mathsf P'$. We therefore first extend $F$. Let $\widehat F(x)=\inf_s\{F(s)+\Lip F\,\abs{x-s}\}$, the infimum over $s$ in the normal bundle over $\mathsf P'$, be the McShane extension to $\R^9\times\R^9$; it has the same Lipschitz constant. Truncating it at $\pm\norm F_\infty$ preserves the Lipschitz constant and gives the bound $\norm F_\infty$. Averaging the result with respect to the Haar probability measure over the diagonal action $(y,z)\mapsto(\Ad(g)y,\Ad(g)z)$, which acts by isometries of $\R^9\times\R^9$, preserves the bound and the Lipschitz constant and gives an invariant function. Since $F$ is invariant and the bundle over $\mathsf P'$ is invariant, the averaged function agrees with $F$ there. We denote this extension, restricted to the normal bundle over $\mathsf P^{++}$, again by $F$, and define $\overline F$ by the same formula on $\mathsf P^{++}$; Step 1 applies on $\mathsf P^{++}$ as well. Since $\widetilde w$ vanishes unless the tangential coordinate lies in $\mathsf P'$, the quantities in the theorem are unchanged.

\paragraph{Step 3: the finite-scale expansion.}
We work under $\nu$, with $H=\mathcal H^K$ and $H_m=\Xi_m^K$, the triple of the finite-scale reconstruction from the first $m$ steps on the same sample. All estimates are for $K\ge K_0(m)$, as allowed by \cref{ch31:thm:prefix-moments-no-return}. Under the restriction of $\nu$ to its larger coarse regular tube, normalized by its own mass, let $y$ be the tangential coordinate of the coarse field. That theorem and \cref{ch31:lem:weighted-prefix-gaussian} give
\[
 \gamma^{-1/2}b(H_m)=Z_{K,m}+\mathcal R_{K,m},\qquad\norm{\mathcal R_{K,m}}_{L^r}\le C_{m,r}\sqrt\gamma(1+\abs{\log\gamma})^2,
\]
\[
 \norm{y(H_m)-y}_{L^r}\le C_{m,r}\sqrt\gamma(1+\abs{\log\gamma}),\qquad Z_{K,m}=A_{0,K}z_0+\sum_{j=1}^mA_{j,K}(w_j-\bar w_j),
\]
where $\bar w_j$ is the conditional mean of $w_j$ under the conditional fluctuation kernel and the error of the recentering is included in $\mathcal R_{K,m}$. All fixed moments of $Z_{K,m}$ are bounded uniformly in $K$ at this $m$. These are local coordinate identities only on the output tube, with the bounded extensions of part (1) of \cref{ch31:thm:prefix-moments-no-return}. By part (5) of that theorem, outputs in the support of the weight coming from outside the larger coarse tube have probability at most $C_{m,q}\gamma^q$ for every fixed $q>0$; inside, the exceptional event \eqref{ch31:eq:coordinate-exception} has the same bound. Bounded tests on these exceptional events therefore contribute only $C_{m,q}\norm F_\infty\gamma^q$.

\paragraph{Step 4: comparison of the normalized normal vectors.}
On the good event, using the bounded derivatives of the inverse square root, H\"older's inequality, and the preceding moments, we obtain
\[
 \E\bigl\lvert\gamma^{-1/2}\NormalCov(y(H_m))^{-1/2}b(H_m)-\NormalCov(y)^{-1/2}Z_{K,m}\bigr\rvert\le C_m\sqrt\gamma(1+\abs{\log\gamma})^{k_m};
\]
indeed the difference is bounded by $C\abs{\mathcal R_{K,m}}+C\abs{y(H_m)-y}\abs{Z_{K,m}}$. Since $F$ is Lipschitz in both arguments, $F(y(H_m),z(H_m))$ may be replaced by $F(y,\NormalCov(y)^{-1/2}Z_{K,m})$ with an error $\Lip F$ times this bound plus $\Lip F\,\E\abs{y(H_m)-y}$. Replacing $w(y(H_m))$ by $w(y)$ gives an error of the same type. The normal cutoff $\chi_w$ differs from one only at a fixed positive distance from zero, and arbitrarily high fixed normal moments from the same theorem bound the effect of replacing it by one by $C_{m,q}\gamma^q$.

\paragraph{Step 5: the Gaussian value.}
Conditionally on $y$, we apply \cref{ch31:lem:weighted-prefix-gaussian} to the function $v\mapsto F(y,\NormalCov(y)^{-1/2}v)$. Since it is a jointly Borel bounded function of the whole vector, the lemma applies without any radial restriction, and the Gaussian value is $\E F(y,(\widetilde\Sigma_m^K(y))^{1/2}G_y)$ with $G_y\sim\Gamma_y$. For every nonnegative self-adjoint $C$ we have
\[
 \norm{C^{1/2}-I}_{\rm op}\le\norm{C-I}_{\rm op},\qquad\abs{\E F(y,C^{1/2}G_y)-\overline F(y)}\le2\Lip F\,\norm{C-I}_{\rm op}.
\]
The first inequality follows on each eigenvalue from $\abs{\sqrt r-1}=\abs{r-1}/(\sqrt r+1)$, including $r=0$; the second uses $\E\abs{G_y}\le(\E\abs{G_y}^2)^{1/2}=2$. Moving $\overline F(y)$ back to $\overline F(y(H_m))$ with the Lipschitz bound of Step 1 and the weight back to $\widetilde w(H_m)$, and using the covariance error \eqref{ch31:eq:finite-cutoff-covariance-error}, we obtain
\begin{equation}\label{ch31:eq:normal-bundle-prefix}
 \begin{split}
 &\Bigl\lvert\E_\nu\bigl\{\widetilde w(H_m)\bigl[F(y(H_m),z(H_m))-\overline F(y(H_m))\bigr]\bigr\}\Bigr\rvert\\
 &\qquad\le C_w\norm F_{\rm BL}\bigl\{\delta_m+(nB^K)^{-2}\bigr\}+\norm F_{\rm BL}\,e^{1}_{m,w}(\gamma),
 \end{split}
\end{equation}
where $z(H')=\gamma^{-1/2}\NormalCov(y(H'))^{-1/2}b(H')$ and $e^1_{m,w}(\gamma)\to0$ as $\gamma\downarrow0$ at fixed $m$. Multiplying by the mass of the coarse tube, which is at most one, justifies the use of the normalized conditional estimates. The tangential integration in this step is always against the law of the coarse field, and the constant in front of the covariance error does not depend on $m$.

\paragraph{Step 6: comparison with the triple of the fine configuration.}
We replace $H_m$ by $H$ on the same sample. Let $d_m=\min(1,\max_i\norm{H_i-H_{m,i}}_{\rm op})$, and fix nested regular output tubes with positive margins. There exists $\eta>0$, independent of $m$, such that if $d_m\le\eta$ and at least one of the two weights is nonzero, both triples lie in the larger identity chart. On that event the normal coordinate, the tangential coordinate, and the map $H'\mapsto\NormalCov(y(H'))^{-1/2}b(H')$ have bounded derivatives, as one sees by differentiating the product on the fixed bounded tube. Hence, for $J_\gamma(H')=\widetilde w(H')F(y(H'),z(H'))$,
\[
 \abs{J_\gamma(H)-J_\gamma(H_m)}\le C_w\norm F_{\rm BL}(1+\gamma^{-1/2})d_m.
\]
If both weights vanish, the difference is zero; on $\{d_m>\eta\}$ we use the bound $2\norm{\widetilde w}_\infty\norm F_\infty$. By \cref{ch30:thm:scaled-matrix-tail},
\[
 \gamma^{-1/2}\E_\nu d_m\le C\delta_m^{1/2}+C\sqrt\gamma(1+\abs{\log\gamma})^k,\qquad\nu\{d_m>\eta\}\le C_\eta\gamma^2.
\]
The same argument for $\widetilde w(H')\overline F(y(H'))$ involves no factor $\gamma^{-1/2}$. Combining these bounds with \eqref{ch31:eq:normal-bundle-prefix}, we obtain the same estimate for $H$ in place of $H_m$, with an additional term $C_w\norm F_{\rm BL}\delta_m^{1/2}$ and an additional error at fixed $m$ that tends to zero with $\gamma$.

\paragraph{Step 7: the continuum and the limits.}
For each fixed $\gamma>0$, both tests $J_\gamma$ and $\widetilde w\,\overline F(y(\cdot))$ are bounded continuous invariant functions on $\SU^3$, with the stated zero extensions. By \cref{ch31:lem:continuum-transfer}, the expectations under $\nu$ and $\mu_{N,\gamma}$ differ by at most $C_{w,q}\norm F_{\rm BL}\gamma^q$ for any fixed $q>0$, and the expectations under $\mu_{N,\gamma}$ converge to those under $\lambda_\gamma$ as $K\to\infty$. This uses only the supremum of the tests, not their Lipschitz constants, which depend on $\gamma$. Letting $K\to\infty$ at fixed $\gamma$ and $m$ and dividing by $D_\gamma\ge c_w$ (\cref{ch31:thm:inserted-chi-square-law}), we obtain \eqref{ch31:eq:normal-bundle-ordered-error}. Letting $\gamma\downarrow0$ at fixed $m$, and then $m\to\infty$, proves \eqref{ch31:eq:invariant-normal-bundle-comparison} for bounded Lipschitz $F$.

\paragraph{Step 8: bounded continuous tests.}
Let $F$ be bounded and continuous. On the support of the weight we have $\abs{z_\gamma}^2/2=q_*/\gamma$, so \cref{ch31:thm:inserted-chi-square-law} shows that the localized probabilities of $\{\abs{z_\gamma}>R\}$ satisfy $\limsup_{\gamma\downarrow0}\pi_\gamma((R^2/2,\infty))\to0$ as $R\to\infty$. For the comparison integral, the inner probability $\Gamma_y\{\abs z>R\}=\Prob\{\abs{G_4}>R\}$ does not depend on $y$ or on the representative, and integrating it against $\rho_\gamma$ gives the same tail bound. The set $\{(y,z):y\in\mathsf P',\ \abs z\le R\}$ is compact, and a continuous function on it admits uniformly accurate bounded Lipschitz approximations. To construct them, we take a sufficiently fine finite net, form the upper and lower cones of a sufficiently large finite slope through the values on the net, and truncate at the supremum bound. The uniform continuity of $F$ gives the approximation as the net is refined and the slope is increased, and these cone functions are defined on the whole ambient space. Averaging them over simultaneous conjugations with respect to the Haar probability measure makes them invariant, preserves their bound and their Lipschitz constant, and preserves the approximation on this invariant compact set. We apply the bounded Lipschitz case to each approximant; the two tail probabilities control the errors outside the compact set. Letting first the approximation error tend to zero and then $R\to\infty$, we obtain \eqref{ch31:eq:invariant-normal-bundle-comparison}.
\end{proof}

\section{Comparison probability measures}\label{ch31:sec:references}

This subsection evaluates the observables of \cref{ch31:def:regular-observables} under the four comparison probability measures of \cref{ch01:def:references}: the Abelian Maxwell measure with Haar cycle holonomies (item (1) there, constructed in \cref{ch27:lem:abelian-reference}), Gaussian holonomies with independent Haar factors (item (2)), Gaussian holonomies with Gaussian constant modes (item (3)), and the conditional normal Gaussian measure (item (4)). These measures are different constructions, and their hypotheses are part of their definitions. The comparisons show how to read the conclusion of \cref{ch31:thm:regular-toron-statistic}. The conditional normal Gaussian measure has the same coefficient $2\gamma^2$. The two holonomy models without a non-Abelian flat background give a vanishing statistic or a statistic of order one, and the Gaussian holonomies with Gaussian constant modes give the regular patch an exponentially small mass.

For the third measure we use Gaussian concentration. Its classical antecedents are the Gaussian isoperimetric inequalities of Borell \cite{Borell1975GaussianIsoperimetry} and of Sudakov and Tsirelson \cite{SudakovTsirelson1974GaussianIsoperimetry}, and the sample-function formulation of Cirel'son, Ibragimov, and Sudakov \cite{CirelsonIbragimovSudakov1976}; we use the formulation of Adler and Taylor \cite{AdlerTaylor2007}.

\begin{lemma}\label{ch31:lem:gaussian-supremum}
Let $d\ge1$, let $G$ be a standard Gaussian vector in $\R^d$, and let $F:\R^d\to\R$ be Lipschitz with constant $\ell$ for the Euclidean distance. Then for every $\lambda\in\R$,
\[
 \log\E e^{\lambda(F(G)-\E F(G))}\le\lambda^2\ell^2/2.
\]
Let $\mathcal T$ be a nonempty compact metric space and $(Z_t)_{t\in\mathcal T}$ a centered real Gaussian process, whose finite-dimensional covariances may be degenerate, with a separable realization having almost surely continuous paths, and assume $\sigma_Z^2=\sup_{t\in\mathcal T}\E Z_t^2<\infty$. For any fixed countable dense set $\mathcal T_0\subset\mathcal T$, the random variable $S_Z=\sup_{t\in\mathcal T}Z_t=\sup_{t\in\mathcal T_0}Z_t$ is measurable, almost surely finite, and integrable. If $\sigma_Z^2>0$, then, writing $m_Z=\E S_Z$,
\[
 \log\E e^{\lambda(S_Z-m_Z)}\le\lambda^2\sigma_Z^2/2\quad(\lambda\in\R),\qquad
 \Prob\{S_Z-m_Z\ge u\}\le e^{-u^2/(2\sigma_Z^2)}\quad(u>0).
\]
If $\sigma_Z^2=0$, the process and its supremum vanish almost surely. In particular this applies to $\mathcal T=\Torus\times\{1,2,3\}\times S^2$ and $Z_{x,i,v}=\ip v{G_i(x)}$ for a continuous centered Gaussian field $G=(G_i)$ with this realization; its supremum is $\max_i\sup_x\abs{G_i(x)}$. The only constants are the displayed Lipschitz constant and supremum variance; no dimension, cardinality of the index set, or parameter of the Yang--Mills measure enters.
\end{lemma}

\begin{proof}
We use two statements of Adler and Taylor. By \cite[Theorem~2.1.1, p.~50, (2.1.5)]{AdlerTaylor2007}, the supremum of an almost surely bounded centered Gaussian process has finite mean and satisfies an upper tail bound. By \cite[Lemma~2.1.5, p.~54, (2.1.13)]{AdlerTaylor2007}, with the boundedness assumption added in the authors' correction list (entry 54-6), we have $\E e^{th(G)}\le e^{t^2/2}$ for $t>0$, every bounded $C^2$ function $h$ with $\Lip(h)\le1$ and $\E h(G)=0$, and a vector $G$ of independent standard real Gaussian variables. The reference to Lemma~2.1.4 specifies this law of $G$.

The case $\lambda=0$ is immediate, and if $\ell=0$ then $F$ is constant. Suppose $\ell>0$ and $\lambda\ne0$. Let $F_R=\max(-R,\min(F,R))$ and let $F_{R,\varepsilon}$ be its convolution with a nonnegative smooth probability kernel supported in a ball of radius $\varepsilon$. Then $F_{R,\varepsilon}$ is bounded and smooth with bounded derivatives, $\Lip(F_{R,\varepsilon})\le\ell$, and $\abs{F_{R,\varepsilon}-F_R}\le\ell\varepsilon$. Applying the corrected lemma to $h=\pm(F_{R,\varepsilon}-\E F_{R,\varepsilon}(G))/\ell$, with $t=\abs\lambda\ell$ and the sign of $\lambda$, gives the asserted exponential moment bound for $F_{R,\varepsilon}$. At fixed $R$, uniform convergence as $\varepsilon\downarrow0$ gives the bound for $F_R$; the centered functions differ by at most $2\ell\varepsilon$. Next $F_R\to F$ pointwise as $R\to\infty$ and $\abs{F_R}\le\abs F$. The bound $\abs{F(g)}\le\abs{F(0)}+\ell\abs g$ implies integrability of $F(G)$ and every $e^{c\abs{F(G)}}$, since $c\ell\abs g\le\abs g^2/4+c^2\ell^2$. In particular,
\[
 e^{\lambda(F_R(G)-\E F_R(G))}\le e^{\abs\lambda(\abs{F(G)}+\E\abs{F(G)})},
\]
an integrable bound independent of $R$. Dominated convergence for the expectations and centered exponentials proves the first assertion.

For the process, we set all values equal to zero on the exceptional null set where the paths are not continuous; this does not change the finite-dimensional laws. Continuity on the compact metric space identifies $S_Z$ with the supremum over $\mathcal T_0$ and makes it measurable and almost surely finite. These properties, the centered Gaussian finite-dimensional laws, and separability are the hypotheses of the cited theorem, which gives a finite mean. Since $S_Z\ge Z_{t_1}$ for any fixed $t_1$, the negative part of $S_Z$ is bounded by $\abs{Z_{t_1}}$, so $S_Z$ is integrable. We enumerate $\mathcal T_0=\{t_1,t_2,\dots\}$, repeating points if it is finite, and let $M_N=\max_{i\le N}Z_{t_i}$. Let $C_N$ be the positive semidefinite covariance of $(Z_{t_i})_{i\le N}$, take a square root $C_N^{1/2}$, and denote its rows by $v_i$. Then $(Z_{t_i})_{i\le N}$ has the law of $(v_i\cdot G)_{i\le N}$, since both characteristic functions equal $\exp(-\xi^{\mathsf T}C_N\xi/2)$. Since $\abs{v_i}^2=(C_N)_{ii}\le\sigma_Z^2$, the map $g\mapsto\max_iv_i\cdot g$ is $\sigma_Z$-Lipschitz, and the first assertion gives its centered exponential moment bound uniformly in $N$; no inverse covariance is used, so singular covariances are included. Since $M_N-Z_{t_1}\uparrow S_Z-Z_{t_1}\ge0$, we have $\E M_N\to m_Z$ by monotone convergence, and Fatou's lemma yields, for each $\lambda\in\R$,
\[
 \E e^{\lambda(S_Z-m_Z)}\le\liminf_{N\to\infty}\E e^{\lambda(M_N-\E M_N)}\le e^{\lambda^2\sigma_Z^2/2}.
\]
If $\sigma_Z>0$, Markov's inequality with $\lambda=u/\sigma_Z^2$ gives the stated upper tail. If $\sigma_Z=0$, all coordinates on $\mathcal T_0$ vanish on one event of probability one, and continuity extends this to every index. Finally, the directional index space $\Torus\times\{1,2,3\}\times S^2$ is compact, and $\sup_{\abs v=1}\ip v{G_i(x)}=\abs{G_i(x)}$.
\end{proof}

\begin{lemma}\label{ch31:lem:reference-comparisons}
Let $\psi$, $q_*$, $\ObsA$, and $\ObsB$ be as in \cref{ch31:def:regular-observables}, evaluated at the coordinate-cycle holonomy triple $H$ at the fixed observation time, under each of the following probability measures of \cref{ch01:def:references}.
\begin{enumerate}
\item Under the Abelian Maxwell measure with Haar cycle holonomies, all three holonomies commute, $\ObsA=0$, the statistic vanishes exactly, $\mathscr C_{\rm Ab}=0$, and $\E\ObsB^2,\ \Var\ObsB\ge c_{\rm Ab}>0$, independently of the coupling.
\item Under Gaussian holonomies with independent Haar factors, the triple $H$ has the law $\Haar^{\otimes3}$ for every coupling, and its statistic is the fixed number $\mathscr C(\Haar^{\otimes3};\ObsA,\ObsB)>0$. More precisely, let $\mathsf K_1$ be a compact tangential subset of the regular patch $\mathsf P$ with positive relative volume and $\psi_0\ge b_*>0$ on $\mathsf K_1$, let $r_c>0$ with $\chi(b)=1$ whenever $\abs b\le r_c$, and put $\mathcal T_c=\{y+b:y\in\mathsf K_1,\ b\in\NormalFiber y,\ \abs b\le r_c\}$, a set contained in the tube $\mathcal U$ on which $q_*$ is the exact quadratic form. If $P$ is a probability measure on $\SU^3$ with $\Var_P\ObsB>0$ whose law of $X=\Log H$ dominates $c_0\,d^9X$ on $\mathcal T_c$, then $\mathscr C(P;\ObsA,\ObsB)\ge c_0\kappa_{\rm c}>0$, where $\kappa_{\rm c}$ depends only on $\mathcal T_c$, the Jacobian of the tube coordinates, $\NormalCov^{-1}$, and the cutoffs.
\item Under Gaussian holonomies with Gaussian constant modes, assume the realization of \cref{ch01:def:references}(3): with $\mathsf S_ta$ the smoothed field at the observation time, the centered scalar Gaussian process $\ip v{(\mathsf S_ta)_i(x)/\sqrt\gamma}$, indexed by $(x,i,v)\in\Torus\times\{1,2,3\}\times S^2$, has a separable realization with continuous paths and
\[
 \sigma_*^2=\sup_{x,i,\abs v=1}\Var\ip v{(\mathsf S_ta)_i(x)/\sqrt\gamma}<\infty.
\]
Put $Z_*=\sup_{x,i,\abs v=1}\ip v{(\mathsf S_ta)_i(x)/\sqrt\gamma}$ and $m_*=\E Z_*$. Then $m_*<\infty$ and, by \cref{ch31:lem:gaussian-supremum}, $\Prob(Z_*-m_*>u)\le e^{-u^2/(2\sigma_*^2)}$ for $u>0$ if $\sigma_*>0$. Let $r_*=\inf_{\supp\psi}\abs{\Log H}>0$ and $a_*=r_*/(\sqrt3L)$. If $\sqrt\gamma m_*\le a_*/2$ and $\sigma_*>0$, then
\[
 \Prob\{\Log H\in\supp\psi\}\le\exp\Bigl\{-\frac{(a_*-\sqrt\gamma m_*)^2}{2\gamma\sigma_*^2}\Bigr\}\le e^{-a_*^2/(8\gamma\sigma_*^2)},
\]
and if $\sigma_*=0$ the regular patch has mass zero. In particular $\E\psi=O(e^{-c/\gamma})$. The constants may depend on the fixed covariance and smoothing of this measure, as well as on the fixed data.
\item Under the conditional normal Gaussian measure, a fixed smooth positive probability density on the regular patch, charging $O_0$ and $O_+$, is followed, given $y$, by the normalized Gaussian law $b\sim N(0,\gamma\NormalCov(y))$ on $\NormalFiber y$ and by the map $X=y+b$; a fixed tube cutoff equal to one near $b=0$, followed by normalization, changes all moments below only by $O(e^{-c/\gamma})$. This measure has the moment identities of \cref{ch31:thm:regular-toron-statistic}, with errors $O(e^{-c/\gamma})$, and $\mathscr C=2\gamma^2+O(e^{-c'/\gamma})$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Item (1).} In the embedded Abelian theory every value of the connection lies in the same one-dimensional subalgebra, so path ordering reduces to exponentiation of the integral and the three cycle matrices commute. Their logarithms in the identity chart lie in $\CommMan$, so their normal coordinate is zero and $q_*=0$ on the tube; off the chart the observables vanish by definition. Thus $\ObsA=0$ everywhere for this measure. Conditionally on the field of the Abelian Maxwell measure, the three cycle angles are translates of the three independent uniformly distributed phases on $\R/4\pi\Z$, and their joint law is therefore the Haar probability measure on this three-dimensional torus, independently of the coupling (\cref{ch27:lem:abelian-reference}). The invariant open sets $O_0$ and $O_+$ contain smaller open sets of angles of positive Haar measure, and the invariance of $\psi_0$ makes these probabilities independent of the color axis of the embedded subgroup. At $b=0$ the normal cutoff equals one. If $a_0,a_+>0$ are the probabilities of these two sets of angles, then $\Prob\{\ObsB=0\}\ge a_0$ and $\Prob\{\ObsB\ge b_*\}\ge a_+$, and \cref{ch31:lem:regression} implies $\E\ObsB^2\ge a_+b_*^2$ and $\Var\ObsB\ge a_0a_+b_*^2$. This proves item (1).

\emph{Item (2): the law of the triple.} We condition on the Gaussian field. Each factor $\Hol_i(\mathsf S_ta)$ is then deterministic, right multiplication of the Haar distributed $U_i^0$ by it preserves the Haar measure, and the three $U_i^0$ remain conditionally independent. For a bounded product test $\prod_if_i(H_i)$ the conditional expectation is therefore $\prod_i\int f_i\,dH$, independently of the field. Taking indicators of rectangles, we find that the triple has the law $\Haar^{\otimes3}$ at every coupling.

\emph{Item (2): the lower bound.} On $\mathcal T_c$ the density of $d^9X$ in the tube coordinates, $d^9X=J(y,b)\,d\mathrm{vol}(y)\,db$, has a positive lower bound $J_c$. For $y\in\mathsf K_1$ we define
\[
 \overline q_y=\frac1{\abs{B^4_{r_c}}}\int_{\abs b\le r_c}q_*(y+b)\,db,\qquad V_c(y)=\int_{\abs b\le r_c}\bigl(q_*(y+b)-\overline q_y\bigr)^2\,db,
\]
where $B^4_{r_c}$ is the ball of radius $r_c$ in $\NormalFiber y$. The positive definite quadratic form $q_*(y+\cdot)$ is not constant on this ball, so $V_c(y)>0$. Since its coefficients vary continuously and the ball is fixed in any orthonormal bundle trivialization, $V_c$ is continuous on $\mathsf K_1$ and has a positive minimum by compactness. On $\mathcal T_c$ we have $\ObsB=\psi_0(y)\ge b_*$ and $\ObsA=\psi_0(y)q_*$. For all real $\alpha$ and $c$, subtracting the normal average shows
\[
 \int_{\abs b\le r_c}\bigl(\psi_0(y)(q_*(y+b)-\alpha)-c\bigr)^2\,db\ge\psi_0(y)^2V_c(y).
\]
If the law of $X$ under $P$ dominates $c_0\,d^9X$ on $\mathcal T_c$, the infimum in \cref{ch31:lem:regression} is therefore at least $c_0\kappa_{\rm c}$, where one choice is
\[
 \kappa_{\rm c}=J_cb_*^2\int_{\mathsf K_1}V_c(y)\,d\mathrm{vol}(y)>0.
\]
Since $\E_P\ObsB^2\le1$, the same lower bound holds for the statistic, whenever its denominators are positive, as assumed. In the identity chart the density of $\Haar^{\otimes3}$ is $(16\pi^2)^{-3}\prod_{i=1}^3\sinc^2(\abs{x_i}/2)$ by \eqref{ch01:eq:haar-coordinates}, which is smooth and strictly positive on $\mathcal T_c$ for any choice of $\mathsf K_1$ as above, for instance a compact subset of $O_+$ with positive relative volume. The open sets of triples over $O_0$ and $O_+$ near $b=0$ have positive Haar measure, so $\Var\ObsB>0$ and $\E\ObsB^2>0$ under $\Haar^{\otimes3}$, and the lower bound just proved shows that the statistic of $\Haar^{\otimes3}$ is a strictly positive number. This proves item (2).

\emph{Item (3).} We consider the scalar process $f_{x,i,v}=\ip v{(\mathsf S_ta)_i(x)/\sqrt\gamma}$ on the nonempty compact metric space $\Torus\times\{1,2,3\}\times S^2$. Since the smoothing is linear and fixed, every finite vector of this process is centered Gaussian, possibly with singular covariance. Its continuous separable realization and the finiteness of $\sigma_*^2$ are the hypotheses imposed in the statement. By \cref{ch31:lem:gaussian-supremum}, we obtain measurability, almost sure finiteness, $m_*<\infty$, and the displayed tail bound above the mean; the supremum variance is $\sup\Var f_{x,i,v}=\sigma_*^2$ and the supremum is $Z_*=\max_i\sup_x\abs{(\mathsf S_ta)_i(x)}/\sqrt\gamma$. The covariance before smoothing is $\gamma C$ with $C$ fixed, so the law of the normalized field, $m_*$, and $\sigma_*^2$ do not depend on $\gamma$.

We check the deterministic bound on the holonomies. Along a coordinate cycle $\ell_i$, the transport equation $H'=H(\mathsf S_ta)_i$ has speed $\abs{(\mathsf S_ta)_i}$ for the invariant metric with the norm $\abs\cdot$ on $\su$. The distance of its endpoint from the identity is at most the length of this path, which is at most $L\sup_{x,j}\abs{(\mathsf S_ta)_j(x)}$, and on the identity chart this distance is $\abs{\Log H_i}$. Taking the Euclidean norm of the three components, we obtain
\[
 \abs{\Log H}\le\sqrt3L\sup_{x,i}\abs{(\mathsf S_ta)_i(x)}=\sqrt3L\sqrt\gamma\,Z_*,
\]
where the equality uses the supremum over all unit vectors $v$, which includes both signs. Thus a triple with $\Log H\in\supp\psi$ forces $Z_*\ge a_*/\sqrt\gamma$. If $\sqrt\gamma m_*\le a_*/2$, this threshold lies strictly above the mean, and the tail bound of \cref{ch31:lem:gaussian-supremum} with $u=a_*/\sqrt\gamma-m_*>0$ gives both displayed exponential bounds; then $\E\psi\le\Prob\{\Log H\in\supp\psi\}$. If $\sigma_*^2=0$, the zero-variance clause of \cref{ch31:lem:gaussian-supremum} shows that the directional process and $Z_*$ vanish almost surely; the field vanishes, the holonomies are the identity, which lies outside the regular patch, and the patch has mass zero.

\emph{Item (4).} In an orthonormal frame of the normal space let $G$ be a standard Gaussian vector in four dimensions, independent of $y$, and let $b=\sqrt\gamma\NormalCov(y)^{1/2}G$. The frame may change between charts, but the conditional law and the following quadratic form on the normal bundle are intrinsic. We define, on the whole normal bundle over the patch,
\begin{equation}\label{ch31:eq:matched-coordinate-quadratic}
 q_{\rm coord}(y,b)=\frac12b^{\mathsf T}\NormalCov(y)^{-1}b=\gamma Q_0,\qquad Q_0=\abs G^2/2.
\end{equation}
We choose $b_{\rm t}>0$ so that $\{\abs b<b_{\rm t}\}$ lies in a fixed smaller normal tube, where the tube coordinates are unique and the normal cutoff of $\psi$ equals one. Only on this event do we identify $q_*(y+b)=q_{\rm coord}(y,b)$ and $\psi(y+b)=\psi_0(y)$; outside it, $q_*$ and $\psi$ denote their fixed bounded extensions, not the unbounded quadratic form $q_{\rm coord}$. Gaussian integration by parts in one dimension gives $\E G_i^2=1$ and $\E G_i^4=3$, and expanding the square and using independence yields
\[
 \E Q_0=2,\qquad\E Q_0^2=6,\qquad\Var Q_0=2.
\]
The compact patch has spectral bounds $cI\le\NormalCov(y)\le CI$, by \cref{ch27:thm:flowed-log-covariance}. We fix $b_1>0$ smaller than $b_{\rm t}$ and than every radius on which a tube cutoff equals one. All departures from the preceding local identities, or from these cutoffs being one, occur on $\{\abs b\ge b_1\}$, which requires $\abs G\ge b_1/\sqrt{C\gamma}$. For every fixed $r$, the Gaussian polynomial tail on this event is at most $C_re^{-c/\gamma}$: the function $\abs G^re^{-\abs G^2/8}$ is bounded, and the remaining Gaussian density integrates to a finite constant after extracting $e^{-b_1^2/(8C\gamma)}$. These bounds are uniform in $y$. For $k=1,2$ and $j=0,1,2$, the difference between $\psi(y+b)^kq_*(y+b)^j$ and $\psi_0(y)^kq_{\rm coord}(y,b)^j$ vanishes on $\{\abs b<b_1\}$; on its complement the first is bounded by a fixed constant and the second by $C\gamma^j\abs G^{2j}$. The polynomial tail bound therefore makes the expectation of the difference exponentially small, uniformly in $y$. Inserting the fixed tube cutoff also changes these moments by exponentially small errors, and its total mass is $1+O(e^{-c/\gamma})$, so dividing by this mass preserves the errors; any polynomial factor in $\gamma^{-1}$ is absorbed by decreasing $c$.

Up to these errors, $\ObsB=\psi_0(y)$ is independent of $Q_0$. The positive tangential density charges $O_0$ and $O_+$, and together with the normal ball near $b=0$ this gives fixed positive lower bounds on $\E\ObsB^2$ and $\Var\ObsB$ for small $\gamma$, by \cref{ch31:lem:regression}. For $f=\psi$ and $f=\psi^2$ we obtain
\[
 \E[fq_*]=2\gamma\E f+O(e^{-c/\gamma}),\qquad\E[fq_*^2]=6\gamma^2\E f+O(e^{-c/\gamma}).
\]
The identity \eqref{ch31:eq:exact-schur-error} of \cref{ch31:lem:regression} now implies $\mathscr C=2\gamma^2+O(e^{-c'/\gamma})$ for a smaller $c'>0$.
\end{proof}

\section{Proof of the theorem on regular commuting triples}\label{ch31:sec:proof-s2}

\begin{proof}[Proof of \cref{s2:thm:regular}]
Let $L$, $M$, $\theta$, and $n\in4\N$ be as in \cref{s2:thm:regular}, fix $J$ and the construction parameters as in \cref{ch31:sec:results}, and choose $a\ge0$ so large that $n'=nB^a$ satisfies the minimum-side conditions of \cref{ch31:sec:results}, including $2\pi/n'<r_{\rm flat}/4$. Since $[n']_M=[n]_M$, the measure $\lambda_\gamma=\lambda_{L,\gamma,[n]_M}$ of \cref{s2:thm:regular} is the measure of \cref{ch31:sec:results} for the side $n'$ (\cref{ch26:cor:common-ladder-family,ch26:thm:full-M-ladder}), so the results of this section apply with $n'$ in place of $n$. The function $\psi$ of \cref{s2:thm:regular}, with a sufficiently small tube, is a function as in \cref{ch31:def:regular-observables}(2). If necessary, we replace its normal cutoff by the average over simultaneous conjugation, which does not change $\psi$ because $\psi$ and its tangential factor are invariant. The tangential factor $\psi_0$ vanishes on a nonempty open set and is positive on another, hence at least $2b_*$ on a smaller nonempty open set for some $b_*>0$; these sets may be taken invariant since $\psi_0$ is invariant. On the tube, $q_*$ is the quadratic form of \cref{s2:thm:regular}. Part (1) of \cref{s2:thm:regular} is \cref{ch31:thm:regular-toron-statistic}. Part (2) is \cref{ch31:thm:inserted-chi-square-law}, since $w$ and $\chi_w$ satisfy the invariance and support conditions of \cref{ch31:def:regular-observables}(4); these invariant normal cutoffs, like the normal cutoff $\chi$ of $\psi$, need not be radial. Part (3) is \cref{ch31:thm:invariant-normal-bundle-gaussian}, applied to the restriction of $F$ to the normal bundle over a compact invariant regular patch containing the support of $w$ in its relative interior. The constants depend on $L$, $M$, $n$, $\theta$, and the test functions, but not on $\gamma$, and in each case the continuum limit is taken first, at fixed $\gamma$.
\end{proof}

\chapter{Quartic asymptotics near central holonomies}\label{ch32:chapter}

This section describes the continuum measures $\lambda_\gamma$ near the eight central triples $(\pm\Id,\pm\Id,\pm\Id)$ as $\gamma\to0$, and proves \cref{s2:thm:central}. We observe the holonomies $H=(H_1,H_2,H_3)$ around the three coordinate cycles, based at the origin, at a fixed flow time $t=\theta L^2$. Near the identity we write their logarithms as $X\in\su^3\simeq\R^9$. Near the trivial flat connection, the Hessian of the Wilson action vanishes in the nine constant directions, and the leading term in these directions is the constant-mode quartic form
\begin{equation*}
 Q(Y)=\frac12\sum_{i<j}\abs{y_i\times y_j}^2,\qquad Y=(y_1,y_2,y_3)\in\R^9,
\end{equation*}
where the cross product corresponds to the Lie bracket of $\su$. We study central windows of radius $r_\gamma=\gamma^{1/4}$ and show that compactly supported tests of $X/r_\gamma$ have leading expectations proportional to their integrals against the quartic reference measure $e^{-Q(Y)}\,dY$. This measure has infinite total mass, and all statements concern compactly supported tests. A continuous, nonnegative, nonzero, compactly supported invariant test has expectation comparable to $r_\gamma$. Ratios of expectations converge to ratios of integrals against $e^{-Q(Y)}\,dY$, with an error $O(\gamma^{1/4})$ for Lipschitz tests, and the dilation statistic tends to zero. We also treat the eight central triples, finitely many flow times, and holonomy paths on a compact time interval, and we compute the dilation statistic for four comparison measures.

The block averaging constraint and the effective classical action come from \cref{ch03:chapter,ch06:chapter,ch07:chapter}, and the flat refinements, the reconstruction maps, and the disintegration of the conditioned Wilson measure from \cref{ch11:chapter,ch12:chapter}. The coordinates near the trivial flat connection, the transverse Hessian, and the order of the normalization constant come from \cref{ch27:chapter}, and the regularity of the flowed zero-fluctuation reconstruction and the comparison of flowed holonomies from \cref{ch22:chapter,ch30:chapter,ch31:chapter}. Finally, we use the bound on the small-field failure probability from \cref{ch20:chapter} and the continuum limit at fixed coupling from \cref{ch26:chapter}. The covariance of \cref{ch27:thm:flowed-log-covariance} enters only in the last comparison measure. The results of this section are not used in later sections; they prove \cref{s2:thm:central} and the further statements about central triples described after it in \cref{s2:chapter}.

\Cref{ch32:sec:setting} fixes the setting and explains the scaling. The main steps are the exact quartic term of the effective classical action (\cref{ch32:sec:quartic}), the comparison of flowed holonomies (\cref{ch32:sec:holonomy}), and the integration over the transverse modes (\cref{ch32:sec:integration}). The passage to the continuum measure and the further results occupy \cref{ch32:sec:continuum,ch32:sec:rates,ch32:sec:paths,ch32:sec:comparison}, and \cref{ch32:sec:proof-central} deduces \cref{s2:thm:central}.

The separation of constant modes, with a quartic commutator interaction, from the nonconstant modes on a torus is an established idea in finite-volume Yang--Mills theory; see L\"uscher \cite{Luscher1983Torus} and Coste, Gonz\'alez-Arroyo, Jurkiewicz, and Korthals Altes \cite{CosteEtAl1985ZeroMomentum}. For a direct comparison in four-dimensional perturbation theory in finite volume, see Fodor, Holland, Kuti, N\'ogr\'adi, and Wong \cite[Section~2, (2.1)--(2.7)]{FodorEtAl2012FiniteVolumeFlow}, who separate the constant modes, treat their quartic interaction separately, and integrate the nonconstant modes. What we add is the exact coefficient $Q/n$ for the constrained minimizers of our block averaging constraint at every finite depth, with bounds uniform in the depth, and a uniform comparison on windows of size $\gamma^{1/4}$. Up to normalization, $Q$ is the action of the bosonic reduced $\SU$ Yang--Mills matrix integral with three matrices, whose divergence is known: see Krauth, Nicolai, and Staudacher \cite[arXiv version~3, (24), p.~6]{KrauthNicolaiStaudacher1998}, Krauth and Staudacher \cite[(2)]{KrauthStaudacher1998FiniteIntegrals}, and, for a rigorous treatment, Austing and Wheater \cite[Section~3 and Appendix~A]{AustingWheater2001Convergence}. The integration over the transverse modes is a Laplace argument with degenerate directions (see Wong \cite{Wong2001AsymptoticIntegrals} for background); the main work is to verify its hypotheses uniformly. The center symmetry of \cref{ch32:lem:finite-center-invariance} is the standard center symmetry of periodic lattice gauge theory, which goes back to 't Hooft \cite{Hooft1979}.

\section{Setting and notation}\label{ch32:sec:setting}

We fix the comparison side $n$ and all parameters of the construction before the coupling varies. Below, $K$ counts RG steps, and the underlying classical depth is $JK$. The quantity $a_{\mathrm{map}}$ below is the bound on the derivatives of the zero-fluctuation reconstruction maps fixed in \cref{ch30:def:paired-history}.

\begin{definition}\label{ch32:def:core-insertions}
Fix $L>0$, $\theta>0$, an odd integer $M\ge3$, an integer $J\ge1$ with $B=M^J$, and the remaining parameters of the construction, such that $a_{\mathrm{map}}\sqrt B\le32/49$. Fix $n_*\in4\N$ and a comparison side $n=n_*B^{a}$ on the sequence $(n_*B^K)_{K\ge0}$, large enough for the lower bounds on the coarse side in \cref{ch20:cor:payment-all-powers,ch26:cor:common-ladder-family,ch30:def:paired-history}, and in particular for \eqref{ch32:eq:flat-side-margin} below. These choices are made before $\gamma$ varies in $(0,\gamma_0]$, where $0<\gamma_0\le1$ is a fixed ceiling. For $K\ge0$ set
\[
 N=nB^K,\qquad g^2=\frac\gamma n,\qquad \nu=\SelectedLaw Nn\gamma,\qquad \StoppedLaw=(T_M^{JK})_\#\nu,\qquad r_\gamma=\gamma^{1/4},
\]
and let $Q$ be the quartic form on $\R^9$ displayed at the beginning of this section.
\begin{enumerate}
\item The stopped measure $\StoppedLaw$ is the law of the coarse configuration $V=T_M^{JK}U$ on $\Lat n$ when $U$ has law $\nu$. It has density
\[
 d\StoppedLaw=\widehat Z^{-1}\one_{D_r}e^{-E_{JK,\mathrm{sat}}/g^2-\overline R_{K,\gamma}}\,dH_n,\qquad \overline R_{K,\gamma}=R_{K,\gamma}-R_{K,\gamma}(\Id),
\]
where $\widehat Z$ is the normalization constant, $R_{K,\gamma}$ is the effective interaction, and $E_{JK,\mathrm{sat}}$ is the gauge-invariant extension of the effective classical action $E_{JK}$ from $B_r$ to $D_r$ of \cref{ch08:thm:compact-overlap}, that is, $E_{JK,\mathrm{sat}}(U)=E_{JK}(U^k)$ whenever $U^k\in B_r$. In particular $E_{JK,\mathrm{sat}}=E_{JK}$ on $B_r$.
\item Near the trivial orbit modulo based gauge transformations (gauge transformations equal to the identity at the origin) we use the coordinates of \cref{ch27:thm:central-stiff-chart},
\[
 V(X,s)=e^{X/n+s},\qquad X\in\R^9,\qquad d_0^*s=0,\qquad \sum_xs_i(x)=0,
\]
with $d_{\mathrm{st}}=\dim s=6n^3-6$,
where $X/n$ denotes the constant configuration and $d_0^*$ is the lattice divergence on $\Lat n$. We write $J_n(X,s)\,dX\,ds$ for the image of the product Haar measure in the based quotient, and set
\[
 F_K(X,s)=E_{JK}(V(X,s)),\qquad f_K(X)=F_K(X,0),\qquad A_K(X)=D_s^2F_K(X,0).
\]
We write $\overline R_{K,\gamma}(X,s)$ for $\overline R_{K,\gamma}(V(X,s))$.
\item Let $\mathcal H^K=(\mathcal H^K_i)_{i=1}^3$ be the holonomies, around the three coordinate cycles based at the origin, of the fine configuration flowed by the Wilson flow $\Flowlat N_{\theta L^2}$, where the fine configuration is represented through the reconstruction maps of \cref{ch12:thm:replacement-family}. Let $\mathcal H^K_0(V)$ be the same triple for the flowed zero-fluctuation reconstruction of $V$ (the map $\Xi_0^K$ of \cref{ch30:def:paired-history}), in the same gauge frame at the basepoint. Let $\mathcal H_n(V)=\Hol(V)$ be the triple of coordinate-cycle holonomies of $V$ itself, without flow.
\item Fix a neighborhood $\mathcal V$ of $(\Id,\Id,\Id)$, invariant under simultaneous conjugation and with compact closure in $(\SU\setminus\{-\Id\})^3$, on which $\Log$ denotes the componentwise principal logarithm. For a bounded Borel function $\varphi:\R^9\to\R$ with compact support, define
\[
 \mathcal I_{\gamma,\varphi}(H)=
 \begin{cases}
 \varphi(\Log H/r_\gamma),&H\in\mathcal V,\\
 0,&H\notin\mathcal V.
 \end{cases}
\]
\item A radial cutoff is a function $\chi\in C_c^\infty([0,\infty))$ that is nonnegative, not identically zero, and constant near zero. For a radial cutoff $\chi$ we write $\mathcal I_{\gamma,\chi(\abs\cdot)}$ for the observable of the test $Y\mapsto\chi(\abs Y)$, and we set
\[
 W_\chi(Y)=(4Q(Y)-9)\chi(\abs Y)-\abs Y\chi'(\abs Y),\qquad
 \WardStat(\chi)=\frac{\E_P\mathcal I_{\gamma,W_\chi}}{\E_P\mathcal I_{\gamma,\chi(\abs\cdot)}}
\]
for a probability $P$ under which the denominator is positive.
\item For a probability $P$ of a random vector $X\in\R^9$ we use instead $\mathcal I^{\mathrm{coord}}_{\gamma,\varphi}(X)=\one_{\{X\in\Log\mathcal V\}}\varphi(X/r_\gamma)$, and define $\WardStat(\chi)$ with $\mathcal I^{\mathrm{coord}}$ in place of $\mathcal I$.
\end{enumerate}
\end{definition}

We call $\WardStat(\chi)$ the dilation statistic; the name refers to the dilation integration-by-parts identity $\int W_\chi\,e^{-Q}\,dY=0$ of \cref{ch32:lem:quartic-intensity}. For each fixed bound on the support of $\varphi$ and all sufficiently small $\gamma$, the map $Y\mapsto r_\gamma Y$ sends the support of $Y\mapsto\varphi(Y)$ into a compact subset of $\Log\mathcal V$. Then $\mathcal I_{\gamma,\varphi}$ is a continuous function on $\SU^3$ for continuous $\varphi$, and the indicator in $\mathcal I^{\mathrm{coord}}_{\gamma,\varphi}$ equals one on the support of $\varphi(\cdot/r_\gamma)$. The observables are defined by extension by zero because we never use a logarithm outside $\mathcal V$.

We apply \cref{ch27:thm:central-stiff-chart} at depth $JK$; in the depth notation of that theorem, $F_K=F_{JK}$, $A_K=A_{JK}$, and $d_{\mathrm{st}}=d_n$. The coordinates $V(X,s)$ are defined on a fixed neighborhood $\{\abs X<\rho_n,\ \abs s<s_n\}$ whose image lies in $B_r\subset D_r$, and the density $J_n$ is smooth and strictly positive. The gauge directions along a based spanning tree integrate to one, while the conjugation at the root remains in the measure and is not divided out. The theorem also gives
\[
 D_sF_K(X,0)=0,\qquad a_n\Id\le A_K(X)\le C_n\Id,
\]
where the Hessian lower bound $a_n>0$ is a fixed constant (in this section $a_n$ does not denote the mesh $L/n$).
The first derivative of $\overline R_{K,\gamma}$ remains in the density. The measure $\StoppedLaw$ is the stopped measure of \cref{ch01:def:selected-law} at side $n$ and depth $JK$. Since no coarser restriction remains at the side $n$, it is the law of $V$ under $\nu$ by \cref{ch11:thm:terminal-anchor}(9).

\paragraph{Constants.}
Unless stated otherwise, constants $C,c,C_n,c_n,\dots$ in this section may depend on $n$, $L$, $\theta$, $M$, $J$, the remaining parameters, $\gamma_0$, the charts, the neighborhoods, and the gauge frames fixed in this section, and the test functions, but not on $K$, $N$, the number of preceding averaging steps, or $\gamma\in(0,\gamma_0]$. This is the dependence described in item (6) of \cref{ch01:conv:constants}. Additional dependence is indicated by subscripts. All estimates are on the periodic torus of side $L$.

\paragraph{Margins.}
Fix a radius $r_{\mathrm{flat}}<r$ below the margins of the classical, block-averaging, and gauge domains of the construction. The lower bound on $n$ in \cref{ch32:def:core-insertions} includes
\begin{equation}\label{ch32:eq:flat-side-margin}
 \frac{2\pi}n<\frac{r_{\mathrm{flat}}}4.
\end{equation}
By \cref{ch11:lem:flat-lifts}, every flat configuration on $\Lat n$ is gauge equivalent to constant commuting links $e^{H_i/n}$ with commuting $H_i\in\su$, $\abs{H_i}\le2\pi$. Its flat refinements to side $nM^\ell$ have links $e^{H_i/(nM^\ell)}$, and $\abs{H_i}/(nM^\ell)\le2\pi/n<r_{\mathrm{flat}}/4$ for every $\ell\ge0$. The flat refinements, their vanishing conditional constrained minimizers, and their vanishing normalized fluctuation variables therefore lie in all coordinate domains of the construction with the same margins at every depth. This holds near each of the eight central triples.

We also fix nested coordinate balls $\mathcal C\Subset\mathcal C^+$ in the chart of \cref{ch27:thm:central-stiff-chart}, with
\begin{equation}\label{ch32:eq:central-interior-margin}
 \frac{\rho_{\mathrm c}^+}n+s_{\mathrm c}^+<\frac12\min(r,r_{\mathrm{flat}}),\qquad
 \mathcal C^+=\{\abs X<\rho_{\mathrm c}^+,\ \abs s<s_{\mathrm c}^+\},
\end{equation}
where the radii may be reduced, and such that the closure of $\mathcal C^+$ lies in the chart. Since $\max_{x,i}\abs{X_i/n+s_i(x)}\le\abs X/n+\abs s$, the bound \eqref{ch32:eq:central-interior-margin} gives a fixed chart of link logarithms on which the derivative bounds for $\overline R_{K,\gamma}$ in \cref{ch27:lem:residual-derivatives} hold. On $\{s=0\}$, it also places the commuting constant configurations in the domains above. The coordinate map extends analytically past the closure of $\mathcal C^+$, and by compactness its derivatives of each fixed order are bounded there. These choices concern only the coordinates used for integration; the conditioned Wilson measure and the restriction to $D_r$ in $\StoppedLaw$ are unchanged.

\paragraph{Heuristics.}
In the coordinates $V(X,s)$, the stopped measure has density proportional to $e^{-F_K(X,s)/g^2}$ times the smooth positive factor $e^{-\overline R_{K,\gamma}}J_n$. By \cref{ch32:thm:absolute-quartic} below, $f_K(X)=Q(X)/n+O(\abs X^5)$, and by \cref{ch27:thm:central-stiff-chart}, $F_K(X,s)=f_K(X)+(1/2)s^{\mathsf T}A_K(X)s+O(\abs s^3)$. Since $ng^2=\gamma=r_\gamma^4$, the substitution
\[
 X=r_\gamma Y,\qquad s=gz,\qquad g=\frac{r_\gamma^2}{\sqrt n},
\]
gives
\[
 \frac{F_K(X,s)}{g^2}=Q(Y)+\frac12z^{\mathsf T}A_K(0)z+(\text{an error of order }r_\gamma\text{ after integration}).
\]
The Jacobian of the substitution is $r_\gamma^9g^{d_{\mathrm{st}}}$. By \cref{ch27:thm:sharp-normalizer}, the normalization constant is of order $g^{d_{\mathrm{st}}+4}$, where the extra power $g^4$ comes from a neighborhood of the cone of commuting triples, along which $Q$ vanishes. Since $r_\gamma^9/g^4=n^2r_\gamma$, the expectation of a compactly supported test of $X/r_\gamma$ is of order $r_\gamma$. More precisely, for a bounded test $\varphi$ supported in $\{\abs Y\le R\}$ and either output map of \cref{ch32:thm:common-scalar-core}, its expectation is $r_\gamma\kappa_{K,\gamma}\{\int\varphi(Y)e^{-Q(Y)}\,dY+O_{n,R}(\norm\varphi_\infty r_\gamma)\}$, where $\kappa_{K,\gamma}$ is positive and bounded above and below. The factor $\kappa_{K,\gamma}$ does not depend on the test and cancels in ratios, so we never need its limit. The measure $e^{-Q(Y)}\,dY$ has infinite mass because $Q$ vanishes on the five-dimensional cone of commuting triples and grows only quadratically in the four normal directions, with a coefficient proportional to the square of the distance from the origin (\cref{ch32:lem:quartic-intensity}). After rescaling, most of the mass near the cone lies at commuting triples far from the central triple. In the unscaled variables these triples give the dominant contribution to the normalization constant, but tests supported on the scale $r_\gamma$ do not see them. This is why only compactly supported tests appear.

To pass from the coarse configuration to the flowed holonomies of the fine configuration, we compare $\mathcal H^K$ with the deterministic triple $\mathcal H^K_0(V)$. The matrix difference is of order $\sqrt\gamma=r_\gamma^2$, while the window $\{\abs{\Log\mathcal H^K_0(V)}\le Rr_\gamma\}$ has probability of order $r_\gamma$. A direct unconditional $L^1$ comparison loses the window factor. Averaged higher moments, combined with this small-window bound and H\"older's inequality, suffice for the limit and give every rate $\gamma^{1/4-\varepsilon}$, $\varepsilon>0$. For the stated sharp rate we use the estimate conditional on the coarse configuration $V$ of \cref{ch30:thm:terminal-frozen-matrix-tail}. Suppose that the window is measurable with respect to $V$ and has probability $O(r_\gamma)$, and that the conditional expected difference is $O(r_\gamma^2)$ uniformly in $V$. Then the expected difference on the window is $O(r_\gamma^3)$; after the loss $r_\gamma^{-1}$ from rescaling the logarithm and division by the window mass, the error is $O(r_\gamma)=O(\gamma^{1/4})$.

Finally, we distinguish three quotients. The integration over $V$ takes place in the quotient by based gauge transformations, so that the constant coordinates $X\in\R^9$ include the simultaneous conjugation at the basepoint, which is kept in the nine-dimensional integral. Observables of the continuum measure are invariant under simultaneous conjugation of the triple, and at several flow times they are invariant under an independent conjugation at each time. On a time interval, the observable is a path in the quotient $\su^3/\Ad\SU$; no gauge frame common to different times is needed.

\section{The quartic term of the effective classical action}\label{ch32:sec:quartic}

The following theorem identifies the fourth Taylor polynomial of the effective classical action on constant configurations. Here $E_d$ is the effective classical action at depth $d$ on the lattice of side $n$, that is, the value of the constrained minimizer of \cref{ch07:thm:regular-minimum} (the background field, following Ba{\l}aban \cite{Balaban1985Variational}), with $E_0=S_W$.

\begin{theorem}\label{ch32:thm:absolute-quartic}
For every side $n$ as in \cref{ch32:def:core-insertions} there exist $\rho_0(n)>0$ and $C_n<\infty$ such that, for every depth $d\ge0$, the function $f_d(X)=E_d(e^{X/n})$ satisfies
\[
 D^jf_d(0)=0\quad(0\le j\le3),\qquad \frac1{4!}D^4f_d(0)[X,X,X,X]=\frac{Q(X)}n,
\]
and
\begin{equation}\label{ch32:eq:absolute-quartic-remainder}
 \Bigl\lvert E_d(e^{X/n})-\frac{Q(X)}n\Bigr\rvert\le C_n\abs X^5\qquad(\abs X<\rho_0(n)).
\end{equation}
The constants depend only on $n$, $M$, and the domains and derivative bounds of \cref{ch07:thm:all-root-classical}; they do not depend on $d$ or on the coupling. In particular this applies to $f_K$ of \cref{ch32:def:core-insertions}, with $d=JK$.

Moreover, for every fixed $d$ and $X$ there exist constant fine links $e^{a_i(u)}$, analytic in $u$ for $\abs u<u_{d,X}$, such that
\[
 a_i(u)=uM^{-d}x_i/n+O_{d,X}(u^2),\qquad T_M^d(e^{a(u)})=e^{uX/n},
\]
and these links lie in the domain of the variational comparison of \cref{ch06:thm:constrained-convexity} at depth $d$. The radius $u_{d,X}$ need not be uniform in $d$.
\end{theorem}

We identify the fourth Taylor polynomial exactly, at each finite depth, by comparing the minimizer with an exactly constrained trial configuration. The proof uses two different tools. To identify the Taylor coefficients at a fixed depth $d$, we use an inverse of the block averaging constraint on constant configurations whose radius of definition may shrink as $d$ grows. This is harmless, because Taylor coefficients at the origin are determined by arbitrarily small neighborhoods. For the uniformity of the remainder in $d$, we use instead the bounds on the fifth derivative of $E_d$ from \cref{ch07:thm:all-root-classical}, which are uniform in the depth. We also distinguish two constraints: the block averaging constraint $T_M^dU=e^\theta$ itself, and the gauge-modified constraint satisfied by the fields in the projected Landau gauge slice of \cref{ch06:thm:projected-landau-slice}. The trial configurations and the representative of the minimizer constructed in Step~2 satisfy the former, and their transforms into the slice in Step~1 satisfy the latter. The gauge transformation used in Step~5 need not preserve either constraint; we use it only to compute the action, which it leaves unchanged.

\begin{proof}
All variational comparisons use real targets, fields, and parameters; holomorphic extensions supply analytic representatives and Taylor bounds.

\paragraph{Step 1: the variational comparison.}
We set $\varepsilon_d=M^{-d}$ and measure lengths in units of the lattice of side $n$, so that the fine lattice has side $n/\varepsilon_d$ and the action is
\begin{equation}\label{ch32:eq:physical-action}
 S_{\varepsilon_d}(U)=\frac4{\varepsilon_d}\sum_pq(U_p).
\end{equation}
We take the minimizer and its value from \cref{ch07:thm:regular-minimum}, in the notation of \cref{ch07:def:physical-classical-data}. We write $\Xi_d$ for the constraint coordinates $\mathsf P_d^{\mathrm{cl}}$ and $H_d$ for the minimizing linear extension $\mathsf H_d$, as in \cref{ch06:thm:constrained-convexity}. The critical point is $v_d^*(\theta)\in\mathcal V_d$, the minimizing field is $A_d(\theta)=\Xi_d(v_d^*(\theta)+H_d\theta)$, and
\begin{equation}\label{ch32:eq:attained-value}
 E_d(e^\theta)=S_{\varepsilon_d}(e^{\varepsilon_dA_d(\theta)}).
\end{equation}
Fix $0<r_{\mathrm{ph}}<r_0$ within the common margins, where $r_0$ and $C_*$ are the constants of \cref{ch06:thm:constrained-convexity}. By the bound on $v_d^*$ in \cref{ch07:thm:regular-minimum}, there exists a constant $C_{\min}$, which includes the conversion from first differences to the curl, such that
\[
 \norm{v_d^*(\theta)}_\infty+\norm{\mathrm d_{\varepsilon_d}v_d^*(\theta)}_\infty\le C_{\min}\norm\theta_\infty^2.
\]
Let $\tau>0$ be a target radius with
\begin{equation}\label{ch32:eq:minimum-domain}
 \tau<\min\{r_\theta/2,\ r_{\mathrm{ph}}/(2C_*)\},\qquad C_{\min}\tau^2<r_{\mathrm{ph}}/4,
\end{equation}
where $r_\theta$ is the radius of \cref{ch07:thm:regular-minimum}. For $\norm\theta_\infty<\tau$ the critical point then lies strictly inside the convex domain of potentials and curls of \cref{ch06:thm:constrained-convexity}, which verifies the critical point hypothesis of that theorem.

Next we describe the trial configurations, which are needed only in a small neighborhood that may depend on $d$. Let $U=e^{\varepsilon_dA}$ satisfy $T_M^dU=e^\theta$ with $\norm\theta_\infty<\tau$, $\norm A_{\mathsf X}=\norm A_\infty+\norm{\operatorname{div}_{\varepsilon_d}A}_\infty<r_{\mathsf X}$, and small curl. We apply \cref{ch06:thm:projected-landau-slice} with prescribed coarse gauge datum zero. The transformed field has vanishing projected divergence and gauge-modified target exactly $e^\theta$. It has the same action, and its potential $A'$ and its curl tend to zero with those of $A$. The transformed field need not satisfy the block averaging constraint $T_M^dU=e^\theta$ itself; for this reason, Step~2 constructs a separate representative of the minimizer that does.

To check that $A'$ lies in the chart of \cref{ch06:thm:constrained-convexity}, we write the constraint coordinates as $\Xi_d(w)=w-H_d\mathscr D_d(w)$, with $\mathscr D_d(0)=D\mathscr D_d(0)=0$; here the argument $w$ is a fine field, not a vector of normalized fluctuation variables. Since $H_d$ is a fixed linear map on this finite lattice, the first-derivative estimate of \cref{ch07:thm:all-root-classical} makes $w\mapsto A'+H_d\mathscr D_d(w)$ a contraction on a sufficiently small ball, which implies that $\Xi_d$ is locally invertible at $A'$. By the defining identities of the constraint coordinates, the gauge-modified constraint of $\Xi_d(w)$ is the linear target, and the correction $H_d\mathscr D_d(w)$ has vanishing projected divergence. Hence the inverse parameter has the form $w=a+H_d\theta$ with $a\in\mathcal V_d$, and on this finite lattice the norm of $a$ in potential and curl tends to zero with $(A',\theta)$. In particular, a sufficiently small trial configuration satisfies
\begin{equation}\label{ch32:eq:trial-domain}
 \norm a_\infty+\norm{\mathrm d_{\varepsilon_d}a}_\infty<r_{\mathrm{ph}}/2.
\end{equation}

By \eqref{ch32:eq:minimum-domain} and \eqref{ch32:eq:trial-domain}, the trial parameter and the critical point lie in the same convex domain with target $e^\theta$, and so does the segment joining them. Since the transformation into the slice preserves the action, the convexity inequality of \cref{ch06:thm:constrained-convexity}, together with the minimum of \cref{ch07:thm:regular-minimum}, implies that
\begin{equation}\label{ch32:eq:trial-comparison}
 E_d(e^\theta)\le S_{\varepsilon_d}(U).
\end{equation}
The smallness required in this step may depend on $d$ and on the direction of the trial configuration.

\paragraph{Step 2: an analytic representative of the minimizer.}
The field $A_d(\theta)$ is holomorphic, and its value is \eqref{ch32:eq:attained-value}. It satisfies the gauge-modified constraint of the projected Landau slice, and its accumulated gauge transformation is a finite composition of the analytic gauge maps of that slice. We take the logarithm of this gauge transformation at the vertices of the coarse lattice, extend it by any fixed linear extension to all fine vertices, and exponentiate. The result is an analytic periodic fine gauge transformation with the prescribed values at the coarse vertices. Since $T_M$ is gauge covariant, applying this transformation changes the target of the block averaging constraint to $e^\theta$, and it leaves \eqref{ch32:eq:physical-action} unchanged. We obtain an analytic configuration $U_*(\theta)$ with
\[
 U_*(0)=\Id,\qquad T_M^dU_*(\theta)=e^\theta,\qquad S_{\varepsilon_d}(U_*(\theta))=E_d(e^\theta).
\]
Only analyticity at the fixed depth $d$ is used: even if the derivative bounds of this extension grow with $d$, it tends to the identity as $\theta\to0$ at fixed $d$.

\paragraph{Step 3: an exactly constrained trial and the upper bound.}
Fix $d$ and $X$. On constant configurations, the map $G_d(a)=\Log T_M^d(e^a)$ is analytic near zero and $DG_d(0)=\varepsilon_d^{-1}\Id_9$. Indeed, the derivative at the identity of the formula of \cref{ch03:def:centered-map} is the average of the integrals of $a$ over the block paths. On a constant configuration each of these paths has integral $Ma_i$, and $d$ iterations give $M^da_i$. To invert $G_d$ without a radius uniform in $d$, we solve
\[
 a=\varepsilon_du\frac Xn-\varepsilon_d\bigl\{G_d(a)-\varepsilon_d^{-1}a\bigr\}.
\]
Since the derivative of the term in braces vanishes at zero, the right side is a contraction with factor at most $1/2$ on a small fixed complex ball. For small $\abs u$, it also maps the ball into itself. The iterates converge uniformly on a smaller complex disc in $u$, and the limit is analytic in $u$ and real for real $u$. A fixed point satisfies $G_d(a)=uX/n$, and we obtain
\begin{equation}\label{ch32:eq:exact-trial}
 a_i(u)=u\varepsilon_dx_i/n+O_{d,X}(u^2),\qquad T_M^d(e^{a(u)})=e^{uX/n}.
\end{equation}
The potential $a(u)/\varepsilon_d$ is constant, has vanishing divergence and curl, and tends to zero as $u\to0$. We reduce $u_{d,X}$ until $\norm{uX/n}_\infty<\tau$, the input bound of the projected Landau slice holds, and the trial parameter satisfies \eqref{ch32:eq:trial-domain}. By \eqref{ch32:eq:minimum-domain}, the critical point for the same target lies in the same convex chart, and \eqref{ch32:eq:trial-comparison} applies to $e^{a(u)}$. The logarithm of a plaquette of the constant configuration $e^{a(u)}$ in the $(i,j)$ plane is $u^2[\varepsilon_dx_i/n,\varepsilon_dx_j/n]+O_{d,X}(u^3)$. Using $q(e^v)=\abs v^2/8+O(\abs v^4)$ and the fact that there are $(n/\varepsilon_d)^3$ plaquettes in each plane, we obtain
\begin{equation}\label{ch32:eq:quartic-upper}
 \begin{split}
 E_d(e^{uX/n})
 &\le\frac4{\varepsilon_d}\Bigl(\frac n{\varepsilon_d}\Bigr)^3\frac{u^4}8\sum_{i<j}\abs{[\varepsilon_dx_i/n,\varepsilon_dx_j/n]}^2+O_{d,X}(u^5)\\
 &=\frac{u^4}nQ(X)+O_{d,X}(u^5).
 \end{split}
\end{equation}

\paragraph{Step 4: the first-order term of the minimizer.}
We write the link logarithms of $U_*(uX/n)$ from Step~2 as $ua+O(u^2)$, where $a$ is a cochain on the fine torus. By Step~2, its action equals $E_d(e^{uX/n})$, which is nonnegative and, by \eqref{ch32:eq:quartic-upper}, of order $u^4$. The coefficient of $u^2$ in its action therefore vanishes. This coefficient is
\[
 \frac1{2\varepsilon_d}\sum_x\sum_{i<j}\abs{(\mathrm da)_{ij}(x)}^2,
\]
where $\mathrm d$ denotes the unscaled cochain differential on the fine torus. We conclude that $\mathrm da=0$.

We record the periodic decomposition of a closed cochain. A closed cochain has the same integral over every translate of a coordinate cycle, because the difference of two such cycles is a sum of plaquette boundaries. We subtract the constant $c_i$ equal to this integral divided by $n/\varepsilon_d$. The resulting cochain is closed and has vanishing integrals over the coordinate cycles. Its integrals over all closed paths vanish: neighboring coordinate steps can be exchanged using plaquette boundaries, adjacent inverse steps cancel, and a remaining closed path reduces to a combination of the three coordinate cycles. Hence its integral from a fixed vertex to a vertex $x$ does not depend on the path. Applying this to $a$ and writing $\phi(x)$ for the integral of the modified cochain from the fixed vertex to $x$, we have
\begin{equation}\label{ch32:eq:closed-cochain}
 a_i(x)=c_i+\phi(x+\varepsilon_de_i)-\phi(x).
\end{equation}
Each statement holds separately in each real component of $\su$.

At the identity, the derivative of the block averaging map is the average of the integrals over the block paths. For a closed cochain, a translated path with endpoint connectors and the reference path differ by a contractible closed path and have equal integrals. It follows that $d$ averaging steps send the constant part of \eqref{ch32:eq:closed-cochain} to $\varepsilon_d^{-1}c_i$, and the gradient to the gradient of the restriction of $\phi$ to the coarse lattice. The linearization of the constraint $T_M^dU_*(uX/n)=e^{uX/n}$ states that this image equals $x_i/n$ on every coarse link in direction $i$. When we average over all coarse links in direction $i$, the gradient terms cancel by periodicity, and we obtain
\begin{equation}\label{ch32:eq:harmonic-part}
 c_i=\varepsilon_dx_i/n.
\end{equation}

\paragraph{Step 5: the lower bound.}
The periodic fine gauge transformation $e^{u\phi(x)}$, with $\phi$ normalized to vanish at the root, removes the gradient in \eqref{ch32:eq:closed-cochain} to first order, and it preserves the action. In this gauge the link logarithms are $uc+u^2b+O(u^3)$ for some cochain $b$, and the plaquette logarithms are
\[
 u^2\bigl\{(\mathrm db)_{ij}(x)+[c_i,c_j]\bigr\}+O(u^3).
\]
For each $i<j$, we have $\sum_x(\mathrm db)_{ij}(x)=0$ by periodicity, and therefore
\[
 \sum_x\abs{(\mathrm db)_{ij}(x)+[c_i,c_j]}^2=\sum_x\abs{(\mathrm db)_{ij}(x)}^2+\Bigl(\frac n{\varepsilon_d}\Bigr)^3\abs{[c_i,c_j]}^2.
\]
Using \eqref{ch32:eq:harmonic-part} and $q(e^v)=\abs v^2/8+O(\abs v^4)$, we find that the coefficient of $u^4$ in $E_d(e^{uX/n})$ is at least
\[
 \frac1{2\varepsilon_d}\Bigl(\frac n{\varepsilon_d}\Bigr)^3\sum_{i<j}\abs{[\varepsilon_dx_i/n,\varepsilon_dx_j/n]}^2=\frac{Q(X)}n.
\]
Together with \eqref{ch32:eq:quartic-upper}, this proves that the fourth Taylor coefficient of $u\mapsto E_d(e^{uX/n})$ equals $Q(X)/n$ for every direction $X$. The vanishing of the lower coefficients also follows from $0\le f_d(uX)\le C_{d,X}u^4$ for both signs of small real $u$. By analyticity and polarization, we obtain the stated identities for the multilinear derivatives, so the fourth Taylor polynomial of $f_d$ at zero is $Q/n$ at every finite depth. We make no claim about the fifth Taylor polynomial.

\paragraph{Step 6: the uniform remainder.}
Fix the side $n$. On a common smaller ball, we restrict the bound of \cref{ch07:thm:all-root-classical} on the derivatives of order five of $\theta\mapsto E_d(e^\theta)$ to the linear substitution $\theta_{x,i}=X_i/n$. At the fixed side $n$ there are finitely many coordinates $\theta_{x,i}$. Summing the tensor entries and including the factors $1/n$, we obtain
\[
 \sup_{d\ge0}\sup_{\abs X<\rho_0(n)}\norm{D^5f_d(X)}\le C_n.
\]
The ball and the bound do not depend on the radii $u_{d,X}$ of the trial configurations. Since the Taylor polynomial of order four of $f_d$ at zero is $Q/n$ by Step~5, Taylor's formula on the segment from $0$ to $X$ gives
\[
 f_d(X)-\frac{Q(X)}n=\frac1{4!}\int_0^1(1-t)^4D^5f_d(tX)[X,X,X,X,X]\,dt.
\]
The absolute value of the right side is at most $C_n\abs X^5/5!$, which proves \eqref{ch32:eq:absolute-quartic-remainder}.
\end{proof}

\section{Holonomies near the trivial flat configuration}\label{ch32:sec:holonomy}

This section proves two facts about the flowed holonomies. The first is deterministic. In the central coordinates, the logarithm of the flowed zero-fluctuation holonomy triple equals $X$ up to errors of order $\abs X^2+\abs s$. Further, a configuration that is close to the set of flat configurations and whose zero-fluctuation holonomies are close to the identity lies close to the trivial flat configuration. The second fact is probabilistic: under the conditioned Wilson measure, the flowed holonomies of the configuration differ from those of its zero-fluctuation reconstruction by $O(\sqrt\gamma)$ in mean square. Let $\mathcal F_n$ denote the set of flat configurations on $\Lat n$, regarded in the quotient by based gauge transformations.

\begin{theorem}\label{ch32:thm:central-matrix-transfer}
After a fixed reduction of the central coordinate neighborhood and of $\mathcal V$, the map $Z_K(X,s)=\Log\mathcal H_0^K(V(X,s))$ is defined on that neighborhood for every $K$, and
\[
 \sup_K\norm{Z_K}_{C^{1,1}}\le C_n,\qquad
 \abs{Z_K(X,s)-X}\le C_n(\abs X^2+\abs s),\qquad
 \abs{Z_K(X,s)}\ge\tfrac34\abs X-C_n\abs s,
\]
\[
 \norm{D_XZ_K(X,s)-\Id}_{\mathrm{op}}\le C_n(\abs X+\abs s).
\]
The maps $\mathcal H_0^K$ are equicontinuous, in a fixed finite family of smooth charts of the based quotient, on a neighborhood of $\mathcal F_n$, and $\mathcal H^K_0=\mathcal H_n$ on $\mathcal F_n$ for every finite $K$. Fix a continuous distance $d$ on the based quotient. For every open neighborhood $\mathcal U$ of the trivial based orbit there exists $\delta_{\mathcal U}>0$, independent of $K$ and $\gamma$, such that
\[
 d(V,\mathcal F_n)\le\delta_{\mathcal U}\quad\text{and}\quad
 \Bigl(\sum_{i=1}^3\groupdist(\mathcal H^K_{0,i}(V))^2\Bigr)^{1/2}\le\delta_{\mathcal U}
 \qquad\text{imply}\qquad V\in\mathcal U.
\]
The constant $\delta_{\mathcal U}$ may depend on $d$ and $\mathcal U$.

Let $D_K=\max_i\norm{\mathcal H^K_i-\mathcal H^K_{0,i}(V)}_{\mathrm{op}}$. Then, uniformly in $K$ and $0<\gamma\le\gamma_0$,
\[
 \E_\nu\min(1,D_K)^2\le C_n\gamma.
\]
For every neighborhood $\mathcal V'$ with compact closure in $\mathcal V$,
\[
 \E_\nu\Bigl[\one_{\{\mathcal H^K,\mathcal H^K_0(V)\in\mathcal V'\}}\min\bigl(1,\abs{\Log\mathcal H^K-\Log\mathcal H^K_0(V)}\bigr)^2\Bigr]\le C_{n,\mathcal V'}\gamma.
\]
\end{theorem}

The estimates on $D_K$ are averages over the whole conditioned Wilson measure; they are not conditioned on the configuration being near a central triple.

\begin{proof}
Steps~1--3 prove the deterministic statements, and Step~4 the probabilistic ones.

\paragraph{Step 1: deterministic regularity.}
We apply \cref{ch31:thm:prefix-regularity} with $m=0$ to the parameters and the side $n$ of \cref{ch32:def:core-insertions}. With $m=0$ there are no fluctuation variables among the inputs. The input is the coarse configuration alone, and the map of that theorem is $\Xi_0^K=\mathcal H^K_0$, with the same gauge frame at the basepoint and the same flow time. The part of \cref{ch31:thm:prefix-regularity} concerning a neighborhood of all flat configurations applies, because \eqref{ch32:eq:flat-side-margin} places every commuting constant representative strictly inside the classical, block-averaging, and gauge margins, as checked in \cref{ch32:sec:setting}. We obtain a neighborhood of the trivial flat configuration on which $\sup_K\norm{\mathcal H^K_0}_{C^{1,1}}\le C_n$, a modulus of continuity of $\mathcal H^K_0$ near $\mathcal F_n$ that is common to all $K$, and the identity
\begin{equation}\label{ch32:eq:flat-value}
 \mathcal H^K_0(V_0)=\Hol(V_0)\qquad(V_0\in\mathcal F_n)
\end{equation}
at every finite $K$. Independently, \cref{ch11:lem:flat-lifts} explains \eqref{ch32:eq:flat-value}: the zero-fluctuation refinements of a flat configuration are flat refinements, and the Wilson flow is stationary on flat configurations. These are identities of matrices; the conjugation at the basepoint has not been divided out. The neighborhoods and the modulus are those of the deterministic theorem, on its finite cover of charts, and they do not depend on $K$ or $\gamma$. In particular, they are not chosen using the small-field event.

\paragraph{Step 2: the logarithm.}
At $V=\Id$ the output is $(\Id,\Id,\Id)$. By the common modulus, for any prescribed smaller neighborhood of the identity in $\mathcal V$, there exists a neighborhood of the input whose outputs lie in it. The logarithm and its first two derivatives are bounded on the closure of that neighborhood. Composing with the maps of Step~1, we obtain $\sup_K\norm{Z_K}_{C^{1,1}}\le C_n$. Let $b_K(X,s)=Z_K(X,s)-X$. If $s=0$ and the three components of $X$ are parallel, the links of $V(X,0)$ commute, the configuration is flat, and \eqref{ch32:eq:flat-value} implies that $b_K(X,0)=0$. Each of the nine coordinate directions of $\R^9$ is of this form, and these directions span $\R^9$. Differentiating along them, we find
\[
 b_K(0,0)=0,\qquad D_Xb_K(0,0)=0.
\]
Integrating the Lipschitz bound on $D_Xb_K$ along $v\mapsto(vX,0)$, we obtain $\abs{b_K(X,0)}\le C_n\abs X^2$, and the bound on the derivative in $s$ gives $\abs{b_K(X,s)-b_K(X,0)}\le C_n\abs s$. The Lipschitz bound on the derivative also implies $\norm{D_XZ_K(X,s)-\Id}\le C_n(\abs X+\abs s)$. We reduce the radius in $X$ so that $C_n\abs X\le1/4$. Then, by the triangle inequality, $\abs{Z_K(X,s)}\ge\abs X-C_n\abs X^2-C_n\abs s\ge(3/4)\abs X-C_n\abs s$. The same reduction works for every $K$ and every coupling.

\paragraph{Step 3: localization near the trivial flat configuration.}
The based quotient is compact, since it is the quotient of a finite product of copies of $\SU$ by a compact group, and $\mathcal F_n$ is a closed subset. On a flat configuration, the transport along a path is unchanged by elementary plaquette moves and depends only on the homotopy class of the path. Then, on the universal covering lattice, the transports from the root define a periodic gauge transformation to the trivial configuration if and only if all three cycle holonomies are the identity. Thus the trivial orbit is the only flat based orbit whose cycle triple is $(\Id,\Id,\Id)$; this is the based version of \cref{ch11:lem:flat-lifts}.

Let $\mathcal U$ be given, and let $\mathcal U_1$ be an open set containing the trivial orbit with $\overline{\mathcal U_1}\subset\mathcal U$. Suppose first that $\mathcal F_n\setminus\mathcal U_1$ is nonempty. Since it is compact and contains no flat configuration with identity cycle triple,
\[
 m=\min_{V_0\in\mathcal F_n\setminus\mathcal U_1}\Bigl(\sum_i\groupdist(\Hol_i(V_0))^2\Bigr)^{1/2}>0.
\]
By the common modulus of Step~1, \eqref{ch32:eq:flat-value}, and the continuity of $\groupdist$, there exists $\delta_1>0$ such that, for every $K$, if $V_0$ is flat and $d(V,V_0)<\delta_1$, then the quantities $(\sum_i\groupdist(\mathcal H^K_{0,i}(V))^2)^{1/2}$ and $(\sum_i\groupdist(\Hol_i(V_0))^2)^{1/2}$ differ by less than $m/2$. Let $\delta_2>0$ be smaller than the distance from $\overline{\mathcal U_1}$ to the complement of $\mathcal U$, and let $\delta_{\mathcal U}$ be smaller than $\delta_1/2$, $\delta_2/2$, $m/4$, and the radius of the charts of Step~1. Suppose that $V$ satisfies the two hypotheses, and let $V_0\in\mathcal F_n$ be a closest flat point, which exists by compactness. Then the cycle radius of $V_0$, that is, the second of the two quantities above, is less than $\delta_{\mathcal U}+m/2<m$. Hence $V_0\notin\mathcal F_n\setminus\mathcal U_1$, that is, $V_0\in\mathcal U_1$, and since $d(V,V_0)<\delta_2$, we have $V\in\mathcal U$. If $\mathcal F_n\setminus\mathcal U_1$ is empty, then $\mathcal F_n$ has positive distance from the complement of $\mathcal U$, and the first hypothesis alone implies the conclusion. This argument includes all flat configurations, in particular those near the other seven central triples.

\paragraph{Step 4: the probabilistic estimates.}
We apply \cref{ch30:thm:scaled-matrix-tail} with $m=0$ and $p=2$. Its comparison triple is $\mathcal H^K_0(V)$, and its probability measure is the whole conditioned Wilson measure $\nu$. By the moment bound of that theorem, we have
\[
 \E_\nu\min(1,D_K)^2\le C_n\gamma.
\]
This uses the condition $a_{\mathrm{map}}\sqrt B\le32/49$ imposed in \cref{ch32:def:core-insertions}. That theorem includes the conditional means, the matrices at the basepoint, and all flat configurations.

Finally, $\Log$ is Lipschitz, as a map of the three matrices, on the compact closure of $\mathcal V'$. To obtain a single constant for all pairs, we cover the closure by finitely many neighborhoods on which $\Log$ has bounded derivatives. Pairs closer than a Lebesgue number of this cover satisfy the derivative estimate in one of these neighborhoods. For the remaining pairs, we use the boundedness of $\Log$ and the positive lower bound on their distance. We obtain
\[
 \min\bigl(1,\abs{\Log H-\Log H'}\bigr)\le C_{\mathcal V'}\min\bigl(1,\max_i\norm{H_i-H_i'}_{\mathrm{op}}\bigr)\qquad(H,H'\in\mathcal V').
\]
Squaring, restricting to the event in the statement, and using the bound on $\E_\nu\min(1,D_K)^2$, we obtain the last estimate. All reductions used fixed neighborhoods, the fixed side, and the bounds of the cited theorems, so the constants have the stated dependence.
\end{proof}

\section{The quartic reference measure}\label{ch32:sec:measure}

We write $\CoreMeasure$ for the quartic reference measure $d\CoreMeasure(Y)=e^{-Q(Y)}\,d^9Y$ on $\R^9$. The following lemma records its basic properties. The divergence of its total mass is known in the matrix-integral literature cited at the beginning of this section; we give a direct proof in the coordinates of \cref{ch27:lem:commuting-cone}.

\begin{lemma}\label{ch32:lem:quartic-intensity}
The measure $\CoreMeasure$ is locally finite and has infinite total mass. For every $\chi\in C_c^\infty([0,\infty))$ that is constant near zero and every $\lambda>0$,
\[
 \int\chi(\lambda\abs Y)\,d\CoreMeasure(Y)=\lambda^{-9}\int\chi(\abs Y)e^{-\lambda^{-4}Q(Y)}\,d^9Y,
\]
and
\[
 \int\bigl\{(4Q(Y)-9)\chi(\abs Y)-\abs Y\chi'(\abs Y)\bigr\}\,d\CoreMeasure(Y)=0.
\]
If $\chi\ge0$ and $\chi$ is not identically zero, then $\int\chi(\abs Y)\,d\CoreMeasure(Y)$ is finite and strictly positive.
\end{lemma}

We call the second identity the dilation integration-by-parts identity. It states that $\int W_\chi\,d\CoreMeasure=0$ for every radial cutoff $\chi$, and it uses only the compact support of the test; no normalization of $\CoreMeasure$ is involved.

\begin{proof}
Since $Q\ge0$ is a polynomial, $0<e^{-Q}\le1$ everywhere, which proves local finiteness.

\paragraph{Infinite mass.}
We use \cref{ch27:lem:commuting-cone}, with its homogeneous cone, its injective normal tube, and its bound on the Jacobian, at every radius. We write the commuting triples as $y_i=\rho a_iu$ with $\rho\ge1$ and $a,u\in S^2$, where $(a,u)$ and $(-a,-u)$ give the same triple, and we set $\zeta_i=a_iu$. The normal space at $\zeta$ is
\[
 \mathcal B_{a,u}=\Bigl\{b=(b_1,b_2,b_3):b_i\perp u,\ \sum_ia_ib_i=0\Bigr\},\qquad\dim\mathcal B_{a,u}=4.
\]
We claim that
\begin{equation}\label{ch32:eq:normal-quartic}
 Q(\zeta+b)=\tfrac12\abs b^2+Q(b)\qquad(b\in\mathcal B_{a,u}).
\end{equation}
Indeed, $(\zeta_i+b_i)\times(\zeta_j+b_j)=u\times(a_ib_j-a_jb_i)+b_i\times b_j$. The first term lies in $u^\perp$, while $b_i\times b_j$ is parallel to $u$ because $b_i,b_j\perp u$. The two terms are therefore orthogonal. Since $\abs{u\times w}=\abs w$ for $w\perp u$, and
\[
 \sum_{i<j}\abs{a_ib_j-a_jb_i}^2=\abs a^2\sum_i\abs{b_i}^2-\Bigl\lvert\sum_ia_ib_i\Bigr\rvert^2=\abs b^2,
\]
we obtain \eqref{ch32:eq:normal-quartic}. The same computation with $y=\rho\zeta$ gives $Q(y+b)=\rho^2\abs b^2/2+Q(b)$.

Let $\eta>0$ be smaller than the relative radius of the tube in \cref{ch27:lem:commuting-cone} and so small that the Jacobian of the tube is at least $1/2$ when $\abs b/\rho\le\eta$. We restrict to $\abs b\le\eta/\rho$. For $\rho\ge1$, this set lies in the tube, and $\abs b/\rho\le\eta$. Since
\[
 Q(b)\le\frac12\sum_{i<j}\abs{b_i}^2\abs{b_j}^2\le\frac14\abs b^4,
\]
we have $Q(y+b)\le\eta^2/2+\eta^4/4$, which we denote by $C_\eta$, on this whole unbounded tube. By \cref{ch27:lem:commuting-cone}, the volume of the cone is $(1/2)\rho^4\,d\rho\,d\Omega_a\,d\Omega_u$, where the factor $1/2$ accounts for the double parametrization, and the tube is injective in the point $y$ of the cone. The normal ball has volume $v_4\eta^4\rho^{-4}$, where $v_4$ is the volume of the unit ball in $\R^4$. For every $T>1$, we obtain
\[
 \int_{\R^9}e^{-Q(X)}\,dX\ge\frac14e^{-C_\eta}(4\pi)^2v_4\eta^4\int_1^T\rho^4\rho^{-4}\,d\rho=c_\eta(T-1).
\]
Letting $T\to\infty$ proves that the total mass is infinite. All radii and constants in this argument are absolute.

\paragraph{Scaling, the dilation integration-by-parts identity, and positivity.}
The change of variables $Z=\lambda Y$, together with $Q(Z/\lambda)=\lambda^{-4}Q(Z)$, gives the scaling formula. For $\lambda$ in a compact neighborhood of $1$, the integrands and their derivatives in $\lambda$ are supported in a common compact set and have a common integrable bound. We may therefore differentiate at $\lambda=1$, which gives the dilation integration-by-parts identity. Equivalently, by the homogeneity relation $Y\cdot\nabla Q=4Q$, we have
\[
 \operatorname{div}\bigl\{Y\chi(\abs Y)e^{-Q(Y)}\bigr\}=\bigl\{9\chi(\abs Y)+\abs Y\chi'(\abs Y)-4Q(Y)\chi(\abs Y)\bigr\}e^{-Q(Y)}.
\]
The vector field on the left is smooth at zero because $\chi$ is constant there, and it vanishes outside a compact set. The integral of each of its coordinate derivatives over a box containing its support is zero, which proves the dilation integration-by-parts identity with the stated sign. Finally, a nonnegative smooth radial test that is not identically zero is positive on an interval of radii, which corresponds to a subset of $\R^9$ of positive volume. Since the density $e^{-Q}$ is positive, the integral is positive, and it is finite by compact support.
\end{proof}

\begin{remark}\label{ch32:rem:small-ball}
For $F_Q(\rho)=\CoreMeasure\{\abs Y\le\rho\}$ and $f_Q=F_Q'$ we have, as $\rho\downarrow0$,
\[
 f_Q(\rho)=\frac{32\pi^4}{105}\rho^8\bigl[1+O(\rho^4)\bigr],\qquad
 F_Q(\rho)=\frac{32\pi^4}{945}\rho^9\bigl[1+O(\rho^4)\bigr],
\]
with absolute constants for the Euclidean norm and the normalization of $Q$ used here. Indeed, polar coordinates give
\begin{equation}\label{ch32:eq:radial-density}
 f_Q(\rho)=\rho^8\int_{S^8}e^{-\rho^4Q(\omega)}\,d\omega.
\end{equation}
Since $Q$ is bounded on $S^8$, the exponential is $1+O(\rho^4)$ uniformly. The area of $S^8$ is $2\pi^{9/2}/\Gamma(9/2)=32\pi^4/105$, by $\Gamma(1/2)=\sqrt\pi$ and $\Gamma(v+1)=v\Gamma(v)$. Integrating the density from zero gives the asymptotics of $F_Q$. These formulas are not used below.
\end{remark}

\section{Integration over the transverse modes}\label{ch32:sec:integration}

The next theorem, our main integration result, computes the expectation, under the stopped measure, of a compactly supported test of the rescaled logarithm of either the unflowed coarse holonomy triple $\mathcal H_n(V)$ or the flowed zero-fluctuation holonomy triple $\mathcal H^K_0(V)$.

\begin{theorem}\label{ch32:thm:common-scalar-core}
For every $R<\infty$ there exist $C_{n,R}<\infty$ and $\gamma_R>0$ such that, for every bounded Borel function $\varphi$ supported in $\{\abs Y\le R\}$, every $K\ge0$, and every $0<\gamma\le\gamma_R$, both $T=\mathcal H_n(V)$ and $T=\mathcal H^K_0(V)$ satisfy
\[
 \E_{\StoppedLaw}\mathcal I_{\gamma,\varphi}(T)=r_\gamma\kappa_{K,\gamma}\Bigl\{\int\varphi\,d\CoreMeasure+\mathcal E_{K,\gamma,T,\varphi}\Bigr\},\qquad
 \abs{\mathcal E_{K,\gamma,T,\varphi}}\le C_{n,R}\norm\varphi_\infty r_\gamma,
\]
where the factor $\kappa_{K,\gamma}$ is the same for both maps and all tests, namely
\[
 \kappa_{K,\gamma}=(2\pi)^{d_{\mathrm{st}}/2}n^2\frac{e^{-\overline R_{K,\gamma}(0,0)}J_n(0,0)}{\sqrt{\det A_K(0)}}\,\frac{g^{d_{\mathrm{st}}+4}}{\widehat Z},\qquad0<c_n\le\kappa_{K,\gamma}\le C_n.
\]
Here $\widehat Z$ is the normalization constant of $\StoppedLaw$ in \cref{ch32:def:core-insertions}, and $c_ng^{d_{\mathrm{st}}+4}\le\widehat Z\le C_ng^{d_{\mathrm{st}}+4}$.

Further, for $T_K(X,s)=\Log T(V(X,s))$ and both maps, the change of variables $Z=T_K(X,s)$ is invertible on a fixed smaller ball of outputs, and its inverse $X=H_K(Z,s)$ satisfies
\[
 \abs{H_K(Z,s)-Z}\le C_n(\abs Z^2+\abs s),\qquad\abs{\det D_ZH_K(Z,s)-1}\le C_n(\abs Z+\abs s).
\]
\end{theorem}

The error bound depends on $\varphi$ only through $\norm\varphi_\infty$, and no modulus of continuity of $\varphi$ enters. Both deterministic maps use the based-quotient chart frames of \cref{ch32:thm:central-matrix-transfer}; their comparison with the selected frame of the conditional reconstruction below uses invariant tests. The bound accounts for the density factor $e^{-\overline R_{K,\gamma}}J_n$, including the first derivatives of $\overline R_{K,\gamma}$, for the Gaussian determinant of the transverse modes, and for the contributions of configurations away from the trivial flat configuration. We do not assert that $\kappa_{K,\gamma}$ has a limit. Since $\kappa_{K,\gamma}$ depends only on the stopped measure, it does not depend on the flow time at which $\mathcal H^K_0$ is observed.

\begin{proof}
Throughout the proof we write $D=d_{\mathrm{st}}$ and $\epsilon=r_\gamma$, and we set
\[
 a_{K,\gamma}(X,s)=e^{-\overline R_{K,\gamma}(X,s)}J_n(X,s),\qquad a^0_{K,\gamma}=a_{K,\gamma}(0,0).
\]
Steps~1--3 localize to the central coordinates and invert the output map, Step~4 rescales so that the test becomes exactly $\varphi(Y)$, and Steps~5--6 compare the density with its Gaussian--quartic model and integrate.

\paragraph{Step 1: bounds on the density.}
We apply \cref{ch27:thm:central-stiff-chart} to the stopped measure at depth $JK$, with the side, the parameters, and the upper bound $\gamma_0$ on the coupling from \cref{ch32:def:core-insertions}. The chart $\mathcal C^+$ of \eqref{ch32:eq:central-interior-margin} is a fixed chart of link logarithms, independent of the depth and the coupling. On it, \cref{ch27:lem:residual-derivatives}, with $d=JK$ and link logarithms $X/n+s$, together with the residual value bound (P3) in \cref{ch27:sec:stopped}, gives
\[
 \sup_{K,\,0<\gamma\le\gamma_0}\ \sup_{\mathcal C^+}\bigl(\abs{\overline R_{K,\gamma}}+\norm{D_{X,s}\overline R_{K,\gamma}}\bigr)\le C_n.
\]
The smooth positive density $J_n$ has positive upper and lower bounds and bounded first derivatives on the closure of a slightly smaller chart that still contains $\overline{\mathcal C}$, and we replace $\mathcal C^+$ by this chart. The identity
\[
 D_{X,s}a_{K,\gamma}=e^{-\overline R_{K,\gamma}}\bigl(D_{X,s}J_n-J_nD_{X,s}\overline R_{K,\gamma}\bigr)
\]
then gives, on this fixed chart,
\begin{equation}\label{ch32:eq:complete-amplitude}
 0<c_n\le a_{K,\gamma}(X,s)\le C_n,\qquad\norm{D_{X,s}a_{K,\gamma}(X,s)}\le C_n.
\end{equation}
This uses the first derivatives of the centered effective interaction in both $X$ and $s$. Together with the uniform classical derivative bounds of \cref{ch07:thm:all-root-classical}, \cref{ch27:thm:central-stiff-chart} also gives
\begin{equation}\label{ch32:eq:stiff-bounds}
 \begin{gathered}
 c_n\Id\le A_K(X)\le C_n\Id,\qquad\norm{A_K(X)-A_K(0)}\le C_n\abs X,\\
 F_K(X,s)=f_K(X)+\tfrac12s^{\mathsf T}A_K(X)s+O_n(\abs s^3),\qquad F_K(X,s)\ge f_K(X)+c_n\abs s^2.
 \end{gathered}
\end{equation}
The density in \cref{ch27:thm:central-stiff-chart} at depth $JK$ is the stopped measure of \cref{ch32:def:core-insertions}, so its normalization constant is $\widehat Z$. By \cref{ch27:thm:sharp-normalizer}, after reducing the upper bound on the coupling if necessary, we have
\begin{equation}\label{ch32:eq:normalizer}
 c_ng^{D+4}\le\widehat Z\le C_ng^{D+4}.
\end{equation}

\paragraph{Step 2: reduction to a neighborhood of the trivial flat configuration.}
Fix a neighborhood $\mathcal U$ of the trivial based orbit whose closure lies in the coordinate chart of \eqref{ch32:eq:stiff-bounds}. By \cref{ch32:thm:central-matrix-transfer}, applied to the map $\mathcal H^K_0$, there exists $\delta>0$ such that a configuration within distance $\delta$ of $\mathcal F_n$ whose cycle radius $(\sum_i\groupdist(\mathcal H^K_{0,i}(V))^2)^{1/2}$ is at most $\delta$ lies in $\mathcal U$. For the map $\mathcal H_n=\Hol$, the same statement follows from the argument of Step~3 of that proof, with the continuous map $\Hol$ in place of $\mathcal H^K_0$. On the complement of $\{d(V,\mathcal F_n)\le\delta\}$, we have $E_0\ge c_{n,\delta}>0$ by the compactness of the configuration space and $E_0^{-1}(0)=\mathcal F_n$. The lower bound $E_{JK,\mathrm{sat}}\ge\kappa E_0$ on $D_r$ and the bound $\abs{\overline R_{K,\gamma}}\le C_n$ on $D_r$, properties (P1) and (P3) in \cref{ch27:sec:stopped}, together with \eqref{ch32:eq:normalizer}, give
\begin{equation}\label{ch32:eq:off-flat}
 \StoppedLaw\{d(V,\mathcal F_n)>\delta\}\le C_ng^{-(D+4)}e^{-c_n/g^2}.
\end{equation}
Since the product Haar measure has total mass one, no volume factor depending on $K$ appears in this bound. Suppose that $R\epsilon<\delta$ and that the image of $\{\abs Y\le R\}$ under $Y\mapsto\epsilon Y$ lies in $\Log\mathcal V$. If $\mathcal I_{\gamma,\varphi}(T)\ne0$, then $\abs{\Log T}\le R\epsilon$, and the cycle radius is at most $R\epsilon<\delta$, since $\groupdist(H_i)\le\abs{\Log H_i}$. Every contribution to either observable from $V\notin\mathcal U$ is therefore bounded by \eqref{ch32:eq:off-flat}. The flat configurations near the other seven central triples, and all other flat configurations, still contribute to $\widehat Z$.

\paragraph{Step 3: the output coordinates.}
For $T=\mathcal H^K_0$, \cref{ch32:thm:central-matrix-transfer} gives
\begin{equation}\label{ch32:eq:near-identity-output}
 \abs{T_K(X,s)-X}\le C_n(\abs X^2+\abs s),\qquad\norm{D_XT_K(X,s)-\Id}\le C_n(\abs X+\abs s).
\end{equation}
For $T=\Hol$, each cycle holonomy is a product of $n$ link matrices of $V(X,s)$, which are analytic functions of $(X,s)$ at the fixed side $n$, and at $s=0$ the $i$-th holonomy is exactly $e^{x_i}$. Then $T_K(X,0)=X$ and $D_XT_K(X,0)=\Id$. Since these finite products and $\Log$ have bounded derivatives, \eqref{ch32:eq:near-identity-output} holds for this map as well, with constants independent of $K$.

Fix a convex ball $\{\abs X\le\rho\}$ and a ball in $s$ on which $\norm{D_XT_K-\Id}\le1/4$ for both maps. We set $b_K=T_K-X$ and restrict $\abs s$ further so that $\abs{b_K(0,s)}\le\rho/8$. For $\abs Z<\rho/4$, the map $X\mapsto Z-b_K(X,s)$ sends the closed ball of radius $\rho/2$ into itself, since $\abs{Z-b_K(X,s)}\le\abs Z+\abs{b_K(0,s)}+\abs X/4\le\rho/2$, and it is a contraction with factor at most $1/4$. Its iterates converge to a unique fixed point $X=H_K(Z,s)$, which solves $T_K(X,s)=Z$. The inequality
\[
 \abs{T_K(X,s)-T_K(X',s)}\ge\tfrac34\abs{X-X'}
\]
on the larger convex ball excludes any other preimage there. Differentiating the fixed point equation, or taking difference quotients and using the uniformly convergent Neumann series for $(\Id+D_Xb_K)^{-1}$, we obtain
\[
 D_ZH_K=\bigl(\Id+D_Xb_K(H_K,s)\bigr)^{-1}.
\]
The fixed point equation first gives $\abs{H_K}\le\abs Z+\abs{b_K(0,s)}+\abs{H_K}/4$, which implies $\abs{H_K}\le C_n(\abs Z+\abs s)$, and then
\begin{equation}\label{ch32:eq:inverse-output}
 \abs{H_K(Z,s)-Z}\le C_n(\abs Z^2+\abs s),\qquad\abs{\det D_ZH_K(Z,s)-1}\le C_n(\abs Z+\abs s).
\end{equation}
For the determinant, we expand about $\Id_9$ and use the bound on $D_Xb_K$; the determinant is positive since $D_ZH_K$ stays close to $\Id_9$. This proves the second part of the theorem. We may take the neighborhood $\mathcal U$ of Step~2 inside this domain, so that points outside it whose output lies in the compact window are controlled by \eqref{ch32:eq:off-flat}. Inside $\mathcal U$, after a further fixed reduction of $\rho$, \eqref{ch32:eq:near-identity-output} implies the lower bound $\abs{T_K(X,s)}\ge(3/4)\abs X-C_n\abs s$ for both maps. Because of its term in $s$, we use it together with the tail bound of Step~4.

\paragraph{Step 4: the transverse tail and the change of variables.}
Since $f_K\ge0$, \eqref{ch32:eq:stiff-bounds} and the bounds on the density factor give
\begin{equation}\label{ch32:eq:stiff-tail}
 \StoppedLaw\bigl(\{\abs s>\epsilon\}\cap\{V\text{ in the central coordinates}\}\bigr)\le C_ng^{-4}e^{-c_n\epsilon^2/g^2}=C_ng^{-4}e^{-c_n'/\sqrt\gamma}.
\end{equation}
To see this, we split $e^{-c_n\abs s^2/g^2}$ into two equal factors and bound one of them by $e^{-c_n\epsilon^2/(2g^2)}$ on $\{\abs s>\epsilon\}$. Integrating the other over $\R^D$ gives $C_ng^D$. The $X$-integral is over a bounded set, and we divide by \eqref{ch32:eq:normalizer}. In the last equality, we used $\epsilon^2/g^2=n/\sqrt\gamma$. Both \eqref{ch32:eq:off-flat} and \eqref{ch32:eq:stiff-tail} are smaller than every fixed power of $\epsilon$: with $v=1/\sqrt\gamma$, each is a fixed power of $v$ times $e^{-cv}$ or $e^{-cv^2}$.

On $\{\abs s\le\epsilon\}$, an output with $\abs{T_K}\le R\epsilon$ satisfies $\abs X\le C_{n,R}\epsilon$ by the lower bound of Step~3. For $\gamma_R$ small, this lies in the domain of the inverse. Conversely, the inverse is defined for all $\abs Z\le R\epsilon$ and $\abs s\le\epsilon$, and the bound $\abs{H_K}\le C_{n,R}\epsilon$ places its values in $\mathcal U$ for $\gamma_R$ small. The part of the unnormalized integral of the observable over $\mathcal U\cap\{\abs s\le\epsilon\}$ is therefore transformed exactly by
\begin{equation}\label{ch32:eq:core-change}
 Z=\epsilon Y,\qquad s=gz,\qquad X=H_K(\epsilon Y,gz),\qquad dX\,ds=\epsilon^9g^D\det D_ZH_K(\epsilon Y,gz)\,dY\,dz.
\end{equation}
In these variables the test is exactly $\varphi(Y)$, and no regularity of $\varphi$ is needed. The variable $z$ ranges over the ball $\{\abs z\le\epsilon/g\}$, and the test restricts $Y$ to $\{\abs Y\le R\}$. Since $g=\epsilon^2/\sqrt n$, \eqref{ch32:eq:inverse-output} gives on this domain
\begin{equation}\label{ch32:eq:scaled-inverse}
 \Bigl\lvert\frac X\epsilon-Y\Bigr\rvert\le C_{n,R}\epsilon(1+\abs z),\qquad\abs{\det D_ZH_K-1}\le C_{n,R}\epsilon(1+\abs z),\qquad\frac{\abs X}\epsilon\le C_{n,R}.
\end{equation}
The last bound uses $\abs s\le\epsilon$, so it holds on the whole truncated ball in $z$, even when $\abs z$ is large.

\paragraph{Step 5: comparison of the density.}
By \cref{ch32:thm:absolute-quartic} and $ng^2=\epsilon^4$, we have $f_K(X)/g^2=Q(X/\epsilon)+O(\abs X^5/g^2)$, and therefore
\[
 \Bigl\lvert\frac{f_K(X)}{g^2}-Q(X/\epsilon)\Bigr\rvert\le C_n\frac{\abs X^5}{g^2}\le C_{n,R}\epsilon.
\]
Since $X/\epsilon$ and $Y$ lie in a fixed ball, on which $Q$ has bounded first derivatives, the first bound in \eqref{ch32:eq:scaled-inverse} gives
\begin{equation}\label{ch32:eq:constant-phase-error}
 \Bigl\lvert\frac{f_K(X)}{g^2}-Q(Y)\Bigr\rvert\le C_{n,R}\epsilon(1+\abs z).
\end{equation}
This uses only $\abs X\le C_{n,R}\epsilon$, which holds on the whole truncated domain. In particular, it bounds the absolute error on the compact rescaled window, including the directions of commuting triples, where $Q$ vanishes. The expansion in \eqref{ch32:eq:stiff-bounds} gives
\begin{equation}\label{ch32:eq:stiff-phase-error}
 \Bigl\lvert\frac{F_K(X,gz)-f_K(X)}{g^2}-\frac12z^{\mathsf T}A_K(0)z\Bigr\rvert\le C_{n,R}\bigl(\epsilon\abs z^2+g\abs z^3\bigr),
\end{equation}
where we used $\norm{A_K(X)-A_K(0)}\le C_n\abs X\le C_{n,R}\epsilon$ and the cubic remainder in $s=gz$. We also use the elementary inequality
\begin{equation}\label{ch32:eq:exponential-difference}
 \abs{e^{-A}-e^{-B}}\le\abs{A-B}\bigl(e^{-A}+e^{-B}\bigr)\qquad(A,B\in\R),
\end{equation}
which holds because the integral of the derivative of $t\mapsto e^{-t}$ between $A$ and $B$ is at most $\abs{A-B}\max(e^{-A},e^{-B})$.

Let $P_K(Y,z)=F_K(H_K(\epsilon Y,gz),gz)/g^2$ and $P^0_K(Y,z)=Q(Y)+z^{\mathsf T}A_K(0)z/2$. Both are at least $c_n\abs z^2$, by $f_K\ge0$, $Q\ge0$, and the lower bounds in \eqref{ch32:eq:stiff-bounds}. Combining \eqref{ch32:eq:constant-phase-error} and \eqref{ch32:eq:stiff-phase-error}, and using $g\le C_n\epsilon^2\le C_n\epsilon$, we find
\[
 \abs{P_K-P^0_K}\le C_{n,R}\epsilon\bigl(1+\abs z+\abs z^2+\abs z^3\bigr).
\]
By \eqref{ch32:eq:exponential-difference}, $\abs{e^{-P_K}-e^{-P^0_K}}$ is at most $C_{n,R}\epsilon$ times a fixed polynomial in $\abs z$ times $e^{-c_n\abs z^2}$, which is integrable over $\R^D$ uniformly in $K$ and $\gamma$; the phase error itself need not be uniformly small on the whole truncated ball in $z$. For the density factor and the Jacobian, we write $b_{K,\gamma}(Y,z)=a_{K,\gamma}(X,gz)\det D_ZH_K(\epsilon Y,gz)$ with $X=H_K(\epsilon Y,gz)$. By \eqref{ch32:eq:complete-amplitude} and \eqref{ch32:eq:scaled-inverse}, these quantities are bounded on our domain and
\[
 \abs{b_{K,\gamma}(Y,z)-a^0_{K,\gamma}}\le C_{n,R}\epsilon(1+\abs z).
\]
Splitting the difference as $(b_{K,\gamma}-a^0_{K,\gamma})e^{-P_K}+a^0_{K,\gamma}(e^{-P_K}-e^{-P^0_K})$ and using that $t\mapsto(1+t+t^2+t^3)e^{-c_nt^2/2}/(1+t)$ is bounded on $[0,\infty)$, we obtain
\begin{equation}\label{ch32:eq:compact-phase-majorant}
 \Bigl\lvert b_{K,\gamma}(Y,z)e^{-P_K(Y,z)}-a^0_{K,\gamma}e^{-P^0_K(Y,z)}\Bigr\rvert\le C_{n,R}\epsilon(1+\abs z)e^{-c_n'\abs z^2}\qquad(\abs Y\le R,\ \abs z\le\epsilon/g),
\end{equation}
with $c_n'=c_n/2$.

\paragraph{Step 6: integration and the common factor.}
The Gaussian integral of $a^0_{K,\gamma}e^{-P^0_K}$ over $\{\abs z>\epsilon/g\}$ is exponentially small, since $\epsilon/g=\sqrt n/\epsilon\to\infty$. Integrating \eqref{ch32:eq:compact-phase-majorant} first in $z$ and then over $\{\abs Y\le R\}$, we obtain
\begin{equation}\label{ch32:eq:unnormalized-core}
 \widehat Z\,\E_{\StoppedLaw}\mathcal I_{\gamma,\varphi}(T)=g^D\epsilon^9\Bigl\{a^0_{K,\gamma}\frac{(2\pi)^{D/2}}{\sqrt{\det A_K(0)}}\int\varphi(Y)e^{-Q(Y)}\,dY+O_{n,R}\bigl(\norm\varphi_\infty\epsilon\bigr)\Bigr\}.
\end{equation}
The contributions discarded in Steps~2 and~4 satisfy the same bound after reducing $\gamma_R$: after normalization by $\widehat Z$ they are $O_{n,R}(\norm\varphi_\infty\epsilon^2)$, while the prefactor of the claimed expansion is bounded above and below by fixed multiples of $\epsilon$.

Finally, since $\epsilon^4=\gamma=ng^2$, we have the identity
\[
 \frac{g^D\epsilon^9}{\widehat Z}=\epsilon n^2\frac{g^{D+4}}{\widehat Z}.
\]
Thus the coefficient of $\int\varphi\,d\CoreMeasure$ in \eqref{ch32:eq:unnormalized-core}, divided by $\widehat Z$, is exactly $\epsilon\kappa_{K,\gamma}$. The bounds $c_n\le\kappa_{K,\gamma}\le C_n$ follow from \eqref{ch32:eq:normalizer}, $c_n\le a^0_{K,\gamma}\le C_n$, and $c_n\Id\le A_K(0)\le C_n\Id$ in the fixed dimension $D$. Dividing by $\epsilon\kappa_{K,\gamma}$, we obtain the stated bound on $\mathcal E_{K,\gamma,T,\varphi}$. The leading term involves only $a^0_{K,\gamma}$ and $A_K(0)$, which are the same for both maps; the factor is therefore the same for both maps and every test. Every reduction used a radius or an upper bound on the coupling depending only on the fixed data and $R$.
\end{proof}

\section{Passage to the continuum measure}\label{ch32:sec:continuum}

We now pass from the stopped measure to the conditioned Wilson measure, then to the Wilson measure, and finally to the continuum measure. The order of limits is as follows: at each fixed $\gamma$ we let $K\to\infty$ with the comparison side $n$ fixed, and only afterwards do we let $\gamma\to0$. Throughout, $\lambda_\gamma=\lambda_{L,\gamma,[n_*]_M}$ denotes the continuum measure for the sequence of sides $(n_*B^K)_{K\ge0}$ (\cref{ch26:thm:tier-one,ch26:cor:common-ladder-family}). Since $n=n_*B^{a}$, the classes $[n]_M$ and $[n_*]_M$ coincide. We observe the holonomies of a trajectory around the three coordinate cycles based at the origin, at the time $t=\theta L^2$. Under $\lambda_\gamma$ this triple is defined up to simultaneous conjugation, and we use invariant tests.

\begin{theorem}\label{ch32:thm:core-ratios-and-ward}
Fix the data of \cref{ch32:def:core-insertions} before varying $\gamma$. For every continuous compactly supported function $\varphi:\R^9\to\R$ that is invariant under simultaneous conjugation and every radial cutoff $\chi$,
\[
 \lim_{\gamma\downarrow0}\frac{\E_{\lambda_\gamma}\mathcal I_{\gamma,\varphi}}{\E_{\lambda_\gamma}\mathcal I_{\gamma,\chi(\abs\cdot)}}=\frac{\int\varphi\,d\CoreMeasure}{\int\chi(\abs Y)\,d\CoreMeasure(Y)}.
\]
For every such $\varphi$ that is nonnegative and not identically zero, there exist $0<c_\varphi\le C_\varphi<\infty$ and $\gamma_\varphi>0$ such that
\[
 c_\varphi r_\gamma\le\E_{\lambda_\gamma}\mathcal I_{\gamma,\varphi}\le C_\varphi r_\gamma\qquad(0<\gamma\le\gamma_\varphi).
\]
In particular the denominator above is positive for small $\gamma$, and
\[
 \lim_{\gamma\downarrow0}\mathcal S_{\gamma,\lambda_\gamma}(\chi)=0.
\]
Further, for any two smooth compactly supported functions $\chi_1,\chi_2$ on $[0,\infty)$ that are not identically zero, with $A_i=\mathcal I_{\gamma,\chi_i(\abs\cdot)}$,
\[
 \frac{\Var_{\lambda_\gamma}(A_1)}{\Var_{\lambda_\gamma}(A_2)}\longrightarrow\frac{\int\chi_1(\abs Y)^2\,d\CoreMeasure(Y)}{\int\chi_2(\abs Y)^2\,d\CoreMeasure(Y)}\qquad(\gamma\downarrow0).
\]
\end{theorem}

The tests $\chi_1,\chi_2$ in the variance statement need not be nonnegative. The loops and the flow time are fixed, while the window shrinks with $\gamma$. Each expectation under $\lambda_\gamma$ is the limit, as $K\to\infty$ at fixed $\gamma$, of the expectation of the corresponding observable of the flowed lattice holonomies under the Wilson measure $\mu_{nB^K,\gamma}$. By \cref{ch20:cor:payment-all-powers}, the small-field failure probability satisfies $\sup_K\mu_{nB^K,\gamma}(S_{nB^K,n,\gamma}^c)=O_{n,q}(\gamma^q)$ for every fixed $q>0$, which is $o(r_\gamma)$.

\begin{proof}
For a compactly supported bounded test, we write $m(\varphi)=\int\varphi\,d\CoreMeasure$, and we set $\epsilon=r_\gamma$. Until Step~4, where we pass to the continuum measure, we work at finite $K$, uniformly in $K$.

\paragraph{Step 1: comparison under the conditioned Wilson measure.}
Let the support of $\varphi$ lie in the ball of radius $R$, and let $0<\eta\le1$. For $\eta\epsilon<1$, Markov's inequality and the bound on $\E_\nu\min(1,D_K)^2$ in \cref{ch32:thm:central-matrix-transfer} give
\begin{equation}\label{ch32:eq:rare-matrix-event}
 \nu\{D_K>\eta\epsilon\}\le C_n\eta^{-2}\frac\gamma{\epsilon^2}=C_n\eta^{-2}\gamma^{1/2}.
\end{equation}
On the complementary event, if either of $\mathcal I_{\gamma,\varphi}(\mathcal H^K)$ and $\mathcal I_{\gamma,\varphi}(\mathcal H^K_0(V))$ is nonzero, the corresponding triple is within distance $C_R\epsilon$ of $(\Id,\Id,\Id)$ as a triple of matrices, and the other triple is within an additional distance $\eta\epsilon$. For $\gamma$ small, both triples therefore lie in a fixed smaller neighborhood of the identity, independently of $K$. Since $\Log$ is Lipschitz there, their rescaled logarithms differ by at most $C_n\eta$, and the rescaled logarithm of $\mathcal H^K_0(V)$ lies in the ball of radius $R+C_n$.

Let
\[
 \omega_\varphi(v)=\sup\bigl\{\abs{\varphi(Y)-\varphi(Y')}:\abs{Y-Y'}\le v\bigr\},
\]
which tends to zero as $v\downarrow0$ since $\varphi$ is uniformly continuous. \Cref{ch32:thm:common-scalar-core}, applied to the indicator function of the ball of radius $R+C_n$, shows that the event that the rescaled logarithm of $\mathcal H^K_0(V)$ lies in this ball has $\StoppedLaw$-probability at most $C_{n,R}\epsilon$. Since $\mathcal H^K_0(V)$ depends only on $V$, and the law of $V$ under $\nu$ is $\StoppedLaw$, we obtain
\begin{equation}\label{ch32:eq:continuous-transfer}
 \Bigl\lvert\E_\nu\mathcal I_{\gamma,\varphi}(\mathcal H^K)-\E_{\StoppedLaw}\mathcal I_{\gamma,\varphi}(\mathcal H^K_0)\Bigr\rvert\le C_{n,R}\epsilon\,\omega_\varphi(C_n\eta)+C_n\norm\varphi_\infty\eta^{-2}\gamma^{1/2}.
\end{equation}
Here the first term bounds the difference on $\{D_K\le\eta\epsilon\}$, and the second term bounds it on the event in \eqref{ch32:eq:rare-matrix-event}. After division by $\epsilon$, the right side tends to zero if we first let $\gamma\downarrow0$ at fixed $\eta$ and then let $\eta\downarrow0$, uniformly in $K$. The factor $\epsilon$ in front of the modulus of continuity is essential; it comes from the small probability of the window, and uniform continuity alone would not give it.

\paragraph{Step 2: removing the conditioning.}
Let $e_{K,\gamma}=\mu_{nB^K,\gamma}(S^c_{nB^K,n,\gamma})$. At our fixed side $n$, we have $e_{K,\gamma}\le C_{n,q}\gamma^q$ for every fixed $q>0$, uniformly in $K$, by \cref{ch20:cor:payment-all-powers}. For any bounded observable $F$, conditioning on the small-field event gives
\[
 \E_\mu F=(1-e_{K,\gamma})\E_\nu F+e_{K,\gamma}\E_{\mu(\cdot\mid S^c)}F,\qquad\abs{\E_\mu F-\E_\nu F}\le2\norm F_\infty e_{K,\gamma},
\]
where $\mu=\mu_{nB^K,\gamma}$; if $e_{K,\gamma}=0$ the inequality holds without the second conditional expectation. For $q>1/4$, this error is $o(\epsilon)$ uniformly in $K$. Combining this with \eqref{ch32:eq:continuous-transfer} and \cref{ch32:thm:common-scalar-core}, we obtain, for each fixed continuous compactly supported test,
\begin{equation}\label{ch32:eq:original-core}
 \E_{\mu_{nB^K,\gamma}}\mathcal I_{\gamma,\varphi}(\mathcal H^K)=\epsilon\kappa_{K,\gamma}m(\varphi)+\epsilon\delta^\varphi_{K,\gamma},\qquad\sup_K\abs{\delta^\varphi_{K,\gamma}}\longrightarrow0\quad(\gamma\downarrow0).
\end{equation}
The signed error $\delta^\varphi_{K,\gamma}$ converges by the explicit bound with two parameters above. Given a tolerance, we first choose $\eta$ to control the term with the modulus of continuity, and then $\gamma$ to control the remaining terms. No choice of the comparison side or of the parameters depends on $\gamma$.

\paragraph{Step 3: bounds and ratios at finite $K$.}
If $\varphi\ge0$ is continuous and not identically zero, it is positive on a nonempty open ball, and since $e^{-Q}$ is positive everywhere, $m(\varphi)>0$. By the bounds on $\kappa_{K,\gamma}$ in \cref{ch32:thm:common-scalar-core} and \eqref{ch32:eq:original-core}, there exist constants $0<c_\varphi\le C_\varphi$ with
\begin{equation}\label{ch32:eq:original-positive-mass}
 c_\varphi\epsilon\le\E_{\mu_{nB^K,\gamma}}\mathcal I_{\gamma,\varphi}(\mathcal H^K)\le C_\varphi\epsilon
\end{equation}
for all $K$ and all sufficiently small $\gamma$. For a general $\varphi$ and the fixed radial cutoff $\chi$, let $b=m(\varphi)/m(\chi(\abs\cdot))$. We apply \eqref{ch32:eq:original-core} to $\varphi-b\chi(\abs\cdot)$, using $\mathcal I_{\gamma,\varphi-b\chi(\abs\cdot)}=\mathcal I_{\gamma,\varphi}-b\mathcal I_{\gamma,\chi(\abs\cdot)}$. The leading term vanishes, and the expectation of this observable is $o(\epsilon)$ uniformly in $K$. Since \eqref{ch32:eq:original-positive-mass} gives a lower bound $c\epsilon$ for the denominator, uniformly in $K$, the ratio of the expectations under the Wilson measure tends to $b$ as $\gamma\downarrow0$, uniformly in $K$.

\paragraph{Step 4: passage to the continuum measure.}
We fix $\gamma$ and identify the limit as $K\to\infty$. For small $\gamma$, the support of the observable lies strictly inside the logarithmic chart, and $\mathcal I_{\gamma,\varphi}$, extended by zero, is a continuous function of the triple. It is invariant under simultaneous conjugation because $\mathcal V$ and $\varphi$ are invariant and the logarithm is conjugation covariant in its chart. By \cref{ch02:lem:seven-traces}, $\mathcal I_{\gamma,\varphi}$ is therefore a continuous function of the normalized traces of $H_1$, $H_2$, $H_3$, $H_1H_2$, $H_1H_3$, $H_2H_3$, and $H_1H_2H_3$, and convergence in law of these seven traces implies convergence of the expectation of $\mathcal I_{\gamma,\varphi}$. The seven traces are characters, divided by two, of the holonomies of loops obtained by concatenating the three based coordinate cycles, observed at the same time. These loops and their lattice versions are covered by \cref{ch26:thm:tier-one}.

To apply that theorem at a given $\gamma$, we may have to drop finitely many terms of the sequence $n_*B^K$. By \cref{ch26:cor:common-ladder-family}, the shortened sequence has the same tail and hence the same limit of the joint law of the flowed loops at fixed coupling, and neither the comparison side in \eqref{ch32:eq:original-core} nor its constants change.

We now let $K\to\infty$ at fixed $\gamma$. The bounds \eqref{ch32:eq:original-positive-mass} pass to the limit, and the expectation of the observable of $\varphi-b\chi(\abs\cdot)$ remains $o(\epsilon)$, since that bound was uniform in $K$. Dividing by the limiting denominator and then letting $\gamma\downarrow0$, we obtain the ratio limit and the two-sided bounds for $\lambda_\gamma$.

\paragraph{Step 5: the dilation statistic and the variances.}
The function $W_\chi$ is continuous, compactly supported, and invariant, and $m(W_\chi)=0$ by \cref{ch32:lem:quartic-intensity}. Applying the ratio limit to $W_\chi$, we obtain $\mathcal S_{\gamma,\lambda_\gamma}(\chi)\to0$.

For the variances, let $m_i=m(\chi_i(\abs\cdot)^2)>0$ and $b=m_1/m_2$. Since $A_i^2=\mathcal I_{\gamma,\chi_i(\abs\cdot)^2}$, \eqref{ch32:eq:original-core} applied to $\chi_1(\abs\cdot)^2-b\chi_2(\abs\cdot)^2$ shows that $\E A_1^2-b\E A_2^2=o(\epsilon)$ under the Wilson measure, uniformly in $K$. By the same formula, each mean $\E A_i$ is $O(\epsilon)$, and subtracting the squared means changes this difference by $O(\epsilon^2)$. Further, since $\E A_2^2\ge c\epsilon m_2$ and $(\E A_2)^2=O(\epsilon^2)$, we have $\Var A_2\ge c'\epsilon$ for small $\gamma$, uniformly in $K$. We conclude that $\Var A_1/\Var A_2-b\to0$ uniformly in $K$. At fixed $\gamma$, the first and second moments pass to $\lambda_\gamma$ by the identification of Step~4, and the ratio of the variances tends to $b$.
\end{proof}

\section{Rates, central triples, and several times}\label{ch32:sec:rates}

This section strengthens \cref{ch32:thm:core-ratios-and-ward} in three directions: a rate $\gamma^{1/4}$ for Lipschitz tests, the extension to the eight central triples, and joint statements at finitely many flow times.

\begin{definition}\label{ch32:conv:core-strengthening-notation}
For a bounded Borel function $\varphi$ on $\R^9$ with compact support we write $m(\varphi)=\int_{\R^9}\varphi(Y)e^{-Q(Y)}\,d^9Y$. For a bounded function $f$ on $(\R^9)^\ell$, $\ell\ge1$, we write
\[
 \norm f_{\mathrm{BL}}=\norm f_\infty+\Lip f,\qquad\norm{(Y^{(1)},\dots,Y^{(\ell)})}_{\max}=\max_{1\le j\le\ell}\abs{Y^{(j)}},
\]
where $\Lip f$ is the global Lipschitz constant with respect to the metric of $\norm\cdot_{\max}$; for $\ell=1$ this is the Euclidean metric on $\R^9$. We write $B_R$ for the closed Euclidean ball of radius $R$ about the origin in $\R^9$. The coupling-dependent scale is always written $r_\gamma$; the radius $r$ in the domains $B_r$ and $D_r$ of configurations keeps its fixed meaning from \cref{ch32:def:core-insertions}.
\end{definition}

The norm $\norm f_{\mathrm{BL}}$ is a sum. Its unit ball is contained in the set of functions with $\norm f_\infty\le1$ and $\Lip f\le1$ that defines the bounded-Lipschitz distance $d_{\mathrm{BL}}$ used in \cref{ch25:lem:probability-approximation}, and it contains that set scaled by $1/2$. The distance dual to $\norm f_{\mathrm{BL}}$ is therefore equivalent to $d_{\mathrm{BL}}$, within a factor two, but not identical to it.

\subsection{Rates for compactly supported Lipschitz tests}

The next lemma is the quantitative version of Step~1 of the proof of \cref{ch32:thm:core-ratios-and-ward}. It uses the comparison of holonomies conditional on the coarse configuration, \cref{ch30:thm:terminal-frozen-matrix-tail}. We work on the reconstruction probability space of \cref{ch12:lem:backward-law}; its gauge-orbit law is that of $\nu$, so expectations of invariant observables agree. For a coarse configuration $v$, represented in $B_r$ by the Borel selection of that lemma, let $\mathbb Q^K_v$ be the product of the conditional fluctuation kernels of all $K$ renormalization group steps. Both cycle triples are computed in the basepoint frame of this selected representative. Their zero-fluctuation values and the chart values used in \cref{ch32:thm:common-scalar-core} differ by simultaneous conjugation when the coarse representative changes. We identify their expectations across these frames only for invariant tests. On this reconstruction space the law is $\int\mathbb Q^K_v(d\,\cdot)\,\StoppedLaw(dv)$.

\begin{lemma}\label{ch32:lem:quantitative-rare-transfer}
For every $R<\infty$ there exist $C_R,\gamma_R>0$, independent of $K$ and of the test, such that every globally Lipschitz function $\varphi:\R^9\to\R$ supported in $B_R$ and invariant under simultaneous conjugation satisfies
\begin{equation}\label{ch32:eq:quantitative-rare-transfer}
 \Bigl\lvert\E_\nu\mathcal I_{\gamma,\varphi}(\mathcal H^K)-\E_{\StoppedLaw}\mathcal I_{\gamma,\varphi}(\mathcal H^K_0)\Bigr\rvert\le C_R\norm\varphi_{\mathrm{BL}}r_\gamma^2
\end{equation}
for all $K$ and $0<\gamma\le\gamma_R$.
\end{lemma}

The proof is the mechanism described in \cref{ch32:sec:setting}: an event determined by $V$ of probability $O(r_\gamma)$, a conditional matrix difference $O(r_\gamma^2)$, and a loss $r_\gamma^{-1}$ from the rescaling of the logarithm.

\begin{proof}
Let $d=\min(1,\max_i\norm{\mathcal H^K_i-\mathcal H^K_{0,i}(v)}_{\mathrm{op}})$. By \cref{ch30:thm:terminal-frozen-matrix-tail}, applied with $\tau=T=\theta L^2$ and $p=1,2$, we have, for every coarse configuration $v$ in the support of $\StoppedLaw$ and every $K$,
\[
 \E_{\mathbb Q^K_v}d\le Cr_\gamma^2,\qquad\E_{\mathbb Q^K_v}d^2\le Cr_\gamma^4,
\]
for $\gamma$ below the upper bound on the coupling in that theorem. On the event $\{d\le r_\gamma\}$, with $r_\gamma<1$, if either observable is nonzero, then both triples lie in a fixed compact subset of the logarithmic chart, and their rescaled logarithms differ by at most $Cd/r_\gamma$. In this case, the zero-fluctuation triple also lies in the event
\[
 E_{R'}=\bigl\{\mathcal H^K_0(v)\in\mathcal V,\ \abs{\Log\mathcal H^K_0(v)}\le R'r_\gamma\bigr\},
\]
where $R'$ and the upper bound on $\gamma$ depend only on $R$ and the chart. The event $E_{R'}$ is determined by $v$. \Cref{ch32:thm:common-scalar-core}, applied to the indicator function of $B_{R'}$, implies that $\StoppedLaw(E_{R'})\le C_Rr_\gamma$. By the disintegration of \cref{ch12:lem:backward-law},
\[
 \E_\nu[d\one_{E_{R'}}]=\int_{E_{R'}}\E_{\mathbb Q^K_v}d\,\StoppedLaw(dv)\le Cr_\gamma^2\StoppedLaw(E_{R'})\le C_Rr_\gamma^3.
\]
The contribution of $\{d\le r_\gamma\}$ to the left side of \eqref{ch32:eq:quantitative-rare-transfer} is therefore at most $C\Lip\varphi\,r_\gamma^{-1}\E_\nu[d\one_{E_{R'}}]\le C_R(\Lip\varphi)r_\gamma^2$. On $\{d>r_\gamma\}$ we use the bound $2\norm\varphi_\infty$ and
\[
 \nu(d>r_\gamma)\le r_\gamma^{-2}\E_\nu d^2=r_\gamma^{-2}\int\E_{\mathbb Q^K_v}d^2\,\StoppedLaw(dv)\le Cr_\gamma^2.
\]
This proves \eqref{ch32:eq:quantitative-rare-transfer}.
\end{proof}

\begin{theorem}\label{ch32:thm:core-ratio-rates}
Fix the data and the measures $\lambda_\gamma$ of \cref{ch32:thm:core-ratios-and-ward}, and a radial cutoff $\chi$, and set $b_\chi=\int\chi(\abs Y)\,d\CoreMeasure(Y)>0$. For every $R<\infty$ there exist $C_{R,\chi},\gamma_{R,\chi}>0$ such that every globally Lipschitz function $\varphi$ supported in $B_R$ and invariant under simultaneous conjugation satisfies
\[
 \Bigl\lvert\frac{\E_{\lambda_\gamma}\mathcal I_{\gamma,\varphi}}{\E_{\lambda_\gamma}\mathcal I_{\gamma,\chi(\abs\cdot)}}-\frac{\int\varphi\,d\CoreMeasure}{b_\chi}\Bigr\rvert\le C_{R,\chi}\bigl(\norm\varphi_\infty+\Lip\varphi\bigr)\gamma^{1/4}\qquad(0<\gamma\le\gamma_{R,\chi}),
\]
and the denominator is at least $c_\chi r_\gamma$. The same bounds hold for the expectations of $\mathcal I_{\gamma,\varphi}(\mathcal H^K)$ and $\mathcal I_{\gamma,\chi(\abs\cdot)}(\mathcal H^K)$ under the Wilson measures $\mu_{nB^K,\gamma}$, uniformly in $K$. In particular $\abs{\mathcal S_{\gamma,\lambda_\gamma}(\chi)}\le C_\chi\gamma^{1/4}$. For any two fixed smooth compactly supported functions $\chi_1,\chi_2$ on $[0,\infty)$ that are not identically zero, there exist $C_{\chi_1,\chi_2}<\infty$, $c_{\chi_2}>0$, and $\gamma_{\chi_1,\chi_2}\in(0,\gamma_0]$ such that, whenever $0<\gamma\le\gamma_{\chi_1,\chi_2}$, the ratio of variances in \cref{ch32:thm:core-ratios-and-ward} differs from $m(\chi_1(\abs\cdot)^2)/m(\chi_2(\abs\cdot)^2)$ by at most $C_{\chi_1,\chi_2}\gamma^{1/4}$, and $\Var A_2\ge c_{\chi_2}r_\gamma$. These assertions hold for $\lambda_\gamma$ and, uniformly in $K$, for $\mu_{nB^K,\gamma}$.
\end{theorem}

\begin{proof}
We write $m(\varphi)=\int\varphi\,d\CoreMeasure$ and, in this proof only,
\[
 A_K(\varphi)=\E_{\mu_{nB^K,\gamma}}\mathcal I_{\gamma,\varphi}(\mathcal H^K).
\]
We combine \cref{ch32:lem:quantitative-rare-transfer}, \cref{ch32:thm:common-scalar-core}, and the bound of \cref{ch20:cor:payment-all-powers} with the exponent $q=1$. Since $\gamma=r_\gamma^4$, the error from removing the conditioning is at most $2\norm\varphi_\infty C_{n,1}\gamma=2C_{n,1}\norm\varphi_\infty r_\gamma^4$, and we obtain
\begin{equation}\label{ch32:eq:finite-core-rate}
 A_K(\varphi)=r_\gamma\kappa_{K,\gamma}m(\varphi)+O_R\bigl(\norm\varphi_{\mathrm{BL}}r_\gamma^2\bigr).
\end{equation}
Applying \eqref{ch32:eq:finite-core-rate} to $\chi(\abs\cdot)$, which is globally Lipschitz, and using $\kappa_{K,\gamma}\ge c_n$, we find $A_K(\chi(\abs\cdot))\ge c_\chi r_\gamma$ for small $\gamma$. When we subtract $m(\varphi)A_K(\chi(\abs\cdot))/b_\chi$ from $A_K(\varphi)$, the leading terms cancel at finite $K$. Since $\abs{m(\varphi)}\le m(\one_{B_R})\norm\varphi_\infty$, the difference is $O_{R,\chi}(\norm\varphi_{\mathrm{BL}}r_\gamma^2)$. Dividing by $A_K(\chi(\abs\cdot))\ge c_\chi r_\gamma$ proves the assertion at finite cutoff, with one upper bound on $\gamma$ for the whole class of tests.

At fixed $\gamma$, these observables are continuous functions of the triple, supported strictly inside the logarithmic chart, and invariant under simultaneous conjugation. By \cref{ch02:lem:seven-traces}, they factor continuously through the seven traces, which are traces of holonomies of concatenations of the three based cycles. We apply \cref{ch26:thm:tier-one,ch26:cor:common-ladder-family} to the combination $A_K(\varphi)-m(\varphi)A_K(\chi(\abs\cdot))/b_\chi$ and to the denominator; the comparison side remains valid on the sequence $n_*B^K$, as in Step~4 of the proof of \cref{ch32:thm:core-ratios-and-ward}. Letting $K\to\infty$ at fixed $\gamma$ proves the assertion for $\lambda_\gamma$.

The function $W_\chi$ is globally Lipschitz with a fixed support, and $m(W_\chi)=0$ by \cref{ch32:lem:quartic-intensity}. The ratio bound then gives the bound on the dilation statistic. For the variances, the argument is the same before and after the limit $K\to\infty$. The two means are $O(r_\gamma)$, and their squares are $O(r_\gamma^2)$. Applying \eqref{ch32:eq:finite-core-rate} to the Lipschitz function $\chi_1(\abs\cdot)^2-b\chi_2(\abs\cdot)^2$, we obtain
\[
 \E A_1^2-b\E A_2^2=O(r_\gamma^2),\qquad b=\frac{m(\chi_1(\abs\cdot)^2)}{m(\chi_2(\abs\cdot)^2)}>0.
\]
By \eqref{ch32:eq:finite-core-rate} and the uniform bound $\kappa_{K,\gamma}\ge c_n$, the leading coefficient of $\E A_2^2$ is at least $c_nm(\chi_2(\abs\cdot)^2)>0$. Choose $\gamma_{\chi_1,\chi_2}$ so that the $O_{\chi_2}(r_\gamma^2)$ error in this second moment and the squared mean together are at most half this leading lower bound times $r_\gamma$, uniformly in $K$. This gives $\Var A_2\ge c_{\chi_2}r_\gamma$ throughout the stated range. Subtracting the squared means in the combination above and dividing by this lower bound proves the rate for the variances. The same bound passes to the continuum limit at each fixed coupling.
\end{proof}

\subsection{The eight central triples}

The next lemma is the center symmetry of the periodic lattice Wilson measure \cite{Hooft1979}, with a verification that it commutes with the Wilson flow. Here $\mu_{N,\gamma}$ is the Wilson measure of \cref{ch01:def:ensemble}, and the winding number $w_i(\ell)\in\Z$ of a closed lattice loop $\ell$ is the signed number of its crossings of the hyperplane $\{x_i=N-1/2\}$ in lattice units.

\begin{lemma}\label{ch32:lem:finite-center-invariance}
Let $z=(z_1,z_2,z_3)\in\{\Id,-\Id\}^3$. There exists a central link configuration $c^z$, with all plaquette products equal to $\Id$ and coordinate-cycle products equal to $z_i$, such that the map $\Gamma_zU=(c^z_eU_e)_e$ preserves $\mu_{N,\gamma}$ and commutes with the Wilson flow at every time. For every based closed lattice loop $\ell$,
\[
 \Hol_\ell\bigl(\Flowlat N_t(\Gamma_zU)\bigr)=\Bigl(\prod_{i=1}^3z_i^{w_i(\ell)}\Bigr)\Hol_\ell\bigl(\Flowlat N_tU\bigr).
\]
In particular, for any finite list of times, the vector of coordinate-cycle holonomies of the flowed configuration has the same law under $\mu_{N,\gamma}$ after the $i$-th holonomy is multiplied by $z_i$ at every listed time. These are exact identities for every $N\ge4$ and $\gamma>0$; they do not concern the small-field event.
\end{lemma}

\begin{proof}
We represent the vertices by $x\in\{0,\dots,N-1\}^3$ and define, on the positive link from $x$ in direction $i$,
\[
 c^z_{x,i}=
 \begin{cases}
 z_i,&x_i=N-1,\\
 \Id,&x_i\ne N-1,
 \end{cases}
 \qquad c^z_{\bar e}=(c^z_e)^{-1}.
\]
In an $(i,j)$ plaquette, the two links in direction $i$ carry the same factor, because a displacement in direction $j$ does not change $x_i$, and similarly for the two links in direction $j$. Since the factors are central, they cancel against the oppositely oriented factors. Hence every plaquette product of $c^z$ is $\Id$, including the plaquettes that cross a periodic seam. A positive coordinate cycle in direction $i$ crosses the seam in its direction once, and its product is $z_i$. For a general closed loop, the signed number of crossings of the $i$-th seam is $w_i(\ell)$. Since the factors are central, they can be moved past every link matrix, and the product of all factors is $\prod_iz_i^{w_i(\ell)}$.

The map $\Gamma_z$ is a smooth involution of the configuration space, and the product Haar measure is invariant under it, since Haar measure is invariant under multiplication by a fixed element (\cref{ch02:lem:haar-and-forests}). Every plaquette matrix is unchanged, and so are every $q(U_p)$, the Wilson action, and the normalization constant. This proves that $\mu_{N,\gamma}$ is invariant.

We use the product of the bi-invariant Riemannian metrics, as in the definition of the Wilson flow. Since multiplication by a fixed central element is an isometry, so is $\Gamma_z$. Let $S(U)=\sum_pq(U_p)$, so that $S\circ\Gamma_z=S$. For every tangent vector $v$ at $U$,
\[
 \ip{\nabla S(\Gamma_zU)}{D\Gamma_zv}_{\Gamma_zU}=dS_{\Gamma_zU}(D\Gamma_zv)=dS_U(v)=\ip{D\Gamma_z\nabla S(U)}{D\Gamma_zv}_{\Gamma_zU},
\]
which implies $\nabla S(\Gamma_zU)=D\Gamma_z\nabla S(U)$. The smooth vector field $-\nabla S$ on the compact configuration space has a unique global flow, and $\Gamma_z$ maps its trajectories to trajectories. This proves commutation at every lattice time $s$, and hence for $\Psi_t^{(N)}=\Phi^{\mathrm W}_{4t/a_N^2}$ at every physical time $t\ge0$. The identity for the holonomies follows from the identity for the products of the factors. Integrating any bounded Borel function of the finite vector of holonomies, we obtain the identity in law.
\end{proof}

\begin{theorem}\label{ch32:thm:all-central-triples}
Choose $\mathcal V$ in \cref{ch32:def:core-insertions} invariant under simultaneous conjugation. For $z\in\{\Id,-\Id\}^3$ let $\mathcal V_z=z\mathcal V$, and set
\[
 \mathcal I^z_{\gamma,\varphi}(H)=
 \begin{cases}
 \varphi\bigl((\Log(z_i^{-1}H_i))_{i=1}^3/r_\gamma\bigr),&H\in\mathcal V_z,\\
 0,&H\notin\mathcal V_z,
 \end{cases}
\]
so that $\mathcal I^{(\Id,\Id,\Id)}_{\gamma,\varphi}=\mathcal I_{\gamma,\varphi}$. For every $\gamma>0$, every positive observation time, and every bounded Borel compactly supported test $\varphi$ invariant under simultaneous conjugation,
\[
 \E_{\lambda_\gamma}\mathcal I^z_{\gamma,\varphi}=\E_{\lambda_\gamma}\mathcal I_{\gamma,\varphi}.
\]
The corresponding identity holds under $\mu_{nB^K,\gamma}$ for the flowed lattice holonomies at every finite $K$, for every bounded Borel compactly supported test. Consequently the ratio limits, the two-sided bounds, the limits of the ratios of variances, and the limit of the dilation statistic in \cref{ch32:thm:core-ratios-and-ward}, and the rates of \cref{ch32:thm:core-ratio-rates}, hold at each of the eight central triples, with expectations equal to those at $(\Id,\Id,\Id)$ and with constants and ceilings on $\gamma$ independent of $z$.
\end{theorem}

\begin{proof}
Let $H$ denote the triple of flowed coordinate-cycle holonomies. At finite cutoff, \cref{ch32:lem:finite-center-invariance} shows that $H$ and $z^{-1}H$ have the same law. By definition, $\mathcal I^z_{\gamma,\varphi}(H)=\mathcal I_{\gamma,\varphi}(z^{-1}H)$ pointwise, including on the complements of the charts, since $H\in z\mathcal V$ if and only if $z^{-1}H\in\mathcal V$. This proves the identity at finite cutoff, without any assumption of regularity or invariance on the test.

For the continuum measure, let $F$ be any continuous function on $\SU^3$ invariant under simultaneous conjugation. Since $z$ is central, $F(z^{-1}\cdot)$ is also continuous and invariant, and both factor continuously through the seven traces by \cref{ch02:lem:seven-traces}. Passing the identity $\E F(H)=\E F(z^{-1}H)$ at finite cutoff to the limit at every fixed $\gamma>0$ by \cref{ch26:thm:full-M-ladder,ch26:thm:spatial-center-symmetry}, we obtain $\E_{\lambda_\gamma}F(H)=\E_{\lambda_\gamma}F(z^{-1}H)$ for every such $F$. By the same lemma, the compact quotient of $\SU^3$ by simultaneous conjugation is homeomorphic to the image of the seven traces. The law of the conjugacy class of $H$ under $\lambda_\gamma$, a Borel probability on this compact metric space, is therefore invariant under the continuous map induced by multiplication by $z^{-1}$. Indeed, continuous functions determine Borel probabilities on a metric space. For a closed set $C$, the continuous functions $\max(0,1-j\dist(\cdot,C))$ decrease to $\one_C$, so the two probabilities agree on closed sets, and hence on all Borel sets by the monotone class theorem. The identity then extends to bounded Borel functions on the quotient. Since $\mathcal V$ is invariant, the logarithm is conjugation covariant on it, and $\varphi$ is invariant, the observable $\mathcal I^z_{\gamma,\varphi}$ is a bounded Borel function on the quotient. This proves the identity for the continuum measure, even if $\varphi$ is not continuous.

Applying the identity to each numerator and denominator in \cref{ch32:thm:core-ratios-and-ward,ch32:thm:core-ratio-rates}, and to the squares of the observables for the variances, we obtain the remaining assertions. Since all eight expectations are equal, so are the constants.
\end{proof}

\subsection{Joint asymptotics at finitely many times}

We now observe the holonomies at finitely many flow times. The observables are invariant under an independent conjugation at each time; no relation between the gauge frames at different times is used or asserted.

\begin{definition}\label{ch32:def:finite-time-core-insertion}
Fix $\ell\ge1$, positive times $t_j=\theta_jL^2$ for $1\le j\le\ell$, and the same three based coordinate cycles at each time, before varying $\gamma$. Choose the parameters, the side $n$, and the margins as in \cref{ch32:def:core-insertions}, so that the finitely many lower bounds required at each of the times $t_j$ hold. Write $H^{(j)}$ for the triple of cycle holonomies at time $t_j$. Let $\mathcal V$ be a neighborhood of $(\Id,\Id,\Id)$ as in \cref{ch32:def:core-insertions}, invariant under simultaneous conjugation and small enough for all listed times. For $\Phi\in C_c((\R^9)^\ell;\R)$ define
\[
 \mathcal J_{\gamma,\Phi}(H^{(1)},\dots,H^{(\ell)})=
 \begin{cases}
 \Phi\bigl(\Log H^{(1)}/r_\gamma,\dots,\Log H^{(\ell)}/r_\gamma\bigr),&H^{(j)}\in\mathcal V\text{ for every }j,\\
 0,&\text{otherwise}.
 \end{cases}
\]
The class of tests consists of the functions $\Phi$ that are invariant under independent conjugations at the different times:
\[
 \Phi\bigl(\Ad(k_1)Y^{(1)},\dots,\Ad(k_\ell)Y^{(\ell)}\bigr)=\Phi\bigl(Y^{(1)},\dots,Y^{(\ell)}\bigr)\qquad\text{for all }k_1,\dots,k_\ell\in\SU,
\]
where each $\Ad(k_j)$ acts simultaneously on the three components of $Y^{(j)}$. Put $\Phi_\Delta(Y)=\Phi(Y,\dots,Y)$ and $m_\Delta(\Phi)=\int\Phi_\Delta\,d\CoreMeasure$. We write $\mathcal H^K_{t}$ and $\mathcal H^K_{0,t}(V)$ for the triples of \cref{ch32:def:core-insertions} observed at time $t$.
\end{definition}

The following lemma localizes the transverse coordinates on the event that the flowed zero-fluctuation holonomies at the first time are in a window of size $r_\gamma$.

\begin{lemma}\label{ch32:lem:localized-stiff-core-moment}
Use the stopped measure $\StoppedLaw$, the coordinates $V(X,s)$, and the zero-fluctuation holonomies at the first time $t_1$ of \cref{ch32:def:finite-time-core-insertion}. Set
\[
 E_R=\bigl\{\mathcal H^K_{0,t_1}\in\mathcal V,\ \abs{\Log\mathcal H^K_{0,t_1}}\le Rr_\gamma\bigr\},\qquad D=d_{\mathrm{st}},\qquad g^2=\gamma/n.
\]
There is a fixed neighborhood $\mathcal U$ of the trivial based orbit, contained in the central coordinates, such that, for every fixed $R<\infty$, all sufficiently small $\gamma$, and every $K$,
\[
 \StoppedLaw(E_R\setminus\mathcal U)\le Cg^{-(D+4)}e^{-c/g^2},\qquad\E_{\StoppedLaw}\bigl[\one_{E_R\cap\mathcal U}\abs s^a\bigr]\le C_{R,a}r_\gamma g^a\quad(a=0,1,2).
\]
Further, $\StoppedLaw(\mathcal U\cap\{\abs s>r_\gamma\})\le Cg^{-4}e^{-cr_\gamma^2/g^2}$.
\end{lemma}

\begin{proof}
We choose $\mathcal U$ with closure strictly inside the chart of \cref{ch27:thm:central-stiff-chart} and inside the domains of the deterministic results at all listed times. By the localization statement of \cref{ch32:thm:central-matrix-transfer}, applied with $\theta_1$ in place of $\theta$, there exists a fixed $\delta>0$ such that a coarse configuration within distance $\delta$ of $\mathcal F_n$ whose holonomies at time $t_1$ have cycle radius at most $\delta$ lies in $\mathcal U$. For $Rr_\gamma<\delta$, every point of $E_R\setminus\mathcal U$ therefore lies outside the fixed neighborhood $\{d(V,\mathcal F_n)\le\delta\}$. There $E_0\ge c_{n,\delta}>0$, by compactness of the configuration space at side $n$ and $E_0^{-1}(0)=\mathcal F_n$, which follows from the classification of flat configurations in \cref{ch11:lem:flat-lifts}. The first estimate follows as in \eqref{ch32:eq:off-flat}. We use properties (P1) and (P3) in \cref{ch27:sec:stopped}, namely the lower bound $E_{JK,\mathrm{sat}}\ge\kappa E_0$ on $D_r$ and the bound on the centered effective interaction, together with the normalization of $H_n$ and the lower bound on the normalization constant in \cref{ch27:thm:sharp-normalizer}.

On $\mathcal U$, \cref{ch32:thm:central-matrix-transfer} at time $t_1$ gives $\abs{\Log\mathcal H^K_{0,t_1}}\ge(3/4)\abs X-C\abs s$, which implies
\[
 \abs X\le C(Rr_\gamma+\abs s)\qquad\text{on }E_R\cap\mathcal U.
\]
The density factor $e^{-\overline R_{K,\gamma}}J_n$ is bounded above, and $F_K(X,s)\ge f_K(X)+c\abs s^2\ge c\abs s^2$ by \cref{ch27:thm:central-stiff-chart}. For fixed $s$, the possible values of $X$ form a set of volume at most $C_R(r_\gamma+\abs s)^9$. Substituting $s=gz$, we find
\[
 \begin{split}
 \E_{\StoppedLaw}\bigl[\one_{E_R\cap\mathcal U}\abs s^a\bigr]
 &\le\frac{C_R}{\widehat Z}\int_{\R^D}\abs s^a(r_\gamma+\abs s)^9e^{-c\abs s^2/g^2}\,ds\\
 &=\frac{C_Rg^{D+a}r_\gamma^9}{\widehat Z}\int_{\R^D}\abs z^a\Bigl(1+\frac g{r_\gamma}\abs z\Bigr)^9e^{-c\abs z^2}\,dz.
 \end{split}
\]
Since $g/r_\gamma=r_\gamma/\sqrt n\le1$, the Gaussian integral is bounded in the fixed dimension $D$. Since $\widehat Z\ge cg^{D+4}$ and $r_\gamma^9g^{-4}=n^2r_\gamma$, the right side is at most $C_{R,a}r_\gamma g^a$. The conjugation at the basepoint has not been divided out: the nine-dimensional volume in $X$ and the Haar density are kept.

For the last estimate there is no restriction on the output, and the volume in $X$ is bounded by a fixed constant. We split the Gaussian factor into two factors, bound one of them on $\{\abs s>r_\gamma\}$ by $e^{-cr_\gamma^2/(2g^2)}$, and integrate the other over $\R^D$. After division by $\widehat Z\ge cg^{D+4}$, we obtain the bound $Cg^{-4}e^{-c'r_\gamma^2/g^2}$, and renaming $c'$ proves the claim. Since $g=r_\gamma^2/\sqrt n$, the first and last bounds are smaller than every fixed power of $r_\gamma$.
\end{proof}

\begin{theorem}\label{ch32:thm:finite-time-core}\label{ch32:cor:endpoint-joint-core}
Use \cref{ch32:def:finite-time-core-insertion}, and fix a radial cutoff $\chi$. For every continuous compactly supported test $\Phi$ in the class of \cref{ch32:def:finite-time-core-insertion},
\[
 \lim_{\gamma\downarrow0}\frac{\E_{\lambda_\gamma}\mathcal J_{\gamma,\Phi}}{\E_{\lambda_\gamma}\mathcal I_{\gamma,\chi(\abs\cdot)}(H^{(1)})}=\frac{\int_{\R^9}\Phi(Y,\dots,Y)e^{-Q(Y)}\,dY}{\int_{\R^9}\chi(\abs Y)e^{-Q(Y)}\,dY},
\]
and the denominator is at least $c_\chi r_\gamma$ for small $\gamma$. If $\Phi\ge0$ and $m_\Delta(\Phi)>0$, the numerator is bounded above and below by positive multiples of $r_\gamma$; if $m_\Delta(\Phi)=0$, the numerator is $o(r_\gamma)$.

More precisely, with the factor $\kappa_{K,\gamma}$ of \cref{ch32:thm:common-scalar-core},
\[
 \E_{\mu_{nB^K,\gamma}}\mathcal J_{\gamma,\Phi}(\mathcal H^K_{t_1},\dots,\mathcal H^K_{t_\ell})=r_\gamma\kappa_{K,\gamma}\bigl\{m_\Delta(\Phi)+\delta^\Phi_{K,\gamma}\bigr\},\qquad\sup_K\abs{\delta^\Phi_{K,\gamma}}\longrightarrow0\quad(\gamma\downarrow0),
\]
and the expectation of $\mathcal J_{\gamma,\Phi}(\mathcal H^K_{0,t_1},\dots,\mathcal H^K_{0,t_\ell})$ under $\StoppedLaw$ has the same expansion with the same factor. For every $R<\infty$ there exist $C_{R,\chi,\boldsymbol t}$ and $\gamma_{R,\chi,\boldsymbol t}>0$ such that, for every globally Lipschitz test $\Phi$ in the class with $\supp\Phi\subset(B_R)^\ell$ and $0<\gamma\le\gamma_{R,\chi,\boldsymbol t}$, the difference between the ratio above (for $\lambda_\gamma$, or for $\mu_{nB^K,\gamma}$ at any finite $K$) and $m_\Delta(\Phi)/m(\chi(\abs\cdot))$ is at most $C_{R,\chi,\boldsymbol t}(\norm\Phi_\infty+\Lip\Phi)\gamma^{1/4}$. Here $\Lip$ refers to the metric of $\norm\cdot_{\max}$, and $\boldsymbol t=(t_1,\dots,t_\ell)$.
\end{theorem}

A nonnegative test that is not identically zero but vanishes near the diagonal has $m_\Delta(\Phi)=0$, and its numerator is $o(r_\gamma)$: to leading order, the rescaled logarithms at the different times coincide. The diagonal is described through tests that are invariant under independent conjugations at the different times. Uniform statements on a time interval are proved in \cref{ch32:thm:central-quotient-path}. The constants depend additionally on the list of times, on $\ell$, $R$, and $\chi$.

\begin{proof}
Step~1 reduces the joint observable of the zero-fluctuation holonomies to the single-time observable of $\Phi_\Delta$, Step~2 compares with the holonomies of the configuration, and Steps~3--5 treat Lipschitz tests, continuous tests, and the continuum measure. All estimates use the same coarse configuration $V$ and the same reconstruction.

\paragraph{Step 1: the zero-fluctuation holonomies near the diagonal.}
For each listed time we apply \cref{ch31:thm:prefix-regularity} with $m=0$. By its bound in $C^{1,1}$ at fixed time and its identity on flat configurations, we have, on a common smaller central neighborhood,
\begin{equation}\label{ch32:eq:joint-central-flat-jet}
 Z_j(X,s)=\Log\mathcal H^K_{0,t_j}(V(X,s))=X+O_{\boldsymbol t}(\abs X^2+\abs s),\qquad\norm{D_XZ_j-\Id}\le C_{\boldsymbol t}(\abs X+\abs s).
\end{equation}
Indeed, each of the nine coordinate directions in $X$ consists of commuting triples. The identity on flat configurations therefore gives $Z_j(ue_a,0)=ue_a$, and hence $D_XZ_j(0,0)=\Id$. Integrating the Lipschitz bound on the derivative along $v\mapsto(vX,0)$, and then using the bounded derivative in $s$, we obtain \eqref{ch32:eq:joint-central-flat-jet}. This is the statement of \cref{ch32:thm:central-matrix-transfer} at each listed time. We intersect finitely many domains and take the maximum of finitely many constants.

Let $\Phi$ be globally Lipschitz with support in $(B_R)^\ell$. We compare $\mathcal J_{\gamma,\Phi}(\mathcal H^K_{0,t_1},\dots,\mathcal H^K_{0,t_\ell})$ with $\mathcal I_{\gamma,\Phi_\Delta}(\mathcal H^K_{0,t_1})$. If either is nonzero, then the event $E_R$ of \cref{ch32:lem:localized-stiff-core-moment} holds. Outside the fixed neighborhood $\mathcal U$ of that lemma its probability is smaller than every power of $r_\gamma$, and inside $\mathcal U$ we discard $\{\abs s>r_\gamma\}$, again at a cost smaller than every power of $r_\gamma$. On the remaining set, the lower bound for $Z_1$ implies $\abs X\le C_Rr_\gamma$. By \eqref{ch32:eq:joint-central-flat-jet}, all outputs lie in $\mathcal V$ for small $\gamma$, and
\[
 \max_j\frac{\abs{Z_j-Z_1}}{r_\gamma}\le C_R\Bigl(r_\gamma+\frac{\abs s}{r_\gamma}\Bigr).
\]
On this set, both observables are given by their formulas in coordinates, $\Phi(Z_1/r_\gamma,\dots,Z_\ell/r_\gamma)$ and $\Phi(Z_1/r_\gamma,\dots,Z_1/r_\gamma)$, including when one of them vanishes. \Cref{ch32:lem:localized-stiff-core-moment} gives, for any fixed $A\ge2$,
\begin{equation}\label{ch32:eq:zero-white-diagonal-error}
 \begin{split}
 &\Bigl\lvert\E_{\StoppedLaw}\mathcal J_{\gamma,\Phi}(\mathcal H^K_{0,t_1},\dots,\mathcal H^K_{0,t_\ell})-\E_{\StoppedLaw}\mathcal I_{\gamma,\Phi_\Delta}(\mathcal H^K_{0,t_1})\Bigr\rvert\\
 &\qquad\le C_R(\Lip\Phi)\Bigl\{r_\gamma\StoppedLaw(E_R\cap\mathcal U)+r_\gamma^{-1}\E_{\StoppedLaw}\bigl[\abs s\one_{E_R\cap\mathcal U}\bigr]\Bigr\}+O_A\bigl(\norm\Phi_\infty r_\gamma^A\bigr)\\
 &\qquad\le C_R\norm\Phi_{\mathrm{BL}}r_\gamma^2,
 \end{split}
\end{equation}
where in the last step we used $g=r_\gamma^2/\sqrt n$. The diagonal test $\Phi_\Delta$ is globally Lipschitz, supported in $B_R$, and invariant under simultaneous conjugation. \Cref{ch32:thm:common-scalar-core} at time $t_1$ therefore implies that
\begin{equation}\label{ch32:eq:zero-white-joint-scalar}
 \E_{\StoppedLaw}\mathcal J_{\gamma,\Phi}(\mathcal H^K_{0,t_1},\dots,\mathcal H^K_{0,t_\ell})=r_\gamma\kappa_{K,\gamma}m_\Delta(\Phi)+O_R\bigl(\norm\Phi_{\mathrm{BL}}r_\gamma^2\bigr).
\end{equation}
The factor is the same $\kappa_{K,\gamma}$ as at a single time, and no factor depending on the times appears.

\paragraph{Step 2: comparison at all listed times.}
Let $[\tau,T]$ be an interval containing all listed times, and let
\[
 d=\min\Bigl(1,\sup_{\tau\le t\le T}\max_i\norm{\mathcal H^K_{t,i}-\mathcal H^K_{0,t,i}(v)}_{\mathrm{op}}\Bigr).
\]
By \cref{ch30:thm:terminal-frozen-matrix-tail} with $p=1,2$, we have $\E_{\mathbb Q^K_v}d\le Cr_\gamma^2$ and $\E_{\mathbb Q^K_v}d^2\le Cr_\gamma^4$ for every coarse configuration $v$ and every $K$, where $\mathbb Q^K_v$ is the conditional law of \cref{ch32:lem:quantitative-rare-transfer}. On $\{d\le r_\gamma\}$, if either joint observable is nonzero, then all flowed holonomies of the configuration and of the zero-fluctuation reconstruction at the listed times lie in a fixed compact subset of the logarithmic chart, and their rescaled logarithms differ by at most $Cd/r_\gamma$ in the metric of $\norm\cdot_{\max}$. In this case, the zero-fluctuation holonomies at time $t_1$ also lie in the enlarged window $E_{R'}$ of \cref{ch32:lem:localized-stiff-core-moment}, which is determined by $v$ and has probability $O_R(r_\gamma)$ by \cref{ch32:thm:common-scalar-core}. The argument of \cref{ch32:lem:quantitative-rare-transfer}, with the metric of $\norm\cdot_{\max}$, gives
\begin{equation}\label{ch32:eq:finite-joint-transfer}
 \Bigl\lvert\E_\nu\mathcal J_{\gamma,\Phi}(\mathcal H^K_{t_1},\dots,\mathcal H^K_{t_\ell})-\E_{\StoppedLaw}\mathcal J_{\gamma,\Phi}(\mathcal H^K_{0,t_1},\dots,\mathcal H^K_{0,t_\ell})\Bigr\rvert\le C_{R,\boldsymbol t}\norm\Phi_{\mathrm{BL}}r_\gamma^2.
\end{equation}
The same argument at the time $t_1$ alone, applied to a Lipschitz function equal to one on $B_{R+1}$, shows that the event that $\mathcal H^K_{t_1}$ lies in $\mathcal V$ and its rescaled logarithm lies in $B_{R+1}$ has $\nu$-probability $O_R(r_\gamma)$.

\paragraph{Step 3: Lipschitz tests at finite cutoff.}
We remove the conditioning with \cref{ch20:cor:payment-all-powers} at $q=1$, which costs at most $2\norm\Phi_\infty C_{n,1}\gamma=2C_{n,1}\norm\Phi_\infty r_\gamma^4$. Combining this with \eqref{ch32:eq:zero-white-joint-scalar} and \eqref{ch32:eq:finite-joint-transfer}, we obtain
\begin{equation}\label{ch32:eq:original-joint-core-rate}
 \Bigl\lvert\E_{\mu_{nB^K,\gamma}}\mathcal J_{\gamma,\Phi}(\mathcal H^K_{t_1},\dots,\mathcal H^K_{t_\ell})-r_\gamma\kappa_{K,\gamma}m_\Delta(\Phi)\Bigr\rvert\le C_{R,\boldsymbol t}\norm\Phi_{\mathrm{BL}}r_\gamma^2.
\end{equation}
For the denominator, \eqref{ch32:eq:finite-core-rate} at time $t_1$ holds with the same factor $\kappa_{K,\gamma}$, and the denominator is at least $c_\chi r_\gamma$. When we subtract $m_\Delta(\Phi)/m(\chi(\abs\cdot))$ times the denominator, the factor $\kappa_{K,\gamma}$ cancels at finite $K$. Dividing by $c_\chi r_\gamma$, we obtain the rate $\gamma^{1/4}=r_\gamma$ for the ratio at finite cutoff, with one upper bound on $\gamma$ for the whole class of tests supported in $(B_R)^\ell$.

\paragraph{Step 4: continuous tests.}
Let $\Phi$ be continuous, compactly supported, and in the class, with support in $(B_R)^\ell$. There exist smooth compactly supported functions $\Phi_\eta$, $\eta>0$, with support in $(B_{R+1})^\ell$ and $\norm{\Phi_\eta-\Phi}_\infty\to0$. For example, we may convolve $\Phi$ with the product of $\ell$ copies of a nonnegative radial smooth approximate identity on $\R^9$ of total mass one, and use the uniform continuity of $\Phi$. Radial convolution preserves the invariance under independent conjugations, as we see by changing each integration variable by the orthogonal map $\Ad(k_j)$. Each $\Phi_\eta$ is globally Lipschitz. The difference of the joint observables of $\Phi_\eta$ and $\Phi$ is nonzero only if the first output lies in a fixed enlarged compact window, which has probability $O_R(r_\gamma)$, both for the holonomies of the configuration under $\nu$ (by Step~2) and for the zero-fluctuation holonomies under $\StoppedLaw$ (by \cref{ch32:thm:common-scalar-core}). The corresponding expectations therefore differ by at most $C_Rr_\gamma\norm{\Phi_\eta-\Phi}_\infty$. For the Wilson measure, we add at most $2C_{n,a}\gamma^a\norm{\Phi_\eta-\Phi}_\infty$, with any fixed $a>1/4$, from \cref{ch20:cor:payment-all-powers}. Further,
\[
 \abs{m_\Delta(\Phi_\eta)-m_\Delta(\Phi)}\le m(\one_{B_{R+1}})\norm{\Phi_\eta-\Phi}_\infty.
\]
At fixed $\eta$ we apply \eqref{ch32:eq:original-joint-core-rate} and \eqref{ch32:eq:zero-white-joint-scalar} to $\Phi_\eta$ and let $\gamma\downarrow0$ uniformly in $K$; then we let $\eta\downarrow0$. Since $c\le\kappa_{K,\gamma}\le C$, this proves $\sup_K\abs{\delta^\Phi_{K,\gamma}}\to0$, both for the Wilson measure and for the zero-fluctuation expectation. For continuous tests we do not obtain a rate.

\paragraph{Step 5: the continuum measure.}
At fixed small $\gamma$, the joint observable is a bounded continuous function on $(\SU^3)^\ell$, since its support lies strictly inside the logarithmic charts. By the invariance under independent conjugations, it factors through the product of the $\ell$ maps $\mathfrak p$ of seven traces of \cref{ch02:lem:seven-traces}: two points with the same vector of traces at every time differ by one conjugation at each time. The factored function $f$ is continuous on the compact image $C$ of this product map, since every convergent sequence of trace vectors has convergent subsequences of representatives, and all possible limits give the same value. On $C$, the functions $\inf_{u\in C}\{f(u)+k\abs{v-u}\}$, truncated to the range of $f$, are bounded Lipschitz functions on the ambient Euclidean space that converge uniformly to $f$ on $C$ as $k\to\infty$. This follows from the uniform continuity of $f$, by considering separately the points $u$ with $\abs{v-u}$ small and large. Joint convergence in law of the traces therefore suffices for these observables. The seven words at each time are concatenations of the three based cycles at that time, and the whole finite vector of their traces is covered by \cref{ch26:thm:tier-one}, with the comparison side justified by \cref{ch26:cor:common-ladder-family}. Letting $K\to\infty$ at fixed $\gamma$ in the lower bound on the denominator and in the combination in which $\kappa_{K,\gamma}$ cancels proves the ratio limit for continuous tests and the rate for Lipschitz tests under $\lambda_\gamma$. The expansions and $c\le\kappa_{K,\gamma}\le C$ imply that the numerator is comparable with $r_\gamma$ when $m_\Delta(\Phi)>0$ and $\Phi\ge0$, and that it is $o(r_\gamma)$ when $m_\Delta(\Phi)=0$. These bounds are uniform in $K$ and pass to the limit.
\end{proof}

\section{Holonomy paths on a time interval}\label{ch32:sec:paths}

We now observe the holonomies on a whole compact time interval $[\tau,T]\subset(0,\infty)$. The observable is the path of rescaled holonomy triples modulo simultaneous conjugation. After weighting with a compactly supported cutoff at the initial time, we show that this path converges to a constant path whose value has density proportional to the cutoff times $e^{-Q}$. The first ingredient is a version of \cref{ch32:thm:central-matrix-transfer} that is uniform in time.

\begin{lemma}\label{ch32:lem:uniform-time-central-jet}
Fix the data of \cref{ch32:def:core-insertions} and an interval $0<\tau<T<\infty$ before varying $\gamma$, choosing the side $n$ and the margins for the whole interval. There exist a central coordinate neighborhood $\mathcal U$ and a neighborhood of the identity in $\mathcal V$ such that
\[
 Z_{K,t}(X,s)=\Log\mathcal H^K_{0,t}(V(X,s))
\]
is defined on $\mathcal U$ for every $K$ and $t\in[\tau,T]$, is continuous in $t$, and satisfies
\[
 \sup_{K,t}\norm{Z_{K,t}}_{C^{1,1}(\mathcal U)}\le C_{\tau,T},\qquad
 \sup_t\abs{Z_{K,t}(X,s)-X}\le C_{\tau,T}(\abs X^2+\abs s),
\]
\[
 \sup_t\norm{D_XZ_{K,t}(X,s)-\Id}\le C_{\tau,T}(\abs X+\abs s).
\]
For every flat coarse configuration, the flowed zero-fluctuation holonomy triple equals the holonomy triple of the coarse configuration, for every $K$ and $t$. The neighborhoods and constants do not depend on $K$, $\gamma$, or the number of preceding averaging steps.
\end{lemma}

\begin{proof}
We work in the smooth chart $V(X,s)$ of the based quotient, not with a Borel selection of representatives; the parameters $(X,s)$ have a fixed dimension at the side $n$. On a neighborhood of the trivial flat configuration, the zero-fluctuation reconstructions stay within the input and image bounds of the reconstruction maps of \cref{ch12:thm:replacement-family}. Indeed, they vanish at zero input, and the uniform bounds on the coefficients together with the contraction condition $a_{\mathrm{map}}\sqrt B\le32/49<1$ of \cref{ch32:def:core-insertions} give one smaller neighborhood, independent of the number of steps. More precisely, items (1) and (3) of \cref{ch30:lem:zero-white-and-chaining} bound the linear and quadratic flow data $\mathcal E_K(u)$ of the zero-fluctuation reconstruction, in the weighted norms $\Xnorm\alpha a$ and $\Ynorm\alpha a$ of \cref{ch01:def:enhancement}, by a constant $R$ on a fixed complex domain of inputs. Here $a=L/(nB^K)$ is the finest mesh, and $\alpha$ is the fixed regularity exponent of \cref{ch30:def:paired-history}; the bound is uniform in $K$ with this mesh. We compose with the analytic map $u=(X,s)\mapsto V(X,s)$ of finitely many variables and shrink the domain once. Let $U_0\Subset U_1$ be real domains whose complex neighborhoods of radius $\delta>0$ lie in this domain. The Cauchy integral formula on one coordinate circle, or on two circles for mixed derivatives, gives
\[
 \sup_{K,\,u\in U_1}\sum_{j=0}^2\norm{D_u^j\mathcal E_K(u)}_{\mathrm{fl}}\le C_{n,\delta}R\bigl(1+\delta^{-1}+\delta^{-2}\bigr),
\]
where $\norm\cdot_{\mathrm{fl}}$ is the flow-data norm at the finest mesh $a$, which we suppress from the notation. It is the sum of the two weighted norms, which include the first differences of both components. This bound is deterministic and does not depend on the coupling.

We apply \cref{ch22:thm:real-flow-variations} on $U_0\subset U_1$, with waiting time $t_*=\tau$, horizon $T$, and damping gauge transformations started at the identity in the common gauge frame at the basepoint. Its hypotheses are the displayed bound on derivatives and the margins of the based charts. It yields bounds, uniform in $K$, on the first and second derivatives in the parameters of the flowed cycle holonomies, simultaneously for all $t\in[\tau,T]$, including the finitely many remaining meshes. Continuity in $t$ follows from the smoothness of the flow on a finite lattice. At $u=0$ every output is the identity. By the uniform bound on the first derivatives, the outputs on a smaller central neighborhood lie in one compact subset of the logarithmic chart, simultaneously for all $K$ and $t$. Since $\Log$ has bounded first and second derivatives there, we obtain the bound in $C^{1,1}$.

By \cref{ch11:lem:flat-lifts}, the zero-fluctuation refinements of a flat configuration are flat and have the same based cycle holonomies, and the Wilson flow is stationary on flat configurations. The flowed holonomies therefore equal the coarse holonomies at every time, in the given gauge frame. For $s=0$ and $X$ in one of the nine coordinate directions, the configuration consists of commuting links, and the identity on flat configurations gives $Z_{K,t}(ue_a,0)=ue_a$. Since these directions span $\R^9$, we have $Z_{K,t}(0,0)=0$ and $D_XZ_{K,t}(0,0)=\Id$ for all $K$ and $t$. Integrating the uniform Lipschitz bound on the derivative along $v\mapsto(vX,0)$ gives the remainder $C\abs X^2$ and the error $C\abs X$ for the derivative. The bounded derivative in $s$ and the Lipschitz bound on the first derivative add $C\abs s$ to these two errors. All choices were made before the coupling and are uniform on the interval.
\end{proof}

\begin{definition}\label{ch32:def:central-quotient-path}
Let
\[
 \begin{gathered}
 \mathfrak C=\su^3/\Ad\SU,\qquad\rho([Y],[Y'])=\min_{k\in\SU}\abs{Y-\Ad(k)Y'},\\
 \mathscr P=C([\tau,T];\mathfrak C),\qquad\rho_\infty(z,z')=\sup_{\tau\le t\le T}\rho(z(t),z'(t)).
 \end{gathered}
\]
Fix a smooth map $\eta:\SU^3\to\su^3$, equivariant under simultaneous conjugation, that agrees with the componentwise logarithm on a fixed smaller neighborhood of the identity. For the triple $H(t)$ of cycle holonomies of a trajectory, defined up to simultaneous conjugation, set $Z_\gamma(t)=[\eta(H(t))/r_\gamma]$. For a radial cutoff $\chi$ let
\[
 D_\gamma=\E_{\lambda_\gamma}\mathcal I_{\gamma,\chi(\abs\cdot)}(H(\tau)),\qquad
 \Pi_\gamma(F)=\frac{\E_{\lambda_\gamma}\bigl[\mathcal I_{\gamma,\chi(\abs\cdot)}(H(\tau))F(Z_\gamma)\bigr]}{D_\gamma}.
\]
For small $\gamma$, $D_\gamma>0$ by \cref{ch32:thm:core-ratio-rates}, and $\Pi_\gamma$ is a probability on $\mathscr P$. Define $\Pi_{K,\gamma}$ by the same formula under the Wilson measure $\mu_{nB^K,\gamma}$, with the flowed lattice holonomies and with its own denominator.
\end{definition}

Only the conjugacy class of $H(t)$ is needed to define $Z_\gamma$; we never choose representatives depending on $t$.

\begin{theorem}\label{ch32:thm:central-quotient-path}
Fix $L$, an interval $0<\tau<T<\infty$, the parameters, a sufficiently large side $n$ on the sequence, and the central margins for that interval, all before varying $\gamma$, and use \cref{ch32:def:central-quotient-path}. Let $b_\chi=m(\chi(\abs\cdot))$, and define the probability
\[
 \Pi_0=\bigl(Y\mapsto(t\mapsto[Y])\bigr)_\#\Bigl(\frac{\chi(\abs Y)e^{-Q(Y)}\,d^9Y}{b_\chi}\Bigr)
\]
on $\mathscr P$. There exist $C_{\tau,T,\chi,\eta}$ and $\gamma_{\tau,T,\chi,\eta}>0$ such that, for every bounded function $F:\mathscr P\to\R$ that is globally Lipschitz for $\rho_\infty$, and every $0<\gamma\le\gamma_{\tau,T,\chi,\eta}$,
\[
 \abs{\Pi_\gamma(F)-\Pi_0(F)}\le C_{\tau,T,\chi,\eta}\bigl(\norm F_\infty+\Lip F\bigr)\gamma^{1/4}.
\]
The same bound holds for $\Pi_{K,\gamma}$, uniformly in $K$, and every denominator is at least $c_\chi r_\gamma$. At each fixed small $\gamma$, $\Pi_{K,\gamma}\to\Pi_\gamma$ weakly as $K\to\infty$. In particular $\Pi_\gamma\to\Pi_0$ weakly on $(\mathscr P,\rho_\infty)$ as $\gamma\downarrow0$, after the continuum limit, and the limit does not depend on the choice of $\eta$.
\end{theorem}

\begin{proof}
The core of the proof is Steps~2--3, which reduce the weighted path to the single-time test $\varphi_F(Y)=\chi(\abs Y)F(c_{[Y]})$ defined below.

\paragraph{Step 1: quotients and paths.}
The minimum defining $\rho$ is attained because $\SU$ is compact, and it vanishes exactly when the two orbits coincide. The symmetry of $\rho$ follows from the invariance of the Euclidean norm under the orthogonal maps $\Ad(k)$, and composing minimizers gives the triangle inequality. The quotient map is $1$-Lipschitz. Since $\rho([Y],[0])=\abs Y$, closed bounded balls of $\mathfrak C$ are continuous images of compact Euclidean balls. They are therefore compact, and $\mathfrak C$ is complete. The classes of vectors with rational coordinates are dense, and $\mathfrak C$ is separable. Since uniform limits of continuous paths are continuous, $\mathscr P$ is complete. For separability, let $\varepsilon>0$. Given a path, by uniform continuity there exist a rational subdivision of $[\tau,T]$ on whose intervals the path oscillates by at most $\varepsilon$, and balls of radius $\varepsilon$, centered in a fixed countable dense set, containing its values at the subdivision points. We consider the classes of paths determined by a rational subdivision and a finite list of such balls, with oscillation at most $\varepsilon$ on each interval. There are countably many classes, each of diameter at most $4\varepsilon$, and we choose one path in each nonempty class. For $\varepsilon=1/j$, $j\ge1$, the chosen paths form a countable dense set, and $\mathscr P$ is Polish.

To see that a map $\eta$ exists, we multiply the componentwise logarithm by a smooth cutoff, invariant under conjugation, supported strictly inside the logarithmic chart, and equal to one on a smaller neighborhood, and we extend the product by zero. The result is smooth and equivariant, and its global Lipschitz constant is finite by compactness of $\SU^3$, for the maximum of the operator norms of the three components. By \cref{ch02:lem:seven-traces}, the map $\mathfrak p$ of seven traces identifies the quotient of $\SU^3$ by simultaneous conjugation homeomorphically with $C=\mathfrak p(\SU^3)$. The map
\[
 f_\eta:C\to\mathfrak C,\qquad f_\eta(\mathfrak p(H))=[\eta(H)],
\]
is therefore well defined, by the equivariance of $\eta$, and continuous. Composing with this uniformly continuous map at each time carries a continuous path of traces to a continuous path in $\mathfrak C$, continuously for the uniform metrics, and scaling by $1/r_\gamma$ is continuous at fixed $\gamma$. This defines $Z_\gamma$ under $\lambda_\gamma$.

\paragraph{Step 2: comparison with the zero-fluctuation path.}
We abbreviate $I(H)=\mathcal I_{\gamma,\chi(\abs\cdot)}(H(\tau))$, and we write $Z$ and $Z^0$ for the paths of the flowed holonomies of the configuration and of the zero-fluctuation reconstruction. Let $d=d_{K,[\tau,T]}$ be the quantity of \cref{ch30:thm:terminal-frozen-matrix-tail}, that is, the minimum of $1$ and the supremum over $t\in[\tau,T]$ of $\max_i\norm{\mathcal H^K_{t,i}-\mathcal H^K_{0,t,i}(v)}_{\mathrm{op}}$. Since $\eta$ is globally Lipschitz and the quotient map is $1$-Lipschitz,
\[
 \rho_\infty(Z,Z^0)\le C_\eta\frac d{r_\gamma}\qquad\text{on }\{d\le r_\gamma\},\ r_\gamma<1.
\]
On this event, if either $I(\mathcal H^K)$ or $I(\mathcal H^K_0)$ is nonzero, the zero-fluctuation holonomies at time $\tau$ lie in an enlarged window $E_R$ as in \cref{ch32:lem:localized-stiff-core-moment}, and
\[
 \abs{I(\mathcal H^K)-I(\mathcal H^K_0)}\le C_\chi\frac d{r_\gamma}.
\]
These two assertions use the logarithm only at time $\tau$, in its fixed compact subchart; at the other times we use $\eta$. Writing the difference of products as $(I(\mathcal H^K)-I(\mathcal H^K_0))F(Z)+I(\mathcal H^K_0)(F(Z)-F(Z^0))$, we find, on the same event,
\[
 \abs{I(\mathcal H^K)F(Z)-I(\mathcal H^K_0)F(Z^0)}\le C_{\chi,\eta}\bigl(\norm F_\infty+\Lip F\bigr)\frac d{r_\gamma}\one_{E_R}.
\]
Integrating with the disintegration of \cref{ch12:lem:backward-law}, we have $\E_\nu[d\one_{E_R}]\le Cr_\gamma^2\StoppedLaw(E_R)\le C_Rr_\gamma^3$, exactly as in the proof of \cref{ch32:lem:quantitative-rare-transfer}. On $\{d>r_\gamma\}$ we use the bound $2\norm\chi_\infty\norm F_\infty$ and $\nu(d>r_\gamma)\le Cr_\gamma^2$. We conclude that
\begin{equation}\label{ch32:eq:path-transfer}
 \Bigl\lvert\E_\nu I(\mathcal H^K)F(Z)-\E_{\StoppedLaw}I(\mathcal H^K_0)F(Z^0)\Bigr\rvert\le C_{\chi,\eta}\norm F_{\mathrm{BL}}r_\gamma^2.
\end{equation}

\paragraph{Step 3: the weighted zero-fluctuation path is nearly constant.}
We use \cref{ch32:lem:localized-stiff-core-moment} with $t_1=\tau$, choosing its neighborhood $\mathcal U$ with closure in the domain of \cref{ch32:lem:uniform-time-central-jet}; the localization argument in the proof of that lemma allows any such fixed reduction. Outside $\mathcal U$ the contribution of the window at time $\tau$ is smaller than every power of $r_\gamma$, and so is the contribution of $\{\abs s>r_\gamma\}$. On the remaining part of the weighted set, the lower bound on the output at time $\tau$ implies $\abs X\le C_\chi r_\gamma$. By \cref{ch32:lem:uniform-time-central-jet}, for small $\gamma$ every output lies in the region where $\eta=\Log$, and
\[
 \rho_\infty\bigl(Z^0,c_{[Z_{K,\tau}(X,s)/r_\gamma]}\bigr)\le\sup_{\tau\le t\le T}\frac{\abs{Z_{K,t}-Z_{K,\tau}}}{r_\gamma}\le C_\chi\Bigl(r_\gamma+\frac{\abs s}{r_\gamma}\Bigr),
\]
where $c_{[Y]}$ denotes the constant path with value $[Y]$. The localized moments give $\StoppedLaw(E_R)\le C_Rr_\gamma$ and $\E_{\StoppedLaw}[\abs s\one_{E_R\cap\mathcal U}]\le C_Rr_\gamma g$, with $g=r_\gamma^2/\sqrt n$. Since $I(\mathcal H^K_0)F(c_{[Z_{K,\tau}/r_\gamma]})=\mathcal I_{\gamma,\varphi_F}(\mathcal H^K_{0,\tau})$ on this set, we obtain
\begin{equation}\label{ch32:eq:path-constant}
 \Bigl\lvert\E_{\StoppedLaw}I(\mathcal H^K_0)F(Z^0)-\E_{\StoppedLaw}\mathcal I_{\gamma,\varphi_F}(\mathcal H^K_{0,\tau})\Bigr\rvert\le C_\chi\norm F_{\mathrm{BL}}r_\gamma^2,
\end{equation}
where $\varphi_F(Y)=\chi(\abs Y)F(c_{[Y]})$. This test is invariant under simultaneous conjugation, supported in the fixed ball containing the support of $\chi(\abs\cdot)$, and globally Lipschitz, with
\[
 \norm{\varphi_F}_\infty\le\norm\chi_\infty\norm F_\infty,\qquad\Lip\varphi_F\le\Lip(\chi(\abs\cdot))\norm F_\infty+\norm\chi_\infty\Lip F,
\]
since the quotient map and the map $[Y]\mapsto c_{[Y]}$ are $1$-Lipschitz. We apply \cref{ch32:thm:common-scalar-core} to $\varphi_F$ at time $\tau$. Combining \eqref{ch32:eq:path-transfer} and \eqref{ch32:eq:path-constant}, and removing the conditioning with \cref{ch20:cor:payment-all-powers} at $q=1$, we obtain
\begin{equation}\label{ch32:eq:path-finite}
 A_K(F)=\E_{\mu_{nB^K,\gamma}}I(\mathcal H^K)F(Z)=r_\gamma\kappa_{K,\gamma}m(\varphi_F)+O\bigl(\norm F_{\mathrm{BL}}r_\gamma^2\bigr).
\end{equation}
Here $A_K(F)$, notation local to this proof, is the numerator of $\Pi_{K,\gamma}(F)$. The same factor appears in $A_K(1)$, with leading coefficient $b_\chi>0$, which implies $A_K(1)\ge c_\chi r_\gamma$. Since $m(\varphi_F)=b_\chi\Pi_0(F)$, subtracting $\Pi_0(F)A_K(1)$ from $A_K(F)$ cancels the leading terms. Dividing by $A_K(1)$ gives the bound for $\Pi_{K,\gamma}=A_K(\cdot)/A_K(1)$, uniformly in $K$.

\paragraph{Step 4: the continuum limit in the uniform topology.}
At fixed $\gamma$ we apply \cref{ch26:thm:actual-observable-paths} to the seven loops, concatenations of the three based coordinate cycles, that define $\mathfrak p$. Each loop has a single lattice approximation independent of time, of uniformly bounded length. The comparison side is covered by \cref{ch26:cor:common-ladder-family}; at fixed coupling only finitely many terms of the sequence of sides are dropped. The paths of traces converge jointly in law in $C([\tau,T];\R^7)$. All their values lie in the compact set $C$, and $C([\tau,T];C)$ is a closed subset. Applying the continuous map of paths induced by $f_\eta$, followed by scaling, we obtain convergence in law of the lattice paths $Z$ to $Z_\gamma$, jointly with the vector of traces at time $\tau$. For small fixed $\gamma$, $I(H(\tau))$ is a continuous invariant function of the triple at time $\tau$, and by \cref{ch02:lem:seven-traces} it is a continuous function of its seven traces. For every bounded continuous $F$ on $\mathscr P$, the product $I(H(\tau))F(Z_\gamma)$ is then a bounded continuous function on the space of trace paths with values in $C$. By the continuous mapping theorem on this closed subspace, which carries all the measures involved, $A_K(F)$ converges to the numerator of $\Pi_\gamma(F)$, and $A_K(1)$ converges to $D_\gamma$. Dividing by the positive limit of the denominators proves $\Pi_{K,\gamma}\to\Pi_\gamma$ weakly, and the bound of Step~3 passes to the limit.

\paragraph{Step 5: weak convergence.}
The bound for bounded Lipschitz functions implies weak convergence on $\mathscr P$. Indeed, for a closed set $A\subset\mathscr P$, the functions $f_j(z)=(1-j\dist(z,A))_+$, $j\ge1$, are bounded and Lipschitz, and $\Pi_\gamma(f_j)\to\Pi_0(f_j)$ for each fixed $j$. This implies $\limsup_{\gamma\downarrow0}\Pi_\gamma(A)\le\Pi_0(f_j)$, and letting $j\to\infty$, by monotone convergence, $\limsup_{\gamma\downarrow0}\Pi_\gamma(A)\le\Pi_0(A)$. By the portmanteau theorem, $\Pi_\gamma\to\Pi_0$ weakly. The same argument applies to any sequence of finite cutoffs with $\gamma\downarrow0$, since the bound is uniform in $K$. The argument works for each such $\eta$ and gives the same $\Pi_0$; the limit therefore does not depend on $\eta$.
\end{proof}

\section{Dilation statistics of comparison measures}\label{ch32:sec:comparison}

To show that the value zero in \cref{ch32:thm:core-ratios-and-ward} reflects the structure of $\lambda_\gamma$ near a central triple, we compute the dilation statistic for the comparison probabilities of \cref{ch01:def:references}, observed at the same cycles and the same flow time. For $k\in\{1,2,3,5\}$ we write $P_k$ for the probability of item (k) of \cref{ch01:def:references}. Here $P_1$ is the Abelian Maxwell measure with Haar cycle holonomies, $P_2$ the Gaussian holonomies with independent Haar factors, $P_3$ the Gaussian holonomies with Gaussian constant modes, and $P_5$ the mixture of normalized conditional normal Gaussian measures over the cone of commuting triples. For $P_5$ we use the observables $\mathcal I^{\mathrm{coord}}$ of \cref{ch32:def:core-insertions}. The local mass scales differ. A compact window has probability of order $r_\gamma^3$ under $P_1$, $r_\gamma^9$ under $P_2$, and $r_\gamma^5$ under $P_5$, while under $P_3$ the rescaled logarithm tends to zero. For $\lambda_\gamma$ the scale is $r_\gamma$.

Recall that $\CommMan=\{(\vartheta_1u,\vartheta_2u,\vartheta_3u):\Toron\in\R^3,\ u\in S^2\}$ is the cone of commuting triples, that $\NormalFiber y=\{b:b_i\perp u,\ \sum_i\vartheta_ib_i=0\}$ is the normal space at $y=(\vartheta_iu)_i\ne0$, and that $\NormalCov$ is the normal covariance of \cref{ch27:thm:flowed-log-covariance}.

\begin{theorem}\label{ch32:thm:corrected-reference-ward}
Let $\chi$ be a radial cutoff with $\chi(0)>0$. Under each of $P_1$, $P_2$, $P_3$, with the hypotheses of \cref{ch01:def:references,ch31:lem:reference-comparisons}, the denominator of the dilation statistic is positive for all sufficiently small $\gamma$, and
\[
 \lim_{\gamma\downarrow0}\mathcal S_{\gamma,P_1}(\chi)=-6,\qquad
 \lim_{\gamma\downarrow0}\mathcal S_{\gamma,P_2}(\chi)=4\,\frac{\int_{\R^9}Q(Y)\chi(\abs Y)\,dY}{\int_{\R^9}\chi(\abs Y)\,dY}>0,\qquad
 \lim_{\gamma\downarrow0}\mathcal S_{\gamma,P_3}(\chi)=-9.
\]
For $P_3$ the hypotheses are that the field is a centered Gaussian field with covariance $\gamma C$ for a fixed covariance $C$, smoothed by a fixed linear operator, and that the smoothed field divided by $\sqrt\gamma$ has a centered separable realization with continuous paths, a measurable and almost surely bounded supremum, and finite supremum variance, as specified there.

For $P_5$, let the prior be a fixed probability $\alpha(y)\dvol_{\CommMan}(y)$ on a small neighborhood of the tip of $\CommMan$, with $\alpha$ continuous at the tip and $\alpha(0)>0$. Conditionally on $y\ne0$, let $b$ be the normalized Gaussian $N(0,\gamma\Sigma(y))$ on $\NormalFiber y$, and put $X=y+b$. Assume that $\Sigma$ is measurable and positive definite, with
\[
 c\abs y^{-2}\Id\le\Sigma(y)\le C\abs y^{-2}\Id,\qquad\abs y^2\Sigma(y)\longrightarrow\Id_{\NormalFiber y}\quad(\abs y\downarrow0),
\]
uniformly in the angular directions. The covariance $\Sigma=\NormalCov$ has these properties; in fact $\NormalCov(y)=\abs y^{-2}\Id+O(1)$ uniformly for small $\abs y$. Then, for every continuous compactly supported $\varphi$,
\[
 r_\gamma^{-5}\E_{P_5}\varphi(X/r_\gamma)\longrightarrow\alpha(0)\int\varphi(y+b)\,d\BGMMeasure(y,b),
\]
where
\[
 d\BGMMeasure(y,b)=(2\pi)^{-2}\abs y^4e^{-\abs y^2\abs b^2/2}\dvol_{\CommMan}(y)\,db.
\]
The weighted normal-bundle measure $\BGMMeasure$ is locally finite, and $y$ and $b$ are bounded on compact sets of outputs $y+b$ because $y\perp b$. The denominator of $\mathcal S_{\gamma,P_5}(\chi)$ is positive for all sufficiently small $\gamma$. With the weighted bracket
\[
 \langle f\rangle_{\chi,\BGMMeasure}
 =\frac{\int f(y,b)\chi(\abs{y+b})\,d\BGMMeasure(y,b)}
        {\int\chi(\abs{y+b})\,d\BGMMeasure(y,b)},
\]
we have
\[
 \lim_{\gamma\downarrow0}\mathcal S_{\gamma,P_5}(\chi)=4+2\Bigl\langle\sum_{i<j}\abs{b_i\times b_j}^2\Bigr\rangle_{\chi,\BGMMeasure}>4.
\]
The constants in these comparisons may depend on the fixed priors, the bounds on the covariances, the smoothing, and the test, but not on $\gamma$.
\end{theorem}

The factor $\abs y^4$ in $\BGMMeasure$ comes from the normalization of the four-dimensional conditional Gaussian. The weighted volume element $(2\pi)^{-2}\abs y^4\dvol_{\CommMan}(y)\,db$ is homogeneous of degree $13=5+4+4$ under dilations: five from the volume of the cone, four from the normal fibers, and four from the factor $\abs y^4$. The remaining factor of $\BGMMeasure$ is $e^{-Q_2}$, where $Q_2(y,b)=\abs y^2\abs b^2/2$ is homogeneous of degree four. The degree $13$, compared with the degree $9$ of Lebesgue measure on $\R^9$, produces the constant $4$. Without the normalization of the conditional Gaussians, both the mixture and the value would change. The conclusions concern only these specified priors and covariances.

\begin{proof}
We write $\epsilon=r_\gamma$. Each numerator is the observable of the bounded compactly supported function $W_\chi$.

\paragraph{The Abelian Maxwell measure with Haar cycle holonomies.}
We condition on the smoothed Abelian field and on the color direction $u\in S^2$ of the embedded subgroup. The circulations of the field translate the three independent uniformly distributed phases in $(\R/4\pi\Z)^3$, and conditionally the cycle phases are still independent and uniformly distributed. In a small neighborhood of the identity their logarithms have the form $(x_1u,x_2u,x_3u)$, with density $(4\pi)^{-3}d^3x$. For radial tests, a further common conjugation does not change the integrals. The triple commutes, and $Q=0$ on it. Once the compact support lies in the logarithmic chart, the denominator is exactly
\[
 (4\pi)^{-3}\epsilon^3\int_{\R^3}\chi(\abs x)\,dx>0.
\]
The divergence of $x\chi(\abs x)$ on $\R^3$ has integral zero, which gives $\int\abs x\chi'(\abs x)\,dx=-3\int\chi(\abs x)\,dx$. The dilation statistic therefore equals $-9+3=-6$ for every sufficiently small $\gamma$.

\paragraph{Gaussian holonomies with independent Haar factors.}
By \cref{ch31:lem:reference-comparisons}, the triple has the law of three independent Haar distributed matrices for every $\gamma$. We write $H=\cos(\abs x/2)\Id+2\sin(\abs x/2)(x/\abs x)^a\tau_a$. The Haar probability is the normalized volume of $S^3$, and its polar factor $\sin^2(\abs x/2)\,d(\abs x/2)/(2\pi^2)$ gives $dH(e^x)=(16\pi^2)^{-1}\sinc^2(\abs x/2)\,d^3x$, as in \eqref{ch01:eq:haar-coordinates}. For every bounded test $\psi$ supported in $\{\abs Y\le R\}$, we obtain
\[
 \E_{P_2}\mathcal I_{\gamma,\psi}=\epsilon^9(16\pi^2)^{-3}\Bigl\{\int\psi(Y)\,dY+O_R\bigl(\norm\psi_\infty\epsilon^2\bigr)\Bigr\}.
\]
The denominator has a positive limiting coefficient. In $\R^9$ the divergence of $Y\chi(\abs Y)$ has integral zero, that is, $\int(9\chi(\abs Y)+\abs Y\chi'(\abs Y))\,dY=0$. The limit of the statistic is therefore $4\int Q\chi/\int\chi$. To see that it is strictly positive, take a radius at which $\chi>0$ and, at that radius, a triple with two nonzero orthogonal components. Then $Q>0$ there, and a neighborhood of this point has positive measure, $\chi>0$, and $Q>0$.

\paragraph{Gaussian holonomies with Gaussian constant modes.}
At the observation time $t=\theta L^2$, let $G_i(x)=(\mathsf S_ta)_i(x)/\sqrt\gamma$ be the smoothed field divided by $\sqrt\gamma$, and consider the real process
\[
 Z_{x,i,v}=\ip v{G_i(x)},\qquad(x,i,v)\in\mathcal T=\Torus\times\{1,2,3\}\times S^2.
\]
The index set $\mathcal T$ is nonempty, compact, and metrizable, and the process is centered Gaussian since the smoothing is fixed and linear. By the hypotheses of \cref{ch01:def:references,ch31:lem:reference-comparisons}, there exists a separable realization with almost surely continuous paths on $\mathcal T$, and $\sigma_*^2=\sup_{x,i,v}\E Z_{x,i,v}^2<\infty$. These are the hypotheses of \cref{ch31:lem:gaussian-supremum}, which allows degenerate covariances; that lemma is the Borell--TIS inequality in the formulation of Adler and Taylor \cite[Theorem~2.1.1]{AdlerTaylor2007}. It provides a measurable, almost surely finite, and integrable supremum
\[
 Z_*=\sup_{\mathcal T}Z_{x,i,v}=\max_i\sup_x\abs{G_i(x)},\qquad m_*=\E Z_*<\infty,
\]
where the equality follows by taking the supremum over all unit vectors $v$. The law of $G$, and hence $m_*$ and $\sigma_*^2$, do not depend on $\gamma$, since the field has covariance $\gamma C$ and the covariance and the smoothing are fixed. When $\sigma_*^2>0$, the same lemma implies that
\begin{equation}\label{ch32:eq:gaussian-supremum}
 \Prob\{Z_*-m_*\ge u\}\le e^{-u^2/(2\sigma_*^2)}\qquad(u>0).
\end{equation}

The group distance of the transport along a path from the identity is at most the integral of the norm of its generator. This follows by partitioning the path, using the triangle inequality for the bi-invariant metric, and passing to the limit in the transport equation. Since each coordinate cycle has length $L$, we obtain
\[
 \Bigl(\sum_i\groupdist(H_i)^2\Bigr)^{1/2}\le\sqrt3L\sqrt\gamma Z_*.
\]
Since $Z_*$ is almost surely finite and its law does not depend on $\gamma$, all three holonomies lie in the logarithmic chart with probability tending to one. There the rescaled logarithm has norm at most $\sqrt3L\epsilon Z_*$, which tends to zero in probability. Quantitatively, fix $\delta>0$ and suppose that $\sigma_*^2>0$. For small $\gamma$ we have $\sqrt3L\epsilon m_*\le\delta/2$, and the ball of radius $\delta\epsilon$ about the identity, for the product of the group distances, lies in $\mathcal V$. By the transport bound and \eqref{ch32:eq:gaussian-supremum}, we have
\begin{equation}\label{ch32:eq:gaussian-core-tail}
 \begin{split}
 \Prob\bigl\{H\notin\mathcal V\text{ or }(H\in\mathcal V,\ \abs{\Log H}/\epsilon>\delta)\bigr\}
 &\le\exp\Bigl\{-\frac{(\delta/(\sqrt3L\epsilon)-m_*)^2}{2\sigma_*^2}\Bigr\}\\
 &\le\exp\Bigl\{-\frac{\delta^2}{24L^2\sigma_*^2\sqrt\gamma}\Bigr\},
 \end{split}
\end{equation}
with constants depending only on $\delta$, $L$, the covariance, and the smoothing. If $\sigma_*^2=0$, \cref{ch31:lem:gaussian-supremum} shows that the continuous process vanishes almost surely, and then $G=0$ and $H=(\Id,\Id,\Id)$ almost surely. Since the two tests are bounded and continuous at zero, we obtain
\[
 \E_{P_3}\mathcal I_{\gamma,\chi(\abs\cdot)}\longrightarrow\chi(0)>0,\qquad\E_{P_3}\mathcal I_{\gamma,W_\chi}\longrightarrow W_\chi(0)=-9\chi(0);
\]
to see this, we split each expectation according to whether the rescaled logarithm has norm at most $\delta$, use continuity at zero on this event, and bound the expectation on its complement by twice the supremum of the test times its probability. This gives the value $-9$ without any statement about densities of the nonlinear cycle logarithms.

\paragraph{The mixture over the cone of commuting triples.}
Here $P_5$ is the law of the vector $X=y+b\in\R^9$, and the statistic uses $\mathcal I^{\mathrm{coord}}$. Fix $\zeta>0$ with $\{\abs X<\zeta\}\subset\Log\mathcal V$. For a bounded test $\psi$ supported in $\{\abs Y\le R\}$ and $R\epsilon<\zeta$, we have the identity on all of $\R^9$
\begin{equation}\label{ch32:eq:bgm-coordinate-window}
 \mathcal I^{\mathrm{coord}}_{\gamma,\psi}(X)=\psi(X/\epsilon).
\end{equation}
Indeed, if the right side is nonzero, then $\abs X\le R\epsilon<\zeta$ and the indicator equals one; if it is zero, both sides vanish. This applies to $\psi=\chi(\abs\cdot)$ and $\psi=W_\chi$ simultaneously, with one bound on the supports. The observables therefore agree with the expectations computed below, even though the conditional Gaussians have unbounded support.

We record the geometry and the normalization. Away from the tip, we write $y_i=\vartheta_iu$ and $s=\abs\Toron=\abs y>0$; in this proof and in \cref{ch32:rem:bundle-small-ball}, $s$ denotes this radius, not a transverse coordinate. For variations of $\Toron$ and $u$, the induced metric is $\abs{d\Toron}^2+s^2\abs{du}^2$, since $u\cdot du=0$, and the parametrization is two-to-one under the simultaneous change of sign. The volume of the cone is therefore
\begin{equation}\label{ch32:eq:cone-volume}
 \dvol_{\CommMan}(y)=\tfrac12s^4\,ds\,d\omega\,du,\qquad\omega=\Toron/s\in S^2,\quad u\in S^2,
\end{equation}
which is homogeneous of degree five and gives zero volume to the tip. The normal space $\NormalFiber y$ has dimension four, and $\ip yb=\sum_i\vartheta_i\,u\cdot b_i=0$, which gives
\begin{equation}\label{ch32:eq:orthogonal-output}
 \abs{y+b}^2=\abs y^2+\abs b^2.
\end{equation}
The computation proving \eqref{ch32:eq:normal-quartic}, applied with $a=\Toron/s$, gives
\begin{equation}\label{ch32:eq:bgm-quartic}
 Q(y+b)=Q_2(y,b)+\frac12\sum_{i<j}\abs{b_i\times b_j}^2,\qquad Q_2(y,b)=\frac12\abs y^2\abs b^2.
\end{equation}
These are identities on the normal bundle; they do not require uniqueness of the decomposition $X=y+b$.

The conditional density in the fiber $\NormalFiber{y_0}$ is
\[
 (2\pi\gamma)^{-2}\det\Sigma(y_0)^{-1/2}\exp\bigl\{-b_0^{\mathsf T}\Sigma(y_0)^{-1}b_0/(2\gamma)\bigr\}\,db_0.
\]
We set $y_0=\epsilon y$, $b_0=\epsilon b$, and $C_\epsilon(y)=\epsilon^2\Sigma(\epsilon y)$, using that the normal spaces are constant along rays. Then $\dvol(y_0)=\epsilon^5\dvol(y)$ and $db_0=\epsilon^4db$, and since $\gamma=\epsilon^4$ we obtain the exact formula
\begin{equation}\label{ch32:eq:rescaled-bg-density}
 \epsilon^{-5}\E_{P_5}\varphi(X/\epsilon)=\int\varphi(y+b)\,\alpha(\epsilon y)(2\pi)^{-2}\det C_\epsilon(y)^{-1/2}e^{-b^{\mathsf T}C_\epsilon(y)^{-1}b/2}\dvol_{\CommMan}(y)\,db,
\end{equation}
where the prior is set to zero outside its neighborhood; on a compact set of outputs, this neighborhood eventually contains every $\epsilon y$ that occurs. By the assumptions on the covariance, we have, uniformly in the angular directions and for $y\ne0$,
\[
 C_\epsilon(y)\longrightarrow\abs y^{-2}\Id,\qquad c\abs y^{-2}\Id\le C_\epsilon(y)\le C\abs y^{-2}\Id.
\]
Hence the normalized Gaussian density in \eqref{ch32:eq:rescaled-bg-density} tends to $(2\pi)^{-2}\abs y^4e^{-Q_2(y,b)}$ and is bounded by $C\abs y^4$. If $\varphi$ is supported in the ball of radius $R$, then \eqref{ch32:eq:orthogonal-output} bounds both $\abs y$ and $\abs b$ by $R$. The continuity of $\alpha$ at the tip bounds $\alpha(\epsilon y)$ there and gives the limit $\alpha(0)$. The dominating integral is finite, since by \eqref{ch32:eq:cone-volume} its radial factor near zero is $s^8\,ds$, and each fiber is restricted to a bounded ball in four dimensions. In finitely many angular trivializations of the normal bundle, or with the intrinsic Gaussian density on each fiber, the dominated convergence theorem applies. Then \eqref{ch32:eq:rescaled-bg-density} gives the claimed limit with the normalization $(2\pi)^{-2}$ of $\BGMMeasure$.

For $\Sigma=\NormalCov$, the explicit formula \eqref{ch01:eq:normal-covariance} gives $\NormalCov(y)=\abs y^{-2}\Id+O_\theta(1)$ uniformly in the angular directions: the term $m=0$ of each $d_i$ equals $e^{-2\theta\abs\Toron^2}\abs\Toron^{-2}$, since $R_i(0,\Toron)=1$, and the sum of the terms with $m\ne0$ is bounded for small $\abs\Toron$, since then $\lambda_m\ge c\abs m^2$ and $\abs{R_i}\le1$. After a fixed reduction of the neighborhood carrying the prior, this implies both bounds on the covariance and the relative limit, and \cref{ch27:thm:flowed-log-covariance} shows that $\NormalCov$ is positive definite and measurable there.

By the same domination and \eqref{ch32:eq:orthogonal-output}, $\BGMMeasure$ is locally finite as a measure of the output $y+b$. Its integral against $\chi(\abs{y+b})$ is finite and strictly positive, for instance by considering an open set of the bundle with $\abs y>0$ and output radius in an interval on which $\chi>0$. By \eqref{ch32:eq:bgm-coordinate-window}, the denominator of the statistic satisfies
\[
 \E_{P_5}\mathcal I^{\mathrm{coord}}_{\gamma,\chi(\abs\cdot)}(X)\sim\epsilon^5\alpha(0)\int\chi(\abs{y+b})\,d\BGMMeasure>0.
\]

Under the dilation $(y,b)\mapsto(\lambda y,\lambda b)$, the measure $\dvol_{\CommMan}\,db$ is homogeneous of degree $5+4=9$, the factor $\abs y^4$ of degree four, and $Q_2$ of degree four. Changing variables in the compactly supported integral of $\chi(\lambda\abs{y+b})$ and differentiating at $\lambda=1$, we obtain
\begin{equation}\label{ch32:eq:bundle-ward}
 \int\bigl\{(4Q_2-13)\chi(\rho)-\rho\chi'(\rho)\bigr\}\,d\BGMMeasure=0,\qquad\rho=\abs{y+b}.
\end{equation}
The differentiation is justified on a common compact set of outputs by \eqref{ch32:eq:orthogonal-output}, with the integrable radial bound $Cs^8\,ds$. This change of variables includes the tip of the cone and needs no boundary term there. We apply the limit of the rescaled expectations to $W_\chi$ and $\chi(\abs\cdot)$, using \eqref{ch32:eq:bgm-coordinate-window}, and divide by the positive limit of the denominators. Combining \eqref{ch32:eq:bgm-quartic} and \eqref{ch32:eq:bundle-ward}, we find
\[
 \lim_{\gamma\downarrow0}\mathcal S_{\gamma,P_5}(\chi)=4+2\,\frac{\int\sum_{i<j}\abs{b_i\times b_j}^2\chi(\rho)\,d\BGMMeasure}{\int\chi(\rho)\,d\BGMMeasure}.
\]
The second term is strictly positive. To see this, take $\Toron$ in the third coordinate direction, a fixed color direction $u$, linearly independent $b_1,b_2\in u^\perp$, and $b_3=0$. Then $b\in\NormalFiber y$ and $b_1\times b_2\ne0$. Scaling $y$ and $b$ together, we place the output radius in an interval on which $\chi>0$. A neighborhood of this point in the bundle has positive measure, and on it $\chi>0$ and the polynomial $\sum_{i<j}\abs{b_i\times b_j}^2$ is positive. This proves the strict inequality.
\end{proof}

\begin{remark}\label{ch32:rem:bundle-small-ball}
With the normalization of $\BGMMeasure$ in \cref{ch32:thm:corrected-reference-ward},
\[
 \BGMMeasure\{\abs{y+b}\le\rho\}=\frac{8\pi^2}{1287}\rho^{13}\bigl[1+O(\rho^4)\bigr]\qquad(\rho\downarrow0).
\]
Indeed, on the ball $\{\abs{y+b}\le\rho\}$ we have $0\le Q_2\le\rho^4/8$ by \eqref{ch32:eq:orthogonal-output}, and $e^{-Q_2}=1+O(\rho^4)$ uniformly there. The angular integral in \eqref{ch32:eq:cone-volume} is $(4\pi)^2/2=8\pi^2$, and the ball of radius $(\rho^2-s^2)^{1/2}$ in the four-dimensional fiber has volume $(\pi^2/2)(\rho^2-s^2)^2$. Hence
\[
 \begin{split}
 \BGMMeasure\{\abs{y+b}\le\rho\}&=\pi^2\int_0^\rho s^8(\rho^2-s^2)^2\,ds\,\bigl[1+O(\rho^4)\bigr]\\
 &=\pi^2\rho^{13}\Bigl(\frac19-\frac2{11}+\frac1{13}\Bigr)\bigl[1+O(\rho^4)\bigr]=\frac{8\pi^2}{1287}\rho^{13}\bigl[1+O(\rho^4)\bigr].
 \end{split}
\]
This formula is not used elsewhere.
\end{remark}

\section{The main result on central holonomies}\label{ch32:sec:proof-central}

We conclude by deducing \cref{s2:thm:central} from the results of this section.

\begin{proof}[Proof of \cref{s2:thm:central}]
Fix $L>0$, an odd integer $M\ge3$, an integer $n$ divisible by four, and $\theta>0$. By \cref{s2:thm:main} (part 5), proved in \cref{ch26:thm:full-M-ladder}, the measure $\lambda_\gamma=\lambda_{L,\gamma,[n]_M}$ depends only on $L$, $\gamma$, and the class $[n]_M$. We choose $J$ and the remaining parameters as in \cref{ch26:cor:common-ladder-family,ch30:def:paired-history}, so that $a_{\mathrm{map}}\sqrt B\le32/49$, and take $n_*=n$ and a comparison side $nB^{a}$ satisfying the lower bounds of \cref{ch32:def:core-insertions}. Then $\lambda_\gamma$ is the continuum measure of the sequence $(nB^K)_{K\ge0}$, and the results of this section apply with this comparison side in place of $n$; all choices depend only on $L$, $M$, $n$, and $\theta$. The observable $\mathcal I_{\gamma,\varphi}$ of \cref{s2:thm:central} is the observable of \cref{ch32:def:core-insertions}, with the extension by zero outside the fixed neighborhood $\mathcal V$ of the identity. With $\rho=\abs X/r_\gamma$, the statistic of part (3) of \cref{s2:thm:central} is the dilation statistic $\mathcal S_{\gamma,\lambda_\gamma}(\chi)$.

Part (1) of \cref{s2:thm:central} is the ratio limit and the two-sided bound of \cref{ch32:thm:core-ratios-and-ward}. Parts (2) and (3) are the rates of \cref{ch32:thm:core-ratio-rates}, for invariant Lipschitz tests supported in the ball of radius $R$ and for the dilation statistic. Part (4) follows from \cref{ch32:thm:all-central-triples}, with $\mathcal V$ chosen invariant under simultaneous conjugation: at each fixed $\gamma$ the expectations near the eight central triples are equal, and hence parts (1)--(3) hold near each of them with the same constants. In all these results, the continuum limit is taken first, at fixed $\gamma$, and then $\gamma\to0$. The constants depend on $L$, $M$, $n$, $\theta$, and the test functions, but not on $\gamma$. The further statements after \cref{s2:thm:central} are \cref{ch32:thm:corrected-reference-ward,ch32:thm:finite-time-core,ch32:thm:central-quotient-path}.
\end{proof}

\backmatter
\setlength{\bibsep}{3pt plus 1pt minus 1pt}

\end{document}